\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{geometry,titlesec}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{15364A}
\definecolor{sea}{HTML}{00635E}
\definecolor{rust}{HTML}{923F20}
\definecolor{faint}{HTML}{EDF4F4}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,
  bookmarksdepth=2,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0]{hyperref}
\hypersetup{pdfsubject={Algorithms and combinatorial optimization},
  pdfkeywords={linear matroid parity, matroid matching, scaling, Lean}}
\makeatletter
\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3.05em}}
\g@addto@macro\UrlBreaks{\do\.\do\_\do\/}
\makeatother
\newcommand{\lean}[1]{\begingroup\Urlmuskip=0mu plus .3mu\relax\nolinkurl{#1}\endgroup}
\newcommand{\socite}[2]{\href{https://doi.org/#1}{#2}}
\newtheoremstyle{statement}{8pt}{8pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\soft}{\preccurlyeq}
\newcommand{\Rk}{\operatorname{rank}}

\newcommand{\linehead}[1]{\noindent{\color{sea}\sffamily\bfseries #1}\par\nobreak\smallskip}
\newcommand{\ruleline}{\par\noindent{\color{sea}\rule{\linewidth}{0.6pt}}\par\nobreak}
\newcommand{\headtopic}[2]{}
\newcommand{\tocdivision}[1]{%
  \clearpage
  \noindent{\large\bfseries #1}\par\medskip}
\allowdisplaybreaks[1]
\makeatletter
\AddToHook{begindocument/end}{%
  \@ifundefined{Hy@theorem@makelinktarget}{}{%
    \def\Hy@theorem@makelinktarget#1{%
      \let\proofsavedindent\thm@indent
      \def\thm@indent{\proofsavedindent\MakeLinkTarget*{#1}}}%
  }%
  \let\proofsavedhead\deferred@thm@head
  \def\deferred@thm@head#1{\proofsavedhead{#1}\leavevmode\ignorespaces}%
}
\makeatother
\newcommand{\roomforproof}[1]{%
  \par\penalty0\relax
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi}
\AddToHook{env/example/before}{\roomforproof{7}}
\titleformat{\paragraph}[runin]{\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{1.85ex plus .3ex minus .3ex}{.6em}
\newcommand{\MSTitle}{A Deterministic $\widetilde O_{F,\varepsilon}(nr^{5/3+\varepsilon}\log(W+2))$ Algorithm for Weighted Linear Matroid Parity}
\newcommand{\MSDisplayTitle}{A Deterministic $\widetilde O_{F,\varepsilon}(nr^{5/3+\varepsilon}\log(W+2))$\\Algorithm for Weighted Linear Matroid Parity}
\newcommand{\MSShortTitle}{Weighted Linear Matroid Parity}
\newcommand{\MSPaperTitle}{\detokenize{A Deterministic Soft-O(n r^(5/3+epsilon) log(W+2)) Algorithm for Weighted Linear Matroid Parity}}
\newcommand{\MSRecord}{Preprint}
\newcommand{\MSDate}{1 January 2027}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:artifact}
\newcommand{\MSProofURL}{https://github.com/tomabou/math/tree/cb518560cf3931b19baabdc307563e84492b56a8/weighted-linear-matroid-parity-nr53}
\newcommand{\MSProofID}{cb518560cf39}
\newcommand{\MSDeclaration}{NR53.weighted\_linear\_matroid\_parity}
\newcommand{\MSProofFile}{https://github.com/tomabou/math/blob/cb518560cf3931b19baabdc307563e84492b56a8/weighted-linear-matroid-parity-nr53/NR53/Main.lean\#L32}
\newcommand{\MSTextWidth}{156mm}
\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}
\begin{document}
\maketitle
\begin{abstract}
The columns of an $r\times n$ matrix over a field $F$ come in pairs. Each pair has an integer weight of absolute value at most $W$. We seek a maximum-weight set of pairs whose columns are jointly independent. For $r,n>0$ and fixed $\varepsilon>0$, our deterministic algorithm uses $\widetilde O_{F,\varepsilon}(nr^{5/3+\varepsilon}\log(W+2))$ arithmetic and comparison operations, even when the rows are dependent. Only logarithmic factors in the dimensions are suppressed. For full row rank, $r=\Theta(n)$ and polynomially bounded weights, the exponent of $n$ falls from $7/2+\varepsilon$ in our earlier bound (Hexagon 2612.13268, Corollary 10.1) to $8/3+\varepsilon$, up to logarithmic factors. We process the weights one digit at a time. One search can supply several exchanges if their combined minor is nonsingular. We postpone choices inside nested sets so that several searches share the cost of recovering the chosen pairs. Lean 4 verifies optimality, termination and the operation bound for the same program.
\end{abstract}
\MSGuide{Figure~\ref{fig:example} shows the three-pair exchange. See Section~\ref{sec:control} for pseudocode and Section~\ref{sec:prooforder} for the order of the proofs. The \hyperlink{proofcontents.0}{contents} and \hyperlink{topic.1}{index} include all thirteen appendices.}

\section{Introduction}\label{sec:intro}

A maximum-weight matching chooses edges that can coexist. In a matrix
there is a second way for choices to conflict. Even when they use distinct
column labels, their columns can cancel in a linear combination. Pairing the
columns makes it impossible to resolve such a dependency by discarding
just one of them. The question is how to optimize the total weight while
testing these dependencies economically.

Formally, let $X$ be an $r\times n$ matrix over a field $F$. Write
$[a]=\{1,\ldots,a\}$ and let $\pi:[p]\times\{0,1\}\longrightarrow[n]$
be a bijection, so $n=2p$. For $J\subseteq[p]$ put
$V(J)=\pi(J\times\{0,1\})$. The problem is to find a maximizer of
\begin{equation}\label{eq:problem}
  \max\left\{w(J)=\sum_{i\in J}w_i:
   J\subseteq[p],\quad \Rk_F X[:,V(J)]=2|J|\right\}.
\end{equation}
The weights $w_i$ are signed integers, and the empty set is allowed.
Repeated values of columns or weights do not identify labels.

Two representations illustrate the scope of the problem. For an edge $uv$
of a graph take the two unit columns $e_u,e_v$. Independence means that
no vertex is used twice. For two linear matroids on a common set represented
over $F$ by columns $a_i$ and $b_i$, take the pair $(a_i,0),(0,b_i)$
in the direct sum. A set is feasible exactly when it is independent in
both matroids. These constructions preserve weights and the actual
selected labels.

\subsection{Background and related work}\label{sec:works}

Lov\'asz established the tractability of parity for linearly represented
matroids \cite{lovasz80,lovasz81}. Two complementary approaches explain
the ingredients we need. Gabow and Stallmann \cite{gs} developed a search
by augmenting paths, with contractions that record how paths can use a
region. Algebraic methods expose the issue of cancellation directly
through skew-symmetric matrices \cite{gi,cll}. A path visible in a graph
of nonzero entries can belong to a singular exchange. This is precisely
the problem we face when we try to accept several augmentations after
one search.

For the weighted problem, Iwata and Kobayashi \cite{ik} gave a
deterministic polynomial algorithm based on a primal--dual method and
Pfaffians. In the notation of their arithmetic bound, ground-set size $n$
and rank $\rho$, the cost is $O(n^3\rho)$. A central idea we use is that a
lower bound can be carried by prices together with a nested family of
odd cuts. A basis attaining the bound certifies optimality. Here each
digit deliberately allows small changes in the costs. We must therefore
recover a certificate that remains useful after the next doubling.
The number of digits introduces a dependence on the weights. In exchange,
the leading dependence on the number of columns is linear for a fixed row
dimension, up to logarithms.

For cardinality, the shortest-path method of Hamada and Iwata \cite{hi}
gives a deterministic $O(n\rho^2)$ bound with fast matrix multiplication.
The length of a shortest augmentation limits how many further
augmentations can fit into a given change of basis. This is the analogue
of a principle behind matching phases \cite{hk}. The earlier unweighted
algorithm \cite{ump} exploits it to achieve
$O_{F,\eta}(n r^{3/2+\eta}+n\sqrt r\log(n+2))$ for full row rank and
$\eta>0$. We need a particular part of this method. We start with a
specified basis, can stop after a bounded change, and must preserve the
identities of the columns that survive. Solving an unweighted problem to
completion each time the prices change would discard this advantage.

A different specialization pairs edges of a graph, representing each
oriented edge $uv$ by $e_u-e_v$. A cycle gives a signed sum of columns
equal to zero, while deleting leaf edges proves independence for a
forest. Thus a feasible union of pairs must be a forest and conversely.
For this graphic case with $v$ vertices and $b$ pairs of edges,
Terao \cite{terao} gives a randomized
$\widetilde O(v^{3/2}\sqrt b+\sqrt v\,b)$ algorithm for cardinality.

For general representations the opportunity to batch changes comes
from the shape of rectangular matrix products. Consider a correction
of rank at most $\lceil\sqrt r\rceil$ to an $r\times r$ table, given
by its two thin factors. We can form their product in
$O_{F,\eta}(r^{2+\eta})$ operations for any fixed $\eta>0$,
arbitrarily close in the exponent to the cost of rewriting the table.
See Uzna\'nski \cite{uznanski} for the rectangular extension of the
polynomial product method and Amanov, van den Berg and Zuiddam
\cite{abz} for the analysis over arbitrary fields. We prove the
formulas for the shapes we need in Appendix~\ref{full:arithmetic},
using the integral construction of~\cite{mm}. Section~\ref{ord:products}
implements them with elementary operations.

For $r>0$ independent rows, Matoya \cite[Theorem~1.1]{prior}
finds a minimum-weight parity basis or certifies infeasibility in
$O_\varepsilon(rn^{5/2+\varepsilon})$ arithmetic RAM instructions,
in our notation. Corollary~10.1 of that paper gives the same bound
for \eqref{eq:problem}. That bound is independent of the magnitudes
of the weights. It permits prices in a linearly ordered abelian group
with exact halving and a positive unit. A separate word RAM result
covers fixed finite fields and polynomially bounded integer weights
\cite{prior,ram}.

Here we use integer scaling and pay a factor logarithmic in the weight
bound. The dependence on $n$ becomes linear up to dimension logarithms,
and the cost includes the treatment of dependent rows.
For $r=\Theta(n)$ and polynomially bounded weights the two bounds
on full-row-rank inputs have exponents $7/2+\varepsilon$ and
$8/3+\varepsilon$, respectively, up to logarithms. We count unit-cost
arithmetic and comparisons throughout.

Weighted linear delta-matroid intersection provides a broader setting
for related algebraic methods \cite{kw,delta}. Our analysis exploits
the row dimension of the given rectangular representation.

\roomforproof{19}
\subsection{Result and computational model}\label{sec:result}

Let $L(x)=\lfloor\log_2(x+2)\rfloor$, so $L(0)=1$. Here $r$ counts
\emph{input rows} and $n$ counts \emph{columns}.

\begin{theorem}\label{thm:main}
Fix a field $F$ with exact arithmetic and decidable equality and a real
$\varepsilon>0$. There are a deterministic program $P$ and integers
$C>0$, $d\ge0$ such that the following holds for every input
$(X,w,\pi)$ and every integer $W\ge\max(\{0\}\cup\{|w_i|:i\in[p]\})$.
The program terminates with a unique output and operation count $(b,T)$.
The Boolean array $b$ represents a feasible maximizer of
\eqref{eq:problem} and is false beyond the $p$ input pairs.
For $r,n>0$,
\begin{equation}\label{eq:bound}
  T\ \le\ C n r^{5/3+\varepsilon} L(n+r)^d L(W).
\end{equation}
If $rn=0$ the program returns the empty set in at most $C$ operations.
All charges for reading computed table entries are valid in this execution.
\end{theorem}

For $rn>0$ the program computes the maximum absolute weight.
When $rn=0$ it reads no weights. $W$ is only an analysis parameter. Uniqueness concerns the execution of $P$ and allows
several different optimal sets. The quantifier over $P$ precedes the
input dimensions.

We charge one operation for a field addition, subtraction,
multiplication, division by a nonzero element or zero test, for an
elementary index operation, for scalar weight and dual arithmetic or
comparison, and for access to a single array cell. A guarded division
also pays for the guard. One is the base cost of a read.
For a computed entry we also reserve the work of producing
its value, as specified in Sections~\ref{sec:price}
and~\ref{op:reserve}. Reading an array reference leaves all
accesses to its contents chargeable. We use persistent arrays at this
level of abstraction. Sorting, comparing tuples of variable length,
rank tests, searches and matrix products require algorithms. No packed
vector comparison is used. Section~\ref{sec:formal} gives the precise
execution convention. We make no bit-complexity or word-size claim.

\subsection{What the dependence on the dimensions buys}\label{sec:dimensions}

For a dense square-scale input with $r=\Theta(n)$ and polynomially
bounded weights, \eqref{eq:bound} gives
$\widetilde O(n^{8/3+\varepsilon})$ arithmetic and comparison operations,
including the output. When $n$ is much larger than $r$, the organization
of the rectangular work matters even more. For instance, at
$r=\Theta(\sqrt n)$ the same substitution gives
$\widetilde O(n^{11/6+\varepsilon/2})$ for polynomial weights.
These exponents count dense matrix access as well as the optimization
steps. For general weights we keep the factor $L(W)$ visible.

For any fixed integer $a\ge1$, the range $r,n>0$,
$n\le(r+2)^a$ admits the bound
\[
                 O_{F,\varepsilon,a}
                 \bigl(nr^{5/3+\varepsilon}\log(W+2)\bigr)
\]
without suppressing any factors. Indeed, apply
Theorem~\ref{thm:main} at $\varepsilon/2$. For its fixed $d$,
$L(n+r)=O_a(\log(r+2))$ and $L(n+r)^d=O_{a,d,\varepsilon}
(r^{\varepsilon/2})$. For $d>0$ the second estimate follows by
using $\log y\le y-1$ at $y=(r+2)^{\varepsilon/(2d)}$
(Section~\ref{ar:spectrum}).
With no relation between the two dimensions we keep the factor
$L(n+r)^d$ of \eqref{eq:bound}.

A useful way to read the proof is to follow a single removed pair of
singletons. Section~\ref{sec:idea} first shows why we want it removed.
Section~\ref{sec:correct} gives the equality that permits removal.
Section~\ref{sec:ordinary} identifies a nonsingular minor witnessing
it. Section~\ref{sec:bands} explains how long the corresponding choice
of actual columns can be left open. Section~\ref{sec:formal} follows
the realized columns to the answer array.

\roomforproof{19}
\subsection{Why the cost of recovery needs a separate argument}\label{sec:paying}

The algorithm here is the one formalized in Lean. One change from
the earlier Japanese manuscript \cite{vfour} affects both the
search and its analysis. During a search we replace groups of
labels by a few coordinates visible at the root of a tree. An
answer at the root specifies which temporary unit columns,
called singletons, to remove. It may still leave choices of actual
labels inside the groups. To recover a basis, we must make all
these choices in a way that keeps one exchange matrix nonsingular.

Consider a local test with a pivot row $h$, two singleton rows
$x_1,x_2$, a column $u$ representing a choice in a branch and
a fixed pair of columns $y,z$. Give all positions price zero.
Represent the branch by a scalar $d$ at its private entry and
a coefficient $v_1$ in the rest of column $u$. Take
\[
 M=\begin{array}{c|rrr}
            &u&y&z\\ \hline
         h  &d&1&0\\
         x_1&-v_1&1&0\\
         x_2&0&0&1
 \end{array}
 \qquad\qquad \det M=d+v_1 .
\]
The direction $(d,v_1)=(0,1)$ gives determinant one. The empty
response $(1,0)$ also gives determinant one. Expansion on $u$ in
the latter case deletes $h,u$ and leaves the identity on the
two singleton rows and $y,z$. Thus the same two singletons can
be removed in either case, in every characteristic. The example
isolates what the nonsingularity test implies. It makes no
assumption about the order in which a search reaches the choices.

The earlier recovery argument asked each selected root branch
to supply at least one real label. Here a branch can return an
empty set. We charge for the root matrix before substitution and
for the labels actually returned inside the branches separately.
For the number of searches we use a comparison in the other
direction. A competing basis that changes few groups has a
representation close to the starting point of the auxiliary
search (Lemma~\ref{ord:owners}). If the search travels far but
removes few singletons, the advantage of any such competitor
is small by \eqref{band:competitive}. As long as the prices,
marks and inspected set remain fixed, this gives a halving
bound for small retries (Lemma~\ref{band:retry}).
Section~\ref{sec:response} explains why the recursive cost
estimate still works.
\clearpage
\pdfbookmark[0]{Contents}{proofcontents}
\markboth{Weighted linear matroid parity}{}
{\small\tableofcontents}
\clearpage
\section{How the algorithm works}\label{sec:idea}

\subsection{An exchange that a greedy rule misses}\label{sec:greedy}

Consider the three pairs in Figure~\ref{fig:example}. Greedy selection
takes $A$ and gets stuck at weight five. Fill the unused dimensions with
two temporary unit columns $e_3,e_4$, called \emph{singletons}. The basis
now has four columns. In its coordinates the exchange that removes $A$
and the two singletons and inserts $B,C$ has matrix
\[
  [\,e_1\ e_3\ e_2\ e_4\,]=
  \begin{pmatrix}
  1&0&0&0\\0&0&1&0\\0&1&0&0\\0&0&0&1
  \end{pmatrix}.
\]
Its determinant is $-1$, which is a unit even in characteristic two.
Thus one augmentation gains one pair and removes two singletons. Its
\emph{length} counts the three pairs that change status. Its
\emph{width} counts the four basis columns exchanged. These numbers
pay for different parts of the work.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 v/.style={draw=ink,fill=white,circle,inner sep=2pt,minimum size=6.7mm,font=\small},
 a/.style={draw=rust,line width=1.5pt},b/.style={draw=sea,line width=1.5pt},
 unchosen/.style={draw=black!37,densely dashed,line width=.8pt}]
\foreach \x in {0,7.5}{
 \begin{scope}[shift={(\x,0)}]
 \draw[unchosen] (0,0)--(1.55,0)--(3.1,0)--(4.65,0);
 \ifdim\x pt<1pt
  \draw[a] (1.55,0)--(3.1,0);
  \node[font=\sffamily\small,text=rust] at (2.325,-.75) {one pair, weight 5};
 \else
  \draw[b] (0,0)--(1.55,0) (3.1,0)--(4.65,0);
  \node[font=\sffamily\small,text=sea] at (2.325,-.75) {two pairs, weight 6};
 \fi
 \foreach \i/\j in {0/3,1/1,2/2,3/4}
   \node[v] at (1.55*\i,0) {$e_{\j}$};
 \foreach \i/\j/\k in {0/B/3,1/A/5,2/C/3}
   \node[font=\small] at (1.55*\i+.775,.56) {$\j\,(\k)$};
 \end{scope}
}
\draw[-{Stealth[length=3mm]},ink,thick] (5.35,0)--(6.8,0);
\end{tikzpicture}
\caption{The solid edges indicate the selected pairs. A vertex represents a
coordinate direction. Every incidence uses a separate column label.
The two disjoint outside edges give the unique optimum $(0,1,1)$.}
\label{fig:example}
\end{figure}

For arbitrary weights an optimal set may leave many dimensions unused.
We handle this by taking two copies and pairing corresponding completion
units across the copies. The costs in this example are $0,2,2$ for
$A,B,C$ in each copy and $5$ per connector. Choosing $A$ twice requires
two connectors and costs $10$. Choosing $B,C$ twice fills both copies
and costs $8$. The completed problem always admits a basis made of
pairs. Singletons introduced later can therefore be required to
disappear altogether. In general, if $U$ is the largest absolute
weight, write $f_i=U-w_i$ for the cost in either copy and $f_i=U$
for a connector.

\subsection{Why a digit starts with singletons}\label{sec:singles}

At the end of a digit we have a minimum-cost basis for slightly modified
costs and a proof that nothing cheaper exists. On doubling the costs and
appending the next bits, the old basis might have to be replaced in
full. Yet the old \emph{bound} is still useful. In the units of
Section~\ref{wt:stamp} the new entry cost of each pair of the two-copy matrix
lies between twice its old working cost and that value plus twelve. A basis has only $H=\min(r,n)$
pairs before the certificate is extended. Even when the numbers being
doubled are huge, the discrepancy is only $O(H)$.

Replace the basis by individually priced units, one per row of an
extended matrix. The price on a unit contributes
to a lower bound on the cost of removing it together with others.
A positive edge of a tree charges a penalty if the removed set has odd
cardinality on one side of its cut. At any time the current selected
pairs together with the surviving units form a basis. The lower bound
on the additional cost of removing a set $X$ of units is
\[
  \text{sum of their prices}\;+\;
  \text{sum of the lengths of the cuts odd on }X .
\]
An exchange costing exactly the first term is called a \emph{tie}.
Such an exchange crosses no positive cut oddly. With no units left, the
inequality against competing bases proves optimality. A compressed certificate passes this bound to the next digit.

For the example, the multiplier $H+1$ is five. A copy of $B$ or
$C$ has scaled cost $10$, and a connector has scaled cost $25$.
The seven passes read these numbers with leading zeros. The table
compares two possible completions at successive prefixes, in units
before multiplication by four and before the mark discounts.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Pass & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
\midrule
One copy of $B$ or $C$ & 0&0&0&1&2&5&10\\
One connector &0&0&1&3&6&12&25\\
$A$ twice, two connectors &0&0&2&6&12&24&50\\
$B,C$ in both copies &0&0&0&4&8&20&40\\
\bottomrule
\end{tabular}
\end{center}
At pass four two connector discounts would erase the difference.
At pass seven even four discounts cannot do so. The table compares
costs and makes no assumption about the marks chosen by the search.

\subsection{How to raise the bound when equality gives nothing}\label{sec:movement-idea}

The unknown part of the answer is now an exchange of pairs that
uses up some of the units. Imagine trying all ways of removing just
two units. A comparison of two bases by disjoint exchanges
(Lemma~\ref{wt:pieces}) will show that these two-unit tests suffice
even for a competitor removing every unit. For two units at different
vertices the entire path length between them enters the test.
Raising prices at a vertex by one and shortening every incident edge
by one keeps the contribution of an endpoint to this test unchanged.
It can only loosen a test whose path goes through the vertex. The
danger comes from two units \emph{at that same vertex}. Their prices
have risen by two and their path is empty.

Thus a local move can continue until an incident length is used up
or some pair of units there admits equality. If the vertex carries
$f$ units and has degree $d_v$, the certified lower bound on a full
completion rises by $f-d_v$ per unit moved. This explains why the
algorithm prefers a surplus of units over incident edges. A tree
with many places where the surplus is zero requires a different
argument. There we move many separated vertices by individual
amounts to force a reduction of the tree or of the live set.
Section~\ref{wt:moves} gives the precise rules.

\begin{example}[A price movement followed by a replacement]\label{ex:move}
Use just the four directions of Figure~\ref{fig:example}, now as a
small instance \emph{inside} a pass. The working costs of $A,B,C$
are $4,4,8$ respectively. Start with four units at a single vertex,
all prices zero, no cuts or marks. There is no nonempty tie. After
raising all prices by two, both $A$ and $B$ give a tie. They cannot
be taken together, and a completion with $B,C$ costs $12$, above
the current lower bound $8$.

Suppose the search takes $A$. The remaining units are $e_3,e_4$.
Neither can be removed by simply adding a pair. To remove both we
can replace $A$ by $B,C$, at additional cost $4+8-4=8$.
This is the only complete selection. The remaining prices sum to
$4$, so a further rise of two at this vertex is possible. Now
the replacement is a tie, witnessed by the nonsingular matrix at
the beginning of the section. Had the search taken $B$, adding $C$
would have given the same cost. In that case the last two units
would have been $e_2,e_4$, again at price four each. The two movements increase the bound by
$4\cdot2+2\cdot2=12$ in either case. For this example the increase
equals the area used to count movements in Section~\ref{sec:bands}.
\end{example}

Of course we cannot solve a weighted problem for each two-unit
test as part of a faster weighted algorithm. The exchange
\emph{dictionary} separates the tests at a common price from those
at hypothetical higher prices. Its current equality entries allow
an unweighted search. Its other entries still have their prices,
so a temporary run of the dictionary can locate the next equality
without minimizing over pair selections. The algebra behind this
separation occupies Appendix~\ref{full:dictionary}.

\subsection{Two kinds of work to share}\label{sec:sharing}

\paragraph{One shortest search, several exchanges.}
At fixed prices we ask an unweighted problem about equality. Suppose
that we discover two disjoint exchanges. Even if each has an identity
matrix as its minor, their joint matrix might be
$\left(\begin{smallmatrix}I&I\\ I&I\end{smallmatrix}\right)$.
After accepting the first block the remaining test is
$I-I I^{-1}I=0$ over every field. Example~\ref{uw:five} follows
the three tables in which this can happen. We freeze the search at the
first successful contact and keep the linear choices
allowed by equality. After every acceptance, the next test is made
relative to the \emph{whole} accepted minor. The same search can now
serve many answers. In the upper band the solver checks the distance
from the starting basis after each batch and can stop early.

\begin{example}[A path and a cancellation]\label{ex:cancel}
Keep the entry basis $A,e_3,e_4$ of Figure~\ref{fig:example},
and replace the two outside pairs by
\[
  B'=(e_1+e_2,e_3),\qquad C'=(e_1+\tau e_2,e_4)
                    \qquad(\tau\in F).
\]
Each pair projects to dimension one modulo $A$. Neither
can be added on its own. For the proposed replacement of $A$
the determinant, in the order $B',C'$, is
\[
  \det\begin{pmatrix}
    1&0&1&0\\ 1&0&\tau&0\\0&1&0&0\\0&0&0&1
  \end{pmatrix}=1-\tau .
\]
At $\tau=1$ there are two perfect matchings of nonzero entries.
They cancel, also in characteristic two. At $\tau=0$ there is a
unique one and the length-three move succeeds. The two smaller
tests that the algorithm actually makes in Section~\ref{uw:short}
are independence of $(e_3,e_4)$ on the singleton rows and
independence of $(1,1)^{\mathsf T},(1,\tau)^{\mathsf T}$ on
the two rows of $A$. Only the second can fail here.
\end{example}

\paragraph{Several weighted exchanges, one reconstruction.}
There is a second expense even when the unweighted search is quick. Figure~\ref{fig:periods} shows how it is shared.
A change at the top of a contracted tree can alter the choice inside
every branch it touches. Reconstructing the full basis after every
change is too expensive in the middle range of singleton counts.
We cut off deep subtrees that cannot open during a short interval
of price changes. Keep a linear description of what each can supply at
its boundary. When the interval ends, use the choices made outside to
recover mutually consistent interiors, all in one reconstruction.
Example~\ref{rs:twoleaves} shows why the choice in one subtree
can affect the test in another. To ensure that a deferred subtree
stays closed, we bound the \emph{duration} of an interval as well
as the \emph{size} of an exchange.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  lab/.style={font=\small\sffamily,text=ink,anchor=east},
  txt/.style={font=\small\sffamily,text=ink,align=center},
  fence/.style={densely dashed,thin,color=sea}]
 \foreach \x in {0,6.25,10.2}{\draw[fence] (\x,-.4)--(\x,2.7);}
 \node[lab] at (-.22,2.22) {interiors};
 \node[lab] at (-.22,1.21) {prices};
 \node[lab] at (-.22,.16) {exchanges};
 \foreach \x/\y in {0/6.25,6.25/10.2}{
  \fill[sea!12] (\x+.05,1.91) rectangle (\y-.05,2.56);
  \node[txt] at ({(\x+\y)/2},2.23) {choices deferred};
 }
 \foreach \x/\y/\t in {0/2.3/1,2.3/4.05/2,4.05/6.25/3,6.25/8.55/4,8.55/10.2/5}{
  \fill[ink!12] (\x+.05,.92) rectangle (\y-.05,1.53);
  \node[txt] at ({(\x+\y)/2},1.22) {stage \t};
 }
 \foreach \x in {.45,1.1,1.75,2.76,3.33,4.42,5.02,5.62,6.69,7.34,8,9,9.67}{
  \fill[rust] (\x,.16) circle (.09);
 }
 \foreach \x in {6.25,10.2}{
   \draw[sea,-{Stealth[length=2mm]}] (\x,3.04)--(\x,2.62);
   \node[font=\footnotesize\sffamily,text=sea] at (\x,3.27) {restore};
 }
\end{tikzpicture}
\caption{Two periods in the middle range, drawn schematically. Several
equality calls (dots) can occur at one price. Each middle search
takes a single move at a time. Several stages share one restoration. A period can also end partway through
a price movement.}
\label{fig:periods}
\end{figure}

\paragraph{When to restore.}
Only labels visible from the outside are needed to test
whether the current membership differs substantially from a saved
mask of marks. The test can be performed while the interiors are
still deferred. If it succeeds, restore all interiors and then align
the marks on the inspected labels with the actual membership. A
mark gives a small discount. The resulting costs favour the present
solution over its competitors. They can destroy ties, so the
dictionary must be repaired before continuing.
At the last digit a gap of $H+1$ between distinct scaled integer costs
dominates any difference in the number of marks on the $H$ pairs of a completed two-copy basis.

\subsection{The order of the decisions}\label{sec:control}

There are two kinds of interruption. A search can stop after changing
many ordinary pair labels. A period can end because the deferred
subtrees must be restored. These events can occur separately. In
particular the program can return to the same numerical prices with a
new basis, or to the same basis with a partly completed price movement.

Let $m$ be the number of rows in the current digit trial. Choose the
integer $u$ of Section~\ref{sec:bands}, with $u^{12}=\Theta(m)$.
Put $T_0=u^5$, $B=u^8$, $D=u^2$. Let $t$ count the surviving
singletons. The \emph{dictionary} stores the exchange matrix, its
contracted parts and the prices used to test equality. To \emph{realize}
a basis is to recover actual pair labels. A call with a distance
cutoff can pass the cutoff in its final exchange.

\begin{center}
\begin{minipage}{.97\linewidth}
\ruleline
\linehead{Algorithm 1 \quad The outer program}
\small
\begin{tabbing}
\hspace{1.1em}\=\hspace{1.3em}\=\hspace{1.3em}\=\hspace{1.3em}\=\kill
\textbf{if} $rn=0$ \textbf{return} the all-false array.\\
Arrange columns in pair order, compress rows and construct the two copies.\\
Initialize the certificate with connectors at zero cost.\\
\textbf{for each} padded digit of $(H+1)f$, most significant first \textbf{do}\\
\>Extend the certificate, clear marks and insert all singleton units.\\
\>Take a maximum removal tie and simplify the numerical tree.\\
\>\textbf{while} $t>0$ \textbf{do}\\
\>\>Choose the positions by the four rules of Section~\ref{wt:moves}.\\
\>\>\textbf{if} rule 3 applies \textbf{then}\\
\>\>\>Advance to the individual limits and take one maximum removal tie.\\
\>\>\>Simplify the tree, preserving marks.\\
\>\>\textbf{else if} $t>B$ or $t<T_0$ \textbf{then}\\
\>\>\>Fix the band, finish the common movement and prepare the dictionary.\\
\>\>\>Run the fixed-price loop below and simplify the tree.\\
\>\>\textbf{else}\\
\>\>\>Run the middle procedure until the next special rule or lower band.\\
\>Extract the attained bound and compress the certificate.\\
\textbf{return} the first copy's selection on the original pair labels.
\end{tabbing}
\vspace{-.7em}
\ruleline
\end{minipage}
\end{center}

The apparent while loops describe the active iterations. The
implementation uses bounded iteration, with a flag for completed
work. Sections~\ref{ct:count} and~\ref{ct:cost} justify the limits and
include the remaining tests in the budget. The order of tests matters.
A special step takes precedence over all three size ranges.

\paragraph{Fixed prices in the upper and lower bands.}
In the upper band, count how many row axes belong to each part.
Inspect the trial pair labels whose part has at most $u^4$ such
rows. In the lower band use the empty inspection set.
Write $E$ for the inspection set, $J$ for the realized selection
and $Z$ for the marks. Keep the band chosen on entry.
Recompute $E$ after a repair and keep it across exchanges at
unchanged prices (Section~\ref{ct:route}).
\begin{enumerate}
\item If $|(J\mathbin{\triangle}Z)\cap E|\ge B$, set
$Z\leftarrow(Z\setminus E)\cup(J\cap E)$, repair prices and
restart the test with the updated records.
\item If there are no singletons, finish. Otherwise build the
ordinary instance of Section~\ref{ord:gadget}. Use the upper bounded
solver or the lower full solver according to the saved band.
\item If the returned number of singletons has not decreased, finish.
Otherwise commit the realized answer, update the dictionary and go
back to the first test at these prices.
\end{enumerate}
Thus a positive gain can be followed by a final check even when the
answer was already maximum. In particular observation is tested
before the zero-residue exit.

\paragraph{When the maximum is required.}
The first search of the digit is unrestricted. Rule 3 also requires
a maximum, but can try a bounded call first. Here the actual count
$t$ selects the first procedure. For $t<T_0$ the solver recomputes
coordinates for every shortest search and goes to completion.
For $T_0\le t\le B$ it takes single moves, and for $t>B$ it batches
them. The last two procedures test a distance cutoff of $32B$.
On reaching the cutoff, rule 3 discards that answer and starts a
new run at the original designated basis
(Section~\ref{rs:interface}). Only one final choice changes the
weighted basis. This explains why the work spent on a discarded
run contributes no removal to the count for a digit.

\paragraph{A period in the middle band.}
Start with a request to move the numerical prices. At each period
boundary determine the potentially hidden parts and read the visible
mask. If the mismatch reaches $B$ on this mask, update the marks
and repair immediately. A suspended movement is reconsidered from
the current numerical tree. An outstanding equality search still
requires no movement. Otherwise keep the exposed data and start the
period clock at zero.

Advance the pending request within the clock allowance, charging two
ticks per unit of numerical motion. A last unit that starts before
$D$ can end at $D+1$ if $D$ is odd. Run the middle ordinary search
at the stopping point. Even a timeout strictly before the endpoint
pays for this call. In that case it finds no gain, and the program
saves the progress and restores. Otherwise use the same result
for the exchange, the distance $\rho$ and all the following tests.
Let $t'$ be the returned count and $t$ the count just before
the call. On a decrease, recover the support and read the new
membership $J'$ on visible labels before changing the dictionary.
Otherwise use the old membership. The three bits are
\begin{align*}
  \mathit{gain}&=[t'<t],\\
  \mathit{observe}&=\mathit{gain}\ \land\
                 [|(J'\mathbin{\triangle}Z)\cap E|\ge B],\\
  \mathit{retry}&=\mathit{gain}\ \land\ [\rho\ge\kappa B]\ \land\ [t'>0].
\end{align*}
The program uses $\kappa=32$. The routing parameter
remains $B$ on a pending retry even if $t'<T_0$.
Realize the change in
the exposed representation only on a gain. A retry requests another
search at width zero. Otherwise simplify the tree and prepare the
next movement if the middle procedure still applies. Observation
ends the period, with restoration preceding repair. If both bits
are set, the retry is retained across the boundary. Even when the
clock has reached $D$, a zero-width retry need not wait for a new
period. Another positive unit of movement requires a clock value
strictly below $D$. The precise test is \eqref{ct:keep}.

\begin{example}[Why two tests are needed]\label{ex:retry}
Suppose $t'<t$, $t'>0$ and $\rho\ge\kappa B$. The retry bit is set.
If the before and after masks both agree closely with the marks, one
can repeat the search without charging any change of marks. Why can
this happen only a few times? Compare the current state with the
best remaining removal whose mismatch is below $B$. A gain of fewer than $B$ singleton removals
with an unchanged inspection set leaves at most half the previous maximum
among those competitors (Lemma~\ref{band:retry}). If instead the
returned mismatch reaches $B$, the program restores and repairs.
Now the changed marks pay for the boundary. This alternative is why
we need no lower bound on the number of real labels changed by a
single root choice.
\end{example}

\subsection{Where the exponent comes from}\label{sec:exponent}

Let $m$ count rows in one extended trial and let $N$ bound its width.
Here $m=O(\min(r,n))$ and $N=O(n)$. Table~\ref{tab:design} summarizes the balance. We ignore rounding,
dimension logarithms and a common factor $m^\delta$ for matrix arithmetic.
A full update costs about $Nm^{5/4}$. Doing this as often as $m^{1/2}$
times would give $Nm^{7/4}$. To reach $5/3$ we need to save $m^{1/12}$.
There are two ways to do so. On frequent calls we reduce the cost by
that factor. For work that still takes the full time we reduce its
frequency by that factor.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Work charged & Cost per unit & Units per digit & Product\\
\midrule
Upper search or repair & $Nm^{4/3}$ & $m^{1/3}$ & $Nm^{5/3}$\\
Middle search overhead & $Nm^{7/6}$ & $m^{1/2}$ & $Nm^{5/3}$\\
Restore all deferred interiors & $Nm^{5/4}$ & $m^{5/12}$ & $Nm^{5/3}$\\
Lower search and update & $Nm^{5/4}$ & $m^{5/12}$ & $Nm^{5/3}$\\
\bottomrule
\end{tabular}
\caption{Leading terms, with logarithms and matrix slack omitted.
An extra $Nm$ per pair gained in the middle is affordable because at
most $m^{2/3}$ singletons remain there. The counts are amortized.}
\label{tab:design}
\end{table}

The thresholds can now be read backwards. Let $t$ be the number of
surviving singletons. Price movement of common width $\Delta$ is
charged by its area $t\Delta$. The total area is nearly linear in
$m$. Thus above $m^{2/3}$ only about $m^{1/3}$ common movements fit.
Below $m^{5/12}$ even a full update per removal is affordable.
Between these thresholds we allow about $m^{1/6}$ units of price
time per period. A full period then uses area at least of order
$m^{5/12+1/6}=m^{7/12}$, allowing about $m^{5/12}$ full periods.
Short periods, stages with no removal and interrupted searches need
separate arguments. These are the main purposes of
Section~\ref{sec:bands}.
\subsection{Following one digit through the proof}\label{sec:map}

Between searches two tree structures persist. Within a search
there is also a temporary parent forest, described in
Appendix~\ref{full:dictionary}. We distinguish three kinds of labels.
Confusing them would lead to incorrect tests or to paying for too
many updates. Here is how to follow one pass from its input to the
next pass. The sections and appendices cited below contain the
arguments for the individual steps.

\paragraph{From weights to a starting basis.}
Lemma~\ref{wt:lift} gives a fixed matrix on two copies. A pass
works with a larger matrix, which also carries private pairs.
Equation~\eqref{wt:extension} relates their complete bases.
The previous certificate becomes an initial basis of singletons.
Its prices already give a lower bound for the next digit because
of \eqref{wt:gap}. The inequality \eqref{wt:lower} must hold for
every possible remaining subset of singletons. Lemma~\ref{wt:pieces}
reduces this family of inequalities to \eqref{wt:two} and minimality
with the same singleton set.

\paragraph{From a numerical move to a search.}
The first tree records cuts of the singleton set. Its distances
limit simultaneous price increases. The second tree, inside the
exchange dictionary, groups axes of a matrix. Its branches specify
which coefficients can contribute at equality. A numerical edge
reaching length zero and a branch of the dictionary opening are
different events. Sections~\ref{wt:moves} and~\ref{band:width}
choose the movement on the first tree and use the second to find its
width. The transition from arbitrary feasible prices to new feasible
prices is proved in Appendix~\ref{full:dictionary}. The tables,
event times and saved branches used in that transition are computed
in Appendices~\ref{full:windows}, \ref{full:clock}
and~\ref{full:archive}.

\paragraph{From a search back to original pairs.}
Start with the physical axes of the dictionary. At fixed prices use
the selector construction of Section~\ref{ord:gadget} to obtain new
pair labels for an unweighted problem. Appendix~\ref{full:unweighted}
performs the search on those labels. Decode the selected minor on
physical axes and recover the identifiers to change in the weighted
solution by Appendix~\ref{full:recovery}. The gain is determined
already at the selector step by Lemma~\ref{ord:remove}. The number
of returned identifiers can only be read after recovery. Theorem~\ref{rs:pivot}
justifies the exchange on the dictionary. If internal choices are
still deferred, Theorem~\ref{rs:return} realizes them at the end of
the period, preserving the membership decisions that the controller
has inspected.

\paragraph{From the last search to the next digit.}
With no singletons left, \eqref{wt:lower} proves optimality for the
current marked costs. Appendix~\ref{full:terminal} converts the
remaining dictionary into a new certificate. Lemmas~\ref{wt:sweep}
and~\ref{wt:compression} reduce its size independently of the
number of earlier passes. Section~\ref{wt:round} uses the last
digit's precision to remove all effect of the marks on the desired
optimum.

\paragraph{Where the time proof joins the correctness proof.}
The search bounds in Proposition~\ref{ord:calls} and the update
bounds in Theorem~\ref{rs:rebuild} are local to one answer.
The integer formulas for matrix products and the algorithms for
nested pivot queries are proved in Appendices~\ref{full:arithmetic} and~\ref{full:nested}.
The controller in Appendix~\ref{full:control} combines the actual
answers with their costs. The three counts in Section~\ref{band:total}
and the loop bounds in Proposition~\ref{ct:fuel} apply to prefixes,
so the summation does not require a prior assumption of termination.
The execution rules of Appendix~\ref{full:execution} allow the final
composition in Section~\ref{sec:combine}. Section~\ref{sec:artifact}
is a separate guide to the formal proof.

\subsection{Notation across the different problems}\label{sec:notation}

Here and below an ordered list of indices used for a submatrix
fixes its row or column order. For a set we use the ambient order
unless a permutation is specified. A colon in a subscript or
submatrix selects the entire range. The symbol $\triangle$ denotes
symmetric difference. We identify a set with its membership array
only when specifying its contents. Computing its size, difference
or enumeration requires the operations described in the proof.
A set of pairs always refers to labels, so two equal column vectors
at different positions are still different input elements.

\begin{description}
\item[Input.] $r,n=2p,w,W$ are the row count, column count, weights
and an external bound. Put $H=\min(r,n)$ and $U=\max_i|w_i|$
with empty maximum zero. Mathematical label sets $[a]$ start at one.
Physical arrays often use addresses $0,\ldots,a-1$. The order
bijection sends $j$ to $j-1$, with the corresponding translation of
the two legs specified by $\pi$.
\item[Digit.] $A$ has $2H$ rows. The current extension $D$ has $m$
rows and $p_*$ pairs. Its basis has a pair set $B$ and a residual
singleton set $I$ with $2|B|+|I|=m$. Write $t=|I|$.
The working cost $g$ depends on the mark set $Z$.
The prices $\lambda$, cut lengths $q_e$ and their sum $Q$
determine the lower bound $P$ in \eqref{wt:potential}.
\item[One search.] The current pair set is also written $J$.
The number removed is $d=t-t'$ and the ordinary profit is $d/2$,
also denoted by $g$ in cost estimates. The search distance $\rho$
counts changed ordinary pairs. The mask $E$ specifies which
weighted labels are watched. The root square side $\ell$ and
returned identifier count $k$ pay different terms in
\eqref{rc:uppercost}.
\item[Time scales.] In Section~\ref{sec:bands}, $M=u^{12}$ and $N$
are padded dimension bounds. Here $h=u^4$, $D=u^2$, $T_0=u^5$
and $B=u^8$ are thresholds. In particular $D$ and $B$ here are
integers. A numerical unit is two ticks of the dictionary.
A stage can cross a period boundary and a period can contain many
stages. The area $\mathcal A$ counts only the widths actually
travelled, weighted by $t$.
\end{description}

\paragraph{Which labels belong to which matrix?}
A complete basis in Section~\ref{wt:copies} consists only of
pairs. A completed basis during a search may also contain
singletons. To interpret a statement about pairs, first identify the
matrix that supplies the two columns.
\begin{enumerate}
\item At a digit boundary the ordinary labels are the two copies
and the connectors of $A$. Each private label introduced in $D$
is mandatory in a complete basis of $D$. Inside the digit,
both sorts of labels are real pairs of the weighted dictionary.
\item A physical axis in the dictionary is one coordinate of
an exchange matrix. A support specifies the axes used in a
minor. Two exposed axes of a virtual leaf can summarize a choice
among many real pairs. A change of pivot can also change the
address of the top part containing a label. We call that part
its owner and write $o(j)$ for its current identifier.
\item In Appendix~\ref{full:unweighted} the real pairs are the
input pairs of the particular unweighted call. When the call
comes from Section~\ref{ord:gadget}, these include the pairs
made of selector columns. Its search can introduce further
auxiliary pairs. Only the input pairs of that call enter the
distance $\rho$. A physical support and the weighted labels
are read out in two further steps. The singleton names survive
these translations, which is why the gain can be measured first.
Section~\ref{sec:translate} traces the same exchange in all three sets of labels.
\end{enumerate}

Inside a subroutine we use local dimensions, for example $m,n$
for numbers of physical rows and axes. The translations at its
interface are in Sections~\ref{rs:interface} and~\ref{ct:cost}.
All operations on the input matrix and its exchange tables use $F$.
Signs in exterior expressions are interpreted in $F$.
Sides, prices, lengths and their comparisons remain integer data
even when $F$ has positive characteristic.

\subsection{A proof order for the subroutines}\label{sec:prooforder}

The presentation follows a call from the outside. To check the
proof from the inside, keep two distinctions in mind. Access to
a matrix and production of its entries have separate costs.
Bounds on finite prefixes must hold before termination is known.

\paragraph{Arithmetic and a single ordinary call.}
Appendix~\ref{full:execution} defines the charges. The estimates in
Appendix~\ref{full:arithmetic} start with integer identities and
end with scalar operations. They apply both to the coordinate
changes in Section~\ref{ord:products} and to the nested systems of
Appendix~\ref{full:nested}. Lemma~\ref{wt:pieces} compares two completed bases
without using weights or search. Its consequence, Lemma~\ref{ord:compare}, bounds the length
of an augmentation in terms of an arbitrary competitor. The search
in Appendix~\ref{full:unweighted} constructs a shortest one and the
data for continuing at that length. Thus Lemma~\ref{ord:local}
is the specification proved there. The scheduling in
Section~\ref{ord:cost} uses that specification to prove
Proposition~\ref{ord:calls}. None of these steps requires the ordinary
input matrix to come from a weighted instance.

\paragraph{A stationary dictionary.}
Read the lower bound and tie argument of
Sections~\ref{wt:invariant} and~\ref{wt:ties} as statements about
sets of labels. For a given dictionary satisfying
Definition~\ref{dc:static}, Lemma~\ref{dc:ports} allows the use of
equality entries. Section~\ref{ord:gadget} and
Appendix~\ref{full:recovery} convert a search on such entries into
a support. The latter first works with given access to lists of
responses. The actual positions and their reading costs are given
in Section~\ref{rs:pages}. Theorem~\ref{rs:pivot} justifies the basis change for any
admissible support before we compute the new pivots.
Lemma~\ref{rs:compress} and Theorem~\ref{rs:rebuild} then bound the
representation of the answer and the work to write it. The competitor
of Section~\ref{sec:response} is used only in an inequality. The recovery procedure receives no information from it.

\paragraph{A moving dictionary.}
Check first the algebra of a single jump and then the induction
of Theorem~\ref{dc:motion}. At this point the contacts can be tested
one at a time. Proposition~\ref{dc:count} limits the changes along
the resulting trajectory. Efficient execution has to reproduce
these jumps. For this purpose Appendix~\ref{full:windows} evaluates
the requested numerical cells, and Appendix~\ref{full:clock} finds
the next event from current data. The entry index of
Section~\ref{arx:old} can be used while these events are being
generated. Proposition~\ref{arx:install} builds the outgoing index
from the events already issued. The costs combine in
Sections~\ref{dc:long} and~\ref{dc:times}. This provides the
movement procedure also for the repairs of Theorem~\ref{rs:repair}.
The event algorithm does not call the digit controller to decide
which event to process.

\paragraph{Deferred choices.}
At entry to a period fix the hidden parts and the data they
expose, as in Section~\ref{rs:defer}. The assertion about a leaf
in Lemma~\ref{rs:leaf} depends on those entry data. Induct on the
calls within the period. A test of the exposed dictionary has
the interpretation of Proposition~\ref{rs:realtie}. A successful
answer gives the next exposed dictionary by the stationary
exchange argument with the virtual leaves still present.
The proof that the represented test is correct uses existence of
choices inside the leaves. Only at a boundary does
Theorem~\ref{rs:return} have to produce them, using the entry data
and the changes accumulated so far. This order matters also at an
observation, where the algorithm must restore before repairing the
actual marked costs.

\paragraph{One digit and all digits.}
The procedures now act on the data in Appendix~\ref{full:control}.
Apply the inequalities of Section~\ref{sec:bands} on the prefix
already executed. Lemma~\ref{ct:arrival} identifies the point
actually reached and the bounds of Proposition~\ref{ct:fuel}
exclude a still active prefix at the loop limits. Only then is a
complete terminal basis used. The readout in Appendix~\ref{full:terminal}
applies to an arbitrary such terminal dictionary. The two properties
passed to the next digit are proved in Sections~\ref{wt:exit}
and~\ref{wt:pack}. The induction in Section~\ref{sec:combine}
starts from the explicit connector basis, so no terminal
certificate is needed as an input.

\roomforproof{30}
\subsection{One exchange in three sets of labels}\label{sec:translate}

We can now trace the second exchange of Example~\ref{ex:move}
through the interfaces just described. We do this at fixed prices,
using a dictionary with no contractions. It illustrates why even
a very short weighted exchange can require a longer ordinary search.

\paragraph{The weighted decision.}
Write $x,y$ for the basis rows of $A$ and $s_1,s_2$ for the two
remaining singletons. Their directions are $e_1,e_2,e_3,e_4$ in
this order. The singleton prices are now four each. Replacing $A$
by $B,C$ costs $4+8-4=8$, exactly the sum of these prices.

\paragraph{The physical test.}
In the four rows $x,y,s_1,s_2$ the entering columns are
the units at $x,s_1,y,s_2$. For an explicit equality table give
the rows fees $(0,-8,-8,-8)$ and the columns $(0,8,8,8)$,
respectively. The fees of the two rows of $A$ sum to $-8$.
The column sums for $B,C$ are $8,16$. These are the signed
doubled costs in Section~\ref{dc:physical}. Each nonzero entry
joins fees summing to zero. The physical square has side four.

\paragraph{The ordinary search.}
Use the construction of Section~\ref{ord:gadget}, taking $y$ as the
pivot of the one group. Add private rows $x^*,y^*$ and selector
rows $a_0,a_1$. Below, a pair of row names denotes a pair of
unit columns on the named rows. The designated pairs are
\[
     Q_x=(x,x^*),\qquad Q_y=(y,y^*),\qquad Q_*=(a_0,a_1).
\]
The other pairs are
\[
     B^\circ=(x,s_1),\quad P_x=(x^*,a_0),\quad
     P_y=(y^*,a_1),\quad C^\circ=(y,s_2).
\]
We have $r_o=8$ and $p_o=7$. To consume both singletons we
must cover all eight rows exactly once. Starting at $s_1$
forces $B^\circ$, excludes $Q_x$ and forces $P_x$. Proceeding
along Figure~\ref{fig:translate} forces the entire replacement.
The four inserted pairs are independent, so this move is the
unique one and is shortest.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.8cm,y=1cm,
  axisnode/.style={circle,draw=ink,fill=white,inner sep=1pt,minimum size=8.4mm,font=\small},
  old/.style={draw=rust,densely dashed,line width=1pt},
  add/.style={draw=sea,line width=1.6pt}]
 \foreach \i/\lab in {0/B^\circ,2/P_x,4/P_y,6/C^\circ}{
    \draw[add] (\i,0)--++(1,0);
    \node[text=sea] at (\i+.5,.52) {$\lab$};
 }
 \foreach \i/\lab in {1/Q_x,3/Q_*,5/Q_y}{
    \draw[old] (\i,0)--++(1,0);
    \node[text=rust] at (\i+.5,-.52) {$\lab$};
 }
 \foreach \i/\lab in {0/s_1,1/x,2/x^*,3/a_0,4/a_1,5/y^*,6/y,7/s_2}{
    \node[axisnode] at (\i,0) {$\lab$};
 }
\end{tikzpicture}
\caption{The eight ordinary rows. The three dashed edges are removed
and the four solid edges are inserted. The ends of the path are
the singleton rows in both problems.}
\label{fig:translate}
\end{figure}

Thus the gain is one and the measured distance is
$\rho=3+4=7$. Expansion at the four private and selector
rows recovers the physical square. Decoding changes exactly
three weighted labels. In particular the gain and the names of
the removed singletons pass unchanged through the construction,
whereas the search distance must be measured on the auxiliary
pairs. These statements concern this input to the fixed-price
procedure. They do not prescribe the choice between $A$ and $B$
at the earlier tie.
\clearpage
\section{Why the scaled algorithm returns an optimum}\label{sec:correct}

A pass starts with a basis attaining a numerical lower bound. It
ends with a new basis and a new lower bound for the costs actually
used in that pass, including the perturbations introduced during
search. Its output must be usable as the input of the same procedure
again. This requires preserving the entire family of complete bases
through a change in the number of rows. It also requires a uniform
bound on the size of the stored certificate. We prove both properties, specifying the numerical
conditions at the boundary first. The construction of the dictionary
will use these conditions on entry. Only the projection at the
end of the pass will need the completed dictionary.

\subsection{Two copies and a common completion}\label{wt:copies}

Let $X$ have $r$ rows and $n=2p$ columns over the input field.
Index the two columns of pair $i$ by $(i,0),(i,1)$ in the order
specified by the pairing. Write $w_i\in\mathbb Z$ for its weight,
$U=\max(\{0\}\cup\{|w_i|:1\le i\le p\})\le W$, and
$H=\min(r,n)$. For any vector of costs or weights $g$ write
$g(S)=\sum_{i\in S}g_i$. Let $M$ be the maximum weight of a set
of pairs whose union is independent. The empty set is feasible.

When $H=0$ the program returns the all-false mask. This is optimal since there are either no
pairs or no independent columns. Suppose $H>0$. Scan the weights
for $U$. The bound $W$ is used only in the
analysis. Keep all $p$ pairs, including dependent ones. For $r\le n$
set $X'=X$. Otherwise apply elimination to $X^{\mathsf T}$ as in
Appendix~\ref{app:elim}, taking all $r$ columns as eligible.
At each of the $n$ output positions copy the row of the original $X$
named by the pivot column, or its first row if the pivot is missing.
The resulting $X'$ has $H$ rows, possibly with repetitions.

The returned pivot columns span the output of elimination. Indeed
they are the unit columns at all active rows and every other row is
zero. Preservation of the right kernel takes each expression of an
output column in these units back to the same relation on the
columns of $X^{\mathsf T}$. Thus each old row is a linear
combination of the copied rows. Conversely every copied row is an
old row. Thus $X$ and $X'$ have the same right kernel. Extending
a coefficient vector by zeros proves the same assertion for each
set of column labels, even when columns coincide.

In the direct sum of two copies of the $H$-dimensional space, put a
copy of each pair of $X'$ in each summand, and add the $H$ pairs
$((e_j,0),(0,e_j))$, called connectors. Denote the resulting matrix
by $A$. There are $n+H$ pairs. Give either copy of $i$ cost
$f_i=U-w_i$, and each connector cost $U$. All costs lie in $[0,2U]$.
A \emph{complete basis} consists entirely of pairs and spans the
ambient space independently. The connectors alone form one.

The same connectors occur in \cite[Corollary~10.1]{prior}, where
only the first copy contributes $-w_i$ and all other costs are zero.
Charging both copies symmetrically and shifting every cost by $U$
gives nonnegative integer costs for scaling and lets either copy supply the answer.

\begin{lemma}[Two-copy reduction]\label{wt:lift}
The minimum cost of a complete basis of $A$ is $HU-2M$.
Either copy of any minimizer yields an optimal original selection.
\end{lemma}
\begin{proof}
Write $(L,R,S)$ for the two selections and the connector indices.
Independence implies that both $L$ and $R$ are feasible. There are
exactly $H$ pairs in the basis, so its cost is
\[
       HU-w(L)-w(R)\ \ge\ HU-2M .
\]
Complete an optimal selection to a basis of the first summand by
successively adding unit vectors outside its span. This is possible
until the span is the whole space, since the units span. Use the same
selection and the same completion in the second summand. The two
lists of units now occur in connector pairs. This attains equality,
which forces $w(L)=w(R)=M$ for every minimizer.
\end{proof}

\subsection{What crosses a digit boundary}\label{wt:stamp}

Write $L(x)=\lfloor\log_2(x+2)\rfloor$ and $d=L(H)+L(U)+3$.
An array holds $(H+1)f_i$ in left, right and
connector order. Form a table $T_0,T_1,\ldots,T_d$ with this array
as $T_0$ and $T_{k+1}(i)=\lfloor T_k(i)/2\rfloor$, using one
scalar pass per row.
Induction gives $T_j(i)=\lfloor(H+1)f_i/2^j\rfloor$.
Since $x+2<2^{L(x)+1}$, we have $2U(H+1)<2^d$ and $T_d=0$. Pass $j$ uses $T_{d-j}$ for
$j=1,\ldots,d$, including when $U=0$. This reversed traversal
realizes the prefixes in increasing order of precision. Counting
the binary lengths by successive halvings and building the table
takes $O((n+H+1)(d+1))$ scalar operations, including reads and
writes. The powers of two in the proof only describe the entries.
For consecutive prefixes $c^{\rm old},c$ distinguish the nominal
cost $C_i$ from the working cost $g_i$,
\[
  c_i=2c_i^{\rm old}+\epsilon_i,\qquad
  C_i=4c_i,\qquad g_i=C_i-4z_i,\qquad
  \epsilon_i,z_i\in\{0,1\}.
\]
The marks $z$ are cleared at entry. The old pass can have ended
with arbitrary marks. The exact relation is
\begin{equation}\label{wt:gap}
  C_i-2g_i^{\rm old}=4\epsilon_i+8z_i^{\rm old}\in[0,12].
\end{equation}
This is the reason the pass can start with the certificate for
$2g^{\rm old}$ even when the preceding selection failed to minimize
its nominal cost.

\paragraph{The data carried between passes.}
The state consists of a basis mask, a mark
mask and a packed table. For the first two masks only the $n+H$
ordinary labels of $A$ are read. The table contains a private count
$h$, an extended matrix $D$ with $m=2H+2h$ rows and $n+H+h$
pairs, and arrays of row prices, cut indicators and lengths. Two
conditions are proved together. First, we have a certificate for
the selected complete basis $B_0$ of $A$ at $g^{\rm old}$, with
$h\le5H$. Second, the stored arrays have the specified layout,
including exactly the positive cut slots, and can be used to
initialize the next dictionary.

The required equivalence is
\begin{equation}\label{wt:extension}
 J\cup Z\text{ is a complete basis of }D
 \quad\Longleftrightarrow\quad
 \begin{cases}
 J\text{ is a complete basis of }A,\\
 Z\text{ contains all private pairs},
 \end{cases}
\end{equation}
where $J$ ranges over ordinary labels and $Z$ over private labels.
Ordinary labels include the connectors. The required layout is
\[
       D=\begin{pmatrix}\widehat A&K_0&0\\0&0&I_h\end{pmatrix},
\]
where the last two column groups are displayed separately for
clarity. In storage each column of $K_0$ is paired with the
corresponding last-block unit. Those units force all private pairs
into a complete basis. Call the first column of such a pair a
\emph{required column}, and the row of its unit the corresponding
\emph{private row}. Thus $K_0$ has $2H+h$ rows and $h$ columns.
The remaining assertion in
\eqref{wt:extension}, concerning the ordinary labels, is proved by
a determinant test at readout and a linear projection at compression.

Let $\lambda_i$ denote row prices. A cut slot $e$ stores one side
$S_e$ and an integral length $q_e\ge0$. Write
$Q=\sum_e q_e$ and $d(i,j)=\sum_{e\text{ separating }i,j}q_e$.
The stored sides $S_e$ form a laminar family, meaning any two are
disjoint or one contains the other. We keep this property for all
slots even during intermediate operations allowing zero lengths.
Each side of a positive cut has an odd number of rows.
Put $u_a=2g_a^{\rm old}$ on ordinary pairs and $u_a=0$
on private pairs. The two numerical requirements are
\begin{align}
  u_a &\ \ge\ \lambda_i+\lambda_j+d(i,j)
     &&\text{for each nonzero minor of pair $a$ on rows $i,j$},
     \label{wt:minor}\\
  \lambda([m])+Q &\ =\ 2g^{\rm old}(B_0).
     \label{wt:attained}
\end{align}
Using the first inequality and oddness we derive the
lower bound in \eqref{wt:attained} below, by starting the comparison
at the unit basis. With this bound, equality certifies that $B_0$
minimizes $g^{\rm old}$.
The packed form has no zero slots or duplicate bipartitions. It
satisfies $\lambda_i+\lambda_j+d(i,j)\equiv0\pmod2$ for all rows.
We also require $(K_0)_{ij}\ne0$ to imply
$\lambda_i+\lambda_{2H+h+j}\ne0$. Indeed, by \eqref{wt:minor}
applied to the minor using the unit of the private row, this sum
is at most zero. The additional requirement makes it strictly
negative. For the empty prefix select the connectors,
set $D=A$, $h=0$, all marks and prices zero, with no cut slots.
Then both numerical conditions hold with zero on both sides,
and the requirements involving private pairs are vacuous.

\subsection{A comparison of two bases}\label{wt:partition}

During a pass allow individual unit columns, called singletons, in
addition to the pairs of $D$. Write $(B,I)$ for a basis formed by
the pairs $B$ and the units indexed by $I\subseteq[m]$. The next
lemma explains why comparisons involving arbitrarily many singletons
can be reduced to comparisons involving two. The determinant argument
is important over small fields.

\begin{lemma}[Exchange partition]\label{wt:pieces}
For any two such bases, their symmetric difference can be partitioned
into pieces respecting the pairs. Exchanging any one piece in the
first basis gives a basis. Each piece contains zero or two singleton
labels, counting both sides of the exchange.
\end{lemma}
\begin{proof}
Use both complete lists of basis axes, distinguishing their two
occurrences even for common labels. Express the second basis in
coordinates of the first, giving a nonsingular square matrix $N$.
For each permutation in its determinant draw matching edges between
the two lists, and also the edges of all prescribed pairs within
each list. Record the set of Boolean cuts constant across each edge.
These sets are used only in the proof.

Group the signed determinant terms by their sets of cuts. Among
groups with nonzero sum choose one with the most cuts, say
$\mathcal C$. Give two vertices the same label precisely when they
agree on every cut of $\mathcal C$. Zeroing matrix entries between
different labels keeps exactly the terms whose cut sets contain
$\mathcal C$. Every strict superset has group sum zero. Hence the
masked determinant is nonzero.
A nonzero term pairs all rows within their classes, so each
label class has equally many rows and columns. Permuting by
classes gives a block diagonal matrix. Its determinant is up
to sign the product of the block determinants, hence each is
nonzero. Projecting onto the corresponding
old basis coordinates kills the old axes outside the block and proves
independence after that single replacement.

Each class is a connected component of the chosen edge system,
since the indicator of any component is an admissible cut. A
component with $a$ matching edges and $b$ prescribed pairs has
$2a$ vertices. Thus $2a-1\le a+b$ and $b\le a$, giving zero or
two singleton occurrences. The two occurrences of a common axis
have the same label, since its column in $N$ is a unit and survives
masking. Ignore unchanged axes and discard empty classes. This does not
alter any of the resulting exchanges and removes common singletons
two occurrences at a time. The remaining pieces partition precisely
the symmetric difference, with the claimed counts in every
characteristic.
\end{proof}

\begin{example}[Why one permutation is insufficient]\label{ex:pieces}
Let the first basis consist of four units and give the second
basis the pairs of columns $(1,2)$ and $(3,4)$ of
\[
 N=\begin{pmatrix}
      1&1&0&0\\
      1&1&1&0\\
      0&1&1&0\\
      0&0&0&1
    \end{pmatrix}.
\]
The identity term uses only nonzero entries. Its components
would assign rows $1,2$ to the first pair, but the corresponding
minor is zero. The permutation swapping $1,2$ has the same
components and cancels this term. The only other nonzero term
swaps $2,3$. Its sign is negative, so $\det N=-1$.
It assigns rows $1,3$ to the first pair and $2,4$ to the second.
Both minors in the indicated orders now have determinant one.
Grouping by all the cuts of a term retains precisely the distinction
needed here, also when $-1=1$ in the field.
\end{example}

\subsection{The invariant within a pass}\label{wt:invariant}

The numerical state records $B,I$, a set of
marked labels $Z$, a price table and a vertex count. Extend $c$ by
zeros on private labels. In this pass $g_a=4c_a-4{\bf1}\{a\in Z\}$
on \emph{all} labels of $D$, including the private ones. Let
$t=|I|$. Each positive cut now splits $I$ oddly. To compare two
residual sets $I,T$, sum the lengths on cuts
where their intersection sizes have different parity. For
$T=I\setminus X$, $X\subseteq I$, this is
\[
    \Phi(X)=\sum_e q_e\,{\bf1}\{|S_e\cap X|\text{ is odd}\}.
\]
The penalty of a two-element set is its tree distance. For disjoint
sets the penalty of the union is at most the sum of the penalties,
by parity on each edge. The central inequality says that
for every basis $(J,I\setminus X)$,
\begin{equation}\label{wt:lower}
   g(J)-g(B)\ \ge\ \lambda(X)+\Phi(X).
\end{equation}
In particular $g(B)$ is minimal for fixed $I$. Since $\Phi(I)=Q$,
every complete basis has cost at least the potential
\begin{equation}\label{wt:potential}
      P=g(B)+\lambda(I)+Q .
\end{equation}

To test \eqref{wt:lower} mathematically, let $b(I)$ be the minimum
pair cost with precisely $I$ left, and define
$\mu_{ij}=b(I\setminus\{i,j\})-b(I)$, with value $+\infty$
when the first problem is infeasible. Then \eqref{wt:lower} is
equivalent to $g(B)=b(I)$ together with
\begin{equation}\label{wt:two}
     \mu_{ij}\ge\lambda_i+\lambda_j+d(i,j)\qquad(i\ne j\in I).
\end{equation}
Necessity follows by substitution. For sufficiency apply
Lemma~\ref{wt:pieces} from $(B,I)$ to the proposed basis. There are
no incoming singletons. A piece losing no singleton has nonnegative
cost change by minimality at $I$. For a piece losing two, use
\eqref{wt:two}. Sum the cost changes and the prices, and use
subadditivity of $\Phi$. No intermediate composition of the pieces
is needed. Each individual comparison starts at $(B,I)$, and
each changed pair contributes its signed cost exactly once.

Start with $(\varnothing,[m])$. Losing two units means inserting
one pair, whose minor on exactly those rows must be nonzero.
Thus \eqref{wt:minor} implies \eqref{wt:two} at the incoming costs
$u_a$. The comparison just proved gives \eqref{wt:lower} and then
the bound $\lambda([m])+Q$ on every complete basis. At the unmarked costs of
the new pass, \eqref{wt:gap} only increases the ordinary charges
and the private charges remain zero, so the same proof applies.
By \eqref{wt:attained}, $P=2g^{\rm old}(B_0)$.
The nominal cost of $B_0$ with all private pairs exceeds $P$ by at
most $12H$, on summing \eqref{wt:gap} over $H$ ordinary labels.
Since $m\ge2H$, we may use the weaker initial gap $12m$.
Both the bound for the new pass and the attained equality for the
old costs follow before the first search is run.

\subsection{Ties, observations and repair}\label{wt:ties}

A \emph{tie} is a basis $(J,I\setminus X)$ satisfying
$g(J)-g(B)=\lambda(X)$. Such a basis exists exactly when
$b(I\setminus X)=b(I)+\lambda(X)$. Thus the family of possible
removals is unchanged by choosing a different minimum at $I$. A
search may defer internal choices in contracted branches, provided
the resulting exchange is realized by a single basis. The
individual exchanges of Lemma~\ref{wt:pieces} give no guarantee for
an arbitrary union.

\begin{lemma}\label{wt:tie}
A tie preserves \eqref{wt:lower} and $P$. There is a tie removing
some singletons if and only if there is one removing two.
A tie removing as many as possible leaves no further positive
removal at the same prices and costs.
\end{lemma}
\begin{proof}
Equation~\eqref{wt:lower} gives $\Phi(X)=0$. Every positive cut
therefore loses an even number on each side, since $|X|$ is even.
After contracting zero edges, each position also loses an even
number, by subtracting the disjoint directions out of it from the
total. For $Y\subseteq I\setminus X$ this gives
$\Phi(X\cup Y)=\Phi(Y)$. Apply the old inequality to $X\cup Y$ and
subtract the tie equality. This proves the new inequality and the
potential identity follows by cancellation. For the second claim
decompose the tie into pieces. Each cost change less the removed
prices is nonnegative and their sum vanishes, so every piece losing
two singletons is itself a tie. Finally the equalities of successive
ties add, contradicting maximal removal if the second removes
anything.
\end{proof}

\paragraph{Observation and the two price scales.}
Choose the integer $u$ of Section~\ref{sec:bands} so
$28m+5\le u^{12}$. At an observation test the program has a
routing count $t_0$ and a mask $E$ of visible pair labels. It tests
\[
   t_0\ge u^5 \quad\text{and}\quad
   |(B\cap E)\mathbin{\triangle}(Z\cap E)|\ge u^8 .
\]
On success it sets $Z'=(Z\setminus E)\cup(B\cap E)$, otherwise
it keeps $Z$. Here $B$ is the current selection. In a side
band $t_0$ is fixed at the start of the step. In the middle
procedure the parameter is $u^8$ even during a retry, and the
test is applied at entry and after a positive gain. A restoration
before changing marks preserves membership on the inspected set
by Theorem~\ref{rs:return}. No observation occurs in the initial
search or in rule 3. Put $A^+=Z'\setminus Z$,
$A^-=Z\setminus Z'$. Since $A^+\subseteq B$ and
$A^-\cap B=\varnothing$, direct subtraction gives
\begin{align*}
   (g'(J)-g'(B))-(g(J)-g(B))
     &=4|A^+\setminus J|+4|A^-\cap J|,\\
   P'-P&=-4|A^+|.
\end{align*}
Thus \eqref{wt:lower} survives and no new tie appears.
Indeed equality after the update requires equality before it
and both new nonnegative summands to vanish.

The numerical row prices stay fixed in an observation. The
exchange dictionary uses separate axis fees $\pi$. Its two axes
for pair $a$ have sum $-2g_a$ if present and $2g_a$ if absent.
A live singleton has fee $-2\lambda_i$. Thus the signed fee for an
exchange is $2(g(J)-g(B)-\lambda(X))$. The stronger lower bound
by $2\Phi(X)$ comes from the cut argument. When a present pair gains
a mark, its removal fee increases by eight. When an absent pair
loses a mark, its addition fee also increases by eight.
At the increment step let $\bar\pi$ be the fees of the physical
axes with all ancestors undone as in Section~\ref{dc:physical}.
The scan over all pairs, including private pairs, writes
\[
   \widetilde\pi_{a,b}=\bar\pi_{a,b}
      +4{\bf1}\{a\in Z\mathbin{\triangle} Z'\},
   \qquad b\in\{0,1\}.
\]
Each physical axis in this assignment belongs to one pair, so its
address receives a single write. The scan leaves singleton charges
alone. The normalizations before and after this step can redistribute
fees between the two axes of a pair. They preserve their sum, as
proved in Theorem~\ref{rs:repair}. Consequently the final physical
sum is $-2g'_a$ or $2g'_a$ according to membership. The individual
fees can differ from the provisional ones, and exposed prices outside
a contracted part also include the changes along its ancestor path.

\paragraph{How the table is repaired.}
In the upper band, at the time of choosing $E$, each affected
part at the root has at most $u^4$ row axes. A tight exchange
can change the pivot side. By \eqref{rs:formation}, the row
count minus the pivot sign is invariant on a retained positive
part. Thus the count can grow by at most two \emph{in total}
before the next observation, and a flat pair always has at most
two rows. The component pass of Proposition~\ref{rs:components}
can therefore copy every larger part. On the others it collects
addresses, repairs locally and places the output intervals at
prefix sums of their lengths. Disjointness gives a unique writer
at each affected address.

For the raw alternating table $K$ let the row transformation be
$G_i=s_i e_i^{\mathsf T}+t_i e_{\nu(i)}^{\mathsf T}$, where
$\nu(i)$ is the partner address for its pair. Untouched
coordinates use $(\nu(i),s_i,t_i)=(i,1,0)$. The updated entries are
\begin{align*}
 (GKG^{\mathsf T})_{ij}
   &=s_i(s_jK_{ij}+t_jK_{i,\nu(j)})\\
   &\quad+t_i(s_jK_{\nu(i),j}+t_jK_{\nu(i),\nu(j)}).
\end{align*}
Four entries suffice even for contacts between different parts. At a boundary of two
repaired parts, the outward transformation $R$ of either part
obeys $R_{zx}\ne0\Rightarrow a'_z\ge a_x$ for old and new
outward prices $a,a'$. A nonzero entry of $R_1 N R_2^{\mathsf T}$
has a nonzero contributing product, so the old nonnegative price
sum across the contact $N$ remains nonnegative. The inequality
also holds for compositions, by the same argument with one
intermediate index in \eqref{rs:carries}.

In a middle period a visible pair can lie below a large root
part. Here the certificate is a part of at most $4u^4+2$ rows
whose proper ancestors have total length at most $8u^2$ on its
path. This holds at the entry test by Section~\ref{rs:perioddepth}
and at the exit test by Theorem~\ref{rs:return}. Open ancestors
within this length budget, repair the resulting small parts and
rebuild the opened levels using their saved contact columns.
Theorem~\ref{rs:repair} proves that the shifts cancel at the
boundary and the intervening contacts satisfy the required price
comparisons. In both procedures the output is a dictionary at
the new marked costs for the same basis, live set and numerical
prices. The cost \eqref{rs:repairbill} includes all the shifts,
the local repairs and the new arrays.

\subsection{How the price moves make progress}\label{wt:moves}

Take a maximum removal tie at the unmarked costs, using the
initialization of Section~\ref{ct:route}. Then fold cuts
inducing the same bipartition on the remaining singleton set,
adding their lengths. Complementary orientations give identical
penalties on even removals. The cut array retains its capacity
within a pass. Zero-length slots are ignored when reconstructing
the tree. Its vertices are the positive cut sides and the full set
as root. Parent and row positions are obtained by the least strict
containing side and the least containing side, respectively.

Call a state \emph{ready} if it is feasible,
has nested cuts with no repeated live bipartition, and admits no
positive removal tie. The opening gives such
a state by Lemma~\ref{wt:tie}. Write $V$ for one plus the number
of positive cuts. It is the number of vertices. For $t>0$ let $f_v,d_v$ be the live
singleton count and degree at vertex $v$.
The total $t$ is even. Each of the $d_v$ incident directions
contains an odd number of units away from $v$, giving $f_v\equiv d_v\pmod2$.
The price invariant says that
$\lambda_i+\lambda_j+d(i,j)$ is even for every two live rows.
In particular the prices of live rows at the same site agree
modulo two.

For a set of mutually nonadjacent positions chosen below, let $b_v$
be the least incident length, with the empty minimum interpreted as
infinity, and put
\[
 \Delta_v=\min\left\{b_v,\
     \min_{\substack{i\ne j\\i,j\text{ at }v}}
          \frac{\mu_{ij}-\lambda_i-\lambda_j}{2}\right\}.
\]
The finite thresholds are positive integers by exhaustion,
\eqref{wt:two}, price parity and the divisibility of $g$ by four.
In the one-vertex case comparison with a complete basis in
Lemma~\ref{wt:pieces} supplies a finite two-removal threshold.
For each selected $v$ choose an integer $0\le\eta_v\le\Delta_v$,
raise the prices there by $\eta_v$ and shorten every incident edge
by $\eta_v$.
This preserves coherence. For different sites the endpoint
increments cancel the corresponding path shortenings modulo two,
and every interior site shortens two path edges. A coincident pair
satisfies \eqref{wt:two} by the definition of $\Delta_v$. For
distinct positions the first edge on the path pays for the increase
at its endpoint, and the two edges are distinct if both endpoints
move. Further path shortening can only help. Hence the invariant
survives. Each edge is charged by at most one endpoint.
The change in $P$ is exactly
\[
                 \sum_{v\text{ selected}} (f_v-d_v)\eta_v .
\]

\paragraph{Selecting vertices.}
The code computes two color totals from one score per vertex.
The colors give the bipartition of the reconstructed tree.
Rules 1 and 2 cover $V=1$ and, otherwise, $4V\le t$. The score is
$(f_v-d_v)_+$. Otherwise count the vertices satisfying
$d_v\le2$ and $f_v=d_v$. If their number is at least $V/4$, use
the indicator of that condition as score and set the special flag
(rule 3). In the remaining case (rule 4) the score is the indicator of
$d_v\le2$ and $f_v>d_v$. Choose all positive-score vertices in the
color with larger total score, using the color false on a tie. The scores and colors are obtained
by the scans of Section~\ref{ft:fold}.
In a common move use $\delta=\min_{v\text{ selected}}\Delta_v$.
This raises $P$ by at least $t\delta/16$. Indeed the one-vertex case
contributes $t\delta$. For $4V\le t$ the positive excesses sum
to at least $t-2(V-1)$ and the better color gets at least half.
In the remaining common case the
number of branching vertices is at most the number
of leaves minus two, since $\sum_v(2-d_v)=2$. At least $(V+2)/2$ vertices have degree one
or two, and at these $f_v\ge d_v$. Indeed a leaf has an odd number of units,
and an empty vertex of degree two would give equal live
bipartitions on its incident edges. Fewer than $V/4$ have equality.
At least $V/8$ are selected, each with excess at least two,
and $t<4V$, so the selected excess is at least $V/4>t/16$.

\paragraph{Finding the widths without computing the minima.}
The quantities $\mu_{ij}$ specify the endpoints. A single probe
yields all the necessary comparisons. For a trial integer $l\ge0$
let $b'_v=\min(l,b_v)$ at selected vertices and zero elsewhere.
If $i$ is at $v(i)$ put $\lambda^{\rm trial}_i=\lambda_i+b'_{v(i)}$.
These trial prices may violate a local bound. On a temporary copy
use the prices $\lambda^{\rm trial}_i-l$, which are at most the
initial prices. This adds $4l$ to twice the slack at the trial prices
for every two-removal. For each live singleton $i$ the search
computes a number $r_i$.
For every $a\le0$ the condition $a\le r_i$ is equivalent to
\[
  a\le 2\bigl(g(J)-g(B)-\lambda^{\rm trial}(X)\bigr)
\]
for every two-removal basis $(J,I\setminus X)$ with $i\in X$.
Section~\ref{dc:probe} derives this comparison from
Lemmas~\ref{dc:read} and~\ref{dc:two}.
The program subtracts $4l$ from a quote capped at $4l$,
using the cap for an absent quote. For $0\le j\le b'_v$ test
$4(j-b'_v)\le r_i$ at every live $i$ at $v$. Distinct-position
partners cannot bind this test because the incident-edge caps
already pay for their price increases. For a local partner, moving
by $b'_v$ reduced twice the slack by exactly $4b'_v$. Thus the test
accepts precisely the locally feasible $j$. The row minima and the
edge cap return $\min(l,\Delta_v)$. Equivalently, maximize $j$
by taking the minimum of $b'_v$ and all
$\lfloor(4b'_v+r_i)/4\rfloor$ there. Feasibility at zero ensures
the numerators are nonnegative. This takes a scan, irrespective
of the magnitude of $l$.

For a common move the condition that all selected entries reach
$l$ tests the first endpoint. For a special move the condition that
at least one reaches $l$ tests the last endpoint. At the last endpoint the vector of
capped values gives all individual widths at once. The same
specification has three implementations. The outer bands locate
the first endpoint by doubling and bisection. Rule 3 makes one
probe at a bound on the last endpoint. Middle periods test for
arrival after individual units of movement. Section~\ref{band:width}
and Appendix~\ref{full:control} justify all three procedures.
The pointwise test on $l$ under rule 3 is useful for the proof.
The actual rule uses the vector from its single probe.

\paragraph{Progress of a special move.}
Take a maximum removal tie without observation. Each selected
vertex either contracts an incident edge or has degree two and a
tie on its two singletons. Indeed if an edge cap does not bind,
the local constraint is attained by two units at that vertex,
and $2\le f_v=d_v\le2$. To see why one maximum tie suffices, compare its
removal set $U_0$ to that of any other tie by
Lemma~\ref{wt:pieces}, starting from the maximum tie's basis.
For a piece removing $D_0$ more and returning $R_0$, apply
\eqref{wt:lower} at the pre-tie state to
$(U_0\setminus R_0)\cup D_0$ and subtract the maximum tie equality.
The piece's cost change less $\lambda(D_0)-\lambda(R_0)$ is at
least $\Phi(D_0\cup R_0)$, since $U_0$ is even on every positive
cut. The left sides sum to zero by subtracting the two tie
equalities. Thus the lower bound and the left side both vanish on
every piece. If $|D_0|=2$ then $R_0$ is empty by the singleton
count, so this piece alone would give a tie removing two more.
If $|D_0|=1$ then $|R_0|=1$ and $\Phi(D_0\cup R_0)=0$ puts both
at the same position after contraction of zero edges. The pieces
with $D_0=\varnothing$ can only reduce the removal counts.
The maximum tie therefore removes at least as many at each
contracted position as any
other tie. Thus each selected vertex without a contracting edge
becomes an empty degree-two vertex. At least $V/8$ vertices are
lost, counting distinct contracted edges and suppressed vertices.
Indeed the chosen color has at least $V/8$ of the designated
vertices, and no two are adjacent. For those hitting an edge,
choose one such edge apiece. They are distinct. After contracting
all zero edges, each of the other designated vertices is still
a separate empty degree-two vertex. Its incident bipartitions
agree on the survivors. Suppressing such vertices one by one
preserves the degrees of their neighbors, so all these decreases
are counted by the fold.

\begin{example}[A movement with no increase in the bound]\label{ex:sites}
Here is a numerical instance of the rules within a pass. Start
with eight singleton units, no selected pair, no marks and all
prices zero. The only pairs are
$12,36,45,78$, where $ij$ denotes the two unit columns $e_i,e_j$.
Their working costs are $4,16,4,8$, respectively. Put the
singletons at the five sites below. The root is at the left.
Store the suffix to the right of each edge as its cut side.
The numbers above the edges are lengths and those below the
sites are the first displacements.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 site/.style={draw=ink,circle,minimum size=11mm,inner sep=1pt,font=\small},
 moving/.style={site,draw=sea,thick,fill=sea!9},
 edgeval/.style={midway,above=2pt,fill=white,font=\small}]
 \node[moving] (r0) at (0,0) {$1$};
 \node[site]   (r1) at (2.7,0) {$2,3$};
 \node[moving] (r2) at (5.4,0) {$4,5$};
 \node[site]   (r3) at (8.1,0) {$6,7$};
 \node[moving] (r4) at (10.8,0) {$8$};
 \foreach \x/\y/\len in {0/1/2,1/2/6,2/3/8,3/4/4}{
   \draw[ink] (r\x)--(r\y) node[edgeval] {$\len$};
 }
 \foreach \x/\inc in {0/2,2/2,4/4}
  \node[below=2pt,text=sea,font=\small] at (r\x.south) {$+\inc$};
\end{tikzpicture}
\end{center}
All four cuts are odd on both sides. The distances within the
four pairs are $2,14,0,4$, respectively. The only feasible
two-removals add one of the four pairs, since each direction
occurs in just one pair. A complete selection must use all four.
Thus the entry is feasible and has no nonempty tie. Initially
$P=20$.

Every site has $f_v=d_v$. Rule 3 takes the three sites of the
root color. The outer sites use up the incident edges. At the
middle site, pair $45$ gives the smaller limit $4/2=2$.
After the movement the lengths are $0,4,6,0$. Pair $45$ is the
unique nonempty tie. Removing these two singletons leaves exactly
the same split on the two positive edges. Fold them into a single
edge of length ten. The price sum on the six survivors is six,
so $P=4+6+10=20$, although the vertex count fell from five to two.

Here is the continuation. We use the lower band of
Section~\ref{band:sides}, since $m=8$ gives $u=2$ and $T_0=32$.
There are no observations. Each line gives the state after
exhausting ties and folding. Surviving prices are in index order.
\begin{center}
\small
\begin{tabular}{@{}ccclrr@{}}
\toprule
Rule & Width at moving sites & Added pair & Prices & $Q$ & $P$\\
\midrule
$3$ & $(2,2,4)$ & $45$ & $(2,0,0,0,0,4)$ & 10 & 20\\
$4$ & $1$       & $12$ & $(1,0,0,4)$ & 9 & 22\\
$3$ & $9$       & $\varnothing$ & $(10,0,0,4)$ & 0 & 22\\
$1$ & $2$       & $78$ & $(12,2)$ & 0 & 30\\
$1$ & $1$       & $36$ & $()$ & 0 & 32\\
\bottomrule
\end{tabular}
\end{center}
Both sites score one in the second line, so the root moves.
The slack of $12$ is two. Once $12$ enters, only singleton
$3$ remains at the root, which now moves alone under rule 3.
The last edge vanishes without a tie. At the unique remaining
site the slacks of $36$ and $78$ are six and four. This gives
the last two widths. The common movements cost area
$6\cdot1+4\cdot2+2\cdot1=16$ and raise $P$ by $2+8+2=12$.
Each separate-width movement reduces the tree.
\end{example}

\paragraph{Bounded execution.}
After common moves the search interleaves ties with the observation
test. At exhaustion the fold on the surviving singleton set changes
no row price and restores readiness. Only the basis and costs
of the current state are used when testing for exhaustion.
An active outer iteration can include several common movements.
The program reserves $10^7u^{13}$ iterations and retains the result
on all later tests once the live set is empty. In
Proposition~\ref{ct:fuel} we prove the progress inequality
on every prefix and deduce that this many iterations suffice. The estimate will charge only the distance actually travelled
on a suspended movement, including any part completed before a
repricing.

\subsection{Returning a certificate of bounded size}\label{wt:exit}

The data at the end of a pass serve two purposes. The chosen
pairs must be optimal for the marked costs. The output arrays must
also encode an attained bound at twice these costs, on the original
two-copy instance. The two claims require different arguments.

\paragraph{Discarding the old private labels.}
When $I=\varnothing$ no positive numerical cut remains.
Equation~\eqref{wt:lower} implies optimality of the selected pairs
on $D$.
Write $Z_{\rm old}$ for the set of private pair labels supplied
at entry and $g_F$ for the restriction of $g$ to ordinary labels.
By \eqref{wt:extension} every complete basis has the form
$J\cup Z_{\rm old}$ and
\[
       g(J\cup Z_{\rm old})=g_F(J)+\sum_{a\in Z_{\rm old}}g_a.
\]
An old private pair may have cost $-4$ at this point. Its cost
cancels in every comparison. Thus the ordinary part $B_*$ of the
answer minimizes $g_F$.

\paragraph{Reading the terminal dictionary.}
Positive branches of the exchange dictionary can remain when the
numerical cut lengths have vanished. The code uses the terminal
directory, the basis mask and the pair addresses to emit one new
table, by the construction of Sections~\ref{ft:keys}
and~\ref{ft:table}.

Here is the representation property we will use. For any comparison
include both physical axes of every changed pair and all the
auxiliary axes introduced by the dictionary. Regularity of the
alternating matrix restricted to this set is equivalent to the
proposed columns forming a basis. Section~\ref{ft:wire} proves
this from \eqref{ft:models}. Allowing both or neither of a pair's
axes makes the test invariant under changes of basis within pairs.
A contact means a nonzero entry of this matrix. There is an
integer pseudometric on all axes and a centre. Its distances
on the output rows are given by the cuts.

The last auxiliary slot performs a parity correction in every
execution. Before projection, put each axis $x$ with
$\operatorname{fee}(x)-\operatorname{depth}(x)$ odd on the far
side of a new cut of length one. The program reads this bit at
its anchor. Both axes of a pair have the same bit.
For ordinary and old private pairs their distances to the centre
agree and the fee sum is even. For an auxiliary pair the fee sum
and its distance are both its edge length, which is the absolute
difference of the two endpoint depths. Insert an
isolated auxiliary pair with fees zero and one, one endpoint on
each side. Distances between old axes of different colors increase
by one. To see why feasibility survives, let $\rho$ be the
pseudometric on all axes, $h_x$ the distance to the centre,
$\pi_x$ the fee and $p_x=\pi_x-h_x$. The terminal dictionary
guarantees that a contact between different colors joins two
terminals with $p_x+p_y\ge0$ (Appendix~\ref{app:terminal}).
This sum is odd, hence at least one. The triangle inequality gives
\[
 \pi_x+\pi_y-\rho(x,y)
   = p_x+p_y+h_x+h_y-\rho(x,y)\ \ge\ 1 .
\]
We need the representation by tree cuts only on the output rows.
The isolated
pair gives a regular two-axis block and changes no basis test.
Now fee minus depth is even everywhere, including the two new axes. This also covers an input
with no old axis on the far side.

First determine the auxiliary coordinates and their prices and
sides on the entire terminal dictionary. A coordinate can be
attached to an old private axis. In that case read its data while
that axis is still available. Next keep the ordinary axes and
\emph{all} auxiliary coordinates including the isolated pair.
For any ordinary $J$, compare $B_*\cup Z_{\rm old}$ with
$J\cup Z_{\rm old}$. The symmetric difference omits every old
private label, so this restriction leaves the test intact.

Write $h'$ for the new number of auxiliary pairs. The row side
of the test has the $2|B_*\setminus J|$ outgoing ordinary axes
and one positive axis of each auxiliary pair. Its column side
has the $2|J\setminus B_*|$ incoming ordinary axes and one
negative axis of each auxiliary pair. In these orders the test
is
\[
              \begin{pmatrix}0&N\\-N^{\mathsf T}&0\end{pmatrix}.
\]
The kernel is $\ker N^{\mathsf T}\times\ker N$, so regularity is
equivalent to $N$ being square and regular. Squareness is exactly
$|J|=|B_*|=H$. In the emitted matrix the rows are the $2H$
selected ordinary axes, the $h'$ positive auxiliary axes and the
$h'$ negative auxiliary axes. Selected ordinary columns are
units. Each negative auxiliary row has one dedicated unit, paired
with its required column. Omitting such a pair prevents spanning.
With all of them present and $|J|=H$, expand the determinant along
their units and the common ordinary units. The remaining rows and
columns give exactly $N$ up to reordering. For other sizes the
column count already excludes a basis. This proves
\eqref{wt:extension} for every $J$. The comparison is with $A$
by the incoming equivalence, and only the ordinary costs enter it.

Give row $i$ price $\lambda_i$ equal to the negative of its axis
fee. Denote the corrected pseudometric by $\rho'$.
On output rows it gives $d(i,j)=\rho'(i,j)$. We keep $\rho'$
also on the unselected axes for the following argument.
The two axes of an ordinary pair $a$ have distance zero.
Write $s_a$ for their common point after identifying axes at
distance zero. Let $\beta_{ab}$ be the fee of its axis $b$ when
unselected and the negative of the fee when selected. Their sum
is $2(g_F)_a$. A nonzero entry on row $i$ of its column $b$
satisfies $\lambda_i+\rho'(i,s_a)\le\beta_{ab}$ by the contact
inequality, or by the unit identity on a selected column. A
nonzero minor has a nonzero product in one of the two orders.
Add the two bounds and use
$d(i,j)\le\rho'(i,s_a)+\rho'(j,s_a)$. This proves
\eqref{wt:minor} with $u_a=2(g_F)_a$. For a new private pair the
unit forces one row of any nonzero minor to be its own negative
auxiliary row $z$. The required column has a contact at the other
row $i$, giving $d(i,z)\le-\lambda_i-\lambda_z$, as required
for $u_a=0$. The parity correction gives even
$\lambda_i+\lambda_j+d(i,j)$ because the contribution of each
cut to the two depths together is congruent to its contribution
to the distance modulo two.

The two axes added for edge $e$ are separated by precisely that
cut and their fees sum to $q_e$. Each selected ordinary pair stays
together on all cuts and its two fees sum to $-2(g_F)_a$. On
each cut exactly its own auxiliary pair contributes one row to
each side, all other pairs contributing an even number. Thus the
two counts are odd. Summing fees gives
\[
              \lambda([m'])+\sum_e q_e=2g_F(B_*)
\]
for the emitted height $m'$. Thus the dictionary has supplied the
factor two already. This is the certificate
before compression, with at most $4m+3$ private pairs by
Section~\ref{ft:table} for the \emph{incoming}
extended height $m$. Repeated use of that estimate alone could
multiply the height at every digit. We need a bound relative to
the fixed height $2H$ of $A$.

\subsection{Simultaneous elimination and compression}\label{wt:pack}

In this subsection let $h$ be the \emph{current} number of new
private pairs, $m'=2H+2h$, and $D'$ the current extended matrix.
An elimination sweep uses only the matrix, dimensions and price
arrays. The selected basis and its value occur in the correctness
proof. This distinction matters since the certificate may contain
many equalities.

\paragraph{The projection computed by a sweep.}
Form an $m'\times m'$ matrix $K$ by placing the required column of
each private pair at the index of its private row, filling other
columns with zero. Put
\[
 E_{iz}=\begin{cases}K_{iz}&\lambda_i+\lambda_z=0,\\
                      0&\text{otherwise}.\end{cases}
\]
By \eqref{wt:minor}, $K_{iz}\ne0$ implies
$\lambda_i+\lambda_z+d(i,z)\le0$. Therefore a nonzero entry of
$E$ automatically joins identical locations, and its detection
requires just one scalar price test.

Eliminate $E$ and $E^{\mathsf T}$ independently. The row operations
applied to identity columns, with the pivot rows placed at their
pivot indices, give the two generalized inverses $U,V$. Set
\begin{equation}\label{wt:project}
       B=UEV^{\mathsf T},\qquad
       L_0=I+KB-EB,\qquad
       P_0=(I-EB)L_0^{-1}.
\end{equation}
Here is the rank-deficient case in detail. In the sweep on
$E$, keep the operations of the active rows, putting the row of
operations for pivot $j$ in position $j$ of $U$ and writing zero
elsewhere. If $C$ is the set of these indices then $UE$ is supported
on rows in $C$ and $(UE)[:,C]$ consists of the corresponding units.
By the last paragraph of Appendix~\ref{app:elim}, $EUE=E$.
Obtain $V$ from $E^{\mathsf T}$ in the same way and let $R$
be its pivot set. Thus $EV^{\mathsf T}E=E$,
$BE=UE$ and $EB=EV^{\mathsf T}$. In particular $EBE=E$ and
$B$ is supported on $C\times R$. On $C$ the columns of $BE$
are units, and on $R$ the rows of $EB$ are unit rows. Hence
\[
   B[C,R]E[R,C]=I_C,\qquad E[R,C]B[C,R]=I_R.
\]
Consequently $|C|=|R|$, these two small blocks are inverse, and
$C,R$ are exactly the nonzero rows and columns of $B$. As $E$
uses only private columns and nonprivate rows, $C$ indexes private
rows and $R$ nonprivate ones in the enlarged matrix. The program
finds $C,R$ by testing the diagonals of $BE,EB$. These assertions
also hold with both index sets empty.

Multiply $D'$ on the left by $P_0$. Keep the rows outside
$C\cup R$, all ordinary pairs and the private pairs whose private
row lies outside $C$, preserving their relative orders. Fold cuts
which induce the same bipartition on the retained rows. The same order maps are used on the price and cut arrays.

\begin{lemma}\label{wt:sweep}
The sweep preserves the complete-basis test, all local price
bounds and attainment. The new equality matrix is zero.
\end{lemma}
\begin{proof}
Each nonzero $B_{zi}$ joins equal locations at opposite prices.
Indeed group rows of $E[R,C]$ by location and price and columns
by location and negative price. Its support is block diagonal under
these keys. Each block is a bijection between the corresponding
coordinate subspaces since the entire map is bijective. Thus its
inverse respects the same classes. Hence $KB$ is supported on
$i\preceq j$ defined by $\lambda_i+d(i,j)\le\lambda_j$, with
equal-price part $EB$. This relation is transitive by the triangle
inequality. Thus $L_0$ is block triangular in price order with
identity diagonal blocks. Its inverse respects the same relation,
as is also seen by a finite geometric expansion in its strictly
triangular part. It follows that $P_0$ respects the relation and
its equal-price part is $I-EB$. A term in the expansion of a two-row minor of $P_0D'$
uses old rows whose prices cover the distances to the new rows.
More explicitly, if $i\preceq j$ and $k\preceq l$,
then
\[
       \lambda_i+\lambda_k+d(i,k)
            \le\lambda_j+\lambda_l+d(j,l).
\]
For a pair $a$ let $D'_a$ be its two columns. By bilinearity
and alternation the minor of $P_0D'_a$ on ordered rows $i,k$ is
\[
 \sum_{j<l}\bigl((P_0)_{ij}(P_0)_{kl}-(P_0)_{il}(P_0)_{kj}\bigr)
                 \det D'_a[\{j,l\},:] .
\]
If this is nonzero, some old minor is nonzero with at least
one of the two products in its coefficient nonzero. The previous
distance inequality, interchanging $j,l$ if necessary, gives
the local bound, including in characteristic two.
In the equality part of $P_0 K$ only equal-price contributions can
survive. Indeed if $\lambda_i+\lambda_z=0$ and
$(P_0)_{ij}K_{jz}\ne0$, then
$\lambda_i\le\lambda_j\le-\lambda_z=\lambda_i$. Summing over
$j$ then gives $((I-EB)E)_{iz}=0$ by $EBE=E$. Thus every
equality entry of the transformed required columns vanishes.

Write $S$ for $P_0$ followed by restriction to the retained rows.
A vector supported on the retained indices is fixed by $P_0$
since $B$ kills it. Thus $S$ is onto. Both $E$ and $K$ vanish
on all private rows. Those rows of $L_0$, its inverse, and $P_0$
are therefore unit rows. Also $B$ has no nonzero private column,
so $P_0 e_z=e_z$ at \emph{every} private index $z$. This proves
the required layout on retained indices after reindexing.
For $z\in C$ we have $L_0 E_{\cdot z}=K_{\cdot z}$ by
$BE_{\cdot z}=e_z$. Thus $P_0 K_{\cdot z}=(I-EB)E_{\cdot z}=0$.
Both $K_{\cdot z}$ and $e_z$ vanish under $S$, the latter by
restriction.
Conversely, if $Sx=0$, the vector $P_0x$ is supported
on $C$, because the rows in $R$ of $I-EB$ are zero. The identity
\[
              x=P_0x+KB L_0^{-1}x
\]
puts $x$ in the span of the deleted private pairs. Its first
term uses their units, and the second uses their required columns
since the nonzero rows of $B$ belong to $C$. Thus taking the
image of any ordinary selection with all private pairs preserves
spanning in both directions. In fact its image spans if and only if the
original columns together with the kernel span, and they already
contain generators of that kernel. Its column count and the ambient
dimension decrease by the same $2|C|$, proving the basis test.

A nonzero permutation product of $E[R,C]$ matches each deleted
private row with a deleted nonprivate row at the same location
and opposite price. The price sum is unchanged, and both members
of each match lie on the same side of every positive cut. Thus
each side loses an even number of rows and remains odd. Restricting
all the sides preserves laminarity, even for zero slots. The fold
adds the lengths of equivalent positive cuts at one representative.
It preserves distances and total length, so price parity and
attainment survive. Order-preserving relabelling uses exactly the
same retained row mask throughout. Consequently no new equality
can appear in the retained private columns.
\end{proof}

\begin{example}[Two coincident equality columns]\label{ex:sweep}
We give data satisfying the hypotheses of the sweep. This is a
local example, independent of which certificate a preceding
search chooses. Take $X=[\,e_1\ e_2\mid 0\ 0\,]$ in height
two, with the displayed pairs of weights $0,1$. Then $H=2$,
$U=1$. In $A$ the four nonzero pairs are the two copies of
the first pair and the two connectors. Each has $(H+1)f_a=3$.
Use the prefix obtained by dropping its last bit and use no
marks. Thus $2g_a=8$ on these four pairs and zero on the
two zero pairs.

Display an extension with eight rows numbered from one. Write
$u_1,u_2$ for the directions in the first copy and $v_1,v_2$
for the directions in the second. Use the following columns
and row prices.
\[
\begin{aligned}
 (u_1,u_2,v_1,v_2)&=(e_2,e_5,e_4,e_6),\\
 (K_{\cdot 7},e_7)&=(e_1+e_2,e_7),\\
 (K_{\cdot 8},e_8)&=(e_1+e_2+e_3,e_8),\\
 \lambda&=(2,2,0,6,6,2,-2,-2).
\end{aligned}
\]
The only positive cut isolates row $3$ and has length two.
Include both private pairs and quotient by their columns.
This imposes $e_7=e_8=0$, $e_1=-e_2$ and $e_3=0$. Thus the
four named directions give a basis in the quotient, just as
in $A$. One can take the two copies or both connectors.
For each nonzero ordinary pair the price sum on its two rows is
eight. For a private pair the sum is zero on a minor using
row 1 or 2, and $-2$ on the minor using row 3, where the
distance contributes two. Both cut sides are odd, and
$\lambda([8])+Q=14+2=16$ is attained.

Here $E=(e_1+e_2)(e_7+e_8)^{\mathsf T}$ has rank one.
With the last eligible nonzero entry rule of
Section~\ref{ord:products} the pivot indices are
$C=\{8\}$ and $R=\{2\}$. Hence \eqref{wt:project} gives
\[
 B=e_8e_2^{\mathsf T},\qquad
 L_0=I+e_3e_2^{\mathsf T},\qquad
 P_0=I-(e_1+e_2+e_3)e_2^{\mathsf T}.
\]
Indeed the inverse of $L_0$ changes its plus sign to a minus.
Keep indices $1,3,4,5,6,7$, still using the old names.
The remaining private pair becomes $(-e_3,e_7)$, while
$u_1$ becomes $-e_1-e_3$. Its partner in either ordinary
pair containing it has price six. Both possible nonzero minors
therefore satisfy the bound, since $2+6=0+6+2=8$. The other
named directions have not changed. Quotienting by the remaining
private pair gives the same four-dimensional test. Its required
column has row-price sum $-2$, so the new equality matrix
vanishes even though the distance bound is tight. All calculations
hold in characteristic two as well.
\end{example}

\paragraph{How to force further eliminations.}
Perform one sweep even if the incoming table is short. Let $m_0$
be the resulting height. Execute exactly $289L(m_0)$ iterations.
If $h\le5H$, the iteration returns its input. Otherwise reconstruct
the reduced tree of all rows and use the following rule.
Let $l_v,z_v,d_v$ denote total row count, private row count and
degree at $v$. Vertex $v$ is eligible if
\[
             d_v\le2,\qquad l_v=d_v,\qquad l_v\le z_v+1 .
\]
Select eligible vertices of the more numerous color as before.
At each selected vertex raise all its row prices by the least
incident length, capped by $(-\lambda_i-\lambda_z)/2$ for any
local nonzero $K_{iz}$. Subtract the same displacement from each
incident length. The program locates the sole possible nonprivate
row and scans the incident-edge and private-column candidates.
After the preceding sweep the local cap is a positive integer by
strictness and price parity. No ordinary minor can use two rows
there. Distinct-site minors remain feasible by the endpoint
argument. Price parity is preserved and the potential is unchanged
since $l_v=d_v$. Apply another sweep.

\begin{lemma}\label{wt:compression}
Every active iteration reduces the number $V$ of vertices to at
most $63V/64$. The final private count is at most $5H$.
\end{lemma}
\begin{proof}
Use the lower-bound argument of Section~\ref{wt:invariant}
twice with perturbed data. It uses only \eqref{wt:minor} and
oddness for the positive cuts, so these comparisons need not
maintain price parity for later searches.
First raise the prices of a set of private rows by one and shorten
by one a set of positive cuts separating each such row from every
different site. A private minor uses only one private row. A local
minor involving it has strict slack after the sweep, and every
nonlocal one benefits from a shortened separating cut. Feasibility
therefore persists. Since the old lower bound was attained, the
number of raised rows cannot exceed the number of shortened cuts.
Taking all private rows and all cuts, then the private rows and
incident cuts of one vertex, gives
$h\le V-1$ and $z_v\le d_v$.

Second, write $u_a$ for the cost in \eqref{wt:minor} in the
current table, so it is $2(g_F)_a$ on ordinary pairs. For this
comparison alone use costs $\widetilde u_a=2u_a+2$ on ordinary
pairs and zero on private pairs. Double prices and lengths, then
move each vertex with $l_v\ge d_v$ by one. Both endpoints of an
edge may move since its length was doubled. For rows at distinct
vertices each added unit of price is cancelled by the shortening
of the first edge on the path from that row. On a single edge
with both endpoints moved its length decreases by two. Locally
the right side of \eqref{wt:minor} increases by at most two
after doubling. The extra cost covers this for ordinary pairs,
and the positive integer slack before doubling covers it for
private pairs. Let $P$ be the old attained bound and $J_*$ an
attaining basis. It uses $H$ ordinary pairs. Comparing the new
lower bound with this same basis gives
\[
  2P+\sum_v(l_v-d_v)_+
    =2P+\sum_{v:l_v\ge d_v}(l_v-d_v)
    \le \widetilde u(J_*)=2P+2H .
\]
Indeed each moved vertex contributes $l_v$ to the increase of
prices and $d_v$ to the loss of length.

Let $c_v$ indicate eligibility. For $V>1$ the degree, parity and
capacity conditions imply
\[
  6+z_v\le 2d_v+4c_v+l_v+(l_v-d_v)_+ .
\]
For $d_v\ge3$ use $z_v\le l_v$. For $d_v=1,2$ the reduced tree
has $l_v\ge d_v$ of the same parity. If $l_v\ge d_v+2$ the right
side is at least $3d_v+4\ge6+z_v$ by $z_v\le d_v$. For $l_v=d_v$
one needs $6+z_v\le3d_v+4c_v$. At degree one eligibility
always holds. At degree two it holds whenever $z_v>0$, and
otherwise $6=3d_v$. Summing with $\sum d_v=2V-2$,
$\sum l_v=2H+2h$ and $\sum z_v=h$ gives
$2V+4\le4\sum c_v+4H+h$. If $h>5H$, then $V>h$ and at least
$V/64$ vertices are selected. Indeed $4H+h<9V/5$, so
$\sum c_v>V/20$ and the heavier color contains more than $V/40$.

Each selected vertex either has an incident edge of new length
zero or reaches a local equality. In the second case, if no edge
there vanished, the two axes constitute an isolated nonzero block
of the equality matrix. A local equality needs a private and
a nonprivate row, exhausting the $l_v=d_v\le2$ places.
All incident edges still separate them from other sites, so
the row and column of this nonzero entry occur in every row
and column basis of the equality matrix. The sweep removes both. Its two adjacent
cuts now agree on retained rows and are folded together.
The selected vertices are nonadjacent, hence they give distinct
lost edges or suppressed degree-two sites. The fold keeps one representative per remaining bipartition
(Section~\ref{ft:fold}).

For a positive vertex count the decreasing measure is
$\operatorname{depth}(V)=1+\lfloor\log_2(V^{96})\rfloor$.
It decreases strictly because $(63/64)^{96}<1/2$. Indeed
$(1+1/63)^{96}\ge1+96/63>2$. Initially $V\le2m_0$ as proved
below, and $m_0\ge 2H\ge 2$. Thus $L(m_0)\ge2$ and
\[
 \operatorname{depth}(V)\le 1+96\log_2(2m_0)
   <1+96(L(m_0)+2)\le 288 L(m_0).
\]
There cannot be $289L(m_0)$ active iterations. This measure is
used in the proof only.
\end{proof}

Finally enumerate the positive slots, recording their indicator
arrays and lengths. The next height is $2H+2h\le12H$. A reduced tree on
$m'$ rows has $V\le2m'$ vertices. This is immediate for one
vertex. Otherwise sum $3\le d_v+2l_v$ to get
$3V\le2V-2+2m'$, using odd leaves and the absence of empty
degree-two sites. This also gives the initial estimate used above.
Thus the final cut count plus one is at most $24H$. Restricting
the returned basis and mark masks to the ordinary labels and
taking the packed table restores both boundary conditions.
Section~\ref{ft:fold} accounts for all sweeps and the final
packing.

\subsection{Discarding the marks}\label{wt:round}

Induct on the prefix index. The seed satisfies both boundary
conditions. Given them, \eqref{wt:gap} and the comparison in
Section~\ref{wt:invariant} supply the initial bound before any
search. Proposition~\ref{band:digit} gives termination with
$I=\varnothing$. Section~\ref{wt:exit} then supplies the minimizing
ordinary basis and the certificate at twice the current marked cost.
The sweep and packing restore the input layout without changing
this basis or the ordinary marks. Hence the next pass can use the
ordinary prefix of each mask, irrespective of the old private
suffix. Its starting basis with singletons is again the unit
basis, and marks on its full new label set start at zero.
Consequently the ordinary basis after the last pass minimizes
the final marked costs. At the last prefix,
$c=(H+1)f$. For the returned complete basis $B_*$ and any complete
basis $J$ of $A$ we have
\[
 4(H+1)\bigl(f(B_*)-f(J)\bigr)
    \ \le\ 4\bigl(z(B_*)-z(J)\bigr)\ \le\ 4H .
\]
Any strictly positive integral cost difference would make the left
side at least $4(H+1)$. Thus $B_*$ minimizes $f$ exactly. This
argument leaves equal-cost choices unrestricted and works also for
$U=0$. By Lemma~\ref{wt:lift} the first $p$ bits of its ordinary
pair mask select an optimum of the original input.
\section{Searching at fixed prices}\label{sec:ordinary}

At fixed prices the weighted algorithm asks a cardinality question.
An ordinary search can either finish this question or return a better
selection far enough from its starting point to trigger a price test.
The distinction affects the algorithm. At the last successful search
the pair identifiers must be available, but there may be no reason to
compute coordinates for the resulting basis.

Let $m>0$ be the actual row count of an ordinary instance with $p$
pairs, and let $n_*=m+2p$. The caller supplies bounds $m\le M$ and
$n_*\le N$, with $M\le N$. Write $A\soft B$ for a time estimate
$A=O_{F,\delta}(B M^\delta L(N)^c)$, with a fixed $c$ and arbitrarily
small fixed $\delta>0$. We keep the actual row count in the batching
rule, even if the caller's bound is much larger.

Throughout, $L(x)=\lfloor\log_2(x+2)\rfloor$ and $0<\delta\le1/2$
will suffice. The case $m=0$ needs no search. Only the empty pair
selection is independent, and its mask can be written in $O(p+1)$
operations. We fix the order of identifiers and of the two legs of
a pair. Enumeration from a mask inspects each position and appends
each passing index, recording its new position at that index if an
inverse list will be needed. The cost is linear in the length of the
mask, including initialization.

\subsection{Matrix products and coordinate changes}\label{ord:products}

\paragraph{Why the shape of a product matters.}
Suppose $z$ rows are stored across $t\ge z$ columns. Replacing $w$
basis columns affects the whole array. We will see that the large
part of the update is a product with just $w$ summands per entry.
Scanning the input and output once costs $O(zt)$, so we want to know
which $w$ permit essentially that cost.

Fix $\eta=\delta/2$ and an integer $k>1/\eta$, for instance
$k=\lfloor2/\delta\rfloor+1$. Then
$\eta+1/(4k)\le\delta$. These choices depend only on $\delta$.
For $z\ge1$ the product of a $z\times w$
matrix by a $w\times t$ matrix is available at the following rates.
The last row interpolates between the first two.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Operations, up to a constant depending on $F,\delta$\\
\midrule
$w\le\lceil\sqrt z\rceil$ & $t z^{1+\eta}$\\
$w\le z$ & $t z^{5/4+\eta}$\\
$w^{2k}\le z^{k+j},\quad 0\le j\le k$ & $t z^{1+\eta+j/(4k)}$\\
\bottomrule
\end{tabular}
\end{center}
The integer identities in Lemma~\ref{ar:form} have shapes
$(h^{2k},h^{2k},h^{k+j})$ in the order rows, output columns,
inner side. We fix one for each $j$. For $j=0$, if the padded
outer side is $h^{2ke}\ge z$, the integer inner side $h^{ke}$
covers even the rounded-up square root. This direct use of the
thin formula does not require the stronger test $w^{2k}\le z^k$
of the last row. The recursive
products, the choice by integer comparisons and the cost of
every slab of $\lfloor t/z\rfloor+1$ slabs, including a possible
empty one, are proved in Section~\ref{ar:execute}. In particular
the thin case permits an update within a factor $O(z^\eta)$ of
a complete scan. Every zero introduced by padding is outside the
original indices of its factor, so it cannot affect the retained
product.

We also use the thin product with arbitrary inner width $w$.
At $z\ge1$ set $H=\lfloor\sqrt{z-1}\rfloor+1=\lceil\sqrt z\rceil$.
An index loop through $1,\ldots,z$ finds $H$ by comparisons of
squares in $O(z)$ operations. Split the inner dimension into
$\lfloor w/H\rfloor+1\le1+w/\sqrt z$ groups of width $H$.
Start with a zero accumulator. In group $l$, local index
$a=0,\ldots,H-1$ reads index $Hl+a$ in both factors if
$Hl+a<w$, and supplies zeros otherwise. Add the product of
the two slices entry by entry. After $l$ groups the accumulator
contains exactly the summands of index below $\min\{Hl,w\}$.
This proves the result even if the last group is empty, in
particular for $w=0$. Copying with guards and adding cost
$O(H(z+t)+zt)=O(zt)$ per group since $H\le z\le t$.
Thus each group takes $O_{F,\delta}(t z^{1+\eta})$ by the
$j=0$ formula.

\paragraph{Elimination and the first coordinate array.}
We use the square option of Lemma~\ref{ar:panel}, with slack
$\eta$ there. On $z$ rows and $t\ge z$ columns this costs
$O_{F,\delta}(t z^{5/4+\eta})$. Only the first $w\le t$ columns
are eligible as pivots. First pad the row count to the next power
of two, allowing equality. Reduce the upper half, clear its pivots in
the lower half, reduce that half, then clear the new pivots in the
upper half. At a single row take the last nonzero eligible
entry if one exists. This is the equal-priority case of that lemma.
Each pivot column is a distinct unit, each row without a pivot
is zero on the eligible columns, and the entire right kernel is
preserved, even on a block appended for later use. Hence the
pivot columns of the input form a basis of its eligible columns.
We will need the indices in the original matrix as well as these
transformed values.

To obtain actual independent row labels of a wide array spanning
its row space within this cost, first use all columns as eligible.
Let $U$ be the list of $d_0\le z$ pivot column labels. Restrict
the \emph{input} to $U$, transpose the resulting $z$ by $d_0$
array, and select pivot columns there. These are the requested
row labels. Indeed a linear combination of input rows which
vanishes on $U$ vanishes everywhere, because the columns in $U$
span all columns. Thus restriction preserves exactly the relations
among rows. For $d_0>0$ the second elimination has $d_0$ rows
and $z$ eligible columns. Its pivot labels select independent
columns spanning that transpose, hence independent original
rows spanning all rows. Both pivot lists are obtained by
scanning one pivot index per row and skipping missing pivots, in
$O(z+d_0)$ time. Gathering and transposing takes $O(z d_0)$.
This gives extra time $O_{F,\delta}(z^2+z d_0^{5/4+\eta})$,
which fits the same bound. If $d_0=0$, all columns are zero
and the empty list suffices without the second elimination.

For a square invertible $A$ of order $z$ apply the same
elimination to $[A\mid\mathrm{Id}]$, eligible only on $A$.
Collecting the transformed rows in pivot order yields
$[\mathrm{Id}\mid A^{-1}]$ by Lemma~\ref{ar:panel}, in
$O_{F,\delta}(z^{9/4+\eta})$ operations. The pivot order and
its inverse are written by a scan.

Let $P$ be the ordinary matrix of $2p$ columns, and let $A$ now
be a completed basis of $m$ columns, selected pairs in order
followed by the remaining singleton units in order. Number
positions from zero. Use the keys $2i+b$ for leg $b\in\{0,1\}$
of pair $i$, and $2p+j$ for singleton $j$. These are distinct
labels even when the entries of two columns happen to agree.
Enumerate the two masks and write each entry of $A$ by a lookup
in $P$ or an index equality test, in $O(n_*m)$ total time.

Extend $P$ to width $n_*$ by adding $m$ zero columns, obtaining
$\bar P$. A singleton key is used for addressing a list, never
to read a singleton vector from this margin. The coordinate
array is $C=A^{-1}\bar P$. Multiplying the inverse just computed
by the padded input costs $O_{F,\delta}(n_* m^{5/4+\eta})$,
which also covers inversion since $m\le n_*$. A retained
singleton already has a known unit column in these coordinates.
A deleted singleton never reenters. Thus no coordinates of
deleted singletons need to be stored. In fact the update below
would also preserve $AC=\bar P$ for any fixed contents of the
margin, with no use of them in deciding the exchange.

The weighted calls admit a less expensive initialization.
In Section~\ref{ord:gadget} the first $k_0$ pairs are the first
$2k_0$ unit columns, in order. The two masks select pairs
$i<k_0$ and singletons $j\ge 2k_0$. Scanning them in increasing
order gives columns $e_0,\ldots,e_{m-1}$ in that order, so
$A=\mathrm{Id}$ and $C=\bar P$, including its zero margin.
This holds even for $k_0=0$ or $2k_0=m$.

To check the conversion cost, use the sizes in
\eqref{ord:dims}, writing $k_0$ for the $k$ of that construction.
Then $k_0=b_0+h_0$, $m=2k_0+t$ and
$p=k_0+a_0+c_0$. Scan the $a_0$ shared-axis records once
to list the $b_0$ row-type axes. For a private key use the
shared-axis index, or $a_0+2g+b$ for bit $b$ of group $g$.
A token is a type bit and either such a key or a physical
address. By the lists in Section~\ref{ord:gadget}, each row
or column token is obtained by an interval test and a bounded
number of index operations and reads. Their preparation and
that of the two ordered masks take $O(n_*)$ operations.
The first $2k_0$ columns of $P$ require only an index test
per entry. Elsewhere two physical tokens request one equality
entry, two private tokens give the indicator of key equality,
and mixed types give zero. Thus $O(n_*m)$ covers the whole
conversion from these data, including the zero margin.
Constructing the equality data themselves is charged in the
weighted algorithm. A truncated call can start from the
array just described, with no inversion. For a full search
the general initialization bound also suffices.

\paragraph{One exchange of width $w$.}
Write $A_+$ for the new completed basis, assumed to use only a
subset of the old singleton units. Its incoming columns therefore
all belong to $P$. Scan the old basis in its own order and record
in $I$ each position whose key is absent from the new masks.
Scan the new basis in its order for keys absent from the old masks
and record these keys in $E$. Each membership test uses one of the
two mask entries indexed by the key's pair or singleton. Since the
two bases have $m$ columns and the same common keys, both lists
have length $w$.

Provisionally put key $E_l$ at position $I_l$, leaving the other
positions unchanged. The resulting list has precisely the new
keys, each once. Invert $I$ on its image by a scan, so the
provisional key at each old position can be read in constant
time. A second scan writes each such key's position in an
inverse list. For position $i$ of $A_+$, looking up its key
now gives its provisional position $\sigma(i)$.
This is a permutation. The lists cost $O(n_*)$ in all.

Append a temporary identity, $\widehat C=[C\mid\mathrm{Id}]$,
so that $A\widehat C=[\bar P\mid A]$. For $w>0$ put
\[
  R=\mathrm{Id}[I,:],\qquad D=\widehat C[:,E]-\mathrm{Id}[:,I],
  \qquad B=\widehat C[I,E],\qquad H=\mathrm{Id}+DR .
\]
The column of $H$ at position $I_l$ is the old-coordinate column
of key $E_l$. All other columns are the corresponding units.
Writing $\Pi[:,i]=e_{\sigma(i)}$, this proves $A_+=AH\Pi$.
Thus $H$ is invertible. Simultaneously reordering the rows and
columns of $H$ to start with $I$ in list order gives
\[
                  \begin{pmatrix} B & 0 \\ \ast & \mathrm{Id} \end{pmatrix}.
\]
In particular $\det H=\det B$, so the inversion test on $B$
succeeds, also when $w=m$. More generally the test would
detect a singular substitution. The two products below may
be charged even on failure, using the auxiliary output of the
test, with no assertion about the resulting coordinates then.

By distinctness of the positions of $I$ we have
$RD=B-\mathrm{Id}$. Therefore
\[
 H(\mathrm{Id}-DB^{-1}R)
 =\mathrm{Id}+D\bigl(\mathrm{Id}-B^{-1}-(B-\mathrm{Id})B^{-1}\bigr)R
 =\mathrm{Id}.
\]
Compute
\[
                 Y=\widehat C-D(B^{-1}\widehat C[I,:])
                     = H^{-1}\widehat C .
\]
Read row $\sigma(i)$ of $Y$ into row $i$ of the new array,
retaining only the first $n_*$ columns. These rows are exactly
those of $\Pi^{-1}Y$ on that range, and
$A_+\Pi^{-1}Y=A\widehat C$. This restores the full invariant
$A_+C_+=\bar P$ for the returned array $C_+$.
For $w=0$ the same reordering of $C$ suffices, with no inversion.

Only the gather lists, $B,D$, the indicated row slice, the
inverse, the two products and the working arrays need be
formed. In particular $H$ and $\Pi$ are for the proof.
The temporary width is $n_*+m\le2n_*$. Writing the identity,
gathering, subtracting and reordering all cost $O(n_*m)$ since
$w\le m$. For $1\le w\le m$ the inversion costs
$O_{F,\delta}(w^{9/4+\eta})$. Including the inner product
$B^{-1}\widehat C[I,:]$ gives $O_{F,\delta}(n_* w^{5/4+\eta})$.
For the outer product choose the smallest $j$ with
$w^{2k}\le m^{k+j}$. The choice exists since $j=k$ works.
It takes only a fixed number of multiplications and comparisons
of individual indices. No data are packed into these powers.
The slab bound is $O_{F,\delta}(n_*m^{1+\eta+j/(4k)})$.
For $j=0$ this is $O_{F,\delta}(n_*m^{1+\delta})$. For $j>0$,
failure at $j-1$ gives
\[
 m^{(j-1)/(4k)}<\frac{\sqrt w}{m^{1/4}},
 \qquad
 m^{1+\eta+j/(4k)}
 \le m^{1+\delta}m^{(j-1)/(4k)}
 < m^{1+\delta}\frac{\sqrt w}{m^{1/4}} .
\]
Also $w^{5/4+\eta}\le\sqrt w\,m^{3/4+\eta}$.
Set $x=w/\sqrt m$. For $x\le1$ we have
$1+\sqrt x\le2(1+x)$, and for $x\ge1$ we have
$1+\sqrt x\le1+x$. Hence the \emph{same} update, with all
auxiliary work included, has time bound
\begin{equation}\label{ord:bend}
 O_{F,\delta}\!\left(n_*m^{1+\delta}
 \min\left\{1+\frac{w}{\sqrt m},\,
             1+\frac{\sqrt{w}}{m^{1/4}}\right\}\right).
\end{equation}
The first expression can also be derived by splitting the
inner dimension into at most $1+w/\sqrt m$ groups of at most
$\lceil\sqrt m\rceil$ columns and summing the thin products.
The common estimate allows us to take
the better bound even after the entire search.

\subsection{Two distances and a comparison lemma}\label{ord:metric}

Write $V(J)$ for the two column labels of every pair in $J$.
A completed selection consists of a pair set $J$ and a set $S$
of separately labelled singleton units such that
\[
 A(J,S)=[\,P[:,V(J)]\mid\mathrm{Id}[:,S]\,],\qquad
                      2|J|+|S|=m
\]
is invertible. The input supplies $(J_0,S_0)$. A move from
$(J,S)$ to $(K,T)$ preserves completion and removes two
singletons, so $T\subseteq S$ and $|S|-|T|=2$. Thus every later
singleton set is a subset of $S_0$. If $a=|J\setminus K|$, then
$|K\setminus J|=a+1$. Define the distance
$\operatorname{dist}(J,K)=|J\triangle K|$, ignoring singleton
labels. The length of a move is this distance $d=2a+1$, and
the number of incoming columns, its exchange width, is
$2(a+1)=d+1\le m$. For arbitrary completed endpoints with
$T\subseteq S$, write $v=|K|-|J|$. Counting the incoming and
departing pairs separately gives
\begin{equation}\label{ord:width}
 2v=|S|-|T|,\qquad
 2|K\setminus J|=\operatorname{dist}(J,K)+v\le 2|K|\le m .
\end{equation}
The distance obeys the triangle inequality because each label
with different endpoint bits must change on at least one of
the two intervening steps.

\begin{lemma}[Endpoint bound]\label{ord:compare}
If $K$ consists of $k>j=|J|$ independent pairs, a move exists.
For the shortest length $d$ at $(J,S)$ and $c=|K\cap J|$,
\[
       (k-j)(d+1)\le 2(k-c),\qquad
       (k-j)d\le |J\mathbin{\triangle}K| .
\]
\end{lemma}
\begin{proof}
Complete $K$ by its own set $T$ of units. While the columns span
a proper subspace, some unit lies outside, since all units span
the space. This proves existence and makes no assumption about
$T\subseteq S$. Apply Lemma~\ref{wt:pieces} to $(J,S)$ and
$(K,T)$. Its proof uses only the paired labels and the
nonsingularity of both completions, so it applies to this
arbitrary matrix $P$ and also to odd $m$.
A piece removing two units and adding none gives a
legal move when exchanged by itself. A piece in the reverse
direction adds two units. All remaining pieces keep the number
of units unchanged. If the first two counts are $f,r$, then
$2(f-r)=|S|-|T|=2(k-j)$, hence $f\ge k-j>0$.
Each forward piece has width at least $d+1$ and all its incoming
labels belong to $V(K\setminus J)$. Disjointness of these sets
of labels gives $(k-j)(d+1)\le f(d+1)\le2(k-c)$.
Subtract $k-j$ from both sides and use
$2(k-c)-(k-j)=k+j-2c=|J\triangle K|$.
\end{proof}

\paragraph{Why an endpoint suffices.}
Absence of a move certifies maximum cardinality even among pair
sets admitting a different singleton completion. After a shortest
move the shortest length cannot decrease. For if that move has
length $d$ and the next has length $e$, Lemma~\ref{ord:compare}
applied at the start with the final pair set gives
$2d\le\operatorname{dist}(J,K)\le d+e$. In particular $e\ge d$.
More generally, for $v$ successive moves of the initial shortest
length $d$, each is shortest and
$vd\le\operatorname{dist}(J,K)\le vd$. No label changes its
membership twice, since a repeated change would give strict
inequality in the triangle bound. Formula~\eqref{ord:width} gives
the combined width $v(d+1)$.

Conversely suppose $(K,T)$ is completed with $T\subseteq S$,
gain $v>0$ and $\operatorname{dist}(J,K)=vd$, and every initial
move has length at least $d$. The comparison lemma supplies a
move, and its shortest length is at most $vd/v=d$. By
\eqref{ord:width} the total incoming width is $v(d+1)$.
In the partition proof the $v$ or more forward pieces have at
least this width between them. Thus there are exactly $v$ such
pieces and each gives a move of length $d$. Exchange any one.
It flips $d$ memberships towards $K$, and its removed units are
outside $T$. The residual gain and distance are $v-1$ and
$(v-1)d$. If $v=1$, equality of the pair sets and inclusion of
$T$ with equal size fix the endpoint. Otherwise the lower bound
$d$ on the next move follows by monotonicity. Reapplying the
argument proves the claim by induction.
The partition can be chosen anew after each move. We have not
assumed that an arbitrary union of the original pieces is a
feasible exchange. This is what lets a batch change its earlier
representatives while certifying just the final endpoint.

\paragraph{Distance from the designated solution.}
The local width uses the distance from the immediately preceding
basis. The cutoff always uses the distance from $J_0$. Consider a
sequence of intervals of shortest moves, each interval having a
single common length. Suppose every interval boundary is within
distance $\ell$ of $J_0$. For an interval of $v$ moves of length
$d$ followed by $a$ further moves in the sequence, compare the
start of that interval to the final basis. The gain is $a+v$.
By Lemma~\ref{ord:compare} and the triangle inequality,
\begin{equation}\label{ord:harmonic}
 (a+v)d\le 2\ell,\qquad
 v(d+1)\le\sum_{i=a+1}^{a+v}\left\lfloor\frac{4\ell}{i}\right\rfloor .
\end{equation}
Indeed, for each such $i$, $d+1\le2d\le4\ell/(a+v)\le4\ell/i$,
and $d+1$ is an integer. Index the moves backwards from the
end. The ranges $a+1,\ldots,a+v$ partition these indices.
For $m\ge1$ the elementary estimate
\begin{equation}\label{ord:dyadic}
 \sum_{i=1}^m\frac1i
 \le \sum_{j=0}^{\lfloor\log_2 m\rfloor}
           \frac{2^j}{2^j}
 =1+\lfloor\log_2 m\rfloor\le 3L(m)
\end{equation}
uses groups $2^j\le i<2^{j+1}$. There are at most $m/2$ moves,
since each deletes two singletons. Hence the total exchange
width is at most $4\ell\sum_{i=1}^m 1/i\le12\ell L(m)$. An empty sequence has zero width.
No intermediate representative needs a distance bound.

\subsection{Equal-length intervals}\label{ord:batch}

Discovery gives both a shortest distance and a move. At a short
distance it may pay to discard this move and find an entire
interval from the same basis. For the general sweep we reproduce
the discovery state by replay up to the same contact. The
following lemma separates the two jobs. Its proof occupies
Section~\ref{full:unweighted}. We explain here how its parts fit
together and give the accounting that will be used by the schedules.
The search and contraction have their origins in~\cite{hi,ump}.

\begin{lemma}[Local search interfaces]\label{ord:local}
In current coordinates a shortest move or a failure certificate
costs $O_{F,\delta}(\mathcal R)$, where
\[
 \mathcal R=n_* m^{1+\delta}L(n_*).
\]
Let $d=2a+1$ be the discovered shortest length. For an integer
$b\ge2$ satisfying
\[
                 (a+1)^2\le m,\qquad (a+1)b^2\le m ,
\]
the algorithm can return a new completed basis $(K,T)$ at cost
$O_{F,\delta}(b\mathcal R)$, including discovery and before
changing coordinates. For some $1\le v\le b^2$, it satisfies
\[
 T\subseteq S,\quad |K|=|J|+v,\quad
 |J\mathbin{\triangle}K|=vd.
\]
If $v<b^2$, every move at $(K,T)$ has length at least $d+1$.
For $d=1$ the assertion also holds with $b=1$.
\end{lemma}

\paragraph{Discovery and the common lower bound.}
Read the $m$ basic rows and just the $2(p-|J|)$ nonbasic
legs from the coordinate array, in time $O(n_*m)$.
Starting at the current singletons, grow a forest through
nonzero contacts of this rectangle, contracting conflicts
and introducing auxiliary pairs. The ordered rules are in
Section~\ref{uw:search}. Proposition~\ref{uw:success} decodes a
successful contact in round $a$, numbered from zero, into a
move of length $2a+1$. Only $0\le a<\lfloor m/2\rfloor$ can
give a shortest move since $2a+2\le m$ is necessary. The failure
sentinel is $m+1$. There are at most
$3(2p)m$ candidate visits. A visit may inspect the mate too.
Proposition~\ref{uw:paidsearch} counts both inspections, all
initializations and numerical updates, forest changes, decoding
and preparation of the reduced state, giving
$O(n_*m L(n_*))=O(\mathcal R)$.

For a fundamental rectangle $C_0$ use the alternating matrix
$\left(\begin{smallmatrix}0&C_0\\-C_0^{\mathsf T}&0\end{smallmatrix}\right)$.
On any exchanged support its Pfaffian is the signed sum of products
over perfect matchings, one on the empty set. All contacts are
bipartite, so this is a signed determinant of the corresponding
minor when the two sides balance and zero otherwise. The argument
by permutation expansion in Section~\ref{uw:frozen} works in
characteristic two.

Freeze the search at the successful contact, including growth
and all mergers so far in that round. On failure use the state
before the next growth scan. In the following certificate $d=2a+1$
where $a$ is the round index at this stop. On success $d$ is
the reported length. On failure $a=\lfloor m/2\rfloor$, so
the certificate uses $d=m+1$ for even $m$ and $d=m$ for odd $m$.
The search reports $m+1$ in both failure cases. Only a success
can trigger a batch.
Lemmas~\ref{uw:levels} and~\ref{uw:reduce} justify the following
construction. It gives integer levels $f_x$, positive integer
weights $q_H$ on retained cuts and deadlines
\[
 D(x,y)=d-2\sum_{H\ni x,y}q_H .
\]
A nonzero contact $xy$ has $f_x+f_y-D(x,y)\ge0$. On a real pair
the same expression is one and on an auxiliary pair it is zero.
Singletons have level zero and are outside all cuts. Each retained
cut splits exactly one mandatory auxiliary pair and no real pair.
Adjoin all mandatory axes once. Eliminating them restores the
original exchange test, up to a nonzero factor.

For a support of $\ell$ real pairs and $2s$ singletons take a
nonzero matching term $Q$ on the extended support. Write
$\partial_Q H$ for its edges crossing $H$. Then
\begin{equation}\label{ord:slack}
 \ell-sd =
 \sum_{xy\in Q}\bigl(f_x+f_y-D(x,y)\bigr)
 +\sum_H q_H\bigl(|\partial_Q H|-1\bigr).
\end{equation}
Indeed sum $2f_x-d+2\sum_{H\ni x}q_H$ over the extended support.
The prescribed real pairs give $2\ell$, the auxiliary pairs
$2\sum_Hq_H$ and the singletons $-2sd$. Each matching edge
gives twice its slack $f_x+f_y-D(x,y)$ plus twice the total
weight of the cuts it crosses. Equating the two counts over the
integers gives \eqref{ord:slack}. Each cut
meets the support in an odd number of axes, so at least one
edge crosses it. Both sums are thus nonnegative. Every
nonsingular exchange has a nonzero term, so $\ell\ge sd$
(Proposition~\ref{uw:slack}). For $s=1$ this proves shortest
length on success, and absence of a move on failure, since
then $d+1=2\lfloor m/2\rfloor+2>m$. At equality $\ell=sd$
all contributing terms use only tight contacts and cross every
cut exactly once.

\paragraph{Length one.}
Test unselected pairs in a fixed order modulo the span of the
selected pairs. Rank two on the remaining singleton coordinates
allows two scalar pivots. A failed independence test remains a
failure in every further quotient. The scan accepts at most $b^2$
pairs. It records two pivots per success and applies the pending
pivots to the next two test columns. When the log reaches $2b$
pivots it updates the table by products. Thus there are at most
$b$ such updates. Each has inner width at most $2b\le2\sqrt m$,
and testing the columns takes $O(n_*mb)$ scalar operations in all.
If fewer than $b^2$ pairs were accepted, there is no remaining
length-one move. The previously found witness rules out an empty
interval.

\paragraph{Length three.}
There is no length-one move, so each unselected pair projects to
rank at most one on the singleton rows. Make an invertible change
of its two columns so that one column vanishes there. For each
selected pair $i$, take the negatives of the two entries of
that vanishing column on the rows of $i$. Call this its low vector at $i$. The high
vector consists of the other column on the singleton rows.
Replacing $i$ by $j,k$ and removing two units gives a block
triangular four-by-four exchange minor. It is nonsingular exactly
when the two low vectors at $i$ and the two high vectors on the
chosen rows both have nonzero two-by-two determinant.

The program sweeps the selected pairs in their entry order.
At each centre it seeks two candidates with nonzero high
vectors and independent low vectors. If their high vectors
are proportional, look for a candidate with nonzero low vector
and high vector outside that common direction. Its low vector
cannot be proportional to both original low vectors, so it
works with at least one of them. This gives a complete test.
Equal class labels on nonzero high vectors certify proportionality.
Different labels still require a test. Each
success updates the two tables, clears the departing pair and the
two consumed units, and sets the two new pair flags.

For $v$ accepted centres the same triangular factorization holds
with two blocks of size $2v$ by \eqref{uw:third}. Thus only
their Schur complements need to be updated. Any further move
of length at most three can only use fresh pairs and an unused
entry centre, since its distance from the original solution
must be at least $3(v+1)$ by Lemma~\ref{ord:compare}, and any
repeated label would give less. Old failures persist by
Lemma~\ref{uw:classes} applied to these two tables. Consequently a completed sweep
below the cap has exhausted length three.

These two short sweeps are proved in Section~\ref{uw:short}.
For length three the failure of a high-direction test merges
a label into the reference class, except for at most the
reference label itself at each centre. Hence at most $p+2|J|$
whole-column tests occur, and the first-nonzero cursors advance
at most $mp$ times. There are $O(n_*m)$ probes overall. With
$O(b)$ cost per pending entry and a bulk update every $b$
successes as in Section~\ref{uw:bounds}, the time is
$O_{F,\delta}(b n_*m^{1+\delta})$ in both cases.

\paragraph{Odd length at least five.}
The one-crossing condition in \eqref{ord:slack} turns the interior
of a cut into a vector. Its coordinate at an exposed axis is the
signed sum of internal matchings leaving just that axis exposed.
For fixed choices elsewhere the contracted test is linear in this
vector (Lemma~\ref{uw:contract}). For each cut and each possible
number of real pairs, keep a list of genuine subsets with vectors
spanning all possible responses. If the current functional is
nonzero on some response, it is nonzero on some listed one.
Substitute one child at a time, fixing the preceding choices
before the next substitution. Sections~\ref{uw:menu}
and~\ref{uw:generation} prove that these lists can indeed be
constructed from the leaves upwards. The sparse forest in
Section~\ref{uw:forest} and the basis selection of
Lemma~\ref{uw:ratio} are used to achieve the preparation time
$O(n_*m L(n_*))$ of \eqref{uw:preparation}.

The lists are represented by chains of two-ended records.
A nonzero selection in a child uses one record at every stage
of a prefix. Only its last record determines the real subset
(Lemma~\ref{uw:prefix}). A trial adds $d$ fresh records and
two fresh singletons, testing the new positions in the current
Schur complement. By \eqref{uw:schur} this is exactly the
invertibility test on the combined positions before elimination. A history of $v$ successes reads
back to a completed basis of gain $v$ at distance $vd$.
Conversely suppose another move of length $d$ is possible.
If $U$ is the current set of flipped real pairs and $V$ the
further move, then
\[
 (v+1)d\le|U\triangle V|=vd+d-2|U\cap V|\le(v+1)d .
\]
The first inequality is Lemma~\ref{ord:compare}. Thus the two
supports are disjoint and the combined test is at equality.
Retain the records already used. In each growing child substitute
a listed response for the new size and fill intervening stages,
as in Lemma~\ref{uw:trial}. This gives an actual successful
trial. Earlier representatives of real pairs may change during
this operation. The endpoint converse in Section~\ref{ord:metric}
then supplies the required path of shortest moves.

Index the positions by grades $0,\ldots,d$. Contacts join
grades summing to $d$ and the ends of each record sum to
$d+1$. The Schur updates preserve complementary grades by
Section~\ref{uw:panels}. In a successful trial let $c_i$
count new positions at grade $i$. The two new singletons give
$c_0=2$. A nonzero matching and the record pairing give
$c_i=c_{d-i}=c_{i+1}$ for $0\le i<d$. Thus every grade has
two new positions. Reversing the column grades separates the
test into two-by-two minors, one for each pair of complementary
grades. A Schur update on a successful minor subtracts a
two-column by two-row product as in \eqref{uw:update}.

Identify the ends of intermediate records to put these minors
in $a+1$ adjacent tables, from the singletons to a list of
disjoint centres. We give the sweep in
Sections~\ref{uw:panels} and~\ref{uw:scan}. At each centre it
tests whether two independent directions can be traced down
all the tables. A success pivots the two positions at every
grade. A failed centre stays closed after pivots by
Lemma~\ref{uw:classes}. A full sweep therefore excludes every
remaining trial. Stop early at $b^2$ successes. The original
pair and unused-unit masks are recovered as in
Section~\ref{uw:bounds}.

For the table dimensions $x_i,y_i$ put
\[
 l_i=\max\{x_i,y_i,2b^2\},\qquad
 h_i=\max\{\min(x_i,y_i),b^2\}.
\]
The two side totals of positions are at most $5n_*$ each
and one is at most $5m$. The tables alternate sides and count
no ordered pair of positions twice. Thus
\eqref{uw:area} and \eqref{uw:long} give
\begin{align*}
 \sum_i(l_i+1)&\le10n_*+(a+1)(2b^2+1)\le13n_*\le32n_*,\\
 \sum_i x_i y_i&\le25n_*m\le30n_*m,\qquad h_i\le6m .
\end{align*}
Formula~\eqref{uw:visits} gives at most $324n_*m$ visits
including failures.
A pending entry costs $O(b)$ and cursor displacements sum to at
most the area. Each success needs $O(b\sum_i(l_i+1))$ additional
work to record its pivots. Over $b^2$ successes this is
$O(b^3n_*)=O(bmn_*)$. Every $b$ successes, the pending inner
width $2b$ requires at most three groups of width
$\lceil\sqrt{h_i}\rceil$, counting a possible empty last group.
The thin products of Section~\ref{ord:products} cost in total,
per bulk update, at most a constant times
\[
 \sum_i l_i h_i^{1+\delta}
 \le (6m)^\delta\sum_i\bigl(x_i y_i+2b^2 l_i\bigr)
 =O_\delta(n_*m^{1+\delta}).
\]
Indeed $h_i\le 2b^2$ whenever either side is padded. There are
at most $b$ updates. The costs of the sweep and decoding,
together with those of discovery and preparation,
are therefore covered by Lemma~\ref{ord:local}. In particular
they require no condition $b^3\le m$.

\subsection{From an interval to a bounded call}\label{ord:cost}

A call has one designated completion $(J_0,S_0)$, fixed throughout
that call. Denote the returned completion by $(J_{\rm out},S_{\rm out})$
and its gain by $g=|J_{\rm out}|-|J_0|$. Put
\begin{equation}\label{ord:rate}
 \Lambda=NM^\delta L(N)^2,\qquad
 \mathcal R L(m)=n_*m^{1+\delta}L(n_*)L(m)\le m\Lambda .
\end{equation}
The inequality uses $m\le M$ and $m\le n_*\le N$. In this
subsection a coefficient $c$ means time $O_{F,\delta}(c\Lambda)$.
For a fixed cutoff multiplier $\kappa$ the implicit constant may
also depend on $\kappa$.

\begin{proposition}[Ordinary calls]\label{ord:calls}
Given a completed basis and its coordinate array, for every positive
integer cutoff $L_0$ the following deterministic procedures terminate.
They return a completed selection with
\[
\begin{gathered}
 S_{\rm out}\subseteq S_0,\qquad 2g=|S_0|-|S_{\rm out}|,\\
 g=0\ \Longrightarrow\ (J_{\rm out},S_{\rm out})=(J_0,S_0).
\end{gathered}
\]
Either $J_{\rm out}$ has maximum cardinality or
$\operatorname{dist}(J_0,J_{\rm out})\ge L_0$ and $g>0$.
Cutoff $m$ always gives a maximum. The coefficients are as follows.
\begin{enumerate}
\item The cube-root schedule has coefficient $m^{4/3}+L_0m^{2/3}$,
hence $M^{4/3}$ for $L_0\le\kappa M^{2/3}$ and $M^{5/3}$ for a full call.
\item The square-root schedule with full cutoff has coefficient $M^{3/2}$.
\item Taking a single shortest move per success has coefficient
$(1+g)m+L_0\sqrt m$, hence $M^{7/6}+gM$ for $L_0\le\kappa M^{2/3}$.
\item A further complete procedure using a fresh conversion at
each test has coefficient $(g+1)M^{5/4}$. It also works with no
initial coordinate array.
\end{enumerate}
All four bounds include building the initial coordinate array
from the designated unit data of Section~\ref{ord:products}.
\end{proposition}

\begin{proof}
We first prove correctness of the common loop and then count its
searches and coordinate changes separately.

\paragraph{The schedules and one proposal.}
In the first three cases choose a capacity $P_0$ at entry.
Use respectively
\[
 P_0=\lfloor m^{1/3}\rfloor,\qquad
 P_0=\lfloor\sqrt m\rfloor,\qquad P_0=1.
\]
Each satisfies $1\le P_0$ and $P_0^2\le m$. Integer roots can
be computed by scanning $i=1,\ldots,m$ and retaining the last
$i$ with $i^3\le m$ or $i^2\le m$ as appropriate. The $O(m)$
comparisons, index operations and fixed powers fit one
$\mathcal R$. This bound even allows recomputation on each
active iteration.

A proposal starts with one discovery from Lemma~\ref{ord:local}.
If it fails, translate the sentinel $m+1$ to the triple consisting
of length zero, gain zero and the current answer. This is a
maximum by Lemma~\ref{ord:compare}. On success let $d=2a+1$
be the shortest length and compute
\begin{equation}\label{ord:capacity}
                   b=\max\{1,\lfloor P_0/d\rfloor\}.
\end{equation}

\begin{itemize}
\item The cube-root procedure
uses the length-one scan when $d=1$, even for $b=1$.
If $d>1$ and $b=1$, it takes the discovered move.
\item The square-root procedure
takes the discovered move whenever $b=1$.
\item Both use the same three sweeps of Section~\ref{ord:batch}
for $b\ge2$, distinguished by $d=1$, $d=3$ and $d\ge5$.
\item The single-move procedure always
takes the discovered move.
\end{itemize}
For $b\ge2$, $db\le P_0$ and $a+1\le d$, so
\[
 (a+1)^2\le d^2\le d^2 b^2\le P_0^2\le m,\qquad
 (a+1)b^2\le d^2b^2\le m .
\]
These are both hypotheses of Lemma~\ref{ord:local}. In
particular the square-root schedule can use the length-three
and general sweeps even if $b^3>m$. When $b=1$ the only sweep
used by either schedule is the cube-root length-one scan,
covered by the last clause of that lemma. The lemma and the
endpoint argument in Section~\ref{ord:metric} therefore give
an interval of $v$ shortest moves of length $d$, with
$1\le v\le b^2$. Every such interval satisfies
\[
       v\ge b^2\quad\text{or}\quad
       d'\ge d+1\quad\text{for every next move length }d'.
\]
It follows from the exhaustion guarantee. When $b=1$, $v=1$
already gives the first alternative. Thus this property holds
on the first proposal as well as all later ones. Each successful
proposal costs $O_{F,\delta}(b\mathcal R)$, even if the discovered
witness is discarded. Failure costs $O_{F,\delta}(\mathcal R)$.

\paragraph{The outer loop.}
Keep a halt bit, a current completion with its coordinate array,
and an answer. Start with the bit clear and both completions equal
to $(J_0,S_0)$. Make $m$ iterations. If halted, retain the state.
Otherwise form a proposal. From the proposed pair mask $K$ compute
\[
 \rho=\sum_{j=1}^p {\bf1}\{ {\bf1}\{j\in K\}
                          \ne {\bf1}\{j\in J_0\}\}
       =\operatorname{dist}(J_0,K).
\]
This takes $O(p+1)$ reads, comparisons, additions and index
operations. Record the proposal as the answer. On failure or
$\rho\ge L_0$, set the halt bit and leave the current completion
and its coordinates untouched. Otherwise change the current
basis to the proposed one by Section~\ref{ord:products}, of width
$w=v(d+1)$ by \eqref{ord:width}. Call just these latter
intervals \emph{reflected}.

Inductively the current completion is reached by all reflected
intervals so far. Its coordinate array is exact. Each reflected
boundary has distance less than $L_0$ from $J_0$, including the
initial boundary since $L_0>0$. If still active after $i$
iterations, the number of selected pairs is at least $|J_0|+i$.
For $i=m$ this contradicts $2|J|\le m$ since $m>0$. Hence a
terminal proposal occurs. Failure leaves a maximum. A cutoff
crossing leaves a completed answer including the entire last
interval, possibly overshooting $L_0$. No restriction on its
width follows from the cutoff. All successful proposals gain at
least one pair and delete twice as many singletons as their gain.
This gives every stated condition on the result, including the
unchanged answer for zero gain. In fact for positive gain
\eqref{ord:width} at the designated solution gives
$\rho\le m-g<m$. For zero gain $\rho=0$. Hence a cutoff at
least $m$ cannot be crossed and the result must be maximum.

\paragraph{Accounting for the reflected intervals.}
Write
\[
       Q=\sum_{\rm reflected} b,\qquad
       T=\sum_{\rm reflected} v(d+1).
\]
For any common bound $\ell$ on the distances of their boundaries,
\eqref{ord:harmonic} and \eqref{ord:dyadic} give
$T\le12\ell L(m)$. We can always use
$\ell=\min(L_0,m)$. For a full interval $v\ge b^2$ and
$\lfloor P_0/d\rfloor\le b$ imply
\[
 P_0<d(b+1)\le2db,\qquad
 P_0 b\le2db^2\le2v(d+1),\qquad b\le v.
\]
This includes $d>P_0$ since then $b=1$. For an underfull
interval $1\le v<b^2$, so $b>1$ and $b=\lfloor P_0/d\rfloor$.
The next shortest length, if any, is at least $d+1$, and all
later ones are at least as large. Underfull intervals therefore
have distinct $d$. Their contribution to $Q$ is bounded by
$P_0\sum_{d=1}^m1/d\le3P_0L(m)$. Summing full and underfull
charges separately, and using that the reflected gain is at
most $g$, gives
\begin{equation}\label{ord:tour}
 \begin{aligned}
  T&\le12\ell L(m),\\
  P_0 Q&\le2T+3P_0^2 L(m)
         \le (24\ell+3P_0^2)L(m),\\
  Q&\le g+3P_0L(m).
 \end{aligned}
\end{equation}

\paragraph{The ledger.}
Count work in units of $\mathcal R$, increasing a single outer
constant to cover the finitely many local procedures. Each
reflected proposal costs at most $b$ units for discovery, any
batch and the mask operations. Its basis change costs at most
$1+w/\sqrt m$ units by \eqref{ord:bend}. There are at most
$Q$ such changes because $b\ge1$. The last proposal costs at
most $P_0$ units since $1\le b\le P_0$ on success and a single
discovery suffices on failure. It incurs no coordinate change.
The loop tests, including inert iterations, take $O(m)$
operations. Entry lists, initial and final masks, and counters
take $O(n_*m)$, including an initial unit array if needed.
These two terms each fit one unit. Altogether the time is
at most a constant times
\begin{equation}\label{ord:ledger}
 \mathcal R\,\mathcal B,\qquad
 \mathcal B=2+2P_0+2Q+\frac{T}{\sqrt m}.
\end{equation}
In more detail, after $i$ iterations write $Q_i,T_i$ for the
reflected totals and $z_i$ for the halt bit, as an integer.
Apart from the two initial and loop allowances, the partial
cost in our units is at most $2Q_i+T_i/\sqrt m+P_0z_i$.
This holds at zero. A reflected step adds at most
$b+1+w/\sqrt m\le 2b+w/\sqrt m$, exactly covered by the new
totals. A terminal step sets the bit once, and all later steps
are inert. This proves \eqref{ord:ledger}, even with $P_0$
to spare. In particular the terminal proposal is counted once.
There is no factor $b^2$ for searching within an interval
and no coordinate change for the unreflected proposal.

\paragraph{Cube root.}
Let $P_0=\lfloor m^{1/3}\rfloor$. Then
$m^{1/3}/2\le P_0\le m^{1/3}$, since
$m^{1/3}<P_0+1\le2P_0$. Substitution of \eqref{ord:tour} gives
\begin{align*}
 \mathcal B
 &\le 2+2P_0+
       \left(\frac{48\ell}{P_0}+6P_0+
                        \frac{12\ell}{\sqrt m}\right)L(m)\\
 &\le \left(10m^{1/3}
             +\frac{96\ell}{m^{1/3}}+\frac{12\ell}{\sqrt m}\right)L(m)\\
 &\le \left(10m^{1/3}+108\ell m^{-1/3}\right)L(m),\\
 \mathcal R\,\mathcal B
 &\le \left(10m^{4/3}+108\ell m^{2/3}\right)\Lambda .
\end{align*}
The last line uses \eqref{ord:rate}. For
$\ell\le L_0\le\kappa M^{2/3}$ the two terms sum to at most
$(10+108\kappa)M^{4/3}$ in coefficient, even when $L_0>m$.
For a complete run use $\ell=m$, giving
$10m^{4/3}+108m^{5/3}\le118M^{5/3}$.

\paragraph{Square root.}
Let $P_0=\lfloor\sqrt m\rfloor$ and $L_0=m$. Now
$P_0^2\le m<4P_0^2$ and $P_0/\sqrt m\le1$. Multiply
\eqref{ord:ledger} by $P_0$ after removing $\mathcal R$. Then
\begin{align*}
 P_0\mathcal B
 &\le 2P_0+2P_0^2+(48m+6P_0^2)L(m)+12mL(m)\\
 &\le(4+192+6+48)P_0^2L(m)=250P_0^2 L(m),\\
 \mathcal R\,\mathcal B
 &\le250\mathcal R\sqrt m L(m)\le250M^{3/2}\Lambda .
\end{align*}
The weighted procedure uses this schedule on a measured restart,
as described below.

\paragraph{One move per proposal.}
For $P_0=1$, $b=v=1$ on each success and $Q\le g$ even
if the last success was unreflected. Therefore
\begin{align*}
 \mathcal R\,\mathcal B
 &\le \mathcal R\left(4+2g+\frac{12\ell L(m)}{\sqrt m}\right)
 \le \left((4+2g)m+12\ell\sqrt m\right)\Lambda,\\
 \ell\le\kappa M^{2/3}
 &\quad\Longrightarrow\quad
 (4+2g)m+12\ell\sqrt m
 \le (4+12\kappa)M^{7/6}+2gM .
\end{align*}
Here $2/3+1/2=7/6$ and $M\ge1$. In particular the bound
scales with the returned gain, even on the first active call.

\paragraph{Direct search to completion.}
The lower band uses a different implementation. Reconstruct coordinates for the
current completion, discover a shortest move, and if successful
start again with that move's endpoint. Return the current answer
on failure. The quantity $m-|J|$ strictly decreases by one on
each success, so the procedure terminates. Completion and
singleton inclusion are preserved, and the final failure
certifies a maximum. There are $g$ successes and one final
failure. A single test, including construction of the completion
matrix, its inverse, conversion of all pair columns, the discovery,
the branch and reading the two new masks, takes time bounded by
a constant times
\[
 n_*m^{5/4+\eta}+\mathcal R+n_*+m
 \le \left(m^{5/4}+3m\right)\Lambda
 \le 4 M^{5/4}\Lambda .
\]
Here $\eta\le\delta$ and $\Lambda\ge N$. This gives the last
coefficient. A constant number of evaluations of a test, for
instance once for the decision and once for an accepted result,
has the same bound. This charge includes the case $g=0$.

\paragraph{Initial data.}
In any of the first three procedures, starting with arbitrary
raw columns and a specified completion costs at most another
$O_{F,\delta}(m^{5/4}\Lambda)$ for the first conversion.
This fits the cube-root and full square-root bounds since
$5/4<4/3<3/2$. For the bounded single-move procedure we
use the initial coordinate array or the designated unit data,
whose cost is $O(n_*m)=O(m\Lambda)$, as is required to
obtain the smaller exponent $7/6$. At the very first equality
table in Section~\ref{sec:bands}, take all singleton units and
no pairs and use the complete cube-root procedure. Writing the table and these
masks costs $O(n_*m)$ beyond forming the equality entries.
Even a generic first conversion in this call fits the
$M^{5/3}$ coefficient.
\end{proof}

\begin{corollary}[A single direct search]\label{ord:direct}
If the designated basis consists of the ordered unit columns and
there are exactly two singletons, one search returns a shortest
completion consuming both of them or certifies that no completion
consumes them. Including preparation from the row and column
tokens and reading back the masks, its cost is $O(n_*mL(n_*))$.
\end{corollary}
\begin{proof}
Every completion consuming the two singletons has exactly one
more pair, since $2|J_0|+2=m$. It is itself a move in the
sense of Section~\ref{ord:metric}, without any restriction on
how many pairs depart. Conversely any move uses both singletons.
So in this case we need the actual witness of shortest length
from Proposition~\ref{uw:paidsearch}. We do not replace it by a
batch. One scan writes the ordered lists and their inverse indices
in $O(n_*)$ operations. Section~\ref{ord:products} constructs
the coordinate array from the token data in $O(n_*m)$ time.
A search from that array takes $O(n_*mL(n_*))$, and one
scan of the returned masks takes $O(n_*)$. We never convert
to the output basis. Since $m\ge2$ and $L(n_*)\ge1$, the sum
is within the stated bound. This is the use in
Section~\ref{rc:select}, including a search on just one of
the rectangles of Section~\ref{rc:cost}.
\end{proof}
\paragraph{Charging by the attained radius.}
For later use, a smaller $\ell$ in \eqref{ord:tour} is allowed
whenever it justifies the \emph{same} two totals $Q,T$. Fix the last reflected completion,
meaning the input if nothing was reflected. For an integer
radius $r\ge0$, consider all chains from the designated
completion to that fixed completion. Each link is a nonempty
interval of shortest moves of one length $d$ with $b$ given by
\eqref{ord:capacity}, and is either full ($v\ge b^2$) or
excludes another move of that length. All link boundaries must
be within distance $r$ of $J_0$. The empty chain is allowed at
the designated completion. Denote the set of pairs of totals
$\big(\sum b,\sum v(d+1)\big)$ thus certified by $\mathcal C_r$.
Define
\[
                  R=\min\{r\ge0:\ \mathcal C_{L_0}\subseteq\mathcal C_r\}.
\]
This minimum over integers exists because $L_0$ works. Also
$R\le m$ since every distance between independent pair sets
is at most $m$. The executed reflected chain puts
$(Q,T)$ in $\mathcal C_{L_0}$, hence in $\mathcal C_R$.
Take a chain witnessing the latter membership. Its initial
and final completions are fixed, so its gain is exactly the
reflected gain of the execution, at most $g$. Within a link
of this chain, monotonicity of shortest lengths makes the
end condition for an underfull link equivalent to the lower
bound $d+1$ at its endpoint. Thus \eqref{ord:harmonic} and
the argument for full and underfull intervals apply unchanged,
also for links with $v>b^2$. This proves \eqref{ord:tour}
with $\ell=R$ for the actual $Q,T$. Only the bounds on those
totals have been transferred. The cost being estimated is still
that of the executed proposals, including their terminal proposal.
Neither $R$ nor an alternative chain is required during execution.
The distance of the terminal answer alone would not justify
this substitution.

\paragraph{Tilting the update cost.}
The second part of \eqref{ord:bend} gives another estimate for
the same execution. For any real $H>0$ and each width $w$,
\[
 \frac{\sqrt w}{m^{1/4}}
 \le H+\frac{w}{\sqrt m\,H}.
\]
Indeed if the left side exceeds $H$, its square divided by $H$
is larger still. Summing this estimate for the reflected
updates, with at most $Q$ updates and total width $T$, replaces
$\mathcal B$ in \eqref{ord:ledger} by
\[
       \mathcal B_H=2+2P_0+Q+Q(1+H)+\frac{T}{\sqrt m\,H}.
\]
Here $H$ is only an analysis parameter.
For $H\ge1$, $Q\le g+3P_0L(m)$ and $T\le12mL(m)$ give
\begin{equation}\label{ord:tilted}
 \begin{aligned}
 \mathcal B_H
 &\le 4P_0 H L(m)+3H(g+3P_0L(m))
                      +12\sqrt m\,L(m)/H\\
 &\le (13P_0H+3gH+12\sqrt m/H)L(m).
 \end{aligned}
\end{equation}

\paragraph{Substitution of the band sizes.}
Use $M=u^{12}$ with integer $u\ge1$ as in
Section~\ref{sec:bands}. Let $s=|S_0|$ for this particular
ordinary invocation. We have $s\le m$ and $2g\le s$. In a
full or truncated single-move or cube-root execution with a
designated unit start the linear ledger with $\ell=R$ already
gives the following coefficients, respectively,
\begin{equation}\label{ord:lift}
 \begin{aligned}
  C_{\rm mid}(R,g)&=\max\{u^{14},Ru^6,g u^{12}\},\\
  C_{\rm high}(R)&=\max\{u^{16},Ru^8\}.
 \end{aligned}
\end{equation}
In fact substitute $m\le u^{12}$ and $\sqrt m\le u^6$ in
the single-move estimate to get
$(4+2g)m+12R\sqrt m\le18 C_{\rm mid}(R,g)$.
In the cube-root estimate use $m^{4/3}\le u^{16}$ and
$m^{2/3}\le u^8$ to get
$10m^{4/3}+108Rm^{2/3}\le118 C_{\rm high}(R)$.

The tilted ledger gives gain-dependent alternatives. Take
$j=6$ for a single-move execution and $j=8$ for a cube-root
execution. Define
\begin{equation}\label{ord:slot}
 A_j=\min\{u^9,\max\{u^j,s\}\},\qquad
 S_j(g)=A_j u^9+g\left\lfloor\frac{u^{21}}{A_j}\right\rfloor .
\end{equation}
Then $u^j\le A_j\le u^9$. Take $H=u^9/A_j\ge1$ in
\eqref{ord:tilted}. We have $P_0u^{12}\le A_j^2$, since for
$j=6$ this is $u^{12}\le A_6^2$ and for $j=8$ we have
$P_0\le m^{1/3}\le u^4$. The three terms, after multiplication
by $m$ as in \eqref{ord:rate}, satisfy
\begin{align*}
 mP_0H&\le P_0u^{12}u^9/A_j\le A_j u^9,\\
 mgH&\le g u^{21}/A_j\le 2g\lfloor u^{21}/A_j\rfloor,\\
 m\sqrt m/H&\le u^{18}A_j/u^9=A_j u^9.
\end{align*}
The floor estimate uses $x=u^{21}/A_j\ge1$, hence
$x<\lfloor x\rfloor+1\le2\lfloor x\rfloor$. This gives
$\mathcal R\mathcal B_H\le25 S_j(g)\Lambda$, since $13+12=25$
and $3\cdot2\le25$. The two ledgers bound the same calculation,
so the minimum of its coefficient in \eqref{ord:lift} and
$S_j(g)$ is valid, after increasing the common constant if needed.
This use of the observed gain requires no preliminary search.

\paragraph{Which routine is called.}
Let $B=u^8$, $T_0=u^5$, and $L_*=\kappa B$ with fixed
positive integer $\kappa$. On a request allowing interruption
let $\tau$ be the routing parameter supplied by the caller.
It need not equal the actual singleton count $s$. Use the
following choices and coefficients.
\begin{equation}\label{ord:fees}
\begin{array}{c|c|c}
 \text{condition}&\text{procedure}&\operatorname{fee}(\tau,g)\\ \hline
 \tau>B &\text{cube root, cutoff } L_* & u^{16}\\
 T_0\le\tau\le B &\text{single moves, cutoff } L_* & u^{14}+g u^{12}\\
 \tau<T_0 &\text{direct search to completion} & (g+1)u^{15}
\end{array}
\end{equation}
Indeed $M^{2/3}=u^8$, $M^{4/3}=u^{16}$, $M^{7/6}=u^{14}$
and $M^{5/4}=u^{15}$, so this is Proposition~\ref{ord:calls}.
Equivalently, for the three rows the respective time bounds are
\[
\begin{aligned}
   t_{\rm high}&\soft NM^{4/3},\\
   t_{\rm mid}&\soft N(M^{7/6}+gM),\\
   t_{\rm low}&\soft N(g+1)M^{5/4}.
\end{aligned}
\]
All three coefficients dominate $u^{12}=M$. They thus include
construction of the initial unit array in $O(n_*m)$ time,
reading the answer and computing $g$ and the distance by
scans in $O(n_*)$, and the comparisons on the routing fields.
In the side loops the given stage-entry parameter can be held
fixed on retries. The middle loop can always supply $\tau=B$,
including on a pending retry. Neither practice changes the
proof of any bound since no condition on $s$ was used in
\eqref{ord:fees}. The work of the subsequent change of the
weighted dictionary is separate.

\paragraph{An exhaustive request.}
The following version first tries an inexpensive result and
reruns only when necessary to certify maximality by the stated
criteria. Both the choice of procedure and its accounting will
use the actual $s$. Every run starts from the same designated
basis. Thus discarded results contribute work but no gain to
the next run. The original input and the designated masks are
kept, or regenerated from the entry data within the same cost.
\begin{enumerate}
\item Run \eqref{ord:fees} with $\tau=s$. Call its gain $g_1$
and measured distance $\rho_1$. If $s<T_0$, this is a maximum
by direct search. If $s\ge T_0$ and $\rho_1<L_*$, the bounded
guarantee also forces a maximum. In either case return this
answer. Otherwise discard it and go to the appropriate case
below.
\item For $T_0\le s\le B$, run the single-move procedure with
cutoff $m$ and return its answer.
\item For $B<s\le u^9$, run the cube-root procedure with cutoff
$m$ and return its answer.
\item For $s>u^9$, run the cube-root procedure with cutoff
$D'=\min(m,su)$, measuring its answer distance $\rho_2$.
If $\rho_2<D'$, return this answer. Otherwise discard it and
run the square-root procedure with cutoff $m$ from the
designated basis. Return its answer.
\end{enumerate}

Every branch returns a maximum by Proposition~\ref{ord:calls},
including the case $\rho_2<D'$. There are at most three runs,
all terminating. To verify the total coefficient first put
$F_1=\operatorname{fee}(s,g_1)$. Then $F_1\le u^{20}$. For the upper case this
follows from $u^{16}\le u^{20}$. For the lower case
$g_1+1\le s+1\le u^5$, giving $(g_1+1)u^{15}\le u^{20}$.
In the middle case $2g_1\le s\le u^8$. For $u\ge2$,
\[
 2u^{14}\le u^6u^{14}=u^{20},\qquad
 2g_1u^{12}\le u^8u^{12}=u^{20},
 \qquad u^{14}+g_1u^{12}\le u^{20}.
\]
For $u=1$ the middle case has $s\le1$ and $g_1=0$.
This proves the claim even for the smallest scale.

For the rerun, let $g_2$ be the gain of the answer it ultimately
returns. Use $R$ for the accounting radius of the second run,
including when its answer is subsequently discarded.
\begin{itemize}
\item For $T_0\le s\le B$, a coefficient is
\[
 C_2=\min\{C_{\rm mid}(R,g_2),S_6(g_2)\}
 \le\max\{u^{18},g_2u^{12}\}\le u^{20}.
\]
Indeed $R\le m\le u^{12}$ so $Ru^6\le u^{18}$, and
$g_2\le s\le u^8$ here.
\item For $B<s\le u^9$, the corresponding coefficient is
\[
 C_2=\min\{C_{\rm high}(R),S_8(g_2)\}
 \le\max\{u^{16},u^{12}u^8\}=u^{20}.
\]
\item For $s>u^9$, the second cutoff $D'$ is allowed to exceed
$\kappa B$. Take
\[
 R'=\max\{R,\min(D',\rho_2)\},\qquad
 C_2=C_{\rm high}(R')\le u^{20}.
\]
Indeed $R\le D'$, so $R\le R'\le D'\le u^{12}$. This coefficient
covers the second run by \eqref{ord:lift}. If $\rho_2\ge D'$,
then $D'\le\rho_2<m$ by the strict distance bound at exit.
Consequently $R'=D'=su$ and $s>u^9$ gives
\[
    M^{3/2}=u^{18}=u^{10}u^8<su\,u^8=R'u^8\le C_2 .
\]
Thus on the measured crossing the complete square-root run
fits the same coefficient as well, after adding the two
constant factors. The scan measuring $\rho_2$ takes $O(n_*)$.
\end{itemize}

A single coefficient for the exhaustive request is $F_1$ on
the first return and $\max(F_1,C_2)$ on a rerun. Indeed
$F_1+C_2\le2\max(F_1,C_2)$, explicitly paying for the discarded
first answer. To record just the extra charge,
write $[x]_+=\max(0,x)$ and take
$C_{\rm cap}=\max\{u^{18},g_2u^{12}\}$ in the first rerun
case and $C_{\rm cap}=u^{20}$ in the others. We have just
proved $C_2\le C_{\rm cap}\le u^{20}$, so
\[
 F_1+\min\bigl\{C_{\rm cap},
             [\min(u^{20},C_2)-F_1]_+\bigr\}
     = F_1+[C_2-F_1]_+
     = \max(F_1,C_2)\le u^{20}.
\]
These formulas are bookkeeping identities. The branch tests
use only the supplied integers and measured distances. The
first equality table solved directly and each exhaustive
request thus have time $O_{F,\delta,\kappa}(u^{20}\Lambda)$.
Only the returned answer is used to change the weighted
dictionary. A retry by the weighted outer loop after such a
change starts a new ordinary call with its own designated
solution and its own gain.
\subsection{The ordinary instance built from equality contacts}\label{ord:gadget}

The search in the preceding subsections starts from an ordinary basis.
We describe exactly what constitutes a pair in that basis. Three sets
of labels enter the construction. There are physical axes in an
alternating matrix of tight contacts, pairs in the ordinary instance,
and identifiers of pairs in the weighted problem. In general their
cardinalities differ. Distinguishing the last two is essential in the
analysis of an interrupted search.
Figure~\ref{fig:translate} gives a first example of the construction.

\paragraph{Boundary data.}
The exchange dictionary records fundamental coordinates, prices and
a laminar family of contracted parts. In the matrix of contacts a
physical axis is a row or column label. A contact is a signed entry between a row and a column.
Price equality restricts which contacts may contribute, as proved
in Sections~\ref{dc:physical} and~\ref{dc:exposure}. On a fixed support expand the alternating
minor by the axes still to be matched outside a part. The coefficient
on an exposed set is the signed Pfaffian on the remaining axes. The
sign moves the exposed axes to their specified order. In changed
coordinates these coefficients transform in the exterior algebra.

The representation invariant for a positive branch takes the following
form. A real choice has an equality response at the boundary
\begin{equation}\label{ord:response}
                d+e_h\wedge v .
\end{equation}
Here $h$ is the pivot, $d$ is the scalar term for an internal matching
and $v$ describes the second exposed axis. The empty choice supplies
$1$. Directions are separated into grades by row or column side
and by price.
Within a grade the stored candidates together with the allowed scalar
term span the responses. A nonzero scalar can accompany a direction
only if that direction is on the side opposite to $h$ and its
price is the negative of the price at $h$.
More precisely the span is exactly the sum of the scalar line
and the space of pivot--tip products, with each summand restricted
to its grade. This is Definition~\ref{dc:static}. The constructions
in Sections~\ref{dc:make}, \ref{dc:moving} and~\ref{rs:legs}
verify this invariant initially and through motion and exchange.
Lemma~\ref{dc:ports} then allows substitution in either direction.
With other parts fixed, the resulting test has the
form $\alpha d+z(v)$, linear in this response. Thus one may expand
real responses in stored directions to find a surviving term, or
realize a surviving term by fixing one real response at a time.
The full test must remain nonzero after each substitution. For
example, for vectors $x,y$ consider $x_1y_1+x_1y_2+x_2y_1$ at $(x,y)=(e_1,e_1)$. One can
change either vector to $e_2$ and retain the value one. Making
both changes on the strength of these separate tests gives zero.

\paragraph{Two selector rows per group.}
Let $A$ be the set of shared axes, $\mathcal H$ the set of groups
and $\mathcal C$ the set of pure column pairs. Each $a\in A$ has a
distinct physical position, its physical row or column type, and a
label $\sigma(a)\in\mathcal H\times\{0,1\}$. The bit in this label
distinguishes the two required positions in a group. It is independent
of the physical type. For a pivot with alternative partners, the pivot
occupies one position and all its possible partners occupy the other.
Here $\sigma(a)$ denotes a selector label, separately from the
side signs in the dictionary. A valid selection uses neither
position or exactly one axis at each.

The live parts at the root are all those other than the
protected dummy pairs supplying singletons. In the equality
problem every live part with a row makes one
such group, with the pivot bit one and the tip bit zero. The
remaining live parts each have two column axes and make up
$\mathcal C$. These pure pairs are mutually disjoint, and disjoint
from $A$ and the prescribed singleton rows. Thus many alternative
column tips can share the same two selector rows.

Let $a_0=|A|$, $h_0=|\mathcal H|$, $c_0=|\mathcal C|$, and let $b_0$
count the physical rows in $A$. Suppose $t$ singleton rows are present.
Build an ordinary instance with
\begin{equation}\label{ord:dims}
 k=b_0+h_0,\qquad r_o=2k+t,\qquad p_o=k+a_0+c_0 .
\end{equation}
In the notation of Section~\ref{ord:cost}, the local row count is
$m=r_o$ and the width parameter is $n_*=r_o+2p_o$.
The first $k$ pairs are unit pairs. A private key has just one permitted contact, between
its row and column tokens, of value one. All mixed physical and key
entries are zero. Physical entries use the equality matrix.
\begin{enumerate}
\item For each shared row axis $a$, reserve two rows, the physical
row $a$ and a private row with key $a$. For group $H$ reserve two
rows with keys $(H,0),(H,1)$. These are the $k$ designated row
pairs. Their corresponding unit columns in pairs form the first
$k$ pairs of the instance. Append the $t$ singleton rows.
\item For each shared axis $a$ supply one column pair. Its first
column is the private column with key $a$ for a row axis $a$ and the
physical column $a$ for a column axis. Its second column has key
$\sigma(a)$. Append each pure column pair unchanged.
\end{enumerate}
The two key types have disjoint ranges. In particular the construction
does not copy a pivot row once per candidate. Section~\ref{rc:select} gives the
array order and proves $r_o\le5m_{\rm ph}$ and $n_*\le13n_{\rm ph}$
for $m_{\rm ph}$ physical rows and $n_{\rm ph}$ physical axes. The size bounds use the row count for the
number of groups needing selectors and the width for the number of
candidate columns. Pure column pairs incur no selector rows.

\begin{lemma}[Selector test]\label{ord:alignment}
Expand along retained designated units and surviving singleton units.
Let $Y$ be the shared row pairs omitted, $Z$ the group row pairs
omitted and $C$ the shared column pairs inserted. The remaining minor
is nonsingular precisely when its physical support is nonsingular
and the following conditions hold.
\[
\begin{aligned}
 &\sigma|_C\text{ is injective},\\
 &H\in Z\quad\Longleftrightarrow\quad (H,b)\in\sigma(C)
             \qquad(H\in\mathcal H,\ b=0,1),\\
 &Y=\{a\in C:a\text{ is a physical row}\}.
\end{aligned}
\]
\end{lemma}
\begin{proof}
Repeated selector columns are identical. A selected key occurring on
just one side leaves a zero row or column. These two obstructions give
all three conditions. Conversely, under the conditions, simultaneous
permutation separates the physical test and the two-axis blocks
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ of the
auxiliary alternating form. Each block is invertible over every
field. Equivalently, expand along the forced unit contacts in the
rectangular representation. The remaining physical axes are precisely
the selected shared axes, the selected pure pairs and the singleton
rows consumed. In particular the paired selector rows cannot
disappear alone or be shared by two choices in the same position.
\end{proof}

\begin{lemma}[Removal count and ordinary distance]\label{ord:remove}
Here and below a completed ordinary answer uses a subset of
the last $t$ units as singletons, as guaranteed by the search.
Write $\nu$ for the maximum number of independent pairs in the
ordinary matrix. The largest number of singletons removable at price
equality is $2(\nu-k)$. Here $d$ counts removed singletons,
independently of the scalar in \eqref{ord:response} and the
length variable in Section~\ref{ord:metric}. For a completed answer that consumes $d$
singletons, let $i$ count inserted pairs and let $\rho$ be its
distance from the designated set. Then
\begin{equation}\label{ord:exact}
 i=|C|+\#\{\text{selected pure column pairs}\},\qquad
 \rho=2i-d/2 .
\end{equation}
\end{lemma}
\begin{proof}
Insert $i$ new pairs and omit $j$ designated pairs. The two
classes are disjoint. The completion may only lose singletons, so no unit
of the first $2k$ rows is used separately. Squareness therefore gives $2i=2j+d$, and the
distance is $\rho=i+j$. This proves \eqref{ord:exact}.

In fact the correspondence preserves the \emph{set} of singleton
rows consumed. For a root of the physical dictionary write
$(J,I)$ for the current weighted basis, $X\subseteq I$ for
the prescribed removals and $g$ for the working costs. A tie
$(K,I\setminus X)$ has a nonsingular original exchange on the
axes of $J\triangle K$ and the rows $X$. Its total fee is
\[
                       2\{g(K)-g(J)-\lambda(X)\}=0
\]
by Section~\ref{dc:physical}. The full scalar test on this
support survives restriction to equality by Lemma~\ref{dc:ports}.
Fix the positions for $X$ and expand the local responses in
eligible words. Some term survives. It takes a pivot and just
one tip from each used part. The remaining physical matrix is
bipartite. Its signed matching sum is zero for unequal side
counts and is a signed determinant for equal counts. This
gives a regular square. Use Lemma~\ref{ord:alignment} to
insert precisely those pairs and omit the corresponding row
pairs. Thus $k+|X|/2$ independent ordinary pairs can be taken.

Conversely a completed ordinary answer with these removals
specifies a regular physical square. A nonzero determinant
term pairs opposite grades, so the total price and side sums
are zero. Substitute actual responses with the same sums
in each part by Lemma~\ref{dc:ports}, keeping the value nonzero.
The full test has the same nonzero value as its restriction
to equality, since its total fee is zero. This gives a basis
and the tie equation on the same $X$. The explicit substitutions
are in Sections~\ref{rc:return}--\ref{rc:route}. During a
deferred period one first has this correspondence on the exposed
choices. Lemma~\ref{rs:leaf} permits the substitutions at the
hidden leaves with the same prescribed $X$, as detailed in
Section~\ref{ct:middle}.

We have proved $d\le2(\nu-k)$. Starting from the $k$ unit
pairs and the $t$ singleton units, apply Lemma~\ref{ord:compare}
as long as the cardinality is less than $\nu$. The singleton
set only shrinks and each move increases the cardinality by
one. This reaches $\nu$ with an admissible completion, so the
converse gives equality. Any maximum reached with such a
completion works.
\end{proof}

\subsection{Two different uses of a realized support}\label{sec:response}

A successful ordinary search specifies virtual choices at the root.
The program must realize those choices without losing the specified
singleton removal. A second task is to bound the work of doing so.
The following distinction is crucial.

\begin{itemize}
\item At the root a test $\alpha d+z(v)$ may have $\alpha\ne0$. In
that case the empty choice $(1,0)$ passes. The initial selected slots
can therefore outnumber the branches returning real identifiers.
\item At an upper internal page the program chooses a minimal set of children
for a particular two-terminal test. Every such child must return a
nonzero direction. This permits a bound on the work of the recursive
calls in terms of their actual outputs.
\end{itemize}

For example, take the test $d+v_1$. The virtual response $(0,e_1)$
and the empty response $(1,0)$ both have value one, in any
characteristic. Even a nonzero coefficient throughout substitution
does not imply a surviving real label for each root slot.
The $3\times3$ example in Section~\ref{sec:paying} realizes this
test as a determinant.
We first give the distance bound that works in this situation.

\begin{lemma}[A nearby comparison basis]\label{ord:owners}
Let $(J,I)$ be the current weighted basis. Associate to a pair label
$j$ the identifier $o(j)$ of the part containing $j$ at the root. If a
tie $(K,S)$ is feasible with $S\subseteq I$, the ordinary
instance has a completed selection leaving precisely the
singleton units named by $S$, whose distance from the
designated selection is at most
\[
                  4\,|o(J\mathbin{\triangle}K)|.
\]
Here $o(X)$ denotes the image set, counting a part once irrespective of
the number of changed labels in it.
\end{lemma}
\begin{proof}
Fix the tie for the proof. Its real tight coefficient supplies a
nonzero root test. Outside the changed parts every local choice is
empty, with response $1$. Keep these responses fixed. Within the
changed parts use the span property of \eqref{ord:response} successively
to obtain a surviving term with only virtual choices and pure pairs.
No part outside the original image set is needed. The empty
choice has both sums zero. Lemma~\ref{dc:ports} preserves the
given singleton set through all substitutions, so the resulting
physical square is nonsingular.

For the resulting prescribed choices, take the omitted row pairs
$Y,Z$ in Lemma~\ref{ord:alignment} and insert exactly the indicated
column pairs. The three conditions of that lemma
are automatic, since each used group supplies one pivot and
one partner. The selector contacts are disjoint units. A used group inserts two shared
column pairs and a pure choice inserts one. Therefore $i$ is at
most twice the number of used parts. Equation~\eqref{ord:exact}
gives $\rho\le 2i\le4|o(J\mathbin{\triangle}K)|$. The construction of this comparison selection is
only an existence argument. The algorithm never receives $K$.
\end{proof}

\paragraph{What the comparison controls.}
The basis just proved to exist is a rival, and can differ from
the answer actually found by the shortest searches. In a middle
period the same proof applies to exposed choices. A hidden leaf
may be changed even when all the visible labels are unchanged.
First expand the rival at these leaves by Lemma~\ref{rs:leaf},
keeping a nonzero term with the prescribed singleton set. This
uses at most one virtual pair per hidden leaf. At higher parts
leave every unused part empty. Thus if $e$ visible labels differ
and there are $b$ such leaves, the rival distance is at most
$4(e+b)$. In the upper band take $b$ to be the number of owners
omitted from the observation set. Owners are counted in the
current dictionary and several changed leaves may have the same
owner. Section~\ref{band:retries} proves $b\le B$ for both uses.

For clarity, suppose this rival leaves at most the singleton
count attained by the search and has distance at most $R$.
If a last successful interval starts at ordinary distance $x$
and gains $v$ pairs at shortest length $a$, the rival gains at
least $v$ over this starting point. Lemma~\ref{ord:compare}
gives $va\le x+R$. Hence the measured exit distance is at most
$2x+R\le2L_*+R$, even when the last proposal crosses the cutoff
$L_*$. With no success it is zero. One can take the realized
exit as the weighted rival in this argument. One can also compare
with a better exit. The cumulative bound \eqref{band:competitive}
and Lemma~\ref{band:retry} use this latter comparison to count
actual retries. Neither use requires a nonempty returned mask at
each root position.

\paragraph{Recovery inside one branch.}
A requested direction is specified by a functional $z$ with nonzero
evaluation required. At formation the branch also has a fixed contact
row, say $f$. A cofactor evaluation is implemented as a two-terminal
test. In alternating coordinates, adjoining $f$ and $z$ as the two
border axes with zero mutual contact evaluates the signed sum of
cofactors by expansion at the $z$ axis. The selected original axes
are kept in their fixed order. The corresponding row and column
representation uses terminal gadgets to give precisely two free
unit columns. The terminal sides fix the number of extra pure column
pairs that have to be selected. In
\eqref{rc:border} the order is $z,f$ so that a remaining word
$u,v$ contributes $f(u)z(v)-f(v)z(u)$. The terminal gadgets and
both possible sides are described in Section~\ref{rc:select}.

For the upper procedure run one shortest augmentation on the full
instance. It consumes both
singleton units, so $d=2$ in \eqref{ord:exact} and its odd length
is $\rho=2i-1$. Minimal
length thus minimizes the number of inserted pairs, including the
fixed terminal contribution.
If a successful choice used a strict subset of the selected child
parts it would need strictly fewer insertions. Indeed, each retained
part has the same type, costing one insertion for a pure pair and
two for a shared group. This proves the indispensability property
of Lemma~\ref{rc:min}.

Now realize the choices by the row and column substitutions, always
testing the next response with the previous choices fixed. The two
passes operate on one changing test matrix. If a selected child's
final direction were zero, its response would reduce to a scalar.
It would have to be nonzero, since the whole test is nonzero.
Replacing that scalar by the empty choice $1$ only rescales the
test, with the same zero sums of the grades. Expanding the remaining directions in their virtual bases would
give a successful test using a strict subset of the selected parts.
Indispensability excludes this. Lemmas~\ref{rc:schur}
and~\ref{rc:inverse} show how to do both passes and obtain
the normalized response. Since the empty support gives the unit
response $1$, a nonzero direction implies a nonempty set of identifiers. The returned sets from distinct
children are disjoint because the original label sets are disjoint.

The procedure for a whole forest or a small terminal subtree
may instead search several strips of rows. Each search finds
a shortest augmentation in its own strip. The program keeps
the last success. The cost proof for this case uses the
area bounds of Section~\ref{rc:cost} and needs no minimality
over the union of the strips.

\paragraph{Charging the two passes.}
For $\alpha\ge1$ write $E_\alpha(k)=(\max\{k-1,0\})^\alpha$.
At an internal test with $a\ge1$ indispensable children and output
sizes $k_i\ge1$, let $k=\sum_i k_i$. Then
\begin{equation}\label{ord:excess}
       E_\alpha(a)+\sum_i E_\alpha(k_i)\le E_\alpha(k).
\end{equation}
Indeed $(a-1)+\sum_i(k_i-1)=k-1$ and a power of exponent at least
one is superadditive on nonnegative arguments.
For $S=\sum x_i>0$ sum the inequalities
$x_i^\alpha\le x_i S^{\alpha-1}$, and for $S=0$ the assertion
is immediate. This is especially useful down a chain with $a=1$.
Its internal nodes have $E_\alpha(1)=0$ and pass the same
output charge down the chain. At the root we may have $k_i=0$.
Use just
\[
              \sum_i E_\alpha(k_i)\le E_\alpha(k).
\]
Indeed $\sum_i\max(k_i-1,0)$ equals $k$ minus the number
of positive $k_i$. This is at most $\max(k-1,0)$, including
$k=0$. Thus a child bypassed by taking its scalar contributes
zero to the sum. Its slot still incurs work, accounted for below.

To see where the root work went, let $\ell$ be the side of the
square remaining after eliminating selectors at the root. If $a$
parts and $d$ singleton axes are selected, $2\ell=2a+d$.
The root pays for this square separately, before any child responds.
At an internal two-terminal test the square has side $a+1$.
With $\alpha=5/4+\delta$, the nonlinear charge is proportional to
$N E_\alpha(k)$. The root pays terms for \emph{both} $\ell$ and
$k$. The linear term pays for the level scans and the supplied
local solver. Writing $m'$ for the row allowance, $D'$ for
the depth and $\beta$ for that solver's rate parameter,
Theorem~\ref{rc:upper} gives the combined cost
\[
  O_{F,\delta}\!\left(N+N m'\bigl(L(640N)(D'+1)+\beta\bigr)
          +N E_\alpha(\ell)+N E_\alpha(k)\right).
\]
Here $\ell$ comes from the ordinary answer, while $k$ counts the
identifiers actually returned. The two quantities are bounded
separately in Section~\ref{band:middlecost}. A zero-size root pays
for the flag scan even when there is no recursive request.
\section{How the cost of a digit is paid}\label{sec:bands}

A short augmentation and a short price movement are quite different events.
A movement may end at an edge contraction without eliminating any
singletons, as in the third line of Example~\ref{ex:sites}.
Conversely, a tie may eliminate many singletons at the same
prices. We count price movement by the number of singletons still present
times the distance moved. We count repeated calls at fixed prices by how
much a competing solution could still eliminate. The first quantity pays
for advancing the dictionary. The second lets us interrupt a search
without computing a maximum tie at every price.

Write $m,p_*$ for the row and pair counts in the extended digit
trial, including the private pairs. Put $x=28m+5$, and let
$R(y)=\lceil\sqrt y\rceil$ for positive integers. The program takes
\[
 u=R(R(\lfloor\sqrt[3]{x}\rfloor+1)),\qquad
 M=u^{12},\qquad N=4\cdot40960\,(m+2p_*).
\]
The roots are integer computations. Lemma~\ref{ct:scale}
proves
\[
       28m+5\le M\le 4\cdot40960\,m,\qquad M\le N .
\]
We use $M,D,h,B$ with these meanings in this section and in
Appendix~\ref{full:control}.
We work here with a positive trial size. Let $L(x)=\lfloor\log_2(x+2)\rfloor$.
In this section $\widetilde O$ suppresses fixed powers of $L(N)$ in cost
estimates and of $L(m)$ in counts. A \emph{cost coefficient} $a$ means
time $\widetilde O(NM^\delta a)$, where $0<\delta\le 1/2$ is the slack
in the matrix product estimate. We denote a common width by $\Delta$.
Since $M^{5/3}=u^{20}$, this is the coefficient to aim for. The four scales are
\[
  h=u^4,\qquad D=u^2,\qquad T_0=u^5,\qquad B=u^8 .
\]
We give the progress argument first, so that the choice of thresholds
can be checked against the work each event actually causes.

\subsection{Two ways to make progress}\label{band:progress}

We recall the consequences of Section~\ref{wt:moves} used in the
accounting. To distinguish working costs from the profit $g$ of an
ordinary call, denote the current basis by $(J,I)$ and write
$w_Z(K)=4c(K)-4|K\cap Z|$ for the working cost at mark set $Z$.
Here $t=|I|$ and a completion $(K,S)$ uses the pairs of $K$ together
with singletons $S\subseteq I$. Here $J$ and $w_Z$ are $B$ and $g$
respectively in Section~\ref{wt:invariant}. By \eqref{wt:lower}, every full
completion $(K_0,\varnothing)$ gives
\begin{equation}\label{band:amount}
 P=w_Z(J)+\lambda(I)+Q\ \le\ w_Z(K_0)\ \le\ 4c(K_0).
\end{equation}
The initialization in Section~\ref{wt:invariant} supplies such a $K_0$
with $4c(K_0)\le P_{\rm in}+12m$ and starts with no marks.

Let $V$ count vertices of the reduced tree. When $t>0$,
$V\le2t$. For $V>1$ this follows by summing $3\le d_v+2f_v$
over the vertices to get $3V\le2(V-1)+2t$, since a leaf is occupied and an empty
degree-two site would contradict reduction. During a search use
$V^+$, one plus the number of positive numerical lengths before
duplicates are combined. At a ready state $V^+=V$. It never
increases since only shortening, deletion and merging are allowed.
Thus $V^+\le2m$ throughout. We need $V\le2t$ only on reduced
trees with $t>0$. At $t=0$ we keep the root. For the two forms
of movement we use
\begin{align*}
 \text{Rules 1, 2 and 4}\qquad &P'-P=G,\quad t\Delta\le16G,\\
 \text{Rule 3 including its tie}\qquad &P'=P,\quad 8V'\le7V.
\end{align*}
The common bound also applies to any initial part of the movement,
since $G=\Delta\sum_{v\text{ selected}}(f_v-d_v)$.
At the full endpoint there is either a contraction or a new tie.
If no observation intervenes, exhausting ties and reducing
the tree therefore decreases $t+V^+$ strictly. An observation may destroy
a prospective tie. Its cost and the resulting interruption must both be
counted.

\subsection{A bound that holds before the search finishes}\label{band:area}

An observation on a set $E$ replaces $Z$ by
$Z'=(Z\setminus E)\cup(J\cap E)$. Write $A_+=Z'\setminus Z$,
$A_-=Z\setminus Z'$. The change in $P$ is $-4|A_+|$. For any competitor
$K$, the change in $w_Z(K)-w_Z(J)$ is
$4|A_+\setminus K|+4|A_-\cap K|$. Therefore feasibility survives and
a new tie cannot be created by observation alone. The drop in $P$ is a
difficulty for a direct telescoping argument. To bound it, compare
solutions at different times using the \emph{unmarked} costs.

\begin{lemma}[Area and mark changes]\label{band:w6}
Consider any finite sequence of feasible numerical transitions
of the types just described, starting at the initial unmarked
table. It may stop at any admissible partial common displacement.
For such a prefix let
$\mathcal A=\sum t\Delta$ and $\mathcal G=\sum G$ over common movements,
and let $a,b$ be the numbers of marks added and removed, counting
repetitions. Let $j$ count completed rule 3 stages. Then
\begin{align*}
 \mathcal A+a+b &\le 15000m L(m),&
 \mathcal G &\le 800m L(m),&
 j &\le 96L(m).
\end{align*}
\end{lemma}
\begin{proof}
Count each common displacement, including the part before a
timeout, each observation, each tie and each combination of cuts.
Count a rule 3 movement, its maximum tie and the reduction together
as one transition. A prefix stopping inside it has the same
counters as before that transition, since it contains
no common movement or observation. Start with all singleton
units and include the opening tie and fold, both with zero gain.
The opening leaves $P=P_{\rm in}$.
Discarded probes do not change the committed numerical state.
The proof at this point uses only the numerical transitions.
Section~\ref{ct:count} explains how to apply it in particular
to deferred data with a choice of witness in \eqref{rs:represented}.

We compare these states backwards.
Set $\ell(0)=0$ and $\ell(z)=1+\lfloor\log_2(z^{32})\rfloor$ for $z>0$.
For $s\le t$ in the same layer, meaning $\ell(s)=\ell(t)$,
we have $32(t-s)\le t$, since
$t^{32}<2s^{32}$ when $s>0$ and
$(32/31)^{32}\ge1+32/31>2$. If $s=0$ then $t=0$.
The layers are proof quantities.
At a state $X$ take as a witness any completion $(K,S)$ such that
$S\subseteq I_X$ and $\ell(|S|)=\ell(t_X)$. Define
\[
 H_X(K,S)=4c(K)+\lambda_X(S)+Q_X,\qquad
 R_X=4m\bigl(\ell(t_X)+\ell(V_X^+)\bigr).
\]
By \eqref{wt:lower},
$H_X(K,S)-P_X\ge4|K\cap Z_X|+\Phi_X(I_X\setminus S)\ge0$. The state's own completion
is a witness with $H_X(J_X,I_X)\le P_X+2m$, because at most $m/2$
pairs are selected.

For any transition $X\to Y$ of common gain $G$ (zero for other
transitions), every witness at $Y$ has a witness at $X$ with
\begin{equation}\label{band:backward}
    G+2H_X+R_Y\ \le\ 2H_Y+R_X.
\end{equation}
The quantity $R$ is nonincreasing on every transition. In a
common movement we may use the same witness at both ends,
since the matrix and the live set are unchanged. Write
$\eta_i=\lambda_Y(i)-\lambda_X(i)$. Then
\[
 H_Y-H_X
 =Q_Y-Q_X+\sum_{i\in S}\eta_i
 =G-\sum_{i\in I_X\setminus S}\eta_i
 \ \ge\ G-(t-|S|)\Delta\ \ge\ G/2 .
\]
Here $\eta_i\le\Delta$, $32(t-|S|)\le t$ and $t\Delta\le16G$.
Observation leaves $H$ unchanged since it uses $4c$ in place
of the marked costs. Combining duplicate cuts preserves $Q$ and
the row prices, hence also $H$. In a tie within one singleton
layer the same competitor is available before the tie by
$S\subseteq I_Y\subseteq I_X$. The layer condition at $X$
follows by transitivity and the tie does not change the prices
or $Q$, so the two scores again agree.
For a tie crossing a
layer or a rule 3 step, $P$ is unchanged and $R$ falls by at least
$4m$. In the special case this follows since
$(V_Y^+)^{32}\le(7/8)^{32}(V_X^+)^{32}<(V_X^+)^{32}/2$
on the two reduced states. Using the earlier state's own witness
now gives $2H_X\le2P_X+4m\le2H_Y+R_X-R_Y$, as required by
\eqref{band:backward}. In particular a witness need never be found
by the algorithm. This is useful when its internal pairs are still
hidden in a deferred subtree.

Start with the endpoint's own witness and sum
\eqref{band:backward} backwards, using the witness found at one
step as the input to the preceding step. Since $m\ge2$, $L=L(m)\ge2$
and $\log_2(2m)<L+2$, for $0\le z\le2m$ we have
$\ell(z)\le1+32\log_2(2m)<65+32L\le96L$.
Thus the initial $R$ is at most $768mL(m)$.
Use $H_{\rm in}\ge P_{\rm in}$, $H_{\rm end}\le P_{\rm end}+2m$
and discard the nonnegative final reserve to obtain
\[
 \mathcal G+2P_{\rm in}\le
      2P_{\rm end}+4m+768mL(m).
\]
Equation \eqref{band:amount} and the initial gap give
$\mathcal G\le 28m+768mL(m)\le800mL(m)$. Each rule 3 reduces
$\ell(V^+)$, proving the bound on $j$.
Finally,
\[
   P_{\rm end}+4a=P_{\rm in}+\mathcal G,\qquad
   b\le a,\qquad \mathcal A\le16\mathcal G .
\]
Substitution in the preceding inequality bounds $8a$ by
$\mathcal G+4m+768mL(m)\le1572mL(m)$. Thus
$\mathcal A+a+b\le(16\cdot800+1572/4)mL(m)<15000mL(m)$.
\end{proof}

In particular, before searching for an endpoint we may append
to a numerical prefix a hypothetical movement by the \emph{entire}
common width allowed there. Its existence and feasibility are
numerical consequences of Section~\ref{wt:moves}, independent of
the running time or even the choice of search. Then
$t\Delta\le15000mL(m)$ for this movement alone. The lemma
is never applied to an infeasible trial price on a discarded copy.
A second consequence concerns observations.
In the observation-enabled branches the program compares membership
and marks on an explicitly computed set $E$. It observes precisely
when
\[
       e_E(J,Z)=|(J\mathbin{\triangle}Z)\cap E|\ \ge\ B .
\]
There are at most $15000m L(m)/B=\widetilde O(u^4)$ such events.
More generally put $e_E(J,K)=|(J\mathbin{\triangle}K)\cap E|$.
The band and flags passed to a call determine whether the test is
enabled. In particular a retry can stay in the same band even after
the current live count falls below its entry threshold.

\subsection{Finding a movement without listing all pair slacks}\label{band:width}

The minimum in the definition of $\Delta_v$ is a specification.
Testing all completions or filling a table of constrained optima would
destroy the bound. We describe the scalar queries used instead.
The numerical tree and the positive branches of the exchange dictionary
play different roles. The former limits admissible increments.
The latter represents equality cases for signed costs, doubled so that
the prices for singleton rows are $-2\lambda_i$.

\paragraph{What the table of a probe contains.}
For an integer trial $d\ge0$ set $\beta_v=\min(d,b_v)$
at selected vertices and $\beta_v=0$ elsewhere. Here $b_v$
is the least incident length, with $b_v=+\infty$ at
an isolated vertex. Set $z_i=\lambda_i+\beta_{v(i)}$
for singleton $i$ at position $v(i)$. When $v(i)\ne v(j)$,
each moving endpoint can use its first edge on their path.
These edges are distinct if both move, since selected
vertices are nonadjacent. Thus \eqref{wt:two} gives
$\mu_{ij}\ge z_i+z_j$. At identical positions a violation
measures how far the trial passed this local constraint.

The program poses all row queries on a temporary dictionary. The
numerical prices are first shifted from $z_i$ to $z_i-d$, so their
dictionary values are $2d-2z_i$. In the gate layout of
Section~\ref{dc:physical}, a live singleton has a row mate
paired with an auxiliary gate, and the source meets the gates.
For the query of $i$ use the unit test row on its gate. Its
only possible match forces that gate. The source must then
match a different gate $j$, and no third gate can participate.
Removing the two forced matches leaves exactly the two singleton
rows and the choices of real pairs. By Lemma~\ref{dc:two} the
successful fees are precisely twice the slacks of the
two-removal exchanges in the shifted prices. Subtracting $d$
from each price adds $2d$ to every such slack. Run one common
source trajectory of duration $4d+2$, reading the transported
test rows by Lemma~\ref{dc:read}. The capped report is
\begin{equation}\label{band:trial}
 q_i(d)=\min\left(\{4d\}\cup
        \{4d+2(\mu_{ij}-z_i-z_j):j\in I\setminus\{i\}\}\right).
\end{equation}
The $4d$ entry is also the default when no cheaper feasible partner
exists. Thus the $l,b'_v,r_i$ in
Section~\ref{wt:moves} are $d,\beta_v,q_i(d)-4d$, respectively. The trial can exceed an endpoint.
A violation affects this report and does not commit an infeasible
movement to the actual dictionary.

For each selected $v$, find the largest integer $y$ satisfying
\[
 y\le\beta_v,\qquad
 4y\le 4\beta_v+q_i(d)-4d\quad (v(i)=v).
\]
For partners at other positions the second inequality adds no
restriction. For partners at $v$ itself, substituting
\eqref{band:trial} reduces it to $2y\le
\mu_{ij}-\lambda_i-\lambda_j$, given $y\le\beta_v$.
Compute $y$ by taking the minimum of $\beta_v$
and all $\lfloor(4\beta_v+q_i(d)-4d)/4\rfloor$
at $v$. A single scan of the rows suffices and the
numerators are nonnegative by feasibility at zero.
The probe therefore returns $\min(d,\Delta_v)$ at every selected
vertex and zero elsewhere. The test that
all selected entries reach $d$ is equivalent to
$d\le\min_v\Delta_v$ over the selected positions. Replacing all by
any tests the maximum.

\paragraph{Three uses of the endpoint specification.}
For an upper or lower common movement, the program uses doubling
and bisection, with each probe starting from the same input
dictionary. Only widths at most $2\Delta$ are visited. Lemma~\ref{band:w6} gives
$O(L(m))$ probes, with no logarithm of the magnitude of a price.
The movement is then committed using the computed width.

Rule 3 needs all the displacements. Here the actual program uses
one probe at the computable horizon
\[
  d_{\max}=1+\sum_j |w_Z(j)|+\sum_i|\lambda_i|+\sum_e q_e ,
\]
where all stored positions of the corresponding input arrays are
included. This bounds each selected endpoint. The incident lengths are
bounded by their sum. If there is just one vertex, a finite
two-removal exists by Section~\ref{wt:moves} and the absolute difference in costs of any
two selections is at most $\sum_j |w_Z(j)|$, by cancellation of
common terms. This bounds twice the local endpoint after adding
$\sum_i|\lambda_i|$. Hence the measurements already contain all
requested widths. Their maximum is found by a scan.
The event procedure of Theorem~\ref{dc:wide} uses
Appendices~\ref{full:clock} and~\ref{full:archive} to execute
the probe and committed move with work independent of the number
of integer times skipped. A full tie call follows. The coefficient
per occurrence is $u^{20}$ by Section~\ref{ct:cost}, and there are only $O(L(m))$ occurrences.

For a common movement within a middle period the program advances
by unit changes using the exposed dictionary. It tests for arrival
after each unit, avoiding a fresh long probe at every stage. We give
the stopping rule and its handling of interruptions in
Section~\ref{band:middle}.

\paragraph{Paying for a long trial.}
When $t$ is large, even a pass over the entire rectangle per unit of
movement is affordable. Indeed, on common stages with $t>h$,
$\sum\Delta\le\mathcal A/h=\widetilde O(u^8)$. The problem occurs
at the very end, when $t$ may be two. We explain the deferred
arithmetic used for this case, including why it works for adaptive reads.

Write $K,W'$ for the row and column capacities for a particular
trial, and $\tau$ for its time bound. They satisfy
$s^2\le K\le W'$, $K\le4M$ and $W'\le4N$. A positive jump consumes at least one tick. Thus
Proposition~\ref{dc:files}, with $W'$ as the local width capacity
and at most $\tau$ jumps, gives at most $8\tau W'$ instructions,
$K$ whole-part transfers, $2K$ local row transfers and $2W'$ local
column transfers. A whole-part transfer contributes a rank-one
update. Its support belongs to one of two laminar families on its
side of the rectangle. One family comes from opening the old parts,
the other from growing new ones. For a fixed side and family,
overlapping supports have strictly increasing times. The two sides
and two families give four collections. These properties concern
the actual commands issued on the run.

The program gives each command the smaller of its logical time and
the number of preceding whole-part transfers as timestamp.
Between intersecting transfers in a collection both counters
increase strictly. Therefore at each timestamp at most one
enclosing mask in that collection contains a given axis.
The arithmetic of the update uses its original data.
Only its grouping uses the new time $z$, with group index
$\lfloor\max(0,z-1)/s\rfloor$. This groups $s$ consecutive positive
times and includes zero in the first group. The indices are
nondecreasing and the last is at most $\lfloor\min(\tau,K)/s\rfloor$.
Within any one group an axis is registered at most $s+1$ times
per collection, including updates whose coefficient happens to vanish.

For each update $a b^{\mathsf T}$ store both vectors at the instant of
the update. Register it either on the rows of its enclosing set or on
the columns of its enclosing set. Maintain the invariant
\[
 C_{ij}=C^{\rm base}_{ij}
       +\sum_{\nu\in R_i}a_{\nu i}b_{\nu j}
       +\sum_{\nu\in C_j'}a_{\nu i}b_{\nu j}.
\]
Here $R_i$ and $C'_j$ combine the two families on the relevant side.
Each list has length $O(s)$, and the sums are disjoint. On assignment
to a cell, subtract the current two sums from the desired value and
store the difference in the base table. A two-axis transfer reads
both old entries before writing either. A stored direction on each
side uses at most two axes, so a query in those directions needs at
most four such cells. An update formed from a current pivot row
already incorporates preceding column updates. Thus the invariant
survives adaptive queries and overwrites, with no Cartesian product
of lists.

To settle one family with $k$ products, let the indexed dimension be
$n_1$ and the other dimension $p'$. The program sorts enclosing masks
by nondecreasing size and stably partitions the axis order by each
mask in turn. Every earlier mask is contained in or disjoint from
the next one. Its contiguous interval therefore stays contiguous.
Equal masks and empty masks are harmless. Divide the resulting order
into blocks of length $s^2$
and send an update to every block it meets. With $k_H$ updates at
block $H$ we have
\[
 \sum_H k_H \le 2k+s^{-2}\sum_\nu |A_\nu|
              =O(k+n_1/s).
\]
Only two end blocks per interval can be incomplete. The
registration bound gives $\sum_\nu |A_\nu|\le(s+1)n_1$.
The implementation of Section~\ref{win:settle} uses
$\lfloor n_1/s^2\rfloor+1$ blocks including a possible empty last
block. On a block with $k_H$ active identifiers it uses
$\lfloor k_H/s\rfloor+1$ inner pieces and
$\lfloor p'/s^2\rfloor+1$ output pieces, padding the last ones
with zeros. The thin product costs
$\widetilde O(M^\delta p'(s^2+s k_H))$, including $k_H=0$.
The $s^2$ terms sum to at most $2n_1$ since $s^2\le n_1$.
Scanning all masks on the blocks, sorting by size using
integer buckets and performing the stable partitions take
$O(n_1(k+1))$ in total. This fits because $k\le K\le p'$.
Thus one family
costs $\widetilde O(M^\delta p'(n_1+sk))$ per group. The four results are summed into the
base, transposing the two column-side results.

Across groups, forming the vectors and writing local pairs
costs $O(sKW')$ plus control work. The scalar instructions require
$O(s\tau W')$. Summing the terms $skp'$ over all groups
and collections costs at most $sKW'$ before the exponent
slack, since there are at most $K$ whole-part transfers and
$p'\le W'$. Each group has four terms $p'n_1=KW'$.
Thus the work up to constants, logarithms and the factor $M^\delta$ is at most
\[
 KW'\left(s+1+\left\lfloor\frac{\min(\tau,K)}s\right\rfloor
                     +\frac{s\tau}K\right).
\]
The factor multiplying $KW'$ can therefore be bounded up to a
constant by
\[
 \min\left\{s+\left\lfloor\frac{\tau}{s}\right\rfloor,\
       s+\left\lfloor\frac K s\right\rfloor+
          \left\lfloor\frac{s\tau}K\right\rfloor+1\right\}.
\]
Indeed $s\tau/K\le\tau/s$ since $s^2\le K$, and each
rounding loss of at most one is covered by $s\ge1$.
This is \eqref{eq:portions-full}, with the implementation and the
control cost justified by Proposition~\ref{win:adaptive} and
Theorem~\ref{dc:dense}. In the common side movements only
the first bound is needed.

For these side movements take $s=1$ if $t>h$ and $s=h$ otherwise.
Including the scans at
the start and end, the movement part has coefficient bounded up to
constants and logarithms by
\[
 u^{12}P_s,\qquad
 P_s=s+\left\lfloor(8\Delta+2)/s\right\rfloor .
\]
This expression covers the largest visited probe. Fixed setup of
coefficient $O(u^{15})$ per side stage is accounted for separately.
We have
\begin{equation}\label{band:blocks}
  P_s h\le 11t\Delta+3h^2\,\mathbf 1_{\{t\le h\}} .
\end{equation}
For $s=1$, $P_sh=(8\Delta+3)h\le11t\Delta$ since $\Delta\ge1$
and $t>h$. For $s=h$, $P_sh\le h^2+8\Delta+2\le3h^2+11t\Delta$
since $h,t\ge1$. At any ready entrance with $0<t\le h$
a nonspecial stage is lower, since $h<T_0$. There is no observation
during that stage or a rule 3 stage. The quantity
$\min(t+V^+,3h)$ is nonincreasing throughout and decreases
strictly on each such completed stage, since the minimum equals
$t+V^+$ at its entrance. Thus there are at most $3h$ completed
stages starting there. For a prefix, at most one unfinished
stage is extra. If a width search is still in progress, use
the area of the hypothetical admissible extension above.
Multiplying \eqref{band:blocks} by $u^{12}/h=u^8$
and summing gives the total coefficient
$O(u^8\mathcal A+u^8 h^3)=\widetilde O(u^{20})$.
The $h^2$ term is essential for a trial with an almost empty last
group. This grouping of numerical updates is independent of the
periods of deferred subtrees below.

\subsection{How often can a bounded search restart?}\label{band:retries}

An ordinary call starts from the designated solution. Its profit $g$
is half the number of singletons removed. The bounded searches use
a distance cutoff $L_*=\kappa B$. The estimates hold for
$\kappa\ge32$, and the algorithm uses $32$. By
Proposition~\ref{ord:calls} any answer short of a maximum
has positive profit and distance $\rho\ge L_*$ from the designated
solution. The last interval may take it past the cutoff.
Call a state \emph{clean on $E$} if $e_E(J,Z)<B$.

\paragraph{Which pairs can be observed?}
The pair IDs are those of the extended trial. The two tests below
make no separate exception for private pairs.
\begin{itemize}
\item In the upper band, assign each pair to its top part, called
its owner. Count the rows with each owner by a histogram of row
slots. Put a pair in $E$ exactly when its owner's count is at most
$h$. After a successful exchange
keep this mask, even if the row counts changed. The equivalence
relation of having the same owner is preserved, so the bound on the
number of omitted owners still holds.
A repair computes a new mask.
\item In the middle band, start from all trial IDs. The mask $E$
keeps precisely the pairs whose first leg lies outside the virtual
leaves fixed for the period. The legs have the same owner at a cut.
The entry
construction of Section~\ref{rs:perioddepth} starts with all
real labels, so there is no additional set to exclude.
\end{itemize}
Compare the exit memberships and marks on exactly the entry IDs.
Restoration may change hidden memberships but preserves the exposed
ones. If a new mask is needed after repricing, it is tested afresh.
Using two different masks for one call would invalidate the triangle
inequality below.

\paragraph{When to try again.}
In the upper and lower bands use the fixed-price loop of
Section~\ref{ct:route}. On each active
iteration an enabled observation takes precedence over any ordinary
call. Otherwise an empty live set ends the loop. With live singletons,
run the appropriate ordinary routine. A positive drop commits its
actual tie and returns to the guard. With no drop the current state is
already exhausted, so the loop stops without committing the
proposed pivot. Its computation is charged even if discarded.
In particular, even a positive maximum answer can be followed by
a final check. In the lower band $E$ is empty. The direct search of
Section~\ref{ord:cost} recomputes coordinates at every test,
including the failed one certifying maximum cardinality.
An additional guard visit can still be required.

The middle loop uses the three bits of Section~\ref{ct:middle}. Commit
exactly on a positive drop. An observation is requested on a positive
drop with exit mismatch at least $B$. A retry is requested on a
positive drop with $\rho\ge L_*$ and a nonempty residual set.
The two requests may coincide. A retry resumes at the same numerical
prices and an observation first requires closing the period. If the
retry bit is clear, the output is a maximum tie. Indeed a
nonmaximum would have a positive drop reaching the cutoff
and some singleton would remain. A zero-drop return keeps
the old basis and its mismatch is still below $B$.

Two searches require a maximum answer without observations.
At initialization run the full cube-root procedure on the first
equality table with all singleton units. Under rule 3 first run
the tier selected by the actual singleton count.
If that count is at least $T_0$ and the distance
reaches $L_*$, it uses the exhaustive fallback from the same
designated solution. More precisely, with $s$ singletons,
the fallback uses the single-move routine with full
cutoff for $T_0\le s\le B$, the full cube-root routine for
$B<s\le u^9$, and the measured procedure of
Section~\ref{ord:cost} for $s>u^9$. In that last case the
second cutoff $D'=\min(r_o,su)$ of the cube-root procedure
can exceed $\kappa B$. If the resulting distance reaches $D'$,
discard that answer as well and start the full square-root
routine from the same designated solution. Only the last
answer is committed. The proof following \eqref{ord:fees}
accounts for up to three runs, including all discarded trials,
within a separate $u^{20}$ allowance. For $s<T_0$ the
direct search uses a fresh conversion at each test and
its coefficient satisfies
$(g+1)M^{5/4}\le(s+1)u^{15}\le T_0u^{15}=u^{20}$.
For $T_0\le s\le B$
the untruncated single-move bound has $g\le s/2$ and radius at
most $r_o=O(M)$, giving coefficient
$O((1+B)M+M^{3/2})=O(u^{20})$ by Proposition~\ref{ord:calls}.
The cube-root and square-root procedures cost at most coefficients
$M^{5/3}$ and $M^{3/2}$ respectively. A weighted retry starts from the answer
already committed.

We need two properties of the distance-limited call in the
upper and middle bands, before any observation on its answer.
\begin{enumerate}
\item For a tight competitor $(K,S)$, there exists an ordinary competitor
      leaving $|S|$ singletons and at distance at most
      \begin{equation}\label{band:radius}
      R(K,S)=4\bigl(e_E(J,K)+t-|S|+4B\bigr).
      \end{equation}
      One changed owner costs at most four ordinary pairs, by
      Lemma~\ref{ord:owners}. In the upper band there are at most
      $M/h=B$ omitted owners, by disjointness of the row counts.
      In the middle band each hidden site requires at most one
      exposed owner. Even if the interior masks change, the rival
      can be restricted to these owners and the owners of differing
      visible pairs. Indeed each such leaf occupied at least $4h$
      rows at entry, so by disjointness there are at most
      $M/(4h)\le B$ leaves. The substitution preserving the
      singleton set and visibility is given at the end of
      Section~\ref{ct:middle}. Thus even $4(e_E(J,K)+B)$
      suffices in both cases. We retain the weaker
      \eqref{band:radius} to simplify the ensuing bounds.
\item Suppose the returned solution leaves $t'$ singletons and the
      competitor leaves $|S|\le t'$. With $d=t-t'$ and $z=t'-|S|$,
      the comparison will give
      \begin{equation}\label{band:competitive}
                z\rho\le d\,R(K,S),\qquad
                \rho\le2L_*+R(K,S).
      \end{equation}
\end{enumerate}
The first property asks only for existence of a nearby ordinary
competitor. No hypothesis on tie breaking inside a block is needed.

Here is a derivation of the second property that also covers the
last interval when its matrix update is omitted. Fix the ordinary
competitor at distance at most $R=R(K,S)$ from the designated set.
Its profit is $(t-|S|)/2$ by the two-unit identity for completed
selections. This is at least the returned profit $d/2$, so the
competitor's advantage is nonnegative at every interval boundary.
Take any successful interval of $v\ge1$ moves of common length $a$.
Write $x,y$ for the distances from the designated set immediately
before and after it. Its endpoints are at distance $va$ by
Section~\ref{ord:metric}, even if the procedure has replaced
its earlier representatives in the course of a batch. If the
competitor has $q\ge0$ more pairs than the interval's output,
its advantage at entry is $q+v>0$. Thus
Lemma~\ref{ord:compare} and two triangle inequalities give
\[
        (q+v)a\le x+R,\qquad y\le x+va .
\]
It follows that
\[
       qy\le qx+vqa\le(q+v)x+vR.
\]
The left side is the new advantage times the new distance. This
quantity starts at zero. Summing the bound over intervals gives
$(z/2)\rho\le(d/2)R$. Also $y\le x+va\le2x+R$ on the final
interval, whose entry is within $L_*$. This proves both claims
without a condition on the final overshoot
(see Section~\ref{app:halving} for an example). If there is no successful interval,
$\rho=d=0$ and both inequalities are immediate.

\begin{lemma}[Retry bound]\label{band:retry}
Consider consecutive upper or middle calls at the same numerical
prices, marks and observation set $E$. Suppose each starts and
ends clean on $E$ and commits a drop $0<d<B$.
Then there are at most $1+\lfloor\log_2 m\rfloor$ such calls.
Here an endpoint and the next starting state may differ by
a choice of witness of the same working cost with the same
live set and exposed memberships.
\end{lemma}
\begin{proof}
At a state $(J,I)$ put
\[
   H(J,I)=\max\bigl(\{0\}\cup
       \{t-|S|\mid (K,S)\text{ is a tie from }(J,I),\,
                            e_E(K,Z)<B\}\bigr).
\]
This maximum is used only in the proof. It is unchanged
under the stated choice of witness, since the defining
tie equality depends on $J$ only through $w_Z(J)$.
Let $(J',I')$ be the committed exit. For any competitor
$(K,S)$ in the new maximum, $S\subseteq I'\subseteq I$ and
\[
 w_Z(K)-w_Z(J)=\lambda(I'\setminus S)+
                  \lambda(I\setminus I')=\lambda(I\setminus S).
\]
Thus it is also a competitor for the old state. We have
$e_E(J,K)\le e_E(J,Z)+e_E(K,Z)<2B$.
Write $z=|I'|-|S|$. If the call reached the cutoff, use
$\rho\ge L_*\ge32B$, $t-|S|=d+z$ and
\eqref{band:competitive} with this rival to obtain
\[
               32Bz\le4d(6B+d+z).
\]
If $d<B$ and $z>d$, the right side is strictly smaller than
$4(6Bz+Bz+Bz)$, a contradiction. Thus $z\le d$ and
$2z\le d+z\le H(J,I)$. The new maximum is at most half the old one.
If a call ended below the cutoff, it was exhaustive, and the new
maximum is zero. The actual exit is
itself a clean competitor and $d>0$, so the old maximum was positive.
Its binary length decreases at each such step, starting at
most at $1+\lfloor\log_2 m\rfloor$ and ending at zero if all
such gains are exhausted. Here the binary length of zero is zero.
\end{proof}

For later use take the actual exit as the competitor in
\eqref{band:competitive}. When the entry and exit mismatches
and $d$ are all below $B$, the same triangle inequality gives
$R<4(2B+B+4B)=28B$, whence
$\rho\le2L_*+28B\le4L_*$. Thus the argument gives two different
controls. The binary length counts small retries. The distance
bound limits the work of recovering the actual exchange.

\subsection{The two outer bands}\label{band:sides}

At the entrance to a common stage the residual count determines the
band. This routing parameter is separate from the current count $t$
used in \eqref{band:radius}. In the side loops the initial parameter
is retained on retries. The middle procedure passes the fixed value
$B$ to its ordinary calls, even for a pending retry after the count
fell below $T_0$. It checks for leaving the band at a completed stage.
The profit $g$ is measured on the particular answer returned by a call.
\begin{center}
\begin{tabular}{lll}
\toprule
Band & Stage entry & Ordinary call of profit $g$\\
\midrule
Upper & $t>B$ & $u^{16}$\\
Middle & $T_0\le t\le B$ & $u^{14}+g u^{12}$\\
Lower & $t<T_0$ & $(g+1)u^{15}$\\
\bottomrule
\end{tabular}
\end{center}
These coefficients follow from \eqref{ord:fees}. In the upper
band $M^{4/3}=u^{16}$. For single-move calls in the middle band
the distance term is $O(L_*\sqrt M)=O(u^{14})$ and the gain
term $O(gM)=O(g u^{12})$. We still have to pay for updating
the weighted dictionary.

We give a count valid for any prefix of the active visits in an
upper stage. Put $f=2+\lfloor\log_2 m\rfloor\le3L(m)$.
Each visit is charged coefficient $u^{16}$. This covers the
test of membership, an ordinary call if made, and full
reconstruction even for a candidate not committed. Indeed
a full update costs coefficient $u^{15}$ and an observation
costs $u^{16}$ by Theorems~\ref{rs:rebuild} and~\ref{rs:repair}.
At a clean active state reserve $u^{16}$ for each bit of
$H(J,I)$ and one more $u^{16}$ for a final check. At a stopped
state or one requiring observation reserve zero. Thus the initial
reserve is at most $fu^{16}$.

A visit with drop at least $B$, or an observation changing
at least $B$ marks, can pay for itself and a new reserve
from $(f+1)Bu^8=(f+1)u^{16}$. Otherwise it starts clean.
A small positive drop ending clean spends at least one bit by
Lemma~\ref{band:retry}. If the small drop first creates a
mismatch of at least $B$, use the final-check allowance on
that visit, leaving reserve zero. The next visit must observe,
even if no singleton remains. A terminal test also consumes
at most the final-check allowance. Subtracting the new
reserve on each visit and summing gives the upper bound
\[
        f u^{16}+(f+1)(d_{\rm tot}+a+b)u^8 .
\]
Here $d_{\rm tot}$ counts all removed singletons in the loop
and $a,b$ count its mark changes. There are at most $\mathcal A/B$
upper stages, since each starts with $t>B$ and $\Delta\ge1$.
Across these stages the sum of the $d_{\rm tot}$ is at most $m$.
Using now the global $a,b$, the sum of the bounds is at most
\[
 \frac{\mathcal A}B f u^{16}+(f+1)(m+a+b)u^8
 \ \le\ (f+1)(m+\mathcal A+a+b)u^8
 = O(u^{20}L(m)^2)
\]
by Lemma~\ref{band:w6} and $m\le u^{12}$.

The bound on retries is separate from the stopping proof of the
two side loops. While active, the guard has integer rank
\[
       1+(2p_*+1)t+|J\mathbin{\triangle} Z|.
\]
An observation decreases the last term by $e_E(J,Z)\ge B$
while preserving $t$, independently of the new mask chosen
afterwards. A committed pivot decreases $t$ by at least
one and the last term is always at most $2p_*$. Thus each
continuation strictly reduces this rank. The last active
visit changes to the idle state of rank zero. As
$1+(2p_*+1)m+2p_*=(m+1)(2p_*+1)$, the loop fits within
$(m+1)(2p_*+1)+1$ visits, including its final stop check.

In the lower band there are no observations. To include the
full reversal of any candidate and the empty final visit, charge
$(d+1)u^{15}$ per active visit, where $d=0$ at a terminal
test and $d=2g$ on each positive return. This dominates
$(g+1)u^{15}$. Each continuing visit has $d\ge1$, so the
coefficient for a loop is at most $(1+2d_{\rm tot})u^{15}$.
In fact after the first successful call the maximum is attained.
Each completed lower common stage decreases $t+V^+$, by the
endpoint alternative in Section~\ref{band:progress}. If it
reaches a tie without contraction, the first maximum must
remove at least two singletons. The count of these stages is
at most $3T_0$ and their total removal at most $T_0$. The
sum of the loop coefficients is at most
$(3T_0+2T_0)u^{15}=5u^{20}$. The extra movement groups for
$t\le h$ were counted in \eqref{band:blocks}.
For a telescoping proof use
$\min(t,T_0)$, $\min(t+V^+,3T_0)$ and $\min(t+V^+,3h)$.
They never increase even before the lower band. At a relevant
entry the untruncated count is within the corresponding cap
since the tree is reduced. Special steps between common stages
can therefore be left out of these three upper estimates.

\subsection{The middle band and the lifetime of a cut}\label{band:middle}

A full update with coefficient $u^{15}$ in each of the
$\widetilde O(u^6)$ stages estimated below would give an
upper bound with exponent $21$. We instead make many exchanges
on a shallow exposed dictionary and restore the deep subtrees
together. A period is one use of the hidden domains chosen at
its beginning. An entry observation ends a period immediately
and also counts.

First remove the two-axis records with an empty turn
(Theorem~\ref{rs:rebuild}). On each path to a real pair read
positive branches from the root. Stop at the first whose inner
end has cumulative length greater than $4D$, or at the pair
if none does. At a positive stop keep any subtree with fewer
than $4h$ rows accessible in full. Replace each larger one by
a virtual leaf and save its entry data.
Never cut an isolated singleton pair. One numerical unit advances
the dictionary clock by two ticks. Start another unit only when the
elapsed time is less than $D$. A period therefore lasts less than
$D+2$ ticks. On each path only a top branch can shorten at a tick,
and an exchange leaves lengths unchanged. The cumulative length to
the inside of a marked cut stays above $4D-(D+2)>0$. Thus no
deferred branch can open.

On continuing after a positive drop keep exactly those hidden
domains and on the remaining real paths renew the stops
with threshold $4D+\theta$, where $\theta$ is the elapsed tick
count. A continuation with zero drop keeps the existing stops.
By \eqref{rs:distance} and integrality at most $4D+\theta$ positive
records precede a stop. There are at most $M/(4h)$ virtual
leaves by disjointness at entry. At a surviving positive branch
the row change is the difference of the current and entry
pivot-side signs by \eqref{rs:formation}. Its absolute value
is at most two across \emph{all} turns. Lemma~\ref{rs:sight}
gives the bound $4h+1$ on the number of rows at every real
terminal, even after renewal inside an old small subtree or
compression of a unary chain. This leaves room for the extra
test row in $H=4h+2$.

\paragraph{A movement interrupted by the clock.}
Record the starting tree, the elapsed numerical width and a flag
distinguishing a movement from an immediate retry. For a movement,
compute the public cap from the incident edge lengths and $d_{\max}$,
less the width already advanced. For a retry the cap is zero.
With $\theta$ elapsed ticks, the loop can advance at most
$\lceil (D-\theta)_+/2\rceil$ numerical units. Test after each unit
for the public cap or a zero-fee gate in the exposed dictionary.
By Section~\ref{dc:probe} and \eqref{rs:represented} the latter
test detects a tight two-removal. Before the true endpoint
the local inequalities at moving sites are strict and no edge has
vanished. At the endpoint, in the absence of a positive removal,
an edge must have vanished. Lemma~\ref{ct:arrival} proves that this
loop stops at the earlier of the true endpoint and the period limit,
with arrival taking precedence in case of equality. A search strictly
inside the movement has zero drop. Its test and return are paid for.

A suspended movement saves its original request and adds only the
newly advanced width to its elapsed counter. At fixed $I$ and costs,
replacing a basis by another of the same minimum cost cannot change
$\mu_{ij}$, since the subtracted base cost is the same. Thus the
movement may resume on a restored basis. A new period starts with a
new exposure test. If it triggers an observation, including at a
suspension, install the updated costs and take the current tree as
the new origin with elapsed width zero. A pending retry stays a
retry. For a pending movement the current state is exhausted and
observation creates no tie, so a fresh width is valid. In either
case only newly travelled distance contributes to $\mathcal A$.
A retry at zero width may still be handled at an exhausted
period clock. The next positive unit requires a fresh period.
The exact tests when observation and retry coincide are in
Section~\ref{ct:middle}.

\paragraph{What a virtual leaf must preserve.}
On the exterior algebra let $c_i$ denote left multiplication by $e_i$,
$\partial_i$ left contraction, and $F_i=c_i+\partial_i$.
Then $F_i^2=1$ and distinct $F_i$ anticommute. For alternating $K$ put
\[
 \mathcal C(K)=\prod_{i<j}(1+K_{ij}\partial_j\partial_i),\qquad
 r_K=\pi_0\mathcal C(K),
\]
where $\pi_0$ extracts the scalar coefficient. At a leaf the exposed
choices are empty or two axes containing its current pivot.
Lemma~\ref{rs:leaf} identifies the equality responses with
these choices. In the notation of Section~\ref{rs:defer},
each hidden leaf $X$ keeps the map
\[
          B_X=F_b\mathcal C(W)\mathcal L(T)F_a B_X^0
\]
up to a common nonzero factor. Here $a,b$ are the entry
and current pivots and $\mathcal L(T)$ extends the row
map $e_i\mapsto\sum_j T_{ij}e_j$ to exterior products.
The shifts $\gamma,\xi$ in \eqref{rs:outside} subtract
the changes of origin from the entry fee and side totals
in \eqref{rs:loss}. On each fixed grade the resulting
equality coordinates are obtained by the invertible block
\eqref{rs:block}. Move every new self-contact, including
contacts at unselected leaves, back into this map by
\eqref{rs:incorporate} before applying the next ancestor
transformation.

For a nonsingular exchange set $U$ the principal pivot identity
\eqref{rs:ppt} sends the root functional to
\[
                 (r_K F_U^{-1}1)^{-1}\, r_K F_U^{-1},
\]
using ordered products of the $F_i$. The factor is defined by the
nonzero coefficient of the chosen exchange. If $U$ includes the two
axes of a virtual leaf, its saved map receives the corresponding
forward flip. Composing cancels the two leaf flips. Absorbing a
self-contact is composition by its contraction operator.
There are also changes of basis inside the surviving exposed
real pairs when two-axis records are removed. These act on
the input by a block diagonal $\mathcal L(V_*)$ from
\eqref{rs:pairdual}. Writing $A_*$ for the genuine toggles
and $\iota$ for inclusion of survivors, the induction of
\eqref{rs:invar} gives
\[
     r_{K_{\rm out}}\prod_X B_X
               \sim r_{K_{\rm in}} F_{A_*}^{-1}\mathcal L(V_*)\iota
\]
on \emph{every} input monomial with the same nonzero
proportionality factor. This matters because a contact
between two individual axes must later be recovered even if those
axes do not form a pair. The ordered signs in Lemma~\ref{rs:principal}
give the same identities in characteristic two.

At closing, realize the nonzero root coefficient by fixing actual
internal choices while preserving nonvanishing. The nonzero
products selected in Section~\ref{rs:select} determine a set
$S$ of axes consisting of whole hidden real pairs. To
compile a flip $F_j$, insert a mandatory axis $z$,
move the old contacts of $j$ to $z$ including any contacts
with earlier mandatory axes, and leave the new $j$ with the
single contact $K_{zj}=1$. In the output use the map
$e_z\mapsto e_j,\ e_j\mapsto0$ fixing the other axes.
Write $z$ immediately after the earlier mandatory axes and
before the input word. An input omitting $j$ then gets
the missing letter via $z$. If $j$ is in position $i$,
the output map kills the term leaving $j$ uncontracted,
and expanding $(z,j)$ gives the sign $(-1)^{i-1}$.
This proves \eqref{rs:insert} on all monomials.
The entry and current pivots get distinct mandatory axes even when
their indices coincide. By Lemma~\ref{rs:joint} the nonzero
coefficient guarantees nonsingularity of the joint principal block
of mandatory and selected axes. It makes no demand on the
mandatory block in isolation.

After that pivot, restrict to real coordinates. Odd principal
submatrices recover the required pivot lines via their kernels.
Above the cut use the exposed table. At the cut the current pivot
functional is tested in the augmented table. Strict descendants
first use the saved local table, with the deferred correction
composed at the cut. Sections~\ref{rs:normalize}--\ref{rs:agenda}
prove the three cases and construct the two lists of kernel requests.
The result is one real completion and a corresponding dictionary.
The exposed memberships and the residual singleton mask used by
the next observation are unchanged.

\paragraph{Cost at a period boundary.}
For each real label flip its stored membership exactly when the
first leg is selected in $S$. This supplies the same answer used
in the joint pivot. With $v$ hidden leaves and $c'$ intervals
in the common order, the short parameters of the two kernel
batches are
\[
            |S|+2c'+1,\qquad |S|+2v+2c'+1 .
\]
The second includes both mandatory axes per leaf.
By \eqref{rs:sizeofS}, $|S|\le\sum_X(2r_X+2)\le2M+2v$,
where $r_X$ counts leaf rows at entry. Thus both are $O(M)$
by $v\le M/(4h)$ and \eqref{rs:parts}. For common padded
width $w'=O(N)$ the long parameter is at most $w'+2c'+1=O(N)$
by Section~\ref{rs:returncharge}. Apply Lemma~\ref{vr:all}
to the two lists. Since $M^{5/4}=u^{15}$, Theorem~\ref{rs:return}
gives coefficient $u^{15}$ for the two boundaries together,
including selection, extraction of the input, and rebuilding
the compressed representation. When requested, repricing uses
coefficient $u^{16}$ by Theorem~\ref{rs:repair}. It uses the saved
exposure set on the restored dictionary before taking the next cut.

\subsection{The price of one middle exchange}\label{band:middlecost}

A crucial point is that the size of the output of the recovery
procedure can be bounded \emph{after} running it. Call a middle
return quiet if $d<B$ and there is no exit observation. Its entry
and exit mismatches are below $B$. The recovered mask counts real
labels in the exposed symmetric difference and virtual labels.
The real part is bounded by the sum of the two mismatches. Each hidden leaf can contribute at most one virtual
label. There are at most $B$ such leaves. Thus even $3B$ bounds
the number of labels. The program allows $4B$
(Section~\ref{rs:interface}).
Use the committed answer as competitor, even if some
of its hidden labels are known only to exist. Indeed
$e_E(J,J')\le e_E(J,Z)+e_E(J',Z)<2B$, so the radius
\eqref{band:radius} is less than $4(2B+B+4B)=28B$.
By \eqref{band:competitive} this gives
$\rho\le2L_*+28B\le4L_*$ for the \emph{actual} ordinary answer.
Lemma~\ref{ord:owners} is used only for its nearby competitor,
and a root choice need not change a real pair.

\paragraph{Recovering the chosen support.}
Take $\alpha=5/4+\delta$. Apply Theorem~\ref{rc:upper} with
row bound $r'$, common width $n'$ and depth $D'$.
At an internal test with $q\ge1$ rows there are at most $8q$ slots over the
two orientations and their child row counts sum to at most $q$.
Reserve all $8q$ slots at $O(n'L(640n'))$ per slot, including
the local search and routing. The sum of $q$ at one depth is
at most $r'$. The real subtrees where this procedure
stops are disjoint, so one copy of their rate $\beta$ suffices.
The nonlinear charges inside a subtree telescope by
\eqref{ord:excess}, since every indispensable child has a
positive output count. At the root the
two terms of Section~\ref{sec:response} remain separate. The
first counts the side $\ell$ of the root test. Each of
the $a$ selected parts uses at least one inserted pair
(two for a group, one for a pure column pair).
Thus $a\le i$. With $\rho=2i-d/2$ from \eqref{ord:exact}
and $d/2$ the net gain, $d/2\le i\le\rho$ and
$\ell=a+d/2\le 2\rho$. The second term counts the $k$
returned labels. The terminal subtrees use
$\beta=H^{1/4+\delta}L(n')^2$ for $H=4h+2$.
In \eqref{rc:uppercost} take $D'\le5D+2$,
$r'=m+t\le M$ and $n'=O(N)$ including the identifiers.
Since $H=O(u^4)$ and $H^\delta=O(M^\delta)$, the row term is
\[
 n'r'\big((D'+1)L(640n')+\beta\big)
    =\widetilde O\big(NM(u^2+u M^\delta)\big)
    =\widetilde O(Nu^{14}M^\delta).
\]
For a quiet return $\ell\le2\rho=O(u^8)$ and $k\le4B$.
Thus $E_\alpha(\ell)+E_\alpha(k)=O(u^{10}M^\delta)$.
For unrestricted returns $\ell$ is bounded by the number
of rows in the whole root test. The selected physical
support \emph{after} substituting the $k$ labels consists
of $2k+d$ distinct axes. Its alternating square is nonsingular
and bipartite, so $k+d/2\le m+t$. Both counts are $O(M)$
and $E_\alpha(\ell)+E_\alpha(k)=O(u^{15}M^\delta)$.
The resulting recovery coefficients are $u^{14}$ and $u^{15}$
respectively. A zero-drop call keeps the old solution.

\paragraph{Updating the table.}
The physical reversal makes an executable choice based on the
returned masks. With $k$ used labels it takes the short branch
precisely for $k\le4B$ and $d\le B$.
The number of pivot axes is at most $2k+d\le9B$.
A quiet positive return always passes this test. The thin pivot routine with row count
$a\le3M$, pivot count $b'\le9B$ and width $n'=O(N)$ has charge
\[
     (a+b'\sqrt a)\,a^\delta n'=O(NM^\delta u^{14}).
\]
Substitute the actual old and new tables in \eqref{rs:smallbill}.
By \eqref{rs:shallow} their interval depth is $d'=O(u^4)$.
Hence $(b'+2d'+1)^{1/4+\delta}=O(u^2M^\delta)$ multiplies
an $\widetilde O(NM)$ term. Here the scalar part for the pivot uses
$\widetilde O(M(N+M)+Nu^8)$, including the binary
records added since the last preparation. In addition
allow $\widetilde O(NM(D+1))$ to prepare the short
directory for each search by Section~\ref{rs:perioddepth}.
The new self-contacts of virtual leaves are transferred
after pivoting and before applying the ancestor changes.

For an unrestricted return the full update has coefficient $u^{15}$.
Write $C=u^{14}+g u^{12}$ for the ordinary coefficient and
$\omega$ for the indicator of an exit observation. The recovery
and reversal together have coefficient at most
$2C+\omega u^{15}$ up to common constants. Indeed a quiet
return uses at most $C$ up to those constants. For $d\ge B$,
$u^{15}\le B u^{12}\le2g u^{12}$, and in every other nonquiet
case $\omega=1$. Including the search gives
$3C+\omega u^{15}$, bounded since $2g=d$ by
\begin{equation}\label{band:one}
         3u^{14}+3d u^{12}+\omega u^{15}.
\end{equation}
The last term pays for the larger update and is separate from the
repricing cost. The short
and full routines both pivot on the reported support. The
ordinary procedure returns both the solution and its measured
distance. Thus the cheaper estimate needs neither a prediction
of the support nor selection of a different optimum. The clock
steps, the updates of the saved maps in \eqref{rs:ledger} and
the ordinary search itself are included in \eqref{band:one}
by the substitutions in Section~\ref{ct:cost}.

\subsection{Summation and termination}\label{band:total}

Let $l$ count periods, $w$ repricings and $d_0$ singleton
removals in the middle band. Count even a period ending at
an observation at entry. Within a period, cut the ordinary
call list just after each answer whose retry bit is clear.
A nonempty final piece is included even when it ends in a retry.
All later calls within one piece are at the same prices as
the first search of that piece.

Define $s_0$ to count calls immediately following a cleared
retry bit in the same period, excluding the last call of each
period. In particular the first call is excluded. These calls
begin new common movements and finish them before a period
boundary. This choice avoids charging a suspended movement as
if it had finished. We use three counts.
\begin{enumerate}
\item Every call counted in $s_0$ starts at a ready state and
moves at least one unit. At arrival there is a positive
removal, or else a numerical edge vanishes. Indeed the
exposed gate test detects every two-removal, and the
ordinary call makes a positive gain whenever possible.
An observation cannot intervene between such an arrival and
the search. For $t>u^6$ charge $u^6+1$ to the area actually
traversed by this call. For $t\le u^6$ we have $V^+\le2t$
at entry and can charge the decrease of $\min(t+V^+,3u^6)$.
This quantity never increases. Thus
\[
         s_0\le3u^6+\mathcal A/(u^6+1)
                       =\widetilde O(u^6).
\]
\item A period ending by timeout has at least $D$ dictionary ticks
at $t\ge T_0$. Thus its contribution to twice the area is at
least $T_0D=u^7$. An observation ends a period with at least $u^8$
changed marks. All remaining exits are followed by rule 3
or leave the band permanently. Allow one final exit in a prefix.
With $j'\le j+1\le97L(m)$ exits, \eqref{ct:windows} gives
\[
       lu^7\le2\mathcal A+a+b+j'u^7,\qquad wu^8\le a+b,
\]
where $a,b$ count all added and removed marks, respectively.
It follows that $l=\widetilde O(u^5)$ and $w=\widetilde O(u^4)$.
\item The residual set only shrinks, so $d_0\le B$. This pays
for the variable term in \eqref{band:one} even when a single
successful call accounts for most of the remaining profit.
\end{enumerate}

Within each piece, before the last call, both mismatches
are below $B$ and $0<d<B$, since some singleton must remain.
Lemma~\ref{band:retry} bounds the number of calls per piece
by $f\le3L(m)$, including the last call. Except possibly
for the first and last pieces in a period, each piece starts
with a call counted in $s_0$. With the extra allowance of one
piece per period as in \eqref{ct:visits}, the total search
coefficient in \eqref{band:one} is bounded by
\[
       3u^{14} f(s_0+3l)+3d_0u^{12}+wu^{15}.
\]
Add $O(lu^{15}+wu^{16})$ for boundaries and repricings.
The critical exponents are $14+6$, $12+8$, $15+5$ and $16+4$.
All are $20$. In particular a full repricing is charged only when
marks change.

\roomforproof{38}
\begin{proposition}[One digit]\label{band:digit}
For a positive-height input satisfying both boundary conditions
of Section~\ref{wt:stamp}, with the next prefix given by
\eqref{wt:gap}, one deterministic digit pass reaches $t=0$,
returns a complete basis optimal at its final working costs,
and supplies both boundary conditions for the new prefix.
It has base time $\widetilde O(N M^{5/3+\delta})$,
including local read charges in the convention of
Lemma~\ref{op:paced}. With zero incoming surcharge the
same estimate holds for its charged time.
\end{proposition}
\begin{proof}
Use the controller of Appendix~\ref{full:control}. The side-loop
rank was given in Section~\ref{band:sides}. Inside a period use
\[
      2(t+(D-\theta)_+)+{\bf1}_{\text{retry}} .
\]
A continuing exchange with positive gain decreases $t$.
Without a drop, a new movement advances the clock. A zero-width
retry with no gain clears the retry bit. All these changes
strictly decrease this nonnegative rank. The period counts hold
on prefixes, so each observation, timeout and return to the
outer rules is covered without assuming termination.

For the outer loop use the indicator $b_X$ that $t_X\ge T_0$ and
the next rule is common. Proposition~\ref{ct:fuel} proves
\[
       1+b_Y\le \mathcal A_{XY}+2j_{XY}+b_X ,
\]
where the counters refer only to this transition. A return from the
middle band may use up the indicator without completing a movement.
Each special step contributes two, enough to replenish it.
Telescoping shows that the number of active steps is at most
$\mathcal A+2j+1$. By Lemma~\ref{band:w6} this is strictly below
the programmed bound $10^7u^{13}$. If a singleton remained after
this many iterations all would have been active, a contradiction.
With $I=\varnothing$ no positive numerical cut can remain,
since each such cut must split $I$ oddly. Thus $P=w_Z(J)$
and \eqref{band:amount} proves optimality for the working
cost on the extended trial. Every complete basis has the
same private labels by \eqref{wt:extension}, so the ordinary
part is optimal after removing them. By Sections~\ref{wt:exit}
and~\ref{wt:pack}, including the terminal read and compression,
the restricted basis and mark masks together with the packed
table restore \eqref{wt:minor}, \eqref{wt:attained} and
the layout conditions. This assertion concerns one pass.
The elimination of marks from the final objective in
Section~\ref{wt:round} uses it by induction.

Section~\ref{ct:cost} combines the middle accounting with the
two outer bands, the movement bounds and the initial and special
full calls. This gives coefficient $\widetilde O(u^{20})$.
The bounds include the final tests and the idle iterations of
the loops. The program returning the completion uses the same
searches and restorations as these cost bounds. Finally
$u^{20}=M^{5/3}$, which gives the stated time.
\end{proof}
\clearpage
\section{One execution and the main theorem}\label{sec:formal}

\subsection{How the program determines the answer and the time}\label{sec:price}

A program is a finite, typed expression. Ordinary blocks use
the scalar operations of Section~\ref{sec:result}, arrays with
defaults, fixed products, projections, composition, tests and
loops. Their recursion has a supplied depth or halves a positive
integer down to a stopping value. The outer program combines
these blocks and the table operations below by composition,
pairing, tests and counted loops. A variable input enters
only through the prescribed arrays and sizes. In particular an
optimal basis or a minimum cost used for comparison can enter the
program only if a procedure has computed it.

Write $A[x]$ for the value of an ordinary block $A$ on input $x$ and
$\mathcal T(A,x)$ for its time in the same evaluation. The base
read price is one. Pairing two results costs the sum of their
computation times. Wiring an available value or projecting a
component costs zero. A read uses the array version designated by
that component. Writing one cell gives a new version with all
other cells and older references unchanged. The rules include
\begin{align*}
 \mathcal T(B\circ A,x)
   &=\mathcal T(A,x)+\mathcal T(B,A[x]),\\
 \mathcal T(\operatorname{branch}(P,A,B),x)
   &=\mathcal T(P,x)+1+
     \begin{cases}
        \mathcal T(A,x)&P[x]=\mathrm{true},\\
        \mathcal T(B,x)&P[x]=\mathrm{false}.
     \end{cases}
\end{align*}
After computing a loop count, the counted loop costs
$1+\sum_i(t_i+2)$, where $t_i$ is the time of the body on the
actual state at index $i$. Appendix~\ref{full:execution} specifies
the scalar guards and recursive calls. A time estimate $O(T(i))$
for producing $f(i)$ from a representation $a(i)$ requires
\emph{one} program and one constant valid for every $i$. The index
$i$ itself need not be available. The program can compute a
stopping test from a state. It has no instruction that consults
the time bound in the proof.

\paragraph{Computing entries on demand.}
Suppose a factored table has dot products of length $k$ as entries.
A reference is cheap to pass. Reading an entry requires the $k$
products and additions and the individual reads of the factors.
For work suspended in this way the execution carries a surcharge
$q$ on every read. An ordinary block of base time $t$ costs
$t+jq$ for some $0\le j\le t$, as proved in
Section~\ref{op:reserve}. If an entry procedure costs at most $b$
at unit read price, a price of $(1+q)(1+b)$ covers access and
evaluation, even if the procedure itself reads earlier tables.
A temporary table retains this price through the copying of the
necessary output. A permanent table uses copied scalar data and
separate opaque references to older records. Each access to an
older record then has its own read, so $\max(q,b)$ is sufficient
as the outgoing surcharge.

Execution determines the value, the number of ticks, the outgoing
surcharge and a validity condition. The condition requires coverage
at \emph{all} indices of each installed procedure, including
default cases and nested tables. For the local scalar expressions
the price is derived from the expression itself. No branch can
test validity. The proof of Lemma~\ref{op:paced} checks the
executed components and their actual inputs in order. Suppose
the initial surcharge is $q\le K$ and the incoming arrays can be
read at price $1+q$. If every permanent installation asks for at
most $K$ and all entry bounds have been justified, the outgoing
surcharge is at most $K$ and the charged time is at most
$1+K$ times the base account. That account already pays the local
factors. All charges are made in full even when a particular
entry could be computed for less. We start with $q=0$.

\subsection{Proof of the main bound}\label{sec:combine}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $F$ and $\varepsilon>0$. Take
$\delta=\min(\varepsilon,1/2)$, $\eta=\delta/2$ and
$k=\lfloor2/\delta\rfloor+1$. Then $k>1/\eta$ and
$\eta+1/(4k)<\delta/2+\delta/8\le\delta$.
Fix the corresponding formulas of Appendix~\ref{full:arithmetic}
and Section~\ref{ord:products}. For the local movements and full
contact computations in observation repairs, fix also the formulas
with slack $1/12$ of Section~\ref{rs:interface}. These give
$M^{5/4+1/12}=u^{16}$ at $M=u^{12}$ for all choices of the
external $\delta$. Fix the orders of traversal
allowed by the algorithms. Use the specified priorities and
resolve residual ties by fixed scan orders. This gives the same
finite program for all the input dimensions. In what follows,
any iteration limits used by the program are computed from its
data or fixed in advance. $W$ occurs only in the analysis.

\emph{Input and coordinates.}
We describe exactly what the program receives. The array indices
used by the program start at zero. Its two sizes are $r,p$.
Its three arrays, with zero defaults, contain
\[
 \begin{aligned}
 A_0(a,j)&=X_{a+1,j+1}, & 0\le a<r,\quad&0\le j<n,\\
 w_0(i)&=w_{i+1}, & &0\le i<p,\\
 \ell(2i+b)&=\pi(i+1,b)-1, & &0\le i<p,\quad b\in\{0,1\}.
 \end{aligned}
\]
The matrix uses an array of row references. The pairing assumption
implies $n=2p$ and supplies the identifier array $\ell$. No search
for a pairing is required.

The rearrangement tabulates $A_0(a,\ell(j))$, retaining the weight
array and both sizes. Use $r$ rows if $p>0$ and zero rows otherwise,
and $2p$ columns if $r>0$ and zero columns otherwise. At positive
dimensions each loop body reads the row reference, column identifier
and scalar and writes a cell. Creating and installing each row,
including loop overhead, costs $O(n+1)$, so the total is
$O((r+1)(n+1))=O(nr)$. At a zero dimension both loop lengths vanish.
The paired algorithm then returns the all-false default in constant
time without scanning the weights. This is optimal since a nonempty selection would require at
least two columns and positive rank.

Henceforth suppose $r,n>0$. For each $J\subseteq[p]$, the restriction
of the new matrix to the two legs of the pairs in $J$ enumerates
the original columns in $V(J)$ exactly once. Permuting column
indices preserves rank, including when the values in some columns
coincide. The feasibility condition and the signed weight of every
selection have therefore been preserved.

Set $H=\min(r,n)$. The scan for $U$ in Section~\ref{wt:copies}
uses $O(p+1)$ signed scalar operations and reads, by testing
the sign, negating a negative weight and taking a maximum with
the running bound. If $r>n$,
apply elimination to the transpose of the rearranged matrix,
then copy the $n$ indicated rows as in Appendix~\ref{app:elim}.
Transposition and copying take $O(nr+n^2)$ and the elimination
takes $O_{F,\delta}(rn^{5/4+\delta})$ by
Section~\ref{ord:products}. In this case
$rn^{5/4+\delta}\le nr^{5/4+\delta}\le nr^{5/3+\delta}$.
If $r\le n$, use the rearranged matrix directly. The two-copy
matrix with its connector basis and cost array takes $O(nH)$
further operations.

\emph{Iteration.}
Call the number of passes $d_*=L(H)+L(U)+3$, reserving $d$ for
the exponent in \eqref{eq:bound}. Count $L(x)$ by halving $x+2$
with downward rounding until it falls below two. After $i$
halvings its value is $\lfloor(x+2)/2^i\rfloor$, so there are
exactly $L(x)$ steps. Form $T_0,\ldots,T_{d_*}$ as in
Section~\ref{wt:stamp}, paying $O((d_*+1)(n+H+1))$ for all
counting, cell operations and loop controls. At pass $j$ a row
reference gives access to $T_{d_*-j}$, with each subsequent
cell read charged. In particular the program never computes a
prefix by starting the halving process again.

Inductively after $j$ passes, $0\le j\le d_*$, keep the basis
and mark masks on ordinary labels and the packed extended
matrix, prices, cut indicators and lengths of Section~\ref{wt:stamp}.
Require both its boundary conditions, including
\eqref{wt:extension} and \eqref{wt:minor}--\eqref{wt:attained}
at twice the last working costs, and the prescribed array
representation. Since $T_{d_*}=0$, selecting the connectors with
zero marks, zero prices, no private pairs and no cuts establishes
the induction at $j=0$.

If $j<d_*$, clear the marks for the next search. Equation
\eqref{wt:gap} bounds the difference between the new nominal
cost and twice the old working cost by $0$ and $12$ on every
ordinary pair. The private costs are zero. The program of
Appendix~\ref{full:control} starts with the stored extension
and the singleton unit basis, using the comparison of
Section~\ref{wt:invariant}. The equality test in
Lemma~\ref{ord:remove} works on a constructed matrix. Each
bounded ordinary answer is realized on the stated set of
singletons by Appendix~\ref{full:recovery}. The nearby basis of
Lemma~\ref{ord:owners} serves only in the estimate. The program
keeps its chosen support and applies the exchanges in
Appendix~\ref{full:restore} to that support. Consequently
\eqref{ord:excess}, the bound for the root and the retries in
Lemma~\ref{band:retry} refer to one trajectory.

By Propositions~\ref{ct:fuel} and~\ref{band:digit} the pass
finishes within its loop limits with no singletons.
Sections~\ref{wt:exit} and~\ref{wt:pack}, with the construction
in Appendix~\ref{full:terminal}, give both boundary conditions at
$j+1$. This proves the induction through the last prefix. There
$c=(H+1)f$ and $g=4c-4z$ with $z_i\in\{0,1\}$. A complete basis
has $H$ pairs. A positive integral difference in $f$ therefore
costs at least $4(H+1)$ against a possible mark advantage of at
most $4H$, as in Section~\ref{wt:round}. The final minimizer of
$g$ minimizes $f$. Lemma~\ref{wt:lift} now makes the first $p$
bits an optimal selection for \eqref{eq:problem}.

\emph{Dimensions and total charge.}
Write $h_{\rm in}$ for the number of private pairs in the incoming
certificate. By induction $h_{\rm in}\le5H$. The dimensions in
Section~\ref{sec:bands} therefore satisfy
\[
 m=2H+2h_{\rm in}\le12H,\qquad p_*=n+H+h_{\rm in}\le n+6H .
\]
In particular $m+2p_*\le 24H+2n\le26n$.
By Lemma~\ref{ct:scale}, $M=u^{12}\le4\cdot40960\,m$ and
$N=4\cdot40960\,(m+2p_*)$. Put $a=L(n+r)$ and $b=L(W)$.
Then $L(N)=O(a)$, since $N+2$ is at most a constant times
$n+r+2$ and $a\ge1$. The same estimate works for every pass.
Using $u^{20}=M^{5/3}$, $H\le r$ and Section~\ref{ct:cost},
we can bound one pass in the base account by
\[
 C_0 N M^\delta u^{20} L(N)^{d_0}
 \ \le\ C_1 n r^{5/3+\delta}a^{d_0}
\]
for fixed constants and a nonnegative integer $d_0$. This
includes the terminal operations and inactive iterations.
The right side also covers one row of the prefix table, and
one such allowance covers the input preparation after increasing
$C_1$. Since $U\le W$ and $a,b\ge1$,
\[
      1\le d_*=L(H)+L(U)+3\le a+b+3\le5ab .
\]
All the base charges are thus covered by $O(d_*)$ such allowances.

The rearrangement is an ordinary block at surcharge zero and
leaves zero surcharge. Let $t_a$ be its time, $t_s$ the charged
time of the paired algorithm on its result, and $e_s$ the outgoing
surcharge of that algorithm. By Sections~\ref{ct:cost}
and~\ref{op:reserve} every permanent installation has a valid
request bounded by $D_0a$ for a fixed integer $D_0$. Apply
Lemma~\ref{op:paced} across \emph{all} passes with $K=D_0a$.
It follows that
\[
 t_a+t_s\le C_2 d_*(1+D_0a)n r^{5/3+\delta}a^{d_0},
 \qquad e_s\le D_0a .
\]
This adds at most one dimension logarithm. The only factor
depending on the weight bound comes from $d_*$.

\emph{Publishing the answer.}
The program retains the sizes while it computes the paired answer
once. Put $p'=p$ if $r>0$, $p'=0$ otherwise. In a fresh array with
false default write the first $p'$ answer bits at indices
$0,\ldots,p'-1$. In particular entry $j$ for $0\le j<p'$
represents input pair $j+1$ whatever the two column numbers of
that pair. Inductively after writing $i$ bits the first $i$ agree and all
later bits are false. Appendix~\ref{full:execution} counts this
loop at the actual outgoing price $1+e_s$, so including the
loop gives the exact time
\begin{equation}\label{eq:exact}
                 T=t_a+t_s+8+p'(e_s+4).
\end{equation}
At positive dimensions $p'\le n$ and $e_s\le D_0a$, so the last
terms are absorbed by the preceding bound. At a zero dimension
$p'=0$ and all three stages cost only a constant. Use $d=d_0+2$
and take a positive integer $C$ covering both cases. Since
$\delta\le\varepsilon$ and $r\ge1$ in the positive case, this
gives \eqref{eq:bound}.

Finally, every ordinary operation and every branch, loop and
table installation on these data has the validity and termination
properties proved in Appendix~\ref{full:execution}. The same
evaluation gives the output and the charges in \eqref{eq:exact}.
Its uniqueness for the fixed program follows by induction through
these operations, even if several selections have maximum weight.
\end{proof}

\roomforproof{28}
\subsection{Reading and checking the formalization}\label{sec:artifact}

The Lean sources for Theorem~\ref{thm:main} are in \href{https://github.com/tomabou/math/tree/cb518560cf3931b19baabdc307563e84492b56a8/weighted-linear-matroid-parity-nr53}{\lean{tomabou/math}}, directory \lean{weighted-linear-matroid-parity-nr53}.

The entry point of the accompanying Lean project is
\lean{NR53.weighted_linear_matroid_parity} in \lean{NR53/Main.lean}.
The field has instances \texttt{Field F} and \texttt{DecidableEq F}.
There is no cardinality hypothesis on it. A witness consists of
one program of type \texttt{Flow F (Paired.Data F) (Mem Bool)}
and the two integers $C,d$. These are quantified before the
input data and the analysis bound $W$. The types \texttt{Fin p}
and \texttt{Fin n} start at zero. The equivalence
\texttt{Fin p} $\times$ \lean{Bool} $\simeq$ \texttt{Fin n}
gives the array in Section~\ref{sec:combine} via \lean{Paired.data}.
The feasibility clause uses the rank of the original matrix
restricted to the columns named by
the two legs of each selected index. The optimality clause compares
with every selection passing this test. The project gives an
existence proof in a costed language. It supplies no native
solver binary.

Within \lean{NR53}, the theorem \lean{weighted_parity_layout}
combines the middle search with the outer controller and the explicit
output loop. The theorem \lean{weighted_parity_execution} adds
the paid rearrangement and obtains \lean{Paired.Statement},
including \eqref{eq:exact}. The final step \lean{Paired.Statement.paper}
takes this very composition as program. Its \lean{Flow.Returns}
proof gives the validity of the run from surcharge zero and fixes
its value and time. From it \lean{Flow.Returns.audited} obtains
\lean{Flow.Audited} along that run, and \lean{Flow.unique} gives
the uniqueness of the pair. The final statement retains the
upper bound, the audit, and the false tail of the result.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.41\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{}}
\toprule
Question & Entry files under \lean{NR53/}\\
\midrule
How are the output and time connected?
 & \lean{Machine.lean}, \lean{DelayFlow.lean}, \lean{InitLabReadAudit.lean}\\[2pt]
Where are the integral identities used?
 & \lean{Exponent.lean}, \lean{FastProduct.lean}\\[2pt]
How is a pair basis decoded?
 & \lean{Reduction.lean}, \lean{Setup.lean}, \lean{TieLabDigitsResult.lean}\\[2pt]
How is a shortest search charged?
 & \lean{HIShortest.lean}, \lean{Schedule.lean}, \lean{FastMaximum.lean}\\[2pt]
Which root responses can be empty?
 & \lean{FirecrestLive.lean}, \lean{GrebeReturn.lean}, \lean{RivalRoot.lean}\\[2pt]
Why do retries terminate cheaply?
 & \lean{Prefix.lean}, \lean{TieLabGuardLabels.lean}, \lean{TieLabGuardCertificate.lean}\\[2pt]
Which restoration is actually paid for?
 & \lean{WideLabDischargeResult.lean}, \lean{WideLabParcelPaid.lean}\\[2pt]
Where are all periods summed?
 & \lean{TieLabMeterBand.lean}, \lean{TieLabWalkCharge.lean}\\[2pt]
Where are all digits combined?
 & \lean{TieLabDigitTotal.lean}, \lean{TieLabDigitsLoop.lean}, \lean{TieLabOutputEstimate.lean}\\[2pt]
How are the input and output charged?
 & \lean{TieLabPairRun.lean}, \lean{TieLabOutputTime.lean}, \lean{TieLabPairStatement.lean}\\
\bottomrule
\end{tabular}
\end{center}

The following distinctions help in tracing the construction.
\lean{Computes} supplies an ordinary \lean{Code} block and a
pointwise upper bound. \lean{Fixed} makes that bound constant
on the whole input type. \lean{Paid} instead asks for one block
and a uniform factor on the supplied input family of
Section~\ref{op:basic}. For the outer language \lean{Flow},
\lean{Paced} is the two-allowance statement at the end of
Section~\ref{op:reserve}. These predicates all put the program
before the varying inputs. In the read audit, a \lean{Flow.core}
block satisfies the affine time identity.
For \lean{Flow.inside} and \lean{Flow.install} the audit checks
the charged copies and the lookup allowances down to nested
indices. The readability argument in this paper explains how
to use these conditions under the stated array primitives.

The project pins Lean~4.34.1 and its library dependencies. The SHA-256
digest of \lean{checks/proof-inputs.sha256}, which enumerates the
4,641 inputs to the recorded checks, is
\begin{center}
\footnotesize\texttt{64764951792ec9db2bf9ac512ce61cf8cd2c46571219431fab3904fea94731b5}.
\end{center}
The record covers a clean build of the three bundled libraries
and fresh kernel replays for \lean{NR53.Main} and separately
\lean{NR53}. The transitive axiom audit of 113,676 declarations
reports only \lean{propext}, \lean{Classical.choice} and
\lean{Quot.sound}. Classical choice can select fixed witnesses,
for example a multiplication formula. Execution still has to be
described by the costed syntax. The recorded Lean checks preceded
packaging. Packaging checked byte identity of the proof inputs.

The separate diagnostic \lean{ProofTrace.lean} follows references
in the types and terms reachable from the theorem within the
three libraries. It reaches 62,601 \lean{NR53}, 8,131 \lean{UMP}
and 1,018 \lean{OAI} declarations. The counts include generated
declarations and measure logical dependencies. The main theorem
imports neither the small-instance reference solver
\lean{NR53.RefCode} nor \lean{NR53.Worked}. The latter derives
the bits false, true, true for the three-pair example by applying
the theorem and proving uniqueness of the maximizer, over any
allowed field and in any column numbering. This deduction requires
no execution of the fast solver. Another supplement,
\lean{NR53.OperationAudit}, proves in \lean{Chip.realized}
and \lean{Chip.metered_entry} that ordinary code can evaluate
the local scalar expressions within their stated charges.

The same trace diagnostic matches 531 distinct direct references
concerning integer operations against \lean{docs/IntegerUses.tsv}.
For each reachable compiled declaration in the bundled libraries,
the check records each directly referenced name among seven
instructions and six wrapper lemmas once, together with the
referring declaration and its module. The 531 entries include
dependencies of generated declarations and proofs. One reference
in a loop can give rise to many operations. The check verifies the
keys and requires nonempty categories and notes. The interpretation
of these uses, including the absence of simultaneous arithmetic on
a list encoded in one integer, relies on inspection of the
construction. Section~\ref{op:basic} explains in particular
how the construction handles indices, array entries and weights.
The formal claim bounds the exhibited program. It establishes
no general restriction on what data arbitrary integer expressions
could encode. Reproduction commands and the scope of the checks
appear in \lean{VERIFICATION.md}.

\paragraph{Use of AI.}
OpenAI Codex assisted with refining the algorithm, developing proofs,
Lean formalization, the verification workflow and literature checks.
It also drafted and revised both language versions, including
the appendices, from the earlier manuscript and the formalization.
The kernel checks apply to the Lean declarations. The mathematical
exposition and its correspondence with those declarations remain
subject to review.
\clearpage
\appendix
\addtocontents{toc}{\protect\tocdivision{Arithmetic, unweighted search and numerical updates}}
\section{Checking the reductions on explicit matrices}\label{app:details}

Four points in the argument depend on what is physically present
in a matrix at a particular time. We give the rank-deficient
readouts, trace two successful exchanges past an earlier rejection,
derive the projection at a digit boundary and exhibit an interval
crossing a distance cutoff.

\subsection{Row labels and a generalized inverse}\label{app:elim}

Use the elimination in Section~\ref{ord:products}, with the time
bound of Lemma~\ref{ar:panel} in Appendix~\ref{full:arithmetic}.
For a $z$ by $t$ input $Z$, $1\le z\le t$, take the first
$0\le w\le t$ columns as eligible. Number the positions from
zero and write $0:w$ for the range excluding $w$. The output
$Y$ has the same right kernel as $Z$, including on any attached
columns. The returned numbers $0\le p_i\le w$ satisfy
\[
 p_i<w\ \Longrightarrow\ Y[:,p_i]=e_i,\qquad
 p_i=w\ \Longrightarrow\ Y[i,0:w]=0 .
\]
The cost is $O_{F,\delta}(tz^{5/4+\delta})$. Call the indices
with $p_i<w$ active, and write $I$ for their set. Active indices
have distinct pivot numbers because their unit columns are distinct.
For any $j<w$ we have
\[
  Y[:,j]=\sum_{i\in I}Y_{ij}Y[:,p_i],\qquad
  Z[:,j]=\sum_{i\in I}Y_{ij}Z[:,p_i].
\]
In the first equation inactive rows vanish. For the second, the
coefficient vector $e_j-\sum_{i\in I}Y_{ij}e_{p_i}$ is killed by
$Y$, hence also by $Z$. Conversely any relation on the active
columns of $Z$ is a relation on distinct units of $Y$ and is
trivial. This gives a basis of the eligible columns even in
rank zero.

\paragraph{Returning exactly the requested number of rows.}
If $0<n<r$, apply this with $z=n$ and $w=t=r$ to
$Z=X^{\mathsf T}$ of Section~\ref{wt:copies}.
For each $i$ put $\ell_i=p_i$ if $i\in I$ and $\ell_i=0$
otherwise. Copy row $\ell_i$ of the \emph{original} $X$ to row
$i$ of the $n$-row result $X'$. Even at missing pivots the read
is defined because $r>0$. For each $j<r$ the expansion above says
\[
        X[j,:]=\sum_{i=0}^{n-1}Y_{ij}X'[i,:] .
\]
The repeated rows contribute zero whenever their pivot is missing.
Thus $X'v=0$ implies $Xv=0$. The converse follows row by row
from the copy rule. Extending any relation by zero outside a given
column set proves the equivalence also for that set. In addition
to the transpose, the label accesses and the $n^2$ scalar copies
cost $O(n^2)$ even if a label is read anew for each scalar.
If $n=0$ the program returns before these reads.

\paragraph{A possibly singular pivot block.}
For Section~\ref{wt:pack}, let $E$ be a square matrix of positive
order $z$. Eliminate on $[E\mid\mathrm{Id}]$ with $w=z$, writing
the output as $[G\mid T]$. Kernel preservation for each vector
$(x,-Ex)$ gives $Gx-TEx=0$, so $G=TE$. Build the $z$ by $z$
selector $S$ and calculate
\[
       S_{ji}={\bf1}\{j=p_i\},\qquad U=ST .
\]
Here entries of $S$ are field zeros or ones. A missing pivot
gives a zero column of $S$. By distinctness, multiplication puts
row $i$ of $T$ into row $p_i$ of $U$ for each $i\in I$ and leaves
the other rows zero. Building $S$ and extracting $T$ cost
$O(z^2)$. Charge the actual multiplication by
Section~\ref{ord:products}, giving $O_{F,\delta}(z^{9/4+\delta})$
for the elimination and product together. The same bound covers
a second such computation on the transpose and the two products
forming $B$ in \eqref{wt:project}. For the empty square return
the empty arrays directly.

Finally, for every active $i$ with $j=p_i$ we have
$(UE)[:,j]=(SG)[:,j]=Se_i=e_j$. Thus $EU$ fixes every active
pivot column of $E$. The expansion on eligible columns proved
above shows these span all columns of $E$. Consequently
\[
                         EUE=E .
\]
In rank zero $S=U=0$ and the same identity holds. No inverse at
a missing pivot is required.

\subsection{A rejected centre after two more trials}\label{app:panels}\label{app:panel}
Here is a full length-three sweep as in Section~\ref{uw:short}.
Take ten coordinates. The selected pairs $A,D,C$ consist of
the first six units in consecutive pairs. The last four units
form $S$. Write $e_1,\ldots,e_4$ locally for their coordinates,
and $a'=(1,0)^{\mathsf T}, b'=(0,1)^{\mathsf T}$ for the two
coordinates of a centre. Specify five more pairs by giving the
two panels at entry.
\[
\begin{array}{c|ccccc}
       &x&y&z&w&h\\ \hline
 L_A &a'&b'&0&0&0\\
 L_D &0&a'&b'&a'+b'&0\\
 L_C &0&0&0&a'&b'\\ \hline
 H   &e_1&e_1&e_2&e_1+e_3&e_4
\end{array}
\]
These are actual columns over any field. Use the pair order
$A,D,C,x,y,z,w,h$. For each new $j$ take $(-L_j,0)$ and
$(0,H_j)$ in the six plus four coordinates, where $L_j$ stacks
the three entries of the low table. The first column has zero
singleton restriction. Thus the construction of Section~\ref{uw:short}
gives exactly the displayed $L,H$, and no length-one move exists.
At $D$ the low block on $y,z$ and the high block on $y,z$ at
positions $1,2$ are both identities. By \eqref{uw:third} a
length-three move exists, so it is shortest.

For this local procedure choose $b=2$, allowing up to $b^2$
successes. The two conditions in Lemma~\ref{ord:local} read
$4\le10$ and $8\le10$. Scan the centres and the available indices
in the displayed orders.
\begin{enumerate}
\item At $A$ only $x,y$ have nonzero low entries, and they are
independent. Their high columns agree. The comparison tests $y$
against $x$ first, and no other available index can give a
nonzero wedge. Reject the centre and give $x,y$ a common label.
\item At $D$ the first available index is $y$ and the first
independent low partner is $z$. The marks of the previous
comparison have been cleared. The stored common label with $x$
does not exclude $y$. The first two high pivot positions are
$1,2$, and both tests succeed. Remove $D$, add $y,z$ and
consume those singleton positions. With the pivot blocks equal
to identities, \eqref{uw:update} gives
\[
  L^\circ_j=L_j-[L_y\ L_z]L_D[:,j],\qquad
  H^\circ_j=H_j-[e_1\ e_2]\begin{pmatrix}H_{1j}\\ H_{2j}\end{pmatrix} .
\]
In particular $L^\circ_x=L_x$ and the low column at $w$ is
$L_w-L_y-L_z$, whose restriction to $A$ is $-b'$.
The high columns at $x,y,z$ vanish, and those at $w,h$ are
$e_3,e_4$. Thus $A$ now has independent low entries at $x,w$.
That new minor cannot witness a trial because the high column
at $x$ has died. The two positions whose directions were
identified disappeared together.
\item At $C$ the old low entries of $y,z$ were zero. The
surviving low columns of $w,h$ there are still $a',b'$.
Both tests succeed, consuming singleton positions $3,4$ and
replacing $C$ by $w,h$. No further success is possible.
\end{enumerate}
For a direct check, order the four incoming pairs by $y,z,w,h$.
The low block on the two departing centres and the high block
on the four singleton positions are
\[
 \begin{pmatrix}
  1&0&1&0\\ 0&1&1&0\\ 0&0&1&0\\ 0&0&0&1
 \end{pmatrix},\qquad
 \begin{pmatrix}
  1&0&1&0\\ 0&1&0&0\\ 0&0&1&0\\ 0&0&0&1
 \end{pmatrix}.
\]
Each has determinant one. The sign of the low block in
\eqref{uw:third} has no effect in order four. The output
$\{A,y,z,w,h\}$ has the maximum possible size five. Its distance
is six and its exchange width is eight. This example explains
why persistence in Lemma~\ref{uw:classes} refers to descents
through \emph{live} positions. A minor involving a dead position
can become nonsingular after its centre has been rejected.

The local parameter $b$ can also be realized by the outer rule
\eqref{ord:capacity}. On ten rows the square-root schedule would
take $b=1$ at length three. Append thirteen selected pairs of
new unit columns on twenty-six new rows, extending the old columns
by zeros. All thirteen pairs are forced in every completion using
only the original singletons, as no other column spans any new
direction. They have zero low entries on all new candidates.
The above tests and the shortest length are unchanged. Now
$m=36$, so $P_0=6$ and the square-root schedule takes $b=2$.

\subsection{The last cut and projection onto rows}\label{app:terminal}\label{app:localrepair}

For the readout of Section~\ref{wt:exit} we distinguish the
pseudometric on every axis from the cut representation needed on
output rows. In particular an unselected column may lie in the
interior of a printed edge.

\paragraph{The conditions on the dictionary.}
We isolate the hypotheses verified in Section~\ref{ft:wire}.
Let $B_*$ be a complete basis of $A$, and $g_F$ the ordinary
working costs. Omit the forced old private pairs on both sides
of each basis comparison. Retain the ordinary axes and two
auxiliary axes $r_e,c_e$
for each cut. Selected ordinary axes and the $r_e$ form the positive
side, unselected ordinary axes and the $c_e$ the negative side.
Contacts in the alternating table $K$ join opposite sides.
For any ordinary selection $J$, regularity on all axes of
$B_*\triangle J$ together with all auxiliary axes is equivalent
to the complete basis test on $J$. This is the modelling condition
of \eqref{ft:models}. Indeed adding all the old private pairs to
both selections leaves their symmetric difference unchanged,
and \eqref{wt:extension} then removes them from the basis test.
The values needed from an old private axis, such as the
color of an auxiliary attachment, are read on the whole dictionary.
With those values retained, the restriction commutes with the
correction below. Indeed the new side restricts to the one
computed from the retained colors, and the new two-axis block
is disjoint from all deleted axes. This reasoning imposes no
condition on the last working costs of the old private pairs.

For an ordinary pair $a$ the sum of the two axis fees is
$-2(g_F)_a$ when selected and $2(g_F)_a$ otherwise. It crosses
no cut. The auxiliary pair $r_e,c_e$ crosses just cut $e$ and its
fees sum to $q_e$. The lengths $q_e$ are nonnegative integers. The cut sides $S_e$ form a laminar family.
The integer pseudometric $\rho$ on the axes and centre $o$ has
$h_x=\rho(o,x)$. Two axes of an ordinary pair have distance zero.
Every contact $xy$ satisfies $\rho(x,y)\le\pi_x+\pi_y$.
On the output rows, consisting of selected ordinary axes and both
axes of every auxiliary pair, we have
\[
 h_x=\sum_{e:x\in S_e}q_e,\qquad
 \rho(x,y)=\sum_e q_e\,|{\bf1}_{S_e}(x)-{\bf1}_{S_e}(y)|.
\]

Color $x$ by $b_x=(\pi_x-h_x)\bmod 2$. The construction of
Section~\ref{ft:wire} identifies this color with the parity of
the price of its attachment. Attachments in one component
agree in parity. Each old internal contact has
both ends in one component, and each $S_e$ lies in one component.
The two ends of an ordinary pair are in one component and the two
ends of an auxiliary pair have the same attachment. Thus each pair
and each $S_e$ is monochromatic. A nonzero contact of different
colors can only come from the final external matrix, at two terminals.
There the fee equals depth plus terminal price, and feasibility of
the external entry gives $(\pi_x-h_x)+(\pi_y-h_y)\ge0$. This is the
extra fact used in Section~\ref{wt:exit}. No parity condition on
the distances between arbitrary axes is required.

\paragraph{Adding the cut of length one.}
Let $L$ consist of all axes colored one. Put two new axes $r_*,c_*$
of positive and negative sign at the centre outside all old sides,
give them fees zero and one respectively, and add the side
$L\cup\{c_*\}$ of length one. By monochromaticity each old side
is contained in this side or disjoint from it. The new pair
alone is split by it. Add this cut distance to the old
pseudometric, preserving the triangle inequality since the
absolute difference of membership bits satisfies it.
The new depth of an old axis is $h_x+b_x$ and those of the
new axes are zero and one. The cut formulas on output rows
remain valid. For a contact of different colors
put $p_x=\pi_x-h_x$, $p_y=\pi_y-h_y$. The sum $p_x+p_y$ is
nonnegative and odd, so the triangle inequality via $o$ gives
\[
  \pi_x+\pi_y-\rho(x,y)=p_x+p_y+h_x+h_y-\rho(x,y)\ge1 .
\]
This pays for the new unit of distance. Other contacts keep
their distances, and every fee now agrees with depth modulo two.
Extend $K$ by the isolated block
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
at $r_*,c_*$. Its determinant is one in every field, both
axes are always tested together and their distance equals
their fee sum. Thus the basis tests are unchanged. The same
construction applies when $L$ is empty. Below all symbols
refer to the corrected data.

\paragraph{Transferring the test for every selection.}
Order the output rows by selected ordinary axes, all $r_e$ and all
$c_e$, including the new pair. For each negative axis $y$ let $v(y)$
be the column with entries $K_{xy}$ at positive rows and zero elsewhere.
Output unit columns for the selected ordinary axes, $v(y)$ for each
unselected ordinary axis, and $v(c_e)$ together with the unit at
$c_e$ for each private pair. The latter unit is the only column
nonzero at its row, so that pair is forced. For $J$ and all
new private pairs, quotient by the span of these units and
the common ordinary units. This deletes the corresponding
rows. Writing $X(U)$ for both axes of every pair of $U$, the
remaining columns give the block of Section~\ref{wt:exit},
\[
 N=K\bigl[X(B_*\setminus J)\cup\{r_e\}_e,\;
           X(J\setminus B_*)\cup\{c_e\}_e\bigr] .
\]
The units are independent, so the original columns form a
basis precisely when the other columns form a basis in the
quotient. Indeed a dependence there lifts to a dependence
after adding a combination of the units, and a spanning set
there lifts to one together with the units. Conversely an
independent spanning list containing those units projects on
deletion of the units to an independent spanning list.
Thus the test is squareness and regularity of $N$. The
alternating restriction, up to the order of axes, is
$\left(\begin{smallmatrix}0&N\\-N^{\mathsf T}&0\end{smallmatrix}\right)$
with kernel $\ker N^{\mathsf T}\oplus\ker N$. If the two
dimensions differ at least one kernel is nontrivial by rank.
Hence the two basis tests agree for every $|J|$, including
in characteristic two.

\paragraph{Transferring the numerical conditions to rows.}
Put $\lambda_x=-\pi_x$ on rows. For an unselected ordinary pair
$a$ with axes $y,z$ a nonzero two-row minor gives, in one order,
$K_{xy}K_{wz}\ne0$. Since $\rho(y,z)=0$,
\[
 \lambda_x+\lambda_w+\rho(x,w)
 \le-\pi_x-\pi_w+\rho(x,y)+\rho(w,z)
 \le\pi_y+\pi_z=2(g_F)_a .
\]
A selected pair attains equality at its unit positions. For a
private pair a nonzero minor forces one row to be $c_e$ and
$K_{x,c_e}\ne0$ at the other row $x$. Thus
$\lambda_x+\lambda_{c_e}+\rho(x,c_e)\le0$ by the contact bound.
On output rows sum modulo two over the cuts, using
$|a-b|\equiv a+b\pmod2$ for two bits. Then
$\rho(x,w)\equiv h_x+h_w\pmod2$, giving price coherence.
Only one auxiliary pair crosses each cut, giving odd cardinality
on both sides. Summing the row prices by pairs gives
$\sum_x\lambda_x+\sum_e q_e=2g_F(B_*)$.
The argument only needs the cut representation on output rows.
The entry algorithm and its time bound are given in
Sections~\ref{ft:keys} and~\ref{ft:table}.

\subsection{How far a last interval can travel}\label{app:halving}

Fix $q\ge1$. Take $m=2q+2$ rows numbered from $0$ to $2q+1$.
Pair $j$ consists of $e_{j-1},e_j$ for $1\le j\le2q+1$.
Start with the $q$ even pairs and the singletons $e_0,e_{2q+1}$.
This is a completed basis in Section~\ref{ord:metric}.
Two consecutive pairs repeat a vector. Conversely any collection
without consecutive indices consists of distinct unit vectors
and is independent. To reach $q+1$ pairs one must cover position
zero by pair $1$, exclude pair $2$ and cover position $2$ by pair $3$.
Repeating this argument forces precisely the odd pairs. They
form a basis without either singleton. Since each move removes
two singletons, any move must already reach $q+1$ pairs.
Consequently there is exactly one possible new pair set, and
the shortest length $d$ is its distance from the initial set.

The first success is also the last. Its gain is one. Its pair
distance and its column exchange width are, respectively,
\[
       \rho=q+(q+1)=m-1,\qquad 2(q+1)=m .
\]
For this competitor the quantities $j,k,c$ of
Lemma~\ref{ord:compare} are $q,q+1,0$, and $d=m-1$. The two
inequalities become $m\le m$ and $m-1\le m-1$.
Even a cutoff $L_0=1$ allows this proposal. Its entry distance
is zero and the test for crossing the cutoff is made on the
proposed answer. The procedure of Section~\ref{ord:cost} retains
that answer and omits the coordinate update, since no subsequent
search in the call will read these coordinates.
For any fixed $\kappa>0$, once $m^{1/3}>2\kappa$ one has
$\rho\ge m/2>\kappa m^{2/3}$. Thus the cutoff cannot be used as
an upper bound on the \emph{exit} distance. In the last step of
the proof of \eqref{band:competitive} there is also a bound $R$
on the competitor distance. In this example $R$ must be at
least $m-1$ for a maximum competitor.

\paragraph{What the halving counts.}
Consider calls under the hypotheses of
Lemma~\ref{band:retry}. The numerical prices, marks and inspection
set $E$ stay fixed. The entry and exit mismatches are below $B$
and each drop is positive and below $B$. Write $H_i$ for the
maximum clean removal of Section~\ref{band:retries} after $i$
such calls. This is a nonnegative integer and $2H_{i+1}\le H_i$.
Thus from $H_0\le13$ the successive numerical upper bounds from
integer halving are $6,3,1,0$. In fact every possible removal is
even by the count of columns in a completion. The bound one already
forces $H_i=0$ and precludes another such positive drop. These
bounds describe the argument, without requiring the program to
compute any $H_i$. Section~\ref{band:total} starts a new count
when the inspection set changes.
\clearpage
\section{From the procedures to one costed execution}\label{full:execution}

This appendix gives the operational details used throughout the
proof. In particular, bounds on the number of \emph{requests} to
a table will be used together with bounds on the cost of producing
a requested entry. The invariant also applies when those entries
include references to other arrays.

\subsection{Scalars, finite scans and control}\label{op:basic}

Here and below indices start at zero in the program. A range of
size $a$ consists of the integers $0\le i<a$. An input label
in $[a]$ is stored as one less than its displayed number. The two
leg tags are stored as $0,1$. Lengths and cardinalities keep their
actual values.

We describe two levels of finite, typed syntax. An ordinary block
has the wiring, scalar operations, array operations and three forms
of iteration below. It may also have a local scalar table as in
Section~\ref{op:reserve}. The outer program combines ordinary
blocks and the two further table operations of that section using
composition, pairing, conditionals and counted loops. Each
subprogram has a fixed input and output type. Arguments and
results are scalars, fixed finite products and array references.
A scalar is a field element, a signed integer, a nonnegative
index or a Boolean. An unused argument can be a one-point type.
There is no instruction for an arbitrary map on these types.
A mathematical definition of a table by its entries needs an
implementation by the rules below.

The following prices apply once the arguments are available.
A fixed literal produces one scalar in one operation. Field
addition, subtraction, multiplication and the zero test each cost
one. A guarded division checks the denominator, returning zero
at cost one if it vanishes and performing the division at one
additional unit otherwise. We use no order on the field.
Signed addition, subtraction, scaling by an index, weak order
comparison and floor division by two each cost one. An index can
become a signed integer by scaling the signed literal one.
To convert a signed length to an index, clip at zero, paying for
the literal, comparison and branch. Indices have unit-cost
addition, subtraction truncated at zero, multiplication, strict
comparison and equality. Quotient and remainder use the same
guard convention as division, returning zero and the dividend
respectively on a zero divisor. Boolean combinations can be
formed by branches with the indicated literals. A weight is
used as a scalar. Fixed-length priorities can be compared one
component at a time or by computing a scalar score from their
components with the operations above. For instance, in
Section~\ref{vr:changes} we read three components to form a
score of size $O((w+1)^2)$ at width $w$. Each inspected
position of a variable-length mask incurs its own read. Integer powers in size tests have fixed exponents
or are formed by an explicitly counted loop.

An empty array with a given default costs one. Logically it has
that value at every nonnegative index. Reading one cell costs one
at base price. A write at $j$ with value $v$ costs one and gives
a new version with entry $v$ at $j$ and the old entries elsewhere.
The old version can be retained. Thus assignment of a reference
preserves the version named by it. This is an array primitive of
the model. An array of rows holds row references. For example,
reading $C_{ij}$ costs two accesses if the row is not yet in hand.
A loop making a new table of $b$ entries whose entry computations
have base costs $c_i$ pays for the default, array, first guard and
$\sum_{i<b}(c_i+1+2)$, in addition to computing the length.
Updating an entry of a row and returning the corresponding new
array of rows uses a row read, a cell write and a row-reference
write. Copying a row into fresh scalar cells requires a scan.
An induction after the first $i$ writes shows that the first $i$
entries are correct and the rest still have the default. This
also proves the semantics for an empty range. A stored sequence
carries its current length. Push, pop with a nonempty test, and
indexed access thus take a constant number of operations at base
price. A queue can keep two indices, advancing one on removal
and the other on insertion.

\paragraph{Control and termination.}
Composition, pairing, conditionals and counted loops have the
additive rules in Section~\ref{sec:formal}. To pass an intermediate
result twice, first compute it and then project from a stored pair.
Evaluating two occurrences independently would charge twice.
With fixed parameters $x$, count $m$ and initial state $s_0$ a
counted loop runs the body on $((x,i),s_i)$ for $0\le i<m$,
taking its returned state as $s_{i+1}$. For $m=0$ it returns $s_0$
and charges one. Advancing through the next iteration adds its
body time and two, so induction gives the claimed sum even for
state-dependent body times.

In a halving loop test $2\le z$ on the current signed integer
by a literal, comparison and branch. A false test returns the
state at cost three, including for $z\le0$. A true iteration runs
the body on the current integer and state and continues on
$\lfloor z/2\rfloor$ and the new state. It pays four plus the
body time, including the division. The nonnegative part of $z$
decreases on every true branch. For positive starting value $z$,
after $i$ bodies the value is $\lfloor z/2^i\rfloor$, since two
successive floor divisions amount to division by the product for
positive divisors. The number of bodies is therefore
$\lfloor\log_2 z\rfloor$. Starting at $z+2$ for a nonnegative
index $z$ and incrementing a counter computes $L(z)$ in $O(L(z))$
operations.

For a divide operation the input carries the remaining depth.
At zero execute a leaf after one test. At depth $d+1$ pay two
for the test and decrement, run the initialization on $(x,d)$,
obtaining a child count and an accumulator, and run a counted
loop. Each body computes its child input from $(x,d)$, the index
and the current accumulator, executes the child at depth $d$,
and combines its answer with that body's input. Finally execute
the return routine on $(x,d)$ and the final accumulator.
Induction on depth and then on loop prefixes proves termination
and uniqueness of state and time, even when the children depend
on earlier answers. Thus structural induction on ordinary blocks,
using these inductions for their three iteration forms, gives
total deterministic evaluation. The local table case is verified
in Section~\ref{op:reserve}.

A loop described up to its first successful test may use a computed
cap and a done bit, charging for all remaining tests. In particular,
if one call must occur, run it first. If it asks to continue,
the next iteration runs the same procedure, retaining the most
recent answer. The first stop clears the continue bit permanently.
For a cap of $c$ additional calls and $m\le c$ actual additional
calls with base allowances $b_0,\ldots,b_m\ge1$ starting at the
first call, the resulting bound is $O(c+\sum_{i=0}^m b_i)$.
This follows by giving each idle iteration allowance one. In general
the counted loop with body bounds $C b_i$, $b_i\ge1$, costs at most
$1+(C+2)\sum_i b_i$ after initialization. The $b_i$ occur in the
proof. Only the computed bit and count govern execution.

For an ordinary loop whose idle iterations would be too expensive,
one can use the following special case of divide. A true test makes
one child, on the updated state, and a false test makes none. The
initial accumulator is the current state, the combination takes
the child's answer, and the leaf and final projections return the
state. At positive depth the cost on a stop is the test time plus
five, for the depth test and decrement, branch, child-count literal
and loop guard. On a continuation it is the test, update and child
times plus seven, including two more for the loop. At zero depth
the cost is one. If a nonnegative rank decreases on every update,
any computed initial depth at least that rank suffices. Rank zero
forces the stop condition, so even a leaf reached without testing
has the required answer. In particular a proof may use an expensive
rank that the program never computes, provided a cheap upper bound
on the rank is available.

\paragraph{Set and order operations used in the algorithms.}
On a range of size $a$ a Boolean mask and a list of its set
positions are interconverted by a scan with a counter, in $O(a+1)$
operations. From an already sparse list one can build a fresh
default-false mask and a distinct list in linear time in the list
length, checking the bit before appending. A reverse address
table stores a position plus one, reserving zero for absence.
For a union, intersection, difference, or equality on a whole
range, scan the range. If only the intersection with a supplied
list is needed, test each of its entries. The sizes of the scans
are charged at their point of use. To find a maximum over a
filtered list of scalar keys, maintain either no candidate or a
current admissible index. Accept the first admissible index, then
replace it at a weak increase among admissible indices. After
every prefix the candidate is the last maximum if one exists.
One may use address zero initially and test admissibility again
provided the empty case is handled. Predicates and key computations
are charged on every evaluation. A specified different priority,
for instance $-j$ to select the first nonzero column, is applied
before this tie rule.

To find an integer boundary on $[0,b]$ with the right endpoint
successful, maintain a successful high endpoint and a low endpoint
that is zero or has an unsuccessful predecessor. Test the floor
midpoint, replacing the high endpoint by it on success and the low
endpoint by its successor on failure. The gap at least halves in
the sense that twice the new gap is at most the old one. Hence
$L(b)+1$ iterations suffice and are charged, even for $b=0$,
since $2^{L(b)+1}>b$. The answer is either zero with a successful
test or a success preceded by failure. Monotonicity is needed
only to identify it as the first success.

For stable sorting of $a$ records by keys in $[0,b)$, count the
frequency of each key and take exclusive prefix sums in key order.
Give each key the consecutive block beginning at its prefix sum
and of length its frequency. Scan the records in input order and
append each one to its block using an offset counter. These
blocks partition the output positions, and positions within a
block increase in input order. Writing the forward and reverse
addresses takes constant additional work per record. This is the
$O(a+b+1)$ construction of Section~\ref{vr:book}. For a sparse
list with a large address
bound $b$, successively sort stably on the single bits
$\lfloor j/2^i\rfloor\bmod2$ of each key $j$, from low to high,
doubling the divisor each pass. After $i$ passes the order is
by the residues modulo $2^i$, with earlier equal keys still tied
in their original order. A fresh scan also gives the inverse
permutation. Taking $L(b)+1$ passes costs
$O((a+1)(L(b)+1))$ and never initializes a table of length $b$.
For unrestricted ordered scalar keys with a constant-time
comparison, divide lists into halves until their lengths are at
most one. Merge two sorted halves with two advancing pointers,
taking the earlier record on equality. The minimum remaining
record is always at one of the two heads. At most the sum of the
lengths is appended at a merge. After $h$ divisions each length
is at most $\lceil a/2^h\rceil$, so $L(a)+1$ is sufficient depth.
A singleton or empty list encountered earlier makes no children.
At any level the total length is at most $a$, and the number of
active nonempty lists at most $a$. This gives $O((a+1)L(a))$
work. The proof uses these scalar routines or the more specialized
scans described locally. No sort or lookup compares two
variable-length objects in one step.

For grouping $a$ bit strings of length $m$ supplied one bit at
a time, start all class labels at zero. At a new bit $b_i$ of
record $i$, form $2c_i+b_i$ from its old label $c_i$. Equal keys
are exactly equal old labels and equal new bits. In one scan write
each index into the slot for its key, overwriting earlier indices.
In a second scan assign to each record the last index at its key.
Two distinct keys in use have distinct last indices, and the new
labels are again below $a$. Induction now gives agreement of
labels exactly for agreement on the prefix seen so far. Each key
is below $2a$, even at the last bit. With constant-time access to
each bit the work is $O(1+m(a+1))$, using a default-zero array
for the starting labels. For $a=0$ no keys are used.

\paragraph{What a bound on a procedure asserts.}
For an ordinary block let $\mathcal T$ use unit ambient read
price, including any local charges specified in
Section~\ref{op:reserve}. Suppose the instances are indexed by $i$,
that $a_i$ is the actual record supplied, and that $f_i$ and $b_i$
specify the required answer and a nonnegative real budget.
A bound $O(b_i)$ asserts the existence of one finite expression
$P$ of the above syntax and one nonnegative integer $C$ for which
\[
   P[a_i]=f_i,\qquad \mathcal T(P,a_i)\le C b_i
   \qquad(\forall i).
\]
The index can contain a proof of feasibility, a competitor, or
an uncomputed rank. No such data are passed implicitly. In
particular $a_i=a_j$ forces $f_i=f_j$, and changing a comparison
object cannot change the actual time either. A relational task
requires one program whose outputs satisfy the relation. We can
then use its actual outputs for $f_i$. One can restrict or reindex
a family without changing $P,C$. Thus if a code path is reached
only on inputs satisfying an invariant, a bound for that path
need only hold on those inputs. The path must be selected by a
computed test. When a fixed additive charge is absorbed into the
bound we use $b_i\ge1$, or include an explicit additive one.

In particular an operation asserted to take constant time on
its whole input type has a program and a fixed bound for every
argument of that type. A coefficient list of fixed length $k$
can be part of such a program. For instance compare a supplied
index with each $j<k$, returning the $j$th literal on equality
and zero otherwise, and add the $k$ results. At most one term
can contribute. Each comparison, branch, literal and addition
is paid for. This permits the fixed formulas of
Appendix~\ref{full:arithmetic} without giving access to a
dimension-dependent table of constants.

Here is the construction underlying uniformity. A fixed tuple of
currently named values forms the state. An assignment is obtained
by pairing projections of the unchanged entries with the program
for the new entry. An intermediate array used more than once is
one such entry. A sequence of assignments uses composition.
For a test, select two programs for the restricted input families
and put them after the program that evaluates the test, keeping
the incoming state accessible to the chosen arm. The running time
adds the evaluated test, one and the charge of that arm.
For a scan, use as the body's family all pairs of a legal input
and a reachable index with its state. The \emph{same} body then
works at every index. For a divide routine use fixed blocks for the
leaf, initialization, next child, combination and final readout.
At a nonleaf with $k$ children the time after supplying the depth
is exactly
\[
  2+t_{\rm init}+1+
       \sum_{j<k}(t_{{\rm child},j}+T_j+t_{{\rm join},j}+2)
       +t_{\rm finish},
\]
where $T_j$ is the child's actual time and all the terms use the
accumulator at the indicated visit. At a leaf it is $1+t_{\rm leaf}$.
Thus a proof by induction on the depth can use an upper recurrence
with slack, while the executed routine uses only its call records.

Variable length lists of records use arrays, including arrays of
references if an entry is itself a list. A recursive tree stored as
data uses node indices and one array per fixed field, including
start and end positions for child lists. This keeps the shape of
the program state independent of the depth. A finite choice among
different record formats can use a tag and a fixed product with
defaults in the unused fields. These constructions prove by
induction on the procedures the interpretation above. They also
explain why even a family of individually finite decision trees,
one for each dimension, would not suffice for the theorem.

The distinction between a scalar and a list is used throughout.
For example, two indices in a rectangular table of width $v$ specify
one address $iv+j$ with $0\le j<v$. Quotient and remainder recover
the two indices. One must still read the entry at that address.
The masks and coefficient vectors use separate entries. The
prefix table halves individual signed integers in successive
passes. Only a single index digit is extracted in each radix step
above, and that step is repeated over the entire list. There is no
step in these algorithms that encodes a variable-length list into
one integer to obtain simultaneous operations on its entries.
In particular none of the bounds uses unit-time minimization over
a vector or extraction of an arbitrary subset from an integer.

\subsection{Computed tables and the read invariant}\label{op:reserve}

An array is used only through a reference. A reference may
designate a table still represented by its inputs and a procedure
for one entry. This section proves that this convention pays even
for repeated requests, for entries with references as components
and for calculations that mix several generations of tables.
All prices, counts and surcharges in the operational rules are
nonnegative integers.

\paragraph{Temporary scalar tables in an ordinary block.}
At ambient read price $\lambda\ge1$ change the cost of a single
read from $1$ to $\lambda$, leaving writes and other primitives
unchanged. First consider the following language of expressions
for one field element. Copying an argument by a wire and projecting
from a fixed tuple cost zero. Pairing and composition add the two
charges. At unit read price the allowed elementary operations cost
one each, namely literals, reads, field addition, subtraction,
multiplication and zero testing, signed addition, index addition,
truncated subtraction, strict comparison and equality of indices,
and selection from two available values by a Boolean. Selection
receives a Boolean and \emph{both} computed arguments. Its one
operation is a branch between projections. Outside these
expressions an ordinary conditional computes only the chosen arm
after testing. Reserve two for guarded field division, even on
a zero denominator. Reserve three for signed equality. Indeed,
test $a\le b$ and branch, evaluating $b\le a$ on success and
returning the false literal on failure.

The only iteration in an expression is summation in the field
over a width $w$ supplied to the block. The term may use its
index, and nested sums use the same width. For a term of
unit-price charge $c$ the sum has charge $2+w(c+3)$.
Start with field zero, pay the first guard and at each index
pay for the term, the addition and the two loop operations.
By induction on the number of terms this gives the specified
sum, including the empty sum. Induction on expressions now shows
that the charge $b$ obtained recursively at unit price depends
only on the fixed expression and $w$. Evaluation at price $\lambda$
gives the same value at cost at most $\lambda b$, since each
read has this scaling and the remaining charges satisfy it as
an upper bound. The expression has finite depth, so this also
proves termination on every input.

With backing input $x$, the local table has field entry
$E_w(x,t,i,j)$ at table, row and column indices $t,i,j$.
The block is supplied with $x,w$ and an export length $n$.
Give the body $x$ and a reference to this table, and use
$\kappa=\lambda(1+b)$ as the price of \emph{every} read in
the body and its export. This reserves $\lambda$ for the
access itself and $\lambda b$ for computing the scalar. A
partial address can just return a subarray reference. A read
from the old input can also cost less. A second request incurs
the same charge again. The fixed wiring introducing the
reference adds no setup term here. No intermediate array
reference made in this scope can leave it. In particular, a
search record retained across probes must have the temporary
table field removed.

\paragraph{Copying and the price identity.}
The export channels are scalar records, vectors of such records
and fixed products of these channels. The program fixes a scalar
default record for each vector. An already computed scalar record
passes by projection at cost zero. At read price $\mu$, copying
a vector whose records have $a$ scalar fields up to length $n$
costs exactly
\[
                  a+1+1+n(\mu+1+2).
\]
Construct the default by its $a$ literals, create the empty
array, pay the first guard, then read and write each of the
first $n$ records. Every entry at an index at least $n$ now
has the specified default. Products add their charges. Write
$S(\mu,n)$ for the resulting copy cost for a fixed channel type.
Induction on this type shows that it is affine in $\mu$ with
nonnegative integer coefficients and that $S(1,n)=O(n+1)$.
This is a real copy even if the body and its result already use
the same prefix. A proof reusing a whole vector unchanged must
verify its tail as well.

In the preceding scalar-table operation, let
$t_{\rm body}(\mu)$ be the time of the body on its supplied
inputs at price $\mu$. The operation returns the copy
of the body's answer, charging exactly
\[
             t_{\rm body}(\kappa)+S(\kappa,n).
\]
The price and upper charges here are rules for counting the work
of the expression in a read. They are invisible to the body.
Computing the supplied arguments $x,w,n$ is charged by the
calling program.

We prove the following identity for any ordinary block on a fixed
input. Its output is independent of $\lambda$, and its time is
\[
              t+(\lambda-1)j,\qquad 0\le j\le t ,
\]
where $t$ is its unit-price time including all its internal
charges. For an elementary read take $j=1$, for other primitives
$j=0$. Add the coefficients over compositions and pairs. Value
independence fixes the chosen branch, so one adds the charges for
the test, branch and that arm. It also fixes each next loop state
or child problem. Induction along the counted and halving loops
and on the divide depth therefore adds the coefficients on the
same finite trajectory at every price.

For a local table use the induction hypothesis on the body and
the copy formula above. Together at price $\mu$ these have time
$t'+(\mu-1)j'$ with $0\le j'\le t'$. The logical table and the
copied answer do not depend on price. At
$\mu=\lambda(1+b)$ the time becomes
\[
         t'+bj'+(\lambda-1)(1+b)j'.
\]
The slope is at most the value at one since $j'\le t'$.
This closes the induction, including nested scopes. In particular
the total time is at most $\lambda t$. The coefficient $j$ counts
the read charges after multiplication by the internal factors.
It may exceed the number of explicit reads issued by the body.

\paragraph{Recipes returning arrays or references.}
For an entry that can itself contain arrays we use a second
finite syntax, called a recipe. It has a current argument
(initially the backing data and one index) and a separate vector
of opaque records called handles. The following list specifies
all its operations at unit read price.
\begin{itemize}
\item Run an ordinary block on the argument, paying its time.
Alternatively compute a handle index by such a block and return
the handle at that position, paying the block time plus one.
\item Run two recipes on the same argument and pair the results,
adding times. One may also first \emph{prepare} a new argument by
ordinary code, then run a recipe on it, again adding times. A
branch uses an ordinary test and pays for the test, one for
branching and the recipe selected for the original argument.
\item To change one entry of a returned array, compute an array
and an entry by two recipes on the same argument and an index
by an ordinary block on that argument. Pay all three times and
one write.
\item Return a new table for one operation. This stores the
current argument and a subrecipe. At index $h$ the entry is the
result of that subrecipe on the stored argument extended by $h$.
\end{itemize}
Only ordinary code can supply the input of a preparation, test
or index computation. In particular a handle obtained from the
separate vector or a new table just returned by a subrecipe
cannot be fed back to a computation within the recipe. Pairing
and writing can pass such references on. A later examination of
their contents is a separate read. Evaluation of a recipe for
one result terminates by induction on its syntax. Describing a
new table never calls all its entries.

A recipe \emph{fits} $b$ at a given argument and handle vector
if its total unit-price evaluation costs at most $b$ and the
following condition holds. At every construction of a nested
table, its subrecipe must itself fit $b$ for \emph{each}
nonnegative index $h$. This condition follows both subresults in
a pair or write, the actual newly prepared input and just the
selected arm of a branch. The recursion in this requirement is
on strictly smaller syntax. Its universal quantifiers, including
out-of-range or default cases, are proof obligations.

Reprice ordinary reads and handle retrieval at $\lambda\ge1$.
The same result is obtained at cost at most $\lambda$ times
the unit-price cost. For ordinary blocks this was just proved.
The separate handle access costs $\lambda$. Products, writes
and preparations add the bounds, and an unchanged test selects
the same arm. At a new table, equality holds at every index by
induction on the subrecipe and the immediate cost remains one.
The same proof at all the nested indices shows that if the
recipe fits $b$, \emph{each} such computation costs at most
$\lambda b$. In particular a slot of size $\lambda+\lambda b$
covers an access and one full evaluation, with the same bound
available on every subsequent nested lookup.

\paragraph{Outer program.}
The incoming surcharge is $q$, so $\lambda=1+q$. The two table
operations receive the backing data, a length $n$ and a
nonnegative bound $b$ computed by the caller. Their validity
requires that the recipe for entry $i$ fit $b$ for every
$i\ge0$, on the backing and handle vector used below.
\begin{enumerate}
\item For a local table use the original backing and trivial
handles, all of the one-point type. Give the original backing and
the reference to the generated table to an ordinary block. At
$\kappa=\lambda(1+b)$, return the copy of its output and charge
\[
           t_{\rm body}(\kappa)+S(\kappa,n)+4.
\]
Here four is the setup charge of this outer operation. The
surcharge on departure is $q$. This slot size suffices even
when the backing already needs reads at price $\lambda$. No new
reference escapes the copy, so these local factors need no
accumulation on later iterations.
\item For permanent installation the caller also supplies the
vector of old handles and its default. Copy the scalar backing by
the above channels. Copy the first $n$ entries of the separate
handle vector to an array initialized with the supplied default,
retaining the handles themselves. Charge precisely
\[
             S(\lambda,n)+2+n(\lambda+1+2)+4 .
\]
Creating the array and the first guard cost two in total since
the default is available. Setup costs four. The result is
the reference to the table defined by the recipe on these copies.
Its outgoing surcharge is $\max(q,b)$.
\end{enumerate}
In the permanent case all reads of the copied data and of the
copied handle vector within the recipe now have unit price.
The recipe cannot open an old handle. Thus $1+b$ suffices for
a read of the new table, including the nested case. If the
result contains an old handle, the read that opens it later
has a separate slot at a price at least $1+q$. The bound
$1+\max(q,b)$ therefore pays for both kinds of requests. This
separation is why a long sequence of installations need not
multiply their individual prices.

The requested $b$ is obtained by actual program operations. For
example if all entries and their nested computations have
unit-price costs at most $C L(a)$, a fixed literal $C$ times
the computed logarithm supplies the bound. The argument $n$
controls the copies. The recipe must always return the claimed
values within the reserve, even outside the copied range.
Surcharges, verification of the universal conditions and the
time arithmetic in the accounting rules are external to the
data used for control.

\paragraph{What happens when a stored entry is read later.}
For clarity, one can check the rules by keeping the following
invariant at every program boundary. Say that a value is
\emph{readable at price} $v\ge1$ if it satisfies these conditions.
A scalar already in hand requires nothing. A tuple requires the
condition on its components. For an array, at \emph{every} index
one access and any work needed to return that particular entry
must fit in $v$ operations, and the returned entry must itself
be readable at $v$. This is a definition by the fixed nesting
of the types. It is monotone in $v$. The input arrays are
readable at one. An empty array is readable at any price at
which its default is readable. Writing a readable value to one
cell of a readable array preserves the property. At the written
address the new version has a supplied entry. Elsewhere it has
the old entry with its previous access rule. The primitive write
does not evaluate the overwritten entry. As for a raw array, a
version is addressed directly in this model.

An ordinary block preserves readability at its ambient price.
Indeed a read gives exactly the next case of the definition, and
the other primitives preserve it by the preceding observations.
Composition and the three iterations pass it through the actual
states. In a local scalar table the partial references and the
full scalar results are readable at $\kappa$ by the expression
bound, and the old argument is still readable at that price.
Apply induction to the body there. The export reads the necessary
entries before lowering the price and gives scalar records or
freshly copied vectors readable at one. This also verifies
nested uses of the local operation.

For a recipe let its current argument be readable at $\mu\ge1$.
Suppose a separate handle can be retrieved for $\mu$ and is
itself readable at $\nu\ge1$. If the recipe fits $b$, its
result is readable at
\[
                      v=\max\{\nu,\mu(1+b)\}.
\]
Prove this by induction on the recipe, using the repricing
bound for its immediate computation. In the ordinary case use
readability at $\mu$ and in the handle case use $\nu$.
In a pair or write each subrecipe fits $b$, since its immediate
time is a nonnegative summand and the nested conditions pass to it.
Use the induction hypotheses and the one-cell rule above.
The preparation and branch cases use the same argument on the
actual new argument or selected arm. Finally a new array holds
the current argument fixed. Each of its later lookups has an
access plus a subrecipe computation costing at most
$\mu+\mu b$, and by induction the entry it returns is readable
at $v$. This last step uses the condition at every index.

For a permanent installation take $\mu=1$ on the copies and
$\nu=1+q$ for the old handles, obtaining exactly $v=1+\max(q,b)$.
For a local recipe take $\mu=1+q$ and $\nu=1$, obtaining $\kappa$.
In each case the initial table reference itself meets this bound,
since its entries fit $b$ at every index. Hence a second request
can use the invariant afresh even when it follows a reference
several generations old. Old references were captured before the
new table was built. A nested table is given by smaller syntax,
so specifying its next entry cannot cause a cycle. These arguments
show how the reserved operations pay for actual single-cell
requests without any need to tabulate infinitely many defaults.

\paragraph{Actual table calls.}
The algorithms use these rules as follows.
\begin{itemize}
\item In the pending matrix computations of
Appendices~\ref{full:windows} and~\ref{full:clock}, an entry
of a factored table is evaluated by a sum over its stated inner
width. The fixed number of such sums and the index tests of
Section~\ref{win:board} give charge $O(1+w)$ at width $w$,
including outside the rectangle. The enlarged charge applies
only to the calls that inspect this table.
\item Repeated-pivot slices of Section~\ref{rs:pages} have
copied header and signal vectors. A header points to a run,
and an axis in that run has a first position, an update position
and one coefficient. The mask tests whether the first position
is at most the queried slot. A replacement column is its pivot
unit plus the displacement from coefficients whose update
positions equal the slot. Each entry uses a fixed number of
header and signal reads, even for queries on the arrays with
their defaults. Each installation copies both vectors through
the number of headers plus the width times the number of runs.
The number of such copies is fixed and the permanent reserve
is constant.
\item For temporary reconstruction from a directory,
Section~\ref{rs:pages} gives a bound proportional to the sum of
two integer logarithms. The search of a list does not repeat
the prefix search at each comparison. The local price covers
also the return copy of masks and records. Permanent stack
tables use the copies and boundary searches of
Section~\ref{arx:old} and Proposition~\ref{arx:install},
leaving saved data references opaque. The reserve for a stack
is logarithmic in its directory size, including when the old
and new parts use separate samples. The sizes in
Appendices~\ref{full:archive} and~\ref{full:restore} are
bounded by polynomials in $n+r+2$, independently of weight
magnitudes.
\end{itemize}
Consequently the permanent surcharge is bounded by
$D_0 L(n+r)$ for a fixed constant $D_0$, now using $n,r$ for
the original dimensions. For fixed nonnegative integers $K,a$,
$b\le K(n+r+2)^a$ implies
$b+2\le(K+2)(n+r+2)^a$. Taking logarithms, using
$\log_2(y+2)<L(y)+1$ and $L(n+r)\ge1$, gives
\[
                   L(b)\le(2a+L(K)+2)L(n+r).
\]
No logarithm of a weight enters this comparison. The local
factors are included where used.

\paragraph{Accounting along one execution.}
At the outer level evaluate a program on input $x$ starting at
surcharge $q$. Record a value, a time, an outgoing surcharge and
a validity condition. An ordinary block runs at price $1+q$,
returns with surcharge $q$ and has automatic validity. For a
table operation use its value, exact charge, surcharge and
entry condition above. For the other forms execute in order,
adding the times with the control costs of Section~\ref{sec:price},
and conjoining the validity conditions of exactly the calls made.
The second program in a composition receives the first answer.
In a pair the second program receives the original input.
In a conditional, after evaluating the test, use only the selected
arm on the original input. In all three cases the second program
starts with the surcharge left by the first. A loop threads it
through the actual state sequence. An empty loop costs one with
true validity and keeps the incoming surcharge. In a nonempty
loop the final body supplies the outgoing surcharge. The top-level program returns $(y,t)$
precisely when the run from $q=0$ is valid and has that value
and time.

These rules always determine the four components uniquely.
Indeed, among the component programs of a finite expression the
one executed next is determined by the preceding values, and a
counted loop has a fixed finite extent on that input. The argument
uses the ordinary-block and recipe inductions above. Each cell of
a returned table is specified by the same rule on a particular
index. There is no need to enumerate its domain. Furthermore,
changing $q$ alone changes neither the computed values nor
the validity conditions. This follows by the very same induction,
using price independence in every ordinary block. Validity needs
a proof on the actual input family, since an arbitrary supplied
bound on a recipe can be insufficient.

\begin{lemma}[Composition of charges]\label{op:paced}
Suppose the entry conditions hold and every permanent installation
in a portion of the execution requests a surcharge at most $K$.
Let the input be readable at $1+q$ for the incoming surcharge
$q\le K$. Then the outgoing surcharge $q'$ is at most $K$.
The time is at most $1+K$ times the sum of the ordinary,
control, installation and copy charges with unit ambient price
at each operation, including the local factors where used.
Every read is covered and the output is readable at $1+q'$.
\end{lemma}
\begin{proof}
Call the sum with unit ambient price the base account. It resets
the \emph{ambient} price to one for each ordinary block or table
operation in the sum, retaining that operation's internal prices.
For example the local recipe operation contributes
$t_{\rm body}(1+b)+S(1+b,n)+4$.
For a block the price identity gives the bound. For a copy use
the same argument on its affine formula. In the local operation
both are applied at $(1+q)(1+b)$, so each charge increases over
its base contribution by at most a factor $1+q$. For installation
the copies are at $1+q$ and the setup is unchanged. The two
table rules and the bound on a scalar expression prove coverage,
including all the entries and copies specified there. In each
case the new surcharge is either $q$ or $\max(q,b)$, with the
latter used only for a permanent installation. Thus the price
never decreases between outer program steps. In particular an earlier
value retained for the next step stays readable at the next price.

For composition and pairs, the first execution therefore leaves
the hypotheses needed for the second. The same holds from the test
to the chosen arm. In a loop, validity of the run through $i+1$
implies validity of the prefix through $i$ and of the next body
at the actual prefix state. Thus induction passes the same
surcharge bound through every iteration. Adding the time bounds
also covers all fixed control charges because $1+K\ge1$. This
proves the lemma by induction on the program. In particular,
for every valid return one can follow the actual branches and
prefixes and recover the price identity at each ordinary block,
the two paid copies at each permanent installation and the
paid body and copy at each local operation, together with the
per-index coverage proved above.
\end{proof}

The corresponding uniform bound for the outer program on a family
uses two allowances, $B_i$ for base work and $Q_i$ for permanent
surcharges. More precisely, it provides one program and fixed
nonnegative integers $C,D$ such that for every $i,q,K$ with
$q\le K$ and $D Q_i\le K$ the run on $a_i$ is valid, with
\[
    \text{value }f_i,\qquad q_{\rm out}\le K,\qquad
    t\le C B_i(1+K).
\]
For a recipe, one syntax and a fixed constant must likewise give
the bound on all instances \emph{and} all indices. Thus if the
per-entry estimate is $O(v_i)$ for a computable integer $v_i$,
the program can request $b=D'v_i$ with a fixed integer $D'$.
For installation one can take $Q_i\ge v_i$ and $B_i\ge n_i+1$
for copy length $n_i$, plus the preparation cost. For local use
one multiplies the base allowance for the ordinary body, copies
and setup by $1+v_i$, enlarging the fixed constant to cover
$1+D'v_i$. The surcharge bound remains unchanged. In a fixed
composition take a common $D$ large enough for all parts. For a
loop use a single body bound on the family of all visits,
sum the base allowances and include the loop costs. These rules
follow from the proof of Lemma~\ref{op:paced}, and incur the
factor $1+K$ just once, regardless of the number of visits.
In particular $K$ is an analysis parameter. It never occurs
as an input to the program.

Finally, the output loop in \eqref{eq:exact} forms its count by
testing $0<r$, choosing the literal $1$ or $0$ and multiplying by
$p$. This takes five operations including the zero literal and
the branch. The false default and empty array take two, and the
initial guard one. Each published bit uses one read at $1+e_s$,
one write and two loop operations. This proves the fixed eight
and the per-bit $e_s+4$ in that equation by an induction on the
written prefix. The default at every larger index remains false.

\roomforproof{24}
\begin{example}[Two installations and an indexed read]\label{ex:charges}
We compute a small bill from the rules above. The inputs are two
arrays of field elements $X,Y$ and two indices $i,j$. Start at
$q=0$. Prepare the field literal zero, an array with this default
for the unused handles, and the index literal three. This costs
three. Pass the zero as the handle default as well. Use the three
as both $n$ and $b$ for a permanent table $H$. Its backing is
the pair of vectors $X,Y$, with zero defaults for both copies.
The recipe for $H[k]$ subtracts the two copied entries, using
two reads and one subtraction at every $k$. In particular it fits
three beyond the copied range, where it gives zero. Each vector
copy costs $3+3(1+3)=15$. The installation costs
\[
                2\cdot15+2+3(1+3)+4=48
\]
and leaves surcharge three.

Make an array with default $H$ for the next handles and obtain the
index literal one, paying two. Install $G$ with $n=3$, $b=1$,
the old scalar zero as its entire backing, and handle default $H$.
The recipe for $G[k]$ just gets handle $k$ by the supplied index,
so it fits one and gives $H$ everywhere. The scalar backing passes
by projection. The installation costs $2+3(4+3)+4=27$ and leaves
surcharge $\max(3,1)=3$. Reading $G[i]$ and then entry $j$ costs
$4+4$. The result is $X[j]-Y[j]$ for $j<3$, zero otherwise.
With the intermediates retained by projections the whole time is
$3+48+2+27+8=88$. The reference read and the evaluation of the
requested scalar are both included.
\end{example}
\clearpage
\section{Why the matrix formulas exist}\label{full:arithmetic}

Section~\ref{ord:products} uses an exact product over every field,
even when the field has very few elements. We give the integral
tensor argument of~\cite{mm} for the shapes needed here. It has two
parts. First we obtain a \emph{single finite identity} over the integers
for each choice of shape and exponent slack. Then we apply that fixed
identity recursively to blocks of the input. Only the second part is
performed on the given matrices.

In this appendix a formula is indexed by $(m,n,b)$, specifying
$m$ rows, $n$ output columns and an inner dimension $b$. Thus the
product has size $m\times b\times n$ in the usual input order.
The factors $X,Y$ have sizes $m\times b$ and $b\times n$.
A bilinear formula of length $R$ over a commutative
ring consists of coefficient arrays $L,H,C$ satisfying
\begin{equation}\label{ar:identity}
 \sum_{\ell=1}^R L_{\ell,i'k} H_{\ell,k'j'} C_{\ell,ij}
       =[i'=i]\,[k=k']\,[j'=j]
\end{equation}
for all six indices in range. The brackets denote $0$ or $1$.
For each $\ell$ form the product of the linear forms with coefficients
$L_{\ell,\cdot}$ on $X$ and $H_{\ell,\cdot}$ on $Y$. Sum the products
with coefficients $C_{\ell,ij}$ to obtain output entry $ij$.
Indeed, \eqref{ar:identity} gives the coefficient of every
$X_{i'k}Y_{k'j'}$ in this expansion. Equivalently, on pairing the
output with variables $Z_{ij}$, the trilinear form
\[
          \sum_{i,j,k} X_{ik}Y_{kj}Z_{ij}
\]
is a sum of $R$ products of three linear forms, one on each variable
set. All identities below are identities of coefficients. They
therefore have the same meaning over finite and infinite fields.

\begin{lemma}[Integral block formulas]\label{ar:form}
For positive integers $a,b,c$ put
\[
       E(a,b,c)=\frac{(ab+ac+bc)^2}{4abc}.
\]
For each $\gamma>0$ there is an integer $h\ge2$ for which the shape
$(h^a,h^b,h^c)$ has an integer bilinear formula of length less
than $h^{E(a,b,c)+\gamma}$. The same length works for every
permutation of these dimensions. In particular,
\[
 \begin{gathered}
 E(1,1,1)=9/4,\qquad E(2,2,1)=4,\qquad E(2,3,2)=16/3,\\
 E(2k,2k,k+j)=4k+\frac{j^2}{k+j}\quad(0\le j\le k,\ k\ge1).
 \end{gathered}
\]
\end{lemma}

We first give a criterion for obtaining finite identities from
inequalities. The main estimate will be \eqref{ar:shape}, an
inequality coupling three growth rates. After proving it, we apply
the criterion and remove the auxiliary coefficients.

\subsection{Local linear maps and a comparison principle}\label{ar:spectrum}

\paragraph{An auxiliary ring with many interpolation nodes.}
For each integer $s\ge1$ choose a real root $\xi_s$ in $(1,2)$ of
the monic polynomial
\[
               T\prod_{j=1}^{s}(T^j-1)-1 .
\]
The values at $1,2$ have opposite signs. Bisecting and keeping a
sign change either finds a zero or gives nested intervals with lengths
tending to zero. By completeness their endpoints have a common
limit, a zero since addition and multiplication preserve limits.
Use the countable ring
\[
   \mathcal O=\bigcup_{s\ge0}\mathcal O_s,\qquad
   \mathcal O_s=\mathbb Z[\xi_1,\ldots,\xi_s],\qquad
   \mathcal O_0=\mathbb Z .
\]
Each stage consists of values of polynomials with integer
coefficients. Bounding the stage, degree and absolute values of the
coefficients leaves only finitely many possibilities, proving
countability. A unit is an element with an inverse in the
ring. Each of $\xi_s$ and $\xi_s^j-1$ for $1\le j\le s$ is a unit since
their product is $1$. The $s$ nodes $1,\xi_s,\ldots,\xi_s^{s-1}$
are units with pairwise unit differences, by factoring out the lower
power in a difference.

Each $\mathcal O_s$ has a finite additive basis over $\mathbb Z$.
Indeed, replacing high powers by the monic equations reduces all
monomials to integer combinations of finitely many monomials, with
each exponent below the corresponding degree. Take a maximal
rationally independent subset of this finite list. It spans the list
over $\mathbb Q$. In these coordinates multiply by a common
denominator for the whole list, embedding the additive group in
some $\mathbb Z^d$. A subgroup of $\mathbb Z^d$ has a finite free
basis by induction on $d$, starting at $d=0$. Its first coordinates
are either all zero or the multiples of their least positive member,
by division with remainder. In the latter case choose a lift of this
member. Subtraction of the unique required multiple of the lift
reduces to the kernel of projection, a subgroup of $\mathbb Z^{d-1}$.
This proves both spanning and uniqueness.

\paragraph{The order on arrays.}
A tensor is a finite array on three ordered sets of variables, called
legs $X,Y,Z$. We use its trilinear form to specify its coefficients
in $\mathcal O$. Write $A\le B$ if independent linear substitutions
on the three legs of $B$ give $A$. In coordinates, for some matrices
$P,Q,U$ over $\mathcal O$ of the indicated rectangular sizes,
\[
       A_{ijk}=\sum_{\alpha,\beta,\nu}
           B_{\alpha\beta\nu}P_{\alpha i}Q_{\beta j}U_{\nu k}.
\]
These substitutions compose. Among other things we can rename
indices, set variables to zero, identify variables on the same leg,
and multiply an array by a scalar by scaling one leg.

Use $+$ for the direct sum, in which the two index sets on
\emph{each} leg are made disjoint and all mixed entries are zero.
Use juxtaposition for the tensor product, in which each index
is a pair and each coefficient is the product of the corresponding
two coefficients. Block sums and tensor products of substitutions
preserve restrictions. Thus identifying arrays that restrict to one
another gives an ordered commutative semiring $S$. Indeed, reindexing
within each leg proves associativity and commutativity for both
operations, and pairing an index with a disjoint union proves
distributivity. Adding unused coordinates changes no class, since
one substitution pads by zeros and another deletes them. In
particular the zero array represents the additive identity $0$,
and a single entry $1$ represents the multiplicative identity $1$.
They are distinct, since substitutions preserve
the zero array. There are only countably many classes, by indexing
each leg by an initial interval of integers.

The integer $d\ge0$ in $S$ is the diagonal tensor
$\sum_{i=1}^d X_iY_iZ_i$. Consequently $A\le d$ means precisely that
$A$ is a sum of at most $d$ products of three linear forms. For each
$A$ fix $N_A$ with $0\le A\le N_A$ by using one product per entry.
An ordinary sum of arrays on the same indices is a restriction of
their direct sum, by identifying corresponding variables. In
particular a linear combination of $d$ arrays each restricting from
$B$ restricts from $dB$.

\paragraph{Elementary real estimates.}
Define $\log v$ by the signed area under $1/t$ from $1$ to $v>0$.
Multiplying both endpoints of an interval by the same positive
factor preserves its area, by scaling each rectangle. These areas
exist since on any positive compact interval the difference of
upper and lower sums on an equal mesh is the mesh times the
difference of the endpoint heights. Thus $\log$ turns multiplication
into addition. Bounding the height by its endpoint values gives
\[
                1-1/v\le\log v\le v-1 .
\]
This also gives continuity at $1$, hence everywhere. The logarithm
is strictly increasing and unbounded in both directions by taking
integer powers of $2$, so it has a continuous inverse, by bisection
and monotonicity. We use the corresponding real powers. In particular
$K^{1/r}\to1$ for a positive constant $K$,
and $(K(r+1)^d)^{1/r}\to1$ for fixed $d$. For
the latter limit $\log(r+1)/r\to0$ follows by placing $r$ between
$2^j$ and $2^{j+1}$ and using $2^j\ge j(j-1)/2$.

\paragraph{Characters.}
Call a monotone, additive, multiplicative function
$\phi:S\to\mathbb R_{\ge0}$ with $\phi(1)=1$ a character.
It has $\phi(0)=0$ by additivity, and $\phi(d)=d$.
We require a comparison that gives a constant independent of the
tensor power.

\begin{lemma}[Strict comparison]\label{ar:comparison}
Suppose $x,y\ge1$ in $S$ and $\phi(x)<\phi(y)$ for every character.
There is a positive integer $C$ such that $x^r\le C y^r$ for every
integer $r\ge0$.
\end{lemma}
\begin{proof}
We introduce a preorder that includes the reverse comparison
$y\unlhd x$. Set
\[
       u\unlhd v\quad\Longleftrightarrow\quad
       u+xs\le v+ys\quad\text{for some }s\in S .
\]
Taking $s=0$ gives the old comparisons, and $s=1$ gives
$y\unlhd x$. For two successive comparisons with witnesses $s,t$,
\[
       u+xs+xt\le v+ys+xt\le w+ys+yt ,
\]
so $s+t$ witnesses transitivity. Adding the same summand to both
sides preserves the comparison. Multiplication by any element
preserves it by multiplying the witness as well. We need neither
antisymmetry of $\unlhd$ nor cancellation of common summands.

A state is an additive real function $f$ with $f(1)=1$, monotone
for $\unlhd$. Necessarily $f(0)=0$ and $0\le f(b)\le N_b$.
States are closed under convex combinations and pointwise limits,
as all the conditions are linear and involve finitely many coordinates
at a time. We use just the following compactness argument. Any
sequence in the product of the intervals $[0,N_b]$ has a pointwise
convergent subsequence. On the first coordinate repeatedly bisect the
interval, keeping a closed half containing infinitely many terms,
and take terms of increasing index in the nested intervals. This
gives a subsequence convergent there. Repeat on each next coordinate
inside the preceding subsequence, and take the diagonal subsequence.
It converges on each fixed coordinate. Thus for countably many closed
conditions on this product, if every finite sublist can be met, one
can meet them all by taking a limit of points satisfying successively
longer initial lists.

\smallskip
\linehead{A state would give a character}
For each $a\in S$ let $(Tf)(b)=f((1+a)b)$. The normalization
$Tf/(Tf)(1)$ preserves states, since $(Tf)(1)\ge1$ and
multiplication respects $\unlhd$. It also preserves any previously
imposed equations $f(db)=\lambda_d f(b)$ for all $b$ with fixed
$d,\lambda_d$, since $(Tf)(db)=f(d(1+a)b)=\lambda_d(Tf)(b)$.
We show that every nonempty closed
convex set of states preserved by this normalization contains a
state $g$ with $Tg=\rho g$ for some real $\rho$.

Take $f$ in the set and let $v_i=(T^i f)(1)$ for integers $i\ge0$.
Since $1\le1+a\le1+N_a$ and $0\le b\le N_b$, we have
\[
       1\le v_i\le(1+N_a)^i,\qquad
       0\le (T^i f)(b)\le N_b v_i .
\]
Set $\rho=\inf_{\ell\ge1}\sup_{i\ge\ell}v_i^{1/i}$ and
$w_i=v_i/\rho^i$. Then $1\le\rho\le1+N_a$ and
$\limsup_{i\to\infty} w_i^{1/i}=1$.

For any $0<\epsilon<1$ there is a finite interval $[\ell,r]$
of nonnegative integers such that
\begin{equation}\label{ar:ends}
             w_\ell+w_{r+1}<\epsilon\sum_{i=\ell}^r w_i .
\end{equation}
To prove this, suppose first that $S_r=\sum_{i=0}^r w_i$ is
unbounded. There are arbitrarily large $r$ for which
$w_{r+1}<(\epsilon/2)S_r$. Otherwise the partial sums eventually
increase by a factor at least $1+\epsilon/2$ at each step and
$w_{r+1}\ge(\epsilon/2)S_r$ there. This forces the upper limit of
the roots above $1$. Choose such an $r$ also satisfying
$w_0<(\epsilon/2)S_r$, and take $\ell=0$.
If the sums are bounded, the tails $U_\ell=\sum_{i\ge\ell}w_i$
are positive and tend to zero. Some $\ell$ satisfies
$w_\ell<(\epsilon/4)U_\ell$. Otherwise
$U_{\ell+1}\le(1-\epsilon/4)U_\ell$ for all $\ell$, forcing
$\limsup_{\ell\to\infty} w_\ell^{1/\ell}<1$ since $w_\ell\le U_\ell$.
Choose $r$ with $\sum_{i=\ell}^r w_i\ge U_\ell/2$ and
$w_{r+1}<(\epsilon/4)U_\ell$. These two cases prove \eqref{ar:ends}.

The function
\[
       g_\epsilon=
         \frac{\sum_{i=\ell}^r \rho^{-i}T^i f}{\sum_{i=\ell}^r w_i}
\]
is a convex combination of $T^i f/v_i$, the successive normalized
iterates. In $\rho^{-1}Tg_\epsilon-g_\epsilon$ all terms of the
numerator cancel except $\rho^{-r-1}T^{r+1}f-\rho^{-\ell}T^\ell f$.
At coordinate $b$ the absolute error is therefore at most
$N_b\epsilon$ by \eqref{ar:ends}. A convergent subsequence as
$\epsilon$ tends to zero gives the asserted $g$, since $T$ just
selects a coordinate for each $b$.

If there were states, start from their entire set and apply the
assertion successively to an enumeration of $a\in S$. At each step
retain all states in the current set having the eigenvalue found
at that step. These sets remain nonempty, closed and convex. The
new equations are preserved at subsequent steps. The compactness
argument gives a state in the intersection. For each $a$ it satisfies
\[
     f(b)+f(ab)=f((1+a)b)=\rho_a f(b),\qquad
     \rho_a=1+f(a)
\]
by evaluation at $b=1$. Hence $f$ is multiplicative. It is a
character with $f(y)\le f(x)$, contrary to the hypothesis.

\smallskip
\linehead{The absence of states gives a finite comparison}
Write $F_b$ for the formal symbol standing for $f(b)$. Use the
countably many conditions
\[
 F_{b+c}=F_b+F_c,\quad F_b\le F_c\ (b\unlhd c),\quad
 0\le F_b\le N_b F_1 ,
\]
and substitute $F_0=0$, $F_1=1$. The bounds are just the coordinate
intervals used in the compactness argument. Thus a finite list of
the other conditions is inconsistent on this product. Include the
bounds on the finitely many coordinates in that list. Any solution
on those coordinates would extend to the product by choosing
arbitrary points in the other intervals. We have obtained an
inconsistent finite system over the reals. Split each equality into
two inequalities. All coefficients are rational.
A nonnegative integer combination of these inequalities gives a
false constant inequality. Here are details. Eliminate one variable
by pairing each lower bound with each upper bound and retaining the
inequalities that omit this variable. These are exactly the
conditions on the remaining variables for a solution, since we
may take the greatest lower bound in the finite list if present,
or the least upper bound if there are only upper bounds, or any
value if both lists are empty. Each paired inequality is the sum
of two positive rational multiples of the old ones, with opposite
coefficients of the variable. Repeating leaves an inconsistent list
of constant inequalities. Trace one false inequality back and
clear the denominators.

Apply the resulting integer multiplicities to the original
inequalities, \emph{before} substituting $F_1=1$. Apart from zero
terms, both sides now contain the same formal summands with the
same multiplicities except for $m\ge1$ extra copies of $F_1$ on
the left. Indeed, all other variables were
eliminated and the remaining constant inequality was false. Each
original inequality gives a comparison for $\unlhd$ between the
sums of its arguments, replacing each $F_b$ by $b$ and a multiple
by the corresponding repeated sum. For additivity the two sums represent the
same element of $S$, and for the bounds we use $0\le b\le N_b$.
Adding all the comparisons yields $D+m\unlhd D$ for some $D$,
and hence $D+1\unlhd D$. Thus
\[
                     D+1+xs\le D+ys
\]
for some $s$. Use this inequality $n$ times carrying along the
other summands. More explicitly, the quantities
\[
            D+j+j(xs)+(n-j)(ys),\qquad 0\le j\le n ,
\]
are nonincreasing as $j$ increases. It follows that
$D+n+x(ns)\le D+y(ns)$. Choose an integer $n\ge1$ with
$x(D+1)\le n$ and put $V=ns+D+1$. Since $1\le y$,
\[
        xV\le D+n+x(ns)\le D+y(ns)\le yV .
\]
Now $1\le V\le C$ for some constant integer $C$. Replacing one
$x$ at a time next to $V$ gives
$x^r\le x^r V\le y^r V\le C y^r$, without cancelling any common
summand or factor in the tensor order.
\end{proof}

\subsection{Splitting a shared input}\label{ar:shared}

\paragraph{Growth rates.}
Fix one character $\phi$ throughout the next two subsections. Let
$D_X(d)=X_0\sum_{i=0}^{d-1}Y_i Z_i$ and define $D_Y,D_Z$ by
permuting the legs. On positive integers $u(d)=\phi(D_X(d))$
is nondecreasing by deleting coordinates, multiplicative by pairing
coordinates, and between $1$ and $d$. Put $x=\log_2 u(2)$.
For integer $j\ge1$ and $b=\lfloor j\log_2 d\rfloor$ we have
$2^b\le d^j<2^{b+1}$, so
$bx\le j\log_2 u(d)\le(b+1)x$. Divide by $j$ and pass to the
limit to obtain $u(d)=d^x$. We use $y,z$ for the two other
exponents, so all of $x,y,z$ lie in $[0,1]$. They can differ.
We will constrain them jointly.

\paragraph{Extracting coefficients.}
For $s$ unit nodes $\theta_i$ with pairwise unit differences, a
polynomial $G$ of degree less than $s$ over $\mathcal O$ satisfies
\[
    G(T)=\sum_i G(\theta_i)
                   \prod_{j\ne i}\frac{T-\theta_j}{\theta_i-\theta_j}.
\]
The difference vanishes at all the nodes. Division by the monic
polynomial $T-\theta_1$ leaves zero remainder, and the quotient
vanishes at every other node since the differences are units.
Continuing forces the difference to be zero by its degree.
Consequently for an array whose entries have powers of $T$ in
$[l,u]$, possibly including negative exponents, each coefficient
array is a linear combination of $u-l+1$ evaluations at units.
Apply the formula after multiplying by $T^{-l}$, absorbing
$\theta_i^{-l}$ into the combination. If all unit evaluations
restrict from $A$, each such coefficient array restricts from
$(u-l+1)A$.

There is a stronger conclusion for the lowest coefficient after
applying $\phi$. Suppose $P(t)$ is a tensor of polynomials of degree
at most $D$ and $P(t)\le A$ at every unit $t$. In
$P(t)^{\otimes r}$ use the \emph{same} parameter in every factor.
The degree is at most $Dr$ and the constant coefficient is
$P(0)^{\otimes r}$. The preceding finite comparison gives
\[
       \phi(P(0))^r\le (Dr+1)\phi(A)^r,
       \qquad\text{hence}\qquad \phi(P(0))\le\phi(A)
\]
by taking roots. The maps at the units may involve negative powers
provided the final array has only nonnegative powers. This statement
compares character values. It does not require a substitution at
$t=0$ to exist.

\begin{lemma}[One shared leg]\label{ar:tag}
Let $B$ be assembled from finitely many tensors $A_i$ which use
the same $X$ variables and disjoint $Y,Z$ variables for different
$i$, by summing their trilinear forms. For $x>0$,
\[
              \left(\sum_i\phi(A_i)^{1/x}\right)^x\le\phi(B).
\]
\end{lemma}
\begin{proof}
The empty family is immediate. First suppose there are $M\ge1$
branches, numbered $0,\ldots,M-1$. We separate their first legs
using at most $6M$ copies of $B$ and the lowest-coefficient
inequality. All sets on a given leg may be padded with unused
indices if their lengths differ.

At a unit $s$ attach a label $g$ to the $X$ variables, keep the
branch label $h$ on the other two legs, and attach independent labels
$u,v$ there, all labels ranging from $0$ to $M-1$. Use the substitutions
\[
 \begin{aligned}
 X_i&\longmapsto\sum_g s^{2g}X_{g,i},\\
 Y_{h,j}&\longmapsto\sum_u s^{u-h}Y_{h,u,j},&
 Z_{h,k}&\longmapsto\sum_v s^{-v-h}Z_{h,v,k}.
 \end{aligned}
\]
The first map is independent of $h$, as required by the shared input.
The exponent $2g+u-v-2h$ ranges from $-3(M-1)$ to $3(M-1)$.
Extracting the coefficient of $s^0$ therefore uses at most
$6(M-1)+1\le6M$ copies. Explicitly, let $L=3(M-1)$ and take
$\theta_r=\xi_{2L+1}^r$ for $0\le r\le2L$. On copy $r$ use
$s=\theta_r$ and multiply the first map by
\[
 \omega_r=\theta_r^L [T^L]\prod_{j\ne r}
                  \frac{T-\theta_j}{\theta_r-\theta_j}.
\]
Here $[T^L]$ selects the coefficient of $T^L$. Use the same
labelled variables for every copy. The contributions then add,
and $\sum_r\omega_r\theta_r^e=[e=0]$ for $-L\le e\le L$ by
interpolating $T^{L+e}$. This includes $L=0$ with the empty
product. The only remaining entries have $u-v+2(g-h)=0$.

Now scale the labelled variables on the three legs by powers of
another unit $t$ with exponents $g^2,hu-h^2,-hv$, respectively.
The sum of exponents on the support is
\[
             g^2+h(u-v)-h^2=(g-h)^2 .
\]
Thus the resulting array has no negative powers and has degree at
most $(M-1)^2$. At power zero we have
$g=h$ and $u=v$. In particular the first legs are now disjoint.
Within branch $h$ the two other legs have a free common index
$u=v$ in addition to their old indices. This gives exactly the
direct sum over $h$ of $A_h D_X(M)$. Since each unit evaluation
restricts from $6M B$, the lowest-coefficient inequality yields
\[
                 M^x \sum_h\phi(A_h)\le 6M\,\phi(B).
\]

Let the original family have size $s_0$. In $B^{\otimes N}$ the
branches are indexed by words of length $N$ on this family.
Indeed a term can occur only if the two words on $Y,Z$ coincide
coordinate by coordinate. For the word $(i_1,\ldots,i_N)$ its
array is the product $A_{i_1}\cdots A_{i_N}$, on the same first
leg as all other words. Delete on the last two legs all words
except those with prescribed letter counts $(c_i)$. No change of
the first leg depending on the word is required. If there are $M$ words
of these counts, all $M$ branch values are
$\prod_i\phi(A_i)^{c_i}$. Applying the last inequality to this
restriction, cancelling $M>0$ in the real estimate and taking the
$1/x$ power gives
\[
           M\prod_i\phi(A_i)^{c_i/x}
                \le 6^{1/x}\phi(B)^{N/x}.
\]
Sum over the at most $(N+1)^{s_0}$ possible count vectors,
using $0^0=1$. The left side sums to
$(\sum_i\phi(A_i)^{1/x})^N$ by expansion over all words. Take
$N$-th roots and let $N$ increase. The extra factor tends to $1$,
and taking the $x$ power gives the assertion.
\end{proof}

\subsection{Two polynomial splittings and their joint growth}\label{ar:growth}

Let $V_n$ be the free $\mathcal O$-module of polynomials of degree
at most $n$, including zero, with the monomial basis. For $m,n\ge0$
write
\[
       P_{XY}(m,n)=\sum_{i=0}^m\sum_{j=0}^n X_iY_jZ_{i+j}.
\]
This is the tensor for multiplication $V_m\times V_n\to V_{m+n}$
paired with the output variables on leg $Z$. Polynomial inputs
may be changed by linear maps. A linear map applied to the output
is also allowed, since in the pairing its transpose acts on the
third leg. Define the other placements $P_{XZ},P_{YZ}$ by the
indicated input legs. Interchanging the order in which we name
the inputs, together with their degrees, describes the same tensor,
for instance $P_{YX}(n,m)=P_{XY}(m,n)$.

Set $p_{XY}(m,n)=\log\phi(P_{XY}(m,n))$ and similarly for all
other placements. For each placement
\[
               0\le p_{XY}(m,n)\le\log(m+n+1).
\]
The constant entry gives the lower bound by restriction. For the
upper bound, evaluate both polynomials at the same $m+n+1$ nodes,
multiply corresponding evaluations and interpolate the output.
This supplies $m+n+1$ products of linear forms with linear
reconstruction. Shortening either input is a restriction, by
setting unused coordinates to zero, so each $p$ is nondecreasing
in each argument.

Fix $m$. For $x>0$ put
\[
    f(n)=\phi(P_{XY}(m,n))^{1/x},\qquad
    g(n)=\phi(P_{XZ}(m,n))^{1/x}.
\]
We prove, also with $f,g$ exchanged,
\begin{equation}\label{ar:tworows}
 \begin{split}
    f(n+2)+f(n)&\le2f(n+1),\\
    2f(n)+g(n)&\le f(3n+m+2).
 \end{split}
\end{equation}

\paragraph{First splitting.}
Multiply two polynomials $S,W\in V_{n+1}$ by the same polynomial
$P\in V_m$ on leg $X$. The tensor for this is
$P_{XY}(m,n+1)D_X(2)$. To separate two new input lengths use the
following change of coordinates from $(H,U)\in V_{n+2}\times V_n$,
using subscripts for polynomial coefficients.
\[
    S=H-H_{n+2}T^{n+2}-TU,\qquad
    W=H_{n+2}T^{n+1}+U .
\]
It is invertible, since $H=S+TW$ and $U=W-W_{n+1}T^{n+1}$.
Apply the inverse change with $n+m$ in place of $n$ to
$(PS,PW)$. We obtain
\[
         \bigl(PH,\ PU+H_{n+2}T^{n+1}(P-P_mT^m)\bigr).
\]
Indeed the top coefficient of $PW$ is $P_mH_{n+2}$.
Replace $U$ at the input by $t^{-1}U$ and multiply the second
output by $t$ for a unit $t$. The displayed error term acquires
a factor $t$ while the two desired products retain factor $1$.
The constant coefficient thus multiplies $H$ and $U$ separately
by $P$. These branches share leg $X$, so the lowest-coefficient
bound and Lemma~\ref{ar:tag} give
\[
       \bigl(f(n+2)+f(n)\bigr)^x
           \le 2^x\phi(P_{XY}(m,n+1)).
\]
Taking the $1/x$ power gives the first inequality
of \eqref{ar:tworows}.

\paragraph{Second splitting.}
Set $h=n+1$. For $P_{XY}(m,3n+m+2)$ divide the second input
and the output into three consecutive intervals of the following
lengths.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
 & left & middle & right\\
\midrule
input $Y$  & $h$ & $h+m$ & $h$\\
output $Z$ & $h+m$ & $h$ & $h+m$\\
\bottomrule
\end{tabular}
\end{center}
Input $j$ can reach only outputs $[j,j+m]$. The left input
therefore stays within the first $h+m$ outputs. The right input
and the right output both start at $2h+m$, so this input too stays
in its own output interval. For a unit $t$ multiply the middle
input coordinates by $t$ and the middle output coordinates by
$t^{-1}$. The potential exponent $-1$ would require an outer
input to reach a middle output, which the interval calculation
excludes. A middle input reaching an outer output contributes
exponent $1$. Thus the constant coefficient keeps exactly the
three matched intervals. The intervals have disjoint coordinates
on $Y,Z$, so they give the three branches with one shared leg.

Each outer block is $P_{XY}(m,n)$. With offsets $j',k'$ from
the starts of the middle intervals, the equation for this block is
\[
        i+h+j'=h+m+k',\qquad j'=m-i+k'.
\]
Every $0\le i\le m$ and $0\le k'<h$ gives one allowed $j'$.
Its trilinear form in local coordinates is
\[
      \sum_{i=0}^m\sum_{k'=0}^{h-1} X_iY_{m-i+k'}Z_{k'} .
\]
Reversing $i$ identifies this branch with $P_{XZ}(m,n)$.
This reversal evaluates the branch in isolation. The splitting
itself kept the shared input $X$ unchanged. Applying the same
lowest-coefficient and shared-leg bounds gives
$(2f(n)+g(n))^x\le\phi(P_{XY}(m,3n+m+2))$, proving the second
inequality. Starting the two constructions with $Y,Z$ interchanged
proves \eqref{ar:tworows} with $g,f$. No invariance of $\phi$ under
permutation of the legs is needed.

\paragraph{Unequal increments.}
Let $j,k\ge0$ and $b,c>0$ be integers and put $J=j+b$, $K=k+c$,
$N=J+K$. For $x>0$ set
\[
                 u=\frac{f(N)+g(N)}{2N+m+2}.
\]
The first inequality of \eqref{ar:tworows} says that the successive
differences of $f$ are nonincreasing. The second gives
$f(3N+m+2)-f(N)\ge f(N)+g(N)$. Consequently every difference
$f(i+1)-f(i)$ with $i<N$ dominates the average difference from
$N$ to $3N+m+2$, hence is at least $u$. The same is true of $g$.
In particular, writing $U=f(J)$ and $V=g(K)$ gives
\[
 \begin{gathered}
     U-f(j)\ge bu,\qquad V-g(k)\ge cu,\\
     U+V\le f(N)+g(N)-(K+J)u=(N+m+2)u .
 \end{gathered}
\]
Now $p_{XY}(m,J)-p_{XY}(m,j)=x(\log U-\log f(j))$ and
$p_{XZ}(m,K)-p_{XZ}(m,k)=x(\log V-\log g(k))$. All four
arguments of the logarithms are positive. Using
$\log v-\log w\ge(v-w)/v$ for $v,w>0$ and
$1/U+1/V\ge4/(U+V)$ by $(U-V)^2\ge0$ yields
\begin{equation}\label{ar:secant}
 \begin{split}
 &c\bigl(p_{XY}(m,J)-p_{XY}(m,j)\bigr)
  +b\bigl(p_{XZ}(m,K)-p_{XZ}(m,k)\bigr)\\
 &\hspace{15mm}\ge xbc\,u(1/U+1/V)
      \ge\frac{4xbc}{m+J+K+2}.
 \end{split}
\end{equation}
The lower bound by the last expression still holds
at $x=0$, directly by monotonicity, without defining $f,g$ there.
For $Y$ and $Z$ as shared legs the same proof gives the corresponding
permutations with $y,z$.

\paragraph{Adding the three bounds.}
For positive integers $A,B,C$ put $S_0=A+B+C$ and
\[
 H_i=Cp_{XY}(iA,iB)+Bp_{XZ}(iA,iC)+Ap_{YZ}(iB,iC).
\]
Apply \eqref{ar:secant} with $j=iB,k=iC,b=B,c=C$ twice, once at
$m=iA$ and once at $m=(i+1)A$. Repeat with shared legs $Y,Z$,
interchanging their increments accordingly. In all six bounds the
denominator is at most $(i+1)S_0+2$. For $p_{XY}$ the two $X$
bounds give the increments in the second argument at both ends
of the first argument's interval. The two $Y$ bounds give the
increments in the first argument at both ends of the second.
All four have the same weight $C$ and form two paths from
$(iA,iB)$ to $((i+1)A,(i+1)B)$ around that rectangle. Hence
they contribute twice the weighted change. The same count for
$p_{XZ},p_{YZ}$ gives, after division by two,
\[
 H_{i+1}-H_i\ge\frac{4(xBC+yAC+zAB)}{(i+1)S_0+2},
 \qquad H_i\le S_0\log(iS_0+1).
\]
We have $H_0=0$. For $q\ge1$ use $S_0\ge3$ and
$\log(1+v)\le v$ for $v\ge0$ to obtain
\[
 \sum_{j=1}^q\frac1{jS_0+2}
 \ \ge\ \frac1{S_0}\sum_{j=1}^q\frac1{j+1}
 \ \ge\ \frac1{S_0}\log\frac{q+2}{2}.
\]
Indeed the last logarithm telescopes over $(j+2)/(j+1)$.
Sum the bounds for the changes up to $H_q$, take $q=2^r$ and
divide by $r\log 2$. Both $\log((q+2)/2)$ and $\log(qS_0+1)$
differ from $r\log 2$ by bounded amounts. Letting $r$ increase gives
\begin{equation}\label{ar:shape}
             4(xBC+yAC+zAB)\le(A+B+C)^2 .
\end{equation}

\subsection{Descent to integers and choice of a program}\label{ar:integer}

\begin{proof}[Conclusion of Lemma~\ref{ar:form}]
For the shape $(d^a,d^b,d^c)$ take
$A=ac,B=bc,C=ab$ in \eqref{ar:shape}. Dividing by $4abc$
gives
\[
                   bx+ay+cz\le E(a,b,c).
\]
Consider the tensor
\[
                 M_d=D_X(d^b)D_Y(d^a)D_Z(d^c).
\]
The index shared by $Y,Z$ is a column $j$ of length $d^b$, the
one shared by $X,Z$ is a row $i$ of length $d^a$, and the one
shared by $X,Y$ is the contraction index $k$ of length $d^c$.
Thus $M_d$ is exactly $\sum_{i,j,k}X_{ik}Y_{kj}Z_{ij}$ after
reindexing, and $\phi(M_d)=d^{bx+ay+cz}\le d^E$ for every character.
Also $1\le M_d$ by restricting to one triple.

Choose an integer $d\ge2$ with $d^{\gamma/2}>2$, and take
$s=\lfloor d^E\rfloor+1$. Then $d^E<s<d^{E+\gamma/2}$.
By Lemma~\ref{ar:comparison} we have $M_d^r\le C_0s^r$ for all
$r$ with a single positive integer $C_0$. Pairing the common
indices in each tensor product identifies $M_d^r$ with $M_{d^r}$.
Fix $r\ge1$ large enough that $C_0<d^{r\gamma/4}$, giving
one formula of length at most
$C_0s^r<(d^r)^{E+3\gamma/4}$ over $\mathcal O$.

All coefficients of this one formula are in a common stage
$D=\mathcal O_j$ with additive basis $e_1,\ldots,e_t$, $t\ge1$.
The interpolation nodes used for the comparison of character
values could lie in larger stages for larger tensor powers.
Now that $r$ and a single finite formula are fixed, the common
stage and its additive rank $t$ can be held fixed as the next
power $v$ increases.
Let $\lambda(u)$ be the $e_1$ coordinate of $u e_1$. This additive
map $D\to\mathbb Z$ has $\lambda(1)=1$ and so fixes all integers.
Raise the formula to a further tensor power $v$ by taking all
$v$-tuples of summands. All the coefficients stay in $D$, and
the length is at most $(C_0s^r)^v$. To see the identity for
this power directly, split each of the six indices into $v$
digits in its corresponding base $(d^r)^a,(d^r)^b$ or $(d^r)^c$.
Use the product of the $v$ respective coefficients on each leg.
Summing over the tuples then multiplies $v$ scalar identities, and
equality of two indices is equality of all their digits.

Apply $\lambda$ entry by entry to \eqref{ar:identity} for this
power. This uses only additivity, with no multiplicativity
assumption on $\lambda$. If $u=\sum_\mu u_\mu e_\mu$ and
$w=\sum_\nu w_\nu e_\nu$, each product of three coefficients
contributes
\[
          \lambda(uwc')=\sum_{\mu,\nu}
                       u_\mu w_\nu\,\lambda(e_\mu e_\nu c').
\]
For each fixed $\mu,\nu$ the three factors on the right depend
separately on the three leg indices. They are integer coefficients
for one new summand. This gives a factor $t^2$ in length
\emph{once for the whole power}. The desired coefficients $0,1$
are unchanged. Taking $v$ with $t^2<d^{rv\gamma/4}$ yields, for
$h=d^{rv}$,
\[
                t^2(C_0s^r)^v<h^{E+\gamma}.
\]
Permuting the three shared indices just permutes the factors
in each trilinear product, up to renaming variables on the legs,
so it preserves the length.

For clarity, the arithmetic used to specialize the exponent is
\[
 E(a,b,c)=a+b+\frac{((a+b)c-ab)^2}{4abc}.
\]
This is the difference-of-squares identity applied to
$((a+b)c+ab)^2$. For $(1,1,1)$ the extra term is $1/4$, for
$(2,2,1)$ it is zero, and for $(2,3,2)$ it is $4^2/48=1/3$.
At $(2k,2k,k+j)$ it is
$(4kj)^2/(16k^2(k+j))=j^2/(k+j)$. This proves all the claims.
\end{proof}

The integer formulas can be selected before any input is given.
If an explicit search is desired, shrink each slack to a positive
rational number and enumerate candidates by increasing bounds on
$h$, length and absolute values of all integer coefficients. At
each bound the list is finite. Check \eqref{ar:identity} by finite
integer operations, and check the strict length bound by raising
both sides to the $q$-th power for a rational exponent $p/q$.
Lemma~\ref{ar:form} guarantees termination.
The algorithm below uses only a fixed finite
list, so its size and the cost of generating it in this way depend
only on the chosen slacks and shapes. Neither comparisons of tensor
classes nor computations in $\mathcal O$ occur during matrix
multiplication.

\subsection{Executing the formulas}\label{ar:execute}

\paragraph{Block recursion.}
Map the fixed integer coefficients to $F$ by taking $1$ to $1_F$.
Equation~\eqref{ar:identity} still holds in any characteristic.
No map from $\mathcal O$ into $F$ is needed.
All these constants may be made by a fixed number of additions and
subtractions from $0,1$. To select a coefficient with a variable
index, comparisons with the finitely many fixed table indices
suffice. The resulting constant in the cost can depend on the
formula. It is independent of the input dimensions.

Fix one formula of shape $(m_0,n_0,b_0)$ and length $R$. At level
$i$ the shape is $(m_0^i,n_0^i,b_0^i)$. At $i=0$ multiply two field
elements. At $i>0$ divide each dimension into consecutive blocks
of the level $i-1$ size. Start with a zero output. In order for
$\ell=1,\ldots,R$, form the two block linear combinations with
coefficients $L_{\ell,\cdot},H_{\ell,\cdot}$, recursively multiply
them, and add to each output block the product times its coefficient
$C_{\ell,\cdot}$. More explicitly, let $X_{uk}$ and $Y_{k'v}$
now denote whole blocks, where $k,k'$ index the two copies of
the inner subdivision. By induction each recursive answer is the
product of the two advertised combinations. Distributing in output
block $(a,b)$ gives
\[
 \sum_{u,k,k',v}\left(
      \sum_{\ell=1}^R L_{\ell,uk} H_{\ell,k'v} C_{\ell,ab}
   \right) X_{uk}Y_{k'v}
     =\sum_k X_{ak}Y_{kb}
\]
by \eqref{ar:identity}. Only scalars were commuted, so the argument
applies to rectangular blocks.

In forming a combination, an input coordinate is an offset plus a
block length times a block index. To distribute a product find each
block number and offset by quotient and remainder. The child
lengths are obtained from the current positive dimensions by
exact division by the fixed block counts. Thus each entry
of a combination or of an updated output takes a bounded number of
arithmetic operations, reads, writes, tests and index operations.
This includes the loop overhead, since there are fixed numbers of
blocks and summands. With
$D_0=\max\{m_0b_0,b_0n_0,m_0n_0\}$ the time $T_i$ satisfies
\[
 T_0=O(1),\qquad T_i\le R T_{i-1}+C D_0^i,\qquad
 \frac{T_e}{Q^e}\le T_0+\frac{C}{1-R/Q}
       \quad(Q\ge D_0,\ Q>R).
\]
Indeed after division by $Q^i$ the new term is at most $C$ and
the coefficient of the preceding normalized cost is $R/Q$.
All recursions terminate by decrease of $i$.

\paragraph{Short inner dimensions.}
We first multiply $z\times w$ by $w\times z$, with $z\ge1$ and
$0\le w\le z$. Take a shape $(q,q,p)$ with $1\le p\le q$ and
$q\ge2$. Pad the outer sides to the least power $q^e\ge z$ and
the inner side to $p^e$ whenever $w\le p^e$. To obtain the sizes,
start with $(1,1,0)$ and make $z$ passes. If the first number is
below $z$, multiply the first two numbers by $q,p$ respectively
and increment the third. Otherwise keep the triple. Since $q^z\ge z$,
this gives $(q^e,p^e,e)$, with $q^e<qz$, for $O(z)$ operations.
Write the two input rectangles with zero default outside them.
Every added contraction term vanishes, so cropping the output to
$z\times z$ gives exactly the original product. All these copies
take $O((q^e)^2)$ operations, including for $w=0$.

For the square bound use $(a,b,c)=(1,1,1)$ in
Lemma~\ref{ar:form} with $0<\gamma<\eta$, so $p=q=h$.
The normalized bound with $Q=q^{9/4+\eta}$ gives time
$O_{F,\eta}(z^{9/4+\eta})$. For the thin bound use $(2,2,1)$
with $0<\gamma<2\eta$, so $q=h^2,p=h$. Now $p^e$ is an integer
with $(p^e)^2\ge z$. Thus every $w\le\lceil\sqrt z\rceil$ fits,
equivalently $(\max\{w-1,0\})^2<z$. With $Q=q^{2+\eta}$ we get
$O_{F,\eta}(z^{2+\eta})$.

For the intermediate shapes fix an integer $k\ge1$ and use
$(2k,2k,k+j)$ for $0\le j\le k$, with $0<\gamma<2k\eta$.
For each choice take $q=h^{2k},p=h^{k+j}$ using its own $h$.
Since $2j\le k+j$, the length satisfies
\[
       R<h^{4k+j^2/(k+j)+2k\eta}
       \le q^{\,2+\eta+j/(4k)} .
\]
The test $w^{2k}\le z^{k+j}$ ensures $w\le p^e$, since
$z^{k+j}\le q^{e(k+j)}=(p^e)^{2k}$. Thus the time is
$O_{F,k,\eta}(z^{2+\eta+j/(4k)})$.

\paragraph{Many output columns.}
For $t\ge z$ output columns, take $\lfloor t/z\rfloor+1\le 2t/z$
slabs of width $z$ of the right matrix. Compute each product and
read column $j<t$ at offset $j\bmod z$ in slab $\lfloor j/z\rfloor$.
In a slab starting at $j_0$, local column $l$ is read from
$j_0+l$. Values past the right boundary, including an entire
unused slab when $z$ divides $t$, may be read at their defaults
or supplied as zeros after a test. Only the requested columns are
kept. The reads and the full products even on such slabs are
charged. Copying a slab and writing its part of the result take
$O(z^2)$ operations. Hence each bound just proved is multiplied
by at most a constant times $t/z$.

In particular, for fixed $\delta>0$ take $\eta>0,k\ge1$ with
$\eta+1/(4k)\le\delta$. Start with $j=k$ and keep decreasing $j$
while the preceding test also holds, stopping at $j=0$ at latest.
The initial test holds since $w\le z$. If the final $j$ is positive,
failure at $j-1$ gives
\[
         z^{(j-1)/(4k)}<\frac{\sqrt w}{z^{1/4}} .
\]
Combining the two cases gives time
\begin{equation}\label{ar:intermediate}
 O_{F,\delta}\left(t z^{1+\delta}
                \left(1+\frac{\sqrt w}{z^{1/4}}\right)\right).
\end{equation}
The tests use only fixed integer powers of dimensions, hence a
bounded number of index operations. The real exponents are used
only for the estimates. This accounts for the intermediate rate
even between two consecutive shapes.

\subsection{Choosing the width of an output panel}\label{ar:tariff}

An exchange uses a short inner dimension. In reconstruction a
different rectangle is useful, with many output columns. For
$1\le z\le t$ and $s=9/4+\delta$, $\delta>0$, put
\begin{align}
   B(z,t)&=t+z(\lfloor\sqrt z\rfloor+1),\nonumber\\
   \mathcal M_s(z,t)&=
     \min\{z^{s-1}t,\ z^{s-1-1/12}B(z,t)\},\qquad
   \mathcal U_s(z,t)=\mathcal M_s(z,t)/z .\label{ar:matcost}
\end{align}

\begin{lemma}\label{ar:panel}
Multiplying a $z\times k$ matrix by a $k\times t$ matrix for
$0\le k\le z$, and eliminating on $z$ rows and $t$ columns with
pivots confined to any initial segment, each take
$O_{F,\delta}(\mathcal M_s(z,t))$ operations. Elimination permits
integer column priorities and allows rank deficiency.
Both $\mathcal M_s$ and $\mathcal U_s$ are nondecreasing in both
dimensions. Also $\mathcal M_s(z,t)\ge\max\{zt,z^s\}$.
\end{lemma}
\begin{proof}
We first bound two fixed methods for products. We will use the
same two methods for the updates inside elimination.

\smallskip
\linehead{Two product bounds}
Taking $\eta=\delta$ in the square algorithm with output slabs
gives $O_{F,\delta}(z^{s-1}t)$. For the second bound use
Lemma~\ref{ar:form} with $(a,b,c)=(2,3,2)$ and
$0<\gamma<2\delta$. Take $q=h^2,p=h^3$. The shape is now
$(q,p,q)$. The entry work at level $i$ is $O(h^{5i})$,
since the largest block array has $(qp)^i$ entries.
With $Q=h^{16/3+2\delta}$ we have $Q>h^5$ and $Q>R$.
For the least $e$ with $q^e\ge z$, one product with $z$ rows,
inner size $z$ and output width $W=p^e$ therefore costs
\[
    O_{F,\delta}(Q^e)=O_{F,\delta}(z^{8/3+\delta}),
    \qquad z^{3/2}\le W=(q^e)^{3/2}<h^3 z^{3/2}.
\]
This includes padding and copying the panel. For any target width
$T\ge z^{3/2}$, use $\lfloor T/W\rfloor+1\le 2T/z^{3/2}$ panels.
Reading each requested column by quotient and remainder as before
gives the bound
\[
                  O_{F,\delta}(z^{7/6+\delta} T).
\]
In the second product algorithm take $T=B(z,t)\ge z^{3/2}$.
If $k<z$, copy the left input with zero default on all columns
of index at least $k$. Then even if the extra rows of the right
input contain arbitrary data, the extra contraction indices
contribute zero. Extra output columns cannot affect a requested
column. Crop the result
to its original rectangle and give it zero default outside.
The copies take $O(z^2+zT)$, within the last bound.
Since $s-1-1/12=7/6+\delta$, this proves the second estimate.

\smallskip
\linehead{Elimination with the same pivot choices}
We prove the elimination rule of Section~\ref{ord:products}
with column priorities, including equality of the pivot lists
used for the two readouts of Section~\ref{app:elim} at either
working width. Let the eligible columns be $0,\ldots,w-1$ with $0\le w\le t$
and priorities $\omega_j$. Pad the rows with zeros to the least
power $Z$ of two at least $z$, so $Z<2z$. Copy the input with
zero default and use working width $T=t+z$ for the square
implementation or $T=B(z,t)+z$ for the wide implementation.
The extra columns are ineligible in both.

Each row $i$ returns an index $p_i\le w$ along with the transformed
row. An active row has $p_i<w$, and column $p_i$ must be the
corresponding unit vector. An inactive row has $p_i=w$ and is
zero in every eligible column. In an active row every nonzero
eligible entry must have priority at most $\omega_{p_i}$.
The entire transformation must preserve all column relations,
including those using ineligible columns. For one row, scan eligible
entries from left to right, remembering the last nonzero entry of
maximum priority. After each prefix, the new entry replaces an
earlier candidate precisely when it is nonzero and has at least
the current priority. At the end test that a candidate exists.
If so, divide the whole row by this entry and return its index.
Otherwise keep the row and return $w$. In particular the empty
search with $w=0$ makes no division and does not require an
eligible entry to be present. Equal priorities give exactly the
last-nonzero rule.

At a node of $2v$ rows, suppose one half has already been reduced
to a table $A$ with indices $p$. For the other half $Y$ use
\[
 D_{ij}=
 \begin{cases}
       Y_{i,p_j}&p_j<w,\\
       0&p_j=w,
 \end{cases}
 \qquad Y\longleftarrow Y-DA .
\]
For a vector $u$ with $Au=0$ the new half still has value $Yu$.
This proves preservation of the joint right kernel in both
directions. It also explains why each active pivot column becomes
zero in the other half, since that column of $A$ is a unit vector.

Reduce the top half first, clear its pivots in the bottom, then
reduce the bottom recursively to $A'$ with indices $p'$. Zero
columns of the bottom stay zero by the kernel property applied
to coordinate vectors. Thus the pivot lists are disjoint on
active indices. Within a list, two rows cannot use the same active
index, as the corresponding column would have to be two different
unit vectors. Finally clear the bottom pivots in the top by the
same update using $A'$. It preserves the top pivot columns because
they are zero in $A'$. Each inactive top row is unchanged since
its coefficients are zero. For an active top row $i$, a nonzero
summand of the subtraction in eligible column $j$ requires both
$A_{i,p'_l}\ne0$ and $A'_{lj}\ne0$ at some active bottom row $l$.
The two inductive priority bounds imply
$\omega_{p_i}\ge\omega_{p'_l}\ge\omega_j$. The original top
entry already satisfied the required condition. This proves all
invariants by induction.

A zero row stays zero, as it has no pivot and gives zero update
coefficients. Appended zero columns stay zero since the operations
act on each column by the same row operations. More precisely, at
a leaf both widths give the same pivot and normalized entries on
the original columns. At an internal node, equal pivot indices and
equal entries there give equal $D$, hence equal updates on these
columns, and all appended columns still vanish. Induction through
the two recursive calls proves equality of the tables with zero
default, including the inactive indices. Removing the padded rows
and columns preserves the invariants on the original rectangle.

In particular the eligible pivot columns of the input are
independent and span the eligible columns. In the result they
are distinct unit vectors and the other eligible columns vanish
on every inactive row. The relations giving these conclusions
transfer to the input by the kernel equality. In fact, if $X,Y$
denote the original and reduced arrays, then for every $j<w$
\[
              X[:,j]=\sum_{i:\,p_i<w}Y_{ij}X[:,p_i] .
\]
Indeed this identity holds first for the columns of $Y$. It
transfers even when $j$ is itself a pivot, by collecting
coefficients with the same label. The priority bound restricts
this expression to pivots with priority at least $\omega_j$.

For a square $A$ of size $z$, eliminate $[A\mid I]$ with just
the columns of $A$ eligible. Count active rows and store at
address $p_i$ the row index $i$ of each active pivot, with
default $z$. This takes $O(z)$ work. If the count is less than
$z$, a nonpivot column is a combination of pivot columns by
the displayed equation, giving a nontrivial relation. Report
singularity. If the count is $z$, the list is a permutation.
Use its inverse to read the rows in pivot order, obtaining
$[I\mid U]$. The kernel contains $(x,-Ax)$ for every $x$,
so $UAx=x$. Conversely $(-Uy,y)$ is in the transformed kernel
for every $y$, so $AUy=y$. Thus $U=A^{-1}$. Writing the identity
and gathering the right block take $O(z^2)$, even if the same
gather is performed in the singular case and its result ignored,
using the padded zero row or the zero default at address $z$.
This gives the test and inverse in $O_{F,\delta}(z^{9/4+\delta})$
using the square option.

For independent row labels, restrict the input to its $d_0$
pivot columns as in Section~\ref{ord:products}. Only their
$d_0\times z$ transpose needs a second elimination.
Omit it if $d_0=0$. Otherwise even the square option costs
$O_{F,\delta}(z d_0^{s-1})$, with
$z d_0^{s-1}\le z^s\le\mathcal M_s(z,t)$. Transposing and
saving normalized rows at the leaves use entrywise copies.

\smallskip
\linehead{Summing the work and making the decision}
In each update the coefficient matrix needs $O(v^2)$ accesses
and tests. Splitting, subtraction and joining take $O(vT)$,
also if the rows saved at the leaves are joined separately.
Here $v\le z$ and $T\ge z$. In the square case the product costs
$O_{F,\delta}(v^{5/4+\delta}T)$ by the first product bound. In
the wide case $T\ge z^{3/2}\ge v^{3/2}$, so the second product
bound with this same $T$ costs $O_{F,\delta}(v^{7/6+\delta}T)$.
Use $\beta=5/4+\delta$ or $7/6+\delta$, respectively.
At depth $a$ there are $2^a$ nodes with $Z/2^a$ rows. A leaf
scan and normalization cost $O(T)$, so the total including both
updates at internal nodes is bounded up to constants by
\[
      \sum_{a=0}^{\log_2 Z} 2^a (Z/2^a)^\beta T
        \le \frac{Z^\beta T}{1-2^{1-\beta}} .
\]
The exponent $\beta$ is greater than one in both cases. Since
$t+z\le2t$ and $B(z,t)+z\le2B(z,t)$ this gives the two claimed
elimination bounds. Constructing $Z$ by the size scan, preparing
the original rectangle and reading the final pivots are included
in the bounds. Halving the row count to one proves termination.

In either problem choose the first option when
$zt^{12}\le B(z,t)^{12}$, the second otherwise. This is equivalent
to comparing $z^{1/12}t$ with $B(z,t)$ and so selects the smaller
term in \eqref{ar:matcost}. A scan up to $z$ comparing squares
with $z$ gives $\lfloor\sqrt z\rfloor$. The fixed powers then
require a bounded number of scalar index operations, for total
decision cost $O(z+1)$.

Finally $B(z,t)$ is nondecreasing in both arguments. Dividing
each candidate cost by $z$ leaves powers of $z$ with exponents
$1/4+\delta$ and $1/6+\delta$, proving both monotonicity claims.
The first term is at least $zt$ and $z^s$ since $t\ge z$.
The second is at least $zt$ since $B(z,t)\ge t$, and at least
$z^{8/3+\delta}\ge z^s$ since $B(z,t)\ge z^{3/2}$. This covers
the decision as well.
\end{proof}

Two consequences will be useful. A constant enlargement of both
dimensions costs a constant factor, since $B(Kz,Kt)\le K^2B(z,t)$
for integer $K\ge1$ by
$\lfloor\sqrt{Kz}\rfloor+1\le K(\lfloor\sqrt z\rfloor+1)$.
For many subproblems with $1\le z_i\le z$, $z_i\le t_i\le t$,
the combined matrix cost is at most
$\mathcal U_s(z,t)\sum_i z_i$ up to the common implementation
constant. This follows by multiplying the per-row bound by $z_i$
and summing. No inverse is computed at height zero.
\clearpage
\section{Simultaneous pivot columns on nested sets}\label{full:nested}

During a change of basis the old pivot at each retained part supplies
a separate test row. The tests overlap and have different borders.
Solving every bordered system separately could repeat a large
elimination along a long chain. We first show how to read every
singular leading system from \emph{one} triangular inverse, then
arrange the borders so that these are exactly the systems needed.
Throughout this appendix $s=9/4+\delta$ with $\delta>0$.
We use the cost $\mathcal M_s$ from \eqref{ar:matcost}.

\subsection{Every leading kernel from one forward table and one inverse}\label{vr:profile}

For a $d\times d$ matrix $Q$, let $Q_k$ denote its leading principal
block of size $k$. Use zero-based row and column indices. We seek
a bit indicating singularity for every $0\le k\le d$ and, if the bit
is set, one nonzero vector in $\ker Q_k$. There is no upper bound on
the nullity.

For $d=0$ return the single nonsingular bit with an empty row.
Otherwise run the elimination of Section~\ref{app:elim} with
the priority rule of Lemma~\ref{ar:panel}, making all $d$ columns
eligible and giving column $j$ priority $-j$.
At every leaf retain also the normalized row at the
time the pivot is chosen, before clearing any later pivots from it.
For an inactive leaf retain its zero row on the eligible columns.
At internal nodes stack these saved rows without the backward update,
while still returning the usual reduced block to the caller. This
is one traversal. Denote the forward table by $R$ and the
pivot of row $i$ by $p_i$, taking $p_i=d$ for an inactive row.

At each prefix length $k$, the first $k$ rows of $Q$ and of $R$
impose identical
homogeneous equations on vectors of length $d$, in the sense of
having the same solution set. The single-row case is normalization.
A prefix in the first half has the property by induction. If the
prefix reaches into the second half, it contains the entire first
half. By induction and the kernel equality for the complete first
half, its original, saved and reduced rows all define the same
solution set. With $A$ that reduced half and $Y$ the original
second half, write $Y'$ for the updated half. For any prefix
length $u$ in the second half we have
\[
 Ax=0\quad\Longrightarrow\quad
 Y'[0:u,:]x=(Y[0:u,:]-D[0:u,:]A)x=Y[0:u,:]x ,
\]
using the update matrix $D$ of Lemma~\ref{ar:panel}. Apply
induction to this prefix of $Y'$. The saved top rows are kept
unchanged in the final backward update, as required also for
the shorter prefixes. This argument includes all deficient cases
and applies before stripping the padded zero rows. Those rows
produce no extra pivot.

Write $a(j)=i$ if $p_i=j<d$, and $a(j)=d$ if $j$ has no pivot.
There is at most one such $i$ by the disjointness of pivot lists.
Build $U$ by putting $R_{a(j),:}$ in row $j$ for a pivot and
$e_j^{\mathsf T}$ there otherwise. The pivot is the first nonzero
entry at its leaf, so $U$ is unit upper triangular. Both $U$ and
$U^{-1}$ preserve the subspace of vectors supported on $[0,k)$. In fact the
equation $Ux=y$ determines successively
$x_i=y_i-\sum_{j>i}U_{ij}x_j$ in decreasing order of $i$, giving
$x_i=0$ for $i\ge k$ when $y$ vanishes there. In the other direction
each such row uses only coordinates at least $k$. Thus $U$ is
invertible and support in this interval is equivalent for $x$ and
$Ux$. Now extend a vector of length $k$ by zeros to obtain $x$.
Of the first $k$ saved rows the inactive ones vanish. Each other
one occurs in $U$ at its pivot index $j$, possibly $j\ge k$. By
the prefix property the equations of $Q_k$ are precisely
\[
            (Ux)_j=0\quad\text{for all }j\text{ with }a(j)<k .
\]
If $a(j)<k$ for every $j<k$, this forces $Ux=0$ and hence $x=0$.
Otherwise choose the last $j<k$ with $a(j)\ge k$.
The first $k$ entries of $U^{-1}e_j$ form a nonzero solution,
since $U(U^{-1}e_j)$ is supported at the missing coordinate
and $U^{-1}e_j$ vanishes beyond the first $k$ entries.
Concretely, for each $k$ scan all indices keeping the last one passing
the test, with default zero, then test the returned index
again to set the singularity bit. A column returned at a
nonsingular prefix is ignored. This gives the correct answer
also for $k=0$. The index table is obtained
by a scan of the pivot list, the tests for all prefixes by $O(d^2)$
scalar visits. The additional stacking uses $O(vd)$ operations at a
node with $v$ rows. There are $O(d)$ rows per depth and
$O(L(d))$ depths, so this sums to $O(d^2 L(d))=O(d^s)$.
For example, $\log y\le y-1$ applied at $y=(d+2)^{1/4}$
bounds $L(d)$ by a constant times $d^{1/4}$ for $d\ge1$.
The inverse of $U$ uses a second elimination, on an attached
identity. An array of $d+1$ rows of width $d$ is then written
by a double loop, reading for each $k$ the column of $U^{-1}$
indexed by the saved choice, at cost $O((d+1)d)$ in total.
The total time is $O((d+1)^s)$. No leading block has to be
inverted separately.

\subsection{Different borders in one ordered array}\label{vr:book}

Let $A$ be an alternating matrix on $w$ axes. A mask $B_i$ and a
fixed set $P$ of selected axes specify $X_i=P\cap B_i$. For every
request $i$ let $f_i$ be a row on all $w$ axes. With the test
coordinate first write
\begin{equation}\label{vr:border}
 D_i=\begin{pmatrix}0&f_i[X_i]\\-f_i[X_i]^{\mathsf T}&A[X_i,X_i]\end{pmatrix}.
\end{equation}
For $q=(q_*,(q_j)_{j\in X_i})$ in the kernel define the row
\begin{equation}\label{vr:raised}
 R_i(q)_j=
 \begin{cases}
     q_j,& j\in X_i,\\
     q_* f_i(j)-\sum_{h\in X_i} A_{jh}q_h,& j\notin X_i .
 \end{cases}
\end{equation}
Only rows of $A$ indexed by $P$ are needed since $-A_{jh}=A_{hj}$
by expanding the alternating form at the sum of two coordinate
vectors. This identity holds also in characteristic two.
For each singular $D_i$ we want this entire row for a single
nonzero $q$. Neither $q_*\ne0$ nor $R_i(q)\ne0$ is assumed.
No consistency between choices of $q$ on different masks is required.
The pivot argument in Appendix~\ref{full:restore}
shows where this specifies a unique line.

Suppose first that $B_0\subseteq\cdots\subseteq B_{b-1}$, $b>0$.
Give a real axis the key $2i$ for the first $i$ with that axis in
$X_i$, or key $2b$ if none. Add a head $h_i$ and a foot $t_i$ with
common key $2i+1$. In the unsorted list the real axes are first,
followed by the heads at $w+i$, then the feet at $w+b+i$, giving
$t=w+2b$ items. Sort stably by key. To do so, count occurrences of each key while
writing for every item the number of previous equal items. Take
prefix sums of the counts to find the starting address of each key,
add the stored offsets and write both address maps. Offsets for a
key run from zero to its count minus one, so the addresses are a
bijection. Let $\lambda(j)$ be the position of item $j$ after
sorting, and $\lambda^{-1}(r)$ the item at position $r$. Discard
the final key $2b$ from the square part, keeping its addresses
available for output tests. The active length is $d=|X_{b-1}|+2b$.
Each pair of a head and its foot is consecutive because only
these items have its odd key.

On this ordered set put $A$ between real axes, $f_i(j)$ from head
$h_i$ to real axis $j$, and $1$ from $h_i$ to $t_i$. Fill the
opposite entries by negative transposes and put zeros at all
unspecified entries. The prefix ending at $h_i$ contains $X_i$,
that head, and the earlier completed pairs. Indeed for a real
axis $j$,
\[
       k_i=\lambda(w+i)=|X_i|+2i,\qquad
       \lambda(j)<k_i+1\ \Longleftrightarrow\ j\in X_i .
\]
Its first occurrence has key at most $2i$ precisely when it
lies in $X_i$, by nesting. This holds even for equal successive
masks. In the order with the current test first,
then its real axes, then the old heads and feet, the prefix matrix
is
\[
                 \begin{pmatrix}
                    D_i&-C^{\mathsf T}&0\\
                    C&0&I\\
                    0&-I&0
                 \end{pmatrix}.
\]
Here the first column of $C$ is zero and its remaining entries are
the old test rows on the real axes of this prefix. Its kernel is
exactly $\{(q,0,-Cq):D_iq=0\}$ by the last, second and first block
equations in that order. Thus a nonzero prefix answer restricts to
a nonzero kernel vector of the requested system. The convention also
works with no real axes. For an empty $X_i$ the one-entry test
matrix is zero.

\begin{example}[Two borders on the same mask]\label{ex:twoborders}
Take $A=0$ on two axes $u,v$, both selected in each of two
identical masks, and let $f_0=(1,0)$ and $f_1=(0,1)$.
The order is $u,v,h_0,t_0,h_1,t_1$. The first kernel on the
real axes is the line of $v$, the second the line of $u$.
If we kept $h_0$ without $t_0$, the second prefix would have
two independent unit contacts, $h_0u$ and $h_1v$, and would be
nonsingular. With $t_0$ present, the second prefix has the
nonzero kernel vector
\[
           (x_u,x_v,x_{h_0},x_{t_0},x_{h_1})=(1,0,0,-1,0).
\]
The $-1$ cancels the contribution of $u$ in the equation at
$h_0$. Thus an earlier request cannot constrain the next one,
even when no new real axis enters.
\end{example}

Run Section~\ref{vr:profile} on the square part. For $0\le k<d$
write $q^{[k]}$ for the answer at length $k+1$, stored as a row
of width $d$. Use the position of the last item as the row index,
also for rows that will not be queried. Form a $d\times d$ array
$H$ and a $d\times t$ array $C'$ with
\[
 \begin{aligned}
 H_{kr}&=\begin{cases}
       q^{[k]}_r& r\le k,\ \lambda^{-1}(r)<w,\\
       0&\text{otherwise},
       \end{cases}\\
 C'_{rj}&= A_{\lambda^{-1}(r),j}
       \qquad(\lambda^{-1}(r)<w,\ j<w).
 \end{aligned}
\]
Unspecified entries of $C'$ can be zero. Its row index is in
sorted order, but its columns retain the original axis numbers.
For real rows a row reference to $A$ suffices, since these real
axes are all in $X_{b-1}$. In the product $HC'$ we therefore have
$(HC')_{k_i j}=\sum_{h\in X_i}q_h A_{hj}$ for every real $j$ at
a singular request, where $q$ is given by the kernel restriction
above. In particular $q_*=q^{[k_i]}_{k_i}$. At each such row
position return
\[
   \begin{cases}
      q^{[k_i]}_{\lambda(j)},&\lambda(j)<k_i+1,\\
      q^{[k_i]}_{k_i} f_i(j)+(HC')_{k_i j},&\lambda(j)\ge k_i+1 .
   \end{cases}
\]
This is exactly \eqref{vr:raised}. All coordinates use the
\emph{same} kernel vector, and no division by its test coordinate
is needed. The procedure can fill rows by the same rule even when
the bit indicates nonsingularity and the row is ignored.

Locating first occurrences takes at most $wb$ tests for
membership in $X_i$, each using a bounded number of bit reads,
plus a constant amount per item. The counting sort and the arrays
of labels, item types and row references use $O(t+b+1)$ operations.
Each cell of the square part takes a constant number of tests and
reads using those arrays and the adjacency of the paired items.
Forming $H,C'$ and writing the output entries, even for all $d$
rows, use $O(d^2+dt)$ operations besides the product. As
$1\le d\le t$, Lemma~\ref{ar:panel} covers this and the cost of
the leading kernels in $\mathcal M_s(d,t)$. Thus the full chain
cost is
\begin{equation}\label{vr:chain}
              O\bigl((t+1)(b+1)+\mathcal M_s(d,t)\bigr).
\end{equation}

\subsection{The laminar case, including repeated masks}\label{vr:laminar}

\begin{lemma}\label{vr:all}
Let $c$ nonempty masks of width $w$ be given in postorder, meaning
that for $i<j$ either $B_i\subseteq B_j$ or $B_i\cap B_j=\varnothing$.
A pin in each mask is supplied or found by scanning it. Put $\ell=|P|$,
$m=\ell+2c+1$ and $t_0=w+2c+1$. All the requests
\eqref{vr:border}--\eqref{vr:raised} are served in
\[
                 O\bigl((L(w)+1)\mathcal M_s(m,t_0)\bigr)
\]
operations. A nonsingular request needs no particular answer row.
\end{lemma}
\begin{proof}
Use the size class $\lfloor\log_2|B_i|\rfloor$ of the whole mask,
before intersecting it with $P$. The top of $i$ is the last index
of the same class as $i$ containing its pin. It is at least $i$
and contains all of $B_i$, by postorder. It is the last same-class superset
and is its own top. Indeed, a later same-class mask containing
the top's possibly different pin would contain the whole top,
hence the original pin too. Two distinct tops of the same class are
disjoint, for otherwise the earlier one would admit a later
superset. All masks with one top form an inclusion chain. Indeed,
each has more than half the size of the top and is contained in it,
so two cannot be disjoint.

Scan each mask to count it, compute its class by repeated doubling,
and scan the list of indices for the last qualifying pin occurrence.
Store the classes before searching for tops, so each test uses
just a mask entry and the two classes. Enumerate the fixed points
of the top map. For each one, scan the index list to enumerate its
chain in order. Store the computed rows
under that top, together with an inverse table from the original
indices to their local positions. A final scan uses the top and
position to put the answer rows back in postorder. Array references
suffice for this rearrangement. The scalar overhead apart from
\eqref{vr:chain} is $O((c+1)(w+c+1))$, including the case $c=0$.
Write $g$ for the number of chains, $b_i$ for their lengths and
$t_i=w+2b_i$ for their widths. Then $g\le c$, $\sum_i b_i=c$,
and we have
\[
  \sum_i (t_i+1)(b_i+1)\le t_0(c+g)\le 2ct_0\le mt_0 .
\]
This covers the first terms in \eqref{vr:chain}.

Each selected axis lies in at most one top of each size class.
There are at most $L(w)+1$ such classes, since a nonempty mask
has size between $1$ and $w$. For $w=0$ there are no masks.
The largest mask in a chain is its top. Thus, writing $d_i$ for
the active lengths of the chains,
\[
   \sum_i d_i\le\ell(L(w)+1)+2c,\qquad d_i\le m,\quad t_i\le t_0 .
\]
By the per-row monotonicity in Lemma~\ref{ar:panel},
\[
 \sum_i\mathcal M_s(d_i,t_i)
   \le\mathcal U_s(m,t_0)\sum_i d_i
   \le(L(w)+1)\mathcal M_s(m,t_0).
\] Since
$\mathcal M_s(m,t_0)\ge mt_0$, the scalar scans also fit.
\end{proof}

\begin{example}[Two requests with the same mask]\label{vr:repeat}
Number eight axes from $0$ to $7$ and put $P=\{0,2,4,7\}$.
A bar shows $B_i$. Dark dots inside it mark $X_i=B_i\cap P$.
Use the least axis of each mask as its pin.
\begin{center}
\begin{tikzpicture}[x=.9cm,y=.51cm,font=\small]
  \foreach \j in {0,...,7} \node[text=ink] at (\j,1.1) {$\j$};
  \node[anchor=east,text=ink] at (-.66,1.1) {$i$};
  \node[text=ink] at (9.05,1.1) {$\lfloor\log_2|B_i|\rfloor$};
  \node[text=ink] at (11.3,1.1) {$\mathrm{top}(i)$};
  \foreach \i/\lo/\hi/\k/\topno in {0/0/1/1/2,1/0/1/1/2,2/0/2/1/2,
                                     3/3/4/1/4,4/3/5/1/4,5/0/7/3/5}{
    \node[anchor=east,text=ink] at (-.66,-\i) {$\i$};
    \foreach \j in {0,...,7}
      \fill[ink!24] (\j,-\i) circle[radius=.45pt];
    \draw[rounded corners=1.7pt,fill=sea!9,draw=sea,thin]
      ({\lo-.41},{-\i-.39}) rectangle ({\hi+.41},{-\i+.39});
    \node at (9.05,-\i) {$\k$};
    \node[text=sea] at (11.3,-\i) {$\topno$};
  }
  \foreach \j/\i in {0/0,0/1,0/2,2/2,4/3,4/4,0/5,2/5,4/5,7/5}
    \fill[ink] (\j,-\i) circle[radius=2.55pt];
\end{tikzpicture}
\end{center}
Indices $0,1,2$ form a chain with top $2$, indices $3,4$ a
chain with top $4$, and $5$ a chain by itself. Writing $h_i,t_i$
for the auxiliary head and foot of each request on the first
chain, the square part for \eqref{vr:border} has order
\[
        0,\ h_0,\ t_0,\ h_1,\ t_1,\ 2,\ h_2,\ t_2 .
\]
For the second request stop at $h_1$. The row of $t_0$ forces
the coefficient at $h_0$ to vanish, so this request can use
its own test row $f_1$. The equality $B_0=B_1$ requires no
equality between $f_0$ and $f_1$. The active lengths of the
three chains are $2+6,1+4,4+2$, summing to $19$. Of these
positions $12=2c$ are auxiliary. Axis $0$ occurs in four masks
but contributes just twice to the active lengths, once in
class one and once in class three.
\end{example}

\subsection{Prescribed and adaptive substitutions}\label{vr:changes}

There is a second set of computations on the same list. Before
the bordered tests the program forms the old test rows. Afterwards
it chooses the new pivots in order, using the choices already made.
We describe both procedures with vectors displayed as columns and
stored as rows. An elementary change is
\[
                  E(p,v)x=x+x_pv .
\]
The pivot address $p$ can be used more than once. A product of
$b$ changes will be stored as $I+\sum_{j<b}v'_j e_{p_j}^{\mathsf T}$
with one entry per occurrence. Applying this map to $b$ vectors
requires a gather of their entries at the $b$ addresses, a product
of this $b\times b$ array by the $b$ stored displacement rows, and
an addition to the input. More explicitly, if $X$ has the input
vectors as rows, gather $G_{ij}=X_{i,p_j}$ and form
$X+G V'$ with row $j$ of $V'$ equal to $(v'_j)^{\mathsf T}$.
The gather and final addition cost $O(b^2+bw)$ at width $w$.
Distributivity proves this even with repeated addresses.
The report of an interval keeps three lists in the original
order, namely the individual choices $(p_j,v_j)$, the displacements
$v'_j$ representing its product, and its answer vectors. The
first two lists have different purposes. In a merge we retain
every individual choice unchanged, even when we modify its
contribution to the product.

In the prescribed case the rule at slot $i$ takes a given $V_i$
and address $p_i$ and sets $v_i=V_i-e_{p_i}$. We need the records
$E_0\cdots E_{i-1}V_i$, with $E_j=E(p_j,v_j)$. Split at the middle
and solve each half on its own rows. For the records of the second
half apply the first half's product $U$ to each returned vector.
For the combined displacement table leave the first half unchanged
and apply $U$ to the second half's displacements, since
$UV-I=(U-I)+U(V-I)$ for the second product $V$.

In the adaptive case the record is $E_{i-1}\cdots E_0 V_i$, and
the rule uses this record and its actual incoming state to choose
$(p_i,v_i)$ and the outgoing state. Solve the first half, apply its
product $U$ to the remaining target vectors, then run the second
half with the state returned by the first. Records can now be
concatenated as they stand. For the combined displacements apply
the second product $V$ to the first half's displacements and retain
the second half's, since $VU-I=V(U-I)+(V-I)$. At a leaf evaluate
the specified rule and keep the supplied vector as its record.
More formally, at an interval starting in position $a$ let $P_a$
be the product of the first $a$ changes in the applicable order.
For prescribed changes the interval receives the original targets.
Multiplying its local records on the left by $P_a$ gives the global
records, since the right child has prefix product $P_a U$.
For adaptive changes the interval receives $P_a V_i$ for every
target in it and the actual state just before $a$. The right
child receives $UP_a V_i$ and the state obtained after all steps
of the first child. This proves the asserted interval conditions
by induction from $P_0=I$. It also proves that the adaptive rule
sees exactly its sequential record, even when different states
would lead to different choices. No commutation of the elementary
changes is used.

\paragraph{Work at a leaf.}
The following cost bound assumes a rule taking $O(w+1)$ operations
on a supplied vector and state. We spell out the adaptive rule in
the application. Use the last mask of each interval, retaining
the interval order. The prescribed targets have a one at the
old pivot and the sums of the old off-diagonal coefficients
elsewhere, with zero outside the mask. Their records, read as
rows, are the tests $f_i$ in \eqref{vr:border}. For the
adaptive targets take \eqref{vr:raised} \emph{restricted to
the mask and extended by zero}. Lemma~\ref{rs:odd} guarantees
singularity for these requests. In either pass all changes
preceding a given mask are supported in it or disjoint from it,
by postorder. Those of the second kind fix every vector
supported in the mask, while the others preserve that support
condition. Thus the records are supported in their masks,
inductively since the rule below can only choose a nonzero
coordinate and preserve this condition in its displacement.

The current prices and preference bits belong to the state. For each slot the mask, target price $\alpha$, positive
length $l$, price offsets and the two parts of the priority
independent of previous pivot choices are supplied. Denote the
current price plus the supplied offset by $p_i^{\rm fee}$.
For the current vector $z$ select an address $p$ among the positions
with $p_i^{\rm fee}=\alpha$ and $z_i\ne0$. Use maximum child extent,
then prefer a marked pivot, then use the largest rank. A remaining
tie would go to the last index. These comparisons can be made on
three separate scalars. Equivalently, for extent $d_i$,
bit $\nu_i$ and rank $0\le r_i<w$, maximize
$2wd_i+w\nu_i+r_i$. The last two terms are in $[0,2w)$,
so they cannot reverse an extent comparison. The ranks cannot
reverse a bit comparison either. Each extent is the initial
value $2$ or a mask size, so the score is $O((w+1)^2)$. The nonzero equal-price entries are on
the required side by \eqref{rs:truncate} and \eqref{rs:grades}.
In a compressed interval \eqref{rs:delay}--\eqref{rs:onewindow}
give exactly the eligible positions at the first record, using
the offset for each axis from its time of entry. More explicitly,
for records $0,\ldots,k$ of one interval take $l=L_{k+1}$
and offset $L_{j(i)}$ for an axis first present in record
$j(i)$, using the cumulative lengths of
Section~\ref{rs:compression}. For a single record the offsets
on its mask are zero.

Construct the normalized column by
\[
  u_i=
  \begin{cases}
    z_i/z_p,&0\le p_i^{\rm fee}-p_p^{\rm fee}<2l,\\
    0,&\text{otherwise}.
  \end{cases}
\]
Since $u_p=1$, the inverse of $E(p,u-e_p)$ is $E(p,e_p-u)$,
because $(u-e_p)e_p^{\mathsf T}$ squares to zero. Return the
latter change. If no entry qualifies at positive width, take
address zero and set any quotient with denominator zero to zero
after a test. This case cannot occur on
a required record by the existence proof in
Appendix~\ref{full:restore}.

On the mask write $p_p^{\rm fee}+l$ at the pivot,
$p_i^{\rm fee}-l$ elsewhere, and set only the pivot's preference
bit if the mask has more than two members. Otherwise clear the
bits there. Outside the mask retain the old prices and bits.
Count the mask once before writing the bits. These scans, including
the search, guarded quotients and the outgoing state, take
$O(w+1)$ operations. The extents and stable ranks for an
uncompressed list are prepared in the same time per slot by
\eqref{rs:late}, using a stable partition by one bit. For a
compressed list use the values at the first position of each
interval. Computing those values and the offsets from the
uncompressed data is charged separately in \eqref{rs:scancost}.
Thus we never scan a long uncompressed interval at a leaf of
this recursion.

\paragraph{Reading intermediate columns.}
In the application of \eqref{rs:formation}, the selected set $P$
is the reversal support. The initial state negates the signed
fee $\pi_i$ at each $i\in P$ and starts all bits clear. From the
old formation price at the first record of a compressed interval
subtract the sum of the \emph{original} $\pi_i$ over $P$ in
its mask to obtain $\alpha$. One may use its last mask instead,
since the intersection with $P$ is fixed within the interval.
These initializations take $O((c+1)(w+1))$ for $c$ intervals.

For each axis replay just the price updates over these $c$
positions, using the recorded individual choices. At each one,
before updating, store
\[
        \bigl(p_i^{\rm fee}-\alpha,\ [i=p]-v_i\bigr),
        \qquad v=e_p-u .
\]
Here $v$ is the displacement of this single choice. The replay
has the actual incoming price by induction, since its update
uses only this axis, its supplied data and the recorded pivot.
For a participating axis the stored values are the difference
in \eqref{rs:delay} and the normalized component $u_i$.
For record $r$ in the interval, return $1$ at the pivot.
Elsewhere return the second value if the first lies in
$[2L_r,2L_{r+1})$, and zero otherwise, where $L_r$ is the
cumulative length before this record. This gives the component
in \eqref{rs:onewindow}, since $u_i$ already includes the
truncation for the whole interval. At an absent axis the
component vanishes in any case by support in the interval mask. The replay costs
$O((c+1)(w+1))$ in total. With the interval index and endpoints
given, a query uses a bounded number of scalar reads and tests.

\paragraph{Padding and cost.}
For $c>0$ changes of width $w\ge1$, pad the list to the least
power of two $C\ge c$. Use internal width $t=2(w+c)$, or $2w$
when $c\le w$, so $C\le t$. Do all rule tests on the original
width. Read the extra coordinates of targets and displacements
as zero. This condition persists under the additions defining
$E(p,v)$, including in the stored displacement tables, so the
extra width never changes a requested entry. Append dummy
positions with zero target and unchanged state. Their inputs
to the rule are still zero by linearity. Even a nonidentity
change reported by a default rule there cannot affect any
earlier record, since all records use strictly preceding
products. Use only the first $c$ individual choices and records
and the terminal state. In particular, the product of the
padded list need not equal that of the original list.

At a node of $2b$ rows a constant number of applications on
$b$ rows cost $O(\mathcal M_s(b,t))$ by Lemma~\ref{ar:panel}.
This includes $O(b^2+bt)$ work for gathering, joining the
lists and assembling the next targets. Leaves cost $O(t)$
each, including the dummy rules. Both terms of $\mathcal M_s(b,t)$
shrink by at least $2^{7/6+\delta}$ on halving $b$, because
$B$ is nondecreasing. Therefore with both children counted, the
work is bounded by a constant times
\[
 \sum_{a=0}^{\log_2 C} 2^a \mathcal M_s(C/2^a,t)
 \le \frac{\mathcal M_s(C,t)}{1-2^{-1/6-\delta}},
\]
where $\mathcal M_s(1,t)=t$. By $C<2c$ and the constant
enlargement bound this is $O(\mathcal M_s(c+1,w+2c+1))$.
It covers the initial $O(ct)$ copy and the computation of the
padded dimensions. The empty list needs only the empty report
and the input state.

\roomforproof{36}
\subsection{Using a depth bound}\label{vr:thin}

Suppose an axis belongs to at most $D$ masks, counting repetitions.
Any chain in Lemma~\ref{vr:all} has length at most $D$, by a pin
in its smallest mask. Its active length is at most $\ell+2D$.
For chain $i$ the first option of \eqref{ar:matcost} bounds
the actual choice by $d_i^{s-1}t_i$. Thus
\[
 \begin{aligned}
 \sum_i\mathcal M_s(d_i,t_i)
   &\le(\ell+2D+1)^{s-2}t_0\sum_i d_i\\
   &\le m(L(w)+1)(\ell+2D+1)^{s-2}t_0 .
 \end{aligned}
\]
In this bound the small dimension occurs only in the \emph{per-row}
factor. Replacing the number of rows $m$ by $\ell+2D+1$ as well
would be unjustified for disjoint branches.

For this case a direct implementation of the two substitutions is
also useful. Assume $V_i$ is supported in $B_i$, and the address and
displacement of change $j$ lie in $B_j$, meaning that its address
belongs to $B_j$ and its displacement vanishes elsewhere. Enumerate
the positions of each mask once. To process $V_i$, visit previous
changes in decreasing order for a prescribed record and increasing
order for an adaptive record. In the latter case take the actual
previously selected changes. If the pivot of change $j$ is outside
$B_i$, do nothing. Otherwise add $x_{p_j}v_j$ to the current vector
$x$ only at the enumerated positions of $B_j$, reading the multiplier
before the writes. In this case $B_j\subseteq B_i$ by postorder.
Induction gives support in $B_i$ throughout, which justifies the
skipped changes. The same support proof applies to newly chosen
displacements if the rule subtracts a unit at an internal pivot
and only truncates the input. In applications the targets are
restricted to their masks before these walks.

The inputs to each change are therefore the exact sequential
inputs of Section~\ref{vr:changes}. Finish each adaptive step by
writing its displacement and updating the state, without modifying
the previously chosen displacements. If a padded choice table is
needed, fill its tail by evaluating the default steps at zero on
the terminal state. This gives the same tail as the divide
procedure. Beyond the padded length use zero defaults for
the old records and the choice table, except that at $c=1$
a single leaf may return constant arrays repeating its sole
record and choice. Use the same convention in both procedures.
The padding and the intermediate-column table take
$O((c+1)(w+1))$.

There are $O(c^2)$ tests. The number of individual positions
visited in the enumerated lists in either pass is bounded by
\[
  \sum_j |B_j|\,\bigl|\{i>j:p_j\in B_i\}\bigr|
       \le D\sum_j |B_j|\le wD^2 .
\]
The last inequality counts pairs of a mask and a contained axis
in the opposite order. This bound charges even a scan made with
a zero multiplier. Thus the two passes, individual row scans, and
all the singular tests and lifts together have cost
\begin{equation}\label{vr:low}
 O\left((c+1)(w+c+1)+wD^2+
        4m(L(w)+1)(\ell+2D+1)^{s-2}t_0\right).
\end{equation}
To see the factor four explicitly, the nonmatrix budgets
$(c+1)(w+c+1)$, $g(c+1)$ and $\sum_i(t_i+1)(b_i+1)$ for the
chain procedure are each at most $mt_0$. The displayed bound
on the matrix sum dominates $mt_0$ and is the fourth budget.
A common implementation constant covers all four. The depth is
used only to bound work on the masks actually visited.
\clearpage
\section{Proof of the unweighted search and batching theorem}\label{full:unweighted}

This section proves Lemma~\ref{ord:local}. We give the search, the
certificates produced by the search, the conversion of the certificates
into finite lists of genuine choices, and the implementation of one
sweep of these lists. In particular, the reduction to lists will have
to hold \emph{after} previous successes. A list sufficient for finding
one shortest move need not settle the stopping test.

\paragraph{Input and output.}
Fix a completed basis $(J,S)$ as in Section~\ref{ord:metric}. The
$m>0$ rows of the current dictionary are indexed by the two ends of
each selected pair and by the singletons in $S$. Its columns of
interest are the two ends of each of the $p-|J|$ unselected pairs.
Thus $2|J|+|S|=m$, and the size parameter is $n_*=m+2p$.
The real pairs are the $p$ input pairs, distinguished by their
identifiers even for equal columns. A singleton is the current copy
of a labelled unit. The search never has to offer a unit outside $S$.
Locally $P$ denotes a set of flipped pairs. For this set and
singletons $Z\subseteq S$ the test is
\begin{equation}\label{uw:minor}
 I=V(P\cap J)\sqcup Z,\qquad E=V(P\setminus J),\qquad
 |I|=|E|,\qquad \det C[I,E]\ne 0 ,
\end{equation}
where $C$ is the current dictionary and $V$ takes both ends.
Expanding the proposed basis in the unchanged identity columns
proves that this is equivalent to completion of
$(J\triangle P,S\setminus Z)$. If $|Z|=2v$, equality of side sizes
means a gain of $v$ pairs. A move has $v=1$ and length $|P|$.

We will first find a shortest move or certify that none exists in
$O(n_*mL(n_*))$ operations. Suppose the shortest length is $d=2a+1$
and let $b\ge2$ be an integer with $(a+1)^2\le m$ and $(a+1)b^2\le m$.
When $d=1$ we also allow $b=1$.
The second output is a support passing \eqref{uw:minor} with
\[
   |Z|=2v,\qquad |P|=vd,\qquad 1\le v\le b^2 ,
\]
and, if $v<b^2$, no length-$d$ continuation. The time bound before
the change of coordinates is $O_{F,\delta}(b n_*m^{1+\delta}L(n_*))$.
The endpoint argument in Section~\ref{ord:metric} then gives a path of
$v$ shortest moves and excludes every shorter continuation. These
claims suffice for all schedules in Section~\ref{ord:cost}.

\paragraph{How the proof fits together.}
The search keeps auxiliary pairs to record which parts of two
branches can be joined. A successful contact gives one exchange.
For a general sweep, we replay the search up to that same contact,
saving the earlier round boundaries and the state at success. The
mergers up to that point give a tree of odd cuts, and
Proposition~\ref{uw:slack} writes
$|P|-vd$ as a sum of nonnegative terms for \emph{each} nonzero
matching term. A shortest batch must therefore use exactly one
crossing per positive cut. The sum over the possible ends of
this one crossing is a vector. This is what permits compression
without losing cancellations in the field.

Lemma~\ref{uw:directions} finds generators for those vectors by
paths, with enough information to recover actual sets of pairs.
At the root, an increase in the number of pairs chosen inside
a cut may replace the entire old set from that cut. We encode
this change by extending a prefix of records. Lemma~\ref{uw:trial}
then makes a search for \emph{additional} records sufficient at the
current endpoint. Finally Lemma~\ref{uw:classes} explains why a
failed search can be remembered across successful pivots. This
permits one sweep through the possible centres, with a single
charge for each identification learned along the way.
\subsection{Ordered growth, mergers and the table of contacts}\label{uw:search}

\paragraph{Two orders and two forests.}
In the following search a row is on the basic side and a column
on the nonbasic side. We write $C(x,y)$ for an entry of the current
rectangular search table, putting the row first irrespective of the
order of the arguments, and put it equal to zero on the same side.
A nonzero entry is a \emph{contact}. Initially the table is the
rectangle of \eqref{uw:minor}. It is a working copy. No pair of the
basis is changed during discovery. Every real pair has both ends on
one side. An auxiliary pair created by the search has one end on each
side. Write $\bar x$ for the mate of $x$.

A discovered pair has an upper and a lower end, fixed at discovery.
Each upper end $x$ has a predecessor $\rho(x)$. The lower end and,
possibly later, the upper end receive labels. A label has a
nonnegative integer level $\ell$ and a position within its level.
Order labels lexicographically by level and position. Write $x<y$
for this strict order. Inserting a label never changes the relative
order of old labels. Another list, at each level, contains the
\emph{active} labels in that order. All labels are active except
auxiliary tips and upper ends retired at the very operation in which
they receive their label. In particular an active label never retires.
The input order on real ends lists selected pairs first, then
unselected pairs, in increasing identifier order within each part
and with the first leg before the second. Fix increasing unit order.
Auxiliary identifiers are fresh, in order of creation.

The discovered vertices are partitioned into current blocks. Each
singleton is a root block, initially active at level zero. Every
other block consists of whole pairs, has exactly one unlabelled end,
an upper end called its \emph{entrance}, and points to the block of
the entrance's predecessor. This is the current forest. Separately
we keep the inclusion history of the merged blocks, recording the
children \emph{at the time of the merge}. Forest ancestors and
history ancestors will serve different purposes.

\paragraph{The two scans.}
Round $i$ has deadline $D=2i+1$.
\begin{enumerate}
\item For each active $v$ at level $i$ scan the original ends in input
order, continuing to the end of the list. Skip a known pair. On contact with an undiscovered pair
call the touched end $g$ and the other end $u$. Create the child block
$\{g,u\}$ with entrance $g$, set $\rho(g)=v$, and give $u$ level $i+1$.
Test whether $v$ also contacts $u$ in the table at discovery. If so,
perform the immediate merger below before advancing. This first scan
is called growth.
For a nonbasic $v$ use the first $\min(m,2p)$ input ends. All
basic ends lie there, since $2|J|\le m$, and every remaining
entry is zero on this side.
A discovery together with any immediate merger counts as one
operation. Thus the intermediate state with both $C(v,g)$ and
$C(v,u)$ nonzero need not satisfy the boundary conditions below.
\item For $j=i+1,\ldots,D$ visit, in order, the active $u$ at level
$j$ and, for each $u$, all active $v$ at level $D-j$. Use the current
table and include appends to the list being scanned. For a contact
between different current blocks, return $(u,v)$ and the present
state if their roots differ. If the roots agree, perform the ordinary
merger below and continue the scan.
\end{enumerate}
Starting at $i=0$, stop before growth at $i=\lfloor m/2\rfloor$ if no
success has occurred. We will also use stops before growth at smaller
specified indices.

\paragraph{The merger.}
Walk up from the two blocks to the first common block $W$.
The two branches consist of the blocks strictly below $W$ on these
walks. A branch leaves $W$ at the predecessor of the entrance of
its first child when read downwards. For an empty branch use the
contact end in $W$ as the exit. Call the exits $c,c'$ on the $u,v$
sides, respectively. In an immediate merger the only branch is the
new pair, $W$ is the block of $v$ and $c=c'=v$.

The old entrances on the two branches form the assignment list.
If $c\ne c'$, merge both branches and $W$, inherit the entrance of
$W$ and leave the table unchanged. If $c=c'$, merge just the two
branches. Let $H$ be their union, let $g$ be the entrance of the
first child on the $u$ branch, and retire $g$. Adjoin a pair $(B,t)$
to this union. The bud $B$ on the side of $g$ is the new entrance,
with $\rho(B)=c$. The tip $t$ on the side of $c$ receives a label
immediately after $c$ at the same level. Redirect to $t$ the
predecessors equal to $c$ on the assignment list. Set $w=C(c,g)$
and put $\sigma=1$ for $c$ basic and $\sigma=-1$ otherwise. Use the
old values in the following simultaneous update for $x\in H$ on
the side of $g$ and $y\notin H$ on the side of $c$.
\begin{equation}\label{uw:insert}
\begin{aligned}
 C'(x,y)&=C(x,y)-C(c,x)C(g,y)/w,& C'(B,y)&=-\sigma C(g,y)/w,\\
 C'(t,x)&=\sigma C(c,x)/w,& C'(B,t)&=1/w .
\end{aligned}
\end{equation}
Retain all other old entries and set all other new ones to zero.
Elimination of the row and column belonging to $(B,t)$ subtracts
$C'(x,t)C'(B,y)/C'(B,t)$ and therefore restores $C$, also on every
restriction of the old row and column sets. This identity explains
the signs when the tip changes sides. The signs are interpreted
in the given field.

For either type of merger give every listed $x$, including a retiring
$g$, level $D-\ell(\rho(x))$ using the redirected predecessors.
In an immediate merger $g$ follows $u$. In the ordinary case use
decreasing predecessor order, putting $g$ first in a tie. Append
to the ends of the corresponding levels, omitting retired labels
from the active lists. A merger and the labellings belonging to it
constitute one operation.

\begin{lemma}[Order and separation]\label{uw:order}
The operations are defined. At every boundary between operations the
following assertions hold, with the current deadline $D$.
\begin{enumerate}
\item An entrance's predecessor is active and earlier than every
label of its block. For every other upper end its predecessor is
in the same block and is an active label or a tip. Every upper $x$
contacts $\rho(x)$. No label earlier than $\rho(x)$ contacts either
$x$ or $\bar x$, and $\rho(x)$ does not contact $\bar x$ except for
$x$ retired in an immediate merger.
\item No undiscovered pair contacts a label whose growth scan has
finished. A tip or a retired end contacts only vertices in the
complete block present just after its creation or retirement,
respectively. Its entries then remain fixed.
\item A labelled vertex is basic exactly at even level. Two labels
in different blocks can be in contact only at level sum at least $D$.
Of the pairs of sum $D$ already passed by the second scan none
remain in contact across blocks.
\end{enumerate}
Upon completing round $i$ without success the lower bound on the
external level sum becomes $D+2$.
\end{lemma}

\begin{proof}
Initially there are only root labels and the assertions hold.
First derive a consequence in the state before an ordinary merger.
For a block with entrance $a$, an outside label $z\le\rho(a)$
can touch the block only by $z=\rho(a)$ touching $a$. Indeed the
other pairs have predecessors in the block, all later than
$\rho(a)$, and $a$ has not retired. The predecessors of successive
entrances strictly increase down a branch, since each next one
is a label in the preceding block. Thus $z$ has no contact in a
proper descendant of the block either.

For the ordinary contact $u,v$ one has $v<u$. Every old entrance
$x$ on the two branches satisfies $\rho(x)<v$. At the block
of $u$, if below $W$, the preceding observation applies to the
external contact from $v$ with the labelled $u$. At the block of
$v$, if below $W$, use the entrance order directly. Continue upwards
on both sides. When $c=c'$ neither branch can be empty, since its
contact end would then be the predecessor at the other first child
and could touch only its unlabelled entrance. If $c\ne c'$ the
block $W$ contains two different active labels. Neither a root nor
an unmerged pair has two, so $W$ is a previously merged block and
its entrance is a bud. These facts justify all requests for an
entrance. They also show that the only possible equal predecessors
on two branches occur at the first children with a common exit.

Consider \eqref{uw:insert}. In an ordinary merger $c$ contacts in
$H$ just the two entrances of those first children, by the same
observation. In an immediate merger its two contacts are the new
real ends. In each case $w\ne0$, and these two positions alone can
be the inside ends of changed old entries. All external contacts of
$g$ disappear and both contacts from $c$ into $H$ disappear. The new
tip touches precisely the two positions and $B$. The bud touches
$c$, while $t$ does not. A complete block protecting an old tip or
retired end is wholly inside or wholly outside $H$. In the first
case the protected vertex cannot contact $c$, in the second it
cannot contact $g$. Thus neither its old entries nor the zeros
towards the new pair can change.
The only old vertices whose predecessor could change are upper
ends inside $H$ with predecessor $c$. This is exactly the subset of
the assignment list redirected by the rule, since a non-entrance
already has its predecessor within its own block.
This proves the permanence assertion
including the new retirement. It applies from the time of retirement
even when the retired object was created earlier as a bud.

In growth, every label earlier than $v$ is inactive or has finished
its growth scan. This gives the predecessor assertion for a
one-contact discovery. For a two-contact discovery use it before
the immediate update. In both kinds of insertion the old external
neighbours of $g$ are at least $c$ in the label order whenever
labelled.
For an ordinary merger this uses the old predecessor condition on
$g$, and for an immediate merger the completed growth scans.
Hence the correction cannot give the two inside positions
or $B$ an earlier neighbour. In place of $c$ the two positions now
touch $t$ immediately following $c$. The mates of the two entrances
do not touch $t$ in an ordinary merger. In an immediate merger
both ends of the real pair do touch $t$, as allowed in the lemma.
All unredirected predecessors retain their required contact. Indeed
the two inside positions were unlabelled entrances or just discovered
ends and could not themselves have been earlier predecessors. The
only old pairs on which an earlier neighbour might be introduced
from outside these two positions would have to see a newly assigned
label. Apart from $t$ these new labels have level at least $i+1$,
while the predecessor level for each old pair was fixed at discovery
and is at most $i$. The contacts of $t$ were listed above.

After insertion $c$ precedes every label of the new block. In the
inheritance case the predecessor of the old entrance of $W$ precedes
every label in $W$ and hence every label on the branches. The new
parent is $W$ in the first case and the former parent of $W$ in
the second. The remaining children still point via active exits,
so they point to the block replacing their former parent if it changed.
In the first case the two branches are replaced by one child of $W$,
and in the second the branches contract together with $W$. Both
changes preserve the forest.
There is just one unlabelled entrance, and the other old entrances
of the merger now have internal predecessors. Each discovered real
lower end has level one more than its predecessor level, a tip has
the same level as its bud's predecessor, and each upper assignment
has odd sum with the predecessor. This proves the side assertion
and the upper level bound on predecessor ages used above. In
particular a bud created in a merger has predecessor level at most
$i$, by $\rho(g)<v$ before redirection or by immediate growth.

Growth cannot undo an earlier negative visit to an undiscovered
pair. Every old entry it changes has an end in the pair just
discovered. Likewise, changes affecting undiscovered pairs in a
later merger are incident to a new label or to the new bud. Thus
when the scan from $v$ ends, its absence of undiscovered contacts
persists. The new real lower end in growth has no old labelled
neighbour before level $i$. The new upper labels have no labelled
neighbour before their predecessor level. These facts give the
required lower bound $D$ for all new external contacts, since the
new tip has only internal neighbours. No old external contact
between two previously labelled vertices can be created.

Finally, after the redirection all ordinary arrivals still satisfy
$\rho(x)<v$ because the inserted tip immediately follows $c<v$.
Hence their levels are at least $j$ and, at level $j$, they follow
$u$. No low list being read in the second scan can grow. Growth
itself never extends the active level-$i$ list. No passed test needs
repetition, since old labels stay in order, old blocks only coalesce
and the new high labels occur in the part still to be read.
The completed second scan eliminates external contacts of sum $D$.
As all contacts between labels have odd level sum, the next lower
bound is $D+2$. This closes the induction.
\end{proof}
\roomforproof{8}
\subsection{A success produces a nonsingular original minor}\label{uw:witness}

The predecessor contacts alone would give a matching term. A
cancellation argument is necessary to certify the minor. We build a
support with a \emph{unique} matching in the enlarged table, and then
project it. Throughout this argument a matching uses contact edges
only. Pairing the two ends of an input pair is never an extra edge.

\paragraph{Witnesses inside a block.}
For each active $z$ in a nonroot block of entrance $a$ we maintain,
for the proof, disjoint separators and sets
\begin{equation}\label{uw:segments}
 e_1,L_1,\ldots,e_q,L_q,\qquad
 e_1=a,\quad z_0=\rho(a),\quad z_h\in L_h,\quad z_q=z .
\end{equation}
Here $z_h$ is active or a tip. The following conditions are imposed.
\begin{enumerate}
\item Each $e_h$ is an upper end other than a real end retired in
an immediate merger. We have $\rho(e_h)=z_{h-1}<z_h$. The odd set
$L_h$ consists of $\bar e_h$ and whole pairs whose upper ends $w$
satisfy $\rho(w)>z_{h-1}$.
\item Each vertex of $L_h$ has a label at most $z_h$, with one
kind of exception allowed. An end retired in an immediate merger
may come later if all its neighbours belong to $L_h$. The graph on
$L_h\setminus\{z_h\}$ has a unique perfect matching, including the
empty matching when this set is empty.
\item The support, the union of all these positions, consists of
whole pairs and contains $\ell(z)-\ell(z_0)$ real pairs. Whenever
it meets the complete block in which an auxiliary pair was created
it contains that auxiliary pair.
\end{enumerate}
Use one definite witness per active exit. Concatenate along a
sequence of parent and child blocks by using the parent's witness
to the exit followed by the child's witness. The last terminal
in the first is the predecessor of the first separator in the
second, and the real pair counts telescope. At a root use just
the set consisting of the singleton, with itself as terminal.

\begin{lemma}[Joining suffixes]\label{uw:join}
Suppose the second scan has just reached a contact $uv$ of distinct
current blocks. In each chain ending at $u$ or $v$ take a suffix
beginning with an odd set, omitting the separator before it and
retaining every subsequent separator and set. A root singleton may
be the initial set. If the current blocks used in the two suffixes
are disjoint from one another, their union has a unique perfect
matching.
\end{lemma}
\begin{proof}
There is no contact between different odd sets on one side. A
vertex of an earlier set is at most the predecessor of the
separator before a later set, or has all its neighbours in its own
set. By Lemma~\ref{uw:order} it cannot touch the separator's mate,
since the separator is not an immediately retired end. The upper
predecessors of the other pairs in that later set are strictly
later, so those pairs cannot be touched either.

Across the two sides only $uv$ can join odd sets. Tips and retired
ends have no cross-block contacts. For the remaining vertices their
orders are at most $u,v$, respectively. Smaller level sum is
excluded by Lemma~\ref{uw:order}. Equality of the sum forces equality
of both levels. At these levels every pair in this rectangle other
than $(u,v)$ has already been passed by the nested scan, since the
high end is at most $u$ and the low end at most $v$. A passed pair
cannot be in contact across blocks.

On the two final odd sets $uv$ is now forced, and the remaining
perfect matching is unique. Add each other odd set with the separator
\emph{following} it in decreasing order of the terminal of that
set, across the two sides together. These terminals are distinct.
The new odd set cannot touch the already present odd sets, and its
vertices precede the predecessors of all previously added separators
apart from the confined exceptions. It can touch its own following
separator only at its terminal, which does touch it. Parity forces
this edge. Removing the terminal leaves the prescribed unique
matching. More explicitly, at this step a perfect matching must use an odd
number of edges out of the new odd set. There is just one possible
such edge. Once used, both its other end and all of that end's edges
to the already built graph are unavailable. This leaves the previous
inductive matching unchanged, regardless of contacts among separators.
This proves existence and uniqueness at every step, without
any disjointness hypothesis on the omitted prefixes.
\end{proof}

\begin{lemma}[Witness induction]\label{uw:induction}
The witnesses \eqref{uw:segments} exist throughout the scan.
\end{lemma}
\begin{proof}
For an unmerged discovery use $g,\{u\}$. For an immediate merger
use $B,\{t,g,u\}$. In the latter case $g$ touches only $t$ in this
set and has no outside neighbour after retirement, so the exception
and the matching condition hold.

At an ordinary merger first build the witnesses to \emph{old} active
ends. Concatenate the witnesses on the old parent route within the
new block. When a new bud is inserted prepend $B,\{t\}$, adding zero
real pairs. The redirected first entrance has predecessor $t$
instead of $c$, and all later old labels still follow $t$.
All entries internal to the union of the old blocks are unchanged.
In particular the retiring $g$ can serve as a separator. Use a whole
witness from its entrance in each old block that is used. This
preserves the condition on auxiliary pairs since every earlier
creation block lies within a single old block. This construction also
has a prefix property. At a separator that was an entrance immediately
before the merger, the part strictly before it is the very chain
chosen for its predecessor, with $B,\{t\}$ included in the redirected
case. We need this property only at such entrances.

Now let $x$ be a newly active upper end. For this argument call the
contact end on its branch $u$ and the other end $v$, interchanging
their names if necessary. The scan order and the choice of $g$ are
unchanged. Let $F,G$ be the just constructed chains in the merged
block to $u,v$. In $F$, $x$ occurs as an old entrance. Write $F_x$
for the suffix including $x$ and everything after it. Take $G$
together with $F_x$. The latter uses only whole old witnesses on one
branch strictly below $W$, hence is disjoint from $G$ even when
$F,G$ both traverse $W$. If $a$ is the new block entrance, the
support contains
\[
 \ell(v)-\ell(\rho(a))+\ell(u)-\ell(\rho(x))
        =\ell(x)-\ell(\rho(a))
\]
real pairs, since $\ell(u)+\ell(v)=D$. The condition on every
old auxiliary pair still holds by the use of whole old witnesses.
A newly inserted auxiliary pair is in $G$.

Choose in $G$ the last separator $y$ with $\rho(y)<\rho(x)$.
The first separator $a$ qualifies. In the inheritance case its
predecessor precedes every label of $W$, and in the insertion case
$\rho(a)=c<t\le\rho(x)$. Keep $G$ up to and including $y$. Combine
everything after $y$ with $F_x$ into one odd set $L$ with terminal
$x$. We check all three local requirements.

\begin{enumerate}
\item $L$ consists of $\bar y$ and whole pairs. In the old set
immediately after $y$ the required predecessor inequality holds by
induction. Every later separator on $G$ and every separator of $F_x$
has predecessor at least $\rho(x)$, so all the remaining whole pairs
have predecessor strictly later than $\rho(y)$.

\item The old sets have vertices at most $u$ or $v$ apart from
confined exceptions. Both contact ends precede $x$, by the order of
arrival in Lemma~\ref{uw:order}. Every separator $w\ne x$ brought
into $L$ has received its label. If received earlier, its assignment
deadline was at most $D$ and its predecessor is at least $\rho(x)$.
Its level is consequently at most $\ell(x)$, and in case of equality
it came first. If assigned now, the decreasing predecessor order
puts it first, including a tie since $x$ is active and $g$ is retired.
The confined exceptions keep all neighbours inside $L$.
Also $\rho(y)<\rho(x)<x$ as required.

\item Removing $x$ leaves two suffixes starting just after $x$ in
$F$ and just after $y$ in $G$. In the inheritance case they use
disjoint old blocks, since the first lies below $W$ and the second
can use only $W$ and the opposite branch. Apply Lemma~\ref{uw:join}
in the pre-merge state. The same argument applies in the insertion
case unless $y=B$. In that exception the next separator in $G$
has predecessor $t$, so maximality of $y$ implies $\rho(x)=t$.
The new active $x$ is not $g$, and hence $G$ starts with
$B,\{t\},g$. The only neighbours of $t$ are $B,g,x$, so $tg$ is
forced when $B,x$ are absent. Remove $t,g$ and apply
Lemma~\ref{uw:join} to the remaining old suffixes. In these uses of
the lemma any first entrance whose predecessor was redirected
has been omitted at the suffix boundary or removed with $t$.
The required old entries are all internal and unchanged.
\end{enumerate}
This constructs the witness to $x$. Applying the construction to
every active new arrival completes the induction.
\end{proof}

\begin{proposition}[Projection of a success]\label{uw:success}
A success in round $i$ gives a support passing \eqref{uw:minor}
with $|Z|=2$ and $|P|=2i+1$. The final readout costs $O(n_*)$.
Preparing the real endpoints costs $O(m)$ per new active label.
\end{proposition}
\begin{proof}
The two complete chains to the successful contact start at distinct
singleton roots. Apply Lemma~\ref{uw:join}. The unique matching
balances the two sides and supplies the only nonzero term in the
determinant, hence a nonsingular square minor. There are exactly
two singletons and $\ell(u)+\ell(v)$ real pairs.

Adjoin any missing auxiliary pairs in reverse creation order.
For a missing pair the original support avoids its creation block,
by Lemma~\ref{uw:induction}. Pairs just adjoined were created later
and so also avoid that block. By Lemma~\ref{uw:order} the tip can
only be matched to its bud, with nonzero entry. Thus nonsingularity
is preserved. Now eliminate \emph{all} auxiliary pairs in reverse
creation order. The restriction identity of \eqref{uw:insert}
returns the input table on the real support and the two singletons,
changing the determinant only by nonzero factors and signs. We
have used uniqueness solely before this elimination.

For each active $z$ let $R_z$ denote the root and the set of
original pair identifiers on the chain from the root to $z$.
For a new tip $t$ use the chain to $c$ with its auxiliary
pair added. On these disjoint types of identifiers, with
$\oplus$ denoting symmetric difference, we have
\begin{equation}\label{uw:recover}
 R_s=\{s\},\qquad R_u=R_v\oplus\{\{g,u\}\},\qquad
 R_t=R_c,\qquad R_x=R_u\oplus R_v\oplus R_{\rho(x)} .
\end{equation}
These are respectively the cases of a root, a discovery, an
inserted tip and an active upper arrival at an ordinary merger.
The double braces denote the singleton containing the identifier
of that real pair. In the last case suppose $x$ lies on the
$u$ branch. By the prefix property, $R_u\oplus R_{\rho(x)}$
projects precisely $F_x$. This is disjoint from the chain to $v$,
even with the part above the merger included. The construction
of the new odd set preserves the union. For an entrance whose
parent changed, $R_t=R_c$ justifies using its old predecessor.
Old active ends, including descendants outside the merger,
keep their projections because we merely concatenate their
chains or insert an auxiliary pair.

\paragraph{Keeping the actual lists.}
At an active $z$ store the root separately and a list $P_z$ of
both original ends of every real pair of the chain. Maintain
the following stronger property. In order from the root, the
successive current blocks of the chain occupy consecutive
intervals in the list. The list through the exit of any block
is exactly the list already stored at that exit. Within the
last block we only require that each endpoint occur once.
The length is $2\ell(z)$ by telescoping \eqref{uw:segments}.
A root has the empty list. A discovery appends $g,u$ to the
list at $v$, including for an immediate merger. Existing lists
retain the interval property through any merger, since the
blocks combined on such a chain are consecutive.

For an active arrival $x$ on the $u$ branch, take the root
of $v$. Read the length $l$ of the list at the \emph{old}
predecessor of $x$. Form $P_x$ by copying $P_v$ followed by
the reverse of the part of $P_u$ strictly after its first $l$
positions. For an arrival on the other branch exchange $u,v$.
The omitted prefix is exactly the old list at the predecessor,
by the interval property. The remaining suffix comprises
whole blocks on the indicated branch and is disjoint from
$P_v$, as just proved. The prefix outside the new block still
comes from the path to $v$. All new entries lie in this last
block. This proves the stronger property without a prescribed
order on the entries inside a merged block. In particular, the
suffix can be copied by its length and descending addresses.
No tip list is needed. The new length is
$2(\ell(v)+\ell(u)-\ell(\rho(x)))=2\ell(x)$.

Each append takes two writes on an array version. Each newly
formed upper list costs $O(1+2D)=O(m)$ since the two input
lengths sum to $2D$. At success mark the pair of each real end
in the two final lists in an initially false array. The second
write of a pair bit repeats the first. Flip precisely the marked
memberships of $J$ and delete the two stored roots from $S$ by
scanning the two masks. The supports are disjoint since the
roots are distinct. The two lists contain just $2(2i+1)$ ends
in all, so this final step costs $O(n_*)$.
\end{proof}
\subsection{The frozen certificate and its reduction}\label{uw:frozen}

Use either of two stops at index $a$. One is just before growth,
after $a$ unsuccessful complete rounds. The other is the exact
state at the successful contact of round $a$, including its growth
and all its earlier mergers. Write $d=2a+1$. For each labelled $x$
put $f_x=\ell(x)$. Give an unlabelled entrance $x$ the level
$d-\ell(\rho(x))$ and give both ends of an undiscovered real pair
level $a+1$. These are integer labels, independent of the field.

\paragraph{The history as a family of cuts.}
For every merger in round $i$ store the complete block it formed
with its entrance bud $B$ removed. Call the resulting set $H$, its
deadline $D_H=2i+1$, its split pair $(B_H,t_H)=(B,\bar B)$, and its
entrance level $p_H=\ell(\rho(B))$. Include an external root $R$ with
deadline $D_R=d$ containing all axes. Only the other nodes are
called cuts. Define the owner $o(x)$ to be the smallest node containing
$x$ and $D(x,y)$ the deadline of the smallest node containing both
$x$ and $y$. In particular the owner can be $R$.

\begin{lemma}[Frozen levels]\label{uw:levels}
The cuts are laminar with deadlines nondecreasing towards the root.
They contain no singleton, meet each real pair in zero or two ends
and split exactly the indicated auxiliary pair. On a cut $H$ and
on prescribed pairs the following identities and bounds hold.
\begin{equation}\label{uw:level-laws}
\begin{aligned}
 &0\le p_H=f_{t_H}\le (D_H-1)/2,\qquad
      p_H\le f_x\le D_H-p_H &&(x\in H),\\
 &f_x+f_y=D(x,y)+1 &&(\text{real pair }xy),\\
 &f_B+f_t=D(B,t) &&(\text{auxiliary pair }Bt),\\
 &f_x+f_y\ge D(x,y) &&(C(x,y)\ne0).
\end{aligned}
\end{equation}
All real ends have positive level. All discovered vertices have
basic side precisely at even level.
\end{lemma}
\begin{proof}
Every merger takes entire current blocks. On inheritance only their
common inherited bud can be absent from the new cut and it was
already absent in its former cut. Thus no old cut loses a member,
and the other assertions about intersections follow because the
complete blocks consist of whole pairs without singletons. The
proper inclusions in the history are strict. Inheritance adds a
nonempty branch, and insertion includes the old entrances and the
new tip. Each merged block contains a real pair, by induction on
the mergers.

A real pair discovered by a predecessor of level $k$ has levels
$k+1,D_H-k$ at the first cut $H$ containing it, since its entrance
can never be inherited. This applies to immediate mergers as well.
If no cut contains it, take $H=R$. The undiscovered case follows
from $2(a+1)=d+1$. For an auxiliary pair $(B,t)$, put $p=f_t$.
The predecessor level of $B$ never changes. Its owner $A$
is where inheritance stops, or $R$ if the entrance remains open,
and $f_B=D_A-p$. The cuts splitting this pair form the chain from
the node where it was created up to but excluding $A$. This also
proves the parity assertion at an open entrance.

At the formation of $H$, the predecessor of the entrance of its
complete block precedes every label there. The predecessors of
the internal upper ends therefore have levels at least $p_H$.
If the parent level is $k$ and the upper assignment occurred in
round $i'\le i$, then $p_H\le k\le i'$ and
$i'+1\le 2i'+1-k\le 2i+1-p_H$. The corresponding lower level is
$k+1$ for a real pair and $k$ for an auxiliary pair. The single
remaining tip has level $p_H$. This proves the range.

Consider a contact when its ends first belong to a common cut $H$.
Its value inside the complete block never changes later, since
\eqref{uw:insert} changes only entries from inside a union of whole
blocks to outside it. For old labels in different old blocks the
level inequality follows from Lemma~\ref{uw:order}. Two old labels
in the same old block already shared a cut, unless this was a
singleton or a real pair with only one label. Two upper assignments
have levels at least $i+1$ each. A single newly assigned upper end
has no labelled neighbour below its predecessor level. An immediate
new lower end has level $i+1$ and no old neighbour below level $i$.
A newly inserted tip has, within this cut, just the two neighbours
at level $D_H-p_H$ listed in the proof of Lemma~\ref{uw:order}.
This proves the inequality for contacts first joined below $R$.

At $R$, labels without a common cut are in distinct blocks, so their
contact bound is $d$ at either stopping time. This includes the
initial stop $a=0$. A labelled neighbour of an open entrance has
level at least the predecessor level. A labelled neighbour of an
undiscovered pair has level at least $a$ by the completed growth
scans. Two unlabelled ends both have assigned level at least $a+1$.
These are all possibilities.
\end{proof}

\paragraph{Removing zero weights and redundant pairs.}
On the inclusion tree put
\[
 q_H=\frac{D_{\mathrm{par}(H)}-D_H}{2},\qquad
 \pi_x=f_x-\frac d2+\sum_{H\ni x}q_H,\qquad
 \Delta(x,y)=\sum_{H:\,|H\cap\{x,y\}|=1}q_H \quad(x\ne y)
\]
and $\Delta(x,x)=0$, summing over cuts. Each $q_H$ is a nonnegative
integer. By telescoping,
\begin{equation}\label{uw:price}
 \pi_x=f_x-D_{o(x)}/2,\qquad
 \pi_x+\pi_y-\Delta(x,y)=f_x+f_y-D(x,y).
\end{equation}
These half-integers express counting identities. Multiplying by two
gives integer identities even in characteristic two.
Discard cuts of weight zero, attaching their children to the nearest
retained ancestor. No deadline used in \eqref{uw:price} changes.
The remaining cuts are called positive. Eliminate every auxiliary
pair not split by any positive cut, in reverse order of creation
among those pairs. Keep all other auxiliary pairs mandatory, and
denote their set of ends by $T$. Write $\widehat C$ for the reduced
table and $\widehat K$ for its alternating form with off-diagonal
blocks $\widehat C,-\widehat C^{\mathsf T}$ and zero diagonal blocks.

\begin{lemma}[Reduction]\label{uw:reduce}
Every prescribed pivot is nonzero. The block $\widehat K[T]$ is
invertible and its elimination gives the original alternating
matrix, also on arbitrary original supports. The last inequality
of \eqref{uw:level-laws} holds for the reduced table. A remaining
tip touches only its bud and earlier vertices of the block in which
it was created. It has nonzero contact with its bud.
\end{lemma}
\begin{proof}
Initially in the final search table each tip has its own nonzero
bud contact and at most two others, both earlier vertices, neither
a tip. This follows from \eqref{uw:insert} and permanence. In
eliminating $(B,t)$ the pivot is unchanged by all earlier eliminations
in the reverse list. Indeed a tip older than a pair being eliminated
touches neither of its ends. For a retained newer tip $s$ the only
possible change uses $sB$ and a contact from $t$ to an even earlier
non-tip. Thus the zero entries between tips, the zeros from a tip
to later buds and the entry to its own bud persist. When $B$ is
a neighbour of $s$ its entire creation block is contained in the
creation block of $s$, since $B$ is older and mergers take whole
blocks. The new neighbour remains inside the latter block. This
proves all these assertions by induction. In particular, for any
positive cut $H$ the only possible neighbour of $t_H$ outside $H$
is $B_H$.

For a removed pair, $\pi_B+\pi_t=0$ and $\Delta(B,t)=0$.
A new nonzero entry $xy$ after its elimination needs the contacts
$xB,ty$ or $xt,By$. In the first case the old inequalities give
\[
 \pi_x+\pi_y\ \ge\ \Delta(x,B)+\Delta(t,y)
                \ \ge\ \Delta(x,y).
\]
For the last inequality, each positive cut places $B,t$ on the
same side and a cut separating $x,y$ must separate $x,B$ or $t,y$.
The other case interchanges $B,t$. This proves the reduced level
inequality by \eqref{uw:price}.

On the full set of auxiliary ends, eliminating all the pairs
in reverse order gives nonzero pivots and restores the original
table by \eqref{uw:insert}. The subblock of the removed pairs
alone also admits the nonzero pivots just proved, since each
elimination uses only the pivot row and column and the entry being
updated. To see that this suffices, for a block matrix with invertible
$A$ subtract $CA^{-1}$ times its first block row from its second to obtain
\begin{equation}\label{uw:schur}
 \det\begin{pmatrix}A&B\\ C&D\end{pmatrix}
       =\det A\cdot\det(D-CA^{-1}B).
\end{equation}
It follows that the residual mandatory block is invertible. The
two orders give the same last matrix. For prescribed remaining
coordinates the eliminated coordinates making the auxiliary rows
zero are the unique solution of the same nonsingular equations in
either order. Rectangular pivots on a row and a column correspond
to alternating principal pivots on those two positions, as direct
multiplication by the inverse of
$\left(\begin{smallmatrix}0&w\\-w&0\end{smallmatrix}\right)$ shows.
This proves the assertions about $\widehat K[T]$ and restrictions.
\end{proof}

In the positive tree two different nodes cannot have become the same
set upon deletion of auxiliary ends. For child $H$ and parent $A$
a different bud $B_H$ remains in $A\setminus H$, also when $A=R$.
If the buds agree, the inheritance added another block containing
a real pair. For a parent other than $R$, at most one child shares
its bud. Such a child has the same tip and entrance level. Without
such a child the tip is directly owned by the parent. In every other
child-parent relation $B_H$ is directly owned by $A$ and
$f_{B_H}=D_A-p_H$. These statements follow from the splitting chain
in the proof of Lemma~\ref{uw:levels}. They remain valid when the
chain skips zero-weight nodes.

\begin{proposition}[Simultaneous lower bound and equality]\label{uw:slack}
Let $U$ be the ends of $k$ real pairs and $2v$ singletons. For every
nonzero matching term $Q$ on $T\cup U$ in the alternating matrix,
\begin{equation}\label{uw:equality}
 k-vd=\sum_{xy\in Q}\bigl(f_x+f_y-D(x,y)\bigr)
       +\sum_H q_H\bigl(|\partial_Q H|-1\bigr),
\end{equation}
where $\partial_Q H$ is the set of matching edges crossing the
positive cut $H$. All terms on the right are nonnegative. At
$k=vd$ only tight contacts $f_x+f_y=D(x,y)$ can contribute and
every positive cut is crossed exactly once. A nonsingular exchange
always has $k\ge vd$.
\end{proposition}
\begin{proof}
Sum the prices of the axes of $T\cup U$. A real pair contributes
one, a singleton $-d/2$ and a mandatory pair the sum of the cut
weights splitting it, by \eqref{uw:price}. Every cut is counted
once in the latter sum. Counting instead by $Q$ gives the first sum
on the right of \eqref{uw:equality} plus $\sum_H q_H|\partial_Q H|$.
This proves the formula. Each cut contains an odd number of selected
axes, since it splits exactly one mandatory pair and contains no
singleton. Thus $|\partial_Q H|$ is odd and positive. Apply
Lemma~\ref{uw:reduce} and expand a nonsingular exchange with the
mandatory axes adjoined. Its determinant has a nonzero term.
\end{proof}

Consequently Proposition~\ref{uw:success} supplies a shortest move.
In any exchange of gain $v$ and length $k$ the two side sizes in
\eqref{uw:minor} are both $k+v$. Indeed $|P\setminus J|-|P\cap J|=v$
and $|P\setminus J|+|P\cap J|=k$. In particular a move at the final
unsuccessful stop would have side size at least
$2\lfloor m/2\rfloor+2>m$, impossible with $m$ rows. This proves
the failure certificate, including the case of fewer than two
singletons. On a hit the internal status carries $2a+1$ and
the two paths. Status zero after the scheduled rounds means
no hit. It is decoded as length $m+1$ with unchanged masks,
even for odd $m$, when the proof used the bound $d=m$.
The inequality on the width is strict in both parities.

For the general batch we use the state at success. An undiscovered pair then has
no tight neighbour, even after reduction. In the initial frozen
table its possible tight neighbour would need level $a$. Such a neighbour would be labelled,
since every unlabelled position has assigned level at least $a+1$.
It could be neither a confined inactive label nor an active label,
since all active labels at level $a$ have finished growth. During reduction a new
tight contact would require both factors tight, by the two inequalities
in Lemma~\ref{uw:reduce}. This cannot create the first tight contact
at an undiscovered end. Thus their incident entries in the tight table are all zero.
This observation will also justify a parity filter at the root.

\paragraph{Signed sums.}
For an ordered even set use the signed sum of perfect matchings in
an alternating matrix, with the empty sum of products on zero axes
equal to one. In a term list the ends of each edge together and
multiply the oriented entries by the sign of that permutation.
Reversing one edge changes both signs, and interchanging two edges
changes neither. Reordering all axes affects the sum by a fixed sign.
With the basic axes first, a bipartite support is zero if the sizes
differ. For sizes $h,h$, moving the paired nonbasic axes next to
their basic partners gives
$(-1)^{h(h-1)/2}\det C[I,E]$, by the permutation expansion.
Thus we may use these sums, called Pfaffians, throughout. No
implication from the mere existence of a matching to nonsingularity
will be used.
\subsection{Scalar implementation of discovery and freezing}\label{uw:storage}

\begin{proposition}\label{uw:paidsearch}
The two scans, their numerical updates and decoding at a hit, or
the final unsuccessful stop, take $O(n_*m L(n_*))$ unit operations.
The reduced frozen table, its positive tree and all levels have
the same construction bound. Every entry subsequently needed in
a stated position is available in constant time.
\end{proposition}
\begin{proof}
We first count names, including names needed only for proof
certificates that will later be read. Keep a pool on each side
initially consisting of the real ends there and, on the basic side,
the singletons. On every insertion replace the retiring $g$ by
the bud on its side and omit the new tip. The pool sizes stay
$m$ and $2(p-|J|)$, respectively. In each pool count the unlabelled
positions, including undiscovered ends. Simple discovery or an
inheritance never increases either count. An insertion consumes
at least two unlabelled positions on the bud side, the two first
entrances or the two new real ends. It returns just one unlabelled
bud. Thus the numbers of basic and nonbasic buds ever created are
at most $2|J|$ and $2(p-|J|)$, respectively. In particular there
are at most $2p$ insertions and at most $3n_*+2$ names even if we
allocate $n_*+1$ reserve pairs. All active labels remain in the pool.
The total number of upper assignments is at most the number of
discovered pairs, real and auxiliary combined. This also proves
termination of the loops reading growing lists. Every merger
labels at least one previously unlabelled end.

\paragraph{Visits.}
An even-level growth row visits at most $2p$ original ends. An
odd-level row needs only the initial $\min(m,2p)$ entries of the
ordered input, since it can only touch a basic end and there are
$2|J|\le m$ of those, listed first. Each active label occurs at
most once as a growth row. The two totals are at most $m(2p)$ and
$(2p)m$. Every visit in the second scan uses two active names of
opposite parity. The level sum fixes the round, and the higher level
fixes the outer loop, so a pair is visited at most once. This gives
a further $m(2p)$ visits and the bound $3(2p)m$. Each visit makes a
constant number of entry and status checks, including the extra mate
test on discovery. Empty lists and restarting outer loops cost
$O(m^2+n_*m)$, since there are $O(m^2)$ ordered pairs of levels
and an active label can be an outer index in at most $m$ rounds.
The level lists have a length and consecutive entries. Read the
current length at the test for another entry. No unoccupied part
of the array is swept at every visit.

\paragraph{Finding blocks and the common ancestor.}
Retain the root identifier of an active label as in
Proposition~\ref{uw:success}. For current blocks use an array of
parent links, initially self-links, with a mass and an external
name at each representative. The defaults give singleton classes
of mass one. A union of different classes places the lighter
root under the heavier (the second under the first at equal
mass), adds the masses and retains the first class's external
name at the surviving root. Supply the class holding the
desired entrance first. At insertion this is initially the
new bud alone, and on inheritance it is the class of $W$.
A repeated union does nothing.
Each additional link on a path at least doubles the size of the
class of its starting vertex. Thus $L(3n_*+2)$ successive reads,
including self-links if necessary, always reach a representative.
Give each block its entrance as external name, or the singleton
itself at a root. A further array names the predecessor at that
entrance, with a self-reference at a root. Looking up a vertex's
block and then the predecessor's block takes $O(L(n_*))$.
No child left outside a union needs a new pointer.
Thus the constant number of block tests at a visit cost
$O(L(n_*))$ in all, giving $O(n_*mL(n_*))$ for the visits,
including the case in which the loop uses only empty lists.

The full label order is a proof device. An active label has a
permanent slot consisting of its level and its index in the
active list of that level. Lexicographic comparison of two
slots agrees with their order, since only inactive labels are
inserted between old labels. In particular each current entrance's
predecessor is accessible in this order, by Lemma~\ref{uw:order}.

At a contact of two different blocks with equal root, keep two
vertices, initially $u,v$. While their blocks differ, read both
entrances and both predecessors. Advance the right side if the left
is at the root or the left predecessor has strictly earlier slot.
Otherwise advance the left side. An advance records the entrance
and replaces the vertex by its predecessor. To see that this
finds $W$, observe that the predecessors strictly increase on
descent. If one block is an ancestor of the other, the deeper
one must be advanced, including when the ancestor is the root.
Otherwise either step remains below or at $W$. Thus every step
reduces the sum of the two distances to $W$ by one, and on
meeting the vertices are the two exits. Reversing the recorded
lists gives exactly the two branches in downward order. For
$k$ old entrances on the branches the cost, including their
unions and the history links, is $O((k+1)L(n_*))$.

\paragraph{Ordering the assignments.}
For an ordinary merger use the old slots of the predecessors in
decreasing order. This is still the correct order after redirection,
since the tip immediately follows the common exit. In the only
possible tie put the retiring entrance first. On the concatenated
list of $k$ entrances find each destination by counting those
strictly ahead of it. This uses two loops with $O(1)$ scalar
operations per comparison. The keys are distinct after breaking
the tie, so every position $0,\ldots,k-1$ is written exactly
once. Mark the first branch by a scan, then read the sorted
list, omitting the retired entrance when appending to the
active lists. The branch mark selects the correct argument
order when constructing the lists of \eqref{uw:recover}.
The destination level is half the number of stored real ends.
All data for these constructions are read at their old addresses.

Here the quadratic comparison count is affordable. In a nonroot
block every active exit has level \emph{strictly} greater than
the entrance predecessor's level. This holds on discovery.
At insertion or inheritance every old exit keeps the strict
inequality since the new predecessor level is at most the old
one. A newly active upper end has level at least $i+1$ whereas
the predecessor of the new entrance has level at most $i$.
The assertion follows by induction. The number of nonroot
blocks on a chain to $z$ is thus at most $\ell(z)$. Consequently
$k\le\ell(u)+\ell(v)=D\le m$ at an ordinary merger. Each of these
$k$ entrances receives a label once only. The $O(k^2)$ ordering,
the $O(km)$ list preparation and the constant work for a direct
growth or immediate assignment therefore sum to $O(n_*m)$.
The sum for the unions and walks is $O(n_*L(n_*))$. The final
mask readout was included in Proposition~\ref{uw:success}.

\paragraph{Numerical table.}
Use a zero-default row array indexed by all names, and a
zero-default column array in each row. A write replaces a
single row reference after changing one element of its column
array. Only basic-to-nonbasic entries need to be nonzero.
Initialization writes the input rectangle in $O(n_*m)$ work.
For each insertion record the tip, its bud and the two old
neighbours of the tip. Retain the entries involving retired
ends. In addition keep a list of the original basic names and
all basic buds, appending a new basic bud for subsequent
operations. This list has length at most $m+2|J|\le2m$.

At the insertion we know both positions of $H$ at which
$C(c,x)\ne0$, namely $g$ and the other first entrance or
the newly discovered lower end. Call the latter position $z$.
If the bud is basic scan all $3n_*+2$ addresses. Otherwise
scan the short basic list. In either case append the new tip
to this scan. At every visited address $y$ write the three
entries paired with $B,g,z$, oriented with the tip side in
the row role if $c$ is basic and in the column role otherwise.
Use \eqref{uw:insert} for the changed entries and the old value
for the remaining ones. Read the \emph{old} grid version for
all numerical operands, and use the \emph{new} union structure
to test block membership by the name of $B$. On old addresses
this tests membership in $H$. The tip and bud use the special
new entries of \eqref{uw:insert}. Since each destination is
computed from the same old data, repeated writes are harmless.

All changed old entries have their inner endpoint at $g,z$.
The other endpoint is neither an older tip nor an already
retired vertex, by Lemma~\ref{uw:order}. Apart from the new
tip, the same coverage holds for the new bud's neighbours
since each old such neighbour touched $g$. Thus the chosen
scan reaches every changed entry. The extra addresses of the
full scan merely copy zeros or unchanged entries when there
is no change. Each of the three writes, including its scalar
arguments and block lookups, takes $O(L(n_*))$ operations.
There are at most $2|J|$ full scans and $2(p-|J|)$ short ones,
so the total cost including these lookups is $O(n_*mL(n_*))$.

At a stop, non-tips including retired vertices occupy at most
$m+2|J|$ rows and $2(p-|J|)+2(p-|J|)$ columns. Their rectangle
and the at most three contacts of each tip could all be read in
$O(n_*m)$ operations. The algorithm can keep the array versions
directly. In the long sweep the first search returns a distance
and a move. To obtain the frozen data, repeat the search from
the same basis through round $a$, stopping at its successful
contact. Each next operation is determined by the old table,
forest and scan indices, so induction gives the same sequence
of decisions. Retain the state after each completed round as
the replay proceeds. Thus all saved states cost just one
further pass, even when $a$ is large.

\paragraph{Reconstructing the positive cuts from round boundaries.}
The history of all mergers was convenient in the proof. We explain
how to obtain the needed information from the saved search itself.
Use zero-based addresses $0,\ldots,\nu-1$ with $\nu=3n_*+2$,
including the reserve. Keep the frame after each completed round
$k<a$ and the frame at the stop. Saving the current tuple of array
versions takes constant time. For every $k<a$ form a table $b_k$.
If a position $x$ is in a merged block of entrance $B\ne x$,
write $b_k(x)=1+B$ (using the address of $B$). Otherwise write
zero. To implement this rule read the block representative. A
real entrance names an unmerged pair. A non-real representative
distinct from $x$ is necessarily the bud of a merged block, since
roots and unallocated names are singletons. The entire table
costs $O(\nu(a+1)L(n_*))$ operations. Set the initial column
$b_{-1}$ to zero.

At time $k$ the nonzero classes are exactly the inclusion-maximal
cuts formed so far. In fact a merged block with the entrance
removed gives its last cut. A later merger involving the block
keeps that entire cut and strictly enlarges it, including when
the same bud is inherited. Every previous cut inside the block
is contained in this last one. Thus a cut created at round $j$
is a class for precisely the times
\[
                 j\le k<\min(a,j'),
\]
where $j'$ is its parent's round, using $a$ for $R$.
It occurs at some saved time precisely when its weight is
positive. In particular same-round containment gives no new class
at a boundary for the smaller cut.

To enumerate births, select the last member of each current
nonzero class by writing the member indices at their class tags
in a scan. Scan again, and mark a class if any member had zero
tag at the preceding boundary or a different old tag from that
of the selected member. A class not marked this way is contained
in one old class. Old classes only grow or remain unchanged, so
it is that old class. Conversely a persisting class cannot be
marked. This works even if a tag is reused for a larger class.
List the marks at indices $k\nu+B$ in increasing order, one for
each positive cut, and store the inverse directory. This is an
array index derived from a round and a single name. Membership
uses the tag at the birth round. When consulting the inverse,
verify the index range, round and membership so that an unwritten
default cannot create an occurrence.

The first equal nonzero tag of $x,y$ gives the round of their
smallest common positive node, using $a$ if there is no such
round. In particular its deadline is $2k+1$ if that round is
$k$. Scanning the $a$ columns per real pair gives its two
levels. Test whether either end has an active slot by checking
the slot against the length and reading back its identifier.
On discovery the lower end was appended permanently. With no
such slot the two levels are $a+1$. With a slot one level is
read there and the other is its complement to $2k+2$, by
\eqref{uw:level-laws}. An auxiliary pair survives exactly when
its tags differ at some boundary. Indeed the tag of the tip
starts out zero like that of its bud. While separated they
have tags $1+B$ and zero, with $B$ the bud's address.
When the bud enters a cut they henceforth have equal tags.
Take the last boundary with the tip tagged by its bud.
Such a boundary exists at least at the birth of a positive cut
splitting this pair. At the chosen boundary the predecessor
of the bud has a slot, and its level is the tip's
level. The bud level is complementary to the tip's level with
sum $2k+1$ at the pair's first common round. The singleton
levels are zero. All these scans cost $O(\nu(a+1))$.

For each position find its smallest positive node by taking
the least birth index among its occurrences, defaulting to $R$.
For a cut use its tip, and take the least containing index
strictly after the cut itself, to find the parent, again
defaulting to $R$. In either search at a fixed $x$, examine
only the $a$ boundary tags $b_k(x)$. A nonzero tag $1+B$
suggests the single address $k\nu+B$ in the inverse directory.
Check this birth as above and take the minimum among admissible
answers. Every positive cut containing $x$ appears at its own
birth, and a tag at a later round at which the class simply
persists gives no new birth. A later birth containing the tip
of a cut must strictly contain that cut by laminarity, since
strict descendants among positive cuts are born earlier.
Group indices by these answers to obtain child lists and lists
of directly owned positions. Also place a real pair at a cut
whenever its first end is tagged by the cut at its birth.
One loop over the $ap$ round-pair addresses suffices, since at
one round a given pair can have only one nonzero tag.
This gives all local lists of real pairs without scanning the
entire input separately at every cut. Grouping by a scalar
address takes a scan, appending to the list at that address.
There are $O(n_*)$ births by the count of upper assignments.
The sum for the directory is thus $O(n_*(a+1))$.
For a numerical entry on two axes with proposed sum of levels
$2k+1$, test the first common round in constant time. Require
common membership at $k$ (automatic at $a$) and no common
membership at $k-1$. This works by persistence of common
membership. Sums of other parity or outside $[1,2a+1]$ fail.

\paragraph{Eliminating redundant pairs.}
Scan auxiliary allocations in reverse, reading the tickets
with the bud, tip and two original neighbours of the tip.
Skip pairs split at a saved boundary. For each other pair
use its pivot as in Lemma~\ref{uw:reduce}. Its tip still has
only the recorded contacts. Thus only entries involving
these two neighbours or the bud on that side need be written.
Use the same three destinations per scanned name and the
same two-array convention as at insertion, computing the
Schur correction from the version immediately before this
pivot. A pivot row or column becomes zero. Deleted addresses
can therefore remain in the lists.

For a basic bud scan all names. For a nonbasic bud scan the
short list and also one tip address for each $k<a$. To find
the extra address, read the tag of the bud being eliminated
at $k$ and look up the tip of the indicated representative.
An absent tag can give a redundant address. Include the pivot
tip as well. Indeed a still pending older tip cannot touch the
bud. Any retained tip touching it, apart from the pivot tip,
has the bud in the creation block of that retained tip, by
Lemma~\ref{uw:reduce}. The smallest positive cut splitting
the retained pair includes the bud being eliminated and has
the retained tip's own bud as representative, so that the
extra list reaches the tip. The other possible neighbours were
already on the short list. This proves coverage. Repeated or
superfluous addresses cost constant work each and never alter
a different entry. Including the scans for the split tests,
the total is $O(mn_*+n_*(m+a+1))=O(n_*m)$.
Together with the preceding estimates and $a\le m$, this gives
the proposition. Every surviving numerical entry can be read
by two scalar addresses.
\end{proof}
\subsection{What a cut must transmit}\label{uw:menu}

In the rest of the construction the frozen state is the state at
a success. Every support under consideration has the equality
size in Proposition~\ref{uw:slack}, or is a local part of such
a test. We describe an algorithm which constructs its lists once.
It will not update a separate data structure inside every enclosing
cut after each successful root test.

\paragraph{Local responses.}
Use the tree of positive cuts with external root $R$. For a node
$H$, write $E(H)$ for the real pairs contained in $H$ and $E_0(H)$
for the real pairs it owns directly. Let $A_H$ be the alternating
form obtained from $\widehat K$ by keeping the tight entries whose
smallest common node is $H$. In particular its entries within a
single child are zero. Two vectors $u,v$ of coefficients on the
original and mandatory axes in $H$ have contact $A_H[u,v]=u^{\mathsf T}A_Hv$.
All coordinates are named, and $e_x$ denotes the coordinate vector
at $x$. Order the children of each node, list their contents
recursively, then list the directly owned axes in a fixed order.
Every node occupies an interval in this order.

For $H\ne R$ and $Q\subseteq E(H)$, the list of positions
\[
   X_H(Q)=(T\cap H)\sqcup V(Q)=(x_1,\ldots,x_{2l+1})
\]
has odd size. Define the coefficient at $x_i$ by removing $x_i$
and summing the signed matching terms on the remaining positions,
multiplied by $(-1)^{i-1}$. Use only tight contacts and require
one crossing at each proper descendant cut. For this requirement
count an extra edge from $x_i$ to an external test position. Extend
the coefficients by zero off the list. Now erase the coordinates
of tips whose buds also lie in $H$. Call the resulting vector $w_H(Q)$.
Erasure takes place after computing the internal matching sum.
An erased tip cannot contact a position outside $H$, by
Lemma~\ref{uw:reduce}. The tip $t_H$ itself is retained.

A convenient equivalent description uses the list $Y$ containing
one column $w_K(Q\cap E(K))$ for each child $K$, and the coordinate
vectors of the directly owned selected or mandatory axes. For an
odd vector list $Y=(y_1,\ldots,y_{2l+1})$ put
\begin{equation}\label{uw:cofactor}
 c_H(Y)=\sum_{i=1}^{2l+1}(-1)^{i-1}
            \operatorname{Pf}\big(A_H[Y\setminus i]\big)\,y_i .
\end{equation}
Here $A_H[Y\setminus i]$ uses the pairwise values of the remaining
vectors. Write $\Pi_H$ for the tip erasure above. Appending a test
position with entries $\lambda(y_i)$ in its column evaluates
$\lambda(c_H(Y))$ for any linear form $\lambda$, by expansion along
that column.

\begin{lemma}[Contraction and grade]\label{uw:contract}
For a positive cut $H$,
$w_H(Q)=\Pi_H c_H(Y)$ in the specified order. The empty choice
gives a nonzero multiple of $e_{t_H}$. If $w_H(Q)\ne0$ it is
supported at a single grade
\begin{equation}\label{uw:stage}
         f=p_H+|Q|\le D_H-p_H .
\end{equation}
At the root, include the selected singletons and use the ordinary
even Pfaffian of $A_R$ on the contracted list. When $|P|=vd$ and
$|Z|=2v$ this value is nonzero exactly for \eqref{uw:minor}.
\end{lemma}
\begin{proof}
In a child interval exactly one position is used externally,
possibly at the test column. Moving position $i$ of an odd interval
to its end contributes $(-1)^{i-1}$. All other positions of that
child are matched internally, so moving their even block past
any other position has sign one. Sum first over internal matchings
with that exposed end and then over the end itself. Each external
entry is linear in the column so obtained. The projection at the
child is harmless even for the external test, since a tip erased
there is also erased at the parent. Doing this independently for all
children gives precisely \eqref{uw:cofactor} tested by
$\lambda\circ\Pi_H$ for every $\lambda$. Equality of the vectors
follows by testing coordinates. At $R$, Proposition~\ref{uw:slack}
says that every nonzero term has the conditions just used. Hence
the contracted value is the full matching sum. The bipartite
determinant expansion and Lemma~\ref{uw:reduce} prove the root
statement, including zero in the unbalanced case.

If $K$ is a child with a different bud from $H$ (always so at $R$),
the empty child column is, inductively, its tip up to scale.
Its only possible mate at the parent is $B_K$, with nonzero
coefficient. A test of the projected parent cannot use this tip.
The edge is therefore forced and both positions may be removed
at the cost of a nonzero common factor. We call such an empty
child dormant. A child inheriting the same bud as $H$, if present,
supplies $t_H$ itself when empty. Otherwise $t_H$ is directly owned.
With all choices empty, after the forced edges the sole remaining
position is thus $t_H$. This argument includes a leaf and establishes
the empty case by induction.

To find the grade assume the assertion proved on the children. A
zero child column would make every term zero. A nonzero child column
has only one grade by induction. Sum $2f_x-D_H$ over positions in
the contracted list, using the grade of the column at each position.
In the empty case the sum is $2p_H-D_H$, since the two positions
of a forced edge cancel. A directly owned real pair adds two,
and changing a child $K$ from empty to its chosen subset adds
$2|Q\cap E(K)|$ by induction. In a nonzero term for an exposed
coordinate of grade $f$ all other positions are matched in
complementary grades, so the sum is $2f-D_H$. This proves
\eqref{uw:stage}, the upper bound coming from Lemma~\ref{uw:levels}.
The calculation is in the integers. In particular a positive choice
cannot expose its own initial tip.
\end{proof}

\paragraph{The static lists.}
For each cut $H$ and positive $k\le D_H-2p_H$ we require a list
$\mathcal B_H(k)$ of actual $k$-element subsets of $E(H)$ whose
responses are a basis of
\begin{equation}\label{uw:span}
       \mathcal W_H(k)=\operatorname{span}_F
       \{ w_H(Q): Q\subseteq E(H),\ |Q|=k\}.
\end{equation}
A zero space has the empty list. A recorded vector may be a nonzero
multiple of its response. We will construct the list with a
representation of every vector by at most two coordinates. Each
record is accompanied by the identifiers of all its real pairs.

Here is the inductive justification for using only these child
records in the parent calculation. Test the projected output of
the parent by any linear functional. If its value is nonzero,
fix all positions except one nonempty child. By \eqref{uw:cofactor}
the resulting functional on that child is linear and nonzero at its
actual response. At least one of its listed responses of the same
size must give a nonzero value. Insert that choice before testing the
next child. The procedure preserves all child sizes. Conversely, the
new choices are genuine subsets in disjoint child blocks. Equality
of the sets of functionals vanishing on the two output families
implies equality of their spans. Indeed, if a vector were outside
one span, extend a basis of that span by this vector and then by
coordinate vectors to a basis of the whole space. The coordinate
functional for the added vector separates it from the span. This is
a proof of sufficiency, with no enumeration of linear functionals
in the algorithm.

\subsubsection{Replacing a variable-size choice by unit steps}\label{uw:chain}

The next encoding is used at every positive cut and once more
at $R$. Fix the node $H$, put $D=D_H=2h+1$ and call an available
pair of positions a \emph{record}. Selecting a record selects both
of its ends. It is important to distinguish physical records from
the real pairs eventually read back.

\begin{enumerate}
\item Every directly owned real pair has one record containing
its two coordinate vectors at their own grades. There is no choice
between copies. At a positive cut include the mandatory starting
position $e_{t_H}$ of grade $p_H$, even if a child shares this tip.
At $R$ replace the starting position by the singletons being consumed,
all of grade zero.
\item For a child $K$ let $l_K$ be the largest positive stage with
a nonempty list, or zero. For each stage $q=1,\ldots,l_K$ make
one record per listed response. If the list is empty, make a
single artificial record with zero exit. The exit of every record
at stage $q$ has grade $p_K+q$ and carries the corresponding vector.
The entrance has grade $D+1-p_K-q$. At $q=1$ it is the ordinary
coordinate $e_{B_K}$, except when $K$ inherits $B_H$. Then this
entrance is private and touches only the starting position with a
unit entry. At every $q>1$ the entrance is private and touches
\emph{all} the exits of stage $q-1$ of $K$ by unit entries.
\item Each private entrance has numerical vector zero and no
contacts other than the prescribed ones. A unit entry from the
entrance has the reverse entry $-1$. Between other positions use
the value of $A_H$ on their vectors. This includes the zero rule
within one child. For a positive cut and a requested output grade
$f=p_H+k$ also append a test position of grade $D-f$. Its column
on a position $y$ is $\lambda(\Pi_H y)$, where $\lambda$ is
supported on grade $f$. Use the negative transpose for its row.
There is no test position at $R$.
\end{enumerate}
In all cases the grades of the ends of a record sum to $D+1$.
The grades of a contact sum to $D$, including the private links.
A child record has both grades in $[p_H+1,D-p_H]$ when $H$ is a cut.
Indeed $p_H\le p_K$ and $p_K+q\le D_K-p_K\le D-2-p_K$.
The same interval bound holds for directly owned pairs by
\eqref{uw:level-laws} and their grade sum.

\begin{lemma}[Prefix test]\label{uw:prefix}
A nonzero signed matching sum on selected records, with the
mandatory positions just specified, has in each child exactly one
selected record at each stage of a prefix $1,\ldots,q_K$ and none
after it. The last selected record is genuine. Read back its subset,
forgetting all earlier records, and take the union with the directly
selected real pairs. The number of real pairs read back equals the
number of records selected. On a prefix with genuine last records
the signed sum equals, up to a nonzero factor independent of
$\lambda$, the contracted test of Lemma~\ref{uw:contract} on this
readback. Conversely all combinations of listed last records are
represented by prefixes.
\end{lemma}
\begin{proof}
Two entrances at the same child and stage have identical rows and
columns. The signed sum vanishes in this situation in any
characteristic. Their mutual entry is zero, and the terms pairing
them with two different partners cancel in pairs by exchanging the
partners. A later entrance with no selected predecessor gives a zero
row. This proves the prefix condition. Every selected later entrance
now forces its unique link to the preceding selected exit. In the
inherited case the selected first entrance also forces the link
to the starting tip. Expand on all these links. Each removes two
positions with a fixed sign, regardless of any other contacts at
the partner. An artificial last exit would be zero in the remaining
array. The positions that survive are precisely the directly chosen
pairs, ordinary first buds and last child columns, together with
the start if not consumed by inheritance, or the selected singletons
at the root. They give the contracted test after removal of the
dormant children. The nonzero factors are the signed link factors,
the reciprocal forced factors for dormant children and the chosen
scalings of the surviving columns. Each last subset has $q_K$ pairs.
Only these subsets and distinct direct pairs are used, so the counts
add. Given any choice of last records, use the first available record
at each earlier stage, including the artificial one at an empty
stage. The forced expansion is independent of those earlier choices.
\end{proof}
\subsection{Generating all stage bases in one pass per cut}\label{uw:generation}

The algorithm proceeds from the leaves towards $R$. We first derive
a description with no time bound. Then we show how to implement
it without listing all the edges of the graphs in the description.

\paragraph{The shape of a nonzero test.}
Fix a positive cut $H$, write $s=p_H$, $D=D_H=2h+1$, and seek the
output at $f=s+k$, $1\le k\le D-2s$. The start and test positions
have grades $s$ and $D-f$. If $P_i$ counts selected record ends of
grade $i$ and $N_i$ counts all selected positions of that grade
including start and test, then
\[
 P_0=0,\qquad P_{D-i}=P_{i+1},\qquad
 N_i=P_i+[i=s]+[i=D-f].
\]
Here $P_{D-i}=P_{i+1}$ for $0\le i<D$ by pairing each end
with its mate, since the grades of the two ends sum to $D+1$.
By Section~\ref{uw:chain} all record ends have grade at least
$s+1>0$, giving the initial condition.
Brackets denote indicators. A nonzero term implies $N_i=N_{D-i}$.
Consequently
$P_{i+1}-P_i=[i=s]+[i=D-f]-[i=D-s]-[i=f]$, and summation gives
\begin{equation}\label{uw:shape}
 \begin{aligned}
 P_i&=[s<i\le f]+[D-f<i\le D-s],\\
 N_i&=[s\le i\le f]+[D-f\le i\le D-s].
 \end{aligned}
\end{equation}
In particular there are exactly $k$ records. In a fixed selection
matching these counts, all contacts lie between grades $i,D-i$.
Reorder to put these blocks consecutively for $s\le i\le h$.
Their signed sums multiply up to one overall sign, since they are
even blocks with no cross entries. Each is, up to sign, a determinant
of size zero, one or two with grade $i$ indexing the rows and
grade $D-i$ the columns. Thus nonvanishing means simultaneous
nonvanishing of exactly these small determinants.

\paragraph{A forward list and a backward graph.}
For $s\le i\le h$ let $U_i$ be the physical record ends of grade
$i$, including also the start at $s$, and $X_i$ the record ends
of grade $D-i$. Omit the test position throughout. Write $M_i$ for
the contact table $U_i\times X_i$ of the expanded records. Every
$x\in X_i$ has its record mate $\bar x$ in $U_{i+1}$ for $i<h$.
At $i=h$ its mate is another point in $X_h$. Each record occurs
in just one such pair of sets or as a central pair in $X_h$.
Denote the visible vector of a position $x$ by $v_x$, its numerical
column after projection by $\Pi_H$, with $v_x=0$ at a private entrance.

Start with the single reached position $u_0=e_{t_H}$ in $U_s$.
A position $\bar x\in U_{i+1}$ is reached if some reached
$u\in U_i$ has $M_i(u,x)\ne0$. Save one such predecessor.
Write $R_i$ for the reached positions in $U_i$. Independently,
define undirected graphs $G_i$ on $X_i$ in descending order.
At $h$ take precisely the central record pairs. At $i<h$ put
an edge $xy$ if for some edge $zw$ of $G_{i+1}$
\begin{equation}\label{uw:back}
 \det M_{i+1}[(\bar x,\bar y),(z,w)]\ne0 .
\end{equation}
The order of the two ends affects the sign only. For a stored edge
keep the witnessing successor edge as well. A two-column path from
a stage $i$ consists of one edge per graph up to $h$, with each
transition satisfying \eqref{uw:back}.

\begin{lemma}[All directions and their witnesses]\label{uw:directions}
For $s<f\le h$ the vectors $v_u$, $u\in R_f$, span the required
space \eqref{uw:span}. For $h<f\le D-s$ put $i=D-f$.
The space is spanned by
\begin{equation}\label{uw:ray}
    M_i(u,x)v_y-M_i(u,y)v_x,\qquad
        u\in R_i,\quad xy\in G_i .
\end{equation}
Each nonzero listed direction is proportional to a genuine response
of a subset of $k$ real pairs. Its subset is obtained by tracing one
predecessor path and, in the second case, one two-column path.
\end{lemma}
\begin{proof}
In the low case \eqref{uw:shape} requires a single position on
each side for $i=s,\ldots,f$. Up to $f-1$ the high column matched
to the current row determines the next row by taking the other
end of its record. Thus the scalar determinants are exactly the
nonzero steps of a path from the start. At $f$ the matching uses
the test column and contributes $\lambda(v_u)$. Conversely any such
forward path followed by this test has precisely the required
positions.

In the high case the levels before $i$ are again single. At $i$
the rows are the reached $u$ and the test, and the columns are
two distinct positions $x,y$ at grade $f$. The determinant is
the evaluation of \eqref{uw:ray} up to sign. From there to the
middle each block must have two positions on each side. The
rows of the next block are the two mates of the previous columns.
At the middle, the two columns must be the two ends of one
central record. Consequently the remaining determinants are
nonzero exactly along a two-column path. This proof covers
$i=s$ with an empty forward path, and $i=h$ with no further
two-row determinant.

In the converse construction the grades partition the records
used by the successive steps. Each noncentral step selects its
one or two records uniquely via their high ends, and the central
step selects one pair. There is no duplicate use of a physical
record. If the displayed direction is nonzero, choose for the proof
a coordinate test nonzero on it. The full product is nonzero, so
Lemma~\ref{uw:prefix} forces compatible prefixes and genuine last
choices. For this same set of records and \emph{every} test, the
product is a fixed nonzero scalar times the test of the indicated
direction. Comparing with Lemma~\ref{uw:prefix} proves proportionality.
Conversely if some genuine response tests nonzero, the successive
child substitutions in Section~\ref{uw:menu} and the prefix encoding
give a nonzero expanded test. The description by paths gives
one of the indicated directions on which the same test is nonzero.
The separation argument of that section proves the span claim.
\end{proof}

\begin{lemma}[Two coordinates suffice]\label{uw:two}
Each nonzero output direction just constructed has at most two
nonzero coordinates if all child records have that property.
\end{lemma}
\begin{proof}
Every single visible vector is zero, a coordinate vector or a
child vector. This proves the low case. At high grade $f$ there
are exactly two record positions of this grade by \eqref{uw:shape}.
If both are zero or scalar coordinate vectors we are done.
Otherwise one is a child exit at stage $q=f-p_K$. For this
nonzero direction its prefix is selected, by Lemma~\ref{uw:directions}.
It therefore contains the stage
\[
             q'=D+1-f-p_K .
\]
Indeed $q'\le q$ since $f\ge h+1$, and $q'\ge3$ since
$f\le D_K-p_K\le D-2-p_K$. Its entrance is private, of grade $f$.
It is a different position even when $q'=q$. The other term of
\eqref{uw:ray} thus uses an invisible position, and the output
is a scalar multiple of the child vector.
\end{proof}

\subsubsection{Keeping only a forest and one incident edge}\label{uw:forest}

A quadratic graph at each grade would lose the time bound. We
give the sparse construction, keeping actual paths for the retained
edges. In this subsection \emph{live} refers only to a profile
on the reached rows of a particular table. It is independent of
whether the vector visible at the output is zero.

For a graph $G$ on columns $x$ with profiles $a_x$ in a common
coordinate space, let $x$ be live if $a_x\ne0$. A subgraph $T_G$
is sufficient if it preserves the components induced by the live
vertices and, at each nonlive vertex having a live neighbour in $G$,
retains at least one edge to a live neighbour. Isolated live
vertices are kept.

To thin an explicit edge list, consider both orientations of each
edge and list the arcs whose source is live. Store also the list
of outgoing arcs at each source. Scan the arc list in order. At
each unseen source, mark it and put its outgoing arcs on a stack.
Until the stack is empty pop an arc, ignore it if its destination
has been marked, and otherwise mark the destination, save the
edge with that destination as child and push the outgoing arcs of
the destination. A nonlive vertex has no outgoing arcs. Live
vertices with no incident edges remain isolated.

Each arc enters the stack at most once, since each outgoing list
is used on the first mark only. If a live component were not
explored from its first vertex, a path to an unvisited live vertex
would have an arc from a visited one still unprocessed. Thus the
saved edges between live vertices span their live components.
They form a forest since each joins a new vertex to an earlier one.
The nonlive vertices with live neighbours each get one edge at
their first mark, so they become leaves. This takes linear work
in the vertex and input edge counts. Orient the output edges from
child to parent, giving at most one outgoing edge per vertex.

\begin{lemma}[Preserving directions]\label{uw:keep}
For arbitrary vectors $v_x$, a sufficient subgraph preserves the
span of $a_x(u)v_y-a_y(u)v_x$ over all edges and row indices $u$.
\end{lemma}
\begin{proof}
For a linear form $\lambda$ put $z_x=\lambda(v_x)$. Annihilating
all directions is equivalent to
\begin{equation}\label{uw:ann}
                  a_x z_y=a_y z_x
\end{equation}
on every edge. For nonzero profiles these relations are transitive.
Indeed at an intermediate vertex $y$, if $z_y=0$ both neighbours
must have scalar zero. If $z_y\ne0$ express both profiles as multiples
of $a_y$ and substitute. Hence the relations on the retained live
edges imply all the live relations. On an edge to a nonlive vertex
they force just its scalar to vanish. Two nonlive vertices give
no equation. The annihilators thus coincide, proving the assertion
by the separation argument in Section~\ref{uw:menu}.
\end{proof}

\paragraph{Transferring the graph through a panel.}
Consider a matrix $M$ with these columns and another set of rows,
some of which are designated reached. Set $a_x=M[\text{reached},x]$.
For an edge set $G$ on the columns define its transfer to the rows
by joining $u,v$ when some $xy\in G$ has
\[
             M(u,x)M(v,y)-M(u,y)M(v,x)\ne0 .
\]
Declare the reached rows live in the resulting graph. In
\eqref{uw:back} use $M=M_{i+1}$, $G=G_{i+1}$, reached rows
$R_{i+1}$. Upon relabelling a row by its mate the transferred graph
is exactly $G_i$. The live status also agrees, because $\bar x$
is reached at $i+1$ precisely when $M_i[R_i,x]\ne0$.

\begin{lemma}[Transfer uses only a sufficient subgraph]\label{uw:transfer}
Transferring a sufficient column subgraph gives a sufficient
subgraph of the full row transfer.
\end{lemma}
\begin{proof}
First partition the reached rows into two parts $A,B$ with no
edge between the parts in the smaller transfer. For a retained
edge $xy$ write $a_x=(u_x,v_x)$ on $A,B$. All the mixed minors
vanish, so
\[
                   u_x v_y^{\mathsf T}=u_y v_x^{\mathsf T}.
\]
On two live columns this relation has just three possibilities.
Both columns are supported on $A$, both are supported on $B$, or
both have nonzero parts on both sides and are proportional. To see
the last assertion choose a nonzero component on each side of the
mixed column and use the equation first along that row and then
along that column. The same scalar relates both parts. The three
possibilities give an equivalence relation on the nonzero columns,
so the equation holds over the entire live component. With a
nonlive column a minor on reached rows is zero anyway. It follows
that the full transfer cannot connect different reached components
of the smaller transfer. For an unreached row $w$, absence of an
edge from $w$ to every reached row is precisely \eqref{uw:ann} with
$z_x=M(w,x)$. The previous proof transfers this condition as well.
\end{proof}

\paragraph{A linear number of probes for a transfer.}
Suppose the nonzero entries of $M$ have been listed by row and
by column, with the lists restricted to reached rows also available.
A probe looks up a specified entry, returning zero when it is
absent. We count all other scalar operations, index operations and
list accesses as well, and account for the implementation of a
probe in Section~\ref{uw:contacts}. For $r$ rows, $c$ columns and
$z$ nonzeros, we show that $O(r+c+z)$ operations including probes
suffice. Start from the oriented column forest and its marked
leaves. The following steps construct a \emph{list} of genuine
row edges with the sufficient subgraph property. We keep the
physical witnesses on this list and thin its projection when it
is next used as a column graph.

For a column $x$ let $S_x$ be its support on the reached rows.
For a forest edge with live child $x$ and parent $y$, choose the
first $u\in S_x$. Seek a reached row $v$ for which the minor on
$u,v$ and $x,y$ is nonzero. Try all of $S_x$ and at most the first
$|S_x|+1$ members of $S_y$. If $S_y$ has more than $|S_x|$ members,
at least one tried row lies in $S_y\setminus S_x$, giving the
required minor. Otherwise all possible rows of nonzero restriction
to $x,y$ have been tested. A failure proves that every restricted
row is proportional to row $u$ by solving at its nonzero $x$
entry. In the rank-two case store $u,v$ and in the rank-one case
store the first rows of $S_x,S_y$, allowing a repeated row.
For a nonlive child and live parent choose just the first
row of $S_y$. Thus we have at most two rows per edge spanning
the restrictions of all reached rows to its two columns. The total
cost of this step is $O(c+z)$ since each column serves as child
at most once.

Visit the forest edges in reverse list order. For each rank-two
edge record the row edge $uv$. For each of $x,y$, if its support
has not been scanned at a rank-two edge, scan it now. Join each
row of the support to $u$ if the minor on $x,y$ is nonzero,
and to $v$ otherwise. A nonzero two-vector cannot be dependent
with both members of a basis. This rule includes $u$ or $v$
itself when present and just repeats the edge $uv$ in that case.
At the end of this step $S_x\cup S_y$ is connected
for every rank-two edge. Indeed, a previously scanned support
is already connected and contains at least one of the current
$u,v$, since an invertible two-by-two matrix has neither column
zero. Every transferred edge between reached rows lies within one
such union. All edges we used are genuine and each support was
scanned for this purpose once at most, costing $O(c+z)$.

To mark unreached rows, put a reference to an edge $xy$ on a
list at $x$ if $y$ is live, and at $y$ if $x$ is live.
Query every row $w$, including reached rows. Inspect these
lists at its nonzero entries in turn. At a reference test $w$
against the one or two stored rows for the edge. Stop at the
first nonzero minor and record that row edge. For a reached $w$
this can only add an edge inside a component already connected.
Every possible witness requires a nonzero at one end
in $w$ and a nonzero at the opposite end in some reached row.
It therefore has a reference at a visited position unless the
search has already succeeded. By linearity in the other row,
testing the stored spanning list detects existence. A failed reference
at $x$ implies $M(w,y)\ne0$, since $M(w,x)\ne0$ and $y$ is
live. Thus both ends of each failed edge are in the support of
$w$. Charge the failure to its child, which can be charged at
most twice for $w$, once at each end of that edge. There is at
most one success per row. The cost here is $O(r+c+z)$. Each
output edge carries the column edge and the actual rows witnessing
it, as required in \eqref{uw:back}.

\paragraph{Repeated positions and physical witnesses.}
A stage with many exits has many copies of the same entrance.
In a table give one key to all entrances of a given child and
stage. Give separate keys to every exit, direct end and starting
position. Entries and visible vectors depend only on the keys.
In particular this grouping never requires testing equality of
two arbitrary vectors. The forward pass works directly with
keys. Store the first reached row of each reached key. For a
high key take the first directed entry of the current grade
list with this destination, a reached source and a nonzero
value. Both tables of first hits can be made by scanning
backwards and overwriting on every hit. Copy the witness to
all physical columns of that key and set their physical mates
reached at the next level, when there is a next level. Identical
columns have identical hits, whereas their mates are allowed to
have different keys. The scan of the list of nonzeros and these
copies take linear work in the list and position counts.

In the backward pass project the graph on physical columns to a
graph on keys, discarding loops and keeping a physical witness for
each saved edge. A loop of keys gives neither a nonzero direction
nor a nonzero transfer minor. For two different keys the saved
witness works for \emph{every} row test on those keys, since the
entire columns are equal among copies. Thus the ideal projected graph
gives exactly the same directions and row transfer as the physical
graph. Moreover, projecting a sufficient physical subgraph produces
a sufficient subgraph of the projection. Live status is constant on
a key, and a path replacing any live edge projects to a walk after
discarding equal consecutive keys. A required nonlive mark cannot
collapse to a loop because the two ends have different status.

For the transfer use one representative per row key and reach
status, keeping two copies of a key if necessary. This at most
doubles the table size. If all positions are scanned at a given grade, include an
eligibility bit in the row key as well. An ineligible row is
identically zero, so it cannot contribute a transfer edge. The
key with these two bits has at most four variants, of which only
two can carry entries. This also explains the doubling bound for
the list of nonzeros in this representation.
Equal rows of the same status have no
edge to each other and the same adjacencies to all other rows.
After computing a sufficient graph on the representatives, restore
the physical rows as follows. Keep the edges on representatives.
Inspect both orders of each edge and at each first end save an
incident edge to a reached second end if one exists. For each
physical row, copy the saved edge of its representative, changing
only the first end to this row. This includes harmless repetitions
at representatives. The minor is unchanged since the other end
cannot be in that same row class. If a reached representative
has no such edge, its component among reached representatives is a
singleton. Sufficiency and equality of adjacencies imply that its
copies are likewise isolated there. If an unreached representative
has no such edge, none of its copies needs a mark.
This restores all required connections and marks in linear work
in the physical row count and the retained list size. The copies
keep the same successor edge as witness. Relabel rows by their
physical mates and only then project to the next column keys.
Store both orientations of a physical witness at the corresponding
ordered pair of column keys, keeping one on a repeated write.
Choosing a traversal edge on keys then recovers its full physical
witness by two array reads.

Initialize with the projection of the actual central pairs.
By Lemma~\ref{uw:transfer} and the preceding restoration and
projection arguments, the forest at every step is sufficient for
the ideal projected graph. By Lemma~\ref{uw:keep} it preserves
the entire span at that step. A stored physical edge can be
followed to the middle by successively reading the witnessing
edge, including after a restoration. Proportionality of output
vectors alone would not suffice for this last assertion. It
uses equality of full table entries at repeated keys.
\subsubsection{Extracting independent genuine choices}\label{uw:selection}

There is one remaining danger in generating the lists. Choosing
a basis by arbitrary row operations could give linear combinations
for which we have no real support. The selection procedure below
accepts a subsequence of the actual candidates and keeps their
original witnesses.

At a low output grade emit one candidate per reached physical
position, keeping the position and its path. Copies with a
common key can give repeated candidates. At a high output grade
project the stored physical edges to keys and thin the graph
as in Section~\ref{uw:forest}. For a row key use the first
reached representative if one exists. Repetition of identical
rows changes neither the live column keys nor the restrictions'
span. At each retained edge $xy$ find the one or two reached
rows spanning all restrictions to $x,y$ by the short support
tests of that section. This is a separate use of the tests,
including at the first panel where no further transfer is needed.
Emit \eqref{uw:ray} at just those rows, keeping the
physical edge and the reached position as addresses. This suffices
because for fixed $x,y$ the map
\[
             (c,d')\longmapsto c v_y-d'v_x
\]
is linear. Thus these candidates span all directions by
Lemmas~\ref{uw:keep} and~\ref{uw:directions}. Each is obtained
from at most four input coordinates, where we may identify equal
indices and add or cancel coefficients in constant work.
By Lemma~\ref{uw:two} at most two nonzero coordinates remain.
The candidate count is linear in the number of positions and
keys. Work separately at each grade and in fixed list order.

\begin{lemma}[Basis selection for two-coordinate columns]\label{uw:ratio}
For $t$ columns with at most two nonzero entries each, a basis
of their span can be selected from the list in $O((t+1)L(t+1))$
operations, without examining the unused ambient coordinates.
\end{lemma}
\begin{proof}
Let $X_s$ be the value of an arbitrary linear form on coordinate
vector $s$. An input column $a e_i+b e_j$ is annihilated precisely
when
\begin{equation}\label{uw:dual}
                         aX_i+bX_j=0 .
\end{equation}
One term or both may be absent. Maintain the entire solution set
of the equations already processed. Use a forest on the coordinate
names seen in the list. At each root $r$ put a parameter $T_r$,
either free or constrained to zero. Each edge pointing from child
to parent carries a nonzero multiplier, so that a vertex variable
is the indicated multiple of its parent variable. The meaning of
this representation is that $X_s$ equals the product of the
multipliers on its path to the root times $T_r$. Free parameters
vary independently. Initially every vertex is a separate free
root, and coordinates outside this forest never occur.

To read \eqref{uw:dual} follow its two paths, obtaining at most
two terms in free root parameters. Omit frozen roots, combine
terms having the same root, and drop zero coefficients.
\begin{enumerate}
\item If no term remains, discard the input column.
\item For one nonzero term in $T_r$, keep the column and fix
$T_r=0$.
\item For two nonzero terms $a'T_r+b'T_s$ with distinct roots,
keep the column. If the tree of $s$ is no larger than the tree
of $r$, attach $s$ to $r$ with multiplier $-a'/b'$. Otherwise
attach $r$ to $s$ with multiplier $-b'/a'$.
\end{enumerate}
Each operation represents exactly the intersection of the old
solutions with the new equation. In the last case the indicated
substitution is equivalent to the equation and leaves the other
root parameter free. In the two cases where the column is kept,
this intersection is strict, since setting just one of the free
parameters in the nonzero equation to one and all others to zero
violates it. Thus some form annihilates all earlier kept columns
but not the new one, proving independence. In the discarded case
all forms annihilating the earlier kept columns annihilate the
new one, so it is in their span by the separation argument of
Section~\ref{uw:menu}. This proves the basis assertion.

There are at most $2t$ coordinate occurrences. Use the actual
addresses in arrays whose defaults represent a free singleton
root, unit multiplier and mass one. In particular there is no
scan up to the largest address. Store the mass at each root and
add masses on attachment. Each increase in a vertex's depth at
least doubles its tree size, and every nonsingleton tree consists
of seen addresses. A fixed walk of $L(2t)+1$ steps therefore
reaches the root. Use a self-link with multiplier one at a root.
Each step needs just a parent read, a coefficient read, a test
and at most one multiplication. Process the input list from its
last entry to its first and prepend the addresses of kept entries
to the output, so it is a subsequence in input order. The number
of walks per candidate is bounded by a constant. This proves
the bound including the empty case.
\end{proof}

Apply the lemma at every stage, moving only addresses of witnesses
when accepting a column. Two accepted nonzero directions cannot
decode to the same subset, since Lemma~\ref{uw:directions} makes
them proportional in that case. The physical paths can be saved even for
discarded directions. Only for an accepted direction do we
expand the path into identifiers of real pairs. This yields the genuine subsets required
by \eqref{uw:span} and the two-coordinate representation for
the next node. The induction begins with the leaves, which have
no child lists.
\subsection{Paying for all lists and contacts}\label{uw:contacts}

We now count the construction, including contact generation before
zero testing. Put $j=|J|$. Inside the positive cuts even grades are basic and odd grades
nonbasic. The two ends of a record have the same parity, and we
give them the corresponding side even if the record is artificial.
This convention works also for a child chain at the root. For a
direct real pair at the root use its original side, counting the
undiscovered pairs as well. Only for the latter can that side
disagree with grade parity.
In addition to direct real ends
and singletons, count the buds, but omit the tips, in the set of
non-tip axes. By Proposition~\ref{uw:paidsearch} their numbers
on the two sides are at most $m+2j\le 2m$ and $4(p-j)$, with
at most $4j$ basic axes other than singletons.

\begin{lemma}[Capacity of the lists]\label{uw:capacity}
For a cut $H$ the total number of genuine records in its output
lists is bounded, separately on each side, by the number of
non-tip axes of $H$ on that side. In the chain built from these
lists the number of artificial records on each side is at most
the number of real pairs of that side in $H$.
\end{lemma}
\begin{proof}
Every output is supported on non-tips. Of the tips in $H$ only
$t_H$ could survive projection, and its grade is strictly below
the output grade. Records at one stage form an independent family
and different stages have disjoint grade supports. This gives the
first bound by dimension.

If there is a last nonempty stage $k=l_H>0$, take a real witness
at that stage with $e$ basic real pairs. Some term in a nonzero
coordinate of its response is nonzero. All contacts in this term
join opposite sides. Each mandatory pair wholly inside $H$ also
has opposite ends. The unmatched axis has grade $p_H+k$, and the
only unpaired mandatory axis is $t_H$. Counting basic minus nonbasic
on the selected axes therefore gives
\begin{equation}\label{uw:parity}
                4e-2k+(-1)^{p_H}=(-1)^{p_H+k}.
\end{equation}
Thus $e$ is exactly the number of even grades among
$p_H+1,\ldots,p_H+k$, as can be checked separately for $k$
even and $k$ odd. There is at most one artificial record per
stage. At most $e$ of them can be basic and at most $k-e$ can
be nonbasic. The empty-chain case has both counts zero.
\end{proof}

\paragraph{Which stages to generate.}
The local calculation can stop even before $D_H-2p_H$.
For a side $\sigma$ let $n_\sigma$ be the number of real
pairs on that side in $E(H)$ and
$b_\sigma=2n_\sigma+[t_H\text{ on side }\sigma]$.
Use the cutoff
\[
       \min\{\,|E(H)|,\ D_H-2p_H,\ b_{\rm basic},\,
                              b_{\rm nonbasic}\,\}.
\]
Indeed, for a nonzero response of size $k$, remove the
contribution of whole mandatory pairs from the two side counts.
The counts still differ by one and sum to $2k+1$, by the
unmatched-axis argument in \eqref{uw:parity}. Each is at least
$k$ and at most the corresponding $b_\sigma$. Beyond the
cutoff all lists are therefore empty. These counts take one
scan of the local real list in Proposition~\ref{uw:paidsearch}.
For each child find its last nonempty list by scanning stage
numbers up to $2a+1$, retaining the last positive length.
When the address storing a list is its bud, an inherited address
may be used again. Cuts using one bud form a chain. Writing a
parent's answer only after reading the child at the same address
is sufficient, since no incomparable cut can need that child
as one of its own. This also explains why only the last answer
at an external bud is used at the root.

\paragraph{Numbers of positions and witnesses.}
At $R$ the number of records, including artificial ones, is at
most $5p$, of which at most $5j$ are basic and at most $5(p-j)$
are nonbasic. Indeed charge a genuine child record to a non-tip
axis of its child by Lemma~\ref{uw:capacity}. Charge each direct
record to one of its ends outside the children. These charges can
use distinct axes, giving bounds $4j,4(p-j)$ before artificial
records. Apply the second part of the lemma to the disjoint
children. In particular the total number of physical ends and
singletons at the root is at most $5n_*$, the basic count at most
$10j+|S|\le5m$.

Apply the same argument at each positive cut to the records in
its own construction. Each non-tip axis or real pair can be
counted at most $a+1$ times over the root and its ancestor chains.
The history has $O(n_*)$ nodes, since each merger makes at least
one upper assignment. The counts of physical positions, keys,
stage headers (including empty stages) and level headers needed
over the entire construction are $O(n_*(a+1))$. This includes
starting positions and all retained output directions.

For one accepted output at stage $k$, read the $k$ records on
its paths. Regard each direct record as its own group at stage
one with the one-entry support list of the direct pair. All
records of a given child have that child as group. Scan these
records to save for each group the largest stage number encountered
and the address of the corresponding support list. Use a list of
touched groups and clear only their temporary entries after use.
Scan the records again. For an occurrence at stage $q$ in a group,
emit the $q$-th identifier in the \emph{saved} list of that
group. Lemma~\ref{uw:prefix} says that for each used group with
largest stage $l$, the saved list has length $l$, and every
$q=1,\ldots,l$ occurs once. Thus the scan copies exactly $k$
distinct identifiers, even through empty stages. It never
expands a saved list recursively. This realizes the support also
as an initially empty set with one mark per emitted identifier.

The number of candidates before basis selection is itself
$O(n_*(a+1))$ over the construction. For the low outputs count
reached physical positions, for the high ones count two per retained edge.
A position is on just one grade, and the forest and marked
leaves have at most as many edges as vertices. A path for a
candidate, even one eventually discarded, uses at most $2a+1$
records. Thus it suffices to charge
$O(n_*(a+1)^2)=O(n_*m)$ for saving and following all path
information and recovering the chosen supports. This also covers
rescanning \emph{positions} once per grade to set up the grade
and mate flags, since each node has at most $2a+2$ grades.
For the numerical entries we instead use the lists below, with
each entry assigned to its own complementary grades. In
particular the position bound does not multiply the full area
of the numerical tables by the number of grades.

\paragraph{Generating the entries.}
We generate the lists on keys at a positive cut. The root
uses direct access to entries of its physical panels as described
in Section~\ref{uw:panels}. A group here is one child or one
direct pair. Give each group a different number $g$ and count
a direct pair as one record of stage one. Use the keys
\[
   4\bigl(g(p+2)+q\bigr),\qquad 4i+1,\qquad 2,\qquad 3 .
\]
These are for an entrance at stage $q$, the exit of physical
record $i$ numbered from zero, the start and the test position,
respectively. Every stage is at most $p$ since a genuine last
subset has at most $p$ pairs. Even the prospective next stage
$q+1$ lies below $p+2$, so these scalar addresses have no
unintended collisions. Record a representative physical address
and the group at each key by scanning the positions. All copies
of an entrance agree in the data used to evaluate contacts.

For ordinary contacts form the two side lists from keys with
nonzero numerical vectors, keeping each key once. Set aside the
start and the test. Enumerate opposite-side keys of different
groups. No omitted pair in one group can give an ordinary
nonzero entry. Both ends of a direct pair are on the same
side. Two exits of a child have entry zero by the definition
of $A_H$. The only possible nonzero entrance vector in a child
$K$ is the ordinary first bud. Its grade $D_H-p_K$ and the
grade $p_K+q$ of any genuine exit sum to $D_H+q>D_H$.
The entry is therefore zero by the tightness test.

By Lemma~\ref{uw:capacity} associate each genuine exit key on
each side of a child with a distinct non-tip axis on that
side within the child. Associate each ordinary first bud and
each direct end with its own axis, owned directly at the
current node. Thus these associations are injective and any
two axes from different groups have the current node as their
smallest common node. They are needed only for counting.

Group the right list by group number, recording the name of
each nonempty list once. For each left key read these names,
skipping its own group and enumerating every right key in each
other group. There is at most one skipped test per left key,
and every other test produces at least one candidate. Charge
each candidate to the ordered pair of its associated axes,
basic first. By injectivity and the smallest common node
property this charge occurs at most once in the entire tree.
This counts at most $2m\cdot4(p-j)$ candidates.

Add a candidate from the start to each record end. For every
exit add one to the entrance key for the next stage of its
group, even if there is no such entrance. An absent key has no
physical row or column and cannot give a step. The extra pairs
include every possible private link, also through artificial
exits. Append reversed pairs to the list and remove duplicates.
The additional work is $O(n_*(a+1))$ besides the reversal and
duplicate removal on the ordinary candidates. The test used to
prove generation is an arbitrary functional. Its position is
stored with zero entries and never evaluated during this scan.

At each actual pair of keys use the private entry rule first.
For the start and a child exit suppress the ordinary entry if
the start lies in that child. For every surviving numerical
pair all coordinate products refer to axes whose smallest
common node is $H$. Check the complementary grades, and use
at most four scalar entries of the reduced table with their
alternating signs. Group the resulting directed list by the
grade of the first key \emph{once} and filter out zeros in
forming the tables used for the searches. Thus an entry is
examined for a constant number of passes, including both orders
and the transfer and output steps, independently of the number
of grades. Each retained entry has its reverse in the opposite
grade.

Use the actual scalar keys. In a single pass over the distinct
nonzeros write the value into a two-index table with default
zero and append the column to the list at its row. For reached
rows also append the row to the list at its column and set the
column's live flag. Reading an absent value costs the same two
array reads as reading a present one. Each list starts empty,
and an insertion writes one entry, its length and the changed
reference. To remove repeated keys in either side list, in the
list of right group names and in the directed candidate list,
scan backwards. Use a fresh array of marks, with two successive
indices for an ordered pair. On the first encounter in this
scan, mark the key and prepend the item to the output. This
retains the last occurrence of each key in the original order.
The work is linear in the listed sizes. In particular a key
is never charged for all the cells in the default row it names.
The arguments of
Sections~\ref{uw:forest} and~\ref{uw:selection} use a linear number
of table probes in these sizes. The additional work for basis
selection is $O(L(n_*))$ per candidate and per stage header by
Lemma~\ref{uw:ratio}. Including the witnesses, the total preparation is thus
\begin{equation}\label{uw:preparation}
                          O(n_*mL(n_*)).
\end{equation}
No bound on the degree of a vertex, the number of copies of an
entrance, or the number of different field values was used.
\subsection{The root problem after earlier successes}\label{uw:panels}

First suppose $d=2a+1\ge5$. At the root use the physical records
of Section~\ref{uw:chain}, including all the choices in each chain,
and put in all singletons of $S$ as available positions. Let $B$
be the resulting alternating matrix with no extra test position.
Filter the records, retaining exactly those whose basic side
corresponds to even grade and whose nonbasic side corresponds
to odd grade. Since the two grades of a record have equal parity,
one test suffices. In the child chains both the side and the
parity alternate between consecutive stages, starting with the
side opposite to the tip. Thus all their records pass. A rejected
record is a direct real pair still undiscovered at the successful
contact. By the argument following Proposition~\ref{uw:slack} it
has two zero rows and columns in $B$. Such positions cannot enter
a nonsingular selection and stay zero in every Schur complement
on other positions. We can also leave the undiscovered records
which pass the filter in the arrays, with their zero rows and
columns. Below $B$ denotes the restriction to the retained records
and the singletons.
A selection consists of a set $D_0$ of whole records and a set
$Z$ of singletons. Write $I(D_0,Z)$ for its positions. For the
rest of this subsection call a selection valid if
\[
 |D_0|=vd,\qquad |Z|=2v,\qquad B[I(D_0,Z)]\ \text{is invertible}
\]
for some $v\ge0$. The empty selection is valid. A trial adds
$d$ previously unselected records and two previously unselected
singletons and asks whether the combined selection is valid.

\begin{lemma}[The trial test is complete at every valid selection]\label{uw:trial}
Reading back a valid selection gives a support $P$ with $|P|=vd$
satisfying \eqref{uw:minor}. From the endpoint
$(J\triangle P,S\setminus Z)$ there is no move of length less than
$d$. If a move of length $d$ exists there, then a successful trial
exists. In particular a successful trial exists at the empty
selection.
\end{lemma}
\begin{proof}
The physical matrix is bipartite by grade parity. An alternating
matrix with off-diagonal blocks $A,-A^{\mathsf T}$ is invertible
exactly when $A$ is square and invertible, as is seen by solving
the two systems separately. Thus its principal submatrix here is
invertible exactly when its signed matching sum is nonzero.
Apply Lemmas~\ref{uw:prefix} and~\ref{uw:contract}. This proves
the first assertion, and in particular the gain is $v$.

Suppose a further move flips a support $Q$ of size at most $d$
and removes a set $Z'$ of two remaining singletons. Relative to
the original completion the proposed endpoint has gain $v+1$ and
support $P\triangle Q$. By Proposition~\ref{uw:slack},
\[
    (v+1)d\le |P\triangle Q|
           =vd+|Q|-2|P\cap Q|\le (v+1)d .
\]
Thus $|Q|=d$, $P\cap Q=\varnothing$, and the combined support
satisfies the equality test. Both the old and proposed supports
may be contracted in the original frozen tree. Keep the old
records of $D_0$. All direct pairs of $Q$ are new. In a child $K$
whose support grows from $q$ pairs to $q'>q$, replace its combined
response by some listed response at $q'$ keeping the contracted
value nonzero. This is possible by the one-child linearity
argument of Section~\ref{uw:menu}. Perform these replacements
one child at a time, leaving unchanged children fixed. The latter
already have genuine listed responses up to nonzero factors,
or are dormant. Add arbitrary intervening records at stages
$q+1,\ldots,q'-1$, and the chosen record at $q'$. The old last
exit is now internal to the chain. By Lemma~\ref{uw:prefix} the
combined selection, including $Z'$, is valid. Exactly $d$ records
were added, since replacement preserved each new child size.
This proves the implications. Existence at the start follows from
the discovered shortest move.
\end{proof}

The new readback in this proof need not contain the old readback.
What is never lost is a physical record. Whenever we stop, the
endpoint converse in Section~\ref{ord:metric} recovers existence
of the required path to that endpoint. We do not demand that all
intermediate readbacks lie on one such path.

\paragraph{Folding complementary grades into adjacent tables.}
On the remaining positions keep the Schur complement of the selected
principal block. We may retain zero rows and columns at eliminated
positions to keep all index sets fixed. By \eqref{uw:schur} a trial
succeeds exactly when the principal submatrix of the current
complement on the proposed positions is invertible. Eliminations
only couple complementary grades. To see this, order the positions
of grade $i$ as one side and those of grade $d-i$ as the other,
$0\le i\le a$. The matrix is a direct sum over these pairs of
grades. Within each summand the two off-diagonal blocks are
negative transposes. A nonsingular principal restriction has
equal counts on the two sides of every summand. Eliminating such
a restriction in one summand simply takes the rectangular Schur
complement in one block and its negative transpose in the other.
For example solving the pivot equations for the variables on one
side uses just the pivot block from the opposite side's equations.
No other summand occurs. This proves the assertion by induction,
and uniqueness of the solution on selected positions identifies
the successive complements with the one simultaneous complement.

For the new positions let $n_i$ count grade $i$. In a successful
trial $n_0=2$ and $n_i=n_{d-i}$ by the summands. The record
pairing gives $n_{d-i}=n_{i+1}$ for $0\le i<d$. Hence $n_i=2$
in every grade. Conversely these counts require $d$ records and
two singletons, and the trial then succeeds precisely when every
corresponding two-by-two minor is nonzero.

Let $W_0=S$. For $0\le i\le a$ let $W_{i+1}$ be the high
positions of grade $d-i$. For $1\le i\le a$ let $\lambda_i(e)$
be the grade-$i$ mate of $e\in W_i$, with $\lambda_0(e)=e$ on
$W_0$. Write $B^\circ$ for the current complement.
Display the panel with upper rows and lower columns, using
the \emph{lower argument first} in the alternating form,
\[
       A_i(u,e)=B^\circ\bigl(\lambda_i(e),u\bigr),
       \qquad u\in W_{i+1},\quad e\in W_i .
\]
Thus $A_i$ is the transpose of the lower-by-upper block.
The list of centres is the list of disjoint central records
in $W_{a+1}$ in physical order. Put the exit first and the
entrance second within each centre. A path is a pair
of distinct positions $P_i$ in each $W_i$, with $P_{a+1}$ one
of the centres and
\begin{equation}\label{uw:path}
             \det A_i[P_{i+1},P_i]\ne0\quad(0\le i\le a).
\end{equation}
The lower pair $P_0$ must be unused. Every other consumed
position has zero residual row or column and cannot occur on
such a path. Reading both incidences of the two records at
each intermediate level and the one central record now gives
exactly a successful trial. Conversely every successful trial
gives such a path. On accepting a path, delete the two bottom
singletons from availability. At every level perform, using
old values throughout the right side,
\begin{equation}\label{uw:update}
 A_i^\circ=A_i-
 A_i[:,P_i]\big(A_i[P_{i+1},P_i]\big)^{-1}A_i[P_{i+1},:] .
\end{equation}
This sets all pivot rows and columns to zero and implements the
complement just proved. The same grade argument works at $d=3$
once we exhibit the two simpler panels for that case.

\begin{example}[Two disjoint moves using the same directions]\label{uw:five}
This instance realizes the dependence described in
Section~\ref{sec:sharing}. Use twelve unit directions
$s_j,x_j,y_j$ for $1\le j\le4$. Take $J$ to consist
of the four pairs $D_j=(x_j,y_j)$ and use the four $s_j$
as singletons. The six other pairs are
\[
  U_j=(s_j,x_j)\quad(1\le j\le4),\qquad
  Q_1=Q_2=(y_1+y_3,y_2+y_4).
\]
Repeated directions have distinct column labels. In particular
$Q_1,Q_2$ are two records. Here $m=12$, $p=10$ and the
batch hypotheses hold for $a=b=2$. We are illustrating the
local lemma with this allowed $b$. On so small an instance
both schedules of Section~\ref{ord:cost} would choose $b=1$
when $d=5$.

Run the scans in index order. In round zero each $s_j$
discovers $U_j$, giving its $x_j$ end level one. In round
one this end discovers $D_j$, giving its $y_j$ end level
two. Neither round has a contact in the second scan.
In round two the $y_1$ end discovers both $Q_i$ at their
first ends. A second end now contacts the $y_2$ end, in
a different tree. No merger has occurred. The frozen grades
are as follows, with the two ends written in input order.
\[
\begin{array}{c|cccc}
       &s_j &U_j&D_j&Q_i\\ \hline
 f     &0&(5,1)&(4,2)&(3,3)
\end{array}
\]
Use increasing $j$, with the exit before the entrance in
each central record. By the entry convention above, with
$P=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$,
the three panels are
\[
 A_0=I_4,\qquad A_1=-I_4,\qquad
 A_2=\begin{pmatrix}P&P\\P&P\end{pmatrix}.
\]
Indeed, the grade-one ends of $U_j$ are nonbasic, giving the
minus sign in $A_1$. The low columns of the last panel are the
$y_j$ ends of the selected pairs by the mate identification.
The exit of each $Q_i$ uses $y_2,y_4$ and the entrance uses
$y_1,y_3$. Putting both central records in input order would
interchange the rows within each two-row block and give the
four identity blocks in Section~\ref{sec:sharing}.

In Figure~\ref{fig:five}, each $D_j$ touches $U_j$ at $x_j$.
The two records $D_1,D_3$ on the left touch the first end of
both $Q_i$. Those on the right, $D_2,D_4$, touch both second ends.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.94cm,y=1cm,
  unit/.style={draw=ink,circle,fill=white,minimum size=8.2mm,
     inner sep=1pt,font=\small},
  pair/.style={draw=ink,rounded corners=1.2pt,inner sep=1pt,
     minimum height=8mm,minimum width=11.8mm,font=\small},
  basic/.style={pair,fill=ink!10},
  fresh/.style={pair,draw=sea,fill=sea!8},
  between/.style={densely dashed,draw=rust,line width=.85pt},
  along/.style={draw=ink,line width=.85pt}]
  \foreach \y/\a/\b/\q in {1.70/1/2/1,0/3/4/2}{
     \node[unit]  (s\a) at (0,\y) {$s_{\a}$};
     \node[fresh] (u\a) at (1,\y) {$U_{\a}$};
     \node[basic] (d\a) at (2,\y) {$D_{\a}$};
     \node[fresh] (q\q) at (3,\y) {$Q_{\q}$};
     \node[basic] (d\b) at (4,\y) {$D_{\b}$};
     \node[fresh] (u\b) at (5,\y) {$U_{\b}$};
     \node[unit]  (s\b) at (6,\y) {$s_{\b}$};
     \draw[along] (s\a)--(u\a) (u\a)--(d\a) (d\a)--(q\q)
                 (q\q)--(d\b) (d\b)--(u\b) (u\b)--(s\b);
  }
  \draw[between] (d1)--(q2) (d3)--(q1) (q1)--(d4) (q2)--(d2);
\end{tikzpicture}
\caption{Contacts at the freeze in Example~\ref{uw:five}.
Circles are singletons and boxes are pairs. The five pairs
on either horizontal line give a valid exchange on their own.
The dashed contacts to the other centre supply both off-diagonal
blocks of $A_2$. Crossings carry no vertex.}
\label{fig:five}
\end{figure}

Taking the first two positions at every level gives a path.
It exchanges $D_1,D_2,s_1,s_2$ for $U_1,U_2,Q_1$, and
changes five pair labels. Taking the last two at every level
also gives a path in the initial tables, with disjoint labels.
But after the first path \eqref{uw:update} gives
$A_2^\circ=0$, since even the bottom right block becomes
$P-P P^{-1}P=0$. In particular the unused centre no longer
works. The sweep stops with one gain, below the cap of four.
There can be no length-five continuation by Lemma~\ref{uw:trial}.

One can check the stop without the search. For each $j$,
at most one of $D_j,U_j$ can be selected, since they
share the direction $x_j$. At most one of $Q_1,Q_2$
can be used. Thus five is optimal. In a completion with
five pairs and two of the original singletons, the two
missing $s_j$ force the corresponding $U_j$, and the
other two $U_j$ would duplicate singletons. Both remaining
$D_j$ and one $Q_i$ are compulsory. Modulo the retained
$y_j$ directions, $Q_i$ fills the two missing directions
precisely if one missing index is odd and the other even.
There are therefore $2\cdot2\cdot2=8$ possible such
completions. Each differs from $J$ on five pair labels.
\end{example}

\subsubsection{What survives a pivot}\label{uw:persistence}

Here we make precise the two kinds of information used by the
sweep. The first is a mathematical partition for the proof. The
second is an array of partial information learned by failed
descents. Neither computing the first partition at every step
nor comparing whole vectors in one operation will be necessary.

For the panels $A_0,\ldots,A_a$ define the true live positions
and classes upwards. At $W_0$ the unused singletons are live and
have separate classes. Let $E$ be the live set in $W_i$. In
$W_{i+1}$ a row $u$ is live if $a_u=A_i[u,E]\ne0$. Classify a live
row supported inside one lower class by that class. Classify any
other live row by the line $F a_u$, keeping these two kinds of
classes separate.

\begin{lemma}[Classes and pivots]\label{uw:classes}
A pair at any level admits a path down to unused singletons
exactly when both positions are live and have different true
classes. After updating by an accepted path, dead positions
remain dead, both pivot classes at each level die completely,
and survivors from one class remain in one class.
\end{lemma}
\begin{proof}
Use induction on the level. At $W_0$ a descent means taking
the given distinct unused singletons. For the induction step
fix two upper rows. Write their two entries at a live lower position
as a column of length two. The test is for two columns from
different lower classes with nonzero determinant, by induction
from $W_0$. If there are nonzero columns in at least two classes
and the test fails, fix one in each of two classes. They are on the
same line and every other nonzero column must lie on that line,
by comparison with one of the two in a different class. For two
live upper rows this makes the rows proportional. Conversely
proportional rows, or rows confined to a common class, cannot
pass the test. A dead row cannot pass either.

After deleting the two singletons the assertions hold at $W_0$.
At the next panel under consideration let $e,f$ be the chosen
lower positions and $P$ the two chosen rows restricted to the old
live columns. Set $Q=P[:,(e,f)]$. By the lower induction hypothesis
the new live columns form a subset of the old ones. Equation
\eqref{uw:update} acts on an old restriction $z$ by
\[
          z\longmapsto z-(z(e),z(f))Q^{-1}P
\]
followed by restriction to this subset. This linear map preserves
zeros and proportionality and kills the pivot rows. If a pivot
row is confined to a class $C$, exactly one of $e,f$ lies in $C$.
For any row supported on $C$ a multiple of this pivot row alone
clears the pivot entries, hence is exactly the prescribed correction
by uniqueness. The residual vanishes because all of $C$ dies below.
This proves disappearance of both pivot classes.

For two old rows supported on a common $C$ missing $e,f$, the
correction vanishes and the surviving support is still in a single
class by induction. If $e\in C$ then $f\notin C$ and $C$ disappears.
On new live columns both rows are multiples of the restriction
of $-(1,0)Q^{-1}P$. Interchange $e,f$ for the other case.
This proves that old classes cannot split on the survivors and
completes the induction.
\end{proof}

Store a separate partition by labels on each $W_i$. Start with
distinct labels and maintain the invariant that live positions
of equal label have the same true class. When a test of two live
positions of different labels proves that they admit no descent,
merge their label classes. The invariant follows from the lemma and
is preserved under updates without changing any label. Dead members
of a stored class do not affect the invariant. In particular any
rejected centre remains impossible through all later updates.
\subsubsection{The ordered recursive comparison}\label{uw:scan}

Fix an order on each $W_i$ by the physical identifiers. We first
assume all live flags available. A demand at $W_0$ checks two
distinct unused singletons. At $W_{i+1}$ a demand on $u,v$ asks
for a descent and returns a whole path on success. Form the ordered
list of live positions in $W_i$ by filtering its fixed order. For
each such $x$ use the column
\[
               h_x=(A_i(u,x),A_i(v,x))^{\mathsf T}.
\]
Say $x$ is incident if $h_x\ne0$, and write $[x,y]=\det(h_x,h_y)$
in the current comparison. Use the following rules.
\begin{enumerate}
\item Find the first incident $\alpha$ and then the first $\gamma$
with $[\alpha,\gamma]\ne0$. Neither depends on the stored labels.
A missing one implies failure. They can be kept fixed for this
demand, since lower demands perform no pivot until a whole path
has succeeded.
\item With the current labels find the first incident $\beta$ of
label different from $\alpha$. If there is none, return failure.
Otherwise choose an ordered lower pair $(e,f)$ by
\begin{equation}\label{uw:choose}
 (e,f)=
 \begin{cases}
  (\alpha,\beta) & [\alpha,\beta]\ne0,\\
  (\alpha,\gamma) & [\alpha,\beta]=0,\quad
                 \operatorname{lab}(\alpha)\ne\operatorname{lab}(\gamma),\\
  (\beta,\gamma) & \text{otherwise}.
 \end{cases}
\end{equation}
\item Demand a descent on $e,f$ one level lower. On success join
the current pair to the returned path and return. On failure
retain all changes of labels in that demand, merge the two labels
of $e,f$ here, and repeat step 2. Resume the search for $\beta$
\emph{at} its preceding hit and inspect that position again.
\end{enumerate}

The chosen positions always have different labels and $[e,f]\ne0$.
For the last case of \eqref{uw:choose}, the nonzero $h_\beta$ is
proportional to $h_\alpha$ and $\gamma$ has the label of $\alpha$.
Hence the determinant and label claims follow in this case too.
A failure in step 1 means either no nonzero column or all nonzero
columns proportional. A failure in step 2 confines every nonzero
column to one stored label, hence to one true class. In either
event no admissible descending pair was overlooked. A failure
in step 3 justifies the merge by induction on depth and
Lemma~\ref{uw:classes}. The earlier unsuccessful positions of
the $\beta$ scan are still unsuccessful, since the labels can
only coalesce. This proves the resumption rule. Each retry
strictly reduces the number of label classes. The recursion goes
down in level and each local loop terminates. Induction proves
that each demand returns a path if and only if one exists.

Inspect the centres in order. Reject immediately if either
member is dead, and otherwise run a demand there. Upon success,
immediately commit its entire path by \eqref{uw:update}. Stop
at $b^2$ successes or after the last centre, allowing inert
iterations over unused centre indices. Each commit adds exactly $d$ records and
two singletons and preserves validity. In the second stopping case
no centre can still succeed by Lemma~\ref{uw:classes}. Therefore
no trial remains. Lemma~\ref{uw:trial} proves both positivity
of the number of successes and exhaustion below the cap.

\paragraph{Maintaining the live flags without repeated rescans.}
Computing all upper flags by fresh scans after every success
would multiply the total area by $b^2$. Instead, keep for each
upper row a cursor in the fixed lower order at the first live
nonzero, or at the end. After each commit update the bottom flags
and then refresh rows panel by panel from bottom to top. Each
cursor seeks again starting at its old position. A row is live
exactly when the cursor finds a hit. We prove that all earlier
positions can be skipped.

Consider the final successful choice $(e,f)$ of a demand, with
the labels after its last retry, if any. For a lower position $x$
surviving the commit, it was live and had a label different from
both pivot labels, by Lemma~\ref{uw:classes}. In the old order
on live lower positions one has
\begin{equation}\label{uw:early}
           x<e\ \Longrightarrow\ [x,f]=0,\qquad
           x<f\ \Longrightarrow\ [e,x]=0 .
\end{equation}
For $(\alpha,\beta)$ this follows from the first nonzero and the
first nonzero of a different label. For $(\alpha,\gamma)$ use
the first nonzero and the first independent column. For
$(\beta,\gamma)$, any such $x<\beta$ has a label different from
$\alpha$ because $\gamma$ has the label of $\alpha$. Thus $h_x=0$.
For $x<\gamma$, the column $h_x$ is proportional to $h_\alpha$,
as is $h_\beta$. This proves both implications in the last case.

For any old upper row $z$ formula \eqref{uw:update} at a surviving
$x$ reads
\begin{equation}\label{uw:earlyupdate}
  z^\circ(x)=z(x)-\frac{[x,f]}{[e,f]}z(e)
                   -\frac{[e,x]}{[e,f]}z(f).
\end{equation}
Indeed these ratios are the coefficients in the expression of
$h_x$ in the basis $h_e,h_f$. Suppose $z$ vanishes on live
positions before its old cursor. For a survivor $x$ in this prefix,
$z(x)=0$. Either $e$ is also in the prefix, giving $z(e)=0$,
or $x<e$ and its coefficient is zero by \eqref{uw:early}. The
same applies to $f$. Thus $z^\circ(x)=0$ and no hit can appear
before the cursor. Dead positions cannot revive. The argument
includes an exhausted cursor. Initially scan each row from the
beginning using the already computed flags below it. The invariant
now proves all later refreshes correct.

\paragraph{The visit count.}
Write $w_i=|W_i|$. Count one visit per position inspected in
filtering and in each of the three searches, including rechecks,
and one visit per bottom demand. Do not include lower calls in
a caller's local count. In a single demand at $W_{i+1}$ filtering,
$\alpha$, and $\gamma$ take at most $3w_i$ visits. The $\beta$
cursor takes at most $w_i$ plus one visit per failed descent.
There are at most $w_i$ such failures in the demand, since each
merges two labels in $W_i$. Thus $5w_i+1$ is an upper bound,
allowing also a terminal check. Empty orders cause no difficulty.

Over the whole sweep every failed demand at an intermediate level
$W_i$ results in a merger there. No two labels are ever split or
reinitialized. There are at most $w_i$ such demands. Every
successful demand at that level belongs to a committed path,
since the caller returns immediately upon a success. Such a
path consumes two distinct live positions at the level. Hence
there are at most $w_i$ successful demands there as well. At
the top disjointness of centres gives the same bound on total
demands, and at the bottom the same reasoning applies or one
can simply count the two consumed singletons per successful call.
Thus the visit bound is
\begin{equation}\label{uw:visits}
          2w_0+\sum_{i=0}^a 2w_{i+1}(5w_i+1).
\end{equation}
The sum includes the local work at each depth once. Here is a
scalar implementation of all retries, also covering the cost of
maintaining the labels. In a demand on $u,v$, read both rows once
on the physical order and store their entries. The live flags
give the filtered order by skipping dead positions. Each separate
pass may equally well run over the physical order with these
skips. This still costs a constant times the stated visit bound,
including the read of both rows and all comparisons of entries.

Keep the label array of $W_i$ at entry to this demand, one integer
per position in $0,\ldots,w_i-1$. A recursive call below can
change arrays for lower levels but leaves this one alone. Mark
the old label of $\alpha$ in an initially blank bit array and
use that label as a common name. The current label of a position
is its old one if unmarked, and the common name otherwise.
Every failed descent merges a label with the current class of
$\alpha$. Indeed in the last case of \eqref{uw:choose} it is
$\gamma$ that represents this class. Save the current name of $e$,
mark the two old labels at $e,f$, and use the saved name as common
name. It is the name of a marked label, and this operation merges
exactly the two requested classes. A lookup takes constant time.
On leaving the demand, whether by success or failure, write the
resulting labels back in one pass. Initialization and this pass
cost $O(w_i+1)$ per demand and so are covered up to constants by
\eqref{uw:visits}. If no $\alpha$ exists the array does not change.

The implementation takes zero iterations for $\beta$ when
$\alpha$ is missing, and $2w_i+1$ iterations otherwise. A
counter initially equal to $w_i+1$ loses one on each failed
descent and is set to zero on success. At most $w_i$ failures
are possible, so it cannot cut off a real retry. Each other
active iteration advances the cursor, or ends the search.
If $\gamma$ is missing but $\alpha$ is present, the loop may
still seek $\beta$. Every determinant with $\alpha$ is then
zero, so the first such $\beta$ disables the search without
requesting a descent. An absent index uses the end marker
$w_i$ and never becomes an accepted position. These guards
implement the failures in steps 1 and 2. Positions past the
end and iterations after the answer do constant work, including
a disabled lower request. At positive depth such a request uses
a size-zero panel and no inner iterations. At depth zero it can
read flags, but the caller ignores the reply. It cannot modify
a live request's labels or path. Thus the padding costs
$O(w_i+1)$ locally per demand, with no factor for the depth.
Save each successful lower pair at its own level in the same
path array upon return. The caller at the top saves the centre
and the resulting array version. This avoids copying the whole
lower path for each caller.
For the live-flag cursors, displacements sum to at most
$\sum_i w_i w_{i+1}$, and the stopped probes and end checks
add at most $O((1+b^2)\sum_i(1+w_{i+1}))$ over the initial
pass and the commits.
\subsection{The two shorter distances}\label{uw:short}

\paragraph{Length one.}
Use a fixed pass through the $p$ pairs. On the remaining singleton
coordinates the current columns are their images in the quotient
by the span of the selected pairs. Indeed the other basis vectors
are precisely those singletons, which project to a basis of the
quotient. For a proposed pair with two such columns $u,v$,
seek a nonzero $u(x)$ and then a nonzero
\[
                  v(y)-u(y)v(x)/u(x),\qquad y\ne x.
\]
Use the largest successful index on each scan. If either search fails, the two images are dependent.
If both succeed, the determinant on $x,y$ is nonzero. Commit both
pivots, adjoining the pair and removing the two singletons,
only in the success case. An already selected pair has zero images.
A rejected pair cannot later become independent in a further
quotient, since its nontrivial dependence relation still holds.
Stop testing after $b^2$ successes or at the end, using inert
iterations on any remaining pairs. A discovered move forces
at least one success. A completed pass below the cap excludes
every remaining length-one move. The gain equals the number of
new pairs and also their distance from the initial set.

A single pivot stores the index $x$ and the column $u$ at that
instant. To apply its action to a test column $z$, replace it on
the remaining coordinates by $z-u z(x)/u(x)$ and discard $x$.
This is the quotient map because it kills $u$ and leaves the
other singleton coordinate vectors unchanged. Keep the pivots in
chronological order from the last complete table. Use the original
unit indices as addresses, restricting the mathematical assertion
to indices still in the singleton mask. At a reset use the inverse
basis list to read the current row for each such index. All other
addresses are immaterial, since a singleton once absent never
reenters. Each replay of one pivot can scan all $m$ rows, with
a scalar multiplication, division and subtraction per row.

The two tests are evaluated with temporary data, the second
with the first proposed pivot appended and its row removed.
The second computation also runs on a failed first test,
using index zero when there was no hit. Set a quotient with
zero denominator to zero by a zero test in this unused computation.
The conjunction of the two success
bits is then false regardless of the temporary data. No failed
pivot enters the committed log. When the first test succeeded
the denominator is nonzero, so the second test is exactly the
displayed residual test. There are at most $2b-2$ committed
pivots before each pair and at most one additional temporary
pivot, since a success appends two and a full log is flushed
immediately. Thus both replays, including the searches, cost
$O(mb)$ per pair. Flush at $2b$ committed pivots by the
coordinate change of Section~\ref{ord:products} from the saved
table to the new completion. Its exchange width is exactly $2b$,
since only pairs are added and only singletons are deleted.
The exchange minor is nonsingular by the committed pivots.
There are at most $b$ flushes, of width $2b\le2\sqrt m$.
A final partial log needs no flush to return the two membership
arrays. Including all initializations, the cost is
$O_{F,\delta}(b n_*m^{1+\delta})$.

\paragraph{Length three, the two panels.}
Here no length-one move exists. For each initially unselected
pair $j$, the two columns $c_j,d_j$ of the original dictionary
therefore restrict to rank at most one on $S$. For if the first
restriction is nonzero, clearing its pivot as in the preceding
paragraph must annihilate the second restriction. If it is zero,
the rank bound is immediate. If $c_j(x)\ne0$ at the first such
singleton $x$, take
\[
       u_j=d_j-\frac{d_j(x)}{c_j(x)}c_j,\qquad v_j=c_j .
\]
If no such $x$ exists, take $u_j=c_j,\ v_j=d_j$. In either case
the change within the pair is invertible and $u_j[S]=0$.
Define the low and high tables by
\[
          L_j=-u_j[V(J)],\qquad H_j=v_j[S],
\]
where a subscript denotes a column. The sign accommodates the
alternating orientation and has no effect on the test.
Here $J,S$ remain the sets at entry to this pass.

Take $t$ distinct centres $D\subseteq J$ to remove, $2t$ new
pairs $N$ to add and $2t$ singletons $Z$ to remove. In the
original exchange minor, change columns within each of the new
pairs and order the new columns by the two types. The result is
\begin{equation}\label{uw:third}
      \begin{pmatrix}
          -L[V(D),N]& (v_j[V(D)])_{j\in N}\\
          0&H[Z,N]
      \end{pmatrix}.
\end{equation}
Both diagonal blocks have size $2t$. Its determinant is their
product since the last $2t$ rows must use the last $2t$ columns.
Thus $W_0=S$, $W_1$ the new pair identifiers available at entry,
$W_2=V(J)$ with the original pairs as centres, $A_0=H^{\mathsf T}$
and $A_1=L$ are exactly two panels for this problem.
Formula \eqref{uw:schur} applied to each diagonal block separately
proves that, after any accepted choices, a further choice succeeds
exactly on the two nonzero residual minors. The updates are
\eqref{uw:update}, transposed for the storage of $H$. We never
have to update the unused upper right block of \eqref{uw:third}.

Every acceptance removes one new centre from the initial list
and adds two distinct fresh pairs. To see that these are enough
for the stopping test, let $P=D\sqcup N$ after $t$ acceptances.
Any further move of length at most three has support $Q$ with
$3(t+1)\le|P\triangle Q|\le 3t+|Q|$ by Lemma~\ref{ord:compare}.
Hence $|Q|=3$ and $P\cap Q=\varnothing$. Its departing pair is an
unused original centre and its incoming pairs are fresh original
nonmembers. Equation \eqref{uw:third} therefore covers it.

\paragraph{The specialized comparison at a centre.}
For a given centre let $\ell_j$ be the column of its two
current low entries and $h_j$ the current high column. The
available indices are those with $\ell_j\ne0$ and $h_j\ne0$.
Each previous update zeroed its pivot rows and columns in both
panels, by direct substitution in \eqref{uw:update}. These zeros
persist, since a zero row or column gives zero correction on
that row or column. The high columns of the pairs in $J$ are
set to zero at entry. Thus both the already used and the initially
selected pairs are excluded. Keep the first nonzero coordinate
of each high column, or an end marker, and stored labels on
the columns, initially distinct. Equal labels for two nonzero
columns imply proportionality. This is the invariant of
Lemma~\ref{uw:classes} for the first panel.

Find the first available $\alpha$ and then the first available
$\gamma$ with $\det(\ell_\alpha,\ell_\gamma)\ne0$. A missing
index proves failure. Otherwise let $x$ be the first nonzero
coordinate of $h_\alpha$. With a fresh blank array of marks
on the stored labels, visit $\gamma$ first and then the full
list of $p$ positions in order. Once successful, skip all
remaining positions. Until then skip unavailable indices and
indices of already marked labels. At each other index $j$
search for the first $y$ such that
\begin{equation}\label{uw:wedge}
      h_\alpha(x) h_j(y)-h_j(x) h_\alpha(y)\ne0 .
\end{equation}
If none exists, the columns are proportional by division by
$h_\alpha(x)$. Mark the label of $j$. Every marked label thus
represents only zero columns or multiples of $h_\alpha$.
At the end of the comparison, including on success, merge all
marked labels with the label of $\alpha$.

If \eqref{uw:wedge} succeeds and $\ell_j$ is independent of
$\ell_\alpha$, choose $\alpha,j$. Otherwise choose $\gamma,j$.
In this latter case $j\ne\gamma$, the two nonzero low columns
$\ell_j,\ell_\alpha$ are proportional, and $\ell_\gamma,\ell_j$
are independent. Moreover $\gamma$ has already failed the high
test, so $h_\gamma$ is a nonzero multiple of $h_\alpha$. The same
$x,y$ serve as pivot coordinates in both cases. If no high test
succeeded then all available high columns are proportional to
$h_\alpha$, so no admissible pair exists. This proves completeness
at each centre. Old failures persist by Lemma~\ref{uw:classes}
for the two panels. Section~\ref{app:panel} traces a rejection and two
successes on ten rows. On success clear the departing centre flag
and the two singleton flags and set the two incoming pair flags.
Stop at $b^2$ successes or after the last initial centre.
As in the length-one scan, the remaining indices after the
cap require only constant work each, with no further tests.
The discovered move gives a first success. By persistence and
the argument after \eqref{uw:third}, finishing below the cap
excludes any further move of length at most three.

Here the order of the high test also allows persistent first
nonzeros. Let the two chosen high columns be $u,v$ with $u$
proportional to $h_\alpha$. The coordinate $x$ is the first
nonzero of $u$, and $y$ the first nonzero of
$v'=v-v(x)u/u(x)$. To see what happens to any column $z$,
first subtract $z(x)u/u(x)$, then clear coordinate $y$ with $v'$.
These steps clear $x,y$ and their correction is a combination of
the two pivot columns, so they give exactly the high Schur update.
At the first step a prefix of zeros of $z$ is preserved because
either $x$ is in the prefix and the coefficient is zero or $u$
vanishes there. The same argument applies at the second step
using $y$ and $v'$, even if $y<x$. Resume every column cursor
at its old index.

\paragraph{Paying for the specialized comparison.}
The dictionary at entry is already in the current basis.
For the low table put the two rows of a centre consecutively in
the order of the centres. For the high table use the \emph{original
unit identifiers} as row numbers, scattering the rows on $S$ into
these slots. In both tables use the original pair identifiers as
column numbers. The unused high rows and the high columns of
pairs already in $J$ are zero. Such zero rows and columns stay
zero under \eqref{uw:update}, so the unused low entries cannot
affect a test. The two initial arrays have $m$ rows and $p$ columns.
Scanning the singleton mask, copying the needed rows, finding the
column changes and filling the entries cost $O(m(p+1))$. There are at most $m/2$
centres. At each centre $O(p+1)$ probes and scalar operations
suffice for the low searches, scans of flags, initialization
of marks and writing all updated labels, excluding the high
comparisons \eqref{uw:wedge}. Within one such comparison at a
centre, each failed column test marks a different old label.
Except possibly the label of $\alpha$ itself, each one decreases
the total number of stored labels by one at the final merge.
There is at most one successful column test per centre. Hence at
most $p+2|J|$ full column tests are made in all. At most $O(m)$
probes and scalar operations are used per column test. The high
cursors advance at most $mp$ positions altogether and have
$O((1+b^2)(p+1))$ additional stops. Since $b^2\le m$, these
counts together give $O(n_*m)$ probes and scalar operations.
The remaining charges are the pending-entry and pivot costs
proved next.
\roomforproof{8}
\subsection{Paying for the same sweep that returns the endpoint}\label{uw:bounds}

We finish the proof of Lemma~\ref{ord:local}. The numerical
tables in the proof so far have been the exact residuals, with
local queries counted explicitly. We describe the storage of
those residuals and charge the operations implementing all those
queries and commits.

\paragraph{Area and lengths.}
For the general sweep write
\[
 x_i=w_{i+1},\quad y_i=w_i,\quad
 l_i=\max\{x_i,y_i,2b^2\},\quad
 h_i=\max\{\min(x_i,y_i),b^2\}\quad(0\le i\le a).
\]
The sets $W_i$ are disjoint sets of physical positions before
identifying mates. Each set has one parity, namely the parity
of $i$ because $d$ is odd. Adjacent sets therefore have opposite
sides. By Section~\ref{uw:contacts}, $\sum_i w_i\le5n_*$ and
the sum over even levels is at most $5m$. Each product
$w_iw_{i+1}$ counts distinct pairs of positions of opposite
sides, and different adjacencies cannot count the same pair.
Consequently
\begin{align}
 \sum_{i=0}^a x_i y_i&\le 25n_* m\le30n_*m,\qquad h_i\le6m ,
       \label{uw:area}\\
 \sum_{i=0}^a(l_i+1)
     &\le 2\sum_{i=0}^{a+1}w_i+(a+1)(2b^2+1)
       \le 13n_*\le32n_* .\label{uw:long}
\end{align}
Here $(a+1)b^2\le m\le n_*$. Substitution in
\eqref{uw:visits} gives at most $250n_*m+10n_*\le324n_*m$
visits. These are upper bounds even for a sweep stopped early.
In the length-three case Section~\ref{uw:short} counts the
probes of the initial $m$ by $p$ arrays and their residuals.
For commits, both panels use the larger rectangle with $m$
rows and $n_*=m+2p$ columns, extending the missing columns
by zero. They stay zero under the updates. Use $x_i=h_i=m$,
$y_i=l_i=n_*$ for these two panels in the cost estimates below.
Indeed $2b^2\le m$ since $a=1$. Even with the zero margin,
the areas sum to $2mn_*$ and the two long sides plus their
unit allowances to $2(n_*+1)$, so \eqref{uw:area} and
\eqref{uw:long} apply directly.

\paragraph{Building the physical tables at the root.}
Use one slot for each of the $3n_*+2$ search addresses.
Mark a slot as internal if any of its $a$ boundary tags is
nonzero. At the first end of each external direct pair place
its one record, entrance first, with a support list
containing just that pair. Its two ends have consecutive search addresses
$2i,2i+1$ in zero-based numbering. At each external bud $B_K$
use the lists of the last positive cut splitting its pair.
All other slots are empty. The occupied bud slots represent
exactly the root children. Indeed any larger positive ancestor
with a different bud would contain $B_K$, contradicting
externality. Conversely the bud of each root child lies
outside all positive cuts. The direct pairs are precisely
the real pairs outside all these children.
It suffices to keep stages $q\le f_{B_K}=d-p_K$ at that slot,
because $q\le D_K-2p_K\le d-p_K$. A shared bud causes no
duplication. Enumerate by increasing address and stage up to
$d$, filling empty stages before the last nonempty stage with
one artificial record each. This costs $O(n_*(a+1))$ including
the boundary tests, list headers and all emitted records.

Use position lists in this order. To place a record with grades
$g,d+1-g$ use $j=\min(g,d+1-g)$. In $W_j$ put one position
when $j\le a$, keeping the lower and higher ends for the two
adjacent panels. For $j=a+1$ put both ends in the order of
Section~\ref{uw:panels}. Obtain the centre list by scanning
central records and looking up both positions in the inverse
order array. Include the parity test of that section. Even
scanning the full record list at every level and placing the
singletons in unit order costs only $O(n_*(a+1))$.

Store with each end its role, group, stage and at most two
coefficients. The grade and side of an end determine which of
its coordinates to keep. Every nonzero coefficient of a
genuine exit has the indicated grade and side by
Lemma~\ref{uw:contract}. At the entrance of a stage $q>1$
use only the private rule, testing role, group and consecutive
stages as scalar comparisons. For all ordinary entries use
the reduced tight form with the additional condition that
the two coordinate grades sum to $d$. These two tests are
equivalent to a tight entry with smallest common node $R$,
since every positive cut has deadline at most $d-2$.
Thus a panel entry uses at most four scalar table lookups.
Fill all the rectangles in time $O(n_*m)$ by \eqref{uw:area}.
When $w_{i+1}<w_i$ store $A_i$ with upper rows and lower
columns. Otherwise store $A_i^{\mathsf T}$. Transposition
commutes with \eqref{uw:update} on interchanging the two
pivot index lists, by transposing the three factors. Thus
both orientations give the same residual on readback.

The working arrays can now be indexed by two consecutive local
position numbers. The initial class names can use one shared
identity array of length $12n_*$, since every $w_i\le5n_*$.
Initializing it, the bottom mask and the empty cursors costs
$O(n_*+a+1)$ before the initial cursor pass.
The recursion stack needs $O(a+1)$ addresses in
addition to the temporary row and mark arrays. Only one demand
per level can be active, so these arrays use
$O(\sum_i(1+w_i))$ entries and their repeated initialization has
already been charged to the demands.

\paragraph{A pending entry is an exact entry.}
For each panel store an array $A^{(0)}$ and two lists of columns
and rows giving
\begin{equation}\label{uw:pending}
               A=A^{(0)}-\sum_{q=1}^t u_q v_q^{\mathsf T},
                   \qquad 0\le t\le 2b .
\end{equation}
Initially $t=0$. Reading an entry uses one array read and for each
$q$ two reads, a multiplication and a subtraction, with constant
index work. In particular every read of the sweep on the current
matrix, including reads of pivot coefficients and cursor probes,
costs $O(b)$. On accepting a path, read the two current pivot
columns and two current pivot rows of each panel before appending
anything to that panel. If the pivot block is
$\left(\begin{smallmatrix}r&s\\u&v\end{smallmatrix}\right)$,
its inverse is
$(rv-su)^{-1}\left(\begin{smallmatrix}v&-s\\-u&r\end{smallmatrix}\right)$,
with denominator certified nonzero by the comparison. Multiply
the two columns on the right by this inverse and append the
two resulting columns and the two saved rows. This gives exactly
\eqref{uw:update}. No postponed correction is evaluated using a
later pivot. By induction \eqref{uw:pending} is the required
residual at every comparison.

By \eqref{uw:area}, \eqref{uw:long}, and the visit and cursor
counts, all comparisons, flags and label maintenance together
cost $O(b n_* m+n_*L(n_*))$ after initialization. Reading and
forming the pending factors and writing the path itself cost
$O(b\sum_i(l_i+1))$ per success. Over at most $b^2$ successes
this is $O(b^3 n_*)=O(b n_*m)$, using only $b^2\le m$.

\paragraph{Bulk products.}
Whenever $t=2b$, concatenate the columns and stack the rows,
subtract their matrix product from $A^{(0)}$, and reset $t$ to
zero. The value of \eqref{uw:pending} is unchanged. The stored
orientation has the short side first. Pad its two outer
dimensions to $h_i,l_i$. Use
$H_i=\lfloor\sqrt{h_i-1}\rfloor+1=\lceil\sqrt{h_i}\rceil$.
Since $h_i\ge b^2$, the inner dimension uses
$\lfloor 2b/H_i\rfloor+1\le3$ groups of width $H_i$, counting
an empty group if the division is exact. The long outer side
uses $\lfloor l_i/h_i\rfloor+1\le2l_i/h_i$ slabs of width $h_i$,
with the same convention for exact division. The thin identity
and recursion proved in
Section~\ref{ord:products} give $O_{F,\delta}(h_i^{2+\delta})$
work for each product on one piece after zero padding. This
includes initializing zeros, copying, transposing, summing and
cropping by entry loops, each of area at most $O(h_i^2)$ per
piece. Thus a bulk update over all panels takes time bounded by a constant
multiple of
\begin{align*}
 \sum_i l_i h_i^{1+\delta}
 &\le (6m)^\delta \sum_i (x_i y_i+2b^2 l_i)\\
 &=O_{F,\delta}(n_*m^{1+\delta}).
\end{align*}
Indeed if neither dimension was enlarged the area is $x_i y_i$.
If either was enlarged then $h_i\le2b^2$. There are at most
$b$ bulk updates. The final incomplete lists need not be applied
to produce the output.

\paragraph{Decoding and termination.}
The short sweeps already maintain the output membership arrays.
We give the precise scans for the general sweep, since a path
enters the output by way of a record and its real support may
change when a later path is selected.

From the $v$ saved paths list two occurrences for each grade
$0,\ldots,d$ of each path. Unfold the identification of mates
in Section~\ref{uw:panels} using the two address lists at each
panel. Each selected noncentral record appears by its two ends
at consecutive folded panels. Each central record appears by its two
ends at the final panel. There are
\[
                 t_0=2v(d+1)\le4(a+1)b^2\le4m
\]
occurrences, including the singleton positions. Use one group
identifier per child chain and a separate group of one stage
per direct real pair. Tag just the entrance end of each record,
choosing one end in advance for a direct pair. Store the group,
the stage and the address of the support list at that record.
Singletons and the other ends carry no tag. The tags thus refer
exactly once to every selected record.

For each occurrence, scan the occurrences for a tag in
the same group at the \emph{next} stage. Record the result in
a Boolean array of length $t_0$. Only the results at tagged
positions will be used. Search the original tags even when
some have already been superseded. By Lemma~\ref{uw:prefix} the occupied
stages are a prefix, so the surviving tags pick exactly the last
stage in each used group. In particular each surviving list is
genuine. For each of the $p$ real pair identifiers, scan the tags
and test whether the identifier occurs in at least one surviving
list. Toggle the old membership bit exactly on this condition.
This computes the required union before toggling, since the groups
have disjoint real supports. These lists have $vd$ identifiers in
all. For each of the $m$ unit identifiers compare its position in
the original singleton order against both bottom positions of
each saved path. Retain the unit bit precisely when it was set
initially and no comparison succeeded. For a unit absent at entry
the order position can be an arbitrary default.

The list membership tests use only single bit reads. Store the
membership mask together with a genuine support as soon as its
list is available, using the false default and the one mark per
identifier charged in Section~\ref{uw:contacts}. A direct pair
has a one-mark mask and an artificial entry has the false mask.
Read the mask through the saved tag, with no dependence on the
length of its list. The scans, including the computation
of all superseded bits once before scanning the real identifiers,
take
\[
 O\bigl((t_0+1)^2+p(t_0+1)+m(v+1)\bigr)=O(n_*m).
\]
In particular the mandatory axes $T$ are absent from the output.
In the notation of Lemma~\ref{ord:local} the final unit set is
$S\setminus Z$.

\begin{proof}[Conclusion of the proof of Lemma~\ref{ord:local}]
Failure was settled by Proposition~\ref{uw:paidsearch} and
the search results preceding it. In a successful search let $Z$
be the singletons consumed and $P$ the real pairs read back.
For $d=1,3$ use the specialized passes of Section~\ref{uw:short}.
For $d\ge5$ use the sweep of Section~\ref{uw:scan} and
Lemma~\ref{uw:trial}. Both give $1\le v\le b^2$ successes
and exclude every move of length at most $d$ if $v<b^2$.
In each case $|P|=vd$, $|Z|=2v$ and \eqref{uw:minor} holds.
Thus $(K,T)=(J\triangle P,S\setminus Z)$ is a completed basis,
and equality of the two dimensions in that test gives
$|K|=|J|+v$. Here $T$ denotes the output singleton set of the lemma.

All index scans and path traversals have finite ranges and fixed
tie rules. A recursive comparison descends in level. Before
committing or rejecting a centre, a failed comparison that
requires a retry strictly reduces the label count. Cursor advances
have bounded total length, and successes consume previously
unused positions. Thus the procedures terminate deterministically.
Combining Proposition~\ref{uw:paidsearch}, \eqref{uw:preparation},
the three distance cases and the numerical bounds gives
$O_{F,\delta}(b n_*m^{1+\delta} L(n_*))$ for the nonempty interval,
including the test for exhaustion below the cap. The single
discovery bound applies independently of the two inequalities
on $a,b$. The length-one argument also works with $b=1$ when a
schedule uses it there.
\end{proof}
\clearpage
\section{Executing the numerical instructions during a movement}
\label{full:windows}

Two different reasons for postponing arithmetic arise in the
dictionary. A basis vector may still point to its pivot. After
that dependence is removed, its effect may still be waiting to be
added to a rectangular array. Confusing these two representations
would give a spurious product of list lengths in the time bound.
Here we specify the array program used in both
Section~\ref{dc:transfer} and Appendix~\ref{full:clock}.

\subsection{Directions and changes of representation}\label{win:ray}

Write $K$ for the number of rows, including any source and padding,
and $W'\ge K$ for the full number of column positions. All costs
here use unit read prices. Array positions start at zero. A
direction is a record $(i,j;x,y)$
denoting $x e_i+y e_j$. The two indices need not differ. In
particular store $e_i$ by $(i,i;1,0)$ and a tilt by
$(i,r;1,a)$. Multiplying two such directions against an array
uses four entries and three two-term linear combinations.
With a numerical array $D$ and arrays of directions $L,R$,
the exposed rectangle is
\[
                      B_{ij}=D(L_i,R_j).
\]
Here $D(v,w)=v^{\mathsf T}Dw$. Initially both arrays of
directions are unit vectors and $D$ is the input rectangle.
We describe a row instruction. For columns apply exactly the same
instruction to the transpose with the two direction arrays
interchanged. Implement this by swapping indices in each access,
without forming a transposed copy. All addresses on a side must
be valid for that side, even those with zero coefficients. A
requirement to hold a unit or a tilt refers to the stated record
format. It can be verified by the construction of the commands
without comparing vectors.

\begin{description}
\item[Mix two directions.] At distinct $r,t$ both directions
use only $r,t$. Read both old directions, add the two coefficients
of any repeated index, and multiply their two coefficient rows
on the left by the prescribed two-by-two matrix. Store the
two results with addresses $r,t$. This performs the prescribed
mix on the exposed rows even if a coefficient vanishes.
\item[Shear.] At $i$ the direction is a unit at $i$ or a tilt
$e_i+a e_r$, and the source at $r$ is a unit. To add $v$ times
row $r$ to row $i$, replace the direction at $i$ by
$e_i+(a+v)e_r$, taking $a=0$ in the unit case. These first two
instructions take constant time.
\item[Transfer two directions.] At distinct $r,t$ the two
directions can now use arbitrary valid addresses, including a
third pivot. No other direction on this side uses either $r$
or $t$. For each raw opposite position $j$, read
$D(L_r,e_j)$ and $D(L_t,e_j)$ before assigning either one.
Write them to $D_{rj}$ and $D_{tj}$ and after the pass reset
the two directions to units.
\item[Transfer a set.] An instruction specifies a mask $A$ and
one valid pivot $r$. At $i\in A$ the direction is a unit at
$i$ or $e_i+a_i e_r$. Neither address of a direction outside
$A$ belongs to $A$. Copy the \emph{current} raw pivot
$y_j=D_{rj}$ for every $j$ before changing any cell. Form the
vector $x$ equal to $a_i$ on $A$ (zero for a unit) and zero
elsewhere. Register $xy^{\mathsf T}$ as an addition to $D$
and replace the directions on $A$ by units.
\end{description}

Both transfers leave $B$ unchanged. Indeed, against $e_j$ a
transferred position has exactly its previous value. In the
two-position pass earlier assignments were in other columns.
In the set instruction the copy of $y$ even permits $r\in A$.
Every other direction avoids all changed raw addresses on this
side. Linearity extends this equality to an arbitrary $R_j$.
This proves the assertion without having to transfer the opposite
side first. It also proves inductively that the exposed array
evolves by precisely the mixes and shears. The hypotheses on
addresses are checked for the issued instructions in
Section~\ref{dc:transfer} and in the construction of the
long movement.

\subsection{The five scalar answers}\label{win:five}

A query is separate from an update. It uses the following
extension to the full set of positions, with row positions first,
\[
 A_{ij}=\begin{cases}
 B_{ij}&i<K,\\
 -B_{ji}&i\ge K,\ j<K,\\
 0&i,j\ge K.
 \end{cases}
\]
The first case reads the stored value even in the row square.
If that square is alternating, so is the extension. Indeed the
two off-diagonal blocks are negative transposes and the remaining
diagonal block is zero. The computation itself works for any
rectangle. A stop supplies an owner array $u$, prices $p$, and
pairs $(r_i,c_i)$ with $r_i<W'$ and $c_{r_i}=0$ for $0\le i<W'$.
Put $b_i=e_i-c_i e_{r_i}$. The operator $Qe_i=c_i e_{r_i}$ has
$Q^2e_i=c_i c_{r_i}e_{r_{r_i}}=0$. Hence the changes $I+Q$
and $I-Q$ are inverse, also in characteristic two. If the form
on all positions was obtained by applying $I+Q$ to both arguments,
recovering the old entry requires the full value $A(b_i,b_j)$, including
its term $c_i c_j A_{r_i r_j}$.
Set $G_{ij}=A_{ij}$ if $u_i\ne u_j$ and $p_i+p_j=0$, and
$G_{ij}=0$ otherwise. For indices $i,j$ and two directions
$v,w$, with all addresses in $[0,W')$, let $v_0$ be the first
address of $v$. Return
\begin{equation}\label{eq:five}
 \left(A_{ij},\ A(b_i,b_j),\
 {\bf1}_{p_{v_0}+p_j=0} A(v,b_j),\
 G(v,w),\ A(v,w)\right).
\end{equation}
The indicator selects a value or the field zero. The third test
uses the first address, whereas the fourth tests each constituent
entry against the supplied partition. In the third component
one price test against $p_j$ serves both terms of $v$ whenever
their addresses have equal price. There is no separate test
against $p_{r_j}$. Erasing internal coefficients from $D$ could
destroy the second or fifth answer. Each answer uses a bounded
number of accesses to raw cells, directions and metadata. For
an update the reply is the fixed tuple of five zeros.

\subsection{The physical range in a movement}\label{win:ranges}
In Section~\ref{dc:closed} let $m$ denote the number of physical
row axes and $n$ the total number of physical axes. The
rectangle has $m+1\le K$ and $n+1\le W'$. For contacts it supplies
source entries $B_{0,j+1}$ and the part of $B$ on physical
rows. For $0\le i,j<n$ the full unmasked contact is
\[
 C_{ij}=\begin{cases}
 B_{i+1,j+1}&i<m,\\
 -B_{j+1,i+1}&i\ge m,\ j<m,\\
 0&i,j\ge m .
 \end{cases}
\]
Indeed the physical form is alternating, vanishes between two
proper column axes, and has the asserted stored rows by
Lemma~\ref{dc:uncut}. This formula uses the first case of
the extension above on every actual rectangle read, swapping
the arguments before the read when necessary. Applying the
generic cutoff $K$ directly at $i+1$ could instead select a
carried test row. No condition on the artificial column zero
or on the block of trial and padding rows is used here.

An equality scan takes the distinct-owner and zero-sum tests
on $C$ with the arrays of the boundary being queried. The
source is a separate owner. The clock reads the middle
rectangle with the distinct-owner test alone, since it has
its own test for the time of equality. The trial rows of
Section~\ref{dc:probe} are read as rows of $B$ after the
prescribed transformations. These uses require only the
indicated scalar reads. They impose no alternation condition
on the padded square.

\subsection{Assigning to cells while additions are pending}\label{win:board}

On each side keep two files, one for entry and one for return
in the terminology of Section~\ref{dc:transfer}. Within a file number
the additions in order and keep
the mask, both vectors, and for each position on that side a list
of the identifiers whose mask contains it. A zero coefficient at
a marked position does not delete its identifier. For a column
file write $x,y$ in the original row and column order, so it is
$y$ that vanishes off the column mask. Maintain
\begin{equation}\label{eq:pending-full}
 D_{ij}=D^0_{ij}
 +\sum_{\nu\in I_i}x_{\nu i}y_{\nu j}
 +\sum_{\nu\in J_j}x_{\nu i}y_{\nu j}.
\end{equation}
Here $I_i$ joins the two row lists, $J_j$ the two column lists,
and identifiers include the file. They start empty. Appending
a record, with both vectors frozen as computed, preserves the
formula since an unlisted product is zero at the cell. A new
pivot vector is copied by this same read, incorporating any
waiting changes from the opposite side. To assign $z$ to a cell
write $z$ minus the two sums to $D^0_{ij}$ and leave every
list unchanged. The equation then gives $z$ at this cell and the
old values everywhere else. This proves correctness for every
interleaving, including the two consecutive assignments of a pair
transfer. In particular a pending column addition needs no
revision when a row is overwritten.

Let $w$ bound a single list length. A read or assignment takes
$O(1+w)$ operations, a row pair $O((1+w)W')$, a column pair
$O((1+w)K)$, and a set transfer $O((1+w)(K+W'))$ including
the mask pass, entry reads, copies, appends and direction resets.
To append, scan the positions on the indicated side, write the
masked factor, and on each marked position append the new
identifier at the old list length and increment the length.
Induction shows that this visits each marked identifier exactly
once in the resulting list. The opposite factor is the copied
pivot line. Clearing a file installs empty defaults.
The replies in \eqref{eq:five} take $O(1+w)$,
since the fixed number of levels of two-term expressions only
changes the constant.

A local table in Section~\ref{op:reserve} uses a supplied common
width $w$ bounding every list at this boundary. To see the
precise expression, let $a,r$ be the length and array of
identifiers at $i$ in one row file. Its contribution to a
raw entry is a sum of $w$ terms, with term $t$ given by
\[
      \begin{cases}
       x_{r(t),i}\,y_{r(t),j} & t<a,\\
       0 & t\ge a .
      \end{cases}
\]
In a column file take the list at $j$ and use the product in the
same original row and column order. The factor entries are stored
scalars. Even an eager evaluation of the product for a surplus
term makes just a fixed number of reads in arrays with defaults.
It calls no procedure for another pending sum. Thus four such
sums and the base give \eqref{eq:pending-full}, including at
$w=0$, and four raw reads give an exposed entry. These are
fixed numbers of sums at the same width. For the local
equality table, test $i<m$, $j<n$, distinct owners and
$p_i+p_j=0$, returning $B_{i+1,j+1}$ on success and zero
otherwise. Other rectangles use their specified bounds and
defaults. All expressions cost $O(1+w)$ at every index,
including out-of-range requests, with constant-time point
access to metadata. In a movement the choice $w=2s$ will
follow from the timestamp bound below.

Retain the versions of the base, lists, factors, directions and
metadata at that boundary. A later inspection of this state uses
those versions, even when a file has since been cleared. This
retains only the inputs to the expression. A reference created
inside a local computation cannot leave its scope.
The read factor applies to the entire local computation and to
the required copies on return as in Section~\ref{op:reserve}.
Inspections outside the instruction stream are charged separately.

\subsection{Settling a file of nested or disjoint masks}\label{win:settle}

Choose an integer $s\ge1$ with $h=s^2\le K$. Here $s$ sets the
window width and $\delta>0$ is the slack in the thin product
of Appendix~\ref{full:arithmetic}. Consider a file with $k$ records
on $n_1$ positions and with opposite dimension $p'$, so both
dimensions are at least $h$. Assume $k\le p'$, the masks are
laminar and the maximum incidence is at most $w$.

\begin{lemma}\label{win:one}
The sum of all products in this file can be formed in
\[
  O\!\left(h^\delta p'
       \big((1+w/s)n_1+s k\big)\right)
\]
operations, including the construction of the order and all lists.
\end{lemma}
\begin{proof}
Scan each mask to compute its size. Sort its identifier by size
using counts at $0,\ldots,n_1$, prefix sums and a stable scatter.
Starting from the identity order, for each mask in that order
stably place the nonmembers first and the members last, using
one membership bit as key. At its step
the mask becomes an interval. By size and laminarity every
previous nonempty mask is either contained in it or disjoint
from it, so the previous interval survives. An empty mask has
no condition and repeated masks cause no problem. At each
pass keep both the new position $\pi(i)$ of every original
axis $i$ and the inverse, by scattering the old names into
their new positions. These operations take $O((k+1)n_1)$.
The program has no need to test laminarity.

Use $\lfloor n_1/h\rfloor+1$ consecutive blocks of height $h$,
numbered from zero, retaining the last even when it has no valid
positions. For block $H$ list, in identifier order, the $k_H$
masks meeting a valid position of the block. Test each mask
on offsets $0\le a<h$, counting a hit only if $Hh+a<n_1$
and $\pi^{-1}(Hh+a)$ is marked. Since the total padded height
is at most $2n_1$, the lists take $O((k+1)n_1)$ work.

Here a mask meeting several positions in the block still gives
just one identifier. In the row case let $\nu_d$ be the identifier at position $d$ of
this list. For $a<h$, $d<k_H$ and $j<p'$ form the two arrays
\[
    X_{ad}=x_{\nu_d,\pi^{-1}(Hh+a)},\qquad
    Y_{dj}=y_{\nu_d,j}.
\]
On unused rows of $X$ the inverse may return its default zero
address. The corresponding output rows will be discarded.
In block $H$ output row
$a$ of $XY$ for the original axis with $\pi(i)=Hh+a<n_1$.
Each omitted identifier has zero first factor on this axis.
Every retained identifier occurs once, giving exactly its file's
sum at $(i,j)$. A final pass uses quotient and remainder of
$\pi(i)$ by $h$ to recover this entry. For a column file,
interchange factors and transpose the coordinates.

Partition the inner width into $\lfloor k_H/s\rfloor+1$ pieces
of width $s$ and the output width into $\lfloor p'/h\rfloor+1$
pieces of width $h$, extending missing entries by zero. Each
piece calls for an $s^2\times s$ by $s\times s^2$ product. This
costs $O(h^{2+\delta})$ by Section~\ref{ar:execute}, since
$\lceil\sqrt h\rceil=s$. Add these products over the inner
pieces. Each true contraction index is used once per output
cell and all extra terms vanish. The cost per block is
\[
 O\!\left((1+k_H/s)(1+p'/h)h^{2+\delta}\right)
      =O\!\left(h^\delta p'(h+s k_H)\right),
\]
using $p'\ge h$ and $h=s^2$. This covers constructing $X,Y$,
since $hk_H+k_H p'\le 2k_H p'$, as well as the $O(h^2)$
copies and additions per piece and the final output pass.
The estimate holds also for zero $k_H$.

An interval of length $a$ meets at most $2+a/h$ blocks, by
charging each complete interior block $h$ positions. Double
count membership using the lists of \eqref{eq:pending-full} to get
\[
                \sum_H k_H\le 2k+\frac1h\sum_\nu |A_\nu|
                   \le 2k+\frac{w n_1}h.
\]
Thus $\sum_H(h+s k_H)\le 2n_1+2sk+(w/s)n_1$.
Also $(k+1)n_1\le 2p'n_1$, so the bound includes every pass.
\end{proof}

Apply the lemma to each of the four files, add their sums to
$D^0$ at the corresponding cells and clear them. Equation
\eqref{eq:pending-full} proves equality of every raw cell, hence
also of every exposed cell and query. The direction arrays do
not change at this step.

\subsection{The schedule and the actual adaptive execution}\label{win:schedule}

Give each instruction a nondecreasing integer timestamp $t\ge0$.
Its window is $\lfloor\max(0,t-1)/s\rfloor$. Before an instruction
whose window differs from the stored number, settle the four
files and change the number directly to the new value. Start at
zero and settle once at the end. The last step can deliver the
exposed rectangle by a pass over its cells. A client that needs
only the intermediate access of \eqref{eq:five} can stop earlier.

\begin{proposition}\label{win:adaptive}
Take $q$ to be an upper bound for the last window number,
interpreted as zero for an empty stream. Suppose in each
window and each file the masks are laminar, there are at most
$p'$ records ($W'$ for a row file, $K$ for a column file),
and at a fixed timestamp a position is in at most $c$ of the
masks of that file. Put $\ell$ equal to the number of
instructions, $f$ to the number of set transfers and $a,b$ to the
counts of row and column pair transfers. Write
\[
           P=\ell+(K+W')f+W'a+Kb.
\]
For any finite legal adaptive sequence the numerical work
including initialization and final delivery is
\begin{equation}\label{eq:windcost}
 O\!\left(h^\delta
   ((q+1)(2c+2)KW'+s(K+W')f)
                    +(1+2cs)P\right).
\end{equation}
The cost of the program issuing the instructions is added on the
states actually visited.
\end{proposition}
\begin{proof}
A window contains at most $s+1$ integer timestamps. Distinct
records always arise from distinct instructions, even when their
masks coincide. Thus a list in any prefix has length at most
$c(s+1)\le2cs$. The read and update costs of
Section~\ref{win:board} sum to the last term of
\eqref{eq:windcost}. There are at most $q$ changes of window,
even if some numbers are skipped. Use Lemma~\ref{win:one}
with $w=2cs$ at each change and at the end. Each set transfer
pays the term linear in the number of records exactly once.
A pass over directions and all final cells with empty lists
costs $O(KW')$. This gives the bound, including an empty stream.

For precision, a client is a fixed program that produces the
next instruction and its new private state from the iteration
number, the private state and the previous answer. In a reference
execution update the rectangle directly by the specified mixes
and shears, treating transfers as identities, and keep the same
direction updates to state legality. Require the hypotheses on
this trajectory. Compare with the execution using the four files.
Initially the iteration number and private state agree and the
previous answer is the zero tuple. If these three quantities
agree, the same code
on them produces the same next state and instruction at the same
client cost. A window change alters neither the exposed entries
nor the directions, hence preserves legality. The direction
calculation and \eqref{eq:pending-full} give the same update
and \eqref{eq:five} gives the same answer as direct evaluation.
This proves the induction for every prefix, including any
stopping test. It uses equality only on the indicated ranges.
Initialization writes the unit directions in $O(K+W')$ and
can copy the base in $O(KW')$. For an intervening inspection of
a frozen view compare the individual reads with those of the
direct execution. The reader sees the same values, so that the
same branch is taken at each test. Here charge the inspection
at its actual read price, including any local table factor.
The direct execution supplies a trajectory for the proof. The
program needs neither the future instructions nor the future
number of windows.
\end{proof}

\paragraph{Capping time by the transfer count.}
In the movement of Section~\ref{dc:transfer} suppose the original
time is nondecreasing and at most $\tau$, the masks of each
file are laminar over the whole execution, intersecting masks
in one file have strictly increasing times, and
\[
  \ell\le8\tau W',\qquad f\le K,\qquad a\le2K,\quad b\le2W'.
\]
Use as timestamp the minimum of the original time and the count
of preceding set transfers. It is nondecreasing and strictly
increases between two intersecting transfers in the same file,
since both arguments do so. It does not enter the arithmetic of
the client. Thus $c=1$, the width condition follows from
$f\le K$, the last number is at most
$\lfloor\min(K,\tau)/s\rfloor$, and $P\le\ell+6KW'$.
To see both estimates after substitution in \eqref{eq:windcost},
divide by $h^\delta KW'$. Up to a constant the result is at most
\[
    s+\lfloor\min(K,\tau)/s\rfloor+s\tau/K.
\]
Here $s\tau/K\le\tau/s$ since $s^2\le K$, and also
$s\tau/K<\lfloor s\tau/K\rfloor+1$. We obtain
\begin{equation}\label{eq:portions-full}
 O\!\left(h^\delta KW'\min\left\{
 s+\left\lfloor\tfrac{\tau}{s}\right\rfloor,\
 s+\left\lfloor\tfrac K s\right\rfloor+
   \left\lfloor\tfrac{s\tau}K\right\rfloor+1\right\}\right).
\end{equation}
Rounding losses in the first expression are absorbed by $s\ge1$.

\roomforproof{32}
\subsection{Sampling the same computation}\label{win:sample}
The following specialization uses no bound on $\ell$ or $\tau$
in the expense. The only slots of the specification are updates
and idle queries whose replies are discarded. The client may use
inspections between runs of these slots. At an original slot $j$
let $F_j$ count all preceding set transfers, let $t_j$ be its
original time, and put
\[
       q_j=\left\lfloor\frac{\max(0,\min(t_j,F_j)-1)}{s}
                 \right\rfloor ,\qquad q_{-1}=0.
\]
Require a visit at every update and every slot with
$q_j\ne q_{j-1}$, even if idle. The latter slots number at most
$\lfloor f/s\rfloor$, since $q_j$ is nondecreasing. No list of
future instructions or of their times is an input.

For each run the client provides a covering list in original order
with no duplicate visits. Keep the count and the current window.
At each listed address form the command, compute the capped window
from the original time and the count, and compare with the stored
window. Execute at the required slots, updating the count after
each set transfer. Skip any other listed address. Indeed all
unlisted addresses in the gap since the preceding visit were idle
and made no window change. Induction over the gap gives equality
of the count, window, directions, lists and base array with the
full specification. Thus at the visit the count is exactly $F_j$
and the stored window is $q_{j-1}$. The decision and, when
required, the operation now agree as well. This proves equality
also at the end of each run, including empty runs, and hence
at all intervening inspections. On a surplus visit the command
is idle and the window is unchanged. Testing these two facts
uses only its tag, timestamp and the two counters. In particular
the discarded answer need never be computed. On an idle slot
with a change of window we still pay for the settlement and
can pay even for the evaluation of the answer. Finding the
lists, constructing the commands and making external inspections
are charged to the issuer, as detailed in Appendix~\ref{full:clock}.

Retain the bounds on $f,a,b$ and the mask and order hypotheses.
Write $A_0$ for the number of required slots and $A_1$ for the
number of visits. The retained instructions have unchanged capped
times, so in \eqref{eq:windcost} take $\ell=A_0$ and
$q\le K/s$. Equivalently charge each nonempty file to its
settlement slot or final delivery, and each instruction its
own local work. Every settlement is retained. Only local work
at omitted slots disappears. Extra tests cost $O(A_1)$.
When $A_0=O(KW')$ and $s=\lfloor\sqrt K\rfloor$, the inequalities
$s\le\sqrt K< s+1\le 2s$ give $K/s\le 2\sqrt K$ and a total of
\[
                  O(K^{3/2+\delta}W'+A_1).
\]
The charges are nonnegative, so disjoint sets of slots drawn
from different runs of this one execution can be paid from
the same sum, with final delivery charged once. In particular a
surplus test incurs no factor $s$.
\clearpage
\addtocontents{toc}{\protect\tocdivision{The dictionary, event times and saved branches}}
\section{The exchange dictionary and its price movements}\label{full:dictionary}

A price query has many possible answers in terms of actual pairs. We
maintain a linear description of all the answers at equality, while
retaining the larger family of all attainable costs. This is needed
when a price change makes a previously strict inequality tight.
There are three distinct trees in this argument. The numerical cuts
give upper bounds on the displacements. The positive branches group
coordinates of the exchange matrix. Finally, the parent forest in one
search describes which exposed directions have already been tested.
Only the second tree survives as a dictionary after the search.

We give the algebraic representation first, then construct its
operations. In particular we will account separately for changing
the physical matrix, finding which changes to make, and updating
the representation when several branches disappear at once.
All sets of formal coefficients, spans over extension fields, and
minima over unknown supports below are used to prove properties
of the array algorithm.

\paragraph{How the parts of the construction fit together.}
\begin{enumerate}
\item A basis change is a test for a nonzero scalar. To combine
partial tests without losing cancellations we keep the possible
exposed coefficients, introduced in Section~\ref{dc:exposure}.
At equality a whole part presents only one pivot and a choice of
tips (Definition~\ref{dc:static}).
\item A source tests which axes can be exposed while its price
falls. Theorem~\ref{dc:partition} gives the subspaces of these
directions. The scan in Section~\ref{dc:scan} finds them with
constant support per direction. Choosing one pivot per full
group turns the subspaces into coordinate directions.
\item One can now move to the first new equality or the first
expiring branch. The directions that remain visible at this
event certify exactness of a scalar readout
(Lemmas~\ref{dc:survive} and~\ref{dc:read}).
Example~\ref{dc:tiny} follows two such steps. Section~\ref{dc:probe}
uses a single source to test all singleton sites together.
This suffices for the mathematical algorithm.
\item To pay for many successive events, separate the changing
table from the search. Sections~\ref{dc:transfer}
and~\ref{dc:schedule} describe its updates. Sections~\ref{dc:events}
through~\ref{dc:controller} show how to issue the searches without
rereading the entire rectangle.
\item In rule~3 even a linear scan of the axes per event can be
too expensive. Starting in Section~\ref{dc:local} we maintain
the results of unaffected searches and bound the total size of
the changes. Theorem~\ref{dc:time} gives the three resulting
movement bounds in the dimensions used for the outer algorithm.
\end{enumerate}

\subsection{Physical axes and a complete set of exchange tests}\label{dc:physical}

\paragraph{Local notation and signs.}
Fix a pass and let $(B,I)$ be the present basis of the extended
matrix, in the notation of Section~\ref{wt:invariant}. Write $g$ for
the working costs, including any marks on private labels. If the
number of physical row axes is $m$ and the total number of axes is
$n$, we use local dimensions $m,n$ in this chapter. Bounds containing
$m,n$ may be read with padding to $m\ge1$ and $n\ge m$.
The row count before adding any dummy axes will be denoted by $r_0$.
Signs of sides are integers, $+1$ for rows and $-1$ for columns,
even over a field of characteristic two. All matrix entries, on the
other hand, are in the input field $F$.

A real pair in this chapter means a pair label of the pass,
including a private label. The gate pairs added below have a
different role. For $p_0$ real labels there are $2p_0$ such axes.
The basis contains $2|B|+|I|=r_0$ columns. List the columns of
the selected pairs first, then the units $e_i$, $i\in I$, in a
square matrix $D_B$. Write $D_{\bar B}$ for the unselected pair
columns. With $C=D_B^{-1}D_{\bar B}$, set
\[
        K=\begin{pmatrix}0&C\\-C^{\mathsf T}&0\end{pmatrix}.
\]
An entry joining distinct axes is called a contact if it is nonzero.
For the moment omit the dummy axes. For a set of pair labels $L$
write $\operatorname{ax}(L)$ for their axes, two per label. When a
list is required, take the labels in their given order and the
two axes in their order within the pair, except where an
orientation is specified. Denote by $x_i$ the row
of the singleton $i$. A test for changing $B$ to $J$ and losing
$X\subseteq I$ uses precisely the support
\[
        \operatorname{ax}(B\mathbin{\triangle}J)\ \cup\ \{x_i:i\in X\}.
\]
Its principal submatrix of $K$ is regular if and only if
$(J,I\setminus X)$ is a basis. Indeed, quotienting by the common
basis columns leaves the rectangle of incoming columns on the
outgoing rows. This rectangle $N$ must be square and invertible.
The kernel of the alternating matrix with upper-right block $N$ is
$\ker N^{\mathsf T}\oplus\ker N$, which proves the equivalence
also for unequal side counts. An empty square is regular.

The two original axis fees of a real pair $a$ sum to
$-2g_a$ on a selected pair and $2g_a$ on an unselected pair.
The singleton fee is $-2\lambda_i$. Thus the sum $w(S)$ of original
fees on the above support is
\[
       2\{g(J)-g(B)-\lambda(X)\}.
\]
The axes are named relative to the last choice of basis. The
fees refer to the \emph{current} charges and singleton prices.
After the temporary adjustment, motion preserves the fee of each
choice of whole underlying pairs. This includes whole dummy pairs
up to the gate reset. The two prices of a flat pair can move in
opposite directions. When the mate of a singleton gate alone is
prescribed as an external axis, use its price at the time of the
test. Changes of coordinates inside a part can
mix labels, but a real choice continues to refer to a set of
these original pairs. A minor in the new coordinates alone need
not identify that choice.

\paragraph{Entrance procedure.}
Here is the initial construction from \eqref{wt:minor}, with the
charges raised to the new unmarked $g$. There are $r_0>0$ rows.
For each pair choose a row $k$ of maximum $\lambda_k$ amongst rows
where at least one leg is nonzero, using the last in physical scan order in
case of a tie. For a zero pair take row zero. Swap the
two columns if the first entry in row $k$ is zero. If the resulting
row is $(a,b)$ and a general row is $(u,v)$, replace the latter by
\[
          (u/a,\ v-bu/a)
\]
using divisor one for $a=0$. This divisor convention is needed only
for a zero pair. With $\bar a$ the chosen divisor, the inverse
on a row sends $(s,t)$ to $(\bar a s,t+bs)$, followed by undoing
the swap if needed. A candidate basis uses either both columns
of the pair or neither. Its regularity is therefore unchanged,
including with any prescribed singleton set. For pair $j$ assign
column fees
$2\lambda_k,2g_j-2\lambda_k$. Give row $i$ the fee $-2\lambda_i$.
Every nonzero in the first column has nonnegative sum of fees by
maximality of $\lambda_k$. A nonzero in row $i$ of the second column
implies a nonzero original minor on $k,i$, since for $a\ne0$
multiplying this entry by $a$ gives $av-bu$, and a swap only
reverses the minor's sign. In particular $i\ne k$. Hence
$g_j\ge\lambda_k+\lambda_i+d(k,i)\ge\lambda_k+\lambda_i$,
which gives a nonnegative fee sum for this column too.
The preliminary normalization, fee tables and the mask of contacts of fee sum zero
take $O(n(r_0+1))$ elementary operations. Each cell needs only a
constant number of operations after the row scan for its pair.

Keep just the entries of fee sum zero in a copy of this matrix.
Use the cube-root procedure of Proposition~\ref{ord:calls},
starting at the unit basis with the full cutoff $r_0$. This
is an ordinary array with $r_0$ rows and $p_0$ pair labels,
including all private labels. In \eqref{ord:rate} we may set
$M=r_0$ and $N=r_0+2p_0$ locally for this call. Its cost for
fixed exponent slack $0<\delta\le1/2$ is
\[
 O_{F,\delta}\bigl((r_0+2p_0) r_0^{5/3+\delta} L(r_0+2p_0)^2\bigr).
\]
To see exactly what it returns, fix a choice $J$ of pairs and a
set $X$ of rows of size $2|J|$. Completing by all units outside
$X$ tests the square on rows $X$ and pair columns $\operatorname{ax}(J)$, by
expansion along the units. In the full normalized matrix the sum
of the \emph{entry fees} in each nonzero determinant term is
$2g(J)-2\lambda(X)$, since it uses each row and column once.
Each fee in such a term is nonnegative. At sum zero all nonzero terms
survive in the copy. At any other sum no term of the copy is
nonzero. Consequently the two conditions
for a basis of the copy, namely the size condition and a nonzero
minor, are equivalent to the original basis condition and a tie.
Every independent collection of pairs has a completion by units.
Indeed, while its span is proper, some unit lies outside the
span, since the units span the ambient space. Consequently
maximizing $|J|$ in the copy maximizes $|X|=2|J|$ over the ties.
By Lemma~\ref{wt:tie} the resulting basis is feasible and no
further positive removal is possible at these prices.
A cancellation at fee sum zero has the same outcome in both
matrices.

Return to the full normalized matrix and compute coordinates in
the selected basis, using an inverse and a product with a wide
rectangle. Each selected column becomes a row axis of fee equal
to the negative of its former column fee. Retained units keep their
row fees. The contact condition holds in the resulting chart.
In fact the selected basis in the full matrix, augmented with
the retained units of column fees $2\lambda_i$, has total column
fee equal to the sum of $2\lambda_i$ over all rows. Every nonzero
basis determinant has column fee at least that sum, by expansion
in original rows. A nonzero coordinate allows one basis column
to be replaced with the incoming column. The latter's fee must
therefore be at least the outgoing column's fee. This proves the
claim. All fees are even at this point. Compute the inverse
by attaching an identity of width $r_0$ to the selected
square basis and collecting the transformed rows in pivot
order as in Section~\ref{app:elim}. The accompanying product
with all normalized columns has at most $2p_0$ output
columns. By Lemma~\ref{ar:panel}, using common width
$2r_0+2p_0$ and the first bound of \eqref{ar:matcost},
both computations together take
$O_{F,\delta}((r_0+2p_0) r_0^{5/4+\delta})$ work.
The remaining address and rectangular writes use
$O((n+r_0+1)(r_0+1))$ work.

\paragraph{Gate pairs.}
Append a zero row $g_i^{\circ}$ for each retained singleton and
regard $(x_i,g_i^{\circ})$ as a pair of rows. The new row, called
the gate, is the pivot of this pair. It has fee zero, and has no
contact in the rectangle. An external source has contact one to
each gate and zero to the other axes. In the physical layout the
row pairs of selected real labels come first, then these singleton
pairs, then the real column pairs. Both legs are contiguous and
the second is the initial pivot. Scanning the selection and
singleton flags once gives the lists in that order and the
inverse array mapping a surviving singleton to its even offset
within the grid. With these $p_0$ real pairs the axis count is
$2p_0+2|I|$ and the row count is $r_0+|I|$.
In a tie test on the real parts we omit the auxiliary pairs
and adjoin just the prescribed singleton rows as external axes.
For a price query the gates participate as complete pairs.
The role of this distinction is proved in Section~\ref{dc:probe}.

\subsection{Exposure, contraction and signed coefficients}\label{dc:exposure}

We record the identities used throughout this chapter. They also
specify the sign of a scalar returned by a branch when no axis
is exposed. Give each finite coordinate set a fixed order. The
exterior algebra has one basis vector $e_U$ for each subset $U$,
with $e_\varnothing=1$. For a list $U=(i_1,\ldots,i_d)$ write
$e_U=e_{i_1}\wedge\cdots\wedge e_{i_d}$ in the indicated order.
This differs from the subset convention by the sorting sign and
is zero for a repeated index.
Multiplication gives zero for intersecting sets and otherwise gives
the vector of the union times the sign for sorting the concatenation.
This multiplication is associative because sorting a concatenation
in stages has the same total sign. Linear maps act on words by
replacing each vector and multiplying the images in order.
This is well defined by multilinearity, cancellation of terms
containing a repeated vector and antisymmetry. Denote this action
for a map $T$ by $\Lambda T$. The coefficient on $J$ in
$(\Lambda T)e_U$ for $|J|=|U|$ is $\det T[J,U]$, by expansion.

For an alternating form $A$ and an even list of vectors $v$, let
$\operatorname{pf}_A(v)$ be the sum over perfect matchings of the
product of the values $A(v_i,v_j)$, with sign given by moving
the matched positions into adjacent ordered pairs. Reversing one
edge changes both signs. Reordering the pairs has even sign.
Take the empty value to be one and the value on an odd list
to be zero. With two equal vectors, the terms matching them
vanish and switching their partners cancels the others. Hence
the function is alternating multilinear in all characteristics.
Under a square change of the list it is multiplied by the
determinant, by multilinear expansion. For a matrix $A$ write
$\operatorname{pf}A[U]$ for its value on the unit vectors in list
order. In characteristic two we still require $A(v,v)=0$ for
every $v$, equivalently skew symmetry with zero diagonal.
If an entry is nonzero, use its two axes to subtract multiples
from the other axes, clearing the two cross rows and columns.
This splits off a regular alternating block of order two. Iterating
gives such blocks and a zero block. The Pfaffian factors on a
direct sum of even lists, proving that its nonvanishing is
equivalent to regularity. The same reduction proves that alternating
rank is even.

These identities let us test regularity in the proof by a single
scalar. The algorithm never uses a Pfaffian as an elementary
operation. To retain some positions for subsequent matches, use
the following rule.

For a subset $J$ of positions $1,\ldots,d$ in a word let
$\epsilon(J)$ be the sign of the stable rearrangement placing
its complement first. Define
\[
 {\cal C}_A(v_1\wedge\cdots\wedge v_d)
  =\sum_{\substack{J\subseteq[d]\\d-|J|\ {\rm even}}}
      \epsilon(J)\operatorname{pf}_A(v_{[d]\setminus J})
               \bigwedge_{j\in J}v_j .
\]
This expression is alternating. For equal arguments, terms in
which both are matched or both retained vanish. Terms in which
one is retained cancel with those obtained by interchanging the
positions. Hence the formula defines a linear operator and applies
in arbitrary coordinates. Write $[1]$ for extraction of the
constant coefficient. Then
\begin{align*}
 {\cal C}_A\,\Lambda T
   &=\Lambda T\,{\cal C}_{T^{\mathsf T}AT},&
 {\cal C}_{A+B}&={\cal C}_B\,{\cal C}_A .
\end{align*}
The first identity is substitution. For the second, color the edges
of a partial matching by $A$ or $B$ and separate the two lists
of matched pairs. The sorting signs multiply to the single
sorting sign since pairs pass each other evenly. There is no
multiplicity and no division by a factorial. In particular the
identities do not require an infinite field.

\paragraph{Meaning of a branch.}
For a fixed real choice inside one part let $U$ be its original
word of axes, $A$ the internal alternating matrix on the original
axes, and $T$ the map taking original vectors to their outward
coordinates. Its \emph{full response} is
\[
       X(U)=(\Lambda T){\cal C}_A e_U .
\]
The coefficient on an ordered set $J$ of outward axes equals
\[
 \sum_{\substack{L\subseteq U\\ |L|=|J|}}
   \epsilon(L)\operatorname{pf}A[U\setminus L]\det T[J,L].
\]
The sign is worth specifying when a scalar and a two-axis term
coexist. On adjoining $|J|$ external tests with contact columns
$T[J,U]^{\mathsf T}$ and no mutual contacts, the Pfaffian of
the enlarged form equals the displayed coefficient times
$(-1)^{\binom{|J|}{2}}$. Indeed, pair the remaining $L$ to the
external list. Moving each test next to its partner takes
$\binom{|J|}{2}$ transpositions in the identity order, and the
other orders give the determinant. If $|J|$ and $|U|$ differ in
parity, both sides vanish.

\paragraph{The input, output and odd cofactors.}
First work before changing coordinates, so $T=I$. For a word
$U$ of even length with distinct axes, write $f_U,z_U$ for the
columns of values of two functionals on the ordered word.
Define $R_U f$, zero off $U$, by
\[
 z^{\mathsf T}R_U f
  =\operatorname{pf}\begin{pmatrix}
         0&f_U^{\mathsf T}&0\\
         -f_U&A[U]&z_U\\
         0&-z_U^{\mathsf T}&0
       \end{pmatrix}.
\]
The form $A$ is implicit in $R_U$. The right side is linear in
$z$ and uses just these coordinates, so it determines the vector.
It evaluates the degree-two component of $\mathcal C_A e_U$
on the covectors $f,z$ in that order. Indeed, moving the input
past the even word leaves $-f_U$ as the first test column.
Its sign cancels the preceding factor at $|J|=2$, and
multilinearity extends the formula from coordinate tests to
arbitrary $f,z$.
For the single pair $h,u$ this gives
$f(h)z(u)-f(u)z(h)$. Reversing the order of a chosen pair changes
the sign of its \emph{entire} response, including the scalar.
Thus either physical enumeration of a pair is usable. Throughout
the displayed response formulas the pivot comes first.

To verify the odd cofactor rule explicitly, call the leading
odd block of this display $H$. Number its positions
$0,1,\ldots,|U|$ and put
\[
    b_j=(-1)^j\operatorname{pf}H[\text{all positions except }j] .
\]
For an arbitrary final column $v$ the bordered Pfaffian is
$\sum_j v_j b_j$, by moving the partner of the last position
through $|U|-j$ positions. Thus $b_0=\operatorname{pf}A[U]$
and the remaining entries are $(R_U f)_U$. Taking $v$ to be
each column of $H$ gives zero by repeated arguments, hence
$Hb=0$. When $b\ne0$, deletion of some one coordinate gives a
regular submatrix, so $\ker H$ is precisely the line $Fb$.
For $b=0$ we use only the kernel equation. The map
$f\mapsto R_U f$ is linear and alternating, since $z=f$ makes
the first and last rows opposite. This holds for singular
$A[U]$ as well.

For a general map $T$ the degree-two component of the
outward response tested by $f,z$ is therefore
\[
           (T^{\mathsf T}z)^{\mathsf T}R_U(T^{\mathsf T}f).
\]
In particular the input matrix and its kernel are in the old
coordinates. The vector tested in the new ones is
$T R_U(T^{\mathsf T}f)$. No inverse of a selected principal
submatrix is needed to define it.

Suppose several children are combined. Let $A_0$ be the direct
sum of their internal forms and $T$ the direct sum of their
coordinate maps. Let $K_0$ be the interchild contacts in those
coordinates, zero on the child diagonal blocks. Their combined
form on the old labels is $A_0+T^{\mathsf T}K_0 T$. Thus
\[
 (\Lambda T){\cal C}_{A_0+T^{\mathsf T}K_0 T} e_U
    ={\cal C}_{K_0}\bigwedge_X X(U_X),
\]
where the product uses child order. On the left $e_U$ denotes
the concatenated original words. The identity follows from the
two operator formulas and the absence of cross edges in $A_0$.
The final coordinate map of the parent acts on the right hand
side by its exterior action. At the root take the constant
coefficient. More explicitly, let $D$ be a fixed list of external
axes (for example, prescribed singleton rows), and let $K_*$ be
the alternating form including the root contacts, the external
rows and any mutual contacts of these axes. With the external
list last, the full scalar test is
\[
        [1]\,\mathcal C_{K_*}
       \bigl(X_1\wedge\cdots\wedge X_b\wedge e_D\bigr).
\]
A prescribed external singleton enters as a single axis. It has
no empty alternative. Reordering odd external legs can change
the overall sign, which is fixed by the displayed order in each
calculation. Induction on the tree, starting at its leaves,
identifies this scalar with the Pfaffian on the same original
support in the corresponding leaf matrix. No intermediate word
has to be regular.

\subsection{The dictionary invariant}\label{dc:records}

A part has an axis set $E$ partitioned into a pivot $h$ and
a nonempty set of tips. Use the same letters for coordinate
indices and unit vectors. Its outward price is $p_i$ and its
side sign is $\sigma_i\in\{1,-1\}$. Put $p(U)=\sum_{i\in U}p_i$
and define $\sigma(U)$ likewise. In addition to its fee $w$
a real word has a side difference $b$, the sum of the signs
of its original axes. Both sums are additive over the words
of disjoint children. For a compulsory external axis use its
assigned price and sign. A grade is the ordered pair
$(p_i,\sigma_i)$ of integers.
At the root different parts have disjoint coordinates. A nonzero
root contact joins opposite sides with $p_i+p_j\ge0$. A source
of price $p_s$ is joined only to the opposite side and only when
$p_s+p_i\ge0$. Contacts within a displayed part are set to zero
in the root table. They have already been taken into account in
the response. All prices in an individual part have one parity.
Different parts may have different parities.

\begin{definition}[Exposed coefficients]\label{dc:static}
For every real choice in a part we require the following data and
properties.
\begin{enumerate}
\item A full response $X$, supported in that part, has even degree
in every term. For each nonzero coefficient $X_U$,
\[
        p(U)\le w,\qquad \sigma(U)=b .
\]
Its equality response $Y$ keeps precisely the terms of $X$ with
$p(U)=w$. The empty choice has $X=Y=1$ and $w=b=0$.
\item The span of the equality responses is
\[
        F\,1\ \oplus\
        \operatorname{span}\{h\wedge e_i:i\in E,\ i\ne h\}.
\]
In particular $Y=d+h\wedge v$, with $v$ in the tip space.
\item A flat part of length zero allows the empty choice or a
single tip $i$ with word $h,e_i$. Its full response on that
choice is $h\wedge e_i$, its fee is $p_h+p_i$, and its side
difference is $\sigma_h+\sigma_i$. At a positive part the
record stores a partition of $E$ into children, each with its
own dictionary at its inner boundary, an interchild form $K_0$
zero on every child block, a shear vector $\alpha$
and a positive integer length $l$. If the prices immediately
inside are $a_i$, its prices outside are
\[
       p_h=a_h+l,\qquad p_i=a_i-l\quad(i\ne h).
\]
The interchild contacts join opposite signs at nonnegative
inner price sum. A nonzero $\alpha_i$ requires
$i\ne h$, $\sigma_i=\sigma_h$ and $a_i\ge a_h$.
For every choice of child responses the full parent response is
\[
      X=(\Lambda T){\cal C}_{K_0}\bigwedge_j X_j ,
      \qquad T e_i=e_i+\alpha_i e_h,\quad \alpha_h=0 .
\]
Choices are indexed by tuples of child choices, even when
several tuples give the same vector. Their $w,b$ are summed
componentwise. The first two requirements hold for the same
full responses and every positive integer length, with the
prices given above. The tree has finite height. A record of
positive length can have just one child.
\end{enumerate}
\end{definition}

At entrance all parts are flat pairs. The fee, side and parity
conditions follow from the construction, and their responses
$1,h\wedge e_i$ give both properties directly. In an ordinary
exchange the leaves continue to refer to original pairs. At a
temporary cut the available words of a flat part with several
tips may instead be the atoms of the exposed problem. Their
use as tests for real choices under the cut will require a
separate argument in Section~\ref{rs:defer}.

If $Y=d+h\wedge v$ then each nonzero coordinate of $v$ has
grade $(w-p_h,b-\sigma_h)$. A nonzero scalar requires $w=b=0$.
All parts used here have even $b$ on every choice.
If child labels are reordered, their even lengths imply no sign
change. All contacts are evaluated in the order specified in
Section~\ref{dc:exposure}, including at intermediate grades.

\begin{lemma}[Equality substitution]\label{dc:ports}
Fix external legs $D$ and their contacts at legal prices.
For disjoint parts used once each, put $w_*=\sum_j w_j+p(D)$.
A nonzero coefficient on $U$ after contraction requires
$p(U)\le w_*$. If $p(U)=w_*$, that coefficient is unchanged
when we replace the full responses by the equality responses
and keep only contacts of price sum zero. In particular the
scalar test at $w_*=0$ has this property.

For fixed values of $w,b$, the equality responses of a part
with those values have the same span as the eligible words
$h\wedge e_i$ and the eligible empty word. Eligibility means
having price sum $w$ and side sum $b$. In either direction a
nonzero equality test has a nonzero realization after this
substitution, with the same sums in each part.
\end{lemma}
\begin{proof}
In a nonzero term let $U_j$ be the set exposed by part $j$,
and let $P$ be the subsequent partial matching on the union
of these sets and $D$. The exact accounting is
\[
 w_*-p(U)=
   \sum_j\bigl(w_j-p(U_j)\bigr)
       +\sum_{\{i,k\}\in P}(p_i+p_k).
\]
Both sums have nonnegative terms. Equality requires every
summand to vanish. The corresponding identity for sides gives
$\sigma(U)=\sum_j b_j+\sigma(D)$ because all matched signs
cancel. For the price assertion alone, no sign condition on
$D$ is needed, provided each contact involving $D$ still has
nonnegative price sum. We have used already summed coefficients
inside each child and assumed nothing about uncancelled
matchings there.

The exterior basis is partitioned by the two integer sums.
Project the span equality of Definition~\ref{dc:static} to one
such coordinate block. On either side a generator outside this
block becomes zero and one inside the block is unchanged. This
proves the assertion for each prescribed $w,b$, also if there
are no eligible words. For example, to isolate a tip direction
$u=\sum_S a_S v_S$ of the required grade, use
\[
 h\wedge u=\sum_S a_S(d_S+h\wedge v_S)
                 -\biggl(\sum_S a_S d_S\biggr)1 .
\]
If the subtraction is needed the empty support has exactly the
two required integer sums. With all other choices fixed, the
outside test is a linear functional on this expression. A nonzero
sum has a nonzero term. Iterating one part at a time proves the
assertion, including preservation of a prescribed singleton set.
For a scalar $d$ and a direction $v$ one may equivalently place
two adjacent axes $h,\xi$ with internal entry $d$ and external
contacts of $\xi$ given by $v$. Pairing the two axes internally
contributes $d$ with positive sign. Every other contributing
term exposes them both in the order $h,\xi$. This explains the
precise data passed to the ordinary selection and recovery procedures.
\end{proof}

\paragraph{What is actually stored.}
The coefficients $X,Y$ are used in the proof only. A root program
stores the split into sides, pivot address for each axis, prices,
a source row and the row-by-column contact table. Each axis also
has a stack with current length and height. At a push the saved
cell consists of the old length, old pivot, scalar $\alpha_i$,
a handle designating the child table, and three prefix sums.
They sum the saved lengths, lengths for which this axis was a
pivot, and scalars respectively. With a prefix starting at zero,
one push reads the last triple and adds
$(l_i,l_i{\bf1}\{i=h_{\rm old}\},\alpha_i)$. Each pop restores
the saved length and decrements height. Resizing changes only
the length. While an outer part is present its child data remain
unchanged. The handle denotes the matrix required at the child
boundary. Section~\ref{dc:transfer} will implement this requirement
without copying that matrix on every push. The stationary and
moving representations need not have the same number of records.
In particular a nontrivial shear may create a one-child record in
a moving stack.
\subsection{The decomposition for a single source}\label{dc:split}

At a fixed time erase all strict contacts. Write $A$ for the resulting
alternating matrix and $c^{\mathsf T}$ for the remaining source row.
For this subsection the parts $E_b=Fh_b\oplus U_b$ are vector
spaces with a specified coordinate basis, with
$U_b=\langle u_{b1},\dots,u_{bd_b}\rangle$ and $d_b\ge1$.
The same symbol denotes the index set of a part when it occurs
as a subscript. The block of $A$ on a part is zero. For a set $G$
of parts write $E_G=\bigoplus_{b\in G}E_b$.
An allowed choice $Q$ uses at most one word $(h_b,u_{bj})$
in each part. Identify $Q$ with the list of these words in
part order, or with the set of their candidate indices $(b,j)$.
Swapping two words of length two has even sign. Use the odd
cofactors of Section~\ref{dc:exposure} with form $A$ to put
\[
             W=\operatorname{span}_F\{R_Qc:Q\text{ allowed}\}.
\]
In particular $R_\varnothing c=0$. For this subsection $W$
denotes a vector space. A shared pivot occurs at most once in
a list, even when it has many possible partners. The elements
of $W$ are arbitrary linear combinations of these responses.
An individual vector in the span may require several choices.

\begin{theorem}[One-source decomposition]\label{dc:partition}
The parts admit the following partition. There are dark parts $N$,
parts $D$ reached only at their pivot, and disjoint nonempty groups
$G$ of the remaining parts, called full groups, with nonzero
functionals $f_G^{\mathsf T}$ on $E_G$. Then
\[
       W=\bigoplus_{b\in D} Fh_b\ \oplus\
         \bigoplus_G H_G,\qquad H_G=\ker f_G^{\mathsf T}.
\]
The summands are mutually orthogonal for $A$ and are orthogonal
to all of $E_N$. The source kills $W$ and $E_N$.
A part belongs to a full group if and only if
$c(h_b)\ne0$ or $A(h_b,W)\ne0$.
Inside $G$, using only the parts in $G$, the form $A_{GG}$ and
input $f_G^{\mathsf T}$, the response space is exactly $H_G$.
If all contacts have opposite signs and price sum zero, and
$c$ is supported in a single grade, each $f_G$ is supported
in a single grade.
\end{theorem}

\begin{proof}
We first exhibit the space by identities of rational functions.
Section~\ref{dc:scan} will construct the decomposition over $F$.
Only the proof uses the extension $\mathcal K=F(t_i:i=(b,j))$
in independent variables. Write $\mathcal KW$ for the span
over $\mathcal K$ of the vectors of $W$ and use the same
coordinate sets after extension. A subscript restricts a vector
to those coordinates or a matrix to the indicated blocks.
Regard basis vectors as columns and put
\[
 J_i=u_{bj}h_b^{\mathsf T}-h_bu_{bj}^{\mathsf T},\quad
 L=\sum_i t_iJ_i,\quad B=-A,\quad M=(I-LB)^{-1},\quad P=BM.
\]
The constant term in the determinant defining $M$ is one.
All principal blocks of $M$ are regular over $\mathcal K$ since
at zero they are identities. Set
\[
 w=MLc,\qquad y=c+Bw=M^{\mathsf T}c,\qquad w=Ly.
\]
Indeed $M=I+LP$, and $(I-BL)B=B(I-LB)$ gives
$(I-BL)^{-1}B=P$. Thus $M^{\mathsf T}=(I-BL)^{-1}=I+PL$.
To see that $P$ is alternating, write $x=(I-LB)v$ and compute
\[
 x^{\mathsf T}P x
       =v^{\mathsf T}Bv-(LBv)^{\mathsf T}Bv=0
\]
by alternation of $B,L$. In particular $ML=L+LPL$ is also
alternating and $c^{\mathsf T}w=0$.

\smallskip
\noindent\emph{Which vectors are encoded by $w$?}
Let $T$ have the adjacent columns
$h_b,\sum_j t_{bj}u_{bj}$ for every $b$, and let $J$ be
block diagonal with upper entry one on each alternating
two-by-two block. Then $L=-TJT^{\mathsf T}$. Put
$D_t=J+T^{\mathsf T}AT$ and $\Psi=\operatorname{pf}D_t$.
At zero, every second column has to match its adjacent first
column, so $\Psi(0)=1$, even if there are contacts between pivots.
Since $J^{-1}=-J$, the solution
$a=D_t^{-1}T^{\mathsf T}c$ satisfies
$a=-JT^{\mathsf T}(c-ATa)$. Thus $Ta=L(c+BTa)$, whose unique
solution is $Ta=w$. We claim
\begin{equation}\label{dc:series}
         \Psi w=\sum_Q \biggl(\prod_{i\in Q}t_i\biggr)R_Q c .
\end{equation}
Adjoin the input and a test $z$ to $D_t$, with contacts to its
columns computed through $T$. Move the input past the internal
even list. The upper-right block becomes
$V=(-T^{\mathsf T}c,T^{\mathsf T}z)$.
With the input and test both last, the full matrix and the
change of basis are
\[
 \begin{pmatrix}D_t&V\\-V^{\mathsf T}&0\end{pmatrix},
 \qquad
 U=\begin{pmatrix}I&-D_t^{-1}V\\0&I\end{pmatrix}.
\]
Congruence by $U$ preserves the Pfaffian since $\det U=1$.
Its two resulting diagonal blocks are $D_t$ and
$V^{\mathsf T}D_t^{-1}V$, with zero cross blocks. The latter
diagonal block has upper entry
$-c^{\mathsf T}T D_t^{-1}T^{\mathsf T}z=z^{\mathsf T}Ta$
by skew symmetry of $D_t^{-1}$. This gives the left side
tested by $z$.
In a direct expansion, distinguish the entries of $J$ from
those of $T^{\mathsf T}AT$. Each use of $J$ removes one
adjacent pair with positive sign. For each remaining pair
the pivot column is fixed and the second column occurs exactly
once in the matching product. Expanding this column chooses
one tip $u_{bj}$ with coefficient $t_{bj}$. The resulting
bordered Pfaffian is exactly $z^{\mathsf T}R_Qc$, which proves
\eqref{dc:series}. The same expansion without the two extra
axes gives
\[
 \Psi=\sum_Q \biggl(\prod_{i\in Q}t_i\biggr)\operatorname{pf}A[Q],
\]
where $A[Q]$ uses the ordered axes of the choice. Thus
$\Psi,\Psi w$ and $\Psi y=\Psi c+B\Psi w$ are polynomials of
total degree at most one in the variables of \emph{each} part.
Since $\Psi\ne0$, \eqref{dc:series} shows $w\in\mathcal K W$.
Distinct choices give distinct monomials, so a row over $F$
kills $w$ exactly when it kills $W$. This is coefficient
comparison in a polynomial ring and uses no evaluation
assumption on $F$.

\smallskip
\noindent\emph{Lower bound on the dimension.}
Use $\partial_i$ for the coefficient of $s$ under substitution
$t_i\mapsto t_i+s$, working modulo $s^2$. Each original nonzero
denominator gives $b_0+b_1s$ with $b_0\ne0$ in $\mathcal K$.
Its inverse is $b_0^{-1}-b_1b_0^{-2}s$, so equal fractions
have equal images and the product rule follows upon multiplying.
Differentiating $(I-LB)M=I$ and $w=Ly$ gives
\[
 \partial_i M=MJ_iP,\qquad \partial_i P=PJ_iP,\qquad
 \partial_i w=MJ_i y,\qquad \partial_i y=PJ_i y .
\]
For $C_{ij}=(J_j P J_i+J_i P J_j)y$ this gives
$\partial_j\partial_i w=M C_{ij}$ and
$\partial_j\partial_i y=P C_{ij}$. Both $MJ_i y$ and
$M C_{ij}$ belong to $\mathcal K W$. Indeed a basis of $W$
over $F$ can be extended to an $F$-basis of the ambient space.
The coordinate rows dual to the added vectors kill $w$, hence
also its first and mixed derivatives, and their common kernel
over $\mathcal K$ is exactly $\mathcal K W$.

The condition $w_b=0$ is equivalent to $y_b=0$. In fact
differentiating $w_b=0$ with respect to each $t_i$ in $b$
gives $M_{bb}(J_i y)_b=0$.
The block is regular. Since
\[
 J_i y=y(h_b)u_{bj}-y(u_{bj})h_b \qquad (i=(b,j)),
\]
the joint kernel of these maps on $E_b$ is zero. Here we
use $d_b\ge1$. The converse follows from $w_b=L_b y_b$.
Put these parts in $N$. If $y_b\ne0$ but $y(h_b)=0$, put $b$
in $D$. Then $w_b$ lies on the pivot line, which the $J_i y$
in this part span. In each remaining part $y(h_b)\ne0$.
The $d_b$ vectors $J_i y$ have independent tip coordinates
and are killed by $y_b^{\mathsf T}$ by alternation. They
therefore span its kernel in that part.

Join two distinct remaining parts when some candidates $i,j$
in them satisfy $y^{\mathsf T}J_i P J_j y\ne0$. This relation is
symmetric since $(J_i P J_j)^{\mathsf T}=-J_j P J_i$. Let the
connected components be the groups $G$. Over $\mathcal K$ put
\[
 Z_G=\ker y_G^{\mathsf T}\ \text{in }E_G,\qquad
 Z=\bigoplus_{b\in D}\mathcal K h_b\ \oplus\ \bigoplus_G Z_G .
\]
Each $Z_G$ is generated by the $J_i y$ in $G$ and the $C_{ij}$
on its edges. Indeed, under $x\mapsto(y_b^{\mathsf T}x_b)_{b\in G}$
the former span the kernel and the latter give vectors supported
on the two ends of an edge with opposite nonzero entries. To span
all vectors of coordinate sum zero, eliminate the entry at a leaf
of a spanning tree using its incident edge and continue on the
smaller tree. Thus
\begin{equation}\label{dc:dim}
                         M Z\subseteq\mathcal K W .
\end{equation}

\smallskip
\noindent\emph{Influence across groups.}
For $j$ outside $G$ we show
\begin{equation}\label{dc:prop}
               (P J_j y)_G=d_{Gj}y_G \quad(d_{Gj}\in\mathcal K).
\end{equation}
First fix $b\in G$ and let $a$ contain $j$. If $a$ belongs to
a different full group, the absence of an edge implies that
$P J_j y$ kills every $J_i y$ with $i$ in $b$. If $a\in N$ then
$J_j y=0$. If $a\in D$ then $J_j y$ is a multiple of $h_a$ and
$h_a^{\mathsf T}P J_i y=\partial_i y(h_a)=0$. In each case
$(P J_j y)_b=d_{bj}y_b$.

For adjacent $b,b'\in G$, let $k$ in $b$ and $i$ in $b'$
witness their edge. Then $v=(P J_i y)_b$ is nonzero modulo
$\mathcal K y_b$, since $(J_k y)_b^{\mathsf T}v\ne0$ but
$(J_k y)_b^{\mathsf T} y_b=0$ on this block. Differentiate
$(P J_j y)_b=d_{bj}y_b$ with respect to $t_i$,
\emph{before} taking the quotient. The equality is
\[
 (P J_i P J_j y)_b+(P J_j P J_i y)_b
         =(\partial_i d_{bj})y_b+d_{bj}v .
\]
The first term is $d_{b'j}v$ since $J_i$ uses only $b'$.
To see that the second term is zero modulo $\mathcal K y_b$,
consider $(P J_i y)_a$.
If $a$ is full in a different group, this vector is proportional
to $y_a$ by the partwise calculation just proved, with the two
groups interchanged. Hence the second term is a multiple
of $(P J_j y)_b$. If $a\in N$, the vector is zero since it is
$\partial_i y_a$. If $a\in D$, its pivot coordinate vanishes.
Then $J_j P J_i y$ is a multiple of $h_a$, and
$h_a^{\mathsf T} P J_\ell y=0$ for every $\ell$ in $b$,
as above. In all cases the quotient gives
$(d_{bj}-d_{b'j})v\equiv0$. Thus $d_{bj}=d_{b'j}$ and
connectedness gives \eqref{dc:prop}.
For $i,j$ both outside $G$,
\[
   (P C_{ij})_G=\partial_i\partial_j y_G
              =(\partial_i d_{Gj}+d_{Gj}d_{Gi})y_G .
\]
On $N$ and on the pivots in $D$ all these derivatives vanish.
Using the generators of $Z$ gives
\begin{equation}\label{dc:orth}
   P_{G,\bar G}Z_{\bar G}\subseteq\mathcal K y_G,\qquad
   (P Z)_N=0,\qquad h_b^{\mathsf T}P Z=0\quad(b\in D).
\end{equation}
Here $Z_{\bar G}$ is the direct sum omitting $Z_G$.

\smallskip
\noindent\emph{Returning to the given field.}
Set the variables in $G$ to zero, marking such a specialization
by a circle. The denominators used for $y$ are regular at zero.
With $v_G=y_G^\circ$, subtract
$(I-BL)y=(I-BL^\circ)y^\circ=c$ to get
\[
     y=y^\circ+P(L-L^\circ)y^\circ,\qquad
     y_G=(I+P_{GG}L_G)v_G=M_{GG}^{\mathsf T}v_G .
\]
Here $(I-BL)^{-1}B=P$ and the difference $L-L^\circ$ has
only the block $L_G$. Thus $v_G\ne0$. Since
$L_G M_{GG}^{\mathsf T}=L_G+L_G P_{GG}L_G$ is alternating,
\[
 v_G^{\mathsf T}w_G=v_G^{\mathsf T}L_G y_G
      =v_G^{\mathsf T}L_G M_{GG}^{\mathsf T}v_G=0 .
\]
We show that the line of $v_G$ has a nonzero generator $f_G$
over $F$. The polynomial vector $a=(\Psi y)_G^\circ$ is nonzero
and on the same line. By \eqref{dc:prop} we have
$(\Psi y)_G\wedge\partial_j(\Psi y)_G=0$ for $j$ outside $G$,
so $a\wedge\partial_j a=0$. Only a polynomial identity was
specialized, without specializing $d_{Gj}$.
Writing $a=a_0+t_j a_1$ gives $a_0\wedge a_1=0$.
All two-row minors of the two columns vanish, hence either
nonzero column spans the line over $\mathcal K$.
The constant and quadratic coefficients of $a\wedge\partial_i a$
in $t_j$ show that each column retains the corresponding condition
for every remaining variable $i$. Choose a nonzero column and
continue until all variables have been removed. This gives $f_G$
also in characteristic two.

By \eqref{dc:series}, the condition $f_G^{\mathsf T}w_G=0$
and the restrictions on $w_N,w_D$ hold on every response.
The proposed direct sum therefore contains $W$, and has
dimension $\dim_{\mathcal K}Z$. The rank of an array of vectors
over $F$ is unchanged on passing to $\mathcal K$, since the same
minors are nonzero. Invertibility of $M$ and \eqref{dc:dim} give
equality of the dimensions, proving the decomposition and
$MZ=\mathcal K W$.

\smallskip
\noindent\emph{Orthogonality and internal response.}
Take $u$ supported on one summand of $W$ and set
$x=M^{-1}u=u-LBu\in Z$. Then $Bu=Px$, giving zero on $N$
and the pivots in $D$ by \eqref{dc:orth}. For $u_G=0$ we have
$x_G=-L_G(Bu)_G$, so
\[
 \begin{aligned}
 M_{GG}^{\mathsf T}(Bu)_G
   &=(Bu)_G+P_{GG}L_G(Bu)_G\\
   &=(Px)_G-P_{GG}x_G=P_{G,\bar G}x_{\bar G}\in\mathcal K y_G .
 \end{aligned}
\]
Since $M_{GG}^{\mathsf T}$ is invertible and sends $v_G$ to
$y_G$, we obtain $(Bu)_G\in\mathcal K v_G=\mathcal K f_G$.
Thus $Bu$ kills $H_G$, giving the required orthogonality for
$A=-B$. Since $c^{\mathsf T}w=0$, the source kills $W$
by \eqref{dc:series}, and $c_N=0$ follows from
$y_N=(Bw)_N=0$. In $D$ the pivot belongs to $W$.
Consequently for $b\in N\cup D$ the pivot is killed by the
source and its contact with $W$ vanishes. Conversely, if both
vanish, $y(h_b)=c(h_b)+(Bw)(h_b)=0$, excluding a full group.
This proves the criterion for full membership.

Both $c_G$ and $B_{G,\bar G}w_{\bar G}$ kill $H_G$, so
their sum is $\beta f_G$ for some $\beta\in\mathcal K$.
Restricting $w=L(c+Bw)$ to $G$ gives
\[
        w_G=\beta(I-L_G B_{GG})^{-1}L_G f_G .
\]
The inverse exists by specialization at zero, and $\beta\ne0$
because $w_b\ne0$ on each $b\in G$. A row over $F$ kills
$w_G$ precisely when it kills $(I-L_G B_{GG})^{-1}L_G f_G$.
By \eqref{dc:series}, on the whole set and then on $G$ alone,
the projection of $W$ and the internal response space have the
same annihilator over $F$. Thus they coincide, since a row
can separate any vector from a subspace by extending a basis.
Their common value is $H_G$.

Finally, if $c=0$ all responses vanish and there is no full
group. Otherwise suppose the source sees only grade $\gamma$.
In a fixed choice $Q$ the odd cofactor at an internal axis $i$
can be nonzero only if the other axes admit a matching with the
source. One of them has grade $\gamma$ and each other matched
pair cancels in both price and side sums. Thus the grade of $i$
equals the sum of the grades in $Q$ minus $\gamma$. All nonzero
entries of $R_Qc$ are in one grade. It follows that $W$ splits
by grade, and so does its projection to $G$. A hyperplane
lacks exactly one dimension in one grade, since the sum of
the codimensions is one. Its defining functional is supported
in that grade.
\end{proof}

\begin{lemma}[Upper test by subspaces]\label{dc:upper}
Partition the old parts into tentative groups and a discarded set.
In each group take a subspace such that its intersection with
the axes of \emph{each allowed choice} in that group has codimension
at most one in the chosen coordinate space. Suppose the subspaces
are mutually orthogonal for $A$, the source kills their sum $V$,
and the discarded axes are orthogonal to the source and to $V$.
Then $W\subseteq V$.
\end{lemma}
\begin{proof}
Fix a choice before changing any coordinates. In each tentative
group $g$ let $U_g$ be its chosen coordinate space and put
$V_g=U_g\cap V$. Each $U_g$ is even dimensional. Whenever
$V_g$ has codimension one, the form on $V_g$ is alternating
of odd order and has a nonzero radical vector $v_g$. In those
$a$ groups also pick a vector $b_g$ completing $V_g$ to $U_g$.
The $a$ chosen $v_g$ together with the source axis are
independent since their supports are disjoint. They are
orthogonal to the source, to each $V_g$ and to all chosen
discarded axes by the hypotheses and the radical property.
In their span of dimension $a+1$, the $a$ conditions of
orthogonality to the $b_g$ leave a nonzero vector. It lies
in the kernel of the odd matrix on the source and the chosen
axes, and its internal projection belongs to $V$. If the
cofactor vector is nonzero, it spans that kernel by
Section~\ref{dc:exposure}, so its internal projection also
belongs to $V$. This holds trivially for zero cofactors.
Taking the span over all choices proves the inclusion.
\end{proof}
\subsection{Forming a branch and opening it again}\label{dc:make}

\paragraph{A physical change of coordinates.}
Retain the full interpart form $K$, including its strict entries.
Call the current prices $a_i$ and the source price $u$. Use
the decomposition of Theorem~\ref{dc:partition} on the equality
mask, including the masked source. Nonzero entries of this
source have a common side and price $-u$. Thus each full group
has a defining row supported in a single grade.

Every part represented nontrivially in $W$ has the price parity
of $u$. Indeed an equality contact joins axes of the same price
parity, and a chosen word contributes two axes of one parity.
In a cofactor at an axis of the other parity, deleting that
axis leaves an odd number of axes of that parity. They cannot
all be matched to one another, or to the source or axes of
the source parity. So every such coordinate of $W$ vanishes.
A part of a full group has nonzero projection of $W$ onto it
since a single hyperplane cannot kill a whole coordinate block
of dimension at least two.

In each full group $G$ choose a coordinate $h$ with
$f_G(h)\ne0$ and normalize $f_G(h)=1$. All choices of this
coordinate give the following identities. The deterministic
rule is described in Section~\ref{dc:scan}. Use
\[
       \alpha_i=f_G(i)\quad(i\ne h,\ i\in G),\qquad
       \alpha_h=0,\qquad
       T=I+e_h\alpha^{\mathsf T},\qquad
       S=T^{-1}=I-e_h\alpha^{\mathsf T}.
\]
Here and below $i\in G$ for an axis means that its part belongs
to $G$. Outside these groups act by the identity. The single
letters $T,S$ also denote the corresponding direct sums.
The old vectors at the new coordinate positions are
$S e_i=e_i-\alpha_i e_h$. Consequently outside contacts change
by $K\mapsto S^{\mathsf T}KS$ and every external row $z^{\mathsf T}$
by $z^{\mathsf T}\mapsto z^{\mathsf T}S$.
In particular these substitutions preserve the side and price
of every vector used in a column at the instant of the change.
A term made with a strict entry cannot contribute to an entry
of price sum zero. The diagonal block of $K$ on each new group,
\emph{before} this change of basis, becomes its internal form
$K_0$. Clear that block in the new root table. Mixed terms
through the block cannot affect other blocks because the change
is block diagonal on the new groups.

\begin{proposition}[Branch rule]\label{dc:branch}
For any positive integer length $l$, a full group at inner
prices $a$ gives a single part with the form and shear just
described and outer prices as in Definition~\ref{dc:static}.
Its full and equality responses satisfy that definition.
This assertion is internal to the part. The allowed duration
for contacts to other parts and the source is determined in
Section~\ref{dc:moving}. At length zero the children, with
their old prices and internal forms, may all be exposed.
These transformations leave every full external test on the
same real choice unchanged when its contact rows are transported
as above. They preserve the fee and side sum of that choice.
\end{proposition}
\begin{proof}
Before applying $T$, the contraction with $K_0$ preserves exposure
by the deficit argument of Lemma~\ref{dc:ports}. Its terms have
even degree. The shear on a full group mixes only equal grades
by Theorem~\ref{dc:partition}. The change in the sum of prices of
any remaining even set $J$ under the length increase is
\[
                    (2{\bf1}_{h\in J}-|J|)\,l .
\]
It is zero for the empty set and for pairs containing $h$,
and strictly negative in all other cases. Every price in the
group changes by $l$ modulo two, preserving the common parity.
The new pivot has at least one tip since every child had at
least two axes. It remains to prove the span condition.

At length zero the row of $T$ at $h$ is $f_G^{\mathsf T}$.
A coefficient on $h,i$ after applying $T$ is obtained before
the shear by evaluation on $f_G,e_i^*$, in that order, where
$e_i^*$ reads coordinate $i\ne h$. Fix the fees and side sums
of the children. By Lemma~\ref{dc:ports}, one obtains the pairs
at equality by composing their equality responses with the
equality contacts of $K_0$. On these inputs every remaining term
already has both prescribed total sums. In particular all
coordinates $i$ of the two-axis output can be read together.
This vector of coefficients is multilinear in the child inputs.
Replacing each family by the eligible virtual words of the same
span therefore gives the same span of vectors, in both directions.

For a virtual choice $Q$ the vector has entries
$(R_Q f_G)_i$, $i\ne h$, by Section~\ref{dc:exposure}.
A nonzero entry requires total fee $a_h+a_i$ and side sum
$\sigma_h+\sigma_i$. Running through all child sums gives
all virtual choices, so the span is the projection away from
$h$ of the internal response space on $G$. This space is
$\ker f_G^{\mathsf T}$ by Theorem~\ref{dc:partition}.
Projection is an isomorphism since the missing coordinate is
uniquely set to $-\sum_{i\ne h} f_G(i)x_i$.
The empty choice returns one. Subtracting a multiple of this
choice isolates any two-axis output from its scalar part,
proving the required span.

For the full test let $K_{\rm in}$ consist of just the blocks
made internal and let $L$ contain all other contacts, including
any list of external axes and their mutual contacts. Extend
$T,S$ by the identity on these extra axes. Then for any input
$X$ before contraction,
\[
 \begin{aligned}
 {}[1]\,\mathcal C_{S^{\mathsf T}LS}\,(\Lambda T)\mathcal C_{K_{\rm in}}X
    &=[1]\,(\Lambda T)\mathcal C_L\mathcal C_{K_{\rm in}}X\\
    &=[1]\,\mathcal C_{L+K_{\rm in}}X .
 \end{aligned}
\]
The first equality uses $ST=I$, and the second uses that
$\Lambda T$ preserves degree and acts identically on scalars.
Read the identity backwards to open the group, substituting
$T$ into outside contacts and restoring $K_0$ between the
children. Neither operation changes the underlying child
choices, whose fees and side sums add in both directions.
The coefficient argument also applies at intermediate real
lengths if parity is omitted.
\end{proof}

\paragraph{Old records.}
The following details permit use of the same rule on a reloaded
dictionary. An old record may have $\alpha_i\ne0$ at $a_i>a_h$.
Assume $\alpha_h=0$ and that every nonzero coefficient satisfies
$a_i\ge a_h$ and $\sigma_i=\sigma_h$. Thus $T$ and $T^{-1}$
do not raise the sum of inner prices of a word. Let
\[
  f=e_h+\sum_{i\ne h:\,a_i=a_h}\alpha_i e_i,\qquad
  T_{=}=I+e_h(f-e_h)^{\mathsf T}.
\]
In $\Lambda T$ every additional nonzero term uses exactly one
replacement of $i$ by $h$, since two would repeat $h$.
A replacement with $a_i>a_h$ strictly lowers the price.
Thus at the price bound only $\Lambda T_{=}$ acts. This
replacement applies to equality coefficients only. The full
responses continue to use $T$.
At all positive lengths the scalar and the two-axis equality
terms on $h,i$ are independent of the length. The projection
proof above now gives a converse. Suppose the child conditions
and the equality span of the positive parent hold. At zero
length the equality response after $T_{=}$ may include larger
even degrees. Retaining only the scalar and pairs through $h$
gives exactly the positive-length equality response since these
are precisely the components whose price sums stay fixed.
Thus the projection away from $h$ of the internal response space
at the equality mask with input $f$ is surjective. Each vector
of that space lies in $\ker f^{\mathsf T}$ by alternation.
Since $f(h)=1$, the space equals $\ker f^{\mathsf T}$.
No assumption on the number of children is needed.

At the instant of opening, substitute $T$ into the outward
table and into each external row, and insert the child form.
For simultaneous openings take the direct sum of the respective
$T$'s, with identity on the other axes. For example, if $i,j$
belong to distinct parents, any nonzero summand in the new
entry uses
\[
    T_{ki} K_{k\ell} T_{\ell j},
    \qquad
    a_i+a_j\ge a_k+a_\ell\ge0 .
\]
Here $K$ is the current table, and the prices on unopened axes
are their current values. Sides are preserved and the same
reasoning works for the source. If the left sum is zero,
both prices must have been preserved separately and the old
entry was tight. Thus one can use the $T_{=}$ blocks on the
old equality table to compute the new equality table across
distinct parents. Insert the equality mask of each child form
within a parent. The order of simultaneous openings does not
matter since it acts on disjoint blocks.

\begin{lemma}[Internal corrections]\label{dc:correction}
Suppose a positive part is given an additional internal alternating
form $Z$ in its present outward coordinates. Require $Z_{ij}\ne0$
only for opposite signs with $p_i+p_j\ge0$. The exposure
inequalities persist, as do all two-axis equality coefficients of
each real choice. Its scalar coefficient can change. The correction
can be passed to the children at length zero, and the positive
part can subsequently be assigned any positive length. At a
physical leaf whose axes are all on one side the correction is
zero. At a mixed virtual leaf it must instead be transferred to
the deferred internal map, as detailed below.
\end{lemma}
\begin{proof}
The new output is $\mathcal C_Z X$. Its coefficient on $J$ is
a signed sum, over even $L$ disjoint from $J$, of
$X_{J\cup L}\operatorname{pf}Z[L]$, with positive sign for empty
$L$. A nonzero Pfaffian gives $p(L)\ge0$ and $\sigma(L)=0$.
Thus each nonzero term satisfies $p(J)\le p(J\cup L)\le w$
and $\sigma(J)=\sigma(J\cup L)=b$, even for empty $J$.
For a nonempty $J$ with $p(J)=w$, a nonzero contributing
term must satisfy
\[
              w=p(J)\le p(J\cup L)\le w .
\]
The old coefficient on $J\cup L$ was at equality and therefore
required a pair through $h$. As $J$ is nonempty and even,
$L$ was empty. Thus the equality coefficients on nonempty sets
are unchanged, including those that were zero. The empty choice
still returns one. Hence the equality terms retain the required
span even if a scalar changes.

Read the correction at length zero. For a pair through $h$ the
price sum stays constant and for two tips it increases. Thus
$Z$ is legal at inner prices $a$ in the sheared coordinates.
Pull it back to $T^{\mathsf T} Z T$. This is still legal because
every added direction has no larger price and has the same side.
With $Z'=T^{\mathsf T} Z T$ the exact identity is
\[
 \mathcal C_Z(\Lambda T)\mathcal C_{K_0}
      =(\Lambda T)\mathcal C_{K_0+Z'}
      =(\Lambda T)\mathcal C_{K_0+Z'_{\rm off}}\mathcal C_{Z'_{\rm diag}} .
\]
The subscripts split the form into blocks across different
children and within a child. Add the former to $K_0$ and give
the latter to the children separately. Continue down the tree.
At a physical leaf the common sign of the axes forces zero.
At a virtual leaf keep the corrected response for the moment.
In this way every new contact between children has the required
inequality. Induct back up the tree using the first paragraph
for a corrected leaf or child. At each step the corrected
children give the length-zero price bound by
Lemma~\ref{dc:ports}, and the shear cannot increase the price.
At a new positive length the only possible equalities are on
the empty set and pairs through $h$. Their price sums agree with
those at the positive length used at the start, and the full
output has not changed during this redistribution of $Z$. Their
coefficients are therefore the ones already proved sufficient.
This argument does not infer a child condition from a desired
parent conclusion.

A formal flat part at a cut may have both signs. Here the self
block $H$ passed to that leaf need not vanish. Write $k$ for
its pivot. On the allowed input span the two maps
$\mathcal C_{\pm H}$ fix $1$ and take
\[
        e_k\wedge e_i\longmapsto e_k\wedge e_i\ \pm H_{ki}\,1 .
\]
They are inverses. Each scalar added has the same side sum
and no higher price than the pair. On the components at
equality the formulas use only $H_{ki}$ with $p_k+p_i=0$
and are still inverses. Therefore one can restore the prescribed
flat leaf operator by precomposing the corrected outside
calculation with $\mathcal C_{-H}$ at this leaf. The price bound
persists by linearity in this input, and the span at equality
persists by the invertible change on each grade. This applies
to every ancestor at each admissible positive length. To keep
the full calculation on the hidden choices unchanged, postcompose
the deferred internal map with $\mathcal C_H$ exactly once.
See Section~\ref{rs:defer} for its restoration. The assertion
on individual equality coefficients concerns the full corrected
calculation before transferring the self block. Individual
virtual inputs can be mixed when it is transferred.
\end{proof}

\paragraph{Which operations write a stack cell?}
For a full group the implementation first checks whether every
axis already has the proposed pivot as its old pivot and has
$\alpha_i=0$. If so, the group had just one part. A positive
length is increased by the duration, while a flat part remains
flat with length zero. In the flat case the prices of the pivot
and each tip change in opposite directions, preserving every
allowed pair sum. In the positive case both the absence of
internal root contacts and the identity shear make the full
response identical to the old one at the increased length.
In any other full group push one cell at every axis and start
its length at the duration. This includes the case of one child
with a changed pivot or a nonzero shear. The same-pivot
optimization costs one scan of the group, which can be done
for all groups in $O(n)$ using pivot-indexed flags.
In a part in $D$, decrease the pivot price and increase each
tip price by the duration. This shrinks a positive length and
opens it if it becomes zero. A flat part keeps its old pivot
and zero length by preservation of pair sums. A dark part makes
no stack change. In particular one does not pop an unrelated
zero-length flat part when the running time reaches the horizon.

These rules never discard a strict entry that could later become
tight. On opening a part corrected in the course of a pivot, use
its current child form, including the pulled-back blocks of
Lemma~\ref{dc:correction}. For an unmodified movement the stored
matrix handle already gives the needed form.

\begin{remark}[One part of many tips]\label{dc:single}
If a full group consists of one old part, its internal form is
zero. With input $f$ its possible nonzero responses are
$f(h_{\rm old})u-f(u)h_{\rm old}$. If there is more than one
tip, the internal span condition forces $f(h_{\rm old})\ne0$.
With a single tip the conclusion need not follow just from
this count. In an actual one-part full group it also follows
from the visibility test in Theorem~\ref{dc:partition}. The
external input from the source or a different summand of $W$
kills $\ker f^{\mathsf T}$ by orthogonality. At least one such
input sees the old pivot, since internal contacts in this part
are zero. This explains why reusing an available old pivot
is consistent with the decomposition.
\end{remark}
\subsection{Finding the decomposition by a rectangular scan}\label{dc:scan}

Use the equality form $A$ and input $c$ of
Section~\ref{dc:split}. We give a deterministic algorithm over
$F$ for the partition in Theorem~\ref{dc:partition} and for a
normalized equation and pivot on each full group. These final
data are independent of the order of valid discoveries. The
temporary records and intermediate bases need not be. This
will allow longer experiments to use a different search schedule.
Only the rectangular cost bound below requires the bipartite
pattern of $A$ and support of $c$ on one side.
Addresses are compared in increasing physical order, starting
at zero. To store a vector we may store a formula evaluating
one specified entry at a time.

\paragraph{Temporary groups.}
Initially each old part is a group. A group can have one of
three states.
\begin{enumerate}
\item Unreached. It consists of one old part and permits no axis.
\item Narrow. It consists of one old part and permits only its old
pivot.
\item Wide. It permits every axis except a designated passive axis $q$.
\end{enumerate}
For the old part $b$ write $h_b$ for its pivot. A reached
group has a card consisting of a passive axis $q$ in the group,
a positive time, a narrow or wide flag, and an entry vector
$r$ with $r_q\ne0$. The entry is a vector on the whole axis
set, even when only its restriction to a group is used.
A narrow card has $r_{h_b}=0$ and $q\ne h_b$.
In either reached state the name of the group is $q$.
An unreached part has time zero and uses its old pivot as
its name. In particular names of disjoint groups differ.
The wide flag is tentative. The final wide groups will be
precisely the full groups. Maintain at most one \emph{issued
direction} $v_i$ with each leading axis $i$. An axis is
pending if it is permitted and has no issued direction.

\paragraph{Starting a card.}
To send a signal $r$, take every still unreached part on which it
is nonzero. If $r_{h_b}\ne0$, choose $q=h_b$ and set the wide flag.
Otherwise let $q$ be the last nonzero axis in the part and set
the narrow flag. Give all these cards the signal and time of this
operation. Do nothing to previously reached parts.
First send $c$, at time one.

\paragraph{One visit.}
Repeatedly visit the axes in increasing order. Count visits
from zero, advancing the count even on a skip. Skip any
nonpending axis. On visiting a pending $i$ at number $a$,
do the following.
\begin{enumerate}
\item With the current card of $i$, write
\[
                  v_i=e_i-\frac{r_i}{r_q} e_q .
\]
Once written, an issued direction never changes in this scan.
Put $s=A v_i$. A narrow issue is the vector $e_{h_b}$.
\item Collect the group of $i$ and every different group
containing an issued $v_j$ with $v_j^{\mathsf T}s\ne0$.
If any such conflict occurs, merge all the collected groups,
using the card of least time with its flag set to wide.
To implement the tie convention, amongst conflicting directions
of least card time take the last index. Use its card only if its
time is strictly less than that of the card of $i$.
In the absence of conflicts leave the groups as they were.
\item Send the signal $s$ at time $2+a$. Use the original
$v_i$ of this visit even if a different card survived the merger.
\end{enumerate}
The action stops mathematically when no index is pending. A
fixed bound on the visits, used by the program, is proved below.

\begin{lemma}[Validity of the scan]\label{dc:issued}
Throughout the scan every issued vector belongs to $W$.
At rest the issued vectors form a basis of $W$. The temporary
groups agree with the partition in Theorem~\ref{dc:partition},
where unreached means $N$, narrow means $D$, and on a wide group
the entry restricted to the group is a nonzero multiple of its
equation. These conclusions hold for every visit order reaching rest.
\end{lemma}
\begin{proof}
Fix a decomposition as in that theorem, solely for the proof.
Call its groups and lines the true components. A true full group
may consist of many old parts. We maintain the following assertions.
\begin{enumerate}
\item No part in $N$ has been reached. Wide groups are contained
in true full groups. Mergers never cross true components.
\item Issued directions belong to $W$, remain permitted, and
are supported on their own temporary groups. Each is killed by
the current entry of its group. Directions of distinct groups
are orthogonal for $A$.
\item On a true full group $G$ that has been reached at all,
write $\tau_G$ for the first time any of its parts was reached.
All parts meeting the support of $f_G$ were reached at that
time. Their current cards have that same time and entry,
a nonzero multiple of $f_G$ on $G$. No card in $G$ is earlier.
\item Cards of equal positive time have the same entry.
The entry of any live card vanishes on all unreached axes and
on all groups of strictly greater time.
\end{enumerate}

The initial signal satisfies these properties. Indeed $c$ kills
$E_N$, the pivot lines and each $H_G$. On $G$ a functional
annihilating $H_G$ is a multiple of $f_G^{\mathsf T}$, as is
seen by solving the one equation at any nonzero coordinate.
All its hits are processed at once.

Consider a new direction. A reached part in $D$ must be
narrow by the first assertion. Its only permitted axis is the
old pivot, and its card entry at that pivot is zero, so the
direction lies in the pivot line. In a true full group $G$,
if the current temporary group meets the support of $f_G$,
its entry is proportional to $f_G$ on $G$ by the third
assertion. Otherwise both $f_G(i)$ and $f_G(q)$ vanish. In
either case the formula puts $v_i$ in $H_G$. Its entry kills
it by construction, and its two possible positions belong
to its own group.

A conflict can only join parts of the same true full group,
since the two directions are in $W$ and distinct true
components are orthogonal. The passive axis $q$ of the
retained card still belongs to the merged group and its entry
is still nonzero there. It was not permitted, so widening the
group to permit every other axis loses no previous permission.
In particular $q$ has no issued direction of its own.
The retained entry kills all directions in the merger,
including $v_i$. On groups of the same time it is the same
entry, and on later groups it vanishes. Every pair of
directions of different groups is now orthogonal, since all
new conflicts involved $v_i$ and all were merged.

If any merging group in $G$ carried time $\tau_G$, this is
the time retained, with the same entry. This proves preservation
of the third assertion. For the fourth, consider two cards after
a merger with strictly increasing times. The earlier entry
already occurred before the merger. Every constituent of the
later group had time at least its current time, so that earlier
entry vanishes on every constituent. Unreached axes are untouched,
and the equality-of-time assertion persists since the entry and
time of every card are copied together.

Finally $s$ vanishes on $N$ and on the pivots of $D$ since
$v_i\in W$ and the true components are orthogonal, with zero
form on any pivot line. If $s$ first touches $G$, then prior
to this send no issued direction had a leading axis there.
The generating vector $v_i$ is supported outside $G$, so $s$
kills $H_G$. Its restriction is again a nonzero multiple of
$f_G$ and reaches every part meeting the support of $f_G$
at once. A new card can have a wide flag only inside a true
full group. For the fourth assertion, the new signal vanishes
on the parts left unreached and has a strictly new time.
All earlier entries vanish on every part it newly reaches,
since these were previously unreached. This proves the induction.

At rest the issued directions in a narrow part consist of its
pivot. In a wide group the number of issued directions is its
size minus one. They are independent, even over the entire scan.
Take the array with rows the issued vectors and columns their
leading coordinates, both in issue order. The possible secondary
coordinate $q$ was not permitted when it was used and hence
had not yet issued. It was different from $i$. Thus the array
is upper triangular with diagonal one. The vectors of a wide
group therefore span the hyperplane of its entry.

Apply Lemma~\ref{dc:upper} to the current reached groups, using
these hyperplanes and the narrow pivot lines, and discarding
the unreached parts. The source kills the issued span since
it kills $W$. All unreached coordinates are orthogonal to the
source and to this span, since each signal has been sent and
every hit on an unreached part is processed. Restricting a
hyperplane to a choice imposes at most one equation. In a
narrow part a nonempty choice has dimension two and contains
the pivot, and an empty one has dimension zero. This verifies
the codimension condition. The lemma puts $W$ in the issued
span, giving equality.

At an unreached part, all coordinates now have zero source
and zero contacts with $W$. In a narrow part the pivot has the
same property. Indeed the source kills the pivot, its own
issued direction, and orthogonality to other groups and
alternation give the rest. By the full membership test neither
kind can belong to a true full group. An unreached part cannot
belong to $D$ since the projection of the issued span there
is zero, and no reached part belongs to $N$. This identifies
$N$ and $D$. In a true full group $G$ its final wide groups
partition its coordinates, and each lacks one independent
direction. Their direct sum has codimension one since it is
$H_G$, so there is just one such group. Its entry and
$f_G$ have the same kernel and both are nonzero on the
group, giving the claimed proportionality.
\end{proof}

\paragraph{Final pivot and independence of order.}
In a final wide group read $r_i/r_q$ at each axis, with
value one at $q$. In this step use the surviving entry.
The individual issued coefficients can come from earlier
cards. Among the following three lists take the last
physical address of the first nonempty list, where support
means the nonzero coordinates of this normalized entry.
\begin{enumerate}
\item Old pivots on the support whose old parts contain a row.
\item All old pivots on the support.
\item All axes on the support.
\end{enumerate}
Rescale by the value at the elected pivot to obtain $f_G(h)=1$,
and omit its unit coefficient in the shear. Use the old pivot and
zero shear for a part outside the full groups. In particular,
if a full group contains only one old part with a row and the
pivot of that part is supported, this pivot survives. This priority
will be useful even if the pivot itself is a column.
The three lists can be computed by marking old parts that own a
row, then scattering candidate indices into three arrays keyed by
the provisional passive coordinate. Comparing the results of any
two completed scans against a single theoretical decomposition,
all three lists per group coincide by Lemma~\ref{dc:issued}.
Thus the final pivot, normalized equation, flags and hence
per-axis speeds coincide exactly. Unused addresses can be
given the same defaults. In Lemma~\ref{dc:delay} we will use
the same argument for another search. There we need the
terminal identification of the groups and their equations
with this decomposition, even though intermediate permissions
are treated differently.

\begin{lemma}[Time for one scan]\label{dc:scantime}
Suppose $A$ has contacts only between the $m$ row axes and
the $n-m$ column axes, and $c$ is supported on one side.
With row axes first, the increasing-order scan including pivot
selection uses $O((m+1)(n+1))$ elementary operations. The
number of scheduled visits is $(3m+1)2n$.
\end{lemma}
\begin{proof}
If $n=0$ there is nothing to visit. For $n>0$ call a group
incident if it contains a row, whether reached or unreached.
Let $a$ be the number of issued row axes, $b$ the number of
row axes in reached groups and $k$ the number of incident
groups. Put $\rho=a+b+(m-k)$. Issuance and activation are
permanent, and groups can only coarsen. Thus all three
summands are nondecreasing, and $0\le\rho\le3m$.

Every signal is supported on one side. Indeed this holds for
$c$. Each new direction uses a second position with nonzero
coefficient only when $r_i,r_q$ are both nonzero, hence on the
same side by induction. Thus $v_i$ stays on the side of $i$
and $A v_i$ is supported on the other side. In particular a
column issue signals only rows and conflicts only with issued
row directions.

At unchanged $\rho$ no row can issue, and a signal cannot
reach a new part because such a hit on a row would increase
$b$. Any group collected in addition to the issuing column's
group contains an issued row. Joining two incident groups
would decrease $k$. Thus a merger can only join the nonincident
group of the issuing column to one incident group. All newly
pending work consequently lies in incident groups, and
incidence persists. In a full pass at constant $\rho$, a
visit leaves its own address nonpending. If it becomes pending
later in the pass it must by then be incident. So at the
end all remaining pending addresses are incident. In a second
pass at the same $\rho$, no nonincident group can acquire
work, and only incident columns can issue. Thus no merger
or activation is possible, no new permission arises, and at
the end there is no pending work. Among $3m+1$ consecutive
pairs of full passes at least one pair has constant $\rho$,
since otherwise $\rho$ would increase by at least $3m+1$.
Subsequent visits only perform the skip check.

Store the first $m$ rows of $A$ and read a missing lower
entry by antisymmetry, taking a column--column entry as zero.
Building this rectangle from a full contact rectangle and
prices takes $O((m+1)(n+1))$ work by one test per cell.
Store an issued direction by its occupied flag, second address
$q_i$ and coefficient $d_i=r_i/r_{q_i}$. An entry card holds
the source tag or the two addresses and one coefficient of
the direction that made its signal. In particular at the issue
of $i$ and for an earlier issue of $j$, evaluate
\[
 s_k=A_{ki}-d_i A_{k q_i},\qquad
 v_j^{\mathsf T}s=s_j-d_j s_{q_j}.
\]
An entry evaluation uses at most two cells of $A$, a conflict
test at most four after the coefficients are known. By the
one-side property, inspect all $n$ indices for a row issue
and just the first $m$ for a column issue. This prefix contains
both every nonzero position of the new signal and every
possible conflicting leading index. Card lookups and secondary
addresses may point outside the prefix.

In the inspected prefix find the best conflict by one scan.
Write one witness per conflicting group name and one nonzero
signal witness per old pivot. Store an index $i$ as $i+1$,
overwriting in increasing order so that the last witness
survives, and use zero for no witness. Use fresh default arrays
or mark a cell with the visit number on each write, counting
a stale cell as zero. Thus one need not clear a length-$n$
array at each visit. Membership in the merger is now given by
a conflict flag and either the issuing group name or a nonzero
group witness. All tests for the new cards and pointers cost
constant work per inspected index. Use the pre-visit records for
them and write new values afterwards, for instance via a buffer
of the inspected length.

To update groups by this prefix alone, use one pointer per
old pivot. Initially it names the last row of that part if
possible and otherwise the pivot itself, using a zero sentinel
for this latter case. Lookup at $i$ first reads the old pivot
of $i$, then its pointer, then the indicated card. Maintain
identical cards at all row addresses of each incident group,
with the pointers of all its old parts leading to such rows.
A nonincident group is always a single old part, since every
conflict involves a row and incidence persists. Its card is
at its old pivot.

A row issue repaints all $n$ addresses and on a merger sets
all participating pointers to the issuing row. A column issue
repaints only the inspected row addresses. On a merger reset
the pointer of the issuing old part to the row winning the
conflict comparison, even if the issuing card itself was
retained. This row belongs to the merged group. If the issuing
group was nonincident this was its only old part. All other
participating pointers already lead to repainted rows, and
every newly reached part has a row. This proves the lookup
invariant. Unused entries, including stale cards at column
addresses in incident groups, are never used by the lookup.
The initial buckets, default arrays and final pivot lists cost
$O(n+1)$ by direct scans. The successful visits cost
$O(m(n+1)+(n-m)(m+1))$ in total because each axis issues at
most once. Adding the scheduled visits proves the stated bound.
\end{proof}

\paragraph{Use as a test.}
For any row $z^{\mathsf T}$ a regular test between the input
and $z$ on some choice exists exactly when $z^{\mathsf T}W\ne0$.
Indeed the test on $Q$ has Pfaffian $z^{\mathsf T}R_Qc$,
and a functional vanishes on a family exactly when it vanishes
on its span. In the scan it suffices to try $z^{\mathsf T}v_i$
on issued directions. Equivalently, after final pivot selection
test $z_{h_b}$ for each narrow part and $z_i-\alpha_i z_h$
for all tips of each full group. These are the evaluations
on the pivot lines and on the basis $e_i-\alpha_i e_h$ of
each $H_G$. The cost is $O(n+1)$ per dense test row.
The assertion uses no identification between successful
directions and supports. A successful linear combination
guarantees a nonzero constituent.
\subsection{Moving a single source}\label{dc:moving}

Start one experiment from an arbitrary current dictionary.
The source is a new axis on either chosen side with input
contact row $c^{\mathsf T}$ in the full table and current price
$u$. Its nonzero contacts are on the opposite side and satisfy
$u+p_i\ge0$. Lower $u$ by a prescribed integer $q\ge0$.
Initialize the remaining time at $Q=q$. Extra rows can be
carried as test functionals in the same coordinates. They do
not participate in deciding an event.

\paragraph{One jump.}
If $Q=0$, return. Otherwise run the scan of
Section~\ref{dc:scan} on $K,c$ masked at the current prices.
Set a contact of positive price sum to zero only in the scan
input. Apply the grouping and shears of Section~\ref{dc:make}
to the full table and transport the extra rows. Before moving
the prices assign speeds by the following levels $0,1,2$.
\begin{center}
\begin{tabular}{c l c c}
\toprule
Level & Group & Pivot & Other axes\\
\midrule
$0$ & dark part & $0$ & $0$\\
$1$ & reached only at its old pivot & $-1$ & $+1$\\
$2$ & full group, with elected pivot & $+1$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}
Call the level-two groups hot. The word cold in the counting
arguments means level zero or one. Here $v_i$ denotes a scalar
speed. A falling direction has speed $-1$ and a rising one
has speed $+1$. The source falls. With $S$ as in
Section~\ref{dc:make}, the falling directions other than the
source, written in the old coordinates, are
\[
 S e_i=
 \begin{cases}
     e_{h_b} &\text{at the pivot of a level-one part }b,\\
     e_i-\alpha_i e_h &\text{at a tip of a level-two group with pivot }h .
 \end{cases}
\]
These vectors give a basis of the old equality response space
$W$ by Theorem~\ref{dc:partition}. Level one always refers
to the old pivot and tips. Reaching only the pivot describes
the projection of $W$. In the scan the signal activating
such a part is nonzero at a tip and zero at the pivot.

Take as duration $t$ the minimum of the following numbers.
\begin{enumerate}
\item $Q$ and the positive lengths of the level-one parts.
A level-one flat part has no length deadline.
\item For each nonzero contact of the transformed root between
different groups, and for each nonzero transformed source
contact, include
\[
              \frac{p_i+p_j}{-(v_i+v_j)}
                  \quad\text{when }v_i+v_j<0 .
\]
For the source use price $u$.
\end{enumerate}
Advance each price by $t$ times its speed. Use the length and
stack operations of Section~\ref{dc:make}, including the opening
of \emph{all} level-one branches expiring at this time. Replace
$Q$ by $Q-t$ and repeat.

\begin{theorem}[Single-source motion]\label{dc:motion}
The algorithm terminates at source price $u-q$. At each
integer time it gives a legal dictionary and preserves the
parity condition inside each part. For fixed choices of the
underlying parts, all full test values with transported rows
and the fees of the choices are preserved. A nonfinal jump
either opens a branch or makes a decreasing nonzero contact
tight in the table just before opening, possibly both.
Every executed jump has positive integral duration, so there
are at most $q$ jumps. A price at a fixed physical address
changes by at most one per unit time. A carried row initially
legal at price $z$ is legal at price $z+a$ after elapsed time
$a$. The assigned prices of external rows are separate from
the fees of the choices.
\end{theorem}
\begin{proof}
Every moving group has a nonzero falling subspace. Thus all
moving parts have the price parity of $u$ at the start of
the jump by the parity argument of Section~\ref{dc:make}.
A shear combines only axes of the same price and side, so it
preserves nonnegative contact sums. At equalities, masking before
or after the shear gives the same result on the remaining blocks.
A decreasing sum involves a falling axis and either another
falling axis or a stationary one. In the first case the
corresponding vectors in different groups are orthogonal for
the equality form by Theorem~\ref{dc:partition}. In the second
they are orthogonal because the whole dark space is orthogonal
to $W$. Both statements include the source, since its masked
row vanishes on $W$ and on every dark part. Thus if a contact
in either case is nonzero, its current slack is strictly positive.
In the first case the slack is even since both prices have
the parity of $u$. Hence the respective divisions by two and
one in the duration formula give positive integers. All other
limits in the minimum are positive integers as well. Each
decreasing sum stays nonnegative through the minimum, and
the remaining sums cannot become negative.

For any positive integral prefix of the jump, form the hot
parts at that length or extend existing lengths as prescribed
in Section~\ref{dc:make}. The level-one lengths cannot be
overdrawn and the flat-pair sums at level one are unchanged.
All axes in a moving group change by the same amount modulo
two. At a return to length zero, the prices are exactly the
saved inner prices. Hence one may expose all expiring children
at once. The rules of Section~\ref{dc:make} give the required
conditions for the whole dictionary, including at the final
time. The algebraic identities of Proposition~\ref{dc:branch}
transport all external rows. For an opening, if an added
multiple at position $i$ comes from a pivot $h$, then
$p_h\le p_i$, so $z+a+p_h\ge0$ implies $z+a+p_i\ge0$.
Between changes of coordinates no price falls faster than
one per unit. Thus $z+a$ suffices for a carried row. Neither
change of coordinates changes the scalar price at a fixed
address. The remaining time decreases by a positive integer.
If it is still positive, some limit other than the horizon
was reached, proving the event assertion.
\end{proof}

\paragraph{Direct implementation.}
First count each indexed access to a stored stack cell or
a formation table at unit read cost. With a deferred reader
the additional charges for these accesses enter separately
as in Theorem~\ref{dc:time}.
The two shears in the root table, one for each argument of the
form, take at most four old entries per transformed cell. With
the convention that $\alpha_i=0$ off the new full groups, and
$h_i$ the corresponding pivot, their formula is
\[
 K_{ij}-\alpha_i K_{h_i j}-\alpha_j K_{i h_j}
               +\alpha_i\alpha_j K_{h_i h_j}.
\]
Clear all same-group blocks. For the source and each carried
row use $z_i\leftarrow z_i-\alpha_i z_{h_i}$.
At opening use the pivots and coefficients of the expiring
parts, setting the other coefficients to zero. Reverse the
sign of both linear terms and of the row correction, then
insert the saved contacts between the children of each expiring
part. Each old image in a nonzero summand lies on the same
side as the target. Thus the rectangular representation suffices
in both directions. A direct pass writes a new rectangle for
each change, keeping the pre-formation table by handle. On
a push all the axes of a group use this same handle. On a
pop only the newly exposed within-group entries require the
saved table.

Scan each of the $n$ axes against the $m$ row positions and
the source, also reading the positive length deadline if it
is a level-one pivot. Each limit uses a constant number of
operations and tests, including a comparison to update the
current minimum. A push, pop or resize at one axis uses a
constant number of indexed reads and writes. Together with
Lemma~\ref{dc:scantime}, for $k$ carried rows the work for
one jump is $O((m+k+1)(n+1))$.
This includes a source supported on the whole column side. Its
initial signal is read by a single pass over $n$ positions.
All later signals arise from monochromatic directions, so the
row and column inspection counts in Section~\ref{dc:scan} apply
without exchanging the two physical dimensions. The minimum
against the external source also uses just this one extra row,
regardless of the side on which it is supported. The usual
stationary experiment below places the source on the column
side, in contact with gate rows.
The zero-horizon check itself takes constant time. With
no extra dense tests, a single source can therefore be moved
on an $a$ by $b$ contact rectangle in
$O((1+q)(a+1)(a+b+1))$ work, using $a$ as the short side
and $n\le a+b$. In the equality graph on old parts and the
source, every component disconnected from the source stays
fixed during the jump. Indeed the initial signal reaches none
of its parts, and no direction supported outside it can signal
to it in this scan. Its prices and internal records are
unchanged. Strict contacts to moving parts may still change
when their opposite endpoints are transformed. One may stop at a prescribed earlier time by reducing
$Q$.

\subsection{What survives a jump}\label{dc:persist}

The next equality space is computed after opening every expired
branch. The useful property is surjectivity on several coordinates
at once.

\begin{lemma}[Persistence of the falling projection]\label{dc:survive}
Fix a positive jump, possibly stopped by the horizon. Let
$I_-$ be its falling axes other than the source, in the
coordinates elected for this jump. At its right endpoint,
first keep each group as a single virtual part with its pivot,
even if its length just expired. Let $W_0$ be the response
span in this auxiliary equality problem. Next open the
expired parts and let $W_1$ be the response span on the
actual endpoint equality table. Let $U$ be block diagonal,
with the equal-price block $T_{=}$ of Section~\ref{dc:make}
on each opening and identity elsewhere. Then
\[
                    W_0|_{I_-}=(U W_1)|_{I_-}=F^{I_-}.
\]
In particular all surviving falling coordinates and the
functionals $f^{\mathsf T}$ of the expiring pivots can be
prescribed simultaneously on $W_1$.
\end{lemma}
\begin{proof}
Immediately after the initial change of coordinates, use the
source and the moving groups as vertices. For each nonzero
equality contact from a falling axis to a rising axis in a
different group draw the corresponding directed edge, allowing
the source as a tail. We claim every moving group is reachable
from the source. Keep only the falling subspaces of reachable
groups, expressed in the \emph{old} coordinates. They lie in
$W$, are mutually orthogonal for the old equality form and are
killed by the masked source. In an unreachable moving group the
falling directions are orthogonal to the retained subspaces and
to the source. The rising directions there are also orthogonal
to both, since otherwise an edge reaches this group. Together
these directions span the entire group by invertibility of
its shear. The same orthogonality to the retained subspaces
and source holds on the entire dark space.

Use Lemma~\ref{dc:upper} on the original choices, taking
unreachable and dark parts as discarded. The falling subspace
of a full group is a hyperplane, while that of a level-one
group is the pivot line and the only nonempty local choices
there are pairs through that pivot. This verifies the
codimension hypothesis. The retained sum must therefore
contain $W$. Omitting any moving group would remove a nonzero
direct summand of $W$, proving reachability.

Every falling-to-rising price sum is constant. Thus at the
right endpoint before opening the directed contacts are
exactly the old ones. No two rising axes have a tight
contact there, since their sum increased strictly.
Fix $i\in I_-$ and take a shortest path from the source to
its group, with successive groups $G_1,\ldots,G_d$.
Write $b_0$ for the source. Choose a witnessing contact
from $b_{j-1}$ to $a_j$ for each step, so $a_j$ rises
and $b_j$ falls in $G_j$, putting $b_d=i$. A shortest path
has no repeated group. In each of its groups the two axes
$a_j,b_j$ are a virtual pair because one is the pivot.
Choose these pairs in pivot-first order and leave all other
groups empty.

Consider the odd cofactor deleting $i$. Counting the source
as falling, the remaining list has $d$ falling and $d$ rising
axes. Since no two rising axes can match at equality, a
falling-to-falling equality cannot contribute either. In the
endpoint equality matrix $A^*$ including the source, form
\[
       L_*=\bigl(A^*_{b_{j-1},a_k}\bigr)_{1\le j,k\le d}.
\]
The cofactor is $\pm\det L_*$, by matching the two lists in
permutation order. The diagonal entries are nonzero. An entry
with $j<k$ would, if nonzero, give a shorter path by skipping
$G_j,\ldots,G_{k-1}$. Thus $L_*$ is triangular and the cofactor
is nonzero. The only other possibly nonzero entries of this
response on $I_-$ are in groups at strictly smaller distance.
One such vector for each $i\in I_-$ gives, in distance order,
a triangular projection matrix with nonzero diagonal. This
proves the assertion for $W_0$, also when $I_-$ is empty.

To pass to $W_1$, write $A_0$ for the old endpoint mask
between different groups and $c_0$ for its masked source.
Write $A_{\rm in}$ for the direct sum of the inserted
interchild equality forms at the openings, extended by zero.
In child coordinates the new equality form and source are
\[
              A_{\rm in}+U^{\mathsf T} A_0 U,\qquad
              c_0^{\mathsf T} U .
\]
Indeed a term involving a strictly cheaper pivot addition
cannot contribute to an equality entry, by the opening rule
in Section~\ref{dc:make}. For a test row $z^{\mathsf T}U$
in child coordinates we may therefore contract first with
$A_{\rm in}$, apply $\Lambda U$, and then use the old
equality form, source and test $z^{\mathsf T}$. This follows
from the two contraction identities, with $U$ extended by the
identity at source and test.

At each opening apply this first contraction and coordinate
map to the virtual words of the newly exposed children.
For the expiring pivot $h$, retain provisionally just the
scalar and pairs through $h$. These are exactly the terms
that would survive a positive outward stretch. By the converse
argument of Section~\ref{dc:make}, the retained terms span $1$
and all $e_h\wedge e_j$, $j\ne h$. In particular we can realize
the pair required by a path as the retained part of a linear
combination, cancelling any unwanted scalar with the empty
choice. Each additional term in that combination has strictly
more rising than falling axes. Indeed only $h$ fell in this
part, and the extra terms have degree two without $h$ or
degree at least four.

Make these substitutions independently at all openings on the
path. At the other openings take empty choices. For any old
falling coordinate $a$ use $z=e_a$ in the preceding identity.
The test in child coordinates is $e_a^{\mathsf T}U$, namely
$e_a^{\mathsf T}$ at a surviving axis or $f^{\mathsf T}$ at an
expiring pivot. In the old endpoint coordinates the test can
pair only to a falling axis. Count the test as rising and
the source as falling. With only the specified path pairs the
counts are equal. Each extra term has a strict excess of
rising axes. No two rising axes can be paired in the remaining
contraction, including within a group since all such blocks
of $A_0$ are zero. Hence no term with an excess contributes.
The scalar obtained is precisely the old path response tested
at $a$. The coefficients in the linear combination are products
of the local coefficients on disjoint children, independent of
$a$. Thus one vector in $U W_1$ recovers the entire projection
of each path response. Surjectivity follows.
\end{proof}

\begin{corollary}[Restrictions on changes]\label{dc:hot}
At the next jump each old hot group is contained in a hot group.
If it remains alone it retains its pivot. Every level-one part
that does not open stays at level one or joins a hot group.
No record created in the experiment opens in the same experiment.
\end{corollary}
\begin{proof}
Projection onto all tips of an old hot group is surjective by
Lemma~\ref{dc:survive}. Since there is at least one tip, the
group cannot become dark or be reached only at its pivot.
If it stays alone, an equation with zero pivot coefficient would
force a relation among its tips, so the pivot priority keeps
its pivot. On a surviving level-one part the projection onto
the pivot is nonzero, excluding a dark part. Containment follows
since an unopened part cannot split. All new records are hot
and remain inside a hot top group, which never shortens.
\end{proof}

\paragraph{An ordered forest.}
For the rectangular bounds impose two further conditions on the
initial forest at \emph{every} stored level.
\begin{enumerate}
\item Every part without a row consists of exactly two axes.
\item If a child $X$ has at least three axes and contains all
rows of its parent, the parent has the same pivot as $X$ or
the pivot changes from a row of $X$ to a column of the parent.
\end{enumerate}
The two-axis initial forest has these properties. Their
preservation on rebuilding an ordinary physical forest is
shown in Lemma~\ref{rs:compress}. Neither is needed for
the direct implementation or for Lemma~\ref{dc:survive}.

We verify their preservation by motion. A pop exposes children
already satisfying both requirements. Extending a length does
not change the forest. In a new parent containing several old
parts there was a merger of different groups in the scan.
One of the two conflicting directions must have been on the
row side, since $A$ is bipartite and the directions have one
side each. Hence the parent has a row. With only one child
the set of axes did not change. This proves the first property.

For the second let $f$ be the input equation of the full group
in the internal test of Theorem~\ref{dc:partition}, and $k$ the
old pivot of the specified child $X$. By the first property
$X$ has a row. If $f(k)\ne0$, the first pivot list forces $k$.
Otherwise the projection of $\ker f^{\mathsf T}$ to the
at least two tips of $X$ cannot vanish, since that would impose
at least two independent equations. Some internal response
therefore has a nonzero cofactor on a tip $i$ of $X$. The
chosen word in $X$ must have been $k,i$. In a nonzero matching
term after deletion of $i$, the pivot $k$ cannot match the
input since $f(k)=0$. Thus both $k$ and the input must match
outside $X$. All those outside axes are columns. It follows
that $k$ is a row and that $f$ has a nonzero column position.
As $f$ has a single grade, the elected pivot must be a column.
The reasoning also applies when other groups open at the
same time.

\begin{proposition}[Rectangular count]\label{dc:count}
Let $M_0$ be the number of positive records initially present,
counting each distinct part at each depth just once. In an
ordered forest, the number of jumps is at most
\[
             \min\{q,\ 2M_0+n(16m+23)+1\}.
\]
Among the \emph{right} boundaries of the jumps, at most
$2M_0+7n+1$ have an opening or a change in levels, groups or
elected pivots, counting the final stop in all cases. At
most $n(16m+16)$ new records are created, counting each push
once per group including a nontrivial one-child push.
\end{proposition}
\begin{proof}
There is nothing to prove for zero duration. At each jump
its stage consists of the levels and elected pivot address of
every axis, so equality of stages includes equality of groups.
For each $i$ let $b_i$ count the positive records with pivot
$i$ on its stack \emph{before} this jump. The sum of these
counts initially is $M_0$. Indeed each positive record occurs
on all stacks of its axes but is counted only at its pivot,
even if that pivot is used at several depths. To track just
the cold part of this count put
\[
 d_i=\begin{cases}
       0 & \text{if hot},\\
       2b_i & \text{if a level-one pivot},\\
       2b_i+1 & \text{otherwise}.
     \end{cases}
\]
Each $d_i$ is nonincreasing from one stage to the next.
A hot axis stays hot by Corollary~\ref{dc:hot}, and a cold
axis gains no record during this jump. If it becomes hot
at the next stage its new $d_i$ is zero. When a cold pivot's
branch opens, $b_i$ drops by one, paying even for a possible
extra unit and giving a strict decrease of $d_i$. At a cold
pivot that does not open, if it stays cold it keeps its
address and its level cannot decrease, so no extra unit can
appear. At any other cold axis the extra unit was already
included.

Use also the integer
\[
         B=\sum_i d_i+4\,\#\{\text{cold axes}\}
                            +\#\{\text{hot groups}\}.
\]
The last two terms never increase in sum. If $a$ new axes
become hot, the number of hot groups can grow by at most
$a$, since old hot groups cannot split, and every new group
missing all of them uses a newly hot axis. Thus $a>0$ gives
a strict decrease. At $a=0$ a fusion of old hot groups gives
a strict decrease as well. Consequently at equality all hot
groups and pivots are unchanged by Corollary~\ref{dc:hot}.
No cold part opened, since this strictly decreases $d_i$ at
its pivot. Without an opening, a part that stays cold keeps
its pivot and membership. A level-zero pivot becoming level
one would also have decreased $d_i$. Hence equality of $B$
forces the whole stage to be unchanged with no opening.
Initially $\sum_i d_i\le 2M_0+n$ and the last two terms of
$B$ sum to at most $6n$, so $B\le2M_0+7n$. Each boundary in
the second assertion other than the final stop spends at
least one unit of $B$.

For a finer bound give each hot axis $i$ in a group $G$ with
pivot $h$ the following integer, using the \emph{end} prices
$p'$ of this jump and the row set $R$. Define
\[
 g_i=1+16|G\cap R|+4\min\{|G|,3\}
       +2{\bf1}_{h\notin R}+{\bf1}_{p'_i<p'_h}.
\]
Give a cold axis zero. Then $0\le g_i\le16m+16$. Compare
with the next jump, writing $p''$ for its end prices.
An old hot group can only grow. A gain in the row count or
in the truncated size dominates any loss in the last two
terms, whose sum is at most three. If neither grows, a two-axis
group has stayed alone and retained its pivot. A group of at
least three axes is either unchanged or has become a child
containing all the rows of its new parent. In the latter case
the ordered-forest rule applies. Thus the pivot is unchanged
or moves from row to column, gaining two in the latter case
against a possible loss of one. At an unchanged pivot $h$,
for each old tip $i$ and next duration $t'>0$,
\[
               p''_i-p''_h=p'_i-p'_h-2t'.
\]
This holds even when the group absorbs others. The last
indicator cannot fall and rises if $p'_i=p'_h$. Consequently
$g_i$ never decreases. It increases strictly when an axis
becomes hot, when its hot pivot changes, or when a hot tip
starts a jump tied with its new pivot.

Use all $g_i=0$ as the baseline before the first jump.
In each group that pushes, at least one axis gains a unit.
If there is no newly hot axis and no change of pivot address
at any member, the group already had just this pivot before
the jump. A push then requires a nonzero shear coefficient,
and its position was tied with the pivot at the start.
Different pushes at this time use disjoint groups. Summing
the increases of $g_i$ gives the third assertion.

Between consecutive jumps with unchanged $B$, some decreasing
contact has become tight. No part opened, and this contact
is between distinct groups or incident with the source. It
is still present before the new shear. If every new shear
were zero, the same contact would be tight and decreasing at
the start of the next jump, contradicting the positive duration
proved in Theorem~\ref{dc:motion}. Thus some nonzero shear
occurs and some $g_i$ increases. The nonnegative integer
\[
                   B+n(16m+16)-\sum_i g_i
\]
therefore decreases strictly at each boundary followed by
another jump. Its initial bound and one final jump give the
first assertion.
\end{proof}

This proof bounds how often the exposed structure changes.
The work per change needs a separate estimate. For instance
a new one-child record can have many axes with zero scalar.
The handling of those records in the long experiment will use
sparse lists. For each fixed address, the same argument bounds
by $16m+16$ the number of hot jumps in which that address
changes its \emph{pivot address} or has a nonzero
forward shear coefficient. The first hot jump can be counted
even if neither occurs. A change in the members of a group
alone need not earn anything at such a fixed address.
\subsection{Reading every two-singleton probe on one trajectory}\label{dc:probe}

\paragraph{A moving lower bound with an exact readout.}
Consider an external test row $z^{\mathsf T}$ with no direct
contact to the source. Let $\mathcal P(z)$ be the set of fees
of choices giving a nonzero full scalar test with this row
and the source. Use the underlying choices of this experiment,
including any auxiliary gate pairs. Sum their fixed fees, with
no fee for the two external axes. By Theorem~\ref{dc:motion},
$\mathcal P(z)$ is unchanged along a trajectory when the row
is transported. For a nonzero row write
\[
                    r(z)=\min_{i:\ z_i\ne0}(p_i-u).
\]
This is a scan of the current row at the current outward prices.
The changes of coordinates are invertible, so a nonzero row
stays nonzero. A zero row stays zero, has no successful choice
and is reported as absent without taking a minimum.

\begin{lemma}[Capped minimum]\label{dc:read}
For a nonzero row on one positive jump of duration $t$ let
$r$ be the initial scalar and $r'$ the final one. Then
\[
     r\le r'\le w\quad(w\in\mathcal P(z)),\qquad
     r+t\le r'\ \text{or}\ r'\in\mathcal P(z).
\]
The same statement holds for the entire trajectory with $t$
its total duration. In particular, if $r\ge-M$ at the start,
after $M+L+2$ units a final scalar at most $L$ is the exact
minimum fee. A larger value means there is no fee at most $L$.
Here $M,L$ are nonnegative integers and $\mathcal P(z)$ may
be empty.
\end{lemma}
\begin{proof}
At any time give the test axis price $-u-r$. Its contact
inequalities are precisely $p_i-u\ge r$ on its support.
Including both external axes in Lemma~\ref{dc:ports}, the
full scalar test has total price $w-r$ for a choice of fee
$w$. Nonvanishing requires $w\ge r$. For $w=r$ the equality
mask therefore suffices. Conversely, suppose some virtual
choice gives a nonzero test at the mask with the source
and the minimizing entries of this row. All axes in a
contributing matching are paired at price sum zero. So the
virtual words have combined price $r$. Expand them in equality
responses with the same two sums in each part, as in
Lemma~\ref{dc:ports}. Some tuple has nonzero test, hence
nonzero full test at that same fee. These arguments use only
price inequalities on the external rows. Even a row supported
on both sides can be used.

Let $\bar z^{\mathsf T}=z^{\mathsf T}S$ be the row after the first
shear of a jump. This shear is invertible within price classes.
Hence $r$ can be computed on $\bar z$ before the motion of the
prices. At the far end, each opening acts on a row on the right by
the stored $T$. A component can be added only from an address of
no greater price. The inverse has the same property. Thus the
minimum at the end also can be computed on $\bar z$, now at
pre-opening endpoint prices. For every $\bar z_i\ne0$ we have
\[
                  p_i+t v_i-(u-t)\ge r+t(1+v_i).
\]
This proves monotonicity. If $r'<r+t$, every minimizer in these
coordinates belongs to the falling set $I_-$.

Restrict $\bar z$ to those minimizers, setting its other
coordinates to zero, to obtain $z_*$. Only additions at equal
price contribute to the final row at its least support price.
Thus its minimizing portion is exactly $z_*^{\mathsf T} U$,
with $U$ from Lemma~\ref{dc:survive}. The functional
$z_*^{\mathsf T}$ is nonzero on $F^{I_-}$. Since the projection
of $U W_1$ onto those axes is surjective, $z_*^{\mathsf T}U$
cannot annihilate $W_1$. At least one virtual choice gives a
nonzero equality test. By the first paragraph, $r'$ is attained.

Once attained the bound cannot change, by monotonicity and the
invariance of $\mathcal P(z)$. Until then it increases by at
least the elapsed time. This proves the multi-jump statement,
including a zero duration. At the specified horizon $r+t>L$,
so the cutoff rule follows.
\end{proof}

\begin{example}[One tight contact gained, one lost]\label{dc:tiny}
Use two flat parts with pivots first, a row pair $h,x$ and a
column pair $k,y$. Give the source price $u=0$ and input
$c=e_h$. Let $K_{xk}=K_{xy}=1$ be the only nonzero entries
in the rectangle. Use $z=e_y$ as the output test and move for
two time units. The prices and the output are
\[
\begin{array}{c|r|rrrr|r}
 \text{elapsed time}&u&p_h&p_x&p_k&p_y&r(z)\\ \hline
 0&0&0&0&2&0&0\\
 1&-1&1&-1&1&1&2\\
 2&-2&2&-2&2&0&2
\end{array}
\]
At first $x$ is issued from the row part, and reaches the column
part only at $y$. Thus the latter issues $k$. The two falling
axes $x,k$ use up the slack of their contact in one unit.
The next scan sees both $k,y$ from $x$ with equal coefficients,
so the column part is full with equation $\xi_k+\xi_y=0$.
The pivot $k$ is retained. The shear uses $e_y-e_k$ in the
new position $y$. It clears $K_{xy}$, keeps $K_{xk}$ and
preserves the test $z$. Now $k$ rises and $y$ falls. The
constant output over the last unit certifies attainment by
Lemma~\ref{dc:read}. Directly, the only successful choice
uses both pairs, with forced matches to $h$ from the source
and to $y$ from the test, and with $x$ matched to $k$.

The same initial rectangle and prices also permit a stored
record of length one on $k,y$ with one flat child, inner prices
$(1,1)$, zero internal form and $\alpha_y=-1$. Its full
two-axis word is still $e_k\wedge e_y$. This time the arrival
of $x,k$ coincides with the opening of the record. The inverse
change of coordinates at that opening already clears $K_{xy}$
since $1+(-1)\cdot1=0$. Thus the second scan sees only $k$
from $x$ and needs no shear. The table of prices is the same
in both experiments, in every characteristic.
\end{example}

\paragraph{Which row to carry.}
Use the gate pairs $(g_i^\circ,x_i)$ of Section~\ref{dc:physical}.
In a stationary dictionary each is a flat part with pivot
$g_i^\circ$ and prices $0,-2\lambda_i$ respectively. Each gate
is isolated in $K$. The source has price zero and input
$c=\sum_{i\in I} e_{g_i^\circ}$. The numerical trial below may
first replace $\lambda$ by a temporarily lower vector $\lambda'$.

Carry the \emph{unit row on the gate} $e_{g_i^\circ}^{\mathsf T}$
for each live singleton $i$. To make a row, read the stored
address of $x_i$, read the pivot at that address and put one
at the matching coordinate and zero elsewhere by comparing
each axis address with this pivot. Rows for inactive singleton
indices may use default addresses and are ignored on readout.
Subsequent row changes are exactly the right multiplications
by $S$ at formations and by $T$ at openings in
Section~\ref{dc:moving}. The answer for $i$ gives a capped minimum
over possible partners without identifying a partner.

\paragraph{Keeping the test for each label set.}
At a boundary where the dictionary is on real pairs, let $(B,I)$
be the present basis. Fix a set $P$ of real pair labels and
$X\subseteq I$ separately. Use the uncontracted table $K$ with
all contacts, including the strict ones. Write $r_K(e_S)$ for
the constant coefficient after contracting the word on the
axes of $S$ by $K$, with value one on the empty word. We maintain
\begin{equation}\label{dc:fixed}
 \begin{gathered}
  S(P,X)=\operatorname{ax}(P)\cup\{x_i:i\in X\},\\
  r_K(e_{S(P,X)})\ne0
   \quad\Longleftrightarrow\quad
  (B\triangle P,I\setminus X)\text{ is a basis.}
 \end{gathered}
\end{equation}
The fee of the real pairs on this support is
$2(g(B\triangle P)-g(B))$. Section~\ref{ft:wire} proves
\eqref{dc:fixed} by induction over real boundaries. A deferred
period is one step. Proposition~\ref{rs:realtie} uses the
induction hypothesis at entry to that period. Release supplies
the assertion at the next real boundary.

To see why labels matter, take two singleton units as the basis,
$B=\varnothing$, a pair $a$ giving the identity matrix and
a pair $b$ giving two zero columns. Set both singleton prices
and both working costs to zero. Interchanging the labels would
preserve the set of attainable fees for every $X$. Yet only
$a$ can replace the two singletons. Raising $g_a$ alone to four
would give the correct fee eight and the interchanged fee zero.

\paragraph{Passing to fee sets.}
For a stationary dictionary on real labels before a temporary
cut, vary $P$ in \eqref{dc:fixed} and retain just the fees.
For every $X\subseteq I$, the set of fees on the \emph{real}
parts alone for which the full scalar test with the additional
axes $\{x_i:i\in X\}$ is nonzero equals
\[
          \{2(g(J)-g(B)):(J,I\setminus X)
                                 \text{ is a basis}\}.
\]
This holds initially by Section~\ref{dc:physical}. For odd $|X|$
both sets are empty, by parity of the degree in the test and
of the number of columns in a basis. We show below that the
committed step preserves this invariant without requiring the
temporary trial to do so. For changes by exchange, see
\eqref{rs:toggle} and the fee identity following it. After
an observation the signs still refer to the same membership
mask, and Theorem~\ref{rs:repair} supplies the new fees. This formulation keeps every
attainable fee, including those of bases far above the minimum.

\begin{lemma}[Two gates]\label{dc:two}
For the unit test on gate $i$ in a stationary dictionary whose
mate prices use $\lambda'$, the exact set of successful fees is
\[
 \bigcup_{j\in I\setminus\{i\}}
 \left\{2\bigl(g(J)-g(B)-\lambda'_i-\lambda'_j\bigr):
              (J,I\setminus\{i,j\})\text{ is a basis}\right\}.
\]
\end{lemma}
\begin{proof}
A scalar term has to use the test row, so it chooses part $i$
and pairs the test to its gate. The source can only match another
gate, in a chosen part $j\ne i$. There is no partner for a
third chosen gate. The two forced matches leave just $x_i,x_j$
and the real responses. In the full alternating test, moving
the forced positions to the front changes the entire scalar
by a common sign. Equivalently one can expand the Pfaffian
along those positions before any internal contractions.
For a fixed choice of parts the second gate is determined,
so no cancellation between different partners is involved.
The two auxiliary fees add $-2\lambda'_i-2\lambda'_j$ to the
fee on the real parts. The stationary invariant now gives
both inclusions.
\end{proof}

\paragraph{The table for a candidate width.}
Use the numerical tree and the nonadjacent selected vertices of
Section~\ref{wt:moves}. Let $v(i)$ be the site of singleton $i$,
$b_v$ the minimum length of an edge incident to $v$, infinity
when there is no such edge, and $\Delta_v$ the endpoint defined there.
For trial width $d\ge0$ put
\[
 \beta_v=\begin{cases}
             \min(d,b_v)& v\ \text{selected},\\
             0&\text{otherwise},
          \end{cases}
 \qquad
 z_i=\lambda_i+\beta_{v(i)},\qquad
 \lambda'_i=z_i-d .
\]
Here $z_i$ is a numerical price, distinct from the general test
row used in Lemma~\ref{dc:read}. On a temporary copy add
$2(d-\beta_{v(i)})$ to each mate price. This gives $-2\lambda'_i$,
can only improve the contact inequalities, and preserves
the required parity. It does not change the contacts or stacks
of real parts. No claim of feasibility is made for the trial
prices $z_i$ themselves.

Perform one single-source experiment of duration $4d+2$ with
all unit gate tests present. In Lemma~\ref{dc:read} the initial
minimum is zero on every live row, so $M=0$ and $L=4d$ suffice.
At the end, for each transported row scan for the last address
of maximal $-p_j$ among nonzero entries. If present, set
$v=p_j-u$ using the terminal prices. Report $(1,v)$ if
present with $v\le4d$, and $(0,0)$ otherwise. Replace a
report with first bit zero by the cap $4d$, and use $v$ for
first bit one. By \eqref{wt:lower} with no removal,
$g(B)=b(I)$. Thus for fixed $i,j$ the minimum in
Lemma~\ref{dc:two}, when finite, is
$4d+2(\mu_{ij}-z_i-z_j)$. By Lemma~\ref{dc:read} we get
\[
 q_i(d)=\min\left(\{4d\}\cup
      \{4d+2(\mu_{ij}-z_i-z_j): j\in I\setminus\{i\}\}\right).
\]
We omit nonexistent partners in evaluating the mathematical
formula. The algorithm uses the row minimum and the cutoff.
The gates can lose their isolated status during this temporary
experiment. All subsequent tests refer to the transported
rows and to the same original fees. A new candidate width always
starts from the stationary dictionary.

For a selected vertex $v$ return the smaller of $\beta_v$ and
all the numbers
\[
      \left\lfloor\frac{\max\{0,4\beta_v+q_i(d)-4d\}}4\right\rfloor
                    \qquad (i\in I,\ v(i)=v).
\]
Initialize the minimum at $\beta_v$ to include empty sites.
For unselected vertices return zero. To verify the formula, fix
an integer $0\le y\le\beta_v$ and impose
\[
                  4(y-\beta_v)\le q_i(d)-4d .
\]
The cap itself imposes no restriction since the left side is
nonpositive. If $v(j)\ne v$, the first edge of the path pays
for the price increase at $v$. When both endpoints move the
two first edges are distinct by nonadjacency. Hence
\eqref{wt:two} gives $\mu_{ij}\ge z_i+z_j$, so that this
partner also gives no restriction. For a partner at $v$ the
inequality reads $2y\le\mu_{ij}-\lambda_i-\lambda_j$.
Every finite right side here is a nonnegative even integer by
Section~\ref{wt:moves}. In particular $y=0$ always works,
which justifies the truncation at zero in the formula.
Taking the largest admissible $y$ for all live $i$ at $v$
gives exactly $\min(d,\Delta_v)$.

With $r_0$ row labels, $V$ vertices and $e$ cut slots, the
numerical work per probe on the site and incidence arrays is
$O((r_0+V+e+1)^2)$. Test each incidence, sum the selected
decreases at each edge and scan the live row labels at each
vertex, as in Section~\ref{ft:fold}. To charge the temporary
mate adjustment, accumulate $d-\beta_{v(i)}$ by the stored
mate addresses in a zero array and add twice the result at
each axis in one pass. The addresses of live mates are distinct.
This pass, construction of the extra rows and their readout
together cost $O((r_0+1)(n+1))$ by individual entries. The
cost of transporting the rows is included in the matrix
procedure below.

\paragraph{Common and individual endpoints.}
Here $\delta$ denotes a displacement and $D$ a numerical bound.
These letters are local to this width search. They differ from
the exponent slack and threshold in Section~\ref{sec:bands}.
For a common step the predicate that every selected output is $d$
is exactly $d\le\delta=\min_v\Delta_v$, the minimum being over
selected vertices. For the individual step of rule 3 the predicate
that some selected output is $d$ is $d\le\delta=\max_v\Delta_v$.
At decision points where movement is called, there is at least
one selected vertex and $1\le\delta\le D$, where the program
computes
\[
           D=1+\sum_a|g_a|+\sum_i|\lambda_i|+\sum_e q_e .
\]
Here $q_e$ denotes a cut length. The sums use the full
arrays, including inactive indices and all cut slots. They
cost $O(p_0+r_0+e+1)$ by three linear passes. An incident
minimum, if finite, is at most the last sum. For a finite
local threshold $y=(\mu_{ij}-\lambda_i-\lambda_j)/2$ we have
\[
                     2y\le 2\sum_a |g_a|+\sum_i|\lambda_i|
\]
since each basis cost has absolute value at most
$\sum_a|g_a|$. Thus every finite endpoint is covered.
Section~\ref{wt:moves} gives the existence of selected
vertices and positivity and finiteness of the endpoints
at a ready state with live singletons, including the case
of a single vertex.

In the two outer bands use the common predicate at
$1,2,4,\ldots$ until its first failure at $d_0$. A guard of
$D+1$ doublings suffices since $2^{D+1}>D$. The guard need
only be stored and decreased on actual iterations. The result
satisfies $\delta<d_0\le2\delta$. Bisect $[0,d_0]$ for the
first rejected argument. On a failing midpoint replace the
right endpoint by the midpoint, otherwise replace the left
endpoint by the midpoint plus one. The first failure stays in
the interval and its new length is at most half its previous length,
rounded down. With length measured by endpoint difference, after
$\lfloor\log_2(d_0+2)\rfloor+1$ iterations it is zero. This
iteration count is obtained by repeated halving. Any remaining
iterations after reaching length zero retest the same failure.
Subtract one at the end. One final measurement at $\delta$
gives the displacement vector, equal to $\delta$ at every
selected site and zero elsewhere. This takes
$O(\log(2+\delta))$ probes, all of width at most $2\delta$.

For rule 3 make just one probe at $D$, obtaining all individual
endpoints. Scan the selected sites for their maximum $\delta$.
Clipping the vector to $\delta$ leaves it unchanged, and equals
the measurement that would have been made at $\delta$.
This is why the maximum predicate specifies the same result as
the single large probe. Its duration may depend on the magnitudes
of input prices. The implementation for this case must use
events and the count of Proposition~\ref{dc:count}.

\paragraph{Committing the displacement.}
Let $\eta_v$ be the chosen vector, zero off the selected sites,
and $d=\max_v\eta_v$. Write $\widehat\lambda_i
=\lambda_i+\eta_{v(i)}$. The numerical price proof of
Section~\ref{wt:moves} gives feasibility at these prices with
the incident lengths shortened. Include here the case of a
permitted partial or unit step. Start again from the stationary
dictionary on real labels. This time add $2(d-\eta_{v(i)})$
to each live mate's price. Its new value is
$2d-2\widehat\lambda_i$. The changes are nonnegative and even.
Use the source alone, for duration $2d$. Unit rows used in
the following proof can be followed mathematically since they
do not influence the motion.

\begin{lemma}[Protection and reset of gates]\label{dc:commit}
Every dummy gate and mate remains a flat two-axis part with
the original gate pivot during the committed experiment.
At the end its two prices in gate, mate order are
$2d,-2\widehat\lambda_i$. Resetting all gate prices and the
source price to zero gives another stationary dictionary with
the full fee invariant. The terminal equality table on the
real parts and the mate axes detects exactly the tight removals
at the new prices.
\end{lemma}
\begin{proof}
Use Lemma~\ref{dc:two} at $\lambda'=\widehat\lambda-d$.
By \eqref{wt:lower} the fees on every gate test are at least
$4d$, since each involves two mates and
$g(J)-g(B)-\widehat\lambda_i-\widehat\lambda_j\ge0$.
Transport preserves the fee set. Suppose inductively that up
to the start of a jump, at elapsed time $a<2d$, all dummy
parts, gate pivots and unit rows have remained fixed, with
gate prices $a$ and mate prices $2d-2\widehat\lambda_i-a$.
The source still has entry one precisely at the gates and its
price is $-a$. Each gate $g$ gives a lower bound $2a<4d$ in
Lemma~\ref{dc:read}. It cannot be attained. Hence the projection
of the current equality response space on $g$ is zero, since
a nonzero projection would give a tight test. Yet the masked
source sees $g$ directly. The part must therefore be full,
by the initial signal in Section~\ref{dc:scan} at its pivot.
The hyperplane of its group is contained in $y_g=0$, so by
equal dimensions it is exactly $y_g=0$.

We show that the group contains no other part. Work inside
it with the equality matrix $A_G$ and input $e_g$, its
normalized equation. Write $x$ for the mate of $g$. A nonzero
internal response $y$ requires choosing $g,x$ so as to match
the input to $g$. In the odd kernel equation of
Section~\ref{dc:exposure} on this choice, the row of $x$
has zero input coefficient. Extending $y$ by zero at unused
addresses gives
\[
                          A_G[x,*]\,y=0 .
\]
This is true also of zero responses. By Theorem~\ref{dc:partition}
the internal responses span the entire hyperplane $y_g=0$.
Thus $A_G[x,*]$ can have an entry only at $g$, and even this
entry is zero since the gate is isolated. In every successful
internal test the test axis must now match $x$. Consequently
every response is supported on $x$. The hyperplane has
dimension at most one, so the group consists of the dummy
pair alone.

The only eligible pivot in that group is $g$ and its shear is
the identity. The pivot rises and its mate falls at unit speed.
By the single-part rule in Section~\ref{dc:make} no stack cell
is pushed. All other shears and openings act on disjoint
coordinates. They preserve the zero gate rows of $K$, the
source and the unit gate tests. This proves the induction up
to and including the last boundary. No further positive jump
is begun there.

For a fixed set of prescribed mates omit the dummy parts and
use these mates as external axes. Every change on the remaining
parts preserves all their full tests with these axes and their
fees, by Proposition~\ref{dc:branch}. This proves the stationary
invariant on real parts. The nonzero source entries identify
exactly the isolated gates. Scan this one row and set gate
prices to zero. Reset the source price to zero too. The
source contacts remain tight, the gates have no other contacts
and the change at each gate is even. Thus all the conditions
hold again. At $d=0$ the procedure is the identity.

For the terminal selection drop the source and the gates and
prescribe the mates for $X$. Their prices sum to
$-2\widehat\lambda(X)$. By the invariant and
Lemma~\ref{dc:ports}, a regular equality test on the virtual
pairs and these axes exists precisely when
$(J,I\setminus X)$ is a basis with
$g(J)-g(B)=\widehat\lambda(X)$ for some $J$. The terminal
table and the rearmed dictionary are read from the same last
state.
\end{proof}

\paragraph{Elementary common steps in a middle period.}
A step with $\eta_v=1$ at the selected sites uses $d=1$,
with compensation $2$ at each idle mate and zero at a moving
one. There are at most two positive jumps. The direct
implementation may use a third inspection for termination.
We give the argument also for the temporary cuts used in
Section~\ref{ct:middle}. In that case we need the exact
correspondence of zero-fee tests in Proposition~\ref{rs:realtie}
at each reached position. We do not assume that cutting
preserves every positive fee.

Here is the protection induction for this case. Assume the
prospective numerical prices $\widehat\lambda$ are feasible.
At the start of a positive jump we have elapsed time
$a=0$ or $1$. The mates still have prices
$2-2\widehat\lambda_i-a$, the gates have price $a$ and the
source has price $-a$, initially by construction and then by
induction. Use the still unreset dictionary. If a projection
on a gate were nonzero, test at that gate with external price
$-a$. The two forced matches from the proof of Lemma~\ref{dc:two}
have price sum zero. Removing the matched gates and the two
external axes gives a nonzero equality test on the exposed
parts with precisely two prescribed mates. By
Lemma~\ref{dc:ports} it has a realization at total price zero
on the exposed leaves. At each virtual leaf prescribe the
hidden grades by adding back its offsets to the two sums of
the chosen word. Thus $\Psi=0$ in \eqref{rs:totaltest} and
Proposition~\ref{rs:realtie} supplies a real competitor at
those grades. But \eqref{rs:tickcost} with these mate prices
gives $\Psi\ge4-2a>0$. This contradiction proves vanishing of
the projection. The internal argument of Lemma~\ref{dc:commit}
therefore applies, and keeps every dummy pair fixed through
the jump. Only after both ticks do we reset the gates and the
source. In particular, the intermediate odd prices require
no division by two.

At the rearmed boundary run the equality scan of
Section~\ref{dc:scan}. For each issued direction
$v_i=e_i-\tau e_q$ test the two addresses $k=i,q$ for
\[
               c_k\ne0,\qquad [i=k]-\tau[q=k]\ne0
                      \quad\text{in } F .
\]
This uses just the coefficient and address stored at issue
and two source entries. Accumulate a single bit by disjunction,
at constant cost per direction. The scan and test together cost
$O((m+1)(n+1))$. By Lemma~\ref{dc:issued} this bit detects a
nonzero equality test with some unit gate row. The forced
matches and Lemma~\ref{dc:ports} identify it with a zero-fee
test on a set of two mates, in both directions. Thus it detects
exactly a tight two-removal by Lemma~\ref{dc:two} in the real
dictionary, and by Proposition~\ref{rs:realtie} and
\eqref{rs:tickcost} at a cut.

Given
\eqref{wt:lower}, a nonempty tight removal yields a tight
two-removal by Lemma~\ref{wt:pieces}. In fact the exchange
splits into pieces removing zero or two singletons, their
nonnegative cost differences after subtracting removed prices
sum to zero, and at least one piece removes two. Therefore this
single scan also decides whether all positive removals are
exhausted.

To locate the end of a common movement, save the selected
sites and the minimum of $D$ and their incident lengths,
computed by the numerical scans above. After each numerical
unit compare total displacement since the start of this
movement to that cap and check the gate bit. At a positive
integer displacement less than $\delta$, all edges are still
positive. A pair at distinct sites has strictly positive
slack by \eqref{wt:two} at the new prices. For a pair at one
site its threshold has not been reached, or it is at a site
whose prices have stayed fixed since exhaustion. Thus both
tests are negative. At $\delta$, if the cap test is negative,
some same-site pair realizes its finite threshold. A basis
giving the minimum in $\mu_{ij}$ then witnesses a tight
two-removal. Thus at least one test is positive. This proof
justifies the next unit before computing its gate bit,
including in the case of a cut. Each inspection uses only the gate bit and cap test.

\paragraph{A unit that really takes two jumps.}
Here is a local dictionary in which the odd intermediate
prices and an opening at the deadline both occur. There
are two live singletons at one site, with $\lambda_1=\lambda_2=-1$.
Give each gate price zero and each mate $x_i$ price two.
All real pairs have cost zero. One is a flat column pair
with tip $y$ of price $-2$ and pivot $z$ of price $2$.
Three more form a branch of length one. Its children are
a selected row pair $(r,s)$ and two column pairs
$(b,b')$ and $(k,k')$, with all six inner prices zero.
The inner rectangle has just the entries
$K_0[r,b']=K_0[s,k']=1$. Use pivot $k$ and just the shear
coefficient $\alpha_b=1$. Indeed for input $f=e_b+e_k$,
the choices of either column pair alone, either with the
row pair, and all three pairs have responses, up to signs,
\[
               e_{b'},\quad e_{k'},\quad e_s,\quad e_r,
                       \quad e_b-e_k .
\]
These follow by matching the two possible inputs and the
indicated inner contacts. They span $\ker f^{\mathsf T}$,
so the projection argument of Proposition~\ref{dc:branch}
applies. The outer price is one at $k$ and minus one at
the five other axes of the branch.

The only root rectangle entries are
$K[x_1,y]=K[x_2,z]=K[x_1,b]=1$. Together with the two
gate contacts of the source this specifies the committed experiment.
The shear leaves these external contacts unchanged since
the entry at $k$ is zero. The pair $y,z$ replaces the two
units, so $\mu_{12}=0$ and the common width is one.
At time zero $x_1$ sees $y$ at equality. Thus $z$ falls,
and the six-axis branch is dark. The slack one at $x_1,b$
runs out after one tick. Both gates and both mates now
have price one. The branch is reached through its tip $b$,
so its pivot $k$ falls during the second tick. The branch
opens just as $x_2,z$ becomes tight, after this second tick.
The prices of all real axes and both mates are now zero.
Tracking the first unit gate test in the proof, its bound
before reset takes the values $0,2,4$ in order. The two
dummy pairs and $y,z$ give a successful choice of fee four. After
reset the same two-removal is a tight test of fee zero.
\subsection{Finite control and one unmasked table}\label{dc:closed}

We spell out how to run the same mathematical walk with quite
different charges for reading entries. The distinction will be
useful, in particular, when the duration in the trial of
Section~\ref{dc:probe} is much larger than the final displacement.

\paragraph{A finite iteration without the two rectangular assumptions.}
Keep the pivot priority of Section~\ref{dc:scan}. Here we need
no additional condition on how the sides of children in a
saved record affect pivot inheritance.
Write $a_i$ for the initial stack heights, one cell per axis
per positive record. A sufficient count for a bounded loop with
an idle step when $Q=0$ is
\[
     1+\min\left\{q,\ (7n(n+1)+1)
                         \left(1+\sum_i a_i\right)\right\}.
\]
Compute the second argument by a pass over the heights.
To prove sufficiency, consider the stage at the start of each
positive jump, before writing its stack records. Let $D$ be
the sum of the current heights over cold axes. Only hot axes
can gain a cell, and by Corollary~\ref{dc:hot} they stay hot.
Thus $D$ is nonincreasing. An opening strictly decreases $D$,
including when its axes turn hot. Indeed every axis of the
opening part was cold with a positive height, and at least
its top cell has been lost to this sum.

For a group of size $a$ give credit $6a-2$, $6a-3$ or $1$
according as its level is $0,1$ or $2$. Let $\Gamma$ be the total.
If $D$ has not dropped then there was no opening. Each old
group remains intact or enters a merger. Every merger forms
a hot group, with one unit replacing at least two. A group
that remains alone can only rise in level or keep its level,
by Corollary~\ref{dc:hot}. Rising strictly reduces its credit
since $a\ge2$. At fixed level it keeps its pivot, also when
hot. Thus $\Gamma$ does not increase, and equality forces the stage
to be unchanged.

Let $E$ count hot axes strictly more expensive than their
pivots at the \emph{start} prices. When $D,\Gamma$ are both fixed,
a decreasing contact became tight and neither its owners nor
the velocities have changed. If the next shear were zero,
the sum would still be tight and decreasing, contradicting
Theorem~\ref{dc:motion}. A nonzero coefficient therefore occurs
at a hot tip now tied with its pivot. The price difference
between any hot tip and its fixed pivot decreased by twice
the duration. Thus this tip has just ceased to count toward
$E$, and none has been added. We conclude that
\[
            (7n(n+1)+1)D+(n+1)\Gamma+E
\]
is a nonnegative integer strictly decreasing between positive
jumps. Since $\Gamma\le6n$ and $E\le n$, the last two terms sum
to at most $7n(n+1)$. The initial value is therefore strictly
less than the second argument of the minimum, so at most
that many positive jumps occur. Each uses at least one unit.
The displayed bound allows a final check, including when $q=0$.
An implementation testing $Q$ before every jump may simply
stop on the first zero. An idle iteration does not require
an equality scan.

\paragraph{Recovering hidden prices.}
For an axis with current length $l_i$, current owner (pivot)
$h_i$, current price $p_i$, and last prefix sums $(a,b,c)$ as
in Section~\ref{dc:records}, the current leaf price is
\[
       p_i+l_i(1-2{\bf1}_{i=h_i})+a-2b.
\]
An empty stack gives the zero triple. Each positive record
on the path from the leaf contributes $+l$ to its pivot and
$-l$ to its tips on the way up. Subtracting the contribution
of the current length gives the first two terms in the formula.
The prefix stores the sum $a$ of the \emph{previous} lengths
and the sum $b$ of those at which $i$ was pivot. Undoing those
lengths adds $a-2b$. The field sum $c$ is not used for this
read. A push moves the old top length and its pivot indicator
into the two prefix sums, and a pop restores the old length
and pivot and exposes the preceding prefix,
as in \eqref{arx:cell}. A resize changes only the top length.
At a physical two-axis leaf with no positive ancestor a change
may preserve the sum on the pair while changing both prices.
Only the sum is prescribed for a flat pair. Thus one header
and at most one saved-cell read per axis suffice for the
whole list of leaf prices. The cost of each such read depends
on the stack implementation of Appendix~\ref{full:archive}.

\paragraph{Lifting the table.}
Work in one fixed experiment, including the gate pairs in the
leaf coordinates. Keep the source and carried tests as external
rows. At a subtree $X$ let $A_X$ be its internal alternating
form in leaf coordinates and $M_X$ the one-axis map from those
coordinates to the output positions of $X$. For a flat part use
$A_X=0$ and $M_X=I$. A virtual leaf here means just its exposed
part, with any internal self block already removed. For an
internal record with children $Y$, put $V=\bigoplus_Y M_Y$.
With the notation of Section~\ref{dc:make}, the composition
law of Section~\ref{dc:exposure} reads
\[
        A_X=\bigoplus_Y A_Y+V^{\mathsf T}K_0V,\qquad
        M_X=TV .
\]
For the current top parts $X$ write $H=\bigoplus_X A_X$ and
$M=\bigoplus_X M_X$. Thus the entire leaf form is
$A_0=H+M^{\mathsf T}K M$. Every $T$ is invertible with
inverse $S$ and preserves the sides. So $M$ is invertible
on each top part and preserves the sides. Define the
\emph{unmasked} table $C$ by
\[
           A_0=M^{\mathsf T} C M,\qquad
           C=K+M^{-\mathsf T}H M^{-1}.
\]
It is alternating and has zero same-side blocks. Its definition
uses no condition on the prices of entries within a top part.

\begin{lemma}[Unmasked representation]\label{dc:uncut}
At the root, $C$ and $K$ agree between distinct parts.
A forward change with inverse shear $S$ acts on $C$ by
$S^{\mathsf T}CS$, without clearing any blocks. An opening
acts by the congruence with the saved $T$. In both cases the
same rule holds on an augmented table of external rows, changing
only the axis argument of those rows. Consequently a controller
may omit all field matrices from its stack records, while testing
the same scalar contacts at every boundary and during every
jump.
\end{lemma}
\begin{proof}
The correction $M^{-\mathsf T}H M^{-1}$ is block diagonal
on the partition. Hence $C$ agrees with $K$ between parts,
including at the beginning of an experiment in a rebuilt
dictionary using its current leaf form.

At formation let $K_{\rm in}$ be the block diagonal of $K$
on the new groups. Use identity factors for unchanged groups.
By the subtree formula the new data are
\[
 \begin{aligned}
    H'&=H+M^{\mathsf T}K_{\rm in}M,& M'&=TM,\\
    K'&=S^{\mathsf T}(K-K_{\rm in})S,& S&=T^{-1}.
 \end{aligned}
\]
Thus $H'+(M')^{\mathsf T}K'M'=A_0$, and uniqueness gives
$C'=S^{\mathsf T} C S$. The operation on $C$ uses the whole
table even though $K'$ loses an internal block. Changing
only a length never affects $H$ or $M$.

An opening uses the $T$ saved when that record was formed,
which may differ from the shear at the start of the current jump.
It reverses the calculation for the saved record and
takes $M$ to $T^{-1}M$ and $C$ to $T^{\mathsf T} C T$.
In particular on that part the inverse transformation takes
the block of $C$ back to
\[
             K_0+V^{-\mathsf T}\Big(\bigoplus_Y A_Y\Big)V^{-1}.
\]
This recovers exactly $K_0$ between distinct children. The
other entries stay hidden. Simultaneous openings use disjoint
factors. Appending the identity on the external axes proves
the claim for their rows too. In particular the transported
tests are never combined with each other.
\end{proof}

\paragraph{Supplying the table.}
For a flat initial forest $C=K$. A finished movement can pass
its final $C$ to the next one if the leaf form and records
are retained. For a fresh construction from a nonempty
history use the postorder changes of Section~\ref{rs:contacts}.
Start from $A_0$ and apply the inverse shear congruences in
child-before-parent order, without clearing any block. The
total inverse factor on the right is $M^{-1}$, giving $C$.
No inverse by elimination or separate table of size $n^2$ is
needed.
More explicitly, the outer products in \eqref{rs:outerupdate}
act on the whole bipartite rectangle. In the unrestricted
procedure request each row and each column at the common
time just after the last interval. Make the two lists by
linear scans. The prefix masks at this time include every
update. Thus we add their total to the initial rectangle
by a product with the interval count as inner dimension,
even at positions whose first common record was earlier.
This fits \eqref{rs:contactdense} by the very same dimensions
as the prefix products there. In the shallow procedure the rectangle
after the last chain already contains this result. Keep it
at the cost of one rectangular pass, within
\eqref{rs:contactthin}. The numerical controller can thus
keep only the projected stack data of Section~\ref{arx:mem}
during a movement. A later demand for formation contacts
uses the separate construction in Section~\ref{rs:contacts}.

Use address $0$ for the source and $i+1$ for physical axis
$i$, with the rows first. In the rectangle store source
contacts in row zero, rows of $C$ for $i<m$ in the next
$m$ positions and the carried tests after them, all at
column addresses $j+1$ for physical $j$. The contents of
column zero are immaterial. For $i\ge m$ and $j<m$ read
$-C_{ji}$ from the physical row of $j$ to obtain $C_{ij}$.
Return zero for $i,j\ge m$. Thus the argument tested against
the row cutoff uses $m$, even when the array has additional
rows at addresses used also for physical column axes.
See Section~\ref{win:ranges}. To read the root equality matrix,
return zero within an owner and on every nonzero price sum.
On the source row use only the latter test. These conversions
take constant work in addition to a single numerical read.
A nonzero row correction can only use a physical row as its
center. For a zero coefficient use the target's own address
in place of any out-of-range center.

\paragraph{Order of the interfaces.}
We use the following two segments for each positive jump.
\begin{enumerate}
\item From the current masked table, the current prices and
stack headers, compute the stage, coefficients $\alpha_i$,
and the first deadline from lengths and $Q$. Change owner
from the old pivot to the elected pivot and apply the numerical
shears with coefficient $-\alpha_i$. Call this table the
middle table. Pass its stage and speeds to the contact clock.
\item On receipt of the duration and report from the clock,
advance the prices, change the stack lengths, and identify
the opening parts. Apply the numerical shears with the
\emph{positive} saved coefficients at their axes, zero elsewhere,
about the same intermediate owners. Only now return to the
owners at the exposed children. Keep the updated metadata, the
new table and the information for the next equality scan.
\end{enumerate}
A change of owner by itself leaves numerical entries unchanged.
To compute the minimum the clock uses the middle table with
the distinct-owner test. It includes source contacts and
takes the minimum of the deadline and the times to equality
of the nonzero decreasing contacts, as in Theorem~\ref{dc:motion}.
A hidden entry on two falling axes of one group must never
shorten the step. For the report, in contrast, take every
row--axis position, including the source as a row, whose
price sum was positive and has become zero at this duration.
This includes zero cells and pairs with a common owner.
The report may use a directed record for each applicable
orientation, as specified in \eqref{eq:alarmhits}.
Appendix~\ref{full:clock} gives the implementation and cost.

At the end of the second segment use the new owners for the
next mask. A simultaneous opening can be inspected with the
metadata and numerical state on each side of the opening.
Retaining an old state by a handle need not copy its entries.
Every actual lookup still pays the cost of the corresponding
reader. The first segment requires neither the duration of
that jump nor a future list of contacts. A test row is carried
in exactly the same column coordinates as the current form.
At the horizon of Lemma~\ref{dc:read} one scan of this final
row and the prices gives its capped report.
\subsection{Issuing numerical instructions}\label{dc:transfer}

The table of Lemma~\ref{dc:uncut} can change at every jump.
Writing all its entries after each change would be too costly.
We now assume the two ordered-forest conditions preceding
Proposition~\ref{dc:count}, including at every depth in the
input stacks. This section and Section~\ref{dc:schedule} give
instructions for that case. A unit step on a temporary cut
can use the direct procedure of Section~\ref{dc:probe}.
The following program separates changes of direction from
transfers to a numerical array. We prove validity here and
count instructions in Section~\ref{dc:schedule}.
Section~\ref{full:windows} implements the array, including
pending additions and intermediate reads.

\paragraph{Addresses, classes and directions.}
Use a $K$ by $N$ array, with
\[
  m\le n,\quad 20(m+1)\le K\le N,\quad
  n+1\le N,\quad m+1+k\le K,\quad 1\le s,\quad s^2\le K .
\]
Here $k$ is the number of transported rows and $s$ is the
window parameter. In this section $K$ denotes the padded height.
A side of the \emph{array} distinguishes row instructions from
column instructions. In particular the column instruction
range includes the physical row axes. The row instruction
range has width $m+1$, the column instruction range width
$n+1$, both including address zero. Further positions on
each side, including all test rows, have fixed unit directions.
Their numerical entries can change through operations on the
opposite side. A proper
physical column axis can have a nonzero shear only from another
such axis. Hence it needs no row address.

At each boundary use an owner map on $\{0,\ldots,n\}$. It sends
$0$ to $0$ and $i+1$ to $h_i+1$ for a physical pivot $h_i$.
Its classes, except for $\{0\}$, have at least two axes, and
each maps to a representative inside the class. Call a class
of size greater than two large and a nonsource class of size
two a pair. By the forest conditions every large class contains
a physical row. Pair here refers to the address count, including
a gate pair and any two-axis class above a positive record.

For a numerical array $D$ with row directions $L$ and column
directions $R$, the current rectangle is
\[
                        B_{ij}=L_i^{\mathsf T} D R_j .
\]
Use the unmasked rectangle and the additional rows of
Section~\ref{dc:closed} initially, padding with zeros. Take all
directions unit. As in Section~\ref{win:ray}, the record
$(i,j;x,y)$ denotes $x e_i+y e_j$. Its two addresses can
coincide. Store a unit by $(i,i;1,0)$ and a tilt by
$(i,r;1,a_i)$. Even when $a_i=0$ a tilt can keep that
representation. For each side write $w$ for its instruction
width. We maintain the following invariant.
\begin{itemize}
\item Direction zero is $e_0$. At $i<w$ a direction uses at most
two addresses, both below $w$ and both in its class. Even an
address multiplying a zero scalar obeys this rule.
\item In a large class of representative $r$ it is $e_i$ or a
tilt $e_i+a_i e_r$. At $r$ it is $e_r$. If $r\ge w$, only
unit directions occur on this side in that class.
\item A pair can keep both coefficient rows of a two-dimensional
map. Its two positions need not remain centered at the same
representative after different operations.
\end{itemize}
For a pair straddling a width the one present direction uses
only its own address. In fact the procedure maintains it as a
unit. No mix with the absent member is issued, and we check
below that creation of such a pair restores its present
direction to a unit.

\paragraph{The two shear passes.}
For both shear passes, all nonzero coefficients use the
representative of the intermediate owner class. By
Section~\ref{dc:closed} they are the negatives of the new
coefficients at entry and the saved coefficients with a plus
sign on opening. The representative itself and position zero
have coefficient zero. A nonzero addition can only join axes of
the same physical side, so whenever its target is in range,
its other address is in range too. Visit the row range in order and then
the column range in order. At each target $i$ with nonzero
coefficient $v$ and representative $r$ issue the following.
\begin{enumerate}
\item In a large class add $v$ to $a_i$, starting from $a_i=0$
for a unit. The source $r$ is in range and has unit direction.
\item In a pair compose the two stored coefficient rows at
$(i,r)$ on the left by
$\left(\begin{smallmatrix}1&v\\0&1\end{smallmatrix}\right)$.
Use the actual ordering of the two basis addresses, adding
repeated coefficients if necessary.
\end{enumerate}
An unused slot issues the idle instruction, a query at zero
addresses with its response discarded. The direction invariant
holds at every slot. In the second case the representative may
already have a nontrivial stored direction. The coefficient
update adds $v$ times this \emph{current} vector, preserving
the vector at $r$ even if its two addresses are reordered.
Within a pass the sources therefore stay fixed as vectors.

For an array position let $x_i,d_i$ be the signed coefficient
and source of its row operation, $y_j,f_j$ those of its column
operation. Use coefficient zero and the target's own address
at unused positions, including the padding. The two passes
produce the explicit entry
\[
  B'_{ij}
    =B_{ij}+x_i B_{d_i j}+y_j B_{i f_j}
                  +x_i y_j B_{d_i f_j}.
\]
Indeed the column pass uses the already updated rows. Thus
both arguments of the form change, including the mixed term.
For test rows $x_i=0$ and only the column argument changes.
Computing each new direction uses a fixed number of scalar
operations. No test for cancellation of a whole vector or
lookup of an entry of $D$ is needed in a direction update.

\paragraph{When a class can change its representation.}
Write $p$ for the finer owner map and $u$ for the coarser,
temporarily using $p$ for labels. On entry $p$ is the old
map and $u$ the intermediate one. On return $u$ is again
the intermediate map and $p$ the map after opening. Since a
formation joins whole parts and an opening restores whole
children, in both cases $u(p(i))=u(i)$. Write $X_r$ for the
fine class of representative $r$ when $p(r)=r$ and $Y_r$ for
the coarse one when $u(r)=r$.

A large $Y_r$ \emph{retains} its pivot on return when
$p(r)=r$, $X_r$ is large and $X_r$ contains all rows of
$Y_r$. The last condition can be tested by equality of row
counts since $X_r\subseteq Y_r$. For each map $a=p,u$ use
an initially zero array of triples. In order for
$i=0,\ldots,n$, read $r=a(i)$ and replace the triple at $r$ by
\[
 (b,c,j)\ \longmapsto\
 \left(b+1,\,c+[i\le m],\,
          \begin{cases}i&i\ne r,\\ j&i=r\end{cases}\right).
\]
This records the size, the number of row addresses and the
last nonrepresentative address if present. The source is
counted on the row side and remains a singleton. A pair's
other member is now available in constant work.

For each side visit representatives by scanning all $n+1$
addresses in order, including absent ones. The row run comes
first. At a visited $r$ apply the first applicable rule and
otherwise issue the idle instruction.
\begin{description}
\item[Entry, whole.] If $X_r$ is large and $u(r)\ne r$, transfer
$X_r$ on this side.
\item[Entry, pair.] If $X_r$ is a pair and $Y_{u(r)}$ is large,
transfer the pair.
\item[Return, whole.] If $Y_r$ is large and does not retain its
pivot, transfer $Y_r$ on this side.
\item[Return, pair.] If $X_r$ is a pair, $Y_{u(r)}$ is large
and retains its pivot, transfer the pair.
\end{description}
Apply only the two rules for the current passage. A reference
to $X_r$ or $Y_r$ as a class requires that $r$ be its
representative. The two entry rules are disjoint by size.
On return a whole transfer at $r$ requires $u(r)=r$ and
failure of retention there, which rules out the pair transfer
at that address.

Here are exact meanings of the transfer instructions.
\begin{itemize}
\item A whole transfer of representative $r\ge w$ is idle.
Otherwise make the mask of the class on $[0,w)$ by comparing
each label to $r$ and setting all padded positions false by
the default. Register a set transfer with this mask and pivot.
For rows this adds the outer product of the masked coefficients
$a_i$ with the \emph{current} row $D_{r,*}$ to $D$, then resets
the masked directions to units. Take a snapshot of that row
before the addition. For columns transpose this description.
\item A pair transfer uses both addresses when both lie below
$w$. When only one does, use that member first and address
zero second. If neither does, the instruction is idle. For rows read the two current
linear combinations of raw rows, then write both back to
their own addresses and reset the two directions to units.
For each raw column both values are read before either write.
For columns transpose this description. This operation need not
have its two input directions supported just on the two
addresses. A departing pair may still refer to the pivot it
is leaving.
\end{itemize}

\begin{lemma}[Validity of both passages]\label{dc:valid}
The instructions are legal in the direction representation
of Section~\ref{win:ray}. At the end of either change of owner
the rectangle is unchanged, and the direction invariant holds
for the destination map. Thus each inspection between the two
segments, or after them, can use exactly the rectangle specified
in Section~\ref{dc:closed}.
\end{lemma}
\begin{proof}
For a row transfer let $A$ be the set of addresses actually
written, including any substitute address. In either transfer
instruction the resulting raw row and direction at $i\in A$ are
\[
              D'_{i,*}=L_i^{\mathsf T}D,\qquad L'_i=e_i .
\]
For the whole transfer this is the outer-product formula with
zero coefficient at the pivot itself. For a pair, the two
old combinations at one raw column use the old values there,
regardless of writes in earlier columns. Thus all values on
$A$ agree with the old ones against any $R_j$. Outside $A$
they agree provided that neither stored address of an unchanged
direction lies in $A$. For column transfers use the transpose.

To check this avoidance condition, use the map before the
passage. For a whole transfer and an entry pair transfer, the
present members being written are a whole class restricted to
this side. Directions of other classes and padding positions
avoid those members. On return a departing pair $X_r$ inside
a class retaining its pivot lies in $Y_{u(r)}$ and is disjoint
from the large child $X_{u(r)}$. In particular $u(r)$ is
not one of the two addresses being written. All other
directions inside $Y_{u(r)}$ can use only their own addresses
and $u(r)$, since this parent is large. They avoid the pair
even if a direction of the pair still uses $u(r)$. If
address zero substitutes for a missing member then it is
distinct from the present member. Its direction is unit and
no other address uses it. This also follows directly from
the separate singleton class and the fixed padding directions.

Resetting directions to units preserves the invariant for the
incoming map, and adds no references to other addresses.
Induction over the actual order of instructions therefore
proves legality and neutrality throughout the two runs.

We verify the invariant for the destination map.
\begin{itemize}
\item On entry to a large $Y_\nu$, every large child losing
its pivot is reset on the side in question, or already unit
because its pivot is out of range. Each pair joining $Y_\nu$
is reset on its present members. Only a large child keeping
$\nu$ can carry old tilts into $Y_\nu$. These tilts and its unit
at $\nu$, if present, are already in the required form. In
particular if $\nu$ came from a pair or a child losing its
pivot, the direction at $\nu$ has been reset when in range.
\item On return from a large $Y_\nu$ with no retention, all
directions are reset or already unit as above. With retention
there is just one large child $X_\nu$. Another large child
would have a physical row outside $X_\nu$, which is impossible.
The directions on $X_\nu$ already have the right form. Every
departing pair has had its present directions reset, so even
a newly created pair straddling the width starts with a unit
at its one present member.
\item A coarse pair cannot split into smaller classes. It
has the same two members as its fine pair and can keep any
stored two-dimensional map, even on a reversal of pivots.
A pair straddling the width keeps its one unit. The singleton
at zero and the padding directions stay unit.
\end{itemize}
Combining the two changes with the shear passes and
Lemma~\ref{dc:uncut} proves the last assertion.
\end{proof}

\paragraph{Generating the instructions.}
The entry change precedes the entering shear passes. The return
change follows the opening shear passes. Each segment uses two
class runs of length $n+1$ and shear runs of lengths $m+1,n+1$,
hence has
\[
                    m+1+3(n+1)
\]
slots, including all idle ones. Give every slot the jump number,
starting at zero, and distinguish whole transfers by side and by
entry or return. Thus there are four files for these transfers.

Here is the charge for \emph{generating} both segments for a
jump, given the scan result, the clock result when requested,
and directly indexed stack headers. For a class run of width $w$
with $b$ whole transfers, charge
$O(n+1+bw)$. Each of the $n+1$ slots tests the two rules, in
order, with a fixed number of accesses to the summaries. Only
an actual whole transfer constructs a mask, by $w$ comparisons
and writes. Retain one handle to it in a constant-size slot.
Pair and idle instructions require only fixed fields. Both
summaries for a passage take $O(n+1)$ work. In the shear runs
read one coefficient and its size flag per slot and, when needed,
one representative. This takes $O(m+n+2)$ in all. The pivot flags
of Section~\ref{dc:make}, the length limits, the scalar stack
changes and the concatenation of all slots take a fixed number
of further linear passes. Thus the total is $O(n+1)$ plus
a constant times the sum of the actual mask lengths.
The cost of applying the instructions, including use of a
mask against the entire padded array, is charged separately.
For a long movement Section~\ref{ck:board} visits a covering
subset of these slots and Appendix~\ref{full:archive} handles
the compressed stacks.
\subsection{Charging the actual transfers}\label{dc:schedule}

Let $J$ be the number of positive jumps executed, possibly just
a prefix of a longer movement. Continue to count the positions
before suppressing any idle slots.

\begin{proposition}[Four files of transfers]\label{dc:files}
In the two passages of Section~\ref{dc:transfer} over all $J$
jumps, the numbers of whole transfers, row pair transfers and
column pair transfers are at most
\[
                        20(m+1),\qquad 2(m+1),\qquad 2(n+1)
\]
respectively. For fixed side and fixed passage, any two masks
of whole transfers that intersect are nested and have strictly
increasing jump numbers in issue order. The total number of
slots is at most $8JN$.
\end{proposition}
\begin{proof}
A class of size greater than two at either end of either passage
has a row. A large finer class containing all rows of its
coarser parent keeps its pivot or changes it from row to column
in the passage from fine to coarse. On entry this follows from
the ordered-forest proof preceding Proposition~\ref{dc:count}.
On return it is the condition in the already stored forest,
read from children to parent. Unchanged classes clearly meet it.

For this jump mark the hot axes, leaving zero unmarked. The
mark is constant on each intermediate class, hence on each
finer class too. On entry only marked classes can coarsen or
change their representatives. On return only unmarked classes
can refine or change their representatives. From one jump to
the next a mark cannot be lost by Corollary~\ref{dc:hot}.

For a class $X$ with $a$ row addresses, let its base be $5a$
and give it score
\[
  S(X)=\begin{cases}
  0&\text{if small, including the source},\\
  5a-4&\text{if large with a row representative},\\
  5a-3&\text{if large with a column representative}.
  \end{cases}
\]
Here the row addresses include zero, which is alone. The
score lies between zero and the base. Consider a coarser
class $Y$ and its finer classes $X$. Put
\[
           \Delta(Y)=S(Y)-\sum_{X\subseteq Y} S(X)
\]
with the sum over the finer partition, and let $b$ be the
number of large finer classes in $Y$. Then $\Delta(Y)$ is
nonnegative. If $Y$ is large and does not retain its pivot in
the sense of Section~\ref{dc:transfer}, it is at least
$\max\{1,b\}$. In fact a small $Y$ has only small children.
For a large $Y$ with $b=0$ the score is at least one. With
$b\ge2$, base is additive, so $\Delta(Y)\ge3b-4\ge b$.
With $b=1$, an additional row gains at least $5-1=4$.
Without an additional row, the large child's pivot is kept,
giving equality, or changes from row to column, gaining one.

On entry the number of whole transfers from inside $Y$ is at
most $2b$. In the retention case it is zero because the
retained child is the only large one. On return there are at
most two, and only in the case of a large class without
retention. Thus in either passage the number of whole transfers
for $Y$ is at most $2\Delta(Y)$. This counts a transfer even
if its coefficients happen all to be zero.

For a partition $\mathcal P$ with fixed marks, write
$B(X)=5|X\cap\{0,\ldots,m\}|$ and put $\sigma(X)=-1$ on
marked classes and $+1$ on unmarked classes. The account
\[
    \Phi(\mathcal P)=\sum_{X\in\mathcal P}\bigl(B(X)+\sigma(X) S(X)\bigr)
       \quad\text{satisfies}\quad 0\le\Phi\le10(m+1).
\]
A class here carries its current representative. The same subset
with another representative can have a different score. On entry
the decrease of $\Phi$ is $\sum_{Y\ {\rm marked}}\Delta(Y)$,
since base is additive and the unmarked classes are unchanged.
On return it is $\sum_{Y\ {\rm unmarked}}\Delta(Y)$, since the
unmarked classes are now read from coarse to fine and the marked
ones are unchanged. Both sums use the intermediate classes $Y$,
with the finer partition appropriate to the passage. Between
jumps the outgoing partition, including representatives, is the
next incoming one. Extending the marks subtracts twice the score
of every newly marked class. Thus twice the initial account pays
all whole transfers, including on a prefix of the movement.

For the pairs work separately in each address range of width
$w$. Give each address one unit in a small class, two in an
unmarked large class and zero in a marked large class. These
credits are nonincreasing for every address. Indeed, marks can
only be added, an entry change stays within marked classes and
can only increase class size, and a return change stays within
unmarked classes and can only decrease size. An actual pair
transfer on entry takes a member of a pair into a marked
large class. On return it takes a member of an unmarked
large class into a pair. Either event spends one unit at
each present member, so charge the representative if present
and otherwise the other member. Different pairs in the same
passage use distinct payers even if they use zero as their
second physical address. This pays at most $2w$ transfers.

For the mask order, whole transfers in one file at a single
jump are indexed by distinct representatives of the incoming
partition, with the mask restricted to the file's address
range. Their masks are disjoint. An entry transfer is supported
on a previously formed class whose members are now marked.
These members stay together in every later partition.
An intersecting later entry transfer therefore contains the
earlier mask. A return transfer is supported on an intermediate
class whose members are all still unmarked. They have always
been unmarked, and so they were together before every preceding
refinement. An intersecting earlier return transfer must contain
the later mask. Restricting to one address range preserves the
inclusions. This proves the order assertion. Finally
$2J(m+1+3(n+1))\le8JN$.
\end{proof}

\paragraph{The numerical allowance.}
Set
\[
  \begin{split}
  P(K,s,J)&=\min\left\{s+\left\lfloor J/s\right\rfloor,\
         s+\left\lfloor K/s\right\rfloor
                   +\left\lfloor sJ/K\right\rfloor+1\right\},\\
  V(K,N,s,J)&=KN P(K,s,J).
  \end{split}
\]
Replace each jump number by its minimum with the number of
preceding whole transfers on either side combined. A single
counter suffices and an instruction needs only past information.
Both arguments are nondecreasing, and strictly increase between
intersecting masks of a file. No tag changes the computed value
of a cell. With $W'=N$, $\tau=J$, $h=s^2$ in
\eqref{eq:portions-full}, the four hypotheses on counts there
read
\[
 \ell\le 8JN,\qquad f\le20(m+1)\le K,\qquad
 a\le 2(m+1)\le2K,\qquad b\le 2(n+1)\le2N .
\]
These follow from the proposition, and legality was proved in
Lemma~\ref{dc:valid}.
In particular the numerical representation, including
initialization and reading the final table, costs
\[
                    O_\delta\bigl((s^2)^\delta V(K,N,s,J)\bigr).
\]
Constructing the actual segments takes $O(JN+KN)$ work, since
each whole mask has length at most $N$. Both arguments in
the minimum are at least $s$, and both are at least $sJ/K$.
Indeed $sJ/K\le J/s\le\lfloor J/s\rfloor+s$ in the first,
and $sJ/K\le\lfloor sJ/K\rfloor+1$ in the second.
Thus $KN\le V(K,N,s,J)$ and $sJN\le V(K,N,s,J)$ pay for
this construction even if $J=0$. Scalar reads by the searches or the clock
outside the numerical instructions are counted separately, at
$O(s)$ per read of a current cell by Section~\ref{win:board}.
For a very long movement we will apply the sampling procedure of
Section~\ref{win:sample} using the \emph{same} issued segments,
including the timings of their idle slots. This distinction
avoids a charge of $s$ for every failed attempt to locate an
instruction.
\subsection{Delaying the equality scan}\label{dc:events}

We next bound the number of entries needed to find the
instruction parameters. A direct scan repeated at every event
is too expensive. Two separate issues arise. An old falling
direction may have to be replaced by a linear combination after
an opening. Even with no opening, a tie list from the clock
describes new equalities only. Contacts that were already tight
and have zero relative speed will be needed too. We first give a
scan in which only some input axes are admitted at a time.
Its final output is the same as in Section~\ref{dc:scan}.
We then specify the successive admission sets and show how
to restrict the actual inspections. The mathematical arguments
work for every admissible choice of a next operation. The
implementations below fix these choices by the indicated
array and list orders.

\paragraph{Cards and notices at one equality matrix.}
Use the current input parts, the masked form $A$ and input $c$
of Section~\ref{dc:split}. In the following discussion a part
always means a part of this \emph{input}. Groups are temporary.
Take the same three states as in Section~\ref{dc:scan}, with
the following changes.
\begin{itemize}
\item A \emph{notice} is $c$ at time $1$, or $A v_i$ at the
time of issue of $v_i$. These latter times are successive
integers starting at $2$. The time labels measure issue order,
not elapsed price or execution cost. To evaluate an issue
notice at $j$ it suffices to store its primary $i$, its
secondary $q$ and its coefficient $\beta_i$, and to read
$A_{ji}-\beta_i A_{jq}$. Equivalently one may evaluate the
negative of $v_i^{\mathsf T}A e_j$. Reversing the sign of
a whole notice changes neither its hits nor ratios of its
entries. First times are taken among the notices already
recorded. Later notices cannot displace an earlier hit.
\item The card of a live group holds one passive axis $q$, the
time $\tau$ and the entry $r$ of the \emph{first} notice hitting
$q$, and the narrow or wide flag. Here and below hitting a
coordinate means having nonzero value there. Only the first
hit at $q$ is specified. A notice may have hit another axis
of the group earlier. In a narrow group the passive axis is
a tip of its one input part. We no longer require $r$ to
vanish at the input pivot before the pending work is finished.
\item Retain the same permissions as before. A wide card permits
all axes of its group except $q$. A narrow card permits just
the input pivot. A dormant part has no card and permits nothing.
In addition there is an increasing set $U$ of admitted axes and
a fixed set $P$ of protected axes. Whenever $U$ contains an
axis it also contains the pivot of that input part. A pending
axis must be admitted, permitted and not yet issued.
\end{itemize}

By a cut we mean a stage of this scan with given $U$. We
add axes only after closing the preceding cut. Whenever $U$
is enlarged, impose the following condition on every admitted
protected axis in a still dormant part. There is an admitted
unprotected axis in the same part
already hit by a notice. The next subsection proves this
condition at every admission actually used. It persists for
fixed $U$ because notices remain available and no part goes
back to dormancy.

\paragraph{Three operations.}
Initially all parts are dormant and only $c$ is available.
\begin{enumerate}
\item \emph{Activate.} In a dormant part take any admitted,
unprotected axis $q$ hit by a notice. Give it the card at
the first such hit, wide if $q$ is the input pivot and narrow
otherwise.
\item \emph{Follow a parent.} At a pending $i$, if a notice
strictly earlier than the current $\tau$ hits $i$, merge its
group with the group of the direction issued at $\tau$.
This is the origin of its current card. The earlier hit may
have a different origin. Keep the current card of the group of the
direction issued at $\tau$ and make it wide. Reconsider $i$.
\item \emph{Issue.} If no such earlier notice exists at a
pending $i$, append
\[
          v_i=e_i-\beta_i e_q,\qquad \beta_i=r_i/r_q
\]
to the issue list. Find all earlier issues $v_j$ with
$v_j^{\mathsf T}A v_i\ne0$. If any are outside the group of
$i$, merge their groups with it. If such a merger occurs
\emph{or} $r_i\ne0$, make the resulting group wide, keeping
a card of least time among the participants, including the
original group. Record the notice of this new issue. Neither
its time nor its direction is changed by any subsequent merger.
\end{enumerate}
Call a cut closed if no pending axis remains and no dormant
part has any admitted axis hit by a notice. These are exactly
the conditions that no operation can be made, using the
requirement on protected axes.

\begin{lemma}[Delayed scan]\label{dc:delay}
Over all cuts together at most $3n$ operations occur. Every
issued vector is in the unrestricted $W$, is supported in $U$
and has the grade of its primary index $i$. No nonzero
secondary coordinate is protected. At a closed cut the issued
span contains the responses of \emph{all} choices of virtual
pairs using only $U$. At the closed unrestricted cut the groups,
pivots, levels, normalized coefficients and speeds are exactly
those of Section~\ref{dc:scan} after the same pivot rule is
applied.
\end{lemma}
\begin{proof}
Use true components and $W$ as in Lemma~\ref{dc:issued}.
We give the induction in detail because the first notice to
an arbitrary coordinate need no longer be the first notice
to the passive axis. Maintain the following statements.
\begin{enumerate}
\item Every temporary group lies in one true component. No
true dark part is live. A wide group lies in a true full
component.
\item Each $v_i$ is in $W$, is supported in the current group
of $i$, and $i$ remains permitted. In a group still narrow
it is the input pivot vector. The time of its current card is
strictly less than the issue time. Issues in different groups
are orthogonal for $A$.
\item A card's entry is the first notice hitting its passive
axis. Its passive axis is admitted and unprotected. Every
live part's pivot is admitted.
\end{enumerate}
These statements hold initially. They imply that the current
entry of a group annihilates every issue in it. For the source
this follows from $c^{\mathsf T}W=0$. Otherwise its originating
direction is outside this group. Indeed, if it were inside,
the issue time of this direction would have to exceed the time
of the group's card, which is that very issue time. Thus
annihilation follows by orthogonality.

All notices vanish on true dark parts and on the pivots of
true pivot-line parts, by Theorem~\ref{dc:partition}. This
proves the induction for activation. Now fix a true full
component $G$ containing at least one live group and let
$t_0$ be the least card time there. The corresponding notice
comes from outside $G$, including the possibility of the
source. Otherwise the card of the originating direction would
have smaller time within $G$. Every external notice nonzero
on $G$ is a nonzero multiple of $f_G$ there, by orthogonality
to $H_G$. In particular the notice at $t_0$ has this property.
Any other nonzero external notice hits the same passive axis
as this one, hence has time at least $t_0$. Any internal
notice has strictly larger time, since its direction's card
has time at least $t_0$. We have proved that no notice can hit
\emph{any} coordinate of $G$ before $t_0$, and that every
card in $G$ with an external parent has time $t_0$. Indeed
the notice at $t_0$ hits that card's passive axis.

Suppose now the parent-following rule applies. A hit on a
permitted axis implies that its true component is full,
since outside full components a permitted axis could only be
a pivot with all notices zero there. The card time $\tau$
must be strictly greater than $t_0$ by the earlier hit.
Thus its origin is internal to $G$ and is an actual issue.
Its current group is distinct and has card time strictly
less than $\tau$. The merger is within $G$. No permission
is lost because the retained passive axis was not permitted.
All previous issues respect the new group and time, and its
entry is still the first notice on the retained passive axis.
This proves the induction for the second rule.

At an issue, a nonfull true component can only give its
pivot vector, with no correction. In a true full component,
if $\tau=t_0$, the displayed subtraction puts $v_i$ in $H_G$.
If $\tau>t_0$ then the notice at $t_0$ misses both $q$, by
firstness, and $i$, by absence of the parent-following rule.
Thus $f_G$ vanishes on both coordinates, again giving $v_i\in H_G$.
All nontrivial cross-group conflicts are now within the same
true full component by orthogonality. Also $r_i\ne0$ at a
permitted axis implies fullness. The least-time rule can only
decrease card times, and all cross-group conflicts of $v_i$
are absorbed at once. A narrow group remains narrow only if
its pivot issued with zero correction or no issue occurred in
it. Appending the notice at the end cannot alter any previously
chosen first hit. The induction follows. At all stages a
nonzero correction uses two coordinates of the same grade
because each entry is a source or the image under $A$ of a
single-grade direction. Both coordinates were admitted and
the secondary coordinate was unprotected. This proves the
support assertions as well.

The numbers of axes in dormant parts, of axes without permission,
and of axes not yet issued never increase. Activation decreases
the first. Following a parent releases the old passive coordinate
in the resulting wide group and decreases the second. An issue
decreases the third. These quantities are independent of the
admission set itself. Their sum is initially at most $3n$.
This proves the operation bound.

At a closed cut look only at the coordinates in $U$. In each
wide group the issued vectors span the kernel of its entry
on these coordinates. They are killed by the entry as proved
above. There is one for each admitted index other than $q$.
They are independent because the secondary index of any issue
had not yet been used as a primary index, giving a triangular
matrix with unit diagonal. In a narrow group the pivot was
admitted and issued, so its line is present. The source kills
the whole issued span and every admitted coordinate of a
dormant part. The latter coordinates see no issue. To apply
Lemma~\ref{dc:upper}, first fix a choice of pairs entirely in
$U$, taking the intersections of the issued spaces with the
chosen coordinate spaces. Their mutual orthogonality and the
orthogonality to the chosen dormant coordinates are inherited.
In a wide group the intersection is given by the single
restricted equation. In a narrow group any nonempty choice
is one pair containing the pivot. Thus the codimension in
the chosen space in either case is at most one. The kernel
argument of that lemma for this choice uses no other dormant
coordinates. It puts the response in the issued span.
This proves the containment for $U$.
It does not assert that a particular issue comes from the
restricted choices.

At the last cut all coordinates are admitted, so the two
inclusions give the full $W$. For a dormant part, $c$ and
every issued notice vanish on the whole part. For a narrow
part they vanish on its pivot, since the pivot vector was
issued, is orthogonal to other groups and pairs to zero with
itself. The pivot criterion of Theorem~\ref{dc:partition}
excludes fullness in either case. Projection of $W$ onto a
dormant part is zero and onto a narrow part is its pivot line,
so the two cases are distinguished. Each true full component
is partitioned into wide groups. Each loses one dimension
in the issued span and the true component loses exactly one.
Thus there is exactly one such group and its entry gives
$f_G$ up to a nonzero scalar. The three lists in the pivot
rule of Section~\ref{dc:scan} depend only on this support and
the input. Their elected pivot and the rescaled equation agree
even when the passive axes of the two scans differ.
\end{proof}
\subsection{Closing old ranks at simultaneous openings}\label{dc:prefix}

Fix a positive jump. Throughout this subsection an old part is
a group used \emph{during} this jump. It is one part in the
intermediate table. The input parts of Section~\ref{dc:events}
are those after the jump, so the children of an expiring old
part are distinct input parts. A surviving old part is itself
an input part. The old falling axes other than the source form
a set $H$. Rank these in any order $\rho$ satisfying the
following condition. Ranks at these axes are distinct integers
in $[0,n)$, with possible gaps.
\begin{quote}
For each moving old part $X$ there is a rising axis in $X$
with a nonzero tight contact at the \emph{left} end, after
the shear, from the source or from a falling axis ranked before
every falling axis of $X$.
\end{quote}
This is the parent condition. Section~\ref{dc:order} shows how
to obtain the ranks without knowing the next time. Ranks in
different parts can be interleaved. Write $\rho(X)$ for the
least falling rank of $X$, or infinity for a stationary part.

\paragraph{Coordinates at the right endpoint.}
Write $B^-$ for the tight interpart matrix at the left end in
these coordinates, $B^+$ for the tight matrix just before
opening, and $A$ for the tight matrix of the new input parts.
Use $c^-,c^+,c$ for the corresponding source rows in column
notation. Each rising axis has tight contacts at the right
end before opening only to falling axes or the source. The
tight contacts there are exactly the old ones to those axes.
Indeed the price sum is constant against falling axes, strictly
increasing against all other axes, and a nonzero contact must
have nonnegative sum already at the left.

For an opening at $h$ let $a_i$ be the saved coefficient if
$i$ and $h$ have equal prices at the opening and zero otherwise,
with $a_h=0$. On that part put $T_0=I+e_h a^{\mathsf T}$.
Take the direct sum including identities at unopened parts.
This map takes word coordinates from the children to the old
coordinates. Its inverse subtracts the same term. Write $A_0$
for the block diagonal part of $A$ on the old parts. By the
equal-price masking argument of Lemma~\ref{dc:survive},
\[
         A=A_0+T_0^{\mathsf T} B^+ T_0,\qquad
         c=T_0^{\mathsf T} c^+ .
\]
Here and below masks apply to price sums at the indicated
boundary. In particular, a nonzero opening coefficient with
strictly cheaper pivot is \emph{not} included in $T_0$, even
though it acts on the full numerical table.

Let $\Pi$ be the projection obtained by applying $T_0$ and
retaining the coordinates in $H$. At an opening it reads
$z_h+\sum_i a_i z_i$ at the old falling pivot, and at surviving
parts it reads the indicated coordinates directly. For
$0\le b\le n$ let
\[
  H_b=\{i\in H:\rho(i)<b\},\qquad
  U_b=\{i:\rho(X_i)<b,\ (i\notin H\ \text{or}\ i\in H_b)\},
\]
where $X_i$ is the old part of $i$, and both conditions in the
definition of $U_b$ are required. Thus the first rank of an
old part admits all its rising axes and that falling axis.
Later ranks admit their own falling axes. An opening admits
the entire old part at once, since the pivot was its only
falling axis. Use the fixed protection set
\[
                P=\{i\in H:X_i\text{ was hot}\}.
\]
The sets $U_b$ are increasing and closed under taking the pivot
of any new input part. In a hot part its pivot is rising, in
a surviving level-one part the pivot is the only falling axis,
and at an opening all child pivots arrive at once. After
$U_n$ add all remaining axes in one last unrestricted cut.
These remaining axes have old speed zero.

\begin{theorem}[Projection at a closed rank]\label{dc:projection}
The delayed scan can close these successive cuts with this
protection set. At closure for $U_b$, if $V_b$ is the issued
span, then
\[
                    \Pi V_b=F^{H_b}
\]
with the right side embedded by zero extension. Every $i\in H$
has a first representative, the first issue $v$ with
$(\Pi v)_i\ne0$. It is newly issued during rank $\rho(i)$,
and later operations of the scan leave this representative
and its time unchanged.
\end{theorem}
\begin{proof}
The upper inclusion follows from support. At a surviving part,
a falling coordinate outside $H_b$ is not admitted. At an
opening, the one falling coordinate is the old pivot $h$, and
all coordinates read by its row of $T_0$ are in its old part.
That part is wholly unadmitted until $\rho(h)$.

For the lower inclusion first assume the cut closed. We give
a triangular argument specifying exactly which pairs may be
used. For each $i\in H_b$ in a surviving part, and each rising
axis $j$ of that part, the pair $i,j$ is a legal virtual pair
on admitted axes. Indeed, in a hot part $j$ is its pivot, whereas at level
one $i$ is its pivot. The orientation may change the overall sign.
At an opening the same pair, in the old coordinates, can be
used after taking a linear combination. More precisely, for
a choice of child pairs represented by its word $x$, form
\[
                    (\Lambda T_0){\cal C}_{A_0}x
\]
on this part. All child pairs are admitted. Projection of these
expressions onto the scalar and the terms $e_i\wedge e_j$,
$j$ rising, spans the empty word and all those pairs.
To check the simultaneous assertion, let $h=i$ be the old pivot
and $f=e_h+a$. The rows of $T_0$ at $h,j$ are $f^{\mathsf T}$
and $e_j^{\mathsf T}$. The coefficients of $e_h\wedge e_j$
for a word $x$ on the chosen list $Q$ are therefore the vector
\[
          \bigl((R_Q f)_j\bigr)_{j\in X_i\setminus\{h\}}
\]
with $R_Q$ computed using the local equality form $A_0$ and
the orientation of $x$ as in Section~\ref{dc:exposure}.
The converse for old records in Section~\ref{dc:make} gives
$\operatorname{span}\{R_Q f\}=\ker f^{\mathsf T}$ on this
part. Deleting coordinate $h$ is onto, since $f_h=1$.
Consequently one linear combination selects any one of the
pairs and kills all the others at once. Subtract the scalar
using the empty choice. The leftover terms have even degree.
A leftover pair omits $h$ and a term of degree at least four
has at most one $h$, so each has strictly more rising than
falling axes. This construction never uses a stationary part
or later falling axis.

For a specified $i\in H_b$ choose a rising partner in its old
part as in the parent condition. As predecessor take the source
if possible, and otherwise the \emph{earliest} falling rank
hitting this partner in $B^-$. If it is a falling rank, repeat
the procedure there. The predecessor is always earlier than
the first rank of the present part. Thus this procedure ends
at the source, never reuses a part, and uses only $H_b$.
Read the resulting path from the source, with one chosen
falling and one chosen rising axis per part. Test the response
at its last falling axis. After omitting that axis the numbers
of falling and rising positions agree, including the source.
A matching using a falling-to-falling edge could not be
completed, since no two rising positions have a tight edge.
The square submatrix from the source and the earlier falling
positions to the successive rising positions is triangular,
as entries from before the chosen predecessor vanish by the
earliest-rank rule, and all entries at the chosen predecessors
are nonzero. Its determinant is nonzero. Up to the fixed sign
this is the tested coordinate of the odd cofactor.

This projected response occurs in $\Pi V_b$. To see this
simultaneously for all tested falling coordinates, replace each
old pair of the path by the indicated linear combination of
choices. Use the empty choice on all unused parts. Contract
first the local $A_0$, then use $T_0$ and the outside form
$B^+$. In fact testing coordinate $k\in H$ of a projected
child response amounts to using the external row $e_k^{\mathsf T}T_0$
in the child coordinates. After factoring the contraction by
Section~\ref{dc:exposure} and the displayed identities for $A,c$,
the test and source rows become $e_k^{\mathsf T}$ and
$(c^+)^{\mathsf T}$ in the old coordinates. Count the external
test leg as rising, since it can only match the specified
falling coordinate. Count the source as falling. The desired
product of pairs is balanced including these two legs. Every
other product has a strict excess of rising positions and cannot
have a perfect matching because no two rising positions can
match in the outside form. Thus only the desired product
contributes to each projected coordinate.
The local linear combinations did not depend on the coordinate tested.
Consequently the projected vector is a linear combination
of projected responses on admitted child choices, in $\Pi V_b$
by Lemma~\ref{dc:delay}. The only other falling coordinates
possibly present on the path have earlier ranks than $i$.
Taking one such vector per $i$ proves the lower inclusion by
triangularity.

It remains to verify the protection condition in order to
close the cuts. At $b=0$ no axis is admitted. Suppose the
claim holds after closing $U_b$, and consider an admitted
protected axis at the next cut whose part is still dormant.
Its old part $X$ was hot and did not open. It cannot have had
a falling rank in $H_b$, since the projection onto such a
coordinate would require some issue supported there, making
the part live. Hence this is its first rank. Its pivot $j$
is rising, unprotected and admitted. If the source hit $j$
on the left, it still does. Otherwise some $i\in H_b$ hit it.
For every previous issue $v$, its support is outside $X$ and
lies in previously admitted moving parts. Therefore
\[
            v^{\mathsf T} A e_j
                  =(\Pi v)^{\mathsf T} B^- e_j .
\]
Indeed $A_0$ gives no cross term, $T_0 e_j=e_j$, and the
other old rising components have zero contacts to $j$ in $B^+$.
By surjectivity at $b$ the right side cannot vanish on all
issues. This proves the required hit for $j$. The induction
therefore proceeds by Lemma~\ref{dc:delay}. At $U_n$ every
protected part is live, so the unrestricted cut also proceeds.
A rank introduces exactly one new possible projected coordinate
if there is a falling axis of that rank. The two inclusions at
consecutive cuts and immutability of the issue list prove the
claim about first representatives.
\end{proof}

\paragraph{Following a first contact.}
We will need the following more precise form of the argument.
Let $j$ be an old rising axis of $X$ and let $b\le\rho(X)$.
For a vector $v$ supported in $U_b$,
\[
  v^{\mathsf T} A T_0^{-1}e_j=(\Pi v)^{\mathsf T}B^-e_j,
       \qquad c^{\mathsf T} T_0^{-1}e_j=(c^-)^{\mathsf T} e_j .
\]
This follows by the same cross-block calculation, now including
the possibility that $X$ opens. On an opening at $h$ the
vector on the left is tested against $e_j-a_j e_h$.
Suppose $c^-_j=0$ and $i$ is the first old falling axis
hitting $j$ with $\rho(i)<\rho(X)$. On \emph{every} issue
through rank $\rho(i)$ the first identity has value
\[
                       (\Pi v)_i B^-_{ij}
\]
by the upper support bound. Hence the first new issue touching
$T_0^{-1}e_j$ is the first representative of $i$. If no old
contact precedes the first rank of $X$, including the source,
there is no such new hit before processing that first rank.
This statement refers to the transformed coordinate. The
difference from a test of $e_j$ itself at an opening is
handled explicitly in Section~\ref{dc:admit}.

The program finds first representatives by scanning just the
suffix of the issue list written in the current rank, keeping
the first nonzero projected coefficient. In particular,
to test an opening at $h$ on $v_i=e_i-\beta_i e_q$ compute
\[
      (\Pi v_i)_h=d_i-\beta_i d_q,\qquad
      d_k={\bf1}_{k=h}+{\bf1}_{k\in X_h}a_k ,
\]
where $a_k$ is zero off the part. For a surviving axis $h$
just put $d_k={\bf1}_{k=h}$. The nonzero test is on the
difference, so cancellation of two contributions from the
same opening is respected. Each test needs constant work given
the two old owners and equal-price opening coefficients.
Different ranks examine disjoint suffixes. No path or local
linear combination from the proof is an input to the algorithm.
\subsection{Normalizing and recording the next order}\label{dc:order}

Two orders are used. A permutation $\lambda$ of the axes
is fixed at the start of a movement and is used for priorities
when several axes in a dormant part have hits. The falling rank
$\rho$ is recomputed after each successful scan. It is used
to release coordinates for the \emph{next} scan. We distinguish
both from the temporary time of an issue in the scan itself.

\paragraph{The fixed priority order.}
Use an initial numbering $0,\ldots,n-1$ with these properties
on the positive records that can open. At a record $X$ with
pivot $h$ call a child $Y$ major if $2|Y|>|X|$. There is at
most one.
\begin{enumerate}
\item Within $X$ all members of $Y$ come last.
\item If $i\in Y$, $i\ne h$, and the opening coefficient $a_i$
of Section~\ref{dc:prefix} is nonzero, then $h\in Y$ and
either $h$ is the pivot of $Y$ or $\lambda(i)<\lambda(h)$.
\end{enumerate}
The initial flat dictionary needs no tests of this kind.
Here is the link with the stationary reconstruction of
Section~\ref{rs:compression}. Use the rule there for an
uncontracted stationary real tree. At a reconstructed node,
among the eligible nonzero entries at the formation price
maximize the lexicographic triple consisting of the size of
the child containing the candidate, the bit for its being the
pivot of a child with more than two axes, and its current
order number. In a two-axis child the bit is zero for
each axis. After processing the node move the members of
its major child to the end by stable separation, preserving
both internal orders. For the second condition an eligible
$i$ in the major child has strictly larger child size than
every candidate outside. If no preferred pivot wins, order
comparison puts $i$ before $h$. Stability preserves these
comparisons inside every earlier child, as each later move
places that earlier child entirely on one side of its
separation. The same holds when restricting to surviving
labels and compacting their ranks. The stationary priority
passes implement these operations, with dummy pairs outside
the positive records. In the movement, no newly made record
opens, and a shrinking record exposes precisely its old inner
prices, independently of its current length. Thus the fixed
order suffices on all openings. In particular adjusting prices
at isolated dummy pairs for a trial does not alter these tests.

At a boundary use priority
\[
          \lambda'(i)=\lambda(i)+n\,{\bf1}\{
             i\text{ was falling and is an input pivot}\},
\]
larger first. The new input pivots here are those just after
opening. This does not change the order of any two old rising
axes. If a rising $i$ in a major child has $a_i\ne0$, the
old pivot $h$ is in that child and has strictly higher priority,
including when $h$ itself is the child's pivot. Among the
\emph{next} rising axes of any one next part, the priority
comparisons again agree with $\lambda$. Indeed a next hot
group has just one rising axis and in a next level-one part
none of its rising axes is the input pivot.

\paragraph{First scan of a movement.}
Run Section~\ref{dc:scan} once on the initial equality table.
Rank all axes by increasing final card time, using zero
for a dormant part and physical order for ties. Stable
counting sort costs $O((m+1)(n+1))$, since the keys are
at most $2+(3m+1)2n$. For each moving group its card is the
source or comes from an issue made in a group with strictly
smaller final card time. In fact at issue the issuing group's
time preceded that notice, and any merger can only lower it.
The card sees a rising axis, namely the final pivot of a full
group or the passive tip of a narrow part. These axes are
unchanged by the shear. An issuing direction in the earlier
group is a combination of its normalized falling directions
by Lemma~\ref{dc:issued}, so at least one sees that same axis.
As the earlier group is distinct, this contact survives
clearing the diagonal blocks. The parent condition follows.

For every rising $j$, find the source or earliest falling
coordinate touching $j$ before the first rank of its group,
or report none. Give these answers codes $1$, $i+2$ for
coordinate $i$, and $0$ for none. Use the transformed tight
table of this jump. An array of per-group minimum falling ranks
is obtained by one scan. Test each falling direction against
all positions if a row, and against the $m$ row positions if a
column. A falling direction takes at most two entries, since
the tested rising $j$ is unchanged. Keep the minimum rank per
position and discard one at or beyond the cutoff. Test the
source separately with first preference. This costs
$O((m+1)(n+1))$ including writing all codes. The codes used
in subsequent scans can be sparser, as described below.

\paragraph{Later scans.}
After the final cut of Section~\ref{dc:prefix}, consider the
new moving groups. Denote each issued direction by $v_i$,
its time by $t_i$, and its possible second address by $q_i$.
Let $r_i$ be the normalized falling direction for $i$ in the
new jump, in input coordinates, and zero for all other $i$.
Thus in a new hot group with pivot $h$,
$r_i=e_i-\alpha_i e_h$ for $i\ne h$, $r_h=0$. In a level-one
part only the pivot has $r_i=e_i$. The coordinates at the
new falling indices give an isomorphism on $W$ with inverse
having columns $r_i$. In particular
\[
                    v_i=r_i-\beta_i r_{q_i}.
\]
Indeed evaluating a vector at the new falling indices retains
exactly its coefficients in this normalized basis. The formula
therefore holds even when $i$ ceases to be falling and its
first term vanishes. A coefficient $\beta_i=0$ requires no
secondary address.

Flag for insertion every index $j$ of the new falling list that
occurs as a secondary coordinate with nonzero coefficient,
even if the final equation vanishes at $j$. Here membership
in the new falling list suffices, whether or not $j$ was
falling before. For each flagged $j$ find
\[
      b_j=\min\{t_i:\ i=j\text{ or }(q_i=j,\ \beta_i\ne0)\}
\]
over issues. Place $r_j$ just before issue $b_j$, with
insertions there ordered by axis number. At an issue $i$
put $r_i$ itself if $i$ is falling and not flagged. Otherwise
leave its slot empty. Every falling direction occurs once
because the issue list spans $W$, so at least one issue uses
that coordinate. The two arrays of flags and earliest references
are computed by a single traversal, starting the minimum
registers at $n+2$ and recording both kinds of references.
For comparison purposes use even keys $2((n+1)b_j+j)$
for insertions and $2((n+1)t_i+n)$ for ordinary slots.
Give nonfalling $i$ the odd key $2i+1$. They do not affect
the relative order on the falling axes. Among the even keys,
division by two followed by remainder modulo $n+1$ gives
$j<n$ or $n$ respectively. The quotient gives the time,
distinct at ordinary slots. Hence all keys are distinct.
They are less than $(2(n+2))^2$ since $b_j,t_i\le n+1$.
Use one stable counting sort on the low digit and another
on the high digit in base $2(n+2)$. In each pass count
individual occurrences, take prefix sums for the initial
bucket addresses, then advance the address on each placement
in the order of the incoming list. Reading the final list in
order and writing the inverse gives all ranks in $O(n+1)$
operations.

\begin{lemma}[Order after normalization]\label{dc:normalize}
The new order satisfies the parent condition. For any linear
functional on the input coordinates the first nonzero value
in this order of falling directions is at the earlier of the
first nonzero old issue slot and the first nonzero insertion,
retaining the positions of empty issue slots for the comparison.
If both are absent there is no nonzero value.
\end{lemma}
\begin{proof}
In the displayed formula for $v_i$, the second nonzero
normalized term was inserted before that issue. The first
term is zero, inserted no later than just before that issue,
or retained at the ordinary slot. Conversely a retained term
is a combination of its issue and an earlier insertion.
This proves agreement of the two spans at every cut immediately
after an issue, when the old span also includes all insertions
through that cut. More precisely, a first nonzero insertion
before the first nonzero issue stays in place. If the first
nonzero issue comes first, all insertions up to it have zero
value, so its primary term must be retained with nonzero
value there. Earlier retained terms vanish by the converse
formula. No insertion and ordinary slot share a position.
The statement for a functional follows.

A moving group's final card precedes every issue in the
group and sees a rising coordinate $j$. For a full group use
its new pivot. For a narrow part use the card's passive tip.
Whenever the card comes from an issue, the issuing group is
different by Lemma~\ref{dc:delay}. Every reference to a
falling coordinate of the destination comes from an issue
in that same destination, by support of issues. The insertion
for such a coordinate $k$, at the cut just before time $b_k$,
is therefore strictly after the slot giving the card. Thus all ordinary
slots and all insertions for the destination are later than
the card. Apply the functional statement to contact with the
chosen rising axis, setting the functional to zero within the
destination group. Its first nonzero normalized direction is
no later than the issuing slot giving the card, hence precedes
all falling directions of the destination. The source case
is immediate.
As $j$ is unchanged, this proves the parent condition in the
new left-end table.
\end{proof}

\paragraph{Saving first contacts at passive coordinates.}
It remains to avoid repeating an entire rectangular inspection.
We require the following record on each moving group. At each
rising coordinate a nonzero code is the correct first
predecessor strictly before the first falling rank of that
group, with the source counted first. For every rising
coordinate with such a hit, there is a rising coordinate of
at least its fixed priority $\lambda$ in that group with a
nonzero code. Thus a zero code on its own is not necessarily
a certificate of absence. The initial dense records satisfy
both requirements.

In the dense implementation of each later scan impose two
scheduling rules. First, activate a dormant part only when
no pending issue remains. Second, use as passive axis a
maximum-$\lambda'$ hit among its admitted unprotected
coordinates. Sections~\ref{dc:admit} and~\ref{dc:lists}
implement this using sparse notices. The compressed scan of
Section~\ref{dc:target} may give a surviving part's rising
axis precedence over its pivot. Lemma~\ref{dc:start} proves
that this preserves the following property on every part
that is narrow at the end.
Let $q$ be the final passive axis on a narrow part. All
coordinates of that part were admitted together, with none
protected. Indeed a narrow part cannot be from a previous
hot group by Corollary~\ref{dc:hot}. Any remaining possibility
is a part released at its unique falling rank, a child of
one so released, or a stationary part. On its activation,
only its own input pivot becomes pending. This pivot is
the next issue, since a true narrow part cannot trigger
a parent merger. No intervening notice can occur. Therefore
$q$ has highest priority among all hits there before the
pivot issues, including the source.

Inspect every insertion against all opposite-side axes by
the same rectangular rule as in the seed scan. For each
target keep its earliest insertion hit. Do the tests on
the input mask, using $r_i$ for the inserted direction.
Only contacts strictly before the first new rank of the
target's group will matter, so they automatically lie
outside that group and the target is tested in an unchanged
rising coordinate. A scan over the card array now suffices.
\begin{enumerate}
\item For a full group's rising pivot and for the passive tip
$q$ of a narrow group, compare the card time in its original
issue slot with the earliest insertion hit, treating the
source as earlier than all slots. Save the earlier code.
For $q$ the card was the first raw hit by definition. For
the full group's pivot it is also the first raw hit since the
final group has the least card time $t_0$ of the proof of
Lemma~\ref{dc:delay}, and the pivot lies on its equation's
support. The card precedes all new falling ranks of this
group, whether it has an ordinary slot or comes from the
source. Thus Lemma~\ref{dc:normalize} gives the exact
predecessor. The comparison cannot choose a removed issue
as first nonzero, by its proof.
\item For another rising tip $j$ of a narrow part with
$\lambda'(j)>\lambda'(q)$, no raw hit precedes its pivot's
issue. The pivot in a narrow part stays in its own ordinary
slot, since an insertion requires a nonzero correction and
that can occur only in a final full group. Save just the
earliest insertion hitting $j$ before this slot, or zero.
Again the normalized predecessor is exact.
\item For the remaining rising tips of this part save zero.
The record at $q$ covers all such omissions, since the
priority order on these tips agrees with $\lambda$.
\end{enumerate}
This proves both record requirements inductively. Information
at other positions need not be used. All time, index and
coefficient comparisons here involve a constant number of
single entries. An insertion whose primary position is a row
uses $O(n+1)$ inspections, one whose position is a column
$O(m+1)$. The work excluding these inspections is linear
in the number of axes with direct arrays, or the corresponding
number of individual directory accesses with a tree of names.
\subsection{Getting the first hits on admission}\label{dc:admit}

We now implement the delayed scan at one positive boundary.
We describe a reservation table used for the whole boundary
and a much smaller record of the hits needed for activation.
Input axes are still numbered $0,\ldots,n-1$. Reservation
names are $0$ for the source and $i+1$ for the axis $i$.
These names differ from the parent codes of
Section~\ref{dc:order}.

\paragraph{Reservations.}
Keep a symmetric adjacency list on names, initially empty.
Inserting a pair checks one membership flag in each direction
and appends the name at the end only if missing. Seed this
table in reported order with every pair of the clock. Its row
label $j$ is translated to $j+1$ for $j<m$ and to $0$ for
$j=m$ (the source). An all-axis label $i$ is translated to
$i+1$, independently of side. Ignore the direction bit. The
clock has already converted its internal axis order back to
physical indices. For the duration of this scan, a
\emph{registration} at $i$ adds
all pairs between $i+1$ and
\[
       0,\ldots,d(i)-1,\qquad
       d(i)=\begin{cases} n+1 & i<m,\\ m+1 & i\ge m.\end{cases}
\]
In particular the row side can include unnecessary names.
The registration takes $O(d(i))$ operations and can increase
the sum of list lengths by at most $2d(i)$. If a self-pair
is presented, the second insertion finds the first one already
present. One can start each list and its membership flags at the
empty default. To give a version with explicit reused storage,
keep stamps indexed by the two names. Every ordered pair
presented has one name at most $m$. Thus for names $0$ through
$m$ reserve $n+1$ slots per list, and for the remaining names
reserve $m+1$ each, with the same capacities for the flags.
Their entire initial preparation costs $O((m+1)(n+1))$ per
movement. Use a different timestamp for each scan, treating
an absent stamp as false. Reset only the list lengths or stamp
the lengths as well. A scan never clears a full rectangle.
A temporary registration needed for a single probe uses its
own additions and discards them afterward. It suffices to
remember the two old lengths and membership changes of
each actual addition on a stack, undoing them last in,
first out. All these costs count the inspection of duplicate
entries too.

An issued primary $i$ that was not falling in the old jump
receives a registration before its raw test, which persists
through this scan. Every issued primary thus is either an old
falling axis or has been registered. For a probe centered
at $i$ we scan the adjacency list at $i+1$, skipping absent
issue names. At zero we use $c$ with time one. At a present
name $j+1$ we use $A v_j$ with its issue time. Test the
requested vector against each of these notices. Keep the
list of nonzero tests and the least positive time, with zero
as a separate absence code. At most four entries of the
masked matrix are used for each test, since the requested
vector too has at most two coordinates. In a vector with a
nonzero correction, both coordinates have the same side and
current price as its primary.

\begin{lemma}[Coverage by reservations]\label{dc:cover}
If $i$ was falling or is registered, this probe is complete
against the source and all issued directions, both for $e_i$
and for any two-term direction at $i$ respecting its grade.
For $e_i$ it is also complete if $i$ was stationary.
\end{lemma}
\begin{proof}
Expand a nonzero test $z^{\mathsf T}A v_j$. At least one
product is nonzero. Its two indices have opposite sides and
price sum zero. The grades of the two vectors transfer these
conditions to $i,j$, even if the witnessing product uses two
secondary indices. A registration of either primary supplied
the pair, by the two choices of $d$ and symmetry of insertion.
Otherwise the old speed of $j$ was $-1$ and that of $i$ was
$-1$ or $0$. For jump duration $a>0$ and these speeds $u,v$,
the starting price sum at the primary pair was $-a(u+v)>0$.
Indeed opening changes the coordinates of the form but leaves
these endpoint prices intact. These are exactly the three
tests of \eqref{eq:alarmhits} in Proposition~\ref{ck:result}.
They ensure the pair appears in the report even if the
intermediate table entry at this pair is zero or the two
owners coincide. Against the source a nonzero test forces
the same price equality with its row, whose speed is $-1$.
If $i$ was registered, zero is in its list. Otherwise apply
the three tests using row label $m$ and all-axis label $i$.
This last argument works on either physical side of $i$.
\end{proof}

\paragraph{Admission in two passes.}
Form $n+1$ buckets numbered $0,\ldots,n$. Put each old falling
axis in its own rank bucket, every rising axis in the bucket
of its old part's first rank, and all stationary axes in bucket
$n$. One scan finds first ranks by old representative, and
another scatters the axes. Process the buckets in increasing
order. Set all their admission bits before testing any member
and place each of their axes on the candidate stack of
Section~\ref{dc:lists}. For each new input part maintain at
this rank a record of proposed hits $(i,t)$, keeping the axis
of largest $\lambda'$ and then the smallest positive notice
time there. A proposal of time zero does nothing. Each
positive proposal appends its part address to a stack, even if
that address occurs already. As usual, reset records with an
empty default by stamp or by the list of touched addresses.

For an opening of $X$ call the axes in children of size at
most $|X|/2$ light. A part which stays closed has no light
axis. Use the old and new owner size counts to find this
flag in one pass, assigning it only outside the old hot groups.
Two passes on the new bucket now suffice.
\begin{enumerate}
\item In dormant parts test each newly admitted unprotected
axis directly except for an old rising axis which is not light. Use the
reservation probe on $e_i$, with a temporary registration
for a light axis. Send its earliest hit to the record of
its input part. This includes a test of every old falling
pivot of an opening.
\item For a remaining old rising $j$, if a strictly higher
priority direct hit is present in the same input part, skip
$j$. Otherwise translate its saved code from
Section~\ref{dc:order}. Code zero stays zero, the source
stays the source, and code $i+2$ becomes the time of the
first representative of $i$ in this scan. Send a proposal
with that time at $j$.
\end{enumerate}
Store the direct pass result for all blocking tests in the
second pass. No new issue or activation takes place during
either pass. The first-representative times are available by
the suffix procedure of Section~\ref{dc:prefix} at the end
of each preceding rank. A nonzero saved code for a rising
axis always points strictly before that part's first rank.

\begin{lemma}[Admission record]\label{dc:transferparent}
After both passes every positive proposal is a real hit.
For a dormant part with admitted unprotected hits, the record
holds the highest-priority such axis and its earliest hit.
\end{lemma}
\begin{proof}
The direct tests are exact by Lemma~\ref{dc:cover}. A remaining
$j$ enters at the first rank of its old part $X$. Before this
rank all issued vectors are supported outside $X$, so every
child of $X$ is still dormant. In fact no axis in $X$ was
admitted. A surviving $X$ has $T_0^{-1}e_j=e_j$. If $X$ opens,
$j$ is in its major child and
\[
                      T_0^{-1}e_j=e_j-a_j e_h
\]
for its old pivot $h$. When $a_j\ne0$, $h$ lies in that same
child and has strictly higher $\lambda'$ by the fixed priority
conditions. It was directly tested in this bucket. Thus,
unless $j$ was skipped, all preceding notices, including
the source, vanish at $h$ in this case. In all cases not
skipped the direct test on $j$ and the test on
$T_0^{-1}e_j$ would agree for \emph{every} earlier notice.
The first-contact formula of Section~\ref{dc:prefix} now
proves that translating any nonzero code gives exactly the
earliest time at $j$.

Suppose an unskipped $j$ with no stored code would have a
hit. The same formula, or the absence conclusion there, implies
an old hit before the cutoff. Hence there is an old rising
$k$ with $\lambda(k)\ge\lambda(j)$ in $X$ having a nonzero
code. If $X$ opens, the suffix property in
Section~\ref{dc:order} puts $k$ in that same major child.
Otherwise the whole old part survives together. Thus $k$
is another axis of the second pass in this input part,
with $\lambda'(k)\ge\lambda'(j)$. It cannot have been
blocked without also blocking $j$. Its translated proposal
therefore covers this hit. A skipped $j$ is covered by a
strictly higher direct hit by definition. The record compares
all these real proposals by priority and time. Earlier admitted
unprotected axes of dormant parts had no hits at the last
closed cut, and no notice has been added during admission.
This proves the lemma, including the last unrestricted bucket,
where every newly admitted axis is stationary.
\end{proof}

In particular, testing the old falling pivot directly at an
opening cannot be deferred until after the new passive axis
has been chosen. The calculation uses the actual mask after
all simultaneous openings. This is necessary even for a
coefficient in $T_0$ whose contribution happens to cancel an
old contact. A single hit on the pivot can then suppress a
translated hit on a tip without losing the required maximum.

Across the buckets the direct and translated passes use at
most a constant times
\[
         n+1+\sum_i \deg(i+1)+\sum_{\text{light }i}d(i)
\]
scalar list and contact operations, apart from directory
lookups. The degrees here are in the \emph{final} persistent
reservation table of this one scan. For a local registration
the queried list can grow by at most $d(i)$ for this temporary
test. Each address enters only one bucket. The $n+1$ term
includes advancing through empty ranks. At a single bucket
the scan of its entries, apart from the cost of advancing
to it, can be bounded by the same expression with the sums
restricted to that bucket and the first term replaced by one
plus its size.
\subsection{Executing a rank on scalar lists}\label{dc:lists}

The following procedure runs one scan on the current
right-end equality matrix, including all successive ranks and
the last unrestricted bucket. We count separately the scalar
work assuming a unit entry lookup and the price of implementing
such a lookup on a numerical array. Write
$L(n)=\lfloor\log_2(n+2)\rfloor$.

\paragraph{Group directory.}
Use one address per input part, namely its pivot. Link
representatives of the temporary groups by a forest, with a
size at each root. The representative defining a card is
kept as an additional name at the root. To join a first
group and a second group, find the roots by following parent
pointers, and if they differ attach the smaller tree to the
larger one, breaking a size tie in favor of the first. Add the
sizes and store the \emph{first} group's public name at the
new root, whichever tree won. Headers are indexed by public
name. Thus even if the first physical root becomes a child,
the selected header remains directly addressable. One join
with a list is a sequence of such calls starting each time at
the same member of the first group. Repeated names have no
effect. With $a$ initial parts, a node at depth $b$ has at
least $2^b$ initial parts in its current tree, because the
tree containing it at least doubles in size whenever its depth
increases. Thus $b\le L(n)$ for $a\le n$. A search or one
binary join costs $O(L(n))$, and joining $k$ listed members
costs $O((k+1)L(n))$.
Reading up to this depth with a self-loop at the root works
even without detecting early termination. At first every
part is alone and its header has time zero. In a header of
positive time store the passive coordinate, time and width
flag. The entry vector itself is recovered by the source or
the inverse table of issue times. Keep a forward table from
primary indices to occupied bits, second indices, coefficients
and issue times, and also the inverse table. These two tables
are updated once on each issue.

\paragraph{Lists waiting at a rank.}
In addition to the candidate stack and the stack of part
addresses with proposals in Section~\ref{dc:admit}, use the
following lists.
\begin{itemize}
\item Keep a bucket of all axes of each input part by its
pivot. Build these by scattering in increasing order. Store
one bit per input part, initially false, to indicate whether
its members have been loaded upon becoming wide.
\item Keep a list on each physical side of admitted old
rising axes of still dormant parts. It can contain stale
members that have become live, but no duplicates. Append on
admission. When filtering a list, traverse its old members
and retain just those whose part is still dormant. The tests
are individual directory lookups.
\end{itemize}
Initialize all lists empty. At each rank append the axes of
its bucket to the candidate stack, in increasing address
order, and initialize the proposals by the two passes in
Section~\ref{dc:admit}. An empty rank is allowed. Repeatedly
apply the following rules until both stacks are empty.
In these rules popping always removes the last element.

\paragraph{A candidate takes precedence.}
Pop $i$ whenever the candidate stack is nonempty. Look up
its group. If wide and its input part has not yet been
loaded, append that entire input-part bucket to the stack
and set its bit. This also happens on a stale pop. Test
whether $i$ is admitted, permitted by the current card and
still unissued. On failure, do nothing else on this pop.
On success carry out the following uninterrupted transaction.
\begin{enumerate}
\item Register $i$ if it was not falling. Scan its reservation
list for the first hit on $e_i$. Zero denotes no hit.
\item As long as this positive time is strictly less than
its card time, execute the parent-following rule in
Section~\ref{dc:events}. Read the primary index $j$ of the
parent from the inverse time table. Before the join append
to the candidate stack $i$, the current passive of $i$,
$j$, and the current passive of $j$. Keep the public name
of $j$'s group and make the retained card wide.
No direction or notice changes during this loop, so the
same raw answer is used at every comparison. The candidate
remains permitted and the card time drops at every join.
\item With the final card read its two notice values needed
for $\beta_i$, with a nonzero divisor by the card invariant.
Scan $i$'s reservation list for hits on the corrected vector
$v_i$, in list order. Append the name of $i$ to this contact
list. All other names in it represent earlier issues, since
$c^{\mathsf T} v_i=0$. The list is exact by
Lemma~\ref{dc:cover}. Before modifying the groups append to
the candidate stack each listed primary address and then its
current passive coordinate. In a pass over the list find the
first group of minimum card time and test whether any name
belongs to a group different from the candidate's, by comparing
passive coordinates. When this difference occurs or $\beta_i$
is nonzero, join the list to the chosen group, retaining
its name, and set its wide flag. Append $v_i$ to the issue
tables at the next time. All these reads use the group data
before this last join.
\item Send notifications from the new issue as specified
below before processing any more candidates.
\end{enumerate}

\paragraph{Activating a part.}
Only when the candidate stack is empty, pop an address from
the proposal stack if possible. If the part has already been
activated skip it. Otherwise read its best proposal, activate
with that passive coordinate and notice time, and push the
input pivot to the candidate stack. The tested record may
be better than the particular proposal that caused this
stack entry. The proof below shows it is always the required
first hit.

\paragraph{Notifications.}
After issuing $v_i$ filter the old rising list on the side
opposite to $i$. Traverse the names adjacent to $i+1$ in
the reservation table and the remaining axes in this filtered
list. For each admitted unprotected target $j$ in the lists,
test the actual scalar $(A v_i)_j$. On a hit offer the pair
$(j,t_i)$ to the record of its input part, using the same
comparison and stack operation as on admission. In the
reservation list convert positive names by subtracting one.
A reserved source name can be skipped, or with truncated
subtraction can cause one extra test of axis zero when
present. A repeated offer cannot spoil the maximum.

\begin{lemma}[Execution of the lists]\label{dc:execute}
At every cut the two stacks drain and give a closed cut of
Lemma~\ref{dc:delay}. In particular the returned stage and
normalization are independent of stale stack entries. For
one scan denote by $D$ the length of its clock report, and
write
\begin{align*}
   F_0&=\sum_{\text{light }i}d(i),&
   F_1&=\sum_{\substack{\text{issued }i\\
                                i\text{ not old falling}}}d(i),&
   F_2&=\sum_{\text{inserted }i}d(i).
\end{align*}
Let $T$ be the number of ordered pairs $(i,j)$ in which $i$
is issued and, just after its issue, $j$ is an admitted old
rising axis in a still dormant part on the opposite side.
With unit lookup price, including construction of the next
order and parent records, the work is
\[
          O\bigl(L(n)(1+n+D+F_0+F_1+F_2+T)\bigr).
\]
\end{lemma}
\begin{proof}
We maintain that each pending $i$ occurs on the candidate
stack, or its input part is wide, not yet loaded and represented
on that stack by some member. Admission pushes all new axes.
Upon activation, the pivot represents the whole input part if
it becomes wide and is the sole candidate in the narrow case.
In a merger each participant which was already wide acquires
at most its former passive as a new candidate. It is explicitly
appended before the merger. A participant that was narrow
consisted of one input part, which has not been loaded. It
is mentioned by at least one name on the join list or by an
endpoint in a parent step. This also handles a promotion of a
single narrow part. The loading rule converts the last mention
of a wide unscanned part to all its individual positions,
including the popped index itself, even on an otherwise
unsuccessful pop. Any loaded position which fails the admission
test will be pushed again when admitted. If a pop succeeds,
its index remains permitted in a parent step and is issued
before any further pop or activation. Therefore the invariant
holds between transactions.

For a dormant part every hit on an admitted unprotected axis
must be covered by a proposal of at least as high priority,
and of no later time if it is the same axis. The address
must then have a stack entry. This holds at the start of
a rank by Lemma~\ref{dc:transferparent}. A new issue cannot
invalidate earlier offers. All new hits are tested on each such axis
$j$. If $j$ was falling or stationary it is covered
by the reservation list by Lemma~\ref{dc:cover}, and if it
was rising, it is in the filtered opposite list. In both
cases use the common grade of $v_i$ to test just the indicated
primary side. A positive offer is always a real hit. A popped
proposal removes coverage only for a part which is now live.
Thus whenever an activation is made, the popped address has
a real proposal. The stored winner has at least that priority.
Apply coverage to a highest-priority axis at its earliest hit.
The winner cannot improve its priority, or give an earlier time
on that axis, since the winner itself is a real hit and the
priorities are distinct. This proves both selection rules of
Section~\ref{dc:order}, including precedence of all pending
issues by the first stack invariant. Protected hits need no
offers, by the condition in Theorem~\ref{dc:projection}. Thus
empty stacks imply closure. A part dormant at closure has no
admitted hits, so discarding the proposal records at a rank
change preserves everything needed for the next admission.

To see termination and the cost, count actual list lengths.
All persistent reservation lists together have length at most
$2D+2F_1$. Each is inspected on admission at most once, and
for an issued axis its raw test, corrected test and outgoing
notification use at most three passes. Temporary registrations
on admission cost $O(F_0)$ in total. The total number of
parent steps, issues and activations is at most $3n$ by the
strict decrease in Lemma~\ref{dc:delay}. The number of
candidate stack insertions outside these passes is linear since
each input bucket is loaded at most once, there is at most
one append per activation, one per admitted index and four
per parent step. More explicitly let $P_*=2D+2F_1$.
The sum of corrected contact list lengths, including the
issuing names, is at most $P_*+n$. The number of pushes of
candidates is therefore at most
\[
   n+n+n+4(3n)+2(P_*+n).
\]
An item is popped at most once. Thus many stale or initially
unadmitted items are harmless.

The two old rising lists receive at most $n$ entries altogether.
Filtering charges each removed item to its admission once and
each retained entry to the pair counted by $T$. The latter
pairs are distinct because each primary issues once and a
list has no duplicates. The admission passes send at most
two proposals per axis. The notifications inspect at most
$P_*+T$ positions after filtering. Each positive proposal
causes just one additional stack item. The suffix searches of
Section~\ref{dc:prefix} read at most $n$ issues in total, and
all bucket traversals include the $n+1$ loop tests, even for
empty buckets. These bounds apply to every finite prefix, so they also
exclude an infinite succession of stale pops. If finite loop
bounds are desired, one may use the crude bounds $d(i)\le n+1$,
$F_a\le n(n+1)$ for each $a=0,1,2$, and $T\le n^2$ in the
preceding counts. Only the actual iterations and guard checks
are charged.

Every item costs constant work plus at most a constant number
of directory operations and scalar probes, including the
updates to headers and both directions of the time array.
Group contraction along a list has the same bound per member.
At the end, for each axis recover the header, compute the
relevant entry of its notice and choose the three-list pivot
of Section~\ref{dc:scan}. The header lookup uses $O(L(n))$
work and the notice has at most two terms. Each subsequent
inspection for normalization can likewise use these lookups.
Section~\ref{dc:order} adds linear work and the cost of the
insertion tests. This proves the bound.
\end{proof}

\paragraph{Virtual reads at a cut.}
The program only needs the unmasked table through masked
entries with current owner and price tests. To see explicitly
which data cross a boundary, keep the old and new direction
arrays and numerical array handles, together with prices,
source rows and owner maps at the two instants. Also retain
the old stage fields, the length and opening coefficient
from the stack of each axis, and the rank and predecessor
codes. During the scan the final card can be read from a
header and the at most two terms generating its notice.
If an entry of an equality
matrix is requested, first test the owner and the price sum
with the data of that instant, then read the appropriate
oriented cell of the exposed table. An evaluation of the
entry of a notice is a linear combination of at most two
such lookups. No row of any saved internal form is required.
The dense scan can therefore export just four length-$n$
arrays of scalar records. The first stores the coefficients
of the new normalized equations, with $1$ at a full group's
elected pivot and zeros off full groups. A shear uses the
coefficient only off that pivot. The second gives the elected
pivot and the live and wide bits at each input pivot. The
last two give the new ranks and predecessor codes. For each
array copy the entries individually and give the tail its
fixed default. Together with the owner map and prices at
this same boundary, these copies allow the next scan to
answer all queries about the old stage. It need not retain the temporary
notice records or any virtual row. Replacing every scalar lookup
in the list algorithms by the corresponding numerical reader
preserves all decisions by induction on the operations, since
at each access the argument and returned field element are the
same. It multiplies the displayed upper bound by at most
$O(s)$ on the array of Appendix~\ref{full:windows}.
\subsection{Why the expensive inspections are few}\label{dc:charge}

The bound on structural changes in Proposition~\ref{dc:count}
does not alone bound the sums in Lemma~\ref{dc:execute}.
Here we give the additional amortizations. All are on the
same sequence of actual jumps. We allow arbitrary simultaneous
openings, repeated old pivots and one-child records.

\paragraph{Starts of falling intervals.}
We first need a linear bound for each of two sets $M$, the
set of all physical axes and the set of physical row axes.
Use the partition $\mathcal H$ consisting of the hot groups
and singletons elsewhere, and the partition $\mathcal C$
consisting of the cold groups and singletons elsewhere.
Here cold means level zero or one. The former partition
can only coarsen, the latter only refine. Indeed an
old hot group lies entirely in a new hot one by
Corollary~\ref{dc:hot}, and a new cold group is an unchanged
old cold part or an exposed child of one. Count blocks meeting
$M$ by $h_M,c_M$ respectively, so $h_M$ never increases and
$c_M$ never decreases. Call the members of $M$ marked in this
argument, independently of their levels. Throughout,
use the stage of the current positive jump and its \emph{start}
prices $p$. The endpoint prices are the next starting prices
when there is a next jump.

For $i$ in its stage group $X$ with pivot $u$, define
\[
 \begin{split}
    b_i&=\begin{cases}
       3-\min(3,|X|)&X\text{ hot},\\
       4+\min(3,|X|)&X\text{ cold},
    \end{cases}\\
    a_i&=2b_i+{\bf1}\{X\text{ cold},\ |X|\le 2,\
                                   \exists j\in X:\ p_j<p_u\},\\
    Z_M&=\sum_{i\in M}a_i+h_M+|M|-c_M .
 \end{split}
\]
In particular $0\le Z_M\le17|M|$, since $0\le a_i\le15$
and $0\le h_M,c_M\le |M|$.
Every $a_i$ is nonincreasing. The size terms have this
property by the two partitions, including at the change from
cold to hot, and a strict drop in these terms absorbs a change
of the bit. The only possible increase of the bit at fixed
size term in a cold group is on the same two-axis set.
If the pivot stays, the tip relative to the pivot cannot
become cheaper. If the pivot changes while both axes stay
cold it must be at an opening. The old falling pivot is read
at the endpoint by a linear form supported on axes of its
same side and endpoint price, by Lemma~\ref{dc:survive}.
Some axis in this support has nonzero projection of the
new response space onto its coordinate. On a cold part only
a level-one pivot can do so. Therefore the new pivot is
tied with the old one, and the bit is now zero.

\begin{lemma}[Activity]\label{dc:activity}
Counting the first jump as starting with no old falling axes,
there are at most $18|M|$ starts of maximal falling intervals
in $M$. If a falling axis which goes from cold to hot while
still falling is counted as a fresh start too, the bound
becomes $19|M|$.
\end{lemma}
\begin{proof}
An interruption is a falling axis of $M$ which no longer falls
at the next jump. We claim each interruption is covered by a
decrease of $Z_M$, even if $a_i$ did not change at the
interrupted $i$.

For a hot $i$ falling means being a nonpivot. To stop falling
it must become the pivot of its new hot group. Its old group
cannot have stayed alone. If $a_i$ did not decrease, its old
group had size at least three, since a genuine enlargement
of a pair decreases $a_i$. For $M$ all axes, the new group
contains two old blocks of $\mathcal H$ meeting $M$. For
row $M$ it must have added a row. Otherwise the ordered-forest
condition gives either an unchanged pivot or a new column
pivot, impossible for $i$ a row. Thus again two old marked
blocks coalesced. There can be only one such interruption
per new group, so the decrease of $h_M$ pays for all of them.

A cold falling axis $i$ was the pivot of a level-one
part $X$. If $a_i$ did not decrease, the new part $Y$ at $i$
is cold. If $|Y|=2$ then also $|X|=2$ and $Y=X$.
A witness for the old falling coordinate is necessary by
Lemma~\ref{dc:survive}. As in the bit argument, this would
force a new level-one pivot $j$ in $Y$ tied with $i$ at
the endpoint. For an interruption $j\ne i$, and hence, for
the positive duration $a$, $p_j+a=p_i-a$. Thus $j$ was
strictly cheaper than $i$ at the start and the bit drops.
We may therefore assume $|Y|\ge3$. If all marked members
of $X$ remain in $Y$, then $Y$ contains
all rows of $X$ in either choice of $M$. It also contains all
axes in $X$ of the side of $i$, since $i\in M$. The same
witness forces a level-one pivot of the side of $i$ in $Y$.
The ordered-forest rule for this child allows a change only
between different sides, so the pivot is $i$ itself. This
contradicts interruption. Thus the marked members of $X$
split among at least two new blocks of $\mathcal C$. At most
one such interruption belongs to each old $X$, so the
increase of $c_M$ pays for all of them.

With $H,H'$ the sets falling before and after a boundary,
and primes for the later state, the three disjoint charges give
\[
 |M\cap(H\setminus H')|
 \le\sum_{i\in M}(a_i-a'_i)+(h_M-h'_M)+(c'_M-c_M)
 = Z_M-Z'_M .
\]
The terms paying for different groups can be added. Each
resulting hot block containing $b\ge1$ marked old blocks
contributes $b-1$ to $h_M-h'_M$. Independently every old
cold block splitting into $b\ge1$ marked blocks contributes
$b-1$ to $c'_M-c_M$. These counts include singleton blocks.
Adding the change of $|M\setminus H|$ gives the local bound
\[
 |M\cap(H'\setminus H)|
 \le (Z_M+|M\setminus H|)-(Z'_M+|M\setminus H'|).
\]
Sum over boundaries and include the initial $|M\cap H|$ starts.
This costs at most $17|M|+|M|$. Each axis can also go from cold
to hot at most once, giving the last bound. An empty sequence
has no starts.
\end{proof}

\paragraph{Costs of registrations and insertions.}
Between consecutive jumps let $E$ consist of indices falling
in the next jump that either were not falling or have just
gone from cold to hot. Put
\[
  R=(n+1)|E\cap\{\text{rows}\}|+(m+1)|E|,\qquad
  D_*= (m+1)(n+1).
\]
By Lemma~\ref{dc:activity}, $\sum R\le38D_*$. We show that
$F_1+F_2\le3R$ at each such boundary.

Each insertion index is falling in a new hot group. Indeed
a secondary term can survive only in a full group, since any
nonzero correction forces promotion. The index was not
protected, so it lies in $E$. For $F_1$ take a primary $i$
issued without being old falling. If it is now falling then
it is in $E$. Otherwise its issue vector in the new $W$,
with value one at $i$, forces $i$ to be the pivot of a new
hot group. There is a nonzero secondary term in that group, as
a vector on this pivot alone cannot lie in its hyperplane.
The secondary coordinate $j$ has the same side as $i$, is
now falling and was not protected, so $j\in E$. In particular
$i$ is the new pivot of some same-side $j\in E$. For each
of the two sets $M$ above, at most $2|M\cap E|$ primaries
are thus counted by $F_1$, and at most $|M\cap E|$
insertions by $F_2$. Weighting row axes by $n+1$ and all
axes by $m+1$ gives the assertion.

For $F_0$ assign to $i$ the value $d(i)\lfloor\log_2|X_i|\rfloor$
in its cold stage group $X_i$ and zero when hot. A charge at
$i$ means its input part after opening has size at most
$|X_i|/2$. If $i$ stays cold this is its entire next group,
and if it becomes hot the old group had size at least two.
The drop pays at least $d(i)$ in either case. At all other
positions the value cannot increase. For a last opening without
a next stage, count the same decrease on the exposed children.
Since
$\sum_i d(i)=m(n+1)+(n-m)(m+1)\le 2D_*$, we obtain
\[
                        \sum F_0\le 2D_* L(n).
\]
At a terminal scan with no successor jump one may also use
$F_1+F_2\le4D_*$, since each index can occur at most once
in each list. This handles all fan inspections. It remains to
bound tests against the opposite list of still dormant axes.

\paragraph{A potential on ordered pairs.}
At the beginning of a jump with rank $\rho$ let $\mathcal I$
be the set of ordered pairs $(i,j)$ satisfying
\begin{enumerate}
\item $i$ is falling and $j$ is on the opposite side,
\item $j$ is in a cold group $X_j$ with a falling coordinate
of rank at most $\rho(i)$.
\end{enumerate}
Thus $X_j$ is at level one, and its pivot's rank is at most
$\rho(i)$. We include its pivot among the possible choices
of $j$. This set has size at most $2D_*$. Write $\mathcal I'$
for the set defined by the next jump and its new ranks.
Let $A_1$ be the primaries charged by $F_1$, $A_2$ the
insertion indices and $X$ the axes going from cold to hot.
Form an exceptional set $B$ by taking $A_1\cup A_2$ and
adding the old pivot of every member of $A_1\cup X$
whose pivot is on its own side. With $d(i)$ as in
Section~\ref{dc:admit}, this gives
\[
       \sum_{i\in B}d(i)
          \le 2(F_1+F_2)+\sum_{i\in X}d(i).
\]
The side restriction is essential because a former column cannot
pay for an inspection of all the columns from a row.

\begin{lemma}[Tests after admission]\label{dc:detour}
At a boundary with a successor jump,
\[
          T+|\mathcal I'|\le
                  |\mathcal I|+2\sum_{i\in B}d(i).
\]
\end{lemma}
\begin{proof}
Fix $i\notin B$. If $i$ was falling, it was itself issued by
the close of its old rank. Indeed, by
Theorem~\ref{dc:projection} some issue has nonzero projection
onto $i$ by then. In a hot old part the coordinate survives,
and $i$ is protected, so this must be an issue with primary
$i$. In a cold old part it was the old pivot. A nonzero
contribution to the projected coordinate comes from some
$k$ in this old part of the same side, with nonzero
coefficient in the issue. If $k$ has become hot, $k\in X$
and $i\in B$, impossible. Otherwise the component containing
$k$ in the new stage is cold and the issue must have been
the pure pivot vector $e_k$. This uses the final narrow
condition in the proof of Lemma~\ref{dc:delay}. If $k\ne i$
then it was not old falling, giving $k\in A_1$ and again
$i\in B$. This proves the assertion. Together with the
admission rule it says that such an $i$ issues precisely
within its old rank.

Suppose $(i,j)\in\mathcal I'$. Both $i$ and the pivot $k$
of $j$'s new cold group are falling in the new jump, with
$k$ ranked no later than $i$. Neither is an insertion,
the former by $i\notin B$ and the latter by coldness.
Thus both are primaries, with $k$ issued no later than $i$.
Also $i$ was old falling, since otherwise $i\in A_1$.
By the preceding paragraph $k$ was issued by the close of
rank $\rho(i)$. Its input part is the new cold group and
is within $j$'s old cold group. Some member of that old
group was therefore admitted by this cut, which requires
an old falling rank at most $\rho(i)$. Hence
$(i,j)\in\mathcal I$.

Now take a test $(i,j)$ counted by $T$. Again $i$ was old
falling, as it is a primary outside $A_1$. The test was
made within rank $\rho(i)$, with $j$ already admitted. If
$j$ belonged to an old hot group that had an earlier falling
rank, that entire surviving part would already be live
by projection at the earlier cut. If the group's first
falling rank were exactly $\rho(i)$, that unique rank
would be the rank of $i$ itself. Its issue requires this
part to be live, also impossible. Thus $j$ was cold with
a falling rank no later than $\rho(i)$, giving
$(i,j)\in\mathcal I$. But $(i,j)\notin\mathcal I'$.
Otherwise, as just shown, the input pivot of $j$ would
already have issued by the issue of $i$, contradicting
dormancy just after it.

For fixed $i\notin B$ the tested pairs and those of
$\mathcal I'$ are consequently disjoint subsets of the old
ones. For $i\in B$ each of these two lists has length at most
$d(i)$. Summing proves the claim.
\end{proof}

The following local form makes explicit that these bounds
apply even when the next rank is chosen online. Put
\[
       C=\sum_{i\text{ cold}}d(i),\qquad
       \Psi=|\mathcal I|+2C\le6D_* .
\]
Since cold axes can only be lost, $C-C'=\sum_{i\in X}d(i)$.
Adding this change twice to the bound just proved gives
\[
                   T+\Psi'\le\Psi+4(F_1+F_2)
                                    \le\Psi+12R .
\]
Thus the sum of $T$ through all boundaries with successors
is at most $(6+12\cdot38)D_*$. Charge a last scan without a
successor separately by $T\le2D_*$. These estimates apply to
the tests performed even when their value is zero or the
corresponding hit was also found in the reservation list.

\begin{corollary}[Cost of ranked scans]\label{dc:rankcost}
Let $D_{\rm all}$ count all records supplied by the clock
over a movement of $J$ jumps. Including the first direct
scan, the total unit-lookup work of the ranked scanner is
\[
 O\!\left(L(n)\bigl(D_*L(n)+D_{\rm all}+J(n+1)\bigr)\right).
\]
On the numerical array one can multiply this by $O(s)$.
\end{corollary}
\begin{proof}
Add the bounds in Lemma~\ref{dc:execute} and the initial
cost of Section~\ref{dc:order}. All estimates were for actual
list entries and may be used simultaneously. The last
assertion follows from the scalar substitution at the end
of Section~\ref{dc:lists}.
\end{proof}
\subsection{A movement with full control arrays}\label{dc:controller}

We first assemble the version that visits every control slot
of every jump. It already permits the numerical matrix,
including all test rows, to be updated by windows. Its charge
will be useful whenever the duration is controlled by the
calling algorithm.

\begin{theorem}[Movement with an arbitrary window]\label{dc:dense}
Given a prepared ordered dictionary with unmasked input
rectangle, the priority order of Section~\ref{dc:order}, a
source and price as in Section~\ref{dc:moving}, $k$ test
rows, a nonnegative integer horizon $q$ and
the dimensions of Section~\ref{dc:transfer}, a deterministic
program returns the final dictionary with its unmasked
rectangle and the transported test rows. One may read their
final scalars or zero-row flags. For tests without a direct
edge to the source, the capped-minimum guarantee requires
the horizon condition of Lemma~\ref{dc:read}. In particular,
for a nonzero row with initial scalar at least $-M_{\rm test}$ and
a requested cap $L_0$, with $M_{\rm test},L_0$ nonnegative integers,
take $q\ge M_{\rm test}+L_0+2$. For every fixed $\delta>0$
its work on the computation making $J$ positive jumps is
\[
           O_\delta\!\left((s^2)^\delta
                       V(K,N,s,J)\,L(N)^3\right).
\]
One may substitute $q$ for $J$. Neither the count of jumps
nor an upper list of future contacts is part of the input.
\end{theorem}
\begin{proof}
Copy the test rows under the source and the physical rows,
using one scalar operation per read and write, and initialize
the two direction arrays and numerical window. Initialize
the clock of Appendix~\ref{full:clock} using the current
prices, the source and zero previous speeds. In the clock's
row order the physical rows are followed by the source, and
its column order contains the $n$ physical axes. The address
maps to Section~\ref{dc:transfer} are fixed by these rules.

Initialize remaining time $Q=q$. If $Q=0$ deliver the
prepared input. Otherwise start with the direct scan and the
age order of Section~\ref{dc:order}. With its result
execute the first segment of Section~\ref{dc:closed}. Use
$m+1$ single-position speed updates on the clock rows, then
$n$ on the clock columns, then one deadline query. In an
update test separately whether falling status changes, using
the previous and current speed at that address. Even if both
are unchanged, the update can be charged. Supply the middle
table and the map to intermediate owners for the query. By
the clock specification the resulting duration and tie report
are correct for the current jump. This application uses only
the ordinary single-position updates of that section. In
particular its work does not require a list of varying-speed
segments as advice. Execute the second segment with the
returned duration, updating the stack data in scalar passes.
Apply the rank procedure to the new right boundary with that
report and the old saved codes. Correctness follows by induction.
The first list has the parent and predecessor properties,
Theorem~\ref{dc:projection} gives the cut condition and first
representatives, Lemmas~\ref{dc:transferparent}
and~\ref{dc:execute} close the cuts, and
Section~\ref{dc:order} preserves these properties. A completed
scan therefore gives the same stage partition, pivot, speeds
and coefficients as the direct scan of Theorem~\ref{dc:motion},
irrespective of its temporary cards or issue order. As soon as
the stage agrees, so do the length minimum, middle table and
intermediate owners. Thus the clock test on each entry agrees
and so do the duration, opening data and next input. These
statements include any opening exactly at the horizon. Repeat
with the new control arrays and $Q$ reduced by the duration
until $Q=0$.
The last control scan can be charged even when its result
is not needed. At no stage does the first segment of a jump
have access to the report from that jump.

There are $J(m+n+2)\le 2JN$ clock commands. By
Lemma~\ref{dc:activity} there are at most $18m+1$ falling
intervals in clock rows including the source and at most
$18n$ in its columns. Corollary~\ref{ck:dense} gives
$D_{\rm all}\le1728KN$,
and work $O(sL(N)(KN+JN))$ for these commands and their
reports, including testing numerical entries. Thus
Corollary~\ref{dc:rankcost} costs
$O(sL(N)^2(KN+JN))$ on the numerical representation.
Here $D_*\le KN$, $n+1\le N$ and $L(n)\le L(N)$.
Since $sKN,sJN\le V(K,N,s,J)$, adding the cost
of Section~\ref{dc:schedule} pays all these sums, the
construction of the two segments and each remaining-time
test. Empty-jump initialization costs $O(KN L(N))$ at most
apart from the numerical and clock setup already charged.
Thus $L(N)^3$ in the stated bound suffices.

After the last window is settled, apply the remaining two
directions to every cell, which costs $O(KN)$. By
Lemma~\ref{dc:uncut} and the instruction invariant these
entries include precisely the transported test rows. More
explicitly no row operation has a target of address greater
than $m$. A test row there undergoes only the column substitutions
$z_i\gets z_i-\alpha_i z_{h_i}$ on entry and
$z_i\gets z_i+\alpha_i^{\rm saved}z_{h_i}$ at an opening,
with the saved coefficient used in full. This applies even
to a row with no nonzero coefficient. The readout scans each
transported row, taking the minimum of $p_i-u$ on its support
and returning a separate flag for empty support. There are
$kn\le KN$ scanned cells. This and copying the final scalar
headers take another $O(KN)$ work. The stack representation
requires only the scalar fields of Section~\ref{dc:closed}.
Unchanged cells are retained by array references. A trial
that discards its result
except for the readings can preserve the input by logging
and undoing its writes, costing a constant times the number
of writes. Finally $J\le q$ by Theorem~\ref{dc:motion}, and
both arguments of the minimum defining $P(K,s,J)$ are
nondecreasing in $J$.
\end{proof}

With $s$ of order $\sqrt K$ the leading factor of the bound
for $J=O(K)$ is $KN\sqrt K$ up to the small exponent and
logarithms. For a much longer experiment the term $sJN$
would be costly. The remaining issue is to execute the
same mathematical jumps without charging an entire array
of size $n$ at every jump.
\subsection{A local test for the long experiment}\label{dc:local}

In a long rule~3 experiment take $s=\lfloor\sqrt K\rfloor$
and let $U\ge N$ be an allowance for the width. In addition
to the conditions of Theorem~\ref{dc:dense}, use an initial
compressed stack directory as in Appendix~\ref{full:archive}.
We specify its use below. Suppose $M_0\le 10U$. We pursue
a bound proportional to $UKs$, up to logarithms and the small
exponent. The following distinction will be important.
\begin{itemize}
\item By Proposition~\ref{dc:count} there can be $O(UK)$
positive jumps. A single jump cannot in general afford to
visit all $m$ physical rows or all the falling axes.
\item At only $O(U)$ boundaries do the stages change or
parts open. At these we can afford $O(m+1)$ scalar probes
in addition to the charges for actual changes and inspections.
We still cannot afford to visit all $n$ axes.
\end{itemize}
We first distinguish the two cases with the actual report
of the clock. Then we give a selective implementation of
the ranked scan for the second case.

Consider a stop strictly before the horizon. If the duration
equals the limiting positive length of a shortening part,
require the selective scan. This is a single comparison with
the independent deadline of Section~\ref{ck:contact}, since
at a nonterminal stop the remaining horizon was strictly
larger than the duration. It detects all openings including
one simultaneous with a contact. Otherwise no part opens.
Write $X_i$ for each old part, $h_i$ for its pivot and $v_i$
for the rate at $i$ during the jump. Read the right-end
price $p_i$ when needed from the elapsed time and the
group and axis entries of Section~\ref{dc:rates}. Subtract
the duration from the source price. Use $A,c$ for the \emph{right}
equality mask of the
middle table, including the owner mask in $A$.
At a candidate site
$i$ the unknown next shear will be denoted $z_i$. The value
may be nonzero only if $i$ is a tip of an old hot group,
$i,h_i$ have the same side and $p_i=p_{h_i}$. Call this the
site condition.

\paragraph{Three equations per clock entry.}
Each report entry names a column address $i$ and either a row
address $j$ or the source. Write two single-site equations, one
at $i$ and one at $j$ (repeat $i$ for the source). At an allowed
site write $0z_i=0$, otherwise $z_i=0$, and likewise at $j$.
For its third equation do the following.
\begin{itemize}
\item For the source with $v_i<1$ write $c_{h_i}z_i=c_i$.
\item For an ordinary entry with $h_j\ne h_i$ and $v_j+v_i<0$
write
\[
              A_{j h_i}z_i+A_{h_j i}z_j=A_{ji}.
\]
\item Write a vacuous equation in all other cases.
\end{itemize}
Solve these affine equations on the listed sites. Take zero
at every unlisted site. Accept if all equations hold, and
return the list of nonzero $z_i$. In particular no work
proportional to $n$ is spent on defaults or on clearing an
old list.

\begin{lemma}[Exact test]\label{dc:quick}
At a nonterminal boundary the local test accepts if and only
if no part opens and the next stage has the same groups,
pivots and levels. On acceptance the shear list is precisely
the new list of nonzero coefficients. The current ranks and
stored predecessor codes can then be used again, unchanged.
\end{lemma}
\begin{proof}
Suppose there is no opening. For a vector of scalars
satisfying the site conditions use $u_i=e_i-z_i e_{h_i}$.
The only potential quadratic term comes from
\[
  u_j^{\mathsf T}Au_i=A_{ji}-A_{j h_i}z_i-A_{h_j i}z_j
                            +A_{h_jh_i}z_jz_i .
\]
When both correction factors are nonzero both pivots were
rising. In different parts a nonzero contact between rising
axes cannot be tight at positive time, since it had
nonnegative slack at the start. In a single part the mask
already vanishes. Thus $A_{h_jh_i}z_jz_i=0$. The third
equations impose exactly
\[
 c^{\mathsf T}u_i=0\quad(v_i<1),\qquad
 u_j^{\mathsf T}Au_i=0\quad(v_i+v_j<0,\ h_i\ne h_j)
\]
on their entries. These identities hold at all positions
without testing the other entries. Indeed nonzero corrections
preserve side and price. Thus an identity at a nonzero
price sum is zero independently of $z$. At price sum zero
and negative total rate $w$ the initial sum was $-wa>0$
for the duration $a>0$. Proposition~\ref{ck:result} therefore
lists every such entry, including entries where the physical
test reads zero. Reverse orientations give the same vanishing
by skew symmetry. Two physical column axes give zero by the
side condition, so they need no row address.

Take as tentative subspaces on the old hot parts the spans
of $u_i$ for their tips, on the level-one parts the pivot
lines, and discard the dark parts. To apply
Lemma~\ref{dc:upper}, note that the proposed falling
directions span the retained subspaces and have speed $-1$
at their primary positions. Dark axes have speed zero.
Consequently the displayed conditions give mutual
orthogonality between distinct retained parts,
orthogonality to every discarded axis, and annihilation
of all these spaces by the source. A retained hot subspace
is the kernel of the equation with pivot coefficient $1$ and
tip coefficients $z_i$, losing at most one dimension on
any chosen coordinates. Every nonempty choice in a level-one
part contains its pivot, so the same bound holds there.
The lemma puts the new $W$ in the tentative sum. On the old
falling axes projection of this sum is an isomorphism
because each generator has just its primary there.
Projection of $W$ is onto by Lemma~\ref{dc:survive}.
Hence the two spaces coincide.

The old dark parts have zero projection. Thus each remains
dark, since a pivot line has nonzero projection, as does a
hyperplane onto any part containing at least two axes.
An old level-one
part cannot become full even when it has just two axes, since
the source kills its pivot and the pivot has zero contact
with the whole sum, so the criterion in
Theorem~\ref{dc:partition} applies. It is still reached.
Each old hot part stays hot by Corollary~\ref{dc:hot}.
Two such parts cannot join, since the tentative sum already
has two independent equations on their union, whereas in
a single full group the entire space has only one equation.
By the part of Corollary~\ref{dc:hot} concerning a hot
part staying alone, its old pivot is kept. Equivalently the
old pivot coefficient is nonzero and wins the election on this
single part. On each such part the normalized equation of $W$
is unique, and it has coefficient $1$ at this pivot and $z_i$
at each tip. Thus even the values of the listed solution
are forced.
Conversely, at an unchanged stage, the true next coefficients
satisfy the site conditions and both orthogonality identities
by Theorem~\ref{dc:partition}. Their restriction solves the
listed equations, which involve no other unknowns. Extending
a solution by zero was justified by the argument for
acceptance, so the true coefficients must vanish off the
listed sites.

Finally, tight contacts from the source or a falling axis
to a rising axis in another part have zero relative rate.
Their status and value are unchanged during the jump. A
new correction at a falling axis adds a multiple of a rising
axis, which has zero tight contact with the target rising
axis by the same positive-time argument. The target itself
has no correction. All ordered first contacts to rising
axes therefore remain exactly the same. This proves the
assertion on ranks and predecessor codes, including the
priority guarantee at omitted entries.
\end{proof}

\paragraph{Solving and checking the equations.}
Use the two strips of site equations in report order, followed
by the third equations in that order. For each site maintain
a parent and an affine map $z_i=a_i z_{\rm parent}+b_i$,
with identity map at roots. An untouched entry is a singleton
of size one. In a path traversal let $(A_*,B_*)$ be the
current pair of coefficients expressing the starting value
in terms of the value at the current node. Start at $(1,0)$.
A link with coefficients $(a,b)$ changes the pair to
$(A_*a,A_*b+B_*)$. This takes constant work.

In the first pass take each equation $u z_i+v z_j=w$
with $u,v$ both nonzero. Substitute the two paths, giving
\[
    u' z_{r_i}+v' z_{r_j}=w',\qquad
    (u',v',w')=(uA_i,vA_j,w-uB_i-vB_j)
\]
at the roots, where $(A_i,B_i),(A_j,B_j)$ are the path results.
If the roots agree, leave the forest alone. Otherwise link
the smaller tree under the larger, choosing the second root
as child on a tie. For example if $r_j$ becomes a child,
store $(-u'/v',w'/v')$ on that link. If $r_i$ becomes a child,
use $(-v'/u',w'/u')$. The path slopes were nonzero, so both
divisors and the new link slope are nonzero. Every original
solution satisfying the previous links satisfies the new
link by substitution. Induction thus proves this invariant
for the entire forest. A node's component size at least doubles
on each increase in depth. Since there are at most $n$ sites,
$L(n)$ link reads suffice, repeating the identity at the root.

In a second pass substitute the final paths into every
equation. One with two nonzero coefficients has both
endpoints in the same tree, since the first pass joined
them if needed and never cut a link. The remaining equations
already had at most one effective variable. Thus reduction
leaves just $Cz_r=D_0$ for one root (combine coefficients
on equal roots), or a constant test. If $C\ne0$ overwrite
that root value with $D_0/C$, starting all values at zero.
If $C=0$ do nothing yet. Expand the root assignments along
paths and write the results only for the two site addresses
of each equation. The other entries stay zero. Finally check
every original equation by substitution.

For a consistent system all overwrites at a root agree with
the value in any solution, by the link invariant. A root never
assigned can be zero because every remaining condition there
is constant. Hence the resulting values satisfy all reduced
conditions, so expansion satisfies the original equations.
Conversely a successful check exhibits a solution, even
with repeated or vacuous equations and in characteristic
two. For the nonzero list visit the all-axis endpoints
and then the row endpoints, each in report order. Keep
each in-range nonzero site once using a membership flag.
The row label of the source is $m$. It can also be seen in
this traversal, but it can contribute a nonzero value only
if that physical site itself occurs in the equations.

With $D$ entries, the work is $O((D+1)(s+L(n)))$, including
the constant number of $O(s)$ cell reads per equation.
A fresh array with defaults here and below can be implemented
by a list of written addresses and an inverse position
array. In this representation declare position $i$ present only if its inverse is
within the current list and points back to $i$. Overwrite
or append accordingly, and restart with an empty list.
Only the bounded pools of addresses need initial storage.
Since $\sum D=O(KN)$ by Appendix~\ref{full:clock} and
$J=O(UK)$, even running this attempt at every stop and
ignoring it at an opening costs $O(UKs L(U))$. The number
of nonterminal failures is at most $2M_0+7n$ by
Proposition~\ref{dc:count}.

\begin{example}[Identical endpoint, different decisions]\label{dc:threesites}
Return to the two flat pairs of Example~\ref{dc:tiny}. The
input is $c=e_h$, the two nonzero rectangle entries are
$K_{xk}=K_{xy}=1$, and the starting prices of $h,x$ and
the source are zero. Keep the horizon at two. Try the two
initial assignments $(p_k,p_y)=(2,0)$ and $(0,2)$. Their
pair fees agree. One unit later both have
\[
          (p_h,p_x,p_k,p_y)=(1,-1,1,1),\qquad u=-1.
\]
No branch opens, and the matrices agree even before masking.

In the first assignment $x$ saw only $y$ at the start.
Thus $k$ was a level-one pivot and fell. The new tight
contact $x,k$ gives right side $A_{xk}=1$ in the third
equation. The site conditions force $z_k=0$ because $k$
is a pivot, and $z_x=0$ because $p_x\ne p_h$. Hence the
local test fails. The next scan promotes the column part
to level two.

In the second assignment $x$ saw $k$ at the start.
Both parts were already hot. Now $y$ fell and the newly
tight contact is $x,y$. The third equation becomes
\[
                A_{xk}z_y+A_{hy}z_x=A_{xy},
                \qquad z_y=1 .
\]
This is allowed since $y,k$ are on the same side and now
have equal prices. Set every other coefficient to zero.
The source has zero contact with both $y$ and $k$, so
its equation at $y$ holds as well. The test accepts.
The shear replacing $e_y$ by $e_y-e_k$ clears the new
contact while leaving the contact from $x$ to $k$
unchanged. Thus in both runs the next jump uses the same
directions. Only the second run can reuse its old
falling order and first contacts.
\end{example}
\subsection{Passing whole intervals of ranks}\label{dc:skip}

Fix a nonterminal stop at which the test of
Lemma~\ref{dc:quick} fails. Use the cuts of
Section~\ref{dc:prefix}. The following procedure has the
same closing and normalization properties as
Section~\ref{dc:lists}. Its choices among legal orders need
not give the same chronological list. We use the actual
list of the new procedure in all estimates.
As part of the predecessor information keep, for each moving
old part, a rising coordinate of highest $\lambda$ among
its saved nonzero codes. This exists by the parent condition,
and by the coverage requirement in Section~\ref{dc:order}
it is a highest-priority hit. We in fact retain just this
one code, treating the others as zero. To see that this
compression suffices, let $j$ have a hit before the cutoff.
Its former covering coordinate had a nonzero code and
priority at least $\lambda(j)$. The one retained has
priority at least that high again, and its own code is
exact. These are precisely the two record requirements of
Section~\ref{dc:order}. In particular the argument for an
unskipped $j$ with a zero code in
Lemma~\ref{dc:transferparent} still applies. For an opening,
if $j$ belongs to the major child, so does the retained
coordinate by the suffix property.

At a closed cut, an axis is waiting if it is an admitted
old rising axis in an input part still dormant. Determine
which of the two sides have waiters. Call an old falling
rank obstructed if its axis $i$ satisfies one of the
following conditions at this cut.
\begin{enumerate}
\item Its old part opens.
\item Its current reservation list at $i+1$ is nonempty.
\item There is a waiter on the opposite side.
\end{enumerate}
Use the increasing order of the remaining old falling ranks.
At each iteration find the first obstruction by this test,
using the end marker if there is none. Pass the entire
interval strictly before it, treating gaps in the ranking
as empty transitions. This will use order queries and scalar
changes of boundary, without visiting all its ranks.
At a genuine obstruction explicitly process this one rank
and start another iteration at the resulting closed cut.
At the end perform the unrestricted last bucket just once.

\begin{lemma}[Passing one rank]\label{dc:plain}
At an unobstructed rank of $i$ the following is a valid
closing sequence.
If its old part $X$ is dormant, activate it with the
indexed rising coordinate. Translate that coordinate's
predecessor code through the first representatives. Issue
$e_i$ without any group change, giving $i$ its own issue
as first representative. There is no change to any other
card or to the reservation or waiting lists.
\end{lemma}
\begin{proof}
The only new admissions are $i$ and, if this is the first
rank of $X$, all its rising positions. No earlier admission
in $X$ means it is dormant. Conversely, an earlier falling
rank there would have forced a nonzero projection from
an issue in the part by Theorem~\ref{dc:projection}. Thus
a dormant surviving part is at its first rank. In this case
the translation of Section~\ref{dc:admit} is exact, since
$X$ has not opened. There is no notice at $i$ by its
zero degree and Lemma~\ref{dc:cover}. Among the other
positions the stored one has highest priority, with the
same order under $\lambda'$ as under $\lambda$.
The resulting card is wide with passive equal to the pivot
if $X$ was hot, and narrow with a passive tip if $X$ was
level one. In either case only $i$ becomes pending.

If $X$ was live already, the old part must have had another
falling rank, so it was hot. A live card there cannot be
narrow, as a narrow card would be confined to this input part
with a passive different from its pivot, but all such tips
are protected. Its card permits $i$ since $i$ is protected
and hence cannot be passive. Again only $i$ is pending.

No earlier notice hits $e_i$. Thus no parent step, correction
or conflict occurs. The new issue cannot send to an admitted
dormant old nonrising axis $j$. Indeed the probe at $j$
against the new $e_i$ would then be nonzero, so
Lemma~\ref{dc:cover} and symmetry require a reservation
at $i+1$. Nor can it send to a dormant old rising
axis, since its contacts are on the opposite side and
there are no waiters there.
All new rising admissions lie in the part now live.
Consequently this cut is closed and the waiting sets
are unchanged. The projection at $i$ of $e_i$ is $1$,
since $X$ survives, and all earlier projections there were
zero. Thus its first representative is this very issue.
\end{proof}

Reservations are unchanged in this operation, since $i$ was
falling. The same holds for the two waiting sets. Hence the
obstruction found at the start of the interval is still the
first one at its end. In particular the program may record
this whole passage by just moving an order boundary.

\begin{lemma}[Number of ranks visited explicitly]\label{dc:busy}
Over all these scans the number of genuine obstructions
processed is $O(KU)$.
\end{lemma}
\begin{proof}
An opening marks only the old pivot among old falling axes.
There are at most $M_0$ openings in the experiment. The
number of occupied reservation names at the end of one scan
is at most $2D+2F_1$, since these persistent lists are built
only by reported pairs and registrations at new primaries.
Every nonempty list at an obstruction is still nonempty
at the end. By Section~\ref{dc:charge} and the clock bound,
these two types of obstruction cost $O(KU)$ in total.

Consider a rank selected only because there is a waiter $j$
opposite $i$. At the precise start of that rank $i$ still
has no reservation. Up through the first issue the only
actions are activation of $X$ followed by issue at $i$, or
the issue alone. Indeed there are no new admissions outside the
surviving $X$, and the previous cut was closed. If $X$ was
dormant the saved hit translates exactly. After any needed
activation only $i$ is pending, for the reasons of
Lemma~\ref{dc:plain}. It requires no registration because it
was falling. Even if the explicit queue processes some
unsuccessful tests, no notice is added before this issue and
its zero degree forces the issue to be $e_i$ without a merger.
The old waiter $j$ lies outside $X$, which either had no
earlier admission or was already live. Its part is therefore
still dormant just after issue, at the time the opposite-side
list is filtered. This gives a test $(i,j)$ counted by $T$ of
Lemma~\ref{dc:execute}, whether or not that test succeeds.
Further actions caused by the new notice cannot undo the
charge. Distinct such ranks within the scan have distinct
primaries. Thus Lemma~\ref{dc:detour} pays for this kind of
obstruction in $O((m+1)(n+1))$ tests over all scans.
In the telescoping argument a stop with an accepted local
test contributes zero tests and leaves $\Psi$ unchanged,
since both the ordering of falling axes and the cold parts
are preserved by Lemma~\ref{dc:quick}.
\end{proof}

This argument uses a degree in the reservation table of the
current scan, which may grow during that scan. Accordingly
the tree marking obstructions must be updated on registration.
A mark set prepared just once from the clock report would
not suffice.

\paragraph{What to store for a passage.}
Keep the old order of falling axes and, separately, the mixed
order consisting of all primaries already issued followed
by the old falling axes at ranks not yet processed. At entry
these are two handles to the same order. In a passed interval
the mixed order does not change at all. Increase its prefix
length by the number of old falling positions in this interval.
Use position $a$ of the prefix, counted from zero, as issue
time $a+2$. Thus both directions of the time map are obtained
by rank and selection in the mixed order. At an explicit
rank first remove that old leaf from the suffix and append
each issued primary at the prefix boundary. At no time is
a name duplicated because an old falling axis can only be issued
once its own rank has been released. In the last unrestricted
bucket the old suffix is empty.

The default second term of an issued primary is zero. Store
the exceptions separately. To translate an old predecessor
code keep an initially zero exception table on old falling
names. Leave source and absence unchanged. At an explicitly
processed rank of $i$ store in slot $i$ the positive time of
its first representative, found by the suffix test of
Section~\ref{dc:prefix}. If that slot is still zero when a
translation is needed, read the time of $i$ itself from
the mixed prefix. Indeed the requested old rank is already
past, so zero here means a passed rank. These are point
queries and the prefix grows only at its end. A stored time
thus keeps referring to the same issue.

A temporary group with an explicit header uses the union
directory of Section~\ref{dc:lists}. Store the passive
coordinate, the width bit and the first notice time (one for
the source). Time zero in the stored table requests a
default. An explicit activation, a promotion or a join
always writes the resulting live header, decoding the
winning card first if necessary. Consequently a group
using a default must consist of a single input part.

For a default at input pivot $h$, look up at $h$ the name
of the first old falling axis of the old group with pivot
$h$, using an absence flag. If the name is absent or that
axis is not in the mixed prefix, return dormant. Otherwise
read the old group's indexed rising coordinate, translate its
predecessor as above, and give the card the wide flag exactly
when this coordinate is $h$. To verify the rule, if a name
exists it belongs to this very input part. In a surviving
group this is immediate. On an opening the only possible
name is the old pivot $h$ itself. In particular its presence
in the prefix implies this input part is live, since a
primary issues only in a live part. Conversely a live card
without an explicit header must have been activated by a
pass, necessarily at the first rank of a surviving group,
and this first falling axis has then been issued. The
stored index and the code of that earlier contact determine
its card by Lemma~\ref{dc:plain}. All later passes leave it
alone. Thus a lookup never requires traversal of the passed
interval or evaluation of a chain of past cards.
\subsection{Implementing the evolving order}\label{dc:tree}

Here are scalar operations for all the ordered lists used in
a long movement. Set aside room for $k_0=44KU$ transitions.
Indeed $J\le k_0$ by Proposition~\ref{dc:count}. One may
replace $U$ here by $\max(N,\lceil M_0/10\rceil)$ when the
allowance is not supplied. We explain the initial count in
Section~\ref{dc:setup}. Put
\[
 H=2\bigl(L((n+k_0+1)^2)+11\bigr),\qquad
 C_0=1,\qquad C_{h+1}=\lfloor(3C_h+1)/2\rfloor .
\]
Here $L(y)=\lfloor\log_2(y+2)\rfloor$. It can be computed by
doubling or halving in $O(L(y))$ steps. Since $n\le U$ and
$k_0\le44U^2$, $H=O(L(U))$. In particular $2^H$ and
the products used below are polynomial in $U+1$. They are
ordinary indices and counts.

\begin{lemma}[An ordered file]\label{dc:file}
A file of at most $C_H$ allocated handles supports the
following scalar operations. A handle can be inserted before
an allocated handle at an amortized cost $O((H+1)^2)$.
Three independent Boolean indicators can be changed at
any handle, and one can count the members of any indicator
before a handle or select a member by its ordinal, in
$O(H+1)$ work. A handle with no indicators still defines an
insertion position. Comparisons of the order of any two
allocated handles take constant work.
\end{lemma}
\begin{proof}
Use slots $0,\dots,2^H-1$ in this order. Give each allocation
a fresh number. Maintain both inverse tables on occupied
slots and their handles. Over the slots form four binary
count trees, for occupancy and for each of the three
indicators, using a zero default in each tree. No traversal
of all $2^H$ slots is made. For instance use the initialized
prefix and inverse position test at the end of
Section~\ref{dc:local}, at addresses consisting of a
height and a block index. At height $h$ and index $u$ a
node counts the $2^h$ slots starting at $u2^h$. The parent
index is $\lfloor u/2\rfloor$, and the children at a lower
height have indices $2u,2u+1$. Thus a point update can
change the indicated leaf and recompute each ancestor
as a sum of two counts in $O(H+1)$ work. Summing left
siblings at right turns counts the prefix of a leaf. At a specified ordinal
starting from zero, descend to the left if the ordinal is
less than that child's count, otherwise subtract its count
and descend to the right. These formulas prove the claims
about count and selection by induction on the path length.
One may use the sum of two disjoint indicators by reading
both counts at each step. For a cut between two slots the
same formulas use the first slot beyond the cut, and after
the last slot use the root count. Prefix count followed by
selection finds the first indicated item at or after a cut.
The direct address table gives comparisons.

Maintain at most $C_h$ occupied slots in every block of
height $h$. We have $3C_h/2\le C_{h+1}\le 2C_h$,
so $C_h\le 2^h$ and $C_{h+2}\ge2C_h$. With
$z=(n+k_0+1)^2$, we have $2^{L(z)}>(z+2)/2$ and
$4z\ge 1+n+4nk_0+3n+1$. Thus
\[
          C_H\ge 2^{H/2}\ge 1+n+4nk_0+3n+1 .
\]
A first sentinel at the right end of the \emph{order} can
be placed in an empty slot. For an insertion before a given
occupied slot follow its path to find the highest saturated
block (occupancy equal to capacity). The leaf is saturated
and the root has space before an allowed insertion. Rebuild
the parent block, say of height $h$ and left endpoint $a$.
With $b\le C_h$ items including the insertion, write them in
order at slots
\[
              a+\lfloor j2^h/b\rfloor,\qquad 0\le j<b.
\]
The slots are strictly increasing because $b\le 2^h$.
Use the count tree on the old version to select every
old handle in the block and determine the local ordinal
of the given slot. Increase the ordinal by one there and
thereafter to insert at that cut. Save this relocation
list with the old flags. Clear each affected old position
and then fill each new position for the four trees and
both maps. Reading the old positions before writing any
new ones covers overlaps of the two sets. All these
operations take $O((H+1)(b+1))$ work, including construction
of powers of two by doubling and of the capacities in the
same upward pass.

For a proper descendant block of height $r<h$ containing
$c>0$ new positions, the difference of their extreme
ordinals is at least $c-1$. The positions could not both
be in that block if this difference times $2^{h-r}$ were
at least $b$, by the floor formula. Thus
\[
      (c-1)2^{h-r}<b\le C_h\le 2^{h-r-1}C_{r+1}.
\]
Since $C_{r+1}\le2C_r$, we get $c-1<C_r$, hence $c\le C_r$.
Also $4(c-1)<2C_{r+1}\le3C_r+1$. In particular
$4c\le3C_r+5$. The rebuilt block fits, and each ancestor
has at most one extra occupant and was unsaturated by
the choice of $h$. Outside these blocks the invariant
is unchanged.

Give each block of height $r<H$ with $c$ occupants the
credit $\max(0,4c-3C_r-5)$ and write $\Phi$ for the sum.
Proper descendants of the rebuilt block have zero new
credit. Its saturated child therefore releases
$E=\max(0,C_{h-1}-5)$. We have $b\le C_h\le2C_{h-1}
\le2E+10$. At the rebuilt block and its ancestors the
increase is at most four per height. Thus in one insertion
\[
              b+1+2\Phi_{\rm new}\le 8H+11+2\Phi_{\rm old}.
\]
Placement of the first sentinel has the same bound
directly, since no block with one occupant has positive
credit. The initial sum is zero. Telescoping and multiplying
by $O(H+1)$ proves the amortized work bound.
Indicator-only changes do not affect the credit.
\end{proof}

\paragraph{Names and cuts.}
Use live row and live column as two indicators. Maintain
an axis-to-handle and a handle-to-axis table as well.
A name is live if the forward pointer names an allocated
handle with the correct inverse and a live indicator.
Deleting a live name clears the indicators and leaves its
handle allocated. Reinsertion uses a fresh handle. The
sentinel has no live indicator. In particular the mixed
order in Section~\ref{dc:skip} needs only a prefix length
and the next live axis or sentinel as insertion anchor.
A combined selection costs $O(H+1)$. When two versions of
a scalar table are needed through a transition, the old
one can be read by saving the old entry on the first write
to a particular address. The writes and lookups involved
in this rule are constant per access. The old names,
order, and counts are preserved for queries at their own
version throughout a scan.

On this old order keep the additional indicator for falling
positions with an opening or a positive reservation degree.
Mark each opening by its old pivot, and mark the old falling
endpoints when inserting an initial or permanent reservation.
Newly added marks require only one path each. The old file
does not move during this scan. Read the first such marked
position in the remaining suffix. If there are waiters on
a side, also read the first old falling position on the
other side in the suffix. Among these at most three answers
take the earliest. This realizes exactly the obstruction of
Section~\ref{dc:skip}. The number of old falling positions
passed is a difference of prefix counts. Clearing the marks
at the end costs at most the cost of placing them. Scalar
tests of the rank or the name of the first falling position
in a group use the handle stored at that group, whose
update will be explained below. Ranks of nonfalling axes, when used in
the proofs, need not occupy any space in the file.

\paragraph{Edits at normalization.}
At the end of the last bucket the mixed order contains
exactly the primaries in chronological order. We explain
the order edits given point queries for final falling
membership. In Section~\ref{dc:select} we supply those
queries. It suffices to examine each primary with a nonzero
second term. Such a primary has positive reservation degree.
In fact its coefficient came from a hit on $e_i$ by an
earlier notice, which is covered by Lemma~\ref{dc:cover}
at issue. These positions can therefore be found in a list
of length $O(D+F_1)$ by enumerating both endpoints of the
reported and added pairs. This includes the case of a
secondary coordinate with no hit on its own reservations.

An issued primary absent from the new falling set must
have a nonzero second term, since otherwise $e_i\in W$ would
have zero projection onto all new falling coordinates.
A new falling position not issued as a primary must occur
as a nonzero secondary term, since the issues span $W$.
For each enumerated primary $i$ with nonzero second term
retire $i$ if nonfalling. If its second position $j$ is
falling, retire any ordinary slot of $j$ and flag $j$
for insertion. At $j$ keep the earliest handle of a use
of $j$, comparing the current issue, its ordinary slot if
present, and any previous winning handle. These operations
construct exactly the edit sets and cut handles $b_j$ of
Section~\ref{dc:order}. Compute them before making any of
the edits. Remove duplicate queue entries by setting bits
in a counted tree on the axis numbers and reading them by
ordinal, separately for retirements and insertions. All
deletions precede insertions. Make insertions in increasing
axis order before their respective recorded handles, even
if those handles have been retired. The saved handle number
survives relocations of the slot. For example one can set the forward
pointer at a spare name $n$ to that handle number before
each insertion and read the slot currently assigned to
this handle. This works even if the original axis has been
reinserted with a new handle. The order of allocated handles
is preserved, so different cuts remain ordered. At the
same cut each insertion goes after earlier insertions at that cut. This gives exactly
the new relative order, with the prescribed tie breaking.

There are at most $n$ insertions in the mixed order
per scan and at most $n$ in its normalization. The
initial file has at most $n+1$ handles counting the
sentinel. The stated capacity thus suffices without
knowing any future edits. A pass of many ranks makes
no mixed-order insertions. More precisely, if a scan
executes $r$ old ranks explicitly and issues $f$ primaries
that were not old falling, its mixed-order insertions
number at most $r+f$. Indeed every passed rank has already
issued its unique old falling primary and cannot issue
that primary again. All of the changes described here,
including repeated entries of the edit queues and the
tests of marking bits, cost in total
$O(KU (H+1)^2)$ outside the point queries and notification
scans. This follows from Lemma~\ref{dc:busy}, the opening
count, the estimates on $D,F_1$, and the number of scans.
The charge uses a single potential across the successive
orders since the old snapshot used for queries is never subject
to insertions.
\subsection{Work at a selected rank}\label{dc:target}

The marker search does not itself supply a short program
for an opening. Even at one selected rank the number of
axes released together can be large. Here are the changes
to the stacks of Section~\ref{dc:lists}. Use an immutable
view of the old stages and a view of the input parts
after opening. The necessary directory operations, including
the enumeration of light axes, are implemented below.

\paragraph{Admission by queries.}
No array is written to say which axes are admitted. To test
an old falling axis use its rank in the old file. For a
rising axis test the first falling rank of its old part.
An old stationary axis is admitted only in the last bucket.
These tests use the boundary after inclusion of the present
rank. Test protection, side and priority by the local fields.
At a selected rank the old file stays fixed for comparisons.
Withdraw its leaf from the mixed suffix as in
Section~\ref{dc:tree} before starting the queue. Here are
the three starts, specifying also any action before withdrawal.
\begin{enumerate}
\item \emph{Surviving rank of $i$.}
Before withdrawal, if necessary activate the old part
$X$ with its saved rising coordinate, translating its
predecessor to the current time. This lookup uses only
earlier ranks. Put $i$ alone on the candidate stack after
withdrawal, with the proposal stack empty. No rising axis of $X$ needs to
be added to the waiting lists.
\item \emph{Opening rank of $i$.}
Here $i$ is the sole falling axis of the old part $X$.
Start a list with all its light axes. Append $i$, the input
pivot of the child containing the highest-$\lambda$ member
of $X$, and the indexed rising coordinate of $X$, in this
order and suppressing duplicates. Use both admission passes
of Section~\ref{dc:admit} on this list only, with an empty
candidate stack. Enroll the nonempty waiting lists of the
input children, by their pivots as described below.
\item \emph{Last unrestricted bucket.}
Generate a list containing all the axis names with nonempty
reservations. To do this take both endpoints of every
reported pair, the neighbors of the source, and the neighbors
of all those neighbors. Convert each reservation name $u$
to $\max(0,u-1)$ and suppress repeats by a presence flag,
so name zero can cause an extra test of axis zero. With
$n=0$ there can be no report or registration. Every registration
adds the registering name to the source list, so both
endpoints of every inserted reservation are visited. The
source neighbors are distinct. Thus their degrees sum to
at most the total persistent degree, and generation costs
$O(1+D+F_1)$. Use the direct
pass with no temporary registrations, starting with the
candidate stack empty and leaving the waiting lists as
they are.
\end{enumerate}

\begin{lemma}[Short starts]\label{dc:start}
From these three starts the ordinary candidate and proposal
rules close the given cut. On every ultimately narrow
part the passive coordinate has the highest priority among
its rising tips hit before its pivot is issued and the
entry time is the first time at that coordinate.
\end{lemma}
\begin{proof}
For a surviving part the argument on first rank and
permission in Lemma~\ref{dc:plain} uses no reservation
hypothesis. Translation is valid for every rising coordinate
because the part survives. The indexed one has the highest
priority among all hits on those coordinates. If this is
a level-one part and the old pivot too is hit, we still
take the rising coordinate. This is a legal activation
in Section~\ref{dc:events}. Only $i$ becomes pending and
the ensuing parent and correction tests are performed in
full. If its final card is narrow, no notice can ever have
hit its pivot. Indeed, at the unrestricted closure
Lemma~\ref{dc:delay} identifies the part as a true member
of $D$, for which Theorem~\ref{dc:partition} gives
$c_i=0$ and $A(e_i,W)=0$. Every issue is already in $W$
when it is made. Thus the possible departure
from the priority rule on the pivot has no effect on the
hypothesis about rising tips. In an old hot part the
protected tips cannot be selected. These facts show also
that after the initial action the new rising admissions
are all in a live part.

At an opening all the children were dormant, with no
previously admitted coordinate in $X$. The list includes
every input pivot. In fact all light children are included
in full, and a major child if present contains the last
member in fixed order. All sites for the direct pass
are listed, since every site other than $i$ is old rising.
The only possibly unlisted positions in the second pass
are old rising axes in the major child. For such a $j$
with a true hit, a higher direct proposal may already
cover it. Otherwise its transformed test would agree with
the raw test, by the pivot argument of
Lemma~\ref{dc:transferparent}. It has an old hit, whether
or not the code at $j$ itself was kept. The highest indexed
coordinate is therefore in that same child by the suffix
condition and is on the short list. If blocked by a higher
direct proposal, the latter covers $j$ too. Otherwise
its translated code covers $j$. This uses every necessary
direct test, including the pivot test when $a_j\ne0$.
Hence the short list suffices and no candidate is pending.

At the last bucket all new admissions are old stationary
axes of parts with no earlier admissions. Every hit there
has positive reservation degree by Lemma~\ref{dc:cover}.
Other admitted axes of dormant parts still have no hits
at the start. Even a redundant direct test can only
offer a real hit, so the short list supplies exactly the
required maxima. There are no new candidates yet and no
new rising axes to enroll.

In all cases the proposal and candidate invariants used
in Lemma~\ref{dc:execute} now hold, with the one explicit
priority exception already justified. In particular if a
part is finally narrow, all its admissions are simultaneous, as
it cannot be in a surviving old hot part, and children of
an opening are released together. Its activation is made
without pending candidates and forces its pivot as next
issue. This and the ordinary proposal comparison establish
the priority and time assertion on all such parts.
\end{proof}

\paragraph{Loading a member bucket only on demand.}
At a selected surviving rank, \emph{after} the possible
activation, treat every then-wide input part as already
loaded. At an opening or the last bucket use the same
convention for the wide parts at entry. Keep one additional
bit per input part for actual loads during this rank.
At the next rank reset only the bits that were set.
On each candidate test read the frozen wide status by the
implicit directory at the rank start, unless the extra
bit suffices. This is a point query on the preserved
version of the tables and the old mixed prefix length.
The versions needed here are only the scan start,
the rank start and the current one. Recording the old
value at the first write for each needed version takes
constant work per actual access. As in Section~\ref{dc:lists},
when a currently
wide part not already loaded is mentioned on a candidate
pop, append its full member list and set its bit. The
candidate invariant remains valid because all previously
wide parts had no pending candidate at the last closed
cut, and a surviving rank introduced only the one explicit
candidate. Subsequent mergers add the old passives explicitly.

No old hot part incurs a full load. If first activated at
a surviving rank it was wide by the time of the snapshot.
It cannot be first activated during a different rank,
since it has no admissions before its own first rank and
thereafter has already been activated. Every actually loaded
input part is therefore from an old cold group and becomes
part of a hot group. It is loaded at most once in that scan,
as the wide state is permanent and each later rank starts
from a fresh snapshot. The sum of the numbers of members
loaded over the entire experiment is at most $n$.

\paragraph{Waiting by input pivot.}
Maintain two disjoint lists for each input part, one on
each side, of its \emph{old rising} axes. Order on each
list is fixed by the directory. In the working side lists
put only the input pivot as representative of a nonempty
list. At an opening, use the short admission list to find
all such representatives. Indeed every child pivot is
listed, and only a pivot indexes a nonempty list. Add
each once per side in encounter order. There is no need
for a full expansion when these representatives are added.
No other rank has a new waiting part.

To process an issue, test current dormancy on the
representatives of the opposite side and discard the stale
ones. Expand only the survivors into their lists for the
notifications. Expansion commutes with this filtering,
since the whole input part has the same dormancy status.
Different representatives on a side stand for disjoint
lists and are enrolled at most once, at their own opening.
The scan therefore visits every admitted old rising target
in a still dormant part on that side, once and in the
specified order. The operation can be executed with two
runs of one queue step. Evaluate it first using
representatives for the side lists and retain only the
filtered representative lists. In particular discard any
proposals made to a representative in this preview. Its
candidate decision and all group effects through the issue
precede notification and are independent of the target list.
Run the same step from the old snapshot with just the
expansion of the filtered opposite list as waiting targets.
Keep its queues, records and order file, with the side
lists replaced by the representative lists saved in the
preview. The second filter on the expanded targets leaves
them all present. This gives the same effects as expanding
before filtering. In a nonissuing step no expansion is
required. Thus the work
of this preview and replay differs by at most a constant
factor from the sum of the list and step charges. Changes
to the order file in a discarded preview are also affordable because
the same edit on the same initial file is present in the
retained run.

For the obstruction test one only needs existence of a
waiter on each side. Keep a cursor on each representative
list past its known stale prefix. Advance it until a dormant
part is found or the end is reached. The same skipped
representatives cannot become dormant again. When a list
is filtered its old skipped prefix is removed, so the
cursor may restart at the new beginning. Appending does
not require a restart. If several filterings occurred
before the next test one can use the old list length,
the number appended and the new length to subtract the
number removed from the old cursor with truncation at
zero. In fact a filtering removes every formerly skipped
element. This proves correctness of the cursor and gives
linear total work in the number of tests and enrolled
representatives, apart from individual directory lookups.

\begin{proposition}[Selective scan work]\label{dc:selective}
Over the long experiment all selected ranks, intervening
passages and last unrestricted buckets can be executed
using $O(KU L(U))$ list items, local directory and file
queries, and numerical probes, in addition to the order
edits of Section~\ref{dc:tree}. This includes the generation
of all issued directions, their time maps and the implicit
final cards. Each of these local primitives can be expanded
into $O((H+1)^2)$ scalar operations and a constant number
of numerical probes, given the part and price directories
described below. Initialization and the conversion of
final cards into the next directories are accounted for
separately.
\end{proposition}
\begin{proof}
The number of short starts is $O(KU)$ by
Lemma~\ref{dc:busy} and the number of scans. In an opening
start the list size is bounded by three plus the number
of light axes released. The total size, even weighted by
$d(i)$ at the light sites, is $O(KU L(U))$ by
Section~\ref{dc:charge}. Each opening probe on a list
of neighbors uses its true degree plus at most $d(i)$
additional entries if $i$ is light and needs a temporary
registration. Within one scan each axis belongs to at most
one opening. A
second visit in the unrestricted bucket is allowed. The
last bucket visits distinct axes and uses no temporary
registration. The total persistent degrees in the scan
are at most $2D+2F_1$. They also bound the raw tests,
corrected tests and outgoing reservation lists, up to
a constant factor. Positions passed without explicit
inspection add no cost to these sums.

Besides issues at passed ranks there are $O(KU)$ issues
by the mixed-order count. The first-representative searches
at explicit ranks inspect disjoint lists of these issues.
Every explicit activation can likewise be charged to an
explicit issue before the next activation. At a surviving
rank $i$ itself is pending. At an opening the whole child
is admitted, and a previously stationary part is admitted
as a whole at the last bucket. If such a part is activated
at this or any later rank, its input pivot is pending for a
narrow card. For a wide activation its pivot is passive
so every tip is pending, and it has at least one tip. There
is no other pending candidate at activation. Once a candidate
is selected the parent steps preserve permission and
terminate in an issue before another activation.
Thus the charge is injective.

Each parent step joins two distinct live groups, and both
then belong to one final hot group. To count these and
the nontrivial conflict joins at one scan, contract each
old hot group to one vertex, retaining one vertex for
every input part that becomes hot from cold. If the old
and new hot group counts are $a,a'$ and $X$ is the set
of newly hot axes, there are at most $a+|X|-a'$ binary
joins of distinct groups. Indeed every join is inside this
vertex collection and each resulting hot group must still
have one vertex. Thus the number of genuine joins sums to
$O(n)$. Repetitions in a join list and single promotions
are already paid for by issue and neighbor counts.

The total number of representative enrollments is at most
twice the sum of the short opening list lengths. Filtering
a stale representative charges its enrollment. Filtering
a retained one costs no more than testing its nonempty
list of targets. Each such target contributes a pair in
$T$. Hence Lemma~\ref{dc:detour} pays for all tests.
As in Lemma~\ref{dc:execute}, each stack entry is paid for
by a start, activation, member load, parent step, issue
or list item. This includes stale pops and all
initializations of records on first use. The representative
lists can be traversed in their stored order. In particular
one need only perform one marker search per explicit rank
and one final search per scan. Every explicit rank advances
the old boundary, even if it produces no issue. All other
loops have explicit lengths or the same strict progress
and finite list bounds as the dense implementation.
This counts even a search that passes the whole suffix and
returns only the end marker.

A temporary group query uses a path of at most $L(n)$
joins and at most a constant number of queries for an
implicit header, an old rank or a mixed time. The two
indices and coefficient of any notice are then available.
All such time and rank queries, including the search for
an obstruction, use a bounded number of paths of length
$O(H+1)$. Even if a path lookup is used at each join
level, the stated square bound applies. The matrix entries
at a probe follow from the at most two terms at each end
and the owner and price tests. This proves the claim.
\end{proof}
\roomforproof{8}
\subsection{Recovering pivots and changes without a full pass}\label{dc:select}

The final cards of Proposition~\ref{dc:selective} are
indexed by the temporary union directory. A wide card may
cover almost all the axes. Finding a maximum in its
support by visiting its members is therefore unsuitable.
Instead the following graph is built on a sparse list.

\paragraph{Components of nonzero corrections.}
From the final reservations enumerate a duplicate-free list
$D_0$ covering the axes of positive degree, using the
procedure for the last bucket in Section~\ref{dc:target}
again with the final lists, retaining only names in
$[0,n)$ after conversion to axis numbers. At each listed
primary $i$ with $v_i=e_i-\beta_i e_{q_i}$ and $\beta_i\ne0$
link $i$ to $q_i$. We have $i\ne q_i$, since the current
passive is never permitted. By the argument in
Section~\ref{dc:tree} this includes every such link,
including ones for which $q_i$ has degree zero in the
reservation table. Form a second union forest by size,
this time on individual axes. Put both endpoints of each
link on a list, allowing repetitions. The components are
exact by induction on the list of links. Each step joins
exactly the two classes connected by that link, leaving
all other classes unchanged. An axis absent from the endpoint list
is a singleton.

\begin{lemma}[The component of the passive axis]\label{dc:support}
In a final wide group $G$ let $q$ be the passive coordinate
of its card. The support of its entry on $G$ is precisely
the connected component of $q$ in the link graph. A
component with an edge is contained in a wide group. In
such a component every vertex is falling in the next jump
unless the component has an unissued primary position,
in which case all but the elected pivot are falling.
\end{lemma}
\begin{proof}
A nonzero correction makes the group wide and both positions
remain in the same group. Denote by $f$ the entry of the
final wide group, restricted to it. On each edge we have
$f_i=\beta_i f_{q_i}$ by annihilation of the issue, so
nonvanishing is constant along connected components.
In particular $f$ is nonzero on the component of $q$.
All issues of this group have support inside individual
components, including singleton components with just a
unit primary. If a second component also had a nonzero
restriction of $f$, the two restrictions extended by zero
would give independent annihilators on $G$. This contradicts
the codimension-one span proved in Lemma~\ref{dc:delay}.
The only position in $G$ that is not a primary is $q$,
because the last cut is unrestricted and closed, and every
issued primary remains permitted. Hence a component with an
edge and an unissued position is exactly the component of
the passive. In this component the elected pivot rises and
all other axes fall. A component with an edge and no such
position misses the support, hence the elected pivot, so
all its axes fall.
\end{proof}

Use the endpoint list to tally, at the union root, the
maximum physical index plus one over each of four classes, namely
input pivots whose parts contain a row, all input pivots,
all positions, and positions that did not issue. A zero
maximum denotes absence. The input part's row test will
be a list length test. Since all vertices of a nonsingleton
component are endpoints, the first three maxima at the
component of a wide card's passive coordinate implement
the election of Section~\ref{dc:scan}, taking the first
nonzero maximum. For an isolated passive the pivot is
that axis. For nonwide cards use the input pivot.
The card's live bit and width give the level. Thus a
group query and a component query at its passive, followed
by a constant number of scalar reads, give the final
level, elected pivot and falling bit at any axis.

For the edit decisions that consume only the bit at an
edge endpoint, even the group query can be omitted. At its
component a zero fourth maximum means the bit is true on
the entire component. Otherwise it is true exactly off the
winner of the first three maxima. This shortcut is only
used on endpoints. At an isolated issued primary the bit
is true since $v_i=e_i\in W$ and projection onto new
falling indices is injective on $W$. An isolated nonprimary
cannot be falling, since the issued span projects to zero
there. In particular the edit sets of Section~\ref{dc:tree}
are computed entirely from $D_0$, the two forests, the
mixed order and the input labels, before obtaining the
next order.

To obtain the next shear at any coordinate of a wide
card use its notice and divide the entry at this coordinate
by the entry at the elected pivot, taking zero at the
pivot itself. Only two notice entries and hence a constant
number of scalar probes of the input table are needed,
with the chronological file kept for this purpose. At
other cards the coefficient is zero. The division is safe
by Lemma~\ref{dc:support}. In particular no propagation
of multiplicative ratios along a possibly long unbalanced
sequence of corrections is needed.

\paragraph{A common list for three outputs.}
Let $D_1$ be the duplicate-free union of $D_0$, the
positions flagged for insertion in normalization, and
the old pivots of all opening parts. We use this one list
for three different sparse outputs.
\begin{enumerate}
\item Take the two set differences of old and new falling
flags by testing both bits on $D_1$.
\item At each listed position compute the new shear, writing
its value and retaining the nonzero indices.
\item For each listed \emph{input pivot} $i$, if its new
elected pivot is different, store that destination at $i$
and append $i$ to a list of rerouted input parts.
\end{enumerate}
The last operation concerns the grouping \emph{after}
all openings. Its input part can be a large major child.

\begin{lemma}[Coverage of changes]\label{dc:front}
All three lists are exact. In particular, an input part
whose pivot is absent from the last list keeps that pivot
as its new owner. This does not assert that the part stays
alone.
\end{lemma}
\begin{proof}
A new falling position which was not old falling is either
an issued primary and hence registered, or an insertion.
Both possibilities place it in $D_1$. For an old falling
$i\notin D_1$ no notice, including the source, has a nonzero
entry at $i$, since Lemma~\ref{dc:cover} would imply positive
degree. Its old part does not open. In the new scan the
coordinate projection at $i$ is nonzero by
Lemma~\ref{dc:survive}, so if it is not in a full group
it must still be a falling pivot. In a full group the
entry of the card vanishes there, hence it cannot be the
new pivot and must be falling. This proves the first output.

A nonzero new shear at $i$ requires a new falling position
with a nonzero card entry. Outside $D_1$ it would be old
falling by the first output, whereas no notice hits such
a position. Finally a rerouted input pivot $i$ belongs
to a new full group and is falling. Outside $D_1$ it too
would have been old falling. Absence of a notice there
would give $c_i=0$ and $(A W)_i=0$, by the spanning
property. This contradicts the full-part criterion of
Theorem~\ref{dc:partition}.
\end{proof}

Build the union $D_1$ in the stated order, appending each
new item only on its first visit. For the entries, tests
and ratios in the three procedures use the local card and
marked order queries of Proposition~\ref{dc:selective}.
For a shear at an unlisted position use zero, by the
preceding lemma. To read the new owner of any axis, look
up its input pivot and return that pivot unless it bears
the rerouting flag. These point queries require no traversal
of its group. Since
\[
                 |D_1|=O(1+D+F_1+F_2+
                          \#\{\text{openings at this stop}\}),
\]
the cumulative length is $O(KU)$. Reading the link
records and computing the four maxima have the same bound
on the number of individual queries and union operations.
The total work for these three outputs including numerical
reads is $O(KU(s+(H+1)^2))$, subject to the directory
costs below. The ordered files can now be compared and
their active changes reported, even if many axes moved
through the mixed order without any change of falling
status.
\subsection{Looking up a large child and changing group lists}\label{dc:groups}

We supply the directories assumed in Sections~\ref{dc:skip}--\ref{dc:select}.
Three maps on the same physical axes are used at a nonterminal
boundary. Denote by $a(i)$ the pivot during the old jump, by
$b(i)$ the input pivot after its openings, and by $c(i)$ the
pivot during the next jump. Here $c(i)$ is a name, distinct
from the source vector. All maps are idempotent since their values
are members of the respective classes. We will compute
\[
       S_-=\{i:a(i)\ne b(i)\},\qquad
       S_+=\{i:b(i)\ne c(i)\},\qquad
       E=S_-\cup S_+\cup D_1 .
\]
Here $E$ denotes the list of addresses to update.
$S_-$ accounts for returning label changes of the old
jump and $S_+$ for incoming label changes of the next
jump. Thus over all the scans
\[
 \sum |E|\le \sum (|S_-|+|S_+|+|D_1|)=O(KU)
\]
by Lemmas~\ref{ck:edits} and~\ref{dc:front}, using
$I_0\le 16Kn$, $M_0\le10U$ and $N\le U$.
We give the generation and use of these lists, including
the operations needed \emph{before} $D_1$ is available.

\paragraph{Indexed membership.}
For a grouping keep a pivot label at each axis and a
member list for every pivot. Keep a second such file with
keys $(\text{pivot},\text{side})$ for row and column axes
separately. A list is packed in consecutive slots. Use a
membership bit and a reverse position for each key and
member, with a false default. For deletion substitute the
last element in place of the deleted member, correct the
reverse position for that element, clear the deleted bit
and shorten the list. When deleting the last element the
written slot simply falls outside the new prefix. Insertion
appends if absent and sets the bit and reverse position.
These operations preserve the two-way correspondence between
valid positions and members by inspection of the changed
slots. They take constant work using the key and a local
index as addresses, with defaults as in Section~\ref{dc:local}.

To change labels on a duplicate-free list, first remove
every listed axis from its old list in the given order.
Then append the axes to their destination lists in that
order. Overwrite their labels. Each destination is read
from the versions before the change. This costs constant
work per item, even on a list that includes some axes
retaining the same label. It preserves the sets of members
at unaffected keys. The order inside a list may change
under this procedure. We use the actual stored order.

\paragraph{Locating the light children.}
We use the immutable initial permutation of
Section~\ref{ck:order}. In each of its $2m+1$ buckets
every initial node meeting the rows occupies a suffix.
When $X$ opens, $X$ and its children are nodes of that
initial forest, since they are still cold. For an address
in $X$ the child pivot can be read in its last saved cell.
We specify the scheduling and access to these cells below.
If $|X|\le4$, take a member with maximum fixed priority
$\lambda$. Otherwise take one of maximum $\lambda$ among
the rows of $X$ by scanning the $m$ physical row axes
and testing the old label. Such a row exists by the ordered
forest property. Let $Y$ be the selected member's child.
A major child, if present, must be $Y$. For $|X|\le4$
this follows from the suffix property of $\lambda$ in
Section~\ref{dc:order}. For $|X|>4$ a major child has
at least three axes, so contains a row. The same property
applies to the subsequence of rows.

List $X\setminus Y$. For $|X|\le4$ test the members
directly in list order. For $|X|>4$ both $X$ and $Y$ contain rows,
so in each permutation bucket their suffixes differ by
one interval. The two membership tests are the old label
test and its conjunction with the child label test.
For each bucket number $u$ in increasing order, bisect
for the first position with bucket greater than $u$, or
with bucket $u$ and membership true. Use the end as a true
sentinel. Each predicate is monotone and each bisection
halves the unresolved interval up to rounding, using
$O(L(n))$ tests. Let the two answers be $p_X,p_Y$. We
have $p_X\le p_Y$ since $Y\subseteq X$. Emit the entries
at positions $p_X,\ldots,p_Y-1$ of the permutation by
reading in that order, keeping the two limits fixed. For
an empty bucket both limits equal the first position of
a later bucket, or the end if there is no later entry.
The emitted intervals are disjoint and list exactly
$X\setminus Y$, and the work is
\[
            O\bigl((m+1)L(n)+|X\setminus Y|\bigr)
\]
at unit stack read cost. In particular a bisection never
requires a row test on a newly computed matrix.

If $2|X\setminus Y|<|X|$, return this list of light members
and the pivot of $Y$. Otherwise all members are light,
because the only possible major child was $Y$. Return
the full member list of $X$ in this case, finding the
pivot of the child of its maximum-$\lambda$ member by a
full pass. Thus the element work including the temporary
difference list is linear in one plus the number returned.
In the first case $Y$ is the major child, so the global
maximum also lies there. In both cases the pivot returned
is that of the child containing the global maximum in $X$.
Denote it by $u_X$.

\paragraph{Before the ranked scan.}
Use the distinct opening pivots of Section~\ref{dc:timeline}
in the order supplied by the expiry tree. At each such $h$
of $X$ run the preceding procedure. Give the light elements
a bit and keep their lists at $h$. They and $u_X$ supply the
short start in Section~\ref{dc:target}. Form an inspection
list. If $u_X=h$, take the light members, appending $h$ if
absent. If $u_X\ne h$, take the entire list of $X$. In the
former case every omitted member keeps its label, while
in the latter every nonlight member changes its label.
Indeed all nonlight members belong to the child with pivot
$u_X$. Distinct openings have disjoint lists. Therefore
for the concatenation $V$,
\[
     S_-\subseteq V,\qquad
     |V|\le \#\{\text{light members}\}+|S_-|
                              +\#\{\text{openings}\}.
\]
Read the child labels at the inspected positions from
their old top cells. Refile the all-member lists on $V$
to obtain the lists of $b$, and retain the subsequence
of actual label changes as $S_-$. Only at the old and
new keys of members of $S_-$ update the list references
for member loading in Section~\ref{dc:target}. At each
such key take the new all-member list. At every other key
the old reference still gives a duplicate-free enumeration
of exactly the required members, even if the editable list
has changed order. This operation uses neither the new stage
nor the result of the ranked scan.

\paragraph{Rising lists at a refinement.}
The waiting test needs old rising positions grouped by
$b$, even while the stage is still indexed by $a$.
For any old group of pivot $h$ read its falling bit and
the bit of one alternative member. The latter is the
first slot of the entire member list unless this is $h$,
in which case use the second. There are always at least
two members. The bits $(1,0),(0,1),(0,0)$ correspond
respectively to level one, a hot group, and level zero.
Given one nonempty side list of a refined part, query the
old owner at its first position. The list lies in a
single old group. For level one use this list with $h$
removed if present, for a hot group take just $h$ if
present, and for level zero use the empty list. An
originally empty side list stays empty. These operations
take constant many individual reads, using a temporary
one-item deletion and the old list handle. They give
exactly the two lists needed for each input pivot.
For example a child of a level-one part not containing $h$
contributes its entire side list.

In detail, refile the side lists from $a$ to $b$ on $S_-$.
At keys
\[
                 \{i,a(i),b(i):i\in S_-\}
\]
recompute the just-described projection, using $a$ and
the old falling file to determine the velocities, and
$b$ for the lists being projected. At every other key the
side lists are unchanged as sets, and their projections by
the old velocities are still valid. The two lengths, the
one-item deletion, and references to the old lists suffice
to store the projections. Even a large unchanged sublist is
never copied for this purpose.

\paragraph{After the ranked scan.}
Use the last output of Lemma~\ref{dc:front}. For each
listed input pivot traverse its entire input list and
assign all those addresses the supplied destination.
Concatenation gives $S_+$ without repetitions, since different
input pivots have disjoint classes and the new stage cannot
split an input part. All listed members change their
$b$ label. Refile those addresses in the all-member file
from $b$ to $c$. For all lookups use $c(i)=c(b(i))$ in the
form given after Lemma~\ref{dc:front}, taking $b(i)$ from
the version before this pass. Form $E$ by successively
appending the three lists $S_-,S_+,D_1$ with suppression
of repeats.

For the next stage start again with the side lists at
$a$. Refile directly from $a$ to $c$ on $E$. Refresh
the member-loading references from the new all-member file
at $a(i),c(i)$ for $i\in E$. Recompute the rising projection
at keys
\[
                       \{i,a(i),c(i):i\in E\}
\]
from the lists of $c$ and its new falling file. Indeed $E$
contains every axis whose label or falling bit changed. At
every other key the members and \emph{all} their falling bits
are unchanged. The two-bit test therefore gives the same
velocity at every member, so the earlier projection still
works. This reasoning includes axes that changed label twice
and returned to the same label over the transition.
Initialize the member and side lists by a linear scan,
appending in physical order, and form the initial projections
by a pass over the keys. The actual list entries and the
retained references need only the array operations of
Section~\ref{op:basic}.

The light-child searches cost $O((m+1)M_0 L(n))$ plus
the returned items and edits at unit stack read cost.
There are $O(nL(n))$ light entries by the halving
argument in Section~\ref{dc:charge}. The bounds for
$S_-,S_+$ apply to both sides, including the physical
column list containing all the row addresses when issuing
instructions. In total these directories require
$O(KU L(U))$ scalar and stack operations. If a stack
read costs $O(L(U))$ the corresponding bound is
$O(KU L(U)^2)$.
\subsection{Keeping the first rank and the first contact}\label{dc:memo}

Two records of a group have different purposes. Its first
falling axis tells when to release its passive positions.
Its indexed rising axis identifies a contact with an
\emph{earlier} falling axis or with the source. Updating
the latter by visiting all descendants of every replaced
name can be very expensive. We show how to keep both
records on the changing order file.

\paragraph{Earliest falling name.}
Initially choose the first falling name in each group by
a pass with order comparisons. Store an axis number plus
one, with zero meaning absent. After a selected scan first
visit the old group keys $a(i)$ for $i\in E$, retaining
a stored nonzero name only if it is still falling and has
the right new key. Then for every $i\in E$ that is now
falling, compete at $c(i)$ against the name currently
stored, taking the earlier in the new order. A missing
entry always loses. All changes of validity of a stored
minimum are detected by the first pass because $E$
covers both falling and owner changes. For minimality,
take a new falling $i\notin E$. It was falling with the
same old owner. If it was cold, it was then the unique
falling position of its group. If it was hot, the
whole old group is contained in the new hot group at
that same key, by Corollary~\ref{dc:hot}. Every former
tip remains falling there since its old pivot is still
the pivot. The order of these tips is preserved. Indeed,
each was protected and hence cannot be a secondary
position. At each such coordinate only its own primary
can have nonzero projection. By Theorem~\ref{dc:projection}
it was issued exactly within its own rank. No insertion
of this tip occurs and its ordinary slot is retained.
In either case the old minimum is still valid at this
key and no later than $i$. Thus the first pass keeps
it and the second can only improve it. This proves
minimality, since for a key with no such $i$ the second
pass compares all its new falling names.

\paragraph{Computing just one winning parent.}
The edit procedure in Section~\ref{dc:tree} also gives
a list of insertions and their earliest reference times
$b_j$. Deduplicate the insertion names. For each remaining
$j$ fetch its new pivot $c(j)$ and the coefficient $\alpha_j$
from Section~\ref{dc:select}. A row insertion visits all
$n$ addresses and a column insertion just the $m$ row
addresses. At each such target $i$ test
\[
               (A r_j)_i=A_{ij}-\alpha_j A_{i,c(j)}
\]
on the input equality table, whose entries are read by
the scalar queries. The test is for nonvanishing, so the
opposite orientation gives the same decision. At $i$ keep
the earliest successful insertion. For specificity, store
an order key and the predecessor code as a pair. Absence is
$(0,0)$ and loses any comparison with a present entry.
The source is $(1,1)$. The insertion at $j$ and the
ordinary slot with time $t$ and primary $j$ respectively use
\[
 \bigl(2((n+1)b_j+j)+2,j+2\bigr),\qquad
 \bigl(2((n+1)t+n)+2,j+2\bigr).
\]
These keys implement Section~\ref{dc:order}. In particular
insertion and ordinary slot at the same issue time are
distinct. This takes $O(F_2)$ scalar queries after
deduplication and requires no traversal of the ordinary
slots. A pair with a zero first entry as default avoids
any initialization pass over the targets.

For a full group the only candidate rising axis is the
elected pivot. For a narrow part start with the passive
tip of its final card. At either such axis compare the
key for the card (source or ordinary issue) with that
for the earliest hitting insertion and take the earlier.
The card precedes every new falling rank in the group by
Lemma~\ref{dc:normalize}. Thus a measured hit from an
insertion within that group cannot win this comparison.
At any other rising tip $i$ of a narrow part with pivot
$h$ test that its priority $\lambda'(i)$ is strictly
higher than that of the passive tip and that its earliest
insertion hit is present with key strictly less than
$2((n+1)t_h+n)+2$. This is precisely the test against
the ordinary slot of the pivot, which in this case is
retained. Indeed by Lemma~\ref{dc:start} and the
comparison proof in Section~\ref{dc:order}, a tip of
strictly higher priority has no earlier raw hit.
Consequently it suffices to inspect the physical prefix
of length
\[
      l=\begin{cases}
         n&\text{if some insertion is a row},\\
         m&\text{if there is an insertion, but none is a row},\\
         0&\text{if there is no insertion}.
        \end{cases}
\]
for challengers. Indeed no insertion can touch an omitted
tip, by side. The length satisfies $l\le F_2$ and can be
found by a pass over the insertion list. At each such target
use its group header and skip dormant parts, full groups,
the pivot and the passive tip. Among the successful remaining
targets retain the one of highest priority at each input
pivot, coded by its index plus one, zero denoting none.
The input pivot of a narrow part is also its new pivot.
Hence, given
any requested new moving key, we can find the winner
immediately, using this entry when present on a narrow
part, otherwise the candidate on the card. No visit to the
other $n-l$ axes is necessary. To get the winning code
use the comparison just described, reading the primary
at a card time by order selection as in Section~\ref{dc:skip}.

By Lemma~\ref{dc:normalize} a raw issue winning the
comparison really is a retained primary, even if some
other raw slots were deleted. The predecessor is encoded
by zero, one, or the winning axis plus two. Retain just
one nonzero predecessor per moving group, the one at
the highest-priority candidate. This still covers all
earlier hits by the predecessor property of
Section~\ref{dc:order} and transitivity of the priority
order. It agrees with the single code needed in
Section~\ref{dc:target}.

\paragraph{Transferring predecessor handles.}
Use a pair of inverse tables for falling codes and
\emph{predecessor handles}, independent of the order
handles of Section~\ref{dc:tree}. Codes zero and one use
their own handles. Initially all axis codes also use
their own numbers. The invariant is that handles of
current falling codes lie in $[2,b)$, where $b$ is the
next unused number, and that the reverse table inverts
these entries. In particular these handles are distinct.
A moving
group stores its chosen rising axis and the handle of
its predecessor. A code lookup at that rising axis uses
the reverse table. At other rising coordinates return zero.
The invariant concerns only moving groups and the selected
coordinate in each.

For each old falling $i$ let $\phi(i)$ be the primary
of its first representative in the new chronological
file. Concretely, use the exception test of
Section~\ref{dc:skip} on $i$ to get a time and then
perform a selection in the mixed prefix to get its
primary. Theorem~\ref{dc:projection} shows these primaries
are distinct because they occur in distinct old ranks. Moreover
\[
                        i\notin D_1\ \Longrightarrow\ \phi(i)=i
                 \qquad (i\text{ old falling}).
\]
Indeed such an $i$ survived, stays falling by
Lemma~\ref{dc:front}, and was not an insertion. Thus no
nonzero second term in any issue uses $i$. Its projected
position is its unchanged input coordinate, and the first
nonzero projection there is its own issue.

Initially $b=n+2$. In the two tables install $b+i$ for
every $i\in D_1$
at code $i+2$, and set the next unused number to $b+n$.
Then for every \emph{old falling} $i\in D_1$ transfer
the \emph{old} handle of $i+2$ to $\phi(i)+2$, in both
directions. Use the table at the start of this transaction
for reading the old handles. Only these two sparse passes
are needed. In fact $\phi$ fixes every old falling name
outside $D_1$, and every new falling name outside $D_1$
was old falling. A transfer therefore cannot overwrite
any such fixed falling code. Its destinations are distinct.
The old handles used are all in $[2,b)$ and the fresh ones
in $[b,b+n)$. Thus an old falling handle still points
back to its new owner, and the forward entry there equals
this very handle. A new falling code without such a transfer
has either the unchanged old pair of entries or a fresh pair,
according as it lies outside or inside $D_1$. A fresh handle
displaced by a transfer need never be read. This proves
the inverse invariant. A representative need not itself
remain falling. Only handles that are valid for the new
rising records will be retained. The two special handles
never change. The next unused index grows by at most $n$
per scan, independently of the number of dependent groups.

\begin{lemma}[Keys requiring a new predecessor record]\label{dc:patch}
Log every explicit temporary header write at its input
representative key, including writes of winning headers
at a join. Form a list of keys by taking
\[
 \{i,a(i),c(i):i\in E\}
       \ \cup\ \{c(j):0\le j<l\}
       \ \cup\ \{\text{logged keys}\}.
\]
At just these keys recompute the selected axis and the
handle of its predecessor from the completed scan and
the new tables, using the same scalar formulas even at keys
without a moving group. Values at the latter keys may be
ignored. The untouched records together with these updates
satisfy all the predecessor requirements of the next scan.
\end{lemma}
\begin{proof}
Consider a moving group at a key $h$ outside the list.
Its member set is unchanged at all three maps $a,b,c$.
Indeed if $c(i)=h$ then $i\notin E$ and $a(i)=b(i)=h$.
If $a(i)=h$ the same conclusion holds. In particular
$h$ itself has all three labels $h$. Since an input
class cannot split on passing to $c$, the entire fiber
of $b$ at $h$ has $c$ label $h$. There was no opening
of this old part, since that would list $h$ in $D_1$.
The falling bits are unchanged throughout the part, so
the level and rising bits also agree. No temporary merger
with another input part can have occurred, since it
would persist into the final grouping.

The live card of this input part was never written
explicitly. Thus it is the default card obtained in a
passed interval as in Section~\ref{dc:skip}, with the
old indexed rising axis and the time from its translated
code. In the full case this is its sole rising axis, still
the pivot. In the narrow case it is the passive tip.
No position of the part is in the prefix of length $l$,
so no insertion can hit a rising axis there. In either
case the winning axis is exactly the old indexed one.
Its predecessor is the source or the raw issue of the
representative of the old predecessor. This raw issue
is retained as a falling position by the normalization
comparison. The transfer of handles has therefore made
the old stored handle at $h$ decode to precisely the
required code, with its forward value correct as well.
This proves the assertion on all unlisted moving keys.
Listed keys use the direct calculation already proved.
\end{proof}

A logged key is charged to an explicit activation or
group operation from Proposition~\ref{dc:selective}.
In particular passing a rank writes no log entry.
The other parts of the key list cost $O(|E|+F_2+1)$
entries per scan. A pass with membership flags suffices
to remove repetitions. The same charge covers all
ordered-name transfers, prefix queries and comparisons
at edited minima. All references are to a constant number
of scalar entries, order queries, or card and coefficient
lookups per listed item. Thus the preceding operations
use $O(KU L(U))$ such items in total, with the local
bounds of Proposition~\ref{dc:selective}. At a stop
accepted by Lemma~\ref{dc:quick} none of these operations
is needed. The selected and first-rank entries and the two
handle maps are retained exactly.
\subsection{Lazy prices and the actual velocity commands}\label{dc:rates}

Use the list $E$ of Section~\ref{dc:groups}. A position
outside $E$ has the same owner and falling bit in the
old and new stages. Mark the keys
\[
                C=\{i,a(i),c(i): i\in E\}.
\]
Do this by three scalar insertions per item into a list
with the usual membership flags. At a key outside $C$,
the group and all its falling bits are unchanged. A key
can also be empty at both stages.

\paragraph{The price arrays.}
For the old group at key $h$, read the slope $v_h$ of
the pivot by the two-bit test of Section~\ref{dc:groups}.
To make queries total, at any key read first the falling
bit of $h$ and then that of the alternative from the
member list (slot zero unless it contains $h$, then slot
one). Give $-1$ if the first bit is set, $+1$ if only
the second is set and zero otherwise. The same two slot
addresses can be read at an empty key, using the stored
or default entries. The answer then has no significance
as a velocity. On a present class the slope at $i$ of
key $h$ is
$\sigma(i,h)v_h$, where $\sigma(i,h)$ is $1$ at $i=h$
and $-1$ otherwise. This follows from the three levels.

One global elapsed time $\tau$, an intercept $A_h$ for
each key and a residual $B_i$ for each axis represent
\[
          d_h=A_h+\tau v_h,\qquad
          p_i=B_i+\sigma(i,a(i))d_{a(i)}.
\]
These temporary letters refer to price arrays only.
Initially $\tau=0$, the intercepts are zero and the
residuals are the supplied prices. A positive jump first
advances $\tau$ by the returned time $t$. Each displayed
$p_i$ has then increased by exactly $t\,\sigma(i,a(i))v_{a(i)}$,
the mathematical price increment with the old velocities.
At an accepted test leave the other entries alone. At a selected
scan let $v'_h$ be the new slope and set
\[
 \begin{aligned}
             A'_h&=d_h-\tau v'_h &&(h\in C),\\
             B'_i&=p_i-\sigma(i,c(i))d_{c(i)}
                                              &&(i\in E).
 \end{aligned}
\]
Use the old version on the right and retain other entries.
On every new nonempty group $d'_h=d_h$ by the first
assignment or because the group and its slope stayed
fixed. The second assignment therefore preserves the
right-end price of each edited axis, including one
assigned to a formerly unused key. An unedited axis has
the same owner so its stored residual works as well.
The source has its own price, decreasing at unit rate.
It can be updated by one subtraction. These formulas
give constant work per point rate or price inquiry and
$O(1+|E|)$ per change of representation.

For the stage fields used by a new scan it also suffices
to keep a pointer $a(i)+1$ at each axis and a record at
each group key $h$ consisting of $h$, the moving bit
$[v_h\ne0]$ and the hot bit $[v_h=1]$. A zero pointer
can be used for unused axes. Refresh pointers at $E$ and
records at $C$. All these tests of the previous stage
can then be made independently of the actual temporary
header arrangement that led to that stage.

\paragraph{Producing the two lists of commands.}
We use the interval encoding of Section~\ref{ck:order}.
Initialize by a linear pass on both lists, with old
velocities zero and the source at the end of the row
list. After a successful local test the encoded pair
is identically $(0,0)$, so a nonempty list has only its
initial command. Construct that command by reading the
first velocity and applying the unchanged-pair rule.
An empty list has no commands. This branch costs $O(1)$.
At a selected scan the $m+1$ row positions are examined
individually. We give a sparse construction for the other
list in the initial permutation. This must handle many
falling rates that persist unchanged, since the compressed
encoding hides them within passive intervals.

Mark the old and new keys of the $m$ rows using two
short lists. Thus a point test tells whether a given key
meets the row side. For an axis $i$ read its fixed bucket
$b_i$ and the two indicators $\theta_i,\theta'_i$ that
its group is at level one and meets the row side, before
and after. In the fixed permutation order the function
\[
                 z_i=(2b_i+\theta_i)+(2b_i+\theta'_i)
\]
is nondecreasing, takes values in $[0,8m+2]$ and is
read by a constant number of scalar inquiries. Indeed
both summands are nondecreasing by the suffix property
proved in Section~\ref{ck:order}. For every integer in
the indicated range bisect for the first position where
$z$ reaches or exceeds that integer, taking the end if
absent. Propose all these positions as possible command
starts. Additionally, for each $h\in C$ propose the
positions of $h$ and of its old and new alternatives
and the successors of these three positions, using the
inverse permutation. Invalid positions are discarded.
An arbitrary in-range proposal may stand for a missing
alternative in an empty class.

Here is the coverage proof. Consider an axis $i$ not
among the named exceptions $h$ and their alternatives.
Its key and falling status cannot have changed. If
its key lies outside $C$, its velocity and $\theta$ are
unchanged, so compressing either pair gives $(0,0)$.
Otherwise it is a nonpivot on both sides.
If falling, it belongs to a hot group on both sides
and both indicators are zero. If nonfalling, it is
in a level-one or a level-zero group on each side.
A level-one group with no row has size two and its
unique nonpivot is the alternative, excluded here.
Thus in this last case both velocities equal the
respective indicators. In all cases the encoded pair
is the compression of $(\theta_i,\theta'_i)$, and is
passive. Two consecutive nonexceptions on a constant
piece of $z$ have the same pair, as both summands
are constant there. The first address of a nonempty list
is proposed by the threshold zero. A later genuine start either has an
exception at itself or its predecessor, or follows an
increase of $z$. In the first case an exception or its
successor is proposed. In the last case the search with
threshold equal to the new $z$ proposes this address.
This proves coverage, also when several thresholds yield
the same proposal.

Read the actual compressed pair and, when present, its
predecessor at each proposal. Keep the proposed address
just when the cut rule of Section~\ref{ck:order} holds.
Suppress repeats by a fresh membership bit at the accepted
addresses. Order the resulting list by $L(n)+1$ stable
binary passes as in Section~\ref{op:basic}. Every accepted
key $j$ satisfies $j<n<2^{L(n)+1}$, so this gives precisely
the ordered cuts. Use the length as the final sentinel,
including for an empty list. From each cut and the next
cut read the two actual velocities at the first position
and form the command of Section~\ref{ck:order}. In
particular an unchanged pair gives an empty write range
even if the actual velocities vary across the interval.

There are $8m+3$ searches and at most $8m+3+6|C|$
proposals with multiplicities, with $|C|\le3|E|$.
Both searches and sorting thus fit
$O((m+1+|E|)L(n))$ per selected scan, besides the one-time
construction of the permutation. By Lemma~\ref{dc:quick}
and Section~\ref{dc:groups} there are $O(U)$ such scans
and their total $|E|$ is $O(KU)$. The other stops use
constant work each. Together with the price arrays this is
$O(KU L(U))$ in total.
\roomforproof{8}
\subsection{Scheduled openings and the event record}\label{dc:timeline}

Three different objects are needed at a right endpoint.
One is the true list of expiring roots, even if a root
opens with no numerical change. Another is a list of
axes on which returning to the children can change a
numerical instruction. The last is the information needed
later to read every saved frame, including frames formed
deep inside this movement. We construct them separately.

\paragraph{An expiry tree.}
Use elapsed time $\tau$. At the pivot $h$ of a cold group
keep its length $\ell$ in the form
\[
        (e_h,l_h)=
        \begin{cases}
          (\tau+\ell,0)&\text{at level one and }\ell>0,\\
          (0,\ell)&\text{otherwise}.
        \end{cases}
\]
At other keys, including hot pivots, use $(0,0)$. The
length at a cold key is $e_h-\tau$ if $e_h>0$, and $l_h$
otherwise. Use a binary tree over the $n$ possible keys,
of height $L(n)+1$, with empty padding and initially
empty nodes. A zero date means absent. For the occupied
leaves of each node's interval store the minimum positive
date, the first key attaining it and its multiplicity.
The same node can store the last occupied index,
the count and the sum of the occupied indices. All fields
are zero on an empty interval. Combine nonempty children
by the smaller minimum, using the left winner and adding
multiplicities at a tie. Take the larger last index and
add counts and sums. An empty child simply contributes
the other child. These rules give the stated values by
induction. A point change recomputes one path, in
$O(L(n))$ work, since the index at the next level is
obtained by halving and rounding down. To initialize at
time zero, visit the $n$ addresses and use the input
length and the first stage's pivot and slope tests to
write the pair and perform a point change at each address.

Let $Q>0$ be the remaining time. The upper bound passed
to the contact clock is $Q$ if the root has date $e=0$
and otherwise $\min(Q,e-\tau)$. All positive dates are
strictly later than $\tau$ by the encoding. At the
returned duration $t$ set $\tau'=\tau+t$. If $e\ne\tau'$
there are no openings since $t$ does not exceed this
bound. If $e=\tau'$ use a temporary version of the
tree to list and remove the minimum exactly as many times
as its stored multiplicity, by reading the winner and
changing its date to zero. The next winner has the same
date until this multiplicity is exhausted. Thus we obtain
the increasing, duplicate-free list $P$ of opening
pivots, also on the last jump, in $O((1+|P|)L(n))$
work. This does not disturb the input versions used in
the remainder of the jump. The sum of $|P|$ is at
most $M_0$ since by Corollary~\ref{dc:hot} only nodes
of the initial forest ever open, each at most once.

\paragraph{Looking down from an opening.}
Let $H_i$ be the initial height at $i$. While cold, all
members of the group of $h$ have made a common number
$u_h$ of pops, initially zero. Their live heights are
$H_i-u_h$. The underlying arrays of saved cells are
exactly the old arrays, even above the current live height.
Indeed a group remaining cold either keeps its members or
is one child of an opening, since a merger would be hot.
Each child has the parent count plus one. These are all
the cases since no hot axis becomes cold. No push can
occur while an axis stays cold, and a pop only decreases
the height without clearing cells. At $i$ the current
pivot is the entry pivot for zero pops, and otherwise
the predecessor pivot saved at slot $H_i-u_h$, the
slot of the last pop. This follows by induction from
the pop rule. Here entry means the start of the entire
experiment, and slots are indexed from zero.

These facts give a point prediction for every axis cold
during the current jump, using its key $h$. If $e_h=\tau'$,
read the top old cell at $j=H_i-u_h-1$. The predicted
new length is its first field, the predicted height is
$j$ and the predicted pop count is $u_h+1$. This cell
exists since the expiring length is positive. Otherwise
use the length formula at $\tau'$, retaining the height
and pop count. These predictions are valid \emph{before}
any next shear, even if the next jump will be hot at
this axis. They are never required to be accurate on an
already hot axis. A total version there can use truncated
subtraction and the default old cell.

For the next jump update the calendar at the union
$C\cup P$ of the keys in Section~\ref{dc:rates} and the
expiry list. Suppress repetitions. At each listed $i$
compute the prediction with the \emph{old} key $a(i)$.
Store the predicted pop count at $i$, and if $c(i)=i$
and the new slope at the key is not $1$, encode the
predicted length at time $\tau'$ with the new slope.
Set both length fields to zero at all other listed keys.
Install every new date in the tree by a point change,
including removals. At an unlisted key the group, its
level and pivot are unchanged, and no opening occurred
there. The old date encoding still works since a positive
level-one length decreased by $t$,
exactly the increment of the elapsed time. The other
stored lengths did not change. This proves the induction
for dates and pop counts. In particular a new cold pivot
either remained in place or was a cold axis of the opening
parent. Its prediction uses that parent's count, so it
applies to every axis of the child even if the key
changed. After an accepted local test both lists are
empty. The time origin alone advances. At the final
stop use point predictions without preparing another stage.
The calendar costs $O((1+n+J+\sum(|P|+|C|))L(n))$
apart from old cell reads, of which there are at most
constantly many per listed or predicted position.

\paragraph{A permanent directory of possible effects.}
For each axis $i$ of the old index and each of its
boundaries $k$ including the last, visit three slots as
in Section~\ref{arx:old}. If $a$ is the boundary height,
these are $a$, $\max(0,a-1)$ and the possible deviation
slot of that boundary. Use all three even when two coincide.
For each such slot $j$ use the two keys
\[
       h(i,j)=\begin{cases}
          \text{entry pivot of }i & j+1=H_i,\\
          \text{saved predecessor pivot at } j+1 & j+1\ne H_i,
       \end{cases}
       \qquad d(i,j)=\max(0,H_i-j-1).
\]
Append $i$ to the list at $(h(i,j),d(i,j))$. Slots
outside the live range may be included using default
cells, and repetitions need not be removed. The number
of insertions is $O(1+A)$ for extent $A$ of
Section~\ref{arx:old}. This representation uses only
pair addresses, a length per list, and one item per
insertion. Newly added axes with no old stack supply no
essential candidates.

For each $h\in P$ read the entire list at $(h,u_h)$.
Take its union by membership flags, retaining only
in-range axes whose current key belongs to $P$. Call
the resulting list $Y$. Every listed axis actually
opens. An opening axis $i$ with a change of pivot or
a nonzero opening coefficient must occur in $Y$.
Indeed its current top $j$ was an old candidate, as the
two successive stored pivots of a live noncandidate
agree and its coefficient vanishes, by
Section~\ref{arx:old}. Its keys are exactly its current
pivot and pop count. It therefore passes the filter
upon reading that list. To see the total read bound,
charge the list at $(h,u_h)$ to the pivot axis $h$
itself. Its height drops by one, and if ever charged
again the axis will still have been cold in between, so
that its new pop count will be strictly greater. Thus
no keyed list is read twice. Even with surplus candidates
the total number of items read is $O(1+A)$.

Maintain a separate default pile for each $i$, with
height one and a zero-length top giving its current
jump pivot and zero coefficient. Prepare it by an initial
scan and refresh it at the addresses in $E$ on a change
of stage. Overlay the live old piles of $Y$ on a temporary
version. Then, tested at an opening, every top supplies
the correct child pivot and coefficient. Replacing the
stage pivot by this top's predecessor at the addresses
of $Y$ gives the entire exposed owner array, since outside
$Y$ no label changed in the return passage. The predicted
lengths and heights above use the real old index, since a
default top need not supply those fields. Thus a branch
with a large unchanged pivot class may open with only a
short numerical list.

\paragraph{The two passages and the external source.}
For the incoming passage use all positions at the first
jump, and subsequently the reported edits $E$ for the
preceding boundary, with the empty list after a passed
test. They include every change of owner from the
exposed input to the elected group by
Section~\ref{dc:groups}. Use additionally the list of
nonzero shears, obtained either by the test or by
Lemma~\ref{dc:front}. For the return passage $Y$ suffices
for both changes of owner and nonzero shears. Test range
and the actual label change or coefficient nonvanishing.
At a successful test on $i$ propose $i+1$. Suppress
repetitions by a temporary bit and order each output
list by the binary passes of Section~\ref{op:basic}. At
these addresses supply the new owner plus one for a label
edit, or the jump pivot plus one and the signed coefficient
for a shear, negating the stored value on entry and taking
it unchanged on return. Thus both passages supply the instructions
of Section~\ref{dc:transfer} in the form required by
Section~\ref{ck:board}, at cost $O((1+k')L(n+1))$ for
$k'$ candidate items even counting those eventually discarded.
In particular the return passage uses only the duration
just learned and data already present. The list $S_-$
and the light-child searches for the next scan can be
completed afterwards.

In addition to the numerical board keep a physical copy
$z$ of the source row and a copy $\widehat z$ masked by
equality to the source. They admit a sparse update.
Writing $a(i)$ for the pivot during this jump,
$\alpha_i$ for the forward coefficient and $f_i$ for
the positive-sign opening coefficient (zero if absent),
perform
\[
             z_i^*=z_i-\alpha_i z_{a(i)},\qquad
             z'_i=z_i^*+ f_i z^*_{a(i)}.
\]
Use the forward shear list for the first update and $Y$
for the second, with a common input version per update.
These are the two column actions, so $z'$ agrees with
the source row of the returned board. Replace
$\widehat z_i$ on these two lists and on all column
indices of the alarm report by $z'_i$ when
$u-t+p'_i=0$, zero otherwise. Here $u$ is the starting
source price of this jump and $p'_i$ is obtained by the
point query of Section~\ref{dc:rates}. Repeated updates
write exactly the same new value. Outside the two coefficient
lists $z_i=z_i^*=z'_i$. For a nonzero entry the price sum
is nonnegative at both ends by feasibility. Since the
source falls and the other velocity is at most $1$, this
sum cannot increase. Hence an old equality persists.
For a new equality starting at a positive sum, the sum
decreases, so \eqref{eq:alarmhits} puts the pair with
source row in the report. A zero coefficient needs no
update there. This proves exactness on the whole array,
with the zero default outside $[0,n)$.
Transported test rows need no such copy.
They are used only at the end.

\paragraph{Publishing the events.}
When a stage is chosen, form one pending list. At the
first stage visit all $n$ axes. At a later stage take
the union of the preceding set $C$ with the support of
the new shear, suppressing repetitions. After an accepted
test $C$ is empty but the new shear list is still used.
At each visited $i$ store its hot bit, name, elected
pivot and forward coefficient. Include the length and
height of the input at this position, using the entry
values or the point prediction from the preceding jump.
These last two entries are needed only at the first hot
stage of the axis. A false hot bit marks an unused
occurrence. When the duration arrives, append the list
with the duration and a handle to the projected data
from just before the jump. The handle retains the dimensions,
old boundary owner array and unmasked source row, with a
zero default for the contact array. In particular these
owners precede the forward change of labels. The handle
uses only a fixed number of fields and references.

Every valid entry has the required fields. The support
of the shear is covered directly. A change of pivot
from the exposed input to the elected group belongs
to $E$ and hence $C$. Finally, outside $C$ an axis has
unchanged key and falling bit. If it newly becomes hot
and is a nonpivot, it is now falling and could not
have been falling as a cold nonpivot of the same group
key. If it is a pivot, a new nonpivot of this group
must either have changed key or have changed from
nonfalling to falling. Either change names the pivot
in $C$. Such a nonpivot exists since the group has at
least two members. This proves coverage of all first
hot visits, including those without shear or change
of the pivot's own label. After the last jump tabulate
the final predicted length and height for the $n$ axes,
using only the entries for axes never hot.

The record is exactly the input of Section~\ref{arx:new}.
Its total size, including unused entries and allowing
repeated shear candidates, is bounded by
\[
     O\left(n+J+\sum |C|+
                       \sum\#\{\text{forward shear sites}\}\right)
                =O(KU).
\]
Here shear sites are the nonzero indices with duplicates
removed. Lemma~\ref{ck:edits} bounds their total.
The same accounting with $A+1$ and the total number
of alarm entries added bounds all list lengths processed
in this subsection. In fact $\sum |Y|=O(1+A)$,
$\sum |P|\le M_0$, and $\sum |C|\le3\sum|E|=O(KU)$.
At the input bounds of Theorem~\ref{dc:wide} and the
report bound of Theorem~\ref{ck:joint}, this gives
$O(KU)$ items. Allowing $O(L(U))$ per item covers
the old reads, the sparse sorts and the calendar, for
a total of $O(KU L(U))$.
The numerical cost of acting on the supplied lists
and the cost of building the new random access index
are counted separately.
\subsection{Starting the sparse computation}\label{dc:setup}

We now specify the initializations and the actual order of
calls. The data on entry are as follows.
\begin{itemize}
\item The dimensions and source data of
Sections~\ref{dc:moving} and~\ref{dc:transfer}, the exposed
pivots and prices, the horizon $q$ and a complete unmasked
input rectangle with the test rows, as in Lemma~\ref{dc:uncut}.
\item The ordered forest in its stack representation, with
the fixed priorities of Section~\ref{dc:order}. For this run
only the projected stacks of Section~\ref{arx:mem} are used.
At and above the entry height the array gives the missing
record. The condition refers to the \emph{initial} stack. A pop during
the experiment can leave different contents behind.
\item The immutable index of Section~\ref{arx:old}, with
the bounds given there. In particular every live old cell
has an indexed axis and interval, the sampled last height
is its actual entry height, and the preceding boundary of
the interval for a cell is no higher than that cell.
\end{itemize}
No old list of alarm entries, cardinality of the set of
future openings, or advice about the stopping times is
needed. The entry rectangle may be copied directly by
inspecting its $KN$ entries once. The work to construct it
from a stationary exchange is treated separately.

If $q=0$, keep the input and read the reports directly.
Suppose henceforth that $q>0$.

\paragraph{Determining the limits.}
Compute the maximum initial height $d$ (zero if there
are no axes) by a pass over the $n$ header fields.
Compute $M_0$ by the sampled-height counts in
Section~\ref{arx:old}. Each position on the branch of a
fixed axis corresponds to a distinct positive node,
including when all the nodes have the same domain and
pivot. Thus $d\le M_0$. A width that can be used without
receiving $U$ as data is
\[
       U'=\max\!\left(N,\left\lfloor
                             (M_0+9)/10\right\rfloor\right)
                   \le U .
\]
Use $k_0=44KU'$ for the capacity calculation of the
order file. Indeed by Proposition~\ref{dc:count},
$M_0\le10U'$, $n+1\le U'$,
and $m+1\le K$, the bound on the number of jumps is at most
\[
                   20U'+U'(16m+23)+1\le44KU'.
\]
Use the corresponding $H$ of Section~\ref{dc:tree}.
The division by ten has fixed divisor. No magnitude
of a cost or of the horizon is used to choose these
lengths. For the clock and the velocity lists prepare the
permutation of Section~\ref{ck:order} with bound $d$.
For the selective scan its directory can use the bound
$10U'$. The resulting permutations agree. The comparisons
of letters only use positions within the respective
words, so increasing the depth bound does not change any
common prefix length and adds only empty buckets to
the stable sort.

Computing the initial counts, forming these permutations
and building the directory of possible effects in
Section~\ref{dc:timeline} costs $O(KU L(U)^2)$ including
old access prices. Indeed the costs of the count and
of one permutation at ordinary read prices are
\[
 \begin{split}
 &O(n+1+(1+A)L(M_0)L(c_0)),\\
 &O((m+1)(n+1)L(d+1)+d),
 \end{split}
\]
respectively, with $10U'$ replacing $d$ for the other
depth bound. The first cost already pays for its inner
searches on the sampled data. Each old cell read for
the permutations and the $O(1+A)$ directory operations
costs $O(L(c_0))$. Use $c_0\le A\le10000UK$,
$M_0\le10U$ and $K\le N\le U$. The bound covers a
constant number of separate constructions of the
permutation, including the inverse and bucket numbers.

\paragraph{Initial search and order.}
Form the tight input rectangle by testing each
pair of distinct owners and its price sum on a pass through
the row range by the $n$ columns. Zero all cells with
equal owner or nonzero sum. Form the tight source by its
single price test. Apply the initial scan and age order of
Sections~\ref{dc:scan} and~\ref{dc:order}, obtaining all
predecessor codes as well. These operations take
$O((m+1)(n+1))$ since they read the initial rectangle
before any delayed instruction. At each moving group
take the rising position of highest fixed priority with
a nonzero code. A pass suffices, maintaining the running
winner at its group and comparing priorities whenever a
new candidate occurs. Each moving group has at least
one such candidate by the parent condition. Tabulate
the first falling axis by the same method with earliest
rank preferred. This gives the two records of
Section~\ref{dc:memo}, using the identity handles initially.

Insert the falling axes in order before the sentinel
in the file of Section~\ref{dc:tree}, marking each by its
side. This costs $O((n+1)(H+1)^2)$ and includes the
credit left for the next scan. Form the three member lists
per key, old-stage records, price arrays, calendar, default
tops, two copies of the source row and initial shear and
velocity lists. In particular scan all $n$ axes for the
nonzero shear coefficients and retain the full list of
indices as the first candidates for relabeling. Build
the first pending event list at the same cost. One
pass writes the actual entries of each table with
defaults. Use $n$ point updates for the calendar and
its binary tree. These preparations after building the
order file cost $O((n+1)L(n))$ at ordinary read prices.
The numerical array
and contact clock begin with unit directions and zero
previous velocities. In particular the preceding velocity
of the source is zero on initialization even though its
new velocity is $-1$.

\paragraph{A complete positive iteration.}
Maintain a left-boundary record, the chosen stage including
its coefficients and falling order, and the pending list
of Section~\ref{dc:timeline}. The left record includes the
two source arrays, the source price, the remaining time
$Q$ initialized to $q$ and the exposed owner map, besides
the numerical representation. The following order of
operations specifies one jump.
\begin{enumerate}
\item Read the independent upper bound on the duration
from $Q$ and the calendar. Supply the incoming changes
and apply the velocity commands and this bound. Receive
the actual duration $t$, the alarm entries in physical
numbering and access to the middle rectangle. With this
$t$ the priority tree supplies the distinct
opening pivots. Advance prices at the old slopes, update
the two source arrays and return to the exposed children
by the second passage. Replace $Q$ by $Q-t$. The
duration and the left record suffice to complete the
pending entry of this jump.
\item If the remaining time is now zero, stop. For the
final output tabulate all prices by the old slope formula
at the new time. Supply the projected boundary data, final
cold headers and event list together with the numerical
representation. There is no request for another guide or
rank. Otherwise keep the middle and returned views
through the tests that read them. The local test uses
the middle view. An opening forces the detailed scan
regardless of the result of any attempted test. Use the
alarm list just returned, with the \emph{old} stage, to
start the reservations for the detailed scan. Its new
price and mask queries use the returned view, including
the corrections at the openings.
\item On acceptance retain the stage, ranks and membership,
install the new shear and advance the time origins. On
a detailed scan perform the mixed-order search and the
normalization, using the edited groups and pointers as
proved above. Compute the sparse lists of actual changes,
including the new coefficients. Rebase the price arrays,
change the calendar, and prepare the two velocity lists.
Compute the pending list for the new stage using the
previous calendar version where needed. Use the right
boundary as the new left boundary.
\end{enumerate}

For clarity, a program with a bounded recursion
implements the stopping test as follows. Execute the
first jump through the second passage and carry the
result with recursion bound $q$. At positive bound
test $Q>0$. If true, prepare the next stage, execute
the next jump and descend with the bound decreased by
one. If false, return the current result with no child
call. The leaf at bound zero also returns the current
result. The decreases of $Q$ are positive integers.
Consequently there are at most $q-1$ child calls after
the initial jump, so the zero leaf is never needed and
no part of a large unused bound is traversed. Publish
the final data once after the recursion. The control
charge is $O(1+J)$ by Section~\ref{op:basic}. The
order-file limit $k_0$ is used for allocation only.

The tests of remaining time and the numerical reads refer
to the same execution. In particular the prediction for a
cold axis never supplies a contact of an unexposed child
to the first passage. The only dependency on both versions
of a scalar array in an iteration can be met by saving
each entry before the first overwrite, as in
Section~\ref{dc:tree}. Permanent handles, such as those
of Section~\ref{arx:mem}, have the array semantics of
Section~\ref{op:basic}. Issuing or keeping a handle never
counts as copying a numerical table.
\subsection{The length-independent movement bound}\label{dc:long}

\begin{theorem}[Long movement]\label{dc:wide}
Use the inputs of Section~\ref{dc:setup}, with
$K\le N\le U$, $s=\lfloor\sqrt K\rfloor$, $M_0\le10U$,
index extent $A\le10000UK$ and at most $16K$ nonzero
saved coefficients per axis. For every fixed $\delta>0$
the procedure returns the projected final dictionary,
the settled numerical rectangle with the transported rows
and their final scalars or zero-row flags, with cost at
ordinary read prices
\[
                     O_\delta(UK^{3/2+\delta}L(U)^6).
\]
The same bound includes installing the new index. Its
permanent read surcharge is $O(L(U))$. These bounds hold
independently of the magnitude of $q$. For tests without a
direct edge to the source the scalars decide capped minima
under the horizon condition of Lemma~\ref{dc:read}. For
example a nonzero row starting at $r\ge-M_{\rm test}$
can use $q\ge M_{\rm test}+L_0+2$ for a cap $L_0$,
where $M_{\rm test},L_0$ are nonnegative integers.
The procedure computes the sparse inputs for both numerical passages,
the consecutive velocity intervals, the expiry bound
and the full list required in Section~\ref{arx:new}.
\end{theorem}
\begin{proof}
Consider the mathematical experiment of
Theorem~\ref{dc:motion} as a specification. For $q=0$
the result follows by direct readout, so take $q>0$.
Induct on the number of completed positive jumps. The
initialization has the correct dictionary and its actual
first stage by Lemma~\ref{dc:issued} and the age-order
proof of Section~\ref{dc:order}. At the next
jump the first passage and the velocity list give exactly
the middle table and slopes. The expiry date implements
the length test. Theorem~\ref{ck:joint} therefore supplies
precisely the duration and alarm report, and the second
passage restores the table of the exposed children by
Lemmas~\ref{dc:uncut} and~\ref{dc:valid}. The post-jump prices, source row,
owners and observable tops agree by
Sections~\ref{dc:rates} and~\ref{dc:timeline}. The
two middle and returned views have the specified contents
even if some instructions are still pending.

At a nonfinal stop Lemma~\ref{dc:quick} proves the next
stage and rank assertions in the accepting case.
Otherwise Lemmas~\ref{dc:plain} and~\ref{dc:start} and
Proposition~\ref{dc:selective} implement the closed-cut
search, with valid first representatives by
Theorem~\ref{dc:projection}. Lemmas~\ref{dc:support}
and~\ref{dc:front} recover the actual stage and changes.
The new order and codes satisfy the predecessor condition
by Section~\ref{dc:order} and Lemma~\ref{dc:patch}.
All omitted fields used in this induction have the stated
point queries. In particular a later probe cannot require
re-executing an earlier search. This proves the induction.
At the final stop settle the numerical table and apply
the remaining directions, using a constant number of
cells per output entry. Read the scalar of each nonzero
test row by a scan. Under the stated condition it either
exceeds the cap or is the exact minimum, by
Lemma~\ref{dc:read}. The pending and completed lists
of Section~\ref{dc:timeline} and Proposition~\ref{arx:install}
give all projected stack entries at the final boundary,
also the unused ones. For $q=0$ the incoming index already
has this property.

\paragraph{Adding the costs.}
Write $\nu=L(U)$. The control tests cost $O(1+J)$,
where $J\le44KU'\le44KU$ by Section~\ref{dc:setup}.
The setup outside the numerical part takes $O(KU\nu^2)$.
Theorem~\ref{ck:joint} applies with $d$ the maximum initial
height, $d\le M_0$. In \eqref{eq:clockall} use $m+1\le K$,
$M_0\le10U$, $s\le\sqrt K$ and
$L(d+1)+L(N)=O(\nu)$. At ordinary read prices this gives
\[
      O_\delta(UK^{3/2+\delta}\nu),\qquad
      D_{\rm all}=\sum_j D_j\le1728KN
\]
for the time of the numerical board and clock and for
the number of alarm entries, respectively. The counts
used for the clock, in particular Lemma~\ref{dc:activity},
are assertions about the mathematical sequence of jumps.
They place no assumption on how cheaply one can execute
a search. This is why it sufficed to prove the induction
on the contents of the sparse lists before charging for
generating those lists.

Here are the sizes used in that charge.
\begin{itemize}
\item Allow one local test for every jump, even at a
forced failure. Section~\ref{dc:local} gives
$O((D_{\rm all}+J)(s+L(n)))=O(KUs\nu)$.
The number of detailed scans after initialization is at
most $2M_0+7n=O(U)$. Consequently any additional scan
over the row range at such times costs $O(KU)$ visits
in total.
\item For $R$ as in Section~\ref{dc:charge}, summed over
boundaries with a next stage, $\sum R\le38D_*$ and
$\sum(F_1+F_2)\le114D_*$, where $D_*\le KN$.
An initial or terminal all-axis allowance of one more
such $R$ costs at most
$(n+1)m+(m+1)n\le2D_*$. Use these estimates with the
inspection potential $\Psi$ and the bound on $D_{\rm all}$
in Proposition~\ref{dc:selective}. It counts
$O(KU\nu)$ items, including the implicit-rank searches.
The final support tests, changes of group lists,
predecessor maintenance and order edits in
Sections~\ref{dc:select}, \ref{dc:groups},
\ref{dc:memo} and~\ref{dc:tree} also use $O(KU\nu)$
items, charging file edits at their amortized price.
This includes the last scans over an unrestricted
bucket and the order credit left at initialization.
\item For the edit lists $E$ of Section~\ref{dc:groups}
and their expanded lists $C$, we have
$\sum |E|=O(KU)$ and $\sum|C|\le3\sum|E|$.
The ordered velocity lists thus cost $O(KU\nu)$
by Section~\ref{dc:rates}. For the additional inputs to
the two passages and the pending records, the bounds
$\sum |P|\le M_0$, $\sum |Y|=O(1+A)$ in
Section~\ref{dc:timeline} and Lemma~\ref{ck:edits}
give $O(KU)$ items. In particular this counts the raw
candidates before removal of duplicates, with the
constant number of proposals per retained address or
old-index slot specified there. Add $O(KU\nu)$ for
the calendar, local price calculations, source updates
and sparse sorts.
\end{itemize}

For the lookup prices, the elementary directory and
order queries per item use $O((H+1)^2)$ scalar work
and a bounded number of numerical queries. A numerical
query on either version uses a bounded number of entries
of the pending rectangle, each at cost $O(s)$.
The factor for these reads is local. Indeed, in the
rule of Section~\ref{op:reserve}, a use of such a
rectangle can evaluate an entry over the pending width.
It returns the queried scalars or fixed-size records.
The new order and the future numerical state retain
their own arrays. There is no copying of a rectangle
at a jump and no chain of pending readers on the next
one. The same prices work for the lookup of one of
a bounded number of array versions by a saved handle.

One may therefore use $O(s\nu^2)$ per local operation
even if the local factor is charged on all scalar work
within that operation, since $H=O(\nu)$. Permit also
a factor $O(\nu)$ for an old stack lookup and another
such factor for an address search per item. This gives
the conservative total
\[
             O(KU\nu\cdot \nu^2\cdot s\nu^2)
                         =O(KUs\nu^5)
\]
for the sparse work. List lengths, lookup limits and
all bounds used by the program, such as $H$, are
computed from its current data, as in the preceding
constructions. The sums in this proof are only used
for the estimate.

The final scalar readout costs $O(KN)$. There are
$O(KU)$ event records including list headers. Thus
Proposition~\ref{arx:install} copies an extent
$O(1+A+n+KU)=O(KU)$ and gives a permanent read
surcharge $O(\nu)$. The old-index reads already charged
above require no additional charge for repeated installation.
Even allowing one more factor $O(\nu)$ for local
read interfaces in composing the sparse operations, the
theorem follows from $s\le\sqrt K$. A permanent incoming
surcharge, if any, is composed once as in
Lemma~\ref{op:paced}.
\end{proof}
\subsection{Substitution in the three kinds of price query}\label{dc:times}

To avoid a collision of notation, let $N_*$ denote $N$ of
Section~\ref{sec:bands} and let $r_0$ denote its row count
$m$. Keep $m,n$ for the physical counts here. The number
$p_*$ of pairs includes the private pairs. Use
\[
        M=u^{12},\qquad h=u^4,\qquad
        28r_0+5\le M\le N_*,\qquad
        100(r_0+p_*+1)\le N_* .
\]
The last inequality follows from the definition of $N_*$
and $r_0\ge1$. We use $\delta$ for exponent slack and
$\Delta$ for the largest displacement committed. This
is the common width in a common step and the maximum of
the individual widths in rule~3. Let $t$ be the number
of remaining singletons.

\paragraph{Capacities for a full movement.}
At a stationary input $m\le2r_0$, $n\le2p_*+2r_0$.
Indeed in Section~\ref{dc:physical} the selected real
pairs contribute $r_0-t$ rows. Each remaining singleton
contributes the mate and the gate, both rows. Before
restriction this gives $r_0+t$ rows and $2p_*+2t$ axes.
Here $t\le r_0$, and taking the refreshed input cannot
increase either count. In the sheet with one test row for each
of the $r_0$ original row labels, rows for absent labels may
use default tip addresses. Their answers are ignored.
For the block parameter
\[
        b=\begin{cases}1&t>h,\\ h&t\le h,\end{cases}
\]
the allocated dimensions are
\[
           K=20(m+1)+r_0+b^2,\qquad
           N=20(n+1)+r_0+b^2.
\]
Thus $m+1+r_0\le K\le N$, $n+1\le N$ and $b^2\le K$.
In particular $b^2\le u^8\le M$. Hence
$K\le41r_0+20+M\le4M$ and
$N\le40p_*+41r_0+20+M\le4N_*$. These dimensions cover
the source, the gates and the test rows. Use the same
allocation for the commitment with no transported rows.
The input priority order is the one returned at the
stationary refill, with priorities for the isolated dummy
pairs, or the physical enumeration in the flat initial case.

The nonmatrix setup and measurement work per call, including
the scans for the trial horizon, is bounded by a constant
times
\[
     (r_0+e+2)^2+p_*+(n+1)(m+1)+(n+1)(r_0+1)
                         =O(MN_*),
\]
where $e$ is the number of cut slots. Indeed $e+1\le2r_0$
at entry and the slot set is fixed within a pass. The
vertex arrays have length at most $e+1$. Thus
$r_0+e+2\le M$ and the first term is at most $MN_*$.
It pays for the incidences and position comparisons in
Section~\ref{dc:probe}. The second term pays for reading
all pair costs. The last two cover the headers, unpadded
rectangle, mate adjustments and the construction and
scanning of the test rows. The sums over all original
row labels and cut lengths fit the first term. The width
bound $D$ of Section~\ref{dc:probe} can therefore be
computed by these passes, regardless of its magnitude.
We continue to use $D$ for this bound in the first two
cases below. The period timeout in the third case is
$u^2$.

\begin{theorem}[Charges for the actual probes]\label{dc:time}
Use the hypotheses for price movements of
Section~\ref{wt:moves} and an input prepared as above.
In the cost convention of Section~\ref{sec:bands},
the following bounds include the application of the
chosen displacement and the reset of the gates.
\begin{enumerate}
\item A common outer movement costs
$\widetilde O(N_* M^{1+\delta} P_b)$, where
\[
                    P_b=b+\lfloor(8\Delta+2)/b\rfloor.
\]
\item The movement of rule~3 costs
$\widetilde O(N_* M^{3/2+\delta})$.
\item A common numerical unit on the exposed middle
dictionary, including its arrival test, costs
$\widetilde O(N_*M)$.
\end{enumerate}
The bounds concern movements, separately from a stationary
refill, a change of marks, the choice of an actual tie and
the restoration of suspended subtrees.
\end{theorem}
\begin{proof}
For the first two cases we use the common probe
implementation of Section~\ref{dc:probe}. At any trial
width $d$ the live gate rows have no direct edge to the
source and initial scalar zero, since their single
address and the source both have price zero. Hence
$M_{\rm test}=0$, $L_0=4d$ and $q=4d+2$ satisfy
Lemma~\ref{dc:read}. This proves the readout condition
needed in both movement algorithms, including at $d=0$.
When computing the displacements use only the reports for
live labels. On a commitment the duration is $2\Delta$
and Lemma~\ref{dc:commit} justifies the gate reset.

In the first case use $s=b$ in Theorem~\ref{dc:dense}
on every trial and on the commitment. The doubling,
bisection and final measurement in Section~\ref{dc:probe}
only use $d\le2\Delta$. Since $J\le q$ we have
\[
       P(K,b,J)\le b+\left\lfloor\frac{J}{b}\right\rfloor
               \le P_b,\qquad
       V(K,N,b,J)\le16MN_*P_b .
\]
The last inequality holds for the commitment too.
Also $(b^2)^\delta\le M^\delta$. Thus even with the
displayed scalar setup each call costs at most
$O_\delta(N_* M^{1+\delta}P_b L(4N_*)^3)$ at ordinary
read prices. A common step starts with
$t\ge1$ and $\Delta\ge1$. By Lemma~\ref{band:w6},
$t\Delta\le15000r_0 L(r_0)$. So the number
$O(\log(2+\Delta))$ of probes is $O(L(r_0))$, since
$r_0 L(r_0)\le 2r_0^2$ for $r_0\ge1$. The guard on
doubling is decreased only for actual doublings.
Thus there is no dependence on the bit length of $D$.
This proves the first assertion. When $b=1$,
$P_b=8\Delta+3\le11\Delta$ and $t>h$. For $b=h$,
$P_b h\le h^2+8\Delta+2\le3h^2+11t\Delta$. This
recovers \eqref{band:blocks} in both branches.

In the second case keep the same padded dimensions and
take $U=4N_*$, changing the arithmetic window to
$s=\lfloor\sqrt K\rfloor$. This integer is available by
binary search in $[0,K]$ for the last $z$ with $z^2\le K$.
The initial stack from the stationary refill has at most
$6(2r_0)+2\le16K$ nonzero coefficients per axis, and its
mass and extent meet the requirements of
Theorem~\ref{dc:wide} by Section~\ref{arx:old}. The initial
empty stack also meets them. Neither changing the trial
prices nor installing test rows changes a saved cell.
Use that theorem once at trial width $D$ of
Section~\ref{dc:probe}, with actual horizon $q=4D+2$
and cap $4D$ for the live gate tests. Here $D$ bounds
all the individual widths. Read those widths and find
their maximum $\Delta$. Clipping the vector to $\Delta$
takes one pass and gives the same vector as a measurement
at $\Delta$. From the same stationary index use the
theorem once more to commit that vector, with horizon
$q=2\Delta$ and no test rows. Neither invocation needs
a size bound on its horizon. With $K\le4M$ the ordinary
time of the two calls is at most
\[
   O_\delta\!\left(4N_*(4M)^{3/2+\delta}L(4N_*)^6\right),
\]
which covers both the scalar setup and the search for
the window size. The reader obtained for the committed
state has surcharge $O(L(N_*))$.

For the third case the exposed row and axis counts are
$O(M)$ and $O(N_*)$, respectively. At a period entry
each virtual leaf uses the axes of its own domain.
Subsequent reindexing retains the current axes with
consumed gate pairs deleted. The row bound of
Sections~\ref{band:middle} and~\ref{rs:perioddepth}
applies with the physical reversals of
Appendix~\ref{full:restore}. It includes temporary
labels. Each move unit starts by adding two to the
mate prices at the idle live singletons, in two passes
as in Section~\ref{ct:middle}. With duration two there
are at most two positive jumps. Even allowing a further
test for termination, the direct scan of
Section~\ref{dc:scan} and updates of the unmasked
table in Section~\ref{dc:moving} cost
$O((m+1)(n+1))$ per unit. This includes updating the
scalar companion stacks along with the full stacks,
using the same pushes and pops. To retain the input table
of a saved frame, one reference suffices. At a hidden
axis, to supply the view with markers stripped, one
can replay the levels above its marker. Their count is
at most $4u^2+\theta$ by Section~\ref{rs:perioddepth},
where $\theta<u^2+2$ is the new elapsed tick count.
Even reading these levels separately on every axis costs
only $\widetilde O(N_*(u^2+1))$.

Reset and apply the additional gate test of
Section~\ref{dc:probe}, another $O((m+1)(n+1))$
operations. The preserved tight-removal condition used
by that test is Proposition~\ref{rs:realtie}. No trial
rows or doubling search are used. The site and cut scans
still fit the scalar setup bound. Thus the numerical
unit including its arrival test costs
$\widetilde O(MN_*)$. These operations also cover a
zero-cap retry with no change of price. In the bounded
loop of Section~\ref{ct:middle} an arrival bit keeps the
state fixed on every remaining iteration. Even charging
the full unit price on each iteration through the
public cap truncated by the period clock gives a cost
$\widetilde O(N_*M(1+u^2))$ per call, since its loop
length is at most $\lceil u^2/2\rceil$.

In all three cases the input of a discarded trial can
be kept by retaining its prior array versions. The
ordinary times just computed and the read surcharges
are combined by Lemma~\ref{op:paced}. In particular an
old search or an incoming reader is not composed anew
down a chain of jump indices. The rates are now in
the notation of Section~\ref{sec:bands}.
\end{proof}

This completes the proof for the numerical part of a
movement. The data to remember at a boundary are the
actual price and contact arrays, branch records and
selections made in that movement. The decompositions,
formal series and all-support minima used to prove that
the arrays answer the right questions do not enter the
costed state.
\clearpage
\section{Finding the next event without traversing the intervening times}
\label{full:clock}

The stage scan used in Theorem~\ref{dc:wide} determines the
velocities for the next jump. We show how to use the edits
it reports on an ordered forest as in Section~\ref{dc:moving}.
The numerical table has to be ready before choosing the length of the
jump, but the edits due to opening a branch are only known
afterwards. This is the order in which the following algorithms
consume their inputs.

Write $m,n$ for the row and full dimensions of the movement,
including temporary pairs, before adding a source. For the table
give the source address $0$ and shift each other address $i$ to
$i+1$. The price clock lists the $m$ physical rows first and
the source last. Use $K,N$ with
\[
       m\le n,\qquad 20(m+1)\le K\le N,\qquad n+1\le N,
            \qquad s=\lfloor\sqrt K\rfloor.
\]
The table is padded to $K$ by $N$, with any trial rows fitting
after the first $m+1$ rows. Only the physical ranges of
Section~\ref{win:ranges} enter the clock. Write $J$ for the actual number
of positive jumps, $M_0$ for the initial positive record count of
Proposition~\ref{dc:count}, and $d$ for a bound on initial stack
depths. Count nonzero saved shear coefficients with multiplicity
over all initial stacks, writing $I_0$ for the total. In this
count take only slots strictly below the initial heights. We
assume each axis has at most $16K$ such coefficients, as
verified for the long movement in Section~\ref{arx:old}.
No scan of all these slots is needed to supply the bound.
If needed, compute $s$ by testing successive squares until
the first one greater than $K$, in $O(K)$ work.

The clock needs only point operations and changes of velocity
on intervals. Its initialization receives the initial prices and
horizon. In each positive jump it receives the new velocities
as edits, a positive upper limit on the duration, and access to
the middle rectangle with its stage labels. It supplies one
duration and a list of ties. Neither $J$ nor any of the sizes
of future lists is supplied. If the horizon is zero no jump is
requested. The estimates up to the last corollary use the long
movement's $s$ above. The corollary, for a clock changing one velocity at a time,
also allows smaller window widths.

\subsection{Visiting the necessary numerical instructions}\label{ck:board}

A jump uses two passages of the program in
Section~\ref{dc:transfer}. On entry go from the old labels to
the stage labels and then apply the closing shears. Read the
resulting table at this point. On return apply the opening shears
and go from the stage labels to the next labels. Use $p$ for
the finer label map and $u$ for the stage map in either passage,
with $u(p(i))=u(i)$. The zero address labels itself. A passage
has two class runs, one for each side, of length $n+1$ each,
and a shear run of length $(m+1)+(n+1)$, in the order just given.
All six runs use the same original timestamp, the jump number
starting at zero. The counter of preceding set transfers continues
across runs, passages and jumps. We use local addresses starting
at zero in each run.

The inputs for a passage, besides the old board and counts, are
two lists in any order. One supplies an address and its label
after the passage for every address changing label. The other
supplies an address, source and field coefficient for every
nonzero shear. Entries may repeat or include unaffected addresses
if the values supplied are correct. The source of a nonzero
shear is just the stage label and can be read from that map.
All addresses in the lists are in $[0,n+1)$. We describe how
to realize this interface without providing either new dense
array.

\paragraph{Updating the counts.}
For a label map $p$ on $[0,n+1)$ keep three numbers per $r$,
\[
  \#\{i:p(i)=r\},\quad \#\{i\le m:p(i)=r\},
       \quad \sum_{i:p(i)=r,\ i\ne r}i .
\]
Initialize by one scan. On a replacement $a\to b$ at $i$,
change only the entries at $a,b$. For each of these two names
$r$ and each statistic with contribution $v(i,r)$, write
\[
       \text{old value}+{\bf1}_{b=r}v(i,r)
                          -{\bf1}_{a=r}v(i,r).
\]
Here the old map and the old statistics mean the ones just
before \emph{this occurrence}. Read $a$ there, use the two
old triples on the right and also write $b$ to the map.
The subtraction is nonnegative because the removed contribution
was present. If $a=b$, both writes at the one name restore
its old value. Induction gives the exact statistics even at
intermediate maps that need not be partitions. Repeated visits
supplying the same final value are harmless. The work is constant
per occurrence. Retain also the map and statistics from the
start of the passage. Apply this procedure from $p$ to $u$
on entry, and from $u$ to $p$ on return. In both cases
the two completed maps and their statistics are available
before any class or shear instruction of this passage runs.
Scatter the shear records by target into a fresh array with
a zero-coefficient default. The zero test gives the idle command
regardless of the source address, for both pair and large classes.
Unlisted positions require no scan.

The first statistic recognizes large classes (size greater
than two). The third supplies a second address only in the
pair rule, after verifying that $r$ represents a fine class
of size two. Then the sum has exactly one summand. It agrees
with the last nonrepresentative found by the dense scan. For a
larger class this sum need not even be a valid address. It
remains bounded by $n(n+1)/2$ and there is no decoding of
a set from an integer. In a finer class with root $r$ the row set lies inside that of its
parent. Thus if both have root $r$, equality of the row
counts decides whether the finer class contains every parental
row. Together with largeness of the finer class this is the test
for retaining the pivot. The tests for set and pair transfers in
Section~\ref{dc:transfer} therefore take constant time per
candidate before constructing a mask. For a whole transfer whose
pivot is in range, form the actual mask by testing every address
of the indicated side. It is charged to this very transfer.
To compute a nonzero scalar instruction at an axis, read the
size of its class at the stage label. Use a shear for a large class and the
two-by-two mix with rows $(1,v),(0,1)$ on the ordered axes
(target, source) for a pair. The latter has the same effect
even if the pair has previously reversed its two roles.

\paragraph{The candidate lists.}
At each listed label position $i$ put both $p(i)$ and $u(i)$
into the candidate list for each class run. An absent name $r$
has the same preimage in both completed maps, since all differing
positions are listed. If it is a representative in either map
it is one in both. A large unchanged class is retained on return
and keeps its representative on entry. An unchanged small class
does not cross the size threshold. Thus no transfer can be missed.

At each listed shear position $i$ put $i$ and $(m+1)+i$ into
the list for the concatenated shear run. The latter covers its
column operation. If $i\le m$, the former covers its row operation.
If $i>m$, this extra candidate lies in the column part of the
run and we test the instruction at its \emph{actual} address
$i-(m+1)$. All missing scalar instructions are idle.

For each nonempty run include slot zero and the in-range
successor of every candidate, besides the candidates themselves.
Indeed at adjacent slots with the same original time the capped
time can change only if the first slot made a set transfer.
This proves coverage of all window changes, including the one at
the start of a run. Replace an out-of-range successor by another
zero. For $b$ candidate occurrences this gives $2b+1$ addresses.
Suppress duplicates by first visits to a fresh default-false
array. For a run of length $l$ sort the remaining addresses by
$L(l)+1$ stable binary passes as in Section~\ref{op:basic}.
Every key is less than $l<2^{L(l)+1}$. Since $l\le2N$, this
costs $O((1+b)L(N))$ even for an empty input list.
Form and test the instructions at the resulting
addresses in order. No list for the complement is built. By
Section~\ref{win:sample} the program has the precise intermediate
and returned states, including the counters for the next run.
In particular later edits can depend on answers about the
intermediate state.

\begin{lemma}\label{ck:edits}
Over the whole movement the number of changed labels and nonzero
shears on the two passages together is $O(KN+M_0+I_0)$.
The total number of slots that must use the numerical table,
including window changes, is $O(KN)$.
\end{lemma}
\begin{proof}
Write $G_*=n(16m+16)$ and count actual changes once, irrespective
of repeated inputs. An incoming label change is in a hot group
with a new pivot for the axis. A nonzero closing coefficient occurs
at a hot nonpivot
at the price of its pivot. Each therefore has the strict gauge
gain of Proposition~\ref{dc:count}, allowing two charges per
gained unit. This also covers the first jump from zero gauges.
For subsequent jumps an axis already hot had its preceding
stage label at the new left boundary, since it did not open.
An axis previously cold had gauge zero. Thus each of the two
counts separately is at most $G_*$.

In the stacks count the currently stored nonzero shear entries.
A push adds at most the number of nonzero closing coefficients,
an extension adds none, and a nonzero opening coefficient spends
a stored one. Simultaneous openings concern disjoint parts. The
number of nonzero opening coefficients is consequently at most
$I_0$ plus the number of nonzero closing coefficients.

For returning labels, consider a large parent that does not
retain its pivot. Its column set transfer is issued even if
its pivot is beyond the row side. Charge all changed members
of such a parent at most $n+1$ units to that transfer. If a
large parent retains its pivot, the retained large child contains
all its rows. Every other child is small, since a large part has
a row. Thus each changed member in this case leaves a large
cold class for a small one. While cold its class can only split,
and once hot it can never make such a return. This charges
each axis at most once. Finally a small parent can change a
label only on opening. Charge at most two members to the
opening record itself. It belongs to the initial forest since
no newly created record opens by Corollary~\ref{dc:hot}.
Each can open only once. This accounts for at most $2M_0$
changes, including at the last jump when there may be no new
stage. The argument allows an exchange of representatives on
the same pair.

By Proposition~\ref{dc:files} there are at most $K$ set transfers
and $2K+2N$ pair transfers. Hence the number of edits is bounded by
\[
             3G_*+I_0+K(n+1)+n+2M_0.
\]
At most two scalar instructions per nonzero coefficient have to
act. There are at most $\lfloor K/s\rfloor$ changes of window
by Section~\ref{win:sample}. Thus the count of required slots
is at most
\[
             K+2K+2N+2(2G_*+I_0)+\lfloor K/s\rfloor .
\]
Use $I_0\le16Kn$, $20(m+1)\le K$ and $n+1\le N$.
In particular the $M_0$ term for changes on small pairs pays
for inspection of positions, with no need for $M_0$ numerical
updates.
\end{proof}

For exact lists a changed label yields at most two names in
each of two class runs. A nonzero coefficient gives two
candidates in one shear run. The successors at most double
this total, and there are six run starts per jump. Thus even
before deduplication the number of proposed visits is at
most eight times the edit count plus $6J$.
By $J\le2M_0+n(16m+23)+1$ the total list work is
$O((KN+M_0)L(N))$. The cost of constructing whole masks is at
most $O(KN)$, since there are at most $K$ such transfers and
each mask has length at most $N$. Apply Section~\ref{win:sample}
with $W'=N$ to all runs together. Including initialization and
the last settlement, numerical maintenance thus costs
\begin{equation}\label{eq:boardall}
               O\!\left((K^{3/2+\delta}N+M_0)L(N)\right).
\end{equation}
If extra or repeated addresses are supplied, add $O(L(N))$ per extra occurrence for the list
work. A list filter that tests the final value can remove
zero shears and unchanged labels. Structural size estimates for
the generation of the lists are proved in Section~\ref{dc:timeline}.
Estimate \eqref{eq:boardall} concerns applying them.
\subsection{One order for all the changes of velocity}\label{ck:order}

The clock has a row list of length $m+1$ and a second list of
length $n$ for all original axes. We keep the first list in its
given order. The second is permuted once. This lets a single
range operation handle many axes on which the velocity changes
between $0$ and $1$. Entering or leaving velocity $-1$ requires
a different operation whose total cost we will bound separately.

\paragraph{Ordering by a common prefix.}
At the start of the movement associate a word to each axis
$i<n$, with the original numbering from zero.
Letter zero is its current pivot. Reading the saved records from
the top down, append the pivot of the child containing $i$ for
each descent. A word with $b$ saved records thus has positions
$0,\ldots,b$. There is no need to write it out. At depth
$a>0$ with $a\le b$ read the saved child pivot in slot $b-a$,
numbering saved records from zero at the bottom. Equality
of a letter at a specified depth where
both words are defined implies equality of all earlier letters.
Indeed, at each depth the extant nodes are disjoint, each letter
is an axis in its node, and the parent is unique. Induction from
the root shows also that a node with pivot $r$ at depth $a$
consists of exactly the axes whose word has letter $r$ at $a$.
A repeated pivot on a unary chain therefore causes no ambiguity.

For every $i$ and each row $j<m$ find the length of the common
prefix. The depths where both letters are present and equal
form an initial segment, by the preceding property. Bisect for
the first depth outside this segment, using the length of the
first word as a failing sentinel. A test reads at most two
heights and two pivot fields. Depth zero can already fail,
and complete agreement through the shorter word gives exactly
its length. Select a row $j_i$ giving maximum length $l_i$,
taking the last maximum in the scan. Use $(j_i,l_i)=(0,0)$
when there are no rows, with no access to a row at zero.
Here $b_i$ denotes a fixed bucket number, distinct from the
changing record count in Proposition~\ref{dc:count}. Set
\[
       b_i=\begin{cases}
             i & i<m,\\
             m+j_i & i\ge m
           \end{cases}.
\]
Stably sort first by $l_i$ and then by $b_i$, beginning in
physical order. Write $\pi(k)$ for the physical axis at
position $k$ and $\rho(i)$ for the position of $i$. A single
scan tabulates one permutation from the other. If $d$ is
not supplied, find the maximum of the initial heights in one
scan, taking zero for an empty list. The key bounds are
$l_i\le d+1$ and $b_i\le 2m$. With one table of $m$ lengths
at a time, the $mn$ bisections, the maximum scans and the two
counting sorts with those bounds cost
\[
                 O((m+1)(n+1)L(d+1)+d)
\]
at unit read prices. Each depth inquiry uses the entry stack
indexed at the original physical axis. A surcharge on these
reads is accounted for in Appendix~\ref{full:execution}.

The row positions are unchanged, each in a bucket of its own. Within each bucket a node meeting the row
side occupies a suffix, possibly empty. In fact if $i$ belongs
to such a node at depth $a$, the common length with some row is
at least $a+1$. Its chosen row is thus in the node. Any later
axis in the same nonsingleton bucket has that same chosen row
and at least as large a common length, so belongs to the node.

As long as an axis is cold, its current group is a node of this
initial forest. Indeed a cold group of the stage is a single
old part with its old pivot. Between jumps that part can change
its remaining length or open. More explicitly, after $a$
openings on the path of an axis of initial height $b$ that
stays cold, its current height is $b-a$ and its pivot is
letter $a$ of the original word. A change of length leaves
both quantities alone. At an opening the top saved slot is
$b-a-1$, giving precisely letter $a+1$. An opening leaves
all lower slots intact. This proves the assertion by induction,
since no hot axis becomes cold. The argument applies to
simultaneous openings and chains whose domains coincide.
Consequently the members of
\emph{all} level-one groups meeting the rows together occupy
a suffix within each bucket. They are a union of suffixes
there.

\paragraph{Compressing the velocity commands.}
For each list compare the new velocity $v$ to the previous one
$u$ (zero initially). Use the pair $(0,0)$ if $u=v$, otherwise
$(u,v)$. A pair is passive if neither member is $-1$.
Start an interval at position zero when present, whenever this
encoded pair differs from the preceding one, and at every
nonpassive position. Append the list length as a sentinel.
Every interval with a nonpassive instruction is a singleton.
Indeed the next position, if present, starts a new interval
by difference or by nonpassivity. Only an unchanged pair
maps to $(0,0)$. An interval with that code may contain
different velocities, even $-1$. For consecutive starts
$h<k$ (including the end
sentinel as $k$), read the two actual velocities at $h$.
If equal, specify the empty write range $[h,h)$. Otherwise
specify $[h,k)$ and the new velocity at $h$. In this case
the actual pair is fixed throughout the interval. A change
in whether the position falls is flagged precisely for a
nonpassive pair, with $k=h+1$. Execute the row list first
and then the permuted list, in increasing order of the starts.

This is a specification of the starts. The sparse procedure in
Section~\ref{dc:rates} finds precisely these starts at the costs given
there. In particular it can use searches at changes of the
monotone code below and local tests near edited indices. It
does not have to generate the exceptional sets in the following
count, or read all $n$ positions at every jump.

\begin{lemma}\label{ck:runs}
On both lists together there are at most
$256(m+1)(M_0+n+1)$ intervals over the entire movement.
\end{lemma}
\begin{proof}
For a single stage let $\theta_i$ be one if $i$ is in a
level-one group with a row and zero otherwise. The code
$2b_i+\theta_i$ is nondecreasing in the fixed order by the
suffix property, and is at most $4m+1$. At two consecutive
stages use primes for the later quantities. Then
$(2b_i+\theta_i)+(2b_i+\theta'_i)$ is nondecreasing from
at least zero to at most $8m+2$. On an interval where the sum
is constant both codes are constant, hence so is the pair of
indicators. Write $D=\sum_i d_i$ and $G=\sum_i g_i$ for the
two sums of Proposition~\ref{dc:count}. Allow as exceptions
the following axes.
\begin{enumerate}
\item The pivots of groups meeting a row at either stage, at
most $2m$.
\item At either stage, the members of level-one groups with
no row whose pivot $r$ satisfies $d'_r<d_r$. These groups have
at most two members, so there are at most $4(D-D')$ exceptions
of this type.
\item Newly hot axes and previously hot axes changing velocity.
Their number is at most $G'-G$ since a velocity change in a
hot group changes pivot status.
\end{enumerate}
Outside the exceptional set the encoded velocity pair equals
the encoding of $(\theta_i,\theta'_i)$, so is passive.
To see this, an axis hot at the second stage must
already have been hot at the same velocity, giving no operation.
It suffices now to consider an axis cold at both stages.
The velocity is zero at level zero. At level one in a group
with a row this axis is a nonpivot with velocity one. Hence
it can disagree with the indicator only at level one in a
group without a row.

If the axis was in such a group at the first stage, with
pivot $r$, then $d'_r=d_r$. Hence the group did not open
and remains at level one while cold. If the axis is in
such a group at the second stage, its pivot must already
have been a level-one pivot. Indeed for this pivot $r$
let $b$ count the positive records
on its former stack having pivot $r$. It can have acquired no
new records while cold. If it had not been a level-one pivot,
$d_r=2b+1$ would therefore have decreased to at most $2b$.
The new group is contained in the old group of $r$. An opening
there would have decreased $d_r$, so the groups and their
pivots agree. In either case both
the true velocities and the two indicators separately agree.

There are at most $8m+3$ first positions of distinct code
values. Elsewhere a start requires an exception at that position
or at its predecessor. Indeed two consecutive nonexceptions
with equal code would have the same passive encoded pair.
Thus each exception adds at most two starts.
Add $m+1$ for the row list. The
combined bound per transition is
\[
       13m+4+8(D-D')+2(G'-G).
\]
If the coarse potential $B$ of Proposition~\ref{dc:count}
is unchanged, the two lists instead have at most two starts
in all, since the entire stage stays fixed. There are at most
$2M_0+7n$ strict decreases of $B$, with $D\le2M_0+n$
initially and $G\le n(16m+16)$ throughout. The first lists
use at most $n+m+1$ intervals. A bound including empty histories
is therefore
\begin{align*}
       n+m+1+2J &+(13m+4)(2M_0+7n)\\
                 &+8(2M_0+n)+2n(16m+16).
\end{align*}
Substituting $J\le2M_0+n(16m+23)+1$ gives
\[
       (26m+28)M_0+(155m+115)n+m+3
          \le 256(m+1)(M_0+n+1).
\]
\end{proof}

\subsection{How often an axis starts falling}\label{ck:starts}

Each time a position enters or leaves a fall we will visit the
opposite list. We therefore need separate counts of these
transitions on the two lists. Here a falling interval runs
over consecutive jumps at one position. The preceding command
intervals run over consecutive positions in one jump.

\begin{lemma}\label{ck:fall}
In any prefix of a movement at most $18m$ maximal falling
intervals start on physical rows and at most $18n$ on all
physical axes. The source adds at most one row interval.
On either list the number of exits is at most the number
of starts.
\end{lemma}
\begin{proof}
Apply the first bound of Lemma~\ref{dc:activity} to the given
prefix, once with the row marks and once with all axes marked.
Its interruptions are charged between consecutive jumps,
so the proof applies to the prefix even when the last jump
has no successor in it.
For each physical axis its position on the second list is fixed
by $\rho$, and in the row list each row keeps its index.
The initial velocities are zero. At a change of falling status
the cut rule gives a singleton with the transition flag. If
a position keeps falling, even on becoming hot, the encoded
pair is $(0,0)$ and it makes no such transition. Thus the
flagged entries into a fall correspond bijectively to these
starts on each list. The source falls on every jump. Finally
an exit at a position requires an earlier start there, with
no other exit between them.
\end{proof}
\subsection{Directed registrations and a tree of target scores}
\label{ck:alarm}

Put a directed registration system in each orientation of the
two lists. In one, the potential senders are rows, including
the source, and the targets are all $n$ axes. In the other,
exchange their roles. A physical row can consequently occur on
both lists. The copies have separate addresses, with the same
price and velocity when a time query starts. A directed address
specifies the system, target position and sender position, all
in the list orders just constructed. The all-axis position of
axis $i$ is $\rho(i)$.

Let $T$ be the original horizon and $t$ the elapsed time, with
$0\le t\le T$.
Take the sum of the two initial maximum absolute prices
(zero for an empty list), and add $2T+1$ to obtain $E$.
Find the maxima by scalar scans. For price $x$ at a falling
sender store the reversed intercept
\[
                  k=E-(t+x).
\]
For target price $y$ and velocity $v$ let
\[
             P=t-y,\qquad \lambda=1-v\in\{0,1,2\}.
\]
The key $k$ is constant throughout the uninterrupted fall.
During a jump of length $a$, $P$ increases by $\lambda a$.
For a price $z$ initially $z_0$ we have $|z-z_0|\le t$,
so $t\pm z\le |z_0|+2t$. In particular
\[
       k>0,\qquad E-P>2(T-t),\qquad E-(P+k)=x+y.
\]
Only the inequalities use the margin. The last is an exact
identity for a registered pair. Thus converting $E-(t+x)$
to a nonnegative integer at activation preserves its value and
cannot produce the missing key zero. A key represents one
reversed intercept. We use it for scalar comparisons and
arithmetic, never as an address. No bound in terms of the
magnitude of $T$ or of a price enters the tree heights.

For every target keep a maximum tournament of sender keys,
with zero for a missing registration. Maintain the following
two invariants on physical addresses before a query and after
completing the associated jump.
\begin{enumerate}
\item A positive key belongs to a falling sender, with the
correct intercept.
\item For a falling sender with $x+y>0$ the key at this target
is positive.
\end{enumerate}
Keys for sums that have become nonpositive need not be removed
immediately. Initially both lists are at rest with all keys
zero. A flagged singleton of Section~\ref{ck:order} changes a
sender's falling status. Read that sender's price from the
record where it is a target in the other system, as $t-P$.
If it enters a fall, use this price to compute $k$. If it leaves
one, use zero for the replacement key. Set its target slope in
the other system, leaving its progress fixed. Then put the
replacement key at \emph{every} target of this sender's system,
including padding. An interval of changed passive velocities
changes only the target slopes in the other system, and an
empty write range changes no velocity.

These commands preserve prices. For a sender whose falling
status does not change, the set of pairs for which a key is
required consequently stays the same even if the \emph{target}
changes speed. For a sender whose status changes the sweep
replaces all its keys, meeting both requirements directly.
This is a prefix induction on complete commands of the two lists. A row's two
copies can have different speeds during their execution, but
no time elapses and no event is selected until both lists have
finished. Their prices and speeds therefore agree at every
query. The time advance below preserves this agreement.

\paragraph{Sender keys.}
For $a>0$ senders use tournament positions $a,\ldots,2a-1$
as leaves. Put sender $i$ at $a+i$. Internal nodes $j$ with
$1\le j<a$ store the maximum of their children $2j,2j+1$.
Initially use a single all-zero array as the default tournament
in the array indexed by targets. A change at one target writes
back the updated reference at just that target, leaving all
other versions untouched. Thus initialization requires no
scan over pairs. After a point replacement follow parents,
recomputing maxima from the two children. All
off-path subtrees are unchanged, so induction gives the maximum
at position one. Descend to the child with the larger value,
choosing the left one on a tie. Every position visited has
this same maximum. Subtract $a$ from the leaf position to get
an attaining sender.

Use $L(2a)$ iterations each way. On ascent take the integer
half of the current position, keeping position zero fixed with
value zero. On descent stay at a leaf once reached. Indeed
$2^{L(2a)}>a$ and $2a-1<2^{L(2a)+1}$, so ascent from any leaf
reaches position one or has already passed it, and descent
from one, at least doubling until a leaf, has finished. Computing
the loop length and either traversal cost $O(L(a))$. For
$a=0$ the maximum is zero and we never use a winning address
to access a pair.

\paragraph{Target scores.}
Let $H$ be the tournament maximum at a target. Its record for
the range tree is
\[
                (\text{target address},\lambda,P+H).
\]
A point edit in the tournament adds the difference of new and
old maxima to the last field. With $b$ physical targets pad
to $w_0=2^{L(b)+1}$ leaves, independently in the two
orientations. By definition $b<w_0\le2(b+2)$. For padding
use slope zero and progress zero. Its tournament can later have
positive keys. Its slope stays zero since velocity edits are
confined to physical positions. Its progress therefore stays
zero under all advances, so the margin $E-P>2(T-t)$ holds
also at each padded leaf.

At every node store a summary for each of the three slopes,
including slope zero. The flag is set exactly when the class
is nonempty. For each present class store one of its
records attaining the maximum score in that class for the
node's interval. To combine two summaries of a class, ignore
absent entries and use the larger score, choosing the right
operand on a tie. This combines the summaries of two children.
The operations on all records in an interval have the form
\[
         (j,l,z)\longmapsto(j,\phi(l),z+\xi_l)
\]
where $\phi$ is the identity or constant and $\xi$ has three
entries. An advance of time by $h$ has $\phi$ the identity
and $\xi=(0,h,2h)$. Setting a slope uses a constant $\phi$
and zero increments. Shifting one target score uses the
identity and the same increment for all three slopes on one
leaf. At initialization a point can also be forced to a given
record.

To update a summary apply the instruction only to the present
winners. Group the results by their new slopes. Within each
group combine them by the preceding score rule, giving later
old slopes priority on ties in the order $0,1,2$. Indeed
every record of an old slope goes to the same new slope and
has the same increment. Its old winner remains at least as
good as any member of the old class. Thus each new nonempty
class has a winning record among these candidates, even when
different slopes coalesce. A forced value is handled directly.
The choice among ties is deterministic. It suffices that the
chosen record attains the maximum.

A node awaiting propagation holds a single composite instruction.
If
$(\phi,\xi)$ follows $(\psi,\eta)$, the result has map
$\phi\circ\psi$ and increments $\eta_l+\xi_{\psi(l)}$.
A later forced record overrides all earlier instructions, and
an earlier forced record simply undergoes the later operation.
This proves closure with constant record length.

\paragraph{Deferred operations and their cost.}
At a leaf the summary gives its single record. At an internal
node the represented records are those represented by the
children followed by the node's pending instruction. Its own
summary already includes that instruction. Thus summaries
below a node need not include the pending instructions of
their ancestors. At the root the represented records are
current. Applying an instruction to a whole node updates its
summary as just proved and composes the new instruction
\emph{after} the one held there.

Store each complete subtree contiguously, root first, then
left and right. Starting the root at position zero, a subtree
with $w$ leaves starting at $p$ occupies $2w-1$ positions by
induction. At $w>1$ the child starts are $p+1,p+w$. Their
widths are $w/2$. Store the initial depth $L(b)+1$ and width
$w_0$, computed once by halving and doubling loops, and
carry the current width in each recursive call.

To edit $[h,k)$ in a node covering $[c,c+w)$ test whether
$h$ or $k$ lies strictly between $c$ and $c+w$. If neither
does, membership is constant, so apply the instruction to
the node if $h\le c<k$ and otherwise leave it alone.
This includes every leaf. Otherwise propagate the pending
instruction to both children. Recurse on the left, then on
the right with the resulting array. Replace the parent by
the merge of their summaries and the identity instruction.
The child regions are disjoint, and propagation gives exactly
the two halves of the old records. Hence induction on the
height proves the invariant after the edit. At each depth at
most two nodes contain an endpoint strictly inside. Only these
can generate child calls, at most four per depth. This gives
$O(1+L(b))$ work even for $h=k$. Apply the procedure also
to the empty write ranges in
Section~\ref{ck:order}. Their represented records do not
change. The summary invariant requires an attaining record
for each nonempty class. To reproduce the order of choices
even in a tie, use the stated propagation and merge rules
on these calls as well.

A point read follows one path without writes. Starting with the
leaf, apply ancestor instructions on the way back up. This is
their chronological order by the invariant. From the resulting
score subtract the current tournament maximum $H$ to obtain
$P$. For a slope assignment to one position we may skip
the edit when this read gives the requested slope already.
Charge the read including this case. Time advance uses just
one instruction at each root. No step of a read or an edit
explores the history of a composed instruction.

Initially use a constant default with the summary of the
record $(0,0,0)$ and identity instruction at each node.
This represents the same record at all leaves. Force each leaf
in turn to its own address, with slope one and $P=-y$ on the
real list and the stated defaults on the padding. The work for
both systems is $O((m+n+1)L(N))$. For each change of falling
status, the price read and slope assignment cost $O(L(N))$.
The $w_0$ replacements each require one tournament edit
and one score shift, giving $O((b+1)L(N))$ in total. Every
other interval command costs $O(L(N))$. The flag, slope,
address and score are distinct scalar fields throughout.
\subsection{The chronological scan and all ties}\label{ck:contact}

The remaining horizon $T-t$ is positive when the clock is
called. Take its minimum with the positive lengths of the
exposed level-one parts, the parts shortening at unit speed.
A flat part supplies no length limit. This gives the
independent deadline $0<H_0\le T-t$, supplied by the length
maintenance in Section~\ref{dc:timeline}. Start the clock scan
with doubled limit $D=2H_0$. Keep the table after the entering
shears, its stage labels and the velocities fixed throughout
the scan. No opening has yet been applied.

For a target of slope $l>0$ and score $z=P+H$, its proposal is
$2(E-z)$ for $l=1$ and $E-z$ for $l=2$. Indeed for any
registration of key $k$ at this target the price sum after
an additional time $h$ is
\[
             E-(P+k)-lh .
\]
Its signed doubled time to equality is $2(E-(P+k))/l$.
The two cases above implement this without a division. For $H=0$ both
possible proposals exceed $D$ by the safety margin. For $H>0$
the proposal is the least doubled time over the registered
senders to this target, attained by the tournament winner.
For fixed slope the proposal decreases with score. At each
root use the smaller of the proposals from
the attaining records of slopes one and two, ignoring missing
records and preferring slope one on ties. Compare the two
orientations in turn, preferring the row-sender orientation on
ties. If both slopes are missing, that orientation has no
proposal. A winner at most $D$ therefore refers to a positive
registration with a physical target and a valid sender,
including the possible source. Padding has slope zero.
There is no division by zero for this slope. The price sum
at a falling sender and a target of slope zero stays constant.

Repeat the following loop.
\begin{enumerate}
\item If there is no proposal or the least one exceeds $D$,
stop. Otherwise take a winning directed address and its proposal
$e$. Save them for the return and remove exactly this key by
a point change.
\item If $e\le0$ go to the next iteration without changing
$D$ or reading a table cell. For $e>0$, let $j$ be the row-list
position and $k'$ the all-axis position. In the row-sender
orientation the stored target and sender are $(k',j)$, and in
the other they are $(j,k')$. Check $j<m+1$ and $k'<n$ before
the cell read, treating a failed check as zero. For a valid
pair put $i=\pi(k')$. Use table addresses $j+1$ for $j<m$,
zero for $j=m$, and $i+1$ on the second side. Read the corresponding
exposed cell of the intermediate table, treating it as zero
for equal stage labels. If the tested cell is nonzero set $D=e$.
\end{enumerate}
The row copy of the source has its own label, so its tests
read its transformed contact row. On physical rows the only
possible difference in ordering the two axes is a sign, since
the transformed contact form is alternating. This has no effect
on the zero test. Every nonzero physical contact between distinct
owners meets the row side. By Section~\ref{win:ranges} this
therefore implements the physical test of Section~\ref{dc:moving}.
Only a positive proposal whose cell passes the nonzero test
can cause a reduction of $D$.

\begin{proposition}\label{ck:result}
The returned $D$ is positive and even. The correct jump is
$a=D/2$. Pop the stack, retaining precisely the records whose
proposal is the \emph{final} $D$. In the resulting list for
this jump, restore original axis numbers, keeping the direction
bits. All directed addresses are distinct. Ignoring direction,
a pair $(j,i)$ with $0\le j\le m,\ 0\le i<n$ occurs if and only
if its two prices and velocities at the start satisfy
\begin{equation}\label{eq:alarmhits}
         x+y>0,\qquad u+v<0,\qquad x+y+a(u+v)=0 .
\end{equation}
For such a pair exactly the directions with a falling sender
occur. This includes zero cells and pairs with a common owner.
After advancing the prices the two registration invariants
hold again.
\end{proposition}
\begin{proof}
Each iteration deletes a positive key and no key is added,
so the scan terminates. Prices, velocities and all other keys
are fixed. Each remaining registration with positive target
slope therefore has its original proposal even if it is not
currently a winner. Removing the global minimum one at a time
gives a nondecreasing sequence of proposals. Every tightening
uses a positive proposal and can only lower $D$. In fact every
removed proposal is at most the final $D$. It was at most
the limit when removed, and any later tightening uses a
proposal no smaller than this one. At termination all
remaining positive-slope registrations have proposal strictly
greater than $D$.
Each positive proposal passing the nonzero test was either
removed, making $D$ at most that proposal, or is among these
remaining values. Conversely $D$ starts at $2H_0$ and can
be replaced only by a positive proposal passing the test.
This proves that $D$ is the minimum of $2H_0$ and all such
proposals from the initial registrations of this jump.

Every decreasing pair has at least one falling endpoint, and
the opposite slope is positive in the orientation with this
endpoint as sender. For a positive price sum the registration
is present by the second invariant. Conversely every positive
proposal of a registration is the doubled time to equality for
such a pair. Nonzero decreasing contacts tested by the movement
have strictly positive initial sum, by Theorem~\ref{dc:motion}.
Consequently the minimum is exactly twice the duration there.
If both endpoints fall, their initial prices in the jump
have the parity of the source, so $x+y$ is even, including
for a zero cell. For the remaining decreasing pairs the
proposal is twice an integer. Positivity follows from
$H_0>0$ and the strict test in the loop.

For \eqref{eq:alarmhits}, in a direction with a falling sender
we have $u+v=-l$. Thus a pair satisfying the three conditions
has positive slope $l$ at the target, was registered and had
proposal $2(x+y)/l=2a$. It was removed in every such direction
and is kept on return, including when $2H_0$ itself was the
final limit. Conversely every kept record satisfies those three
conditions. A directed registration can be taken only once,
and bijectivity of $\pi$ preserves this distinctness. Row and
all-axis positions are separate even at $j=i<m$. The two
directions of such a diagonal pair are distinct and its cell
cannot tighten $D$. Also $j=m$ always denotes the source even
when an axis $i=m$ exists. Equalities persisting from time zero
of this jump do not enter the list.

For each deleted registration we had $2(x+y)=l\,e$ with
$l>0$ and $e\le D=2a$. Thus $x+y-l\,a\le0$ at the end.
A sum at a falling sender cannot increase, since every target
has speed at most one. Every pair with such a sender and
positive sum at the end therefore had positive sum at the
start and retained its key. Its intercept is unchanged.
The lazy time advance described above gives the exact new progress
at each target, proving both invariants. This argument also
allows a zero cell to become nonzero later, since no strictly
future proposal has been deleted.
\end{proof}

\paragraph{Executing the loop.}
One needs no prior count of the deletions. Let $w_R,w_C$ be
the respective padded lengths of the row and all-axis lists
when used as targets. There are at most
\[
          (m+1)w_C+n w_R\le 2(w_R+w_C)(m+1+n)
\]
positive keys, including those at slope zero. Use the
right-hand side, computed by index arithmetic, as remaining
depth for the divide operation of Section~\ref{op:basic}.
Each continuation deletes one key, so at depth zero the
stopping condition is automatic. At positive depth test for a
winning proposal at most $D$ and request zero or one child.
In the stop case return the current limit, both current trees
with their tournaments, and an empty list. In the other
case pass the edited trees and new limit to the child with
the unchanged table and routing arrays. Retain handles to the
old versions at the caller. From those versions the same
deterministic choice gives back $e$ and its address on return.
Keep the limit and trees returned by the child. Append that
address to the child's list precisely if $e$ equals the returned
limit. This uses one write at the current list length and an
increment. Thus the list has reverse extraction order. A final
pass translates each all-axis position by $\pi$.

Induction on the actual deletion count proves agreement with
the loop, including the order of the output list. If $c$ keys
are deleted there are $c$ such child calls and a single stop,
even if the depth bound is much larger. Per call there are
a constant number of selections and edits costing $O(L(N))$
each, at most one table test costing $O(s)$, and constant work
on handles and the list. The cell test uses the individual
read of Section~\ref{win:board}. No table with a deferred
reader needs to be exported by this test. This count includes
finding senders for the root offers even on an unsuccessful
test. The return translation costs $O(1+c)$. If the duration
and the updated state are obtained by two evaluations of the
scan on the same input versions, charge both. They make the
same deterministic choices and the time increases by at most
a constant factor. Both use the bank versions from before the
scan. Only one resulting state and one list are retained.

\begin{theorem}\label{ck:joint}
For a movement as specified in Appendix~\ref{full:clock},
supply the successive label and scalar edits, interval commands
and deadlines of its stages. The table and clock together
return entry access to the actual intermediate rectangles,
the durations, all directed equalities of Proposition~\ref{ck:result}
and the resulting price and table states. Access is by the stored
representations. A point price is available in $O(L(N))$ from
its progress record and a current numerical cell in $O(s)$.
Additional inspections are charged individually.
With exact lists of changes, the time at ordinary read prices is
\begin{align}
 O\big(& (K^{3/2+\delta}N+M_0)L(N)
       +KN(L(N)+L(d+1))+d \nonumber\\
      &+\big((KN+J)s+(m+1)M_0\big)L(N)\big).
 \label{eq:clockall}
\end{align}
There are at most $1728KN$ reported directed records in total.
\end{theorem}
\begin{proof}
The number of times a sender is activated is at most
$18(m+1)$ on the row list and $18n$ on the other list by
Lemma~\ref{ck:fall}. Deactivations cannot exceed activations
in either list, starting at rest. Thus the number of key
positions visited on both kinds of transition, counting padding,
is at most
\[
  36(m+1)\,2(n+2)+36n\,2(m+3)\le1728 KN .
\]
For this inequality use $m+1\le K$, $m+3\le3K$,
$n\le N$ and $n+2\le2N$. Between two successive deletions
of a key position there must have been a new registration
at that position. The initial keys were zero and only the
activation visits create positive keys. This proves the
deletion bound, hence also the output bound.

Summing the loop cost over $J$ calls to the clock, with
one terminal step per call, gives
$O((KN+J)(s+L(N)))$, hence $O((KN+J)sL(N))$. There is no
additional factor for the number of other keys a winner
has defeated. By Lemma~\ref{ck:runs} and the key visit
bound, the velocity commands and registrations cost
$O(((m+1)M_0+KN)L(N))$. Add the initial ordering and
allocation and \eqref{eq:boardall} to obtain the stated cost.

Finally, starting from the given sparse input, form the
permutation and its inverse, the two table address maps, the
initial counts, the window state and the two systems at rest.
The permuted price list is obtained by one read per position.
Only the labels change in the routing data of the table.
At each jump use the forward edits and the two interval
lists, then query the clock. The middle table has exactly
the labels of the stage whose rates were just installed.
Return access to this table, the duration and the physical
list of equalities. Only now consume the reverse edits.
By Proposition~\ref{ck:result} the clock has advanced prices by
that same duration at the installed rates. Opening a part
changes the representation but preserves these physical prices.
By the prefix equality of Section~\ref{ck:board} the table is
ready at the new boundary. Thus induction gives the input state
of the next call. At zero horizon no velocity commands or
reports are needed. If $n=0$ and the horizon is positive,
there is just the source on the row list, with no physical
pair in either orientation. The empty scan returns the
remaining horizon and the list is empty.
The sparse stages used in Theorem~\ref{dc:wide}
can be inserted at exactly these points. Their list generation,
additional visits and any further accesses to the intermediate
table are charged there.
\end{proof}

For the long experiment $K\le N\le U$ and $M_0\le10U$.
We may use $d=M_0$, since each record on one initial stack
is counted at its own depth. Even $d\le10000UK$ suffices.
Indeed $L(d+1)=O(L(U))$ since $K\le U$, and Proposition~\ref{dc:count}
gives $J=O(KU)$. Use $s\le\sqrt K$ and
$(m+1)M_0\le10KU$ in \eqref{eq:clockall} to get
$O(UK^{3/2+\delta}L(U))$ before the additional access prices
of Appendix~\ref{full:execution}. In particular the bound
does not depend on the numerical distance between events.

\begin{corollary}[Single-position velocity commands]\label{ck:dense}
For any integer $1\le s\le\lfloor\sqrt K\rfloor$ suppose the
current table is supplied at read cost $O(s)$. Updating each of
the $m+1$ row velocities and each of the $n$ other velocities
separately at each jump, the clock takes
$O\bigl(sL(N)(KN+JN)\bigr)$ time. It reports at most $1728KN$
directed records altogether.
\end{corollary}
\begin{proof}
Use the original orders and an interval of length one in each
update. Compare the old and new falling flags even on an unchanged
entry. There are $J(m+1+n)$ such commands. Only an actual change
of the falling flag requires scanning the opposite list. The
activation argument in Lemma~\ref{dc:activity}, augmented
by at most one initial activation of the source, is independent
of the ordering and of $s$. The same $1728KN$ bound on key visits therefore
applies. So do the deletion and termination arguments in
Proposition~\ref{ck:result}. Each key operation costs $O(L(N))$,
with $O(s)$ for a table test when required. Summing and including
the initialization and the last test of every jump proves the
claim. This version does not use the sparse ordering of
Section~\ref{ck:order}.
\end{proof}
\clearpage
\section{Random access to the saved branches}\label{full:archive}

During a long movement it would be too expensive to copy every
new frame to every axis of its part. We give a representation
of the \emph{same arrays} as in the elementary push, resize and
pop algorithm. One index represents the state at entry. A second
one is constructed from the events of this movement. It is
important to account for the construction even though any
one subsequent call may inspect very few frames.

\subsection{Which length is in a saved cell}\label{arx:mem}

For a fixed axis $i$ write $\ell$ for the current length, $b$
for the current height, $j$ for the current pivot in the
owner array and $S$ for the prefix triple in its last saved cell,
taking $S=(0,0,0)$ when $b=0$. For a length $l$, pivot $a$
and coefficient $c$ put
\[
          D_i(l,a,c)=(l,{\bf1}_{i=a}l,c).
\]
The first two entries are ordinary counts and the third is a
field element. On creating a record of length $l$ with pivot
$a$, forward coefficient $c$ and data handle $Z$, the frame
written at slot $b$ is
\begin{equation}\label{arx:cell}
            (\ell,j,c,Z,\ S+D_i(\ell,j,c)).
\end{equation}
The height becomes $b+1$, the current length becomes $l$ and the
current pivot is $a$, possibly still $j$. The handle names the data at
formation. A resize changes only the current length in this
stack. For $b>0$ a pop takes the old length and old pivot from
slot $b-1$ and reduces $b$ by one, leaving the underlying array
unchanged. In particular, a slot with index at least the new
height can still contain a record.
Equation \eqref{arx:cell} saves the \emph{previous} length
and pivot together with the \emph{new} coefficient. Here
$c=\alpha_i$ in Section~\ref{dc:make}. Its contribution to
the incoming change of coordinates has sign minus, and
to the return at an opening has sign plus.

This convention gives all the sums needed in Section~\ref{rs:prepare}.
For $0\le r\le b$ let $S(r)$ be
the triple at slot $r-1$ if $r>0$, zero if $r=0$, even when a
pop left old data behind. Let $(l_r,h_r)$ be $(\ell,j)$
for $r=b$, and the first two fields of slot $r$ otherwise. Put
\[
                   V(r)=S(r)+D_i(l_r,h_r,0).
\]
For $1\le r\le b$ write $c_{r-1}$ for the coefficient at
slot $r-1$. Then
\[
                 V(r)-V(r-1)=D_i(l_r,h_r,c_{r-1}).
\]
Indeed the write stores $S(r-1)+D_i(l_{r-1},h_{r-1},c_{r-1})$.
A later push saves the then current $(l_r,h_r)$, a resize
affects only the visible length, and a pop restores exactly the
buried pair. Thus the identities hold throughout. In the
ordinary stack $l_0=0$ at its two-axis leaf, so $V(0)=0$.
From the current price $p_i$, removing the records above
height $r$ gives
\[
        p_i+V_1(b)-V_1(r)-2\bigl(V_2(b)-V_2(r)\bigr)
\]
by the two signs of the price change. At $r=0$ this is the
leaf-price formula of Section~\ref{dc:closed}. There is no
claim that the two individual leaf prices are fixed.

\paragraph{What a reference supplies.}
A full saved datum includes the dimensions, owner array, contact
array and source row. A projected datum replaces the
contact array by the default-zero array, retaining the other
fields. The missing record has zero scalars, zero dimensions
and default-zero arrays, so this projection leaves it unchanged.
The proof of Lemma~\ref{dc:uncut} shows exactly why this
projection suffices for a numerical move using the unmasked
table. Other uses, in particular reconstruction from formation
contacts, retain the full handle or use the simultaneous products
of Section~\ref{rs:contacts}. Giving a handle to an array
never evaluates its entries. Every subsequent numerical access
pays the price of its reader. Neither installed reader branches
on the contents of an opaque handle.

\subsection{The immutable entry index}\label{arx:old}

Use the postorder refill of Section~\ref{rs:rebuildsec}.
Write $w$ for its number of axes, $b_0$ for the number of
records and $v_0=0,\ldots,v_{c_0}=b_0$ for the boundaries
of its $c_0$ nonempty intervals of constant pivot. We use
absolute ordinals starting at zero. Subtract $v_k$ to get
local indices in interval $k$. Let $\lambda_s$ be the positive
length at ordinal $s$. Compute the two exclusive prefix sums
$P_{\mathbb Z}(o)$ and $P_{\mathbb N}(o)$ of these lengths for
$0\le o\le b_0$, one in the signed price arithmetic and one
in nonnegative counts. Both start at zero. Keeping them
separate needs just two additions per record.

Save a sample for axis $i<w$ at every boundary, including
the last. Its fields are the current pivot, price, height
$H_{ik}$, length and $V(H_{ik})$ through the visible record.
The initial sample has the base pivot and fee, height and
length zero, and triple zero. At boundary $k<c_0$ also
store the interval pivot $a$, the start $f_i$ of the
participating suffix $[f_i,v_{k+1})$, a possible correction
position $o_i$ and the deviation $\gamma_i$ from the pivot
unit vector there. The auxiliary fields depend on $k$. An absent suffix has
$f_i=v_{k+1}$. The replacement vector at a record of the
interval is the pivot unit vector plus the deviations for
that record. By \eqref{rs:refill} a given axis has at most
one nonzero deviation in its suffix. Thus at a participating
ordinal $s$ the saved coefficient is exactly
$\mathbf{1}_{s=o_i}\gamma_i$. For a sentinel outside the suffix
the value of $\gamma_i$ is immaterial. At the last boundary
only the sample itself is required for reading a stack.

For the prefix ending just before $o$, $v_k\le o\le v_{k+1}$,
use the sample unchanged if $o\le f_i$. Otherwise let
$\Delta_X=P_X(o)-P_X(f_i)$ in the two scalar types. Set the
pivot and length to $a,\lambda_{o-1}$, and increment height,
price and triple by
\[
   o-f_i,\qquad
   (2{\bf1}_{i=a}-1)\Delta_{\mathbb Z},\qquad
   \bigl(\Delta_{\mathbb N},{\bf1}_{i=a}\Delta_{\mathbb N},
                   {\bf1}_{f_i\le o_i<o}\gamma_i\bigr).
\]
In fact the only pushes at $i$ in this prefix are at the
ordinals from $f_i$ to $o-1$. They have common pivot $a$,
and just the indicated correction can occur. Summing their
single-record changes proves the rule. Taking $o=v_{k+1}$
constructs the next sample, so induction gives every boundary
without writing per-axis copies of the pushes.

For each $o<b_0$ retain the two prefix sums at $o$ and
$\lambda_{\max(0,o-1)}$. This last field is unused at zero.
Retain the datum $Z_o$ separately by reference. To read
slot $u$ at axis $i$, first return the missing record if
$i\ge w$. Otherwise find the first $k<c_0$ such that
$H_{i,k+1}>u$ by bisection. The sampled heights are
nondecreasing, with equality on an empty suffix. Failure
gives the missing record. Otherwise
\[
  H_{ik}\le u<H_{ik}+v_{k+1}-f_i,\qquad
                   o=f_i+u-H_{ik}\in[f_i,v_{k+1}).
\]
The prefix rule at $o$ now uses only the sampled fields and
the rows at $f_i,o<b_0$. Write $l',j',V'$ for the length,
pivot and triple it gives. The requested record is
\[
 \bigl(l',j',c,Z_o,V'+(0,0,c)\bigr),\qquad
                   c={\bf1}_{o_i=o}\gamma_i .
\]
Indeed $V'$ already includes the previous visible length
with its own pivot. This is \eqref{arx:cell}, and no later
push in the refill changes that slot. The final sample gives
the header, meaning the current length and height. Thus
we recover the entire entry array. At or above the final
height no push has written that address, so the missing
record is correct there. On axes $i\ge w$ also use the zero
header. With $c_0=0$ the only sample is the initial one and
every slot search fails.

Flatten the boundary records at addresses $wk+i$ for
$0\le k\le c_0$, $0\le i<w$. Testing the axis range
before using a value is essential, since at $i=w$ the
address could be that of the next boundary. Tabulate the
record rows and the opaque references separately. The scalar extent is
\begin{equation}\label{arx:extent}
                         A=w(c_0+1)+b_0 .
\end{equation}
The refill supplies the suffix and deviation positions and
the tables for the data handles. Given these, each prefix
entry, sample and record row costs constant work. Including
a guard per boundary and per axis costs
$O(b_0+(w+1)(c_0+1))=O(1+A)$ since $c_0\le b_0$.
Use default-zero scalar entries beyond each range. Copying
through $A$ or any larger common extent therefore gives
identical scalar arrays at every address. Keep the dimensions
as individual scalars. The handle vector uses one entry per
ordinal, with a fixed available default for the rest.
Section~\ref{op:reserve} gives copy and installation cost
$O(1+A)$ at ordinary read prices. An axis request needs
only the two header scalars and the rule for slot requests.
Each slot request at any index uses $O(L(c_0))$ ordinary
operations and at most one handle delivery. Thus a fixed
multiple of $L(c_0)$ covers both kinds of read, even for
$w=0$.

In this refill the datum at ordinal $o$ is made of the
original dimensions, a default-zero owner array, the
contact block for $o$ and a default-zero source row.
In particular every \emph{projected} datum at a valid
ordinal can be made from the original dimensions alone,
independently of trial rows added later. A failed search
still gives the missing record with zero dimensions. This
distinction will allow the next reader to dispense with
the old handle vector. The first movement may start with
an empty index.

\paragraph{Which old addresses can have an effect.}
For each axis $i<w$ and each $k\le c_0$ list
\[
   H_{ik},\qquad \max(0,H_{ik}-1),\qquad
   H_{ik}+\max(0,o_i-f_i).
\]
Use all three entries including repetitions. The auxiliary
fields at the last boundary may be arbitrary in the last
expression, which can add a surplus candidate. Entries
outside the live range need no correctness property for
this test. Fix a live slot $u$ absent from all three lists
at its axis. Then $u+1$ is live since $u+1$ is not the last
height. No boundary has height $u+1$, so both slots use
the same interval. Its left height is strictly below $u$.
Consequently, both stored predecessor pivots equal its pivot
$a$, and the formula for the correction excludes a nonzero
coefficient at $u$. When a succession of pops reaches this
slot from above, popping it cannot change the pivot or
produce a nonzero opening coefficient. Hence the directory
in Section~\ref{dc:timeline} for Theorem~\ref{dc:wide} need
only inspect $O(1+A)$ candidates by individual lookups.
No claim about a \emph{price} being constant is required.

There is a related computation to set the iteration limits.
In a height-$b$ stack count one if $b>0$ and the visible
pivot is $i$. Also count the indices $0\le j<\max(0,b-1)$
for which the predecessor pivot in slot $j+1$ is $i$. Sum
over the current axes. In fact the positive record pushed
at slot $j$ has its pivot in slot $j+1$ if that slot is
live, and in the visible owner array otherwise. The bottom
frame's predecessor represents the base and is excluded.
Each positive node occurs on exactly the stacks in its
support and has one pivot in that support. Thus even a
chain with one repeated pivot contributes once per node,
giving exactly $M_0$ in total. For the second sum label
$j$ by
\[
               2k+{\bf1}_{H_{ik}<j+1},
\]
where $k$ is the interval for $j+1$. These labels are
nondecreasing. An equal label means the same interval and
either its unique first slot or an interior slot with
predecessor pivot $a$. For each of the $2(c_0+1)$ possible
labels $z$, bisect for the first label at least $z$ and
the first at least $z+1$, using $\max(0,b-1)$ on failure.
Their difference is the number of occurrences. Multiply it
by the bit at the first position, using the slot rule above.
For an empty range even a read at the failure index costs
at most the usual price and its value is multiplied by zero.
The ranges are disjoint and cover all $j$, since the labels
are nonnegative and strictly below $2(c_0+1)$. Each comparison
includes locating its own interval at cost $O(L(c_0))$.
Only $i<\min(w,n)$ among the current $n$ axes can have
a nonempty range. Counting their labels uses at most
$2w(c_0+1)$ iterations. Test the visible pivots on all $n$
axes. Since $b\le M_0$ the time at ordinary read prices is
\[
         O\big(n+1+(A+1)L(M_0)L(c_0)\big).
\]
The bound on $b$ here follows from the injection of a stack's
ancestors into the positive records. The computation does not
need $M_0$ in advance.

\paragraph{Entry bounds for the long experiment.}
Use Lemma~\ref{rs:compress} and the refill bounds in
Sections~\ref{rs:prepare} and~\ref{rs:interface}. With
$U$ the width allowance and $K$ the padded row capacity of
Appendix~\ref{full:clock}, we have $w\le U$ and the refill
row bound $r_0\le2K$, allowing for temporary rows. In an
ordinary normalized refill no two-axis record remains and
there are at most $4w$ broad records, by folding. The
constant-pivot intervals number at most $4r_0+2+|T|$,
where the balanced selection $T$ uses at most $2r_0$ axes.
Thus $M_0\le b_0\le4w$, $c_0\le6r_0+2$ and, using $K\ge20$,
\[
  M_0\le10U,\qquad A\le U(12K+3)+10U\le10000UK,
              \qquad c_0\le16K .
\]
There is at most one nonzero coefficient per axis per interval.
Thus $I_0\le16Kn$ and $M_0$ itself bounds the initial depths
in Section~\ref{ck:order}. These facts hold trivially for the
empty first index. A trial changing only the initial prices
and the auxiliary rows does not change any saved frame.
The sampled price is no longer needed for a frame lookup.
The same index therefore serves the trial and the subsequent
committed call from this state. An idle iteration keeps the
index. The next regular refill replaces it. At a period
boundary the larger return list of Section~\ref{rs:interface}
can first be normalized by the empty turn there. Thus the
numbers of extra intervals do not accumulate across periods.

\subsection{Two passes over the events of a long movement}\label{arx:new}

The reconstruction starts after the movement. It does not
participate in deciding when to stop. Take the projected entry
stacks with the immutable scalar index and the number $n$
of axes, as in Section~\ref{dc:setup}. Denote by $G_i^0$ the
entry array of slots at axis $i$ and by $G_i$ the corresponding
array at a later time. We also use the following records supplied
by Section~\ref{dc:timeline} in Theorem~\ref{dc:wide}.
\begin{itemize}
\item Number the positive jumps $0,\ldots,J-1$. Jump
$\sigma$ has a positive duration, a handle $Z_\sigma$ to
the projected datum just before the jump and a list. In
particular its owner array and unmasked source row are the
ones before the forward change of coordinates. They are
retained by reference to that version.
\item Each occurrence has a validity bit, an axis $i$,
destination pivot $a$, forward coefficient $c$ and two
header fields. A valid occurrence names a hot axis of the
jump and gives its actual $a,c$. Only at the first hot jump
of $i$ need the two fields be correct. They then give its
length and height just before the jump.
\item The list covers every first hot jump, every change
from the exposed old pivot to the elected pivot on the
incoming passage and every nonzero forward coefficient. Surplus valid mentions of hot
axes and repeated mentions are allowed. For every axis
never hot there is a separate final length and height.
\end{itemize}
Write $R=\sum_{\sigma<J}(1+\text{length of list at }\sigma)$,
counting even unused occurrences. The old owner fields are
read in the ordinary setup computation. The restriction on
opaque handles of Section~\ref{op:reserve} applies to the
subsequent installed reader.

\paragraph{First pass.}
Start with elapsed time $t=0$ and an empty time row for
each $a<n$. For each valid occurrence of jump $\sigma$ read
the old pivot $j$ at $i$ in $Z_\sigma$. On $j\ne a$ or
$c\ne0$, append $(t,\sigma)$ to row $a$. Use the pre-event
row on the right of every such assignment and the updated
array as the target. Failed tests make no write. Thus
repeated successes at $a$ store just one new entry, even if
separated by a failed test. No scan over destinations is
needed per event. By coverage, a row is extended precisely
when some member of that group fails the extension test in
Section~\ref{dc:make}. In this case the whole group pushes,
including its members absent from the list. Here the group
is defined by the \emph{elected} pivot, before any openings.
A cold axis keeps its pivot and has zero coefficient in this
passage. A pop on return may expose a child with a
different pivot. The change leaves the saved cells untouched.
The next jump uses its own version of the owner array.

Store $Z_\sigma$ at its event number. Append one triple
$(0,c,c)$ per occurrence, even an unused one, to a separate
correction array in list order. Only valid occurrences with
$c\ne0$ will use these entries. Increase $t$ by the duration.
Every time row is strictly increasing in time, and its
version after each event is a prefix of its final version.
The same prefix property holds for the correction array.

At the end place one private entry $(0,\sigma)$ for every
$\sigma<J$ at the start of a single time array. Append the
$n$ time rows consecutively, retaining their offsets and
lengths. A scan over row lengths and a loop copying just
the indicated entries suffice. The total length $D$ of the
time and correction arrays is at most $2R$, since there
are $J$ private entries, at most $R-J$ group appends and
exactly $R-J$ corrections.

\paragraph{Second pass.}
Replay the same lists in order, starting at time zero.
Reapply the first-pass updates to a temporary version of the
rows. Keep the current lengths of the time rows and the number
$\mu$ of occurrences in earlier lists. For each axis keep an
initially empty list of descriptors for completed blocks and at
most one unfinished block, absent initially. On a valid occurrence
at position $v$ of a list, close the previous block of $i$,
if present, and start another \emph{before} this jump.
Store the current header, the old pivot $j$ read at $i$
in $Z_\sigma$, destination $a$, coefficient $c$, correction
address $\mu+v$, time $t_*=t$ and current length of row $a$.
This last field is the starting offset in the row, so the
first timestamp used can be that of this very jump.

On the first activation use the supplied length and height
with $G_i^0$. Indeed a cold resize or pop changes no cell.
In particular if there were earlier pops, use the supplied
height $b$ to find the last live cell at $b-1$ when $b>0$.
The original height may now point past it. At later renewals
ignore the supplied header and use the header
and last live cell computed at closure.
Evaluate all renewals from the same pre-event versions,
storing the new records by axis. Repeated valid occurrences
therefore cause a single renewal. The last correction
address wins and has the same value as the others. Only
then advance the time rows, $\mu$ and elapsed time. Because
the first pass used the same update, a piece of a row
already seen in this pass has the same contents at its
recorded offset in the concatenation. No later event
changes those contents. Time rows may be addressed directly
in the temporary version or through these offsets, using
only the already reached prefix.

Here is the precise meaning of a block, which also provides the
constant-work closing operation. At its beginning let $\ell,b,S$
be the current length, height and last saved triple. Write
$(t_k,\sigma_k)$, $0\le k<q$, for the portion of row $a$
from the saved offset through the current end, and $t$ for
the current total time. Use $q$ locally for the number of
entries in this portion. Initially it is zero, regardless
of earlier uses of key $a$. Every timestamp in the portion
satisfies $t_*\le t_k<t$ at a completed jump. Indeed the
row starts at its saved length, uses pre-jump timestamps
and each duration is positive. We will see that $q$ counts
pushes at $i$ during this block. Define
\[
       \rho(l,x)=\begin{cases}0&l=0,\\l+x&l>0\end{cases}.
\]
If $q=0$ the height is still $b$, the current length is
$\rho(\ell,t-t_*)$ and nothing was written. If $q>0$ put
\begin{align}
       l_0&=\rho(\ell,t_0-t_*),&
       S_0&=S+D_i(l_0,j,c),\nonumber\\
       l_k&=t_k-t_{k-1}\quad(k>0),&
       S_k&=S_0+D_i(t_k-t_0,a,0)\quad(k>0).\label{arx:shared}
\end{align}
The current length is $t-t_{q-1}$ and the height is $b+q$.
The newly written slots are
\[
 \begin{array}{ll}
  G_i[b]   = (l_0,j,c,Z_{\sigma_0},S_0),\\
  G_i[b+k] = (l_k,a,0,Z_{\sigma_k},S_k)& (0<k<q).
 \end{array}
\]
The formulas use the time of a push at the \emph{beginning}
of a jump. In particular the new current length immediately
after that jump is its positive duration.

We prove these assertions by induction after each event,
starting with $G_i=G_i^0$ and no blocks. A cold axis still
has the entry array at every slot. Once hot it remains
hot by Corollary~\ref{dc:hot}, with no
intervening pop. After a jump in its block its current
pivot is $a$. Without a valid mention at the next jump, the
axis already has a block, keeps that destination and has
coefficient zero by coverage. Its group can nevertheless
push on account of another member. A mention instead
closes the previous block at the pre-event time. Thus the
appended timestamps in the portion of row $a$ are exactly
the pushes at this axis during this block.

A block beginning with $j\ne a$ or $c\ne0$ receives a
timestamp at once. Thus while its portion of the row
stays empty after a jump we have $j=a$ and $c=0$. The
extension rule gives $\rho$, since a flat length stays
zero and a positive length grows at unit speed.
Consequently immediately before the first push the
length is $l_0$ in \eqref{arx:shared}, and the old pivot
and coefficient to save are $j,c$ even if that push came
later. Equation~\eqref{arx:cell} gives $S_0$.

Thereafter the current length is positive and is the
time since the last push. The next push in the same block
saves $t_k-t_{k-1}$ with pivot $a$ and coefficient zero.
Adding these lengths gives $t_k-t_0$ with the same pivot
indicator throughout, proving \eqref{arx:shared}. Each
push writes only its specified slot. This proves the
assertions including equality at every untouched address.

To close a block with $q>0$, compute the new header and
$G_i[b+q-1]$ using the first and last timestamps. If $q=1$
they coincide and we use the first line. If $q>1$ we also
read the predecessor of the last timestamp, only for the
length in the second line. For $q=0$ retain the previous
last cell and update just the visible length. At height
zero use the zero triple, regardless of stale cells.

Thus the working array for an unfinished block need agree
with the stack at the start of that block only at the
last live cell when one exists. We can realize a closure
by writing just the new last cell in that working array.
There is no later pop at this axis, and the next block
needs only the new header and that cell. This proves the
working invariant and the constant cost of closure without
scanning a shared row. Equality at \emph{every} slot will
use the separate list of descriptors.

\subsection{Reading the resulting stack}\label{arx:read}

At closure append no descriptor for $q=0$. For $q>0$ append
two, in the following order.
\begin{enumerate}
\item The interval $[b,b+1)$ uses the private clock
$(0,\sigma_0)$, initial length $l_0$, old pivot $j$, triple
$S$ and a correction row of length one for $c\ne0$, empty
otherwise.
\item The interval $[b,b+q)$ uses the whole shared clock
segment, initial length zero, pivot $a$, triple $S_0$ and
no corrections.
\end{enumerate}
For each time or correction row store a start and a length.
The private time row starts at $\sigma_0$. For the shared
row add the saved offset to the base address of row $a$.
The correction of the first descriptor uses the occurrence's
address. Each range lies in the concatenated arrays by the
prefix property. In particular the second descriptor uses
constant space regardless of $q$.

Both intervals deliberately start at $b$. To read slot $u$,
bisect the list for the first right endpoint strictly greater
than $u$, checking also that the left endpoint is at most $u$.
Right endpoints are nondecreasing, since the two new endpoints
are $b+1,b+q$ and every previous endpoint is at most $b$.
Left endpoints are also nondecreasing. In fact a block starts
at the height where its predecessor ended. No pop can separate
the two, even if one or more intervening blocks supplied no
descriptor. Thus if the first candidate starts too late, no
later candidate covers $u$. If no right endpoint exceeds $u$,
no descriptor covers it either. The first entry wins at $b$,
including when $q=1$. We never decode offset zero in the
second descriptor, where its initial pivot or length could
be wrong for that slot.
At $b+k$ for $0<k<q$ the second entry wins with the original
offset $k$, so that $t_{k-1}$ is still present. This explains
the overlap.

In general a descriptor specifying an initial length $l$, pivot
$p$, saved triple $V$ and timestamps $(\tau_k,\nu_k)$ uses
$\rho(l,\tau_0)$ at slot offset zero and $\tau_k-\tau_{k-1}$
later. For the second descriptor the convention at offset
zero serves only to start the sum. The total length increment
through offset $k$ is $\rho(l,\tau_0)+\tau_k-\tau_0$.
In the correction row
bisect for the first position whose offset exceeds $k$,
using the end if none does. The preceding
entry gives the cumulative correction and, only at an exact
match, the individual coefficient. If no predecessor exists
both are zero. In our two descriptors a nonempty correction
row has one entry and its cumulative correction equals its
coefficient. Add $D_i$ of the total increment, $p$ and the
cumulative correction to $V$, and use $Z_{\nu_k}$ as reference.
For the first descriptor the increment is $l_0$ with
correction $c$ since $\rho(l_0,0)=l_0$. For the shared
descriptor at $k>0$ it is $t_k-t_0$ with correction zero
since $\rho(0,t_0)=0$. This gives exactly the two lines
following \eqref{arx:shared}.

The empty list uses $G_i^0$ for every slot. Appending
no descriptor for $q=0$ is correct since the array was
unchanged. Otherwise, appending the two descriptors replaces
the contents on precisely the newly written interval.
Below $b$ an old hit still wins, and a miss cannot become
a hit. At and above $b+q$
there is no new hit. Thus the entry array gives the correct
value on every miss, even for a cell above the final height
that was popped without being overwritten. Testing just
the final height would lose that value.

\begin{proposition}\label{arx:install}
From the projected entry stacks, their immutable index
and the event records described above we can supply the
exact projected final stacks with setup cost $O(1+A+n+R)$
at ordinary read prices. Each later requested entry takes
$O(L(1+A+n+R))$ operations on the copied scalar tables
and at most one reference delivery. Both estimates include
empty inputs.
\end{proposition}
\begin{proof}
If $J=0$ retain the input and its reader. Its read bound
follows from $c_0\le A$. No unused part of the event
array need be inspected. For $J>0$ close all remaining
blocks by one scan over the $n$ axes. For axes still cold
use the supplied final header and $G_i^0$. In the elementary
algorithm the return passage tabulates the output stacks
on the $n$ axes with a blank default. Hence after a
positive jump every $i\ge n$ has the zero header and
missing cells. Test this bound before consulting the old
index, whose width $w$ is a separate parameter. With
$n=0$ there are no valid mentions and all axes use the
default. Together with the block and descriptor inductions
this proves equality of the physical arrays at all addresses.

Each pass uses constant work per jump for its time, handle
and list header, and constant work per occurrence at
ordinary read prices. In particular we have both the
input arrays $G_i^0$ and their scalar index. Reading the
last saved cell when a block first needs it is a read
of the input array. If that array is obtained by the old
reader, its cost is covered by the incoming read surcharge
below. No scan over the old stack is used.

Copy the descriptor lists consecutively, retaining offset and length per axis
together with the final length and height. Each valid
mention can close at most one block, and the final scan
at most one more per axis. The number $P$ of descriptors
therefore satisfies $P\le2R+2n$. For a common copy extent use
\[
       B=A+n+J+D+P\ \le\ A+5(n+R),
\]
since $D\le2R$ and $J\le R$. The row lengths, path lengths
and $B$ are computed by the same scans and constant further
arithmetic.

Copy each scalar array of the old and new indices through
$B$, and also the separate handle vector with $Z_\sigma$
at $\sigma<J$ and blanks beyond. The number of arrays and
the number of scalars per record are fixed. For the old
array $B\ge A$ preserves even the default values. For the
new index every valid range lies within this extent. Unused
axis headers default to zero. Every descriptor hit gives
a reference number strictly below $J$ by its timestamp.
Use $B$ itself as the sentinel on a miss. The test for a
number below $B$ uses only the copied scalars, even though
the branch on success will return a handle. On success
retrieve that one handle. On the sentinel use the copied
old scalar index. There the projected datum, when present,
is constructed from the saved original dimensions. No
earlier suspended stack reader is invoked by either branch.

\roomforproof{31}
An axis lookup returns two header scalars and a descriptor
for its array of slots. Each requested slot uses bisection
on the descriptor list and, on a hit, the correction list.
On a miss the old bisection has range $c_0\le A$. At
every search the length is at most $B$. The bound concerns
the length of the list, even if the requested index or
the numerical timestamps are much larger. The searches
together use $O(L(B))$ operations, including sentinel tests
on empty ranges. For the axis reader and its nested slot
reader at all indices, use a fixed multiple of $L(B)$
as the reserve. Computing this logarithm fits the linear setup
charge. For incoming surcharge $q_0$, put $\lambda=1+q_0$.
With $S(\lambda,B)$ denoting the scalar copy cost in
Section~\ref{op:reserve}, permanent installation costs
\[
       S(\lambda,B)+2+B(\lambda+1+2)+4=O(\lambda(1+B)),
\]
since the backing uses a fixed number of scalar channels.
The two passes and the layout of the arrays also pay
$\lambda$ per read. Thus the entire setup costs
$O((1+q_0)(1+A+n+R))$, with outgoing surcharge at most
$\max(q_0,C L(1+A+n+R))$ for a fixed $C$. This accounts
also for reading previously installed input data.
\end{proof}

For the particular lists of Section~\ref{dc:timeline} in
Theorem~\ref{dc:wide}, the initial list has $n$ entries
if $J>0$. Each subsequent list uses at most $3|E|$ proposed
keys from the preceding edits and one entry per distinct
new nonzero forward shear. An accepted test uses no edits.
Thus the bounds of Section~\ref{dc:groups} and
Lemma~\ref{ck:edits}, together with $J=O(KU)$, give
$R=O(KU)$ even counting unused occurrences. By
\eqref{arx:extent} and the entry bounds, $B=O(KU)$.
Since $K\le U$, the new read charge is $O(L(U))$ at any
fixed $\delta>0$. The settled rectangle, final owners and
prices and these projected stacks supply the numerical
and stack inputs for the next rebuild. Formation contacts,
when needed, are computed by Section~\ref{rs:contacts}.
The zero array in a projected handle contains no information
about them.
\clearpage
\addtocontents{toc}{\protect\tocdivision{Recovery, certificates and the digit program}}
\section{From an ordinary answer to a support}\label{full:recovery}

A regular minor at price equality need not name a set of original
pairs. The procedure in this chapter produces such a set, or the
corresponding set of exposed labels during a period. It preserves
\emph{which} singletons disappear. It has two cost bounds. On a
whole forest it can use the savings from a very wide matrix.
On the upper levels of a cut forest it benefits from a small
answer even if large internal pages are inspected.

We use the exterior convention of Section~\ref{dc:exposure}.
A page means the data at one node when its children are visible.
Its matrix contains the contacts between distinct children, and
has zero diagonal blocks. The terminal page at the root uses
the final prices. An internal page uses the prices just inside
its positive record and stores the distinguished row $f$ of
Proposition~\ref{dc:branch}, filtered at the pivot price. Only
entries at price sum zero are used. Section~\ref{rs:pages} gives
the address construction, including a way to store many pages
without making a rectangular copy for every record.

\paragraph{Input and output of the procedure.}
For the root the input contains the ordinary pair and singleton
masks at the end of the search. A regular completion is required,
with singleton units taken only from the original singleton list.
Decode the axes in Section~\ref{rc:select}. At each internal
request the input instead specifies a pivot, a part and a
functional supported on tips of one grade, meaning one price
and one side. Produce a square by the two-terminal test there.
For each nonempty square do the following in order.
\begin{enumerate}
\item Freeze the selected children and the grade of each
selected tip. Reopen the candidate lists on the original
page for these grades. Use the row pass and then the column
pass of Section~\ref{rc:return}. Each time a slot needs a
child, send just its current functional, wait for the answer
and incorporate that answer before forming the next query.
\item Union the returned masks, leaving the prescribed
singleton positions unchanged. The root returns this mask
of pair changes together with its singleton removals.
An internal page also returns the two normalized coefficients
of \eqref{rc:norm}, using the same slot replies. At a
boundary represented by a virtual leaf, use its exposed
identifier. Resolution into real choices beneath such
boundaries belongs to the period return, with the equality
property of Lemma~\ref{rs:leaf}.
\end{enumerate}
The two variants differ in the choice of internal square
and the routing of requests. On a physical forest use the
compressed route of Section~\ref{rc:route} and the row
blocks of Theorem~\ref{rc:whole}. For the upper levels
above the stops of Theorem~\ref{rc:upper} descend directly
and use a full shortest search. In particular the latter
procedure is used at the visible levels of a middle period.
The existence argument for a square uses only static spans.
No list of real supports or complete matching expansions is
constructed by the algorithm.

\subsection{Two ways to specify a regular square}\label{rc:select}

\paragraph{The root.}
Use $n$ for the number of physical axes and $m$ for the number
of row axes in the display, including the auxiliary positions.
The live parts are those other than the protected dummy pairs.
At a cut, include the visible replacement parts among the live
ones. A dummy pair contributes its tip, a row, to the list of
singletons. Its head is absent from the test.
Lemma~\ref{dc:commit} justifies this on the real dictionary.
At a cut use the two-tick argument in Section~\ref{dc:probe}
with \eqref{rs:tickcost}. The root call uses the rearmed state
and just its contacts of price sum zero. In particular no
extra source is used as a singleton.

Group the row positions by their present pivot. A live part owning
a row gets a group of the construction in Section~\ref{ord:gadget}.
Its axes are shared, with the head alone in one position and the
tips in the other. A live part with no row is a single column
pair. To see the restriction on such parts, start with the
physical pairs. At a formation involving only column parts there
are no interchild contacts. Each contribution to the two-axis
span must then come from just one child. A child on $b$ axes
can contribute dimension at most $b-1$. With two or more
children the required dimension $|E|-1$ cannot be reached.
Thus such a formation can retain only one two-axis part.
The same reasoning applies at a restored formation
(Lemma~\ref{rs:compress}). For a virtual leaf the entry
count of at least $4h$ rows can go down by at most two by
Lemma~\ref{rs:sight}, where $h$ here is the period size
parameter. Thus there is still a row. Consequently the pure
list needs just one entry per such part.

The following indexing uses only scans and scalar lookups.
Tabulate the pivot of each axis. Count the rows for each
pivot, sending columns to a spare address. Enumerate live
pivots with a positive count for the groups, live tips with
zero count for the pure list, and tips of dummy pairs for the
singleton list. Each enumeration uses physical order and
stores the inverse position as well. At the root the shared
list takes all live axes belonging to groups, rows followed
by columns. At an internal page a distinguished group, if
present, has all its tips moved to the end, again rows followed
by columns. All four runs preserve physical order. For shared
index $j$ starting at zero use key $j$ for a private row
contact and key $a_0+2g+b$ for selector bit $b$ of group $g$,
where $b=1$ at the pivot. Use the shared list order restricted
to rows for the first $b_0$ row pairs in Section~\ref{ord:gadget},
then the group order for the next $h_0$ pairs. A pure pair
lists its tip before its pivot. Save its inverse position
for both ends.

At the root the layout of \eqref{ord:dims} now takes linear
time in $n+1$ to describe. With $k=b_0+h_0$, one has
$b_0,h_0,t\le m$, $a_0+2c_0\le n$, hence
\[
    r_o\le5m,\qquad r_o+2p_o\le9m+2n\le13n .
\]
The pair of contact indices at a cell is obtained by a bounded
number of table lookups. Key entries are filled by scalar tests.
Even a full copy costs $O((m+1)(n+1))$. For an original
singleton name, read its saved tip, then its position in the
singleton list. This remains a bijection onto the last $t$
row positions after adding $2k$. A scan over the permitted
original names also handles holes in the list.

In the returned pair mask read positions $k+j$ for the shared
list and $k+a_0+j$ for the pure list, numbering from zero.
Mark a shared axis by its own bit and both ends of a pure pair
by their common bit. Mark a singleton when its completing unit
at position $2k+j$ has been removed. All other axes are off.
Lemma~\ref{ord:alignment} proves that this is precisely a
regular physical support, including all the prescribed singleton
axes. Conversely a regular support of this kind gives a completed
ordinary choice by inserting these shared and pure pairs and
omitting just the row pairs specified in that lemma. This proves
both directions with the actual numbering. It also proves that
a tie supported on a union of $q$ live parts gives a choice at
distance at most $4q$ by the proof of Lemma~\ref{ord:owners}.
An empty list of marked axes leads directly to the empty
answer. Selecting no moving labels is also legal at a request
with drop zero, for which the old weighted basis may be kept.

\paragraph{An internal request.}
Let the current part have pivot $h$ and tip set $E\setminus\{h\}$.
The request is a nonzero functional $z$ on the tips, supported
on one grade. Extend it by zero everywhere else. For a set of
labels $S$ with equality response $d_S+h\wedge v_S$ we require
\begin{equation}\label{rc:norm}
     z(v_S)\ne0,\qquad
     (d,v)=(d_S,v_S)/z(v_S).
\end{equation}
The reply consists of $S$ and $(d,v)$. Since the tips all had
the same price displacement from the inside to the outside,
$z$ is still of a single grade on the page. Denote this
inside grade by $(a,\sigma)$ and the grade of $h$ inside by
$(a_h,\sigma_h)$. The two required sums for the reply are
$a_h+a$ and $\sigma_h+\sigma$. For a two-axis leaf return its
identifier and $(0,e_i/z_i)$ at its other axis $i$. A change
of order or a nonsingular within-pair change contributes only a
common nonzero multiplier and cancels in \eqref{rc:norm}.
For a virtual leaf with $p$ available original names, scan
the saved list of its axes, retaining the last $i$ with
$z_i\ne0$. Return the analogous vector and the sole identifier
$p+i$. These addresses distinguish different leaves as well as
different partners of a pin. Only one such partner is output
at any one leaf.

In the remaining case take two extra axes, in the order
test, input, followed by the child axes. Use the alternating form
\begin{equation}\label{rc:border}
     \begin{pmatrix}
       0&0&z^{\mathsf T}\\
       0&0&f^{\mathsf T}\\
       -z&-f&K_0^{=}
     \end{pmatrix}.
\end{equation}
Use grades $(-a,-\sigma)$ and $(-a_h,-\sigma_h)$ at
the two positions. The superscript on $K_0$ means that we
keep precisely the contacts at inner price sum zero. We check
the value of this bordered test also for an old record, whose
unfiltered shear might involve unequal prices.

Write $Y_C$ for the equality response at each child $C$ and put
\[
 Y={\cal C}_{K_0^{=}}\bigwedge_C Y_C,\qquad
 y_{uv}=[e_u\wedge e_v]Y\quad (u<v),\qquad
 f=e_h+\sum_{i\ne h:\,a_i=a_h}\alpha_i e_i .
\]
Every surviving term of $Y$ has the prescribed total fee and
side sum since every contracted edge has both sums zero. A
strict deficit cannot recover. Indeed a shear replacement of
$i$ by $h$ has $a_i\ge a_h$, and two such replacements give
zero. On an even word $U$ after the shear, the positive length
$\ell$ adds $(2{\bf1}_{h\in U}-|U|)\ell\le0$ to the price.
Thus we can retain just the row $f^{\mathsf T}$ of the shear
at equality and the output coefficients
\[
   d_S=[1]Y,\qquad
   (v_S)_i=\sum_{u<v}y_{uv}
              \bigl(f_u{\bf1}_{v=i}-f_v{\bf1}_{u=i}\bigr)
              \quad(i\ne h).
\]
All other rows of this shear are unit rows. Pairing the two
new axes in \eqref{rc:border} with the two residual axes
$u,v$ contributes $-z_u f_v+z_v f_u$. The other contacts
and the exterior sorting sign are included in $y_{uv}$.
Consequently the full matching sum on the child responses
with these terminals is $z(v_S)$, also in characteristic two.

By Definition~\ref{dc:static} the span of the possible
directions contains a tip on which $z$ is nonzero. Some actual
choice therefore passes the test. Lemma~\ref{dc:ports} gives
a successful selection of virtual child words. Conversely a
successful virtual term, and any successful realization of it
with the same child grades, must have total sums $a_h+a$
and $\sigma_h+\sigma$ by matching the terminal grades.
Section~\ref{rc:return} realizes such a term while preserving
the test up to a nonzero factor.

\paragraph{One shortest search, including the case of two column terminals.}
Use the same shared and pure lists for the children. In the
axis file with $n$ old axes give input and test the additional
names $n,n+1$ respectively. A scan for the last nonzero
coefficient of $z$ determines its support side. Put the test
on the opposite side. The input is opposite to $h$. It uses
the fixed row $f$ (the entries $A_{*i}$ of
Section~\ref{rs:perioddepth} in the period directory).
The other terminal uses the arriving $z$. In the
rectangle reserve positions $0$ and $1$ on \emph{each} side for
test and input respectively, and use each only on its assigned
side. An extra row reads the coefficients of its functional
against old columns. An extra column reads their negatives
against old rows. Entries between the new positions are zero.
Thus after permuting back to test, input, children we obtain
exactly \eqref{rc:border} on the selected axes.

For the next step enumerate the compulsory terminals as $j=0$
for input (rectangle position $1$), $j=1$ for test (position
$0$). Give each its own two additional row and column addresses
$2j,2j+1$. Their rectangle is the identity of order four and
their contacts with the preceding addresses are zero. Shift
all preceding addresses by four. Reserve one pure pair and one
singleton for each terminal.
\begin{itemize}
\item For a row terminal take the physical terminal as its
singleton and supply the two private columns $2j+1,2j$ as the
extra pair. They cannot occur in a successful selection since
their corresponding rows are absent.
\item For a column terminal use private row $2j$ as its
singleton. Supply the pair consisting of the physical terminal
and private column $2j$. Consuming the singleton forces this
pair, since only that private column meets the row. Expanding
on the private row leaves precisely the physical terminal.
\end{itemize}
This construction is applied to the contact rectangle before
the key tests of Section~\ref{ord:gadget}. Conversely, given
a regular square using the two physical terminals, add precisely
the prescribed private entries for column terminals and the key
entries for the selected groups. These are disjoint unit factors,
so there is a completion consuming both singleton units. In
either direction the extra number of inserted pairs is the
number $e$ of column terminals. In particular, if the selected
child axes number $r'$ rows and $c'$ columns, then
\[
                      r'+2-e=c'+e .
\]
Both terminals may be columns ($r'=c'+2$), both may be rows
($c'=r'+2$), or one may lie on each side ($r'=c'$). The two private
address ranges are disjoint in all three cases.

\begin{lemma}[A minimal successful test]\label{rc:min}
One shortest ordinary augmentation finds an inclusion-minimal
set of children for the test \eqref{rc:border}, allowing any
choice of their tips.
\end{lemma}
\begin{proof}
A success exists by the expansion just proved. Augmentation
has to consume both free units, so the shortest procedure of
Appendix~\ref{full:unweighted}, Corollary~\ref{ord:direct},
succeeds. For any such completion
using $u$ shared groups and $v$ pure children the inserted count
and distance are respectively
\[
                     i=2u+v+e,\qquad \rho=2i-1 .
\]
The formula follows from Lemma~\ref{ord:alignment} and
\eqref{ord:exact}. The row pairs omitted for a changed
direction need not be the same, but changing the tip of a given
shared group leaves $i$ unchanged. A success on any proper
subset of the children would decrease $i$ strictly. This proves
minimality over \emph{all} directions, including changes of
grade, whenever the shortest search is run on the full list.
It also proves it when the column tips of one shared group
are reduced to a spanning sublist of their contact columns
as in Section~\ref{rc:cost}. Indeed each success on the
original list has a success on the same children with the
shortened list, by expanding a determinant in its single
selected column from that list. A group with no remaining
direction can be left unused. We will not infer this minimality
from a search on just one strip of row tips.
\end{proof}

After decoding, write $a_*$ for the number of selected parts.
The two terminals cannot match each other, hence $a_*\ge1$.
Order the physical rows and columns separately. Alternation
and the absence of same-side contacts imply that the off-diagonal
square has side $a_*+1$. At a root using $d_*$ singleton rows
the identical count gives side $a_*+d_*/2$. These are dimensions
after the private contacts have been removed.
\subsection{Two substitution passes and a normalized reply}\label{rc:return}

\paragraph{The two lists of coordinates.}
The following construction uses the decoded square of side $l>0$.
There are $l$ slots on each side. A selected tip is a variable
slot. Every other selected position, including a pivot or a
compulsory terminal, is fixed. For each side make one list.
Its first $l$ entries have owners $1,\ldots,l$. At a fixed
position the entry stands for the fixed vector. At a variable
position it stands for a private scalar. It is available precisely
when the two grades, pivot and selected tip, sum to $(0,0)$.
Append, for each variable position, every tip of the same child
of the \emph{selected} grade, including the selected position.
These lists are made from the original page. A shortened list
used to find the square is thrown away. A physical coordinate
belongs to at most one appended list by selector injectivity.

Let $t_R,t_C$ denote the lengths of the two lists. Form their
$t_R$ by $t_C$ rectangle $E$ of contacts. For physical positions
read the page. Two private positions have contact zero. An
available private position has entry $+1$ from its own pivot
to that position, $-1$ in the reverse order, and no other
contacts. An unavailable one is zero. This agrees with
Lemma~\ref{dc:ports}. In particular a private unit has a
partner of the opposite physical side whenever its contact
is allowed.

For either side let $W$ have one column per slot. Entry $i$
can be nonzero only in the column of its owner. Initially
$W$ places a one on the fixed vector or the selected tip
of the slot and zeros elsewhere. Write the two arrays as
$W_R,W_C$. The current test is
\begin{equation}\label{rc:biform}
                 W_R^{\mathsf T} E W_C .
\end{equation}
It starts regular. The full alternating array has this
square in its upper right block and its negative transpose
in the lower left. In a fixed slot order its signed matching
sum is thus the determinant of \eqref{rc:biform} times a
fixed sign. This sign depends only on the order,
so ratios agree. Even when both slots of a child are on the
same side this assertion applies, since in that case its
private entry is unavailable. In pivot, tip order the private
contact contributes $+d$, and the two physical vectors
contribute the ordered exterior word. Thus the test also
has the correct relative sign for the two terms of a reply.

Update first $W_R$, then $W_C$, keeping the test regular.
The change for a variable slot writes its scalar and the entries
of its direction and saves the returned identifier mask.
A column of $W$ needs just the coefficients at the permitted
positions. Even storing a full coefficient list for every
answer takes only $l(t_R+t_C)$ cells.

\begin{lemma}[One changing test]\label{rc:schur}
For a side of length $t$, operations on all its slots, apart
from recursively requested answers and forming the contact
rectangle with the other side fixed, take
$O_{F,\delta}(\mathcal M_s(l,t))$ time, $s=9/4+\delta$.
The functional sent to a slot has value one on its entering
vector, with every earlier slot already replaced.
\end{lemma}
\begin{proof}
Write $B$ for the $l$ by $t$ table in this orientation and
$W^0$ for the incoming coefficients. On the row side
$B=(E W_C)^{\mathsf T}$. On the column side use
$B=W_R^{\mathsf T}E$ with the \emph{returned} row coefficients.
A simultaneous sign reversal of $B$ and $BW^0$ does not affect
the construction. Form
\[
                 Z=(BW^0)^{-1}B,\qquad ZW^0=I.
\]
Padding to the next power of two appends one new candidate
and slot per dummy coordinate and extends $Z$ by the identity
with zero cross blocks. Give those candidates their own owners
and return the unit at a padded slot. This keeps $ZW^0=I$
and does not alter any original test.

For a current consecutive block of $2v$ slots use its $2v$
test rows on the entire candidate list. Maintain two facts.
The old columns of these slots map to the identity. Also,
the determinant on this block for any proposed replacements,
with all outside slots at their current values, is the ratio
of the complete determinant to its value on entering this
block. Both assertions hold at the top by left multiplication
with $(BW^0)^{-1}$.

Split the rows into $Z_1,Z_2$. First recurse on the first
$v$ slots using $Z_1$. Indeed with the old second half
$Y^0$ fixed we have, for any proposed first half $X$,
\[
  \begin{pmatrix} Z_1X&Z_1Y^0\\Z_2X&Z_2Y^0\end{pmatrix}
       =\begin{pmatrix} Z_1X&0\\Z_2X&I\end{pmatrix}.
\]
The first recursion therefore inherits both facts. Let $X$
now be its returned columns. Put
\[
       P=Z_1 X,\quad Q=Z_2 X,\qquad Z'=Z_2-QP^{-1}Z_1 .
\]
Recursion guarantees $P$ regular. Thus $Z'Y^0=I$ and for
any proposed second half $Y$,
\[
 \det\begin{pmatrix}P&Z_1Y\\Q&Z_2Y\end{pmatrix}
                  =\det(P)\det(Z'Y).
\]
Dividing by the value at $Y^0$ gives both facts for the
second recursion with $Z'$. At one slot take its test row
on its own coordinates. Its value on the entering column
is one, and on the returned column must be nonzero. These
steps prove the claim by induction, including subproblems
entirely on padded slots. Every ratio thus uses all changes
that have already taken place. In particular the apparent
block replacements implement successive tests in order.

To form $Z_i X$, for each row scan the list once, adding
the product of a cell and its returned weight to the counter
of its owner. Read just the counters for the current block.
Even if the list is scanned in full, the cost is $O(vt)$.
Initialization, the inverse of $P$, the product $QP^{-1}$
and its multiplication into $Z_1$ use Lemma~\ref{ar:panel}.
Write $\widehat l=2^{\lceil\log_2 l\rceil}<2l$ and
$\widehat t=t+\widehat l-l\le2t$. At depth $j$ there are
$2^j$ blocks of size $u_j=\widehat l/2^j$. Each costs
$O_{F,\delta}(\mathcal M_s(u_j,\widehat t))$ including
the rectangle writes. The sum of the fees at that depth
is at most a constant times each of
\[
 \begin{aligned}
  2^j u_j^{s-1}\widehat t
     &\le (2l)^{s-1}(2t)\,2^{-j(s-2)},\\
  2^j u_j^{s-1-1/12}B(u_j,\widehat t)
     &\le (2l)^{s-1-1/12} B(2l,2t)\,2^{-j(s-2-1/12)} .
 \end{aligned}
\]
Here $B$ is the padded width in Section~\ref{ar:tariff} and
$B(2l,2t)=O(B(l,t))$. Both ratios are strictly less than one.
Summing the two geometric bounds separately and then taking
the smaller one gives \eqref{ar:matcost}. The leaf scans and
the copies of coefficients, including padded entries, take
$O(lt)$ in all.
\end{proof}

\paragraph{What is returned at a slot.}
At a fixed slot keep the same unit. At a variable slot the
test in Lemma~\ref{rc:schur} reads
\[
                         \alpha d+z'(v).
\]
Here $\alpha$ is read at the private coordinate. For $z'$
scan the entire list once, starting at zero and adding the
test coefficients for this owner at its appended tip addresses.
The values for other owners are ignored. If the scalar is
available and $\alpha\ne0$, return the empty mask and $(1,0)$.
The ratio is then $\alpha$. Otherwise $z'$ has value one at
the selected tip and is a valid request \eqref{rc:norm} to the
child. Its support has the selected grade. With the returned
answer the ratio equals one, since either $\alpha=0$ or
the grading forces $d=0$. No retry is needed. Write back $d$
at the private position and $v$ at the appended addresses,
taking account only of coefficients with this owner. These
scans take $O(t)$ per slot. Every slot retains the same fee
and side sums, also on the empty branch. Thus by induction
starting with the leaf rule the entire two-pass procedure
keeps the square regular. Each child has at most one variable
slot across the two lists, so a recursive answer is computed
at most once and can be saved with that slot. The induction
on the tree is first for direct descent. Section~\ref{rc:route}
proves that the shorter descent implements the same required
reply relation.

Recompute \eqref{rc:biform} with the final coefficients.
The work of forming both oriented tables and the final
square, including zero-initialization, is
$O(t_Rt_C+l(t_R+t_C))$. For example, forming $E W_C$
uses one pass per row of $E$ with one accumulator per slot.
No coefficient products belonging to two different owners
are needed in the same column of $W_C$. In the second pass
updating a variable column can change an entry against a
previously changed row. Rebuilding the second table from
the returned rows accounts for precisely these products.

\begin{lemma}[The inverse column]\label{rc:inverse}
Let $D$ be the full alternating matrix of the final internal
test and $e_*$ the unit at the test position. Form $D^{-1}e_*$.
Its input component is the required $d$ in \eqref{rc:norm}.
Take the combination of the child positions with the
remaining child coefficients of this column, using the
physical pivot or returned direction at each position. Setting
the parent pivot coordinate to zero gives $v$.
\end{lemma}
\begin{proof}
Permute both axes to put test first, then input, then the
adjacent pivot and variable of every chosen child. Write
\[
    D=\begin{pmatrix}0&b^{\mathsf T}\\-b&H\end{pmatrix},
       \qquad D^{-1}e_*=\binom0r,\quad Hr=0,\quad b^{\mathsf T}r=1 .
\]
The first entry is zero since $D^{-1}$ is alternating, as
is seen by substituting $x=Dy$ in $x^{\mathsf T}D^{-1}x$.
The kernel of $H$ has dimension one, since $b^{\mathsf T}$
is injective there. Replace $b$ by any $b'$ in both the
first row and first column. The Pfaffian ratio is
$(b')^{\mathsf T}r$. Indeed the denominator is nonzero by
bipartite regularity. The ratio is linear in $b'$ and equals
one at $b$. It vanishes on $\operatorname{im}H$. To see
this, expand $b'$ in columns of $H$. For one such column
the extra position duplicates an old one up to sign.
A matching using their mutual entry gives zero. Otherwise
interchanging the partners of the duplicates pairs terms of
opposite sign, also giving zero in characteristic two. As
$Hr=0$, alternation and the dimension count give
$\operatorname{im}H=\{y:y^{\mathsf T}r=0\}$. This proves
the formula.

It remains to identify what the ratio measures. Write the
returned response of child $C$ as $\gamma_C$ times its true
equality response on the returned identifiers, taking
$\gamma_C=1$ for bypass. Let $\gamma=\prod_C\gamma_C$,
which is nonzero, and $S$ be the union of those identifiers.
In the adjacent order, matching a pivot to its private scalar
has positive sign. It deletes this adjacent pair and leaves
all other positions in their order. If the private component
is unused then the pivot and the direction both participate
physically. Thus multilinearity gives exactly one factor
$\gamma_C$ for each child, common to its two possible terms.
By Section~\ref{rc:select} the denominator in this order is
$\gamma z(v_S)$. Taking $b'$ to be the input unit forces
the first pair and gives numerator $\gamma d_S$. For any
physical functional $z_0$ vanishing at the parent pivot, put
zero at the input position of $b'$ and evaluate $z_0$ on each
physical child vector for its other entries. Then the numerator
is $\gamma z_0(v_S)$ by the same expansion of \eqref{rc:border}.
The argument allows $z_0$ on several grades, by linearity.
The terms on a different grade from $z$ vanish by balance.
Cancelling $\gamma$ proves the two assertions, since we
can take $z_0$ to be each nonpivot coordinate. A change of
order has the same sign in numerator and denominator.

In detail, let $L$ be the final square \eqref{rc:biform}.
The last accumulation can store $L^{\mathsf T}$, from which
we form $\left(\begin{smallmatrix}0&L\\-L^{\mathsf T}&0\end{smallmatrix}\right)$
in row-first order. Find the unique test and input slots by
the two extra axis names. In a second array with these $2l$
slots as columns put zero for each terminal, the returned
direction for a variable slot, and $e_i$ for fixed physical
axis $i$. These three cases can be tagged by $0,1,2+i$.
Invert the alternating array. Read its input, test entry for
the scalar, and dot each row of the second array against its
test column, clearing the parent pivot at the end.
\end{proof}

\paragraph{Collecting identifiers.}
For every possible identifier, inspect both sets of $l$
slot replies and take the Boolean union. A fixed or bypassed
slot has all bits off. Child domains are disjoint. This
gives exactly the set used in the preceding expansion.
At the root no inverse column is needed. The nonzero test
on the returned support is a tie on the specified singletons
by Lemma~\ref{dc:ports} and Section~\ref{dc:physical}.
At a deferred leaf these statements refer to the exposed
label problem, so that an empty mask there has response $1$
by its definition.

For an internal test chosen by Lemma~\ref{rc:min} on the
full list, no selected child can finally have zero direction.
Indeed such a child could contribute only a scalar. It would
have to be nonzero by final regularity, with both sums zero.
Replace that response by the empty word. This divides the
test by a nonzero factor and removes the child. Expand the
other responses by Lemma~\ref{dc:ports} on the original
disjoint lists. A nonzero term remains, possibly with still
more children omitted. Thus the very same two terminals would
succeed with a proper subset of the children, a contradiction.
Since an empty set of identifiers has only the unit response
and normalization never makes a zero direction nonzero,
every selected child returns at least one identifier. This
proves the hypotheses of \eqref{ord:excess} for the
\emph{actual} answers of both passes. At the root we have
no such minimality and keep the empty outcomes in the account.

For a common bound $N$ on the physical width and number of
possible identifiers, a scan of the original page per slot
builds each grade list in physical order, including the empty
list at a fixed slot. Concatenate by computing the offsets
from the lengths. The two lists have lengths at most $l+N$.
The projection in Lemma~\ref{rc:inverse} takes $O(Nl)$
operations in addition to the inverse on $2l$ axes. The union,
zero defaults and all copies of the masks also cost $O(Nl)$.
Allowing the first flag scan, the complete cost after choice
of the square, excluding descendants, is
\begin{equation}\label{rc:post}
 O_{F,\delta}\bigl(N(l+1)+t_Rt_C+
           \mathcal M_s(l,t_R)+\mathcal M_s(l,t_C)\bigr)
                    \qquad(l>0).
\end{equation}
Here the inverse cost is included by Lemma~\ref{ar:panel}.
At $l=0$ just the scan and empty mask are needed.
\subsection{Skipping consecutive records with the same rows}\label{rc:route}

The following routing is used in a forest of physical pairs, in
particular below a boundary at which a whole physical subtree
is served by the local procedure. The upper procedure considered
later can descend directly to a virtual leaf. A broad part has
at least three axes. In the ordered forest of
Section~\ref{dc:persist} every broad part contains a physical
row. If a broad child contains all the parent's rows, then the
pivot is retained or changes from row to column.
Lemma~\ref{rs:compress} proves the same rule for restored
forests and explains its preservation at each new formation.
We use this property of the physical forest at the time of
the query. No routing pointer across a change of basis is
assumed.

Form classes of broad records with identical row set and
identical pivot side. Each class is a chain since the row set
is nonempty. From bottom to top the row sets increase by
inclusion. While the set is fixed the pivot can change sides
only once and otherwise is unchanged. Thus each class is
consecutive on the path and has a single pivot $h$. Call the first record
its base. Between successive records of a class, the child
already in the class contains all the rows. Any other children
are ordinary column pairs. A record that adds no axis needs
no extra entry in the chain. A two-axis part also needs only
a direct pointer. Indeed its descendants all have these
same two axes and every formation is unary. With zero
within-child contacts the two-axis word of the physical
leaf acquires no scalar term. A shear preserves its nonzero
coefficient in a fixed order, and reversing the pivot order
only changes sign. Extension leaves the fee of the word
unchanged. Thus its label stays fixed through every pivot
change, and storing the current tip suffices to apply the
direct rule of Section~\ref{rc:select}.

\begin{lemma}[Passing a reply through a repeated pivot]\label{rc:pass}
Suppose a child and its parent have the same pivot and no
other child is used. Every normalized reply of the child
remains a normalized reply of the parent whenever the two
queries agree on the child's tips. It has the same identifiers
and the same scalar and direction, extended by zero.
\end{lemma}
\begin{proof}
With all other choices empty and no within-child contact at
this page, the equality contraction acts trivially on
$1$ and $h\wedge v$ of the child. The shear fixes $h$ and
adds to every other axis only a multiple of $h$, which
vanishes in the wedge. The scalar and the displayed pairs
retain their price sums. A strict deficit cannot become an
equality by Proposition~\ref{dc:branch}. The displacements on
the old tips are uniform, so a single-grade test restricts
to a single grade when pulled back. Its value on the answer
is unchanged. Composition proves the same assertion through
any number of skipped records.
\end{proof}

\paragraph{Where to send a request.}
Write $L_0$ for the base and $L_1,\ldots,L_b$ for the
successive supports at strict extensions. For $b=0$ use
the base directly. Otherwise assign to each axis $i$ the least
$j\ge1$ with $i\in L_j$ and the address of that formation
page. In particular $L_0$ and $L_1\setminus L_0$ are both
assigned to the \emph{first extension}. Denote the stored index by $\iota_i$, so its value is
$j-1$. Scan for the minimum assigned index on which $z$ is
nonzero, keeping the last minimizer. Send to page $j$ the
functional
\[
      z'_i=z_i\,{\bf1}\{\iota_i=j-1\}.
\]
It is nonzero. On all of $L_j$ the two tests agree, including
the old axes where both vanish if $j>1$. If several entries
are tied, this keeps all of them. Keeping just one could
give an incorrect value through cancellation. The answer
of page $j$ is therefore sufficient by Lemma~\ref{rc:pass}.

The page itself calls the \emph{base} on the older child,
even for $j>1$. Here is why this further shortcut works.
For $j=1$ the older child is already represented by the
base. Otherwise $z'$ vanishes on $L_{j-1}$, so any successful
two-terminal selection uses at least one added column pair.
If the older child is also used, its selected tip must be a
row. Indeed if that tip were a column there would be at least
three physical columns from this tip and the new pair alone.
The only possible physical row is then $h$. The test terminal
is a row, and the input terminal is opposite $h$. The total
number of rows would be at most two in either case. This
contradicts regularity of the equal-sided square. The proof
uses the complete physical selection and works for every
successful choice, including those found after shortening
the search lists.

If this older child is bypassed, its empty answer needs no
descent. Otherwise the request to it is supported on the
selected tip's side, hence on rows. Every such coordinate
is already in $L_0$. Even if another column pair has joined
the part at each intervening layer, no tip on that side was
added. By the uniform price shift, pulling the query back to
$L_0$ preserves the equalities of prices among its nonzero
entries. It still vanishes at $h$ and still has value one at
the selected tip. Its base reply lifts through $L_{j-1}$
by Lemma~\ref{rc:pass}, with every intervening pair omitted
and no change of normalizing factor. Every other child at
this extension is direct.

Thus we make at most two nondirect visits per class, one
on an extension and one on its base. At a base different
nondirect child requests enter disjoint strict subclasses.
Indeed a child with both the same rows and pivot side would
already be a lower record of this class. Each call occurs
at most once since a selected child owns just one variable
position. Descent to a class with fewer rows or with equal
rows and the earlier pivot side strictly decreases
$2\,\#\mathrm{rows}+{\bf1}\{\text{column pivot}\}$.
This proves termination and the claim about shorter descent
in Section~\ref{rc:return}.

\paragraph{Installation and access costs.}
The two links at a head are exactly the base and the latest
entrance to this class. The broad flag is the internal-pointer
bit. To recognize a continuation check that the old pivot
is the new one and that the counts of its old and new rows
coincide. Containment turns equality of counts into equality
of row sets. A further bucket flag for the arrival of a
different old head distinguishes a strict extension.
On the first extension install its page at index zero for
all members. Later, old members retain their entries, and a
new member receives the previous extension count and the
current page. The link for the old pivot on a continuation
page is replaced by its base link. The other links are
the previous entrances. A new class starts with both links
equal to its base. These writes prove the stated meanings
by induction, including the update of a direct pair by a
swap of its ends. In particular the index on the minimum
nonzero component is always a valid page address together
with its layer number.

At simultaneous formations bucket the old row axes by old
and new heads. In a second row pass test the old heads
appearing in each bucket for more than half the new row
count, restricting to broad children. This gives the key
needed in Section~\ref{rc:cost}. A successful head must be
represented in the row pass. Each head has two fresh logical
addresses, for the formation and the selector. A common
default card array stores old heads, sides and prices. At
axis $i$ update the membership of $i$ only in the array of
its new parent. Do the same for the selector writes. The
old contact matrix, coefficient row and old link array
are shared, with at most one link override per head.
All these operations take $O(n+1)$ time for an explicit
formation round, without filling $n$ separate arrays of
length $n$. An opening reads the saved slot. If a price is
stored relative to a clock, add the signed displacement of
its position on reading it, as in the price formulas of
Appendix~\ref{full:dictionary}.

For an archived input the same fields are supplied by
Section~\ref{rs:pages}, using the interval directory and
prefix queries. In that case no explicit traversal of all
axes per record is charged or needed. A request to a selector
pointer first scans its table and writes the masked query.
Only then is the indicated formation page expanded. The page
stores a partition, the formation row and access to the
matrix. Expansion uses the equality mask at the saved
formation prices, clears self-blocks and supplies the terminal
signs in \eqref{rc:border}.

For precision, a physical file with $m_0$ rows and $p_0$
real pair names carries the size fields $R_0=2m_0+1,p_0$.
The selector scan can be capped at
$\min(n,4(R_0+p_0+1))$. This equals $n$ on every file
used here. In fact $n=2p_0+2t$ with $t\le m_0$ at issue
by \eqref{rs:room}. A request below a period boundary
keeps the header of the whole file, even when the local
cost will use fewer rows. Thus neither the scan nor the
masked vector loses any physical coordinate. If the
directory is described abstractly, use the full width $n$
for this scan. Query routing takes $O(n+1)$ scalar steps per
visited page in addition to the expansion. With logarithmic
field access use Lemma~\ref{op:paced} for this invocation,
including its selector scans and copies. The construction
uses no search oracle for classes, chains or pivot sides.
\subsection{The two charges for a forest}\label{rc:cost}

We now give the two implementations of the choice of square.
They share the same slot and cofactor procedure. Both bounds
count arithmetic and scalar table operations with unit access
to the given page fields. A paid view of these fields can be
composed as in Lemma~\ref{op:paced}. The ordinary optimization at
the terminal root has its separate cost in Section~\ref{ord:cost}.

\begin{theorem}[Physical forest]\label{rc:whole}
For $m$ row axes, at most $N-1$ physical axes and at most
$N$ possible labels, $m+1\le N$, recovery of an ordinary answer
on an ordered physical forest costs
\begin{equation}\label{rc:ordinary}
         O_{F,\delta}\bigl(\mathcal M_s(m+1,N)L(N)^2\bigr).
\end{equation}
For one query to a physical subtree, the same estimate holds
with the row count of that subtree, even when $N$ is kept
at the common width. The address directory is supplied in the
form constructed in Sections~\ref{rs:pages} and~\ref{rc:route}.
\end{theorem}
\begin{proof}
We give first the calculation at a visit. Distinguish one
broad child containing strictly more than half the rows if
there is one. Call it heavy. The check is with the original
row counts. Put $a$ equal to the number of its rows, $c$
to the other row count, and $d$ to the number of all other
axes, including those $c$ rows. If there is no heavy child,
use $a=0$, taking all axes as other axes. Use the local area
\begin{equation}\label{rc:area}
                         A=a d+(c+1)N .
\end{equation}

\emph{Search for the square.}
Keep the pivot of the heavy child in the ordinary prefixes.
Place all its other row axes and column axes at the ends
of the respective lists. Write $a_1,b_1$ for these two tail
lengths and $c_1,d_1$ for the two prefix lengths, including
the two reserved terminal positions on each side. Thus
\[
       a_1\le a,\quad b_1\le N,\quad c_1\le c+3,\quad d_1\le d+3.
\]
To expand the page, write the $c_1$ by $d_1+b_1$ top
rectangle and the $a_1$ by $d_1$ bottom left rectangle.
The missing corner is identically zero, as all those
positions belong to the same child. Use a zero default.
Insert the signed test row or column at its reserved
position before any compression. Even when inserting a
column one needs only a single write to each row. With all
the index lists and terminal data the work is $O(A)$, since
\[
 (a_1+c_1)d_1+c_1 b_1+N
   \le (a+c+3)(d+3)+(c+3)N+N=O(A).
\]
Order shared candidates by the two prefixes, then the row
tail and the column tail.

If $b_1<c_1$, retain all the tail columns. Otherwise apply
Lemma~\ref{ar:panel} to all columns of the $c_1$ by $b_1$
tail rectangle. Mark its pivot columns and list them in
their original order. The pivot columns span by invertibility
of the row operations and the zero residual rows. There
are at most $c_1$ retained columns in either case. The same
span property holds after extension by the zero corner,
restriction to selected rows and any common permutation of
the rows. In a successful physical selection at most one
tip belongs to this child. If a discarded column was used,
keep all other positions. Expanding the physical determinant
in that column gives a nonzero value for some retained
column with the same selector position. Its contact at the
heavy pivot is zero and its terminal entries were included
in the rectangle. This proves preservation of success
on the same children. The reverse transfer is direct.
There is no need to stratify the elimination by price.
For a successful replacement with all other positions fixed,
grade balance forces the replacement to have the same grade
as the discarded column. After decoding the answer, return
to the original page and use \emph{all} tips of the selected
grade as in Section~\ref{rc:return}.
Compute the column sublist once. The row tail receives no
such elimination.

For the tail \emph{rows}, put $w=c_1+d_1+1$ and try consecutive
blocks of size $w$, with indices $0$ through
$\lfloor a_1/w\rfloor$ inclusive. Thus a possible last empty
block is tried too. For each block keep all prefix positions,
the retained column list and just these tail rows. In each
list keep prefix addresses and number the retained tail
consecutively starting at the prefix length. The inverse
maps are direct lookups in the two lists of retained indices.
Copy the smaller rectangle by these two lookups per cell.
For a retained shared axis write its new side address and
keep its original selector label. The heavy group keeps
both selector keys even if all its retained axes are columns.
The pure pairs and terminals use only the prefixes.
Run one shortest augmentation by Section~\ref{rc:select}.

Each successful physical choice uses at most one tail row.
Some block therefore has a success, including when the heavy
child is unused. Conversely success on any block is valid
on the full list, since all its positions are original ones.
Start with a failure flag and on each success overwrite the
answer, scattering the shared bits to their original indices
and copying the pure bits. Initializing with a zero default
and writing only true bits after scanning the compact list
suffices. This returns the last success. Only existence of
success is needed for this version.

For a block the row count of the ordinary matrix is
$O(c_1+\min(w,a_1)+1)$ since every shared group other
than the heavy one owns a prefix row. The shared prefix
has at most $c_1+d_1$ axes, there are at most $d_1/2$
pure pairs before adding the two terminal pairs, and
the retained row and column tails have at most $w,c_1$
entries respectively. Thus the ordinary width in
\eqref{ord:dims} is $O(w)$. All index and bit loops on
the block use these compact dimensions. In particular
there is no width-$N$ initialization or final output scan
per block. Corollary~\ref{ord:direct} includes layout,
completion and decoding on these dimensions. Using
$c_1+1\le w$, the sum over blocks is bounded by
\[
 O\bigl((1+a_1/w)(c_1+1+\min(w,a_1))wL(64w)\bigr)
           = O\bigl((a_1+c_1+1)wL(64w)\bigr).
\]
Here the product with $a_1/w$ uses $c_1+1+\min(w,a_1)\le2w$
and the remaining product uses $\min(w,a_1)\le a_1$.
Since $w\le2d+7\le10N$, $aw\le2ad+7N$ and
$(c+1)w\le10(c+1)N$, this is $O(A L(640N))$.

\emph{Returning the answer.}
The selected physical row count $l$ is at most $c+4$, counting
two positions of the heavy child and two terminals. It is
also at most $4(c+1)$. At most one of the two lists of
variable candidates contains heavy tips. This is because
at most one tip of that child can be selected and the operation
in Section~\ref{rc:return} expands just its grade on its side.
In all cases $t_R\le l+c+a$ and $t_C\le l+N$. If no
heavy tips occur on the row list, $t_R\le l+c$, giving
$t_Rt_C=O((c+1)N)$. Otherwise none occur on the column
list, so $t_C\le l+d$ and
\[
  t_R t_C\le \bigl(a+5(c+1)\bigr)\bigl(d+4(c+1)\bigr)
             = O\bigl(ad+(c+1)N\bigr),
\]
using $a,d,c+1\le N$. In both cases the product and
$N(l+1)$ of \eqref{rc:post} fit $O(A)$.
With $m$ now the row count at the root of the problem
being bounded, put
\[
                G=\frac{\mathcal M_s(m+1,N)}{(m+1)N}\ge1 .
\]
For the matrix operations of \eqref{rc:post} and of the
column elimination, each short dimension $z$ is at most
$8(c+1)$, including $2l$ for the inverse. Each long
dimension $t$ satisfies $z\le t\le8N$. By monotonicity
of the per-row price in Lemma~\ref{ar:panel},
\[
  \mathcal M_s(z,t)\le z\mathcal U_s(8(m+1),8N)
             =O_{F,\delta}((c+1)NG).
\]
This argument uses the common width even for a short local
rectangle. There are a bounded number of such matrix fees
per visit. In particular the column elimination is done only
once. Thus a visit, including routing, selection and direct
child replies, costs $O_{F,\delta}(A G L(640N))$. At the
root take $a=0,c=m$ and use only the supplied square. Its
side is at most $m$ by physical regularity. If $m=0$ there
can only be the empty root or direct leaves and the scans
fit $O(N)$.

\emph{Summing the areas.}
Here are details to allow repeated supports and even an
arbitrarily long chain of column extensions. For each class
let $P$ be the support at its base and $Q$ its final support.
Their row sets are identical and nonempty. Distinct classes
which meet are ordered, with the smaller $Q$ contained in
the larger $P$. If the two sets are identical, use increasing
$2\,\#\mathrm{rows}+{\bf1}\{\text{column pivot}\}$ to
break the tie. This follows from the inheritance rule in
Section~\ref{rc:route}. There are at most $4m+2$ classes.
Indeed the distinct nonempty row sets are laminar. Adding
singletons and the whole row set gives a tree with $m$ leaves
and at least two children at each internal vertex if $m>0$.
There are at most $2m-1$ distinct sets and up to two sides
per set. For $m=0$ there are no broad parts.

At the base visit call a row light if outside the heavy child.
At an extension visit the entire old part is heavy and there
are no light rows. Each time a row is light at a base, any
further nondirect descendant containing it has at most half
the number of rows. Hence
$\sum c=O((m+1)L(m))$, allowing the extra root. Each
product $ad$ counts ordered pairs consisting of a heavy row
and an axis outside that child. In the actual descent those
two coordinates cannot occur together again in a child.
At an extension only the base and added direct pairs can be
called. The base is contained in the heavy part. Above this
visit, the full set of the class was in a single child.
Disjoint descendant calls also have disjoint axes. Thus
$\sum ad\le mN$. Counting at most two visits per class gives
\[
             \sum A=O\bigl((m+1)N L(m)\bigr).
\]

The same estimate holds for allowances fixed \emph{before}
the queries and the outcomes of the substitutions are known.
A query can enter any one of the extensions, so we will
also prove this stronger statement.

\begin{enumerate}
\item Give each of the $C$ classes a lower and an upper
vertex, in that order, and add a common root. Each vertex
has its own token. Order different classes by the strict
inclusion order just described with its tie rule. For every
axis $i$ allow the four copies $(i,b,e)$, $b,e\in\{0,1\}$.
Both vertices of a class contain the copies $(i,0,0)$ for
$i\in Q$. For $(i,1,0)$ take $i\in P$ in the lower and
$i\in Q$ in the upper vertex. Each vertex also contains its
own token and those of its descendants. The root contains
all copies and tokens. Mark $(i,0,0),(i,0,1)$ for each row $i$.
Thus the two vertices have precisely the marks for the
class rows and the root has $2m$ marks. Intersecting vertex
sets are strictly nested for distinct vertices. Indeed the
smaller class's $Q$ is contained in the larger one's $P$,
and the vertex tokens ensure strictness even when $P=Q$.
With $n$ physical axes the padded width, counting one spare,
and vertex count satisfy
\[
      4n+2C+2\le12(n+1),\qquad
      2C+1\le12(2m+1).
\]
Use $\widehat N=\max\{N,4n+2C+2\}$ for the common
padded width. This also covers every label address.
\item The upper vertex takes the lower as its heavy set.
At a visit to an extension use $(i,0,0)$ for earlier axes
and $(i,1,0)$ for the entering columns. Such a column lies
outside $P$, so its second copy is outside the heavy set.
All the earlier axes are inside. At the lower vertex use
$(i,0,0)$ for the base visit and take the upper vertex of the
broad child class containing more than half the rows, if
present, as the heavy set. That child is the final record
of its own class. Thus the chosen vertex tests membership
in precisely that child on the relevant copies. Use the
empty heavy set if the child does not exist and at the
common root. In each case the marked heavy count, marked
outside count and total outside count of the padded vertex
dominate $a,c,d$, respectively.
\item At an upper vertex every proper descendant is inside
its heavy set. At a lower vertex each proper descendant is
in a child class or below it. The child either gives the
chosen set or is disjoint from it with at most half the
rows. At the common root the extra copies guarantee the
half bound. Hence the marked light charges again decrease
available row counts geometrically on each path. A marked
heavy axis and an outside token or copy counted together
at one vertex cannot occur together at a lower one. Indeed
every descendant containing the first is inside its heavy set. The
sum of these products is bounded by the product of the
padded dimensions. The vertex count also pays one width per vertex. In a fixed subtree with $u_0$ rows the
descendant classes use subsets of just those rows, and the
same laminar count gives at most $12(u_0+1)$ vertices there.
Use the common padded width in this local argument.
\end{enumerate}

All recursive calls at one visit are charged to disjoint
proper descendant sets, omitting direct replies covered at
the calling slot. In fact an extension can call only its
lower vertex besides direct pairs, and different children
of a base or of the root have disjoint vertex sets.
The sum of the allowances on a vertex and its descendants
therefore covers its local work and all recursive work
without multiplying the constants at successive levels.
For either the whole file or one subtree, let $m$ now be
the relevant row count. The resulting padded area bound
is $O((m+1)\widehat N L(m))$. For any local row allowance
$r\le2m+1$ with $r\le\widehat N$, use
\[
 \mathcal U_s(r,\widehat N)\le
 \mathcal U_s(12(m+1),12N)=O_{F,\delta}(NG)
\]
by Lemma~\ref{ar:panel} and \eqref{ar:matcost}. Thus the
factor in the padded visit estimate corresponding to $G$
is at most $O_{F,\delta}(NG/\widehat N)$. Multiplying by
this factor and $L(640\widehat N)$ proves \eqref{rc:ordinary}.
There is no factor equal to the uncompressed history height.
\end{proof}

\begin{theorem}[Across the visible levels]\label{rc:upper}
Let $m'\ge1$ bound the row count, $N\ge m'$ the common
width including the identifier range, and $D'$ an upper
bound on the number of internal pages along any path before
a boundary, excluding the root. Assume each broad part has
a row. For $H\ge1$ stop at direct pairs, marked virtual
leaves, or ordered physical subtrees with at most $H-1$ rows.
A root of side $\ell$ returning $k$ identifiers costs,
on these pages and their boundary calls,
\begin{equation}\label{rc:uppercost}
 O_{F,\delta}\!\left(N+Nm'\bigl((D'+1)L(640N)+\beta\bigr)
   +N E_\alpha(\ell)+N E_\alpha(k)\right),
\end{equation}
where $\alpha=s-1$, $\beta=H^{1/4+\delta} L(N)^2$
and $E_\alpha$ is as in \eqref{ord:excess}. Constant enlargements
of $N$ to store the terminal positions are harmless.
\end{theorem}
\begin{proof}
Use the full two-terminal construction at each internal page
above the stops. At a page with $q$ rows the two extra gates
give at most $q+2$ physical row positions. In particular the
contact rectangle including its two reserved rows and columns
has row count at most $q+2$ and column count at most $N+2$.
Forming the index lists takes $O(N)$ scalar steps. Each of
the at most $q$ shared groups has a physical row, so the
selector rows, pure pairs and completion fit height $O(q+1)$
and width $O(N)$. More precisely the row count of the
rectangle plus one is at most $8q$ when $q\ge1$, and the
sum of both counts plus one is at most $10N$. The shortest
search in Corollary~\ref{ord:direct}, including the expansion
to selector keys, costs $O((q+1)N L(640N))$.
The selected square has side $l=a_*+1\le q+2$, and
$t_R\le q+l$, $t_C\le N+l$. In \eqref{rc:post} the
candidate rectangle fits the same area. The other terms are
bounded by
\[
       O_{F,\delta}\bigl(N(q+1)+N E_\alpha(a_*)\bigr).
\]
Indeed the first alternative of \eqref{ar:matcost} gives
$O(Nl^\alpha)$. For $a_*\ge2$ use $a_*+1\le3(a_*-1)$,
and for $a_*=1$ use the constant $2^\alpha$.
At the root there is no internal search. The same argument
uses $l=\ell$ and bounds its extra term by
$O_{F,\delta}(N+N E_\alpha(\ell))$.

A two-axis physical component can be dispatched directly.
For the other internal pages $q\ge1$ by the row property.
The sum of the row counts of selected children is at most
$q$, by disjointness. In particular at any one depth the sum
of the positive row counts is at most $m'$. There are at
most $2l\le 2(q+2)\le 8q$ positions over the two sides.
The root has $2\ell\le2m'$ positions. An $O(N)$ charge
per position is allowed for masks, routing and terminal work
even on a child with no row. This pays also for virtual-leaf
scans. At a physical stop use a separate range for the
original identifiers. Treat the unused virtual bits as zero.
No list for another stop needs to be visited.

For a small broad physical subtree with $u_0$ rows,
Theorem~\ref{rc:whole} gives at most
\[
        O_{F,\delta}\bigl(N (u_0+1)^{5/4+\delta} L(N)^2\bigr)
           =O_{F,\delta}(Nu_0\beta),
\]
since $1\le u_0$ and $u_0+1\le H$. The boundary subtrees
are disjoint over the entire call, so $\sum u_0\le m'$,
including those attached directly to the root. Thus their
term uses $\beta$ only once. These bounds prove the linear terms,
with the flag scan allowed also at the empty root.

For the remaining charges apply Lemma~\ref{rc:min} on the
full pages. As proved after Lemma~\ref{rc:inverse}, their
$a_*$ children all have positive identifier counts, and
their disjoint masks form the returned mask. By
\eqref{ord:excess} the sum of $E_\alpha(a_*)$ over this
subtree of internal calls is at most $E_\alpha$ of its own
output size. This is induction from the stops, where there
is no such charge. Over children of the root use the weaker
sum inequality of Section~\ref{sec:response}, which allows
empty replies. It gives $E_\alpha(k)$. The root square is
charged separately, without a comparison of $\ell$ to $k$.

More explicitly, scale the constants in $\beta$ and the
linear and nonlinear charges by fixed factors depending
on $F,\delta$. With $c_*>0$ covering the page work, use a
per-row allowance at remaining depth $j$
\[
            R(j)=N\bigl((c_*+8)j L(640N)+c_*\beta\bigr).
\]
At depth allowance $j\ge1$ reserve $N+wR(j-1)$ for a
slot assigned $w$ child rows. Assign the child rows only
at the variable slot and zero at other slots. The charges
can be reserved even for bypasses. Taking $q=m'$ at the
root, they sum to at most $8qN+qR(j-1)$. This and
$c_* q N L(640N)$ for local work fit $qR(j)$. A fixed
common factor covers constant multiples of $N$ at the
individual slots. The extra amount propagated upward is
$c_*N E_\alpha$ evaluated on the actual returned mask
size. It covers the children's extra amounts and the local
nonlinear cost by the preceding inequalities. At the root
add the prepaid $c_*N E_\alpha(\ell)$ and start with
$j=D'+1$. Hence the estimate is for one execution even
when the second pass chooses its recursive arguments from
the output of the first.
\end{proof}

\paragraph{Where to stop and what to charge to the calling band.}
Use $D=u^2$, $h=u^4$, $B=u^8$, $M=u^{12}$ in this paragraph.
At entry in Section~\ref{rs:perioddepth} the first crossing
on a path means that the positive length \emph{through} that
record first exceeds $4D$. Such a stop with at least $4h$
rows is represented by a marked virtual leaf. The other
positive stops retain their real subtrees. A path with no
crossing ends at a flat pair. Ignore the isolated gate pairs
in these rules.

At a restart the hidden domains remain fixed, whereas real
stops can change. On a real path use the first crossing of
$4D+\theta$, where $\theta<D+2$ is the elapsed number of
ticks. It is important to bound the current row count at a
\emph{renewed} stop. Lemma~\ref{rs:sight} applies to every
broad real record $X$ whose inner end lies beyond the new
threshold. Indeed, for pivot sign $\sigma_h\in\{1,-1\}$,
\[
   2(r_X-\sigma_h)=\sum_{i\in X}\sigma_i-2\sigma_h+|X| .
\]
By \eqref{rs:formation} the right side is invariant on a
surviving record at a turn. The inherited inequality
\eqref{rs:bequest} is $r_X-\sigma_h\le H-2$, where $H=4h+2$,
so $r_X+1\le H$. A real two-axis record is direct. Hidden
domains start with at least $4h$ rows and retain at least
$4h-2$. The length strictly above a stop is at most
$4D+\theta\le5D+1$, even on a path ending in a flat pair.
Positive lengths are integers, so $D'=5D+2$ suffices for
the upper levels, including the inspection of a marker.
Between renewals a marked positive record cannot open.
The two coefficients of a normalized reply do not depend
on its positive length, and shifts of tip prices are uniform.
Thus an unchanged physical stop can answer from the saved
page. A turn rebuilding the subtree supplies its new
ordered directory.

For the upper header use a depth allowance $D'+1$ including
the root and an integer bound $n+D'+1$ on both this depth
and the number of physical rows. Here $n$ is the width
of the file at its issue. For $p_*$ real labels the possible
exposed labels fit in $p_*+n$ positions. We can allow
$12(n+1)$ for the width of any padded real subtree and
$D'\le100(N+1)$ for the scan parameter. These bounds
follow from \eqref{rs:room}, $D\le M\le N$, and persist
when axes are removed. The extra preparations and read
prices for the period directory are charged in
Sections~\ref{rs:pages} and~\ref{rs:perioddepth}.

In either outer band one invocation of \eqref{rc:ordinary}
with $m=O(M)$ costs $\widetilde O(N M^{5/4+\delta})$,
with coefficient $u^{15}$ after factoring out $NM^\delta$
and logarithms. For the middle call the row term in
\eqref{rc:uppercost} has coefficient $O(u^{14})$ since
$H^{1/4+\delta}=O_\delta(u M^\delta)$ and $D'=O(u^2)$.
A quiet return has $\ell\le 2\rho=O(B)$ by
\eqref{ord:exact} and \eqref{band:competitive}, and $k\le4B$
by Section~\ref{rs:interface}. Hence each nonlinear term
has coefficient $O_\delta(u^{10})$. On any return $\ell$
is at most the physical row count. For $k$ use regularity
\emph{after} substitution on the exposed choices. Each
nonempty terminal label contributes exactly two physical
axes, and these pairs are disjoint. Together with the $d$
specified singleton axes the regular test has $2k+d$
axes and equal side counts, so $k+d/2$ is at most the same
row bound. This gives coefficient $O_\delta(u^{15})$ even
without quietness. The two bounds are used in
Section~\ref{band:middlecost}. They do not identify the
ordinary root distance with the number of labels.

\paragraph{Finite recursion bounds.}
On the padded physical forest use $R=2m+1$ for the
whole file. A local stop still carries the global $R$.
At a vertex whose descendant set, including itself, has
size $b$, use the rank $b(8R+3)$, with the next child
allowance below $(b-1)(8R+3)+1$. Indeed containment is
strict, and the two passes are sequential with
$\lceil\log_2 l\rceil\le l\le8R$ for each positive side
$l$. Thus $1+\lceil\log_2 l\rceil$ further levels fit
strictly between these ranks. With at most $12R$ vertices,
$12R(8R+3)+1$ suffices. The upper procedure uses the same
bounds with its own header and decreasing remaining depth,
and invokes the physical routine with its own bound at
a real stop. These bounds require a fixed number of integer
operations on the size fields. All tests, including those
at empty roots and at the last failed strip, are charged
on the actual recursion.
\clearpage
\section{Exchanging and restoring a weighted dictionary}\label{full:restore}

A weighted search reuses a tree after its basis changes. Three effects
must be distinguished. A tight exchange changes the underlying basis,
an observation changes the price of certain atomic axes, and a period
boundary replaces whole subtrees by exposed coordinates or puts them
back. In each case the numerical algorithm must be able to continue
with the dictionary it has actually computed. We give constructive
proofs of these transitions and their costs. We use the static
dictionary and motion results of Appendix~\ref{full:dictionary}.
The exterior algebra below proves that certain small arrays suffice.
Its exponentially many coordinates are never stored or traversed.

Throughout this chapter $M=u^{12}$, $N\ge M$ are the capacities of
Section~\ref{sec:bands}. Smaller matrices use local bounds written
explicitly. We write $\widetilde O$ for bounds omitting polylogarithmic
factors, keeping the matrix exponent slack $\delta$ explicit.
Statements about a time bound refer to unit-cost scalar instructions
and indexed array accesses. Elementary scan and matrix costs
are quoted at unit read price unless a read price is displayed.
As in Section~\ref{op:reserve}, a current read price $Q$ costs
at most a factor $Q$ on such an entire computation, including
the auxiliary arrays. Every total bound with $\widetilde O$
includes the polylogarithmic read prices in force there.
For a temporary table with a larger reserve we specify the
part of the computation to which it applies.

\subsection{A normal form for boundary changes}\label{rs:spin}

\paragraph{Conventions.}
Fix a finite ordered set $E$ of axes. The side of an axis is
$\sigma_i=1$ on the row side and $\sigma_i=-1$ on the column side.
Its integer price can differ from one boundary to the next.
We use $p(J)=\sum_{i\in J}p_i$ and likewise for sides.
A branch acts on all axes beneath it. Extend it by the identity
on other axes if necessary. A change on a vector of exterior
degree one acts on the right on its \emph{row} of coordinates.
The dual action on a column of contacts therefore uses the inverse
on the left. This distinction fixes both the signs in a pivot and
the direction of the price comparisons. In an operator
product the rightmost operator acts first.

Let $e_J$ be the wedge of the axes in $J$ in increasing order.
Put $1=e_\varnothing$ and let $\pi_0$ read the coefficient of $1$.
Write $c_i$ for left multiplication by $e_i$ and $\partial_i$ for
contraction by the corresponding coordinate functional on the left.
On $e_J$ insertion or deletion at $i$ has sign
$(-1)^{|\{j\in J:j<i\}|}$ and gives zero if impossible. In particular
\begin{equation}\label{rs:car}
 \begin{gathered}
 c_i^2=\partial_i^2=0,\quad
 c_ic_j+c_jc_i=\partial_i\partial_j+\partial_j\partial_i=0,\\
 \partial_i c_j+c_j\partial_i=[i=j]\,\mathrm{Id}.
 \end{gathered}
\end{equation}
Indeed, at distinct positions exactly one of the two orders changes
the sign at the larger position. At the same position exactly one
of the two mixed products acts as the identity on a given monomial.
These equations hold over any field, including characteristic two.

For an alternating matrix $A$ and an invertible matrix $S$, use
\begin{align}
 \mathcal C(A)&=\prod_{i<j}(1+A_{ij}\partial_j\partial_i),&
 \mathcal E(A)&=\prod_{i<j}(1+A_{ij}c_i c_j),\label{rs:operators}\\
 \mathcal L(S)e_i&=\sum_j S_{ij}e_j,&
 F_i&=c_i+\partial_i .\nonumber
\end{align}
Extend $\mathcal L(S)$ multiplicatively on exterior products.
In each product in \eqref{rs:operators} the factors commute, since
two repeated insertions or two repeated deletions vanish, and
interchanging two disjoint pairs costs four transpositions.
Thus $\mathcal C(A)\mathcal C(B)=\mathcal C(A+B)$ and the same holds
for $\mathcal E$. The operator $\mathcal C(A)$ removes any number of
disjoint pairs, weighted by their contacts and the sign of moving
each removed pair to the front. The empty coefficient
$r_A(e_J)$, where $r_A=\pi_0\mathcal C(A)$, is zero in odd degree
and is the Pfaffian of $A[J]$ in even degree. This follows by
expanding the product, since the surviving terms are precisely
perfect pairings with their permutation signs. For an ordered list
of distinct axes, the corresponding coefficient uses that list's
order. We take the empty Pfaffian to be one. For $\mathcal E(A)1$,
the coefficient of $e_J$ has the same formula.

Each $F_i$ squares to the identity and distinct $F_i$ anticommute.
Write $F_J$ for a product in a specified order, and use the reverse
order for its inverse. The operator $F_J$ sends $e_I$ to a signed copy of
$e_{I\triangle J}$. Different orderings change the product only by
a global sign. On the other hand, the signs of its values on different
inputs matter. In particular the sign of $F_J^{-1}$ on $e_I$ divided
by its sign on $1$ is
\begin{equation}\label{rs:sign}
     (-1)^{\sum_{i\in I}|\{j\in J:i<j\}|}.
\end{equation}
Before each toggle the two intermediate occupied sets still have
symmetric difference $I$. Consequently the sign ratio contributed
by that toggle counts exactly the elements of $I$ below it.
This argument permits arbitrary overlap of $I$ and $J$.

We shall use the identities
\begin{equation}\label{rs:movecontraction}
 \mathcal L(L)\mathcal L(S)=\mathcal L(SL),\qquad
 \mathcal C(Z)\mathcal L(S)=\mathcal L(S)\mathcal C(SZS^{\mathsf T}).
\end{equation}
The first follows on generators. For the second, applying
$\mathcal C(Z)$ after the change of coordinates contracts the
images of two vectors $x,y$ with coefficient
$xS Z S^{\mathsf T}y^{\mathsf T}$. Multilinearity of the expansion
over partial pairings gives the equality on arbitrary products,
with the same signs on both sides.

\begin{lemma}[Normal form with nonzero empty coefficient]\label{rs:normal}
Let $B$ be a product of the operations in \eqref{rs:operators} and
their inverses, involving an even number of toggles. If
$\gamma=\pi_0B1\ne0$, then there is a factorization
\begin{equation}\label{rs:factor}
         B=\gamma\mathcal E(Z)\mathcal L(M_0)\mathcal C(A).
\end{equation}
Here $M_0$ is invertible. After division by $\gamma$, the coefficients
from one axis to one axis are the entries of $M_0$, those from two
axes to the empty set are the upper entries of $A$, and those
from the empty set to two axes are the upper entries of $Z$.
Both $A$ and $Z$ are alternating. The assertion applies on the
whole exterior algebra.
\end{lemma}
\begin{proof}
The operators $c_i,\partial_i$ are linearly independent. Apply a
linear relation first to $1$, then to each $e_j$. Their span is
invariant under conjugation by every factor and its inverse.
To check this, use \eqref{rs:car}. Conjugation by $1+a c_ic_j$
fixes the $c_k$ and adds $a([k=j]c_i-[k=i]c_j)$ to $\partial_k$.
Conjugation by $1+a\partial_j\partial_i$ fixes the $\partial_k$
and adds $a([k=i]\partial_j-[k=j]\partial_i)$ to $c_k$.
In each case changing $a$ to $-a$ gives the inverse.
Conjugation by $F_i$ interchanges $c_i$ and $\partial_i$
and negates all operators at other positions. For $\mathcal L(S)$
the two images are $\sum_j S_{ij}c_j$ and
$\sum_j(S^{-1})_{ji}\partial_j$. The latter formula follows by
evaluating the transformed contraction on the images of the basis
vectors and extending by the signed product rule.

Define $A,Z$ from the indicated coefficients. The even operator
\[
      D_1=\gamma^{-1}\mathcal E(-Z) B\mathcal C(-A)
\]
has $\pi_0D_1 1=1$, zero degree-two component in $D_1 1$ and
$\pi_0D_1(e_i\wedge e_j)=0$ for all $i,j$.
Indeed, the contraction on the right subtracts precisely the
vacuum entries read from two inputs, and the creation on the left
subtracts precisely the two outputs from the vacuum.

Each $D_1\partial_i D_1^{-1}$ annihilates $D_1 1$. Its contribution
to degree one can come only from creation on degree zero or
contraction on degree two, and the latter degree is absent.
Thus it is a linear combination of contractions alone.
Their conjugates are independent, so every contraction annihilates
$D_1 1$. Reading any nonempty coefficient by deleting one of its
indices proves $D_1 1=1$.

Next apply $\pi_0D_1(D_1^{-1}c_iD_1)=0$ to $e_j$. All creation
terms give zero by the two-input calculation. The only remaining
coefficient is that of $\partial_j$. Thus inverse conjugation
preserves the creation space, and dimension implies the same for
forward conjugation. Writing $D_1c_iD_1^{-1}=\sum_j(M_0)_{ij}c_j$
gives an invertible matrix. Apply the equality successively to
$c_{i_1}\cdots c_{i_b}1$ to obtain $D_1=\mathcal L(M_0)$.
The degree-one entries are unchanged by the contraction on the
right and the creation on the left. This proves \eqref{rs:factor},
including the asserted formulas, without division by two.
In particular, on any input $x$ the same identity reads
\[
 Bx=(\mathcal L(M_0)\mathcal C(A)x)\wedge B1 .
\]
Indeed $B1=\gamma\mathcal E(Z)1$ is even and commutes with
every exterior word. Thus this form also describes the entire
residual factor without recovering $Z$ in the program.
\end{proof}

\paragraph{Price and side of a change of coordinates.}
Say a coefficient from $I$ to $J$ respects the grades
$(p,\sigma),(q,\tau)$ if, whenever nonzero, it has
$p(I)\ge q(J)$ and $\sigma(I)=\tau(J)$. This property passes
to a product of operators when the intermediate grades agree.
If $B$ in Lemma~\ref{rs:normal} respects the grades, the indicated
one- and two-axis coefficients give
\begin{equation}\label{rs:grades}
 \begin{aligned}
  A_{ij}\ne0&\ \Longrightarrow\ p_i+p_j\ge0,\quad \sigma_i+\sigma_j=0,\\
  (M_0)_{ij}\ne0&\ \Longrightarrow\ p_i\ge q_j,\quad \sigma_i=\tau_j,\\
  Z_{ij}\ne0&\ \Longrightarrow\ q_i+q_j\le0,\quad \tau_i+\tau_j=0 .
 \end{aligned}
\end{equation}
If also $p(E)=q(E)$, choose any nonzero term of $\det M_0$.
Every one of its price inequalities must be equality. The number
of axes of each grade is the same on both sides. In particular,
for each side, $\mathcal L(M_0)$ maps the span of single axes
of price at most $b$ bijectively onto the analogous space at the
output, by inclusion and equal dimension. Thus $M_0^{-1}$ has
the reverse inequalities with the roles of $p,q$ exchanged.
The induced maps on individual price levels are invertible.
For exterior products this controls the equality case, since a
strict loss in any factor cannot be compensated by a gain elsewhere.
More generally, for a grade-respecting operator $U$ write
$U_{=}$ for the matrix obtained by setting all price-losing
entries to zero. For compatible grades,
\[
                   (VU)_{=} = V_{=}U_{=} .
\]
Indeed every summand surviving at equality must use equality in
both steps. If both $U$ and $U^{-1}$ respect their respective
grades, their equality matrices are therefore inverse. They also
give inverse maps on any two designated subspaces carried into
one another in the two directions at equality.

\begin{lemma}[Reversal on all input coordinates]\label{rs:principal}
For an alternating $K$, let $T$ be an even set and
$\gamma=r_KF_T^{-1}1$. Then $\gamma\ne0$ precisely when $K[T]$
is invertible. In the order $T,E\setminus T$, write
\[
       K=\begin{pmatrix} A&B\\-B^{\mathsf T}&D_0\end{pmatrix}.
\]
If $\gamma\ne0$, then
\begin{equation}\label{rs:ppt}
 \gamma^{-1}r_K F_T^{-1}=r_{K'},\qquad
 K'=\begin{pmatrix}
     A^{-1} & A^{-1}B\\
     B^{\mathsf T} A^{-1}&D_0+B^{\mathsf T}A^{-1}B
    \end{pmatrix}.
\end{equation}
\end{lemma}
\begin{proof}
Up to sign $\gamma$ is the Pfaffian of $A$. To check the
nonvanishing test directly, if $A$ is nonzero choose a nonzero
entry off the diagonal, permute its two indices to the front,
and use simultaneous row and column additions to clear the
other entries in those rows and columns. The Pfaffian changes
by the determinant of the basis change, by multilinearity and
alternation of the pairing expansion. The resulting two-axis
block contributes its nonzero upper entry to the Pfaffian and
has rank two. Induct on the remaining block, taking the empty
block invertible and a positive-size zero block singular.

For an ordered list $x_1,\ldots,x_d$ of vectors write
$r_K(x_1,\ldots,x_d)$ for the value on their exterior product.
Expansion at the first position gives
\[
 r_K(e_i,x_1,\ldots,x_d)
   = \sum_{j=1}^d(-1)^{j-1}K(e_i,x_j)
                    r_K(x_1,\ldots,\widehat{x_j},\ldots,x_d).
\]
The identity holds with repetitions, since pairing off two
identical vectors contributes zero and interchanging their
partners cancels the other terms in pairs. Thus, also when $i$
is among the inputs, $r_Kc_i=\sum_j K_{ij}r_K\partial_j$.
Put $r'=\gamma^{-1}r_KF_T^{-1}$.
Conjugation by the even product $F_T$ sends $c_i,\partial_i$ to
$-\partial_i,-c_i$ for $i\in T$ and fixes both outside $T$.
Let $Y=E\setminus T$ and denote columns of functionals by
$r'c_T$ and so on. The equations become
\[
 A(r'c_T)=r'\partial_T+B(r'\partial_Y),\qquad
 r'c_Y=B^{\mathsf T}(r'c_T)+D_0(r'\partial_Y).
\]
Solving for $r'c_T,r'c_Y$ gives $r'c_i=\sum_j K'_{ij}r'\partial_j$.
These equations and $r'1=1$ determine every coefficient by
induction on degree. The matrix is alternating. In particular
$x^{\mathsf T}A^{-1}x=0$ by writing $x=Ay$, and the lower
right block is a sum of alternating forms. This proves
\eqref{rs:ppt} also in characteristic two.
\end{proof}

\paragraph{What is pivoted in the program.}
Take $K$ bipartite with row--column block $C$.
A nonsingular selected block has the same number of rows as
columns, since otherwise its rank is at most twice the smaller
number. Put the selected axes first on each side, so that the
row--column block is $\left(\begin{smallmatrix}P&Q\\R&S\end{smallmatrix}\right)$.
Its selected alternating block has inverse
$\left(\begin{smallmatrix}0&-P^{-\mathsf T}\\P^{-1}&0\end{smallmatrix}\right)$.
After switching the side of every selected axis, read the old
selected columns first as rows and the old selected rows first as
columns. Equation \eqref{rs:ppt} gives the new rectangle
\begin{equation}\label{rs:rectangle}
 \begin{pmatrix}P^{-1}&P^{-1}Q\\-RP^{-1}&S-RP^{-1}Q\end{pmatrix}
 =
 \begin{pmatrix}P&0\\R&I\end{pmatrix}^{-1}
 \begin{pmatrix}I&Q\\0&S\end{pmatrix}.
\end{equation}
The expression on the right is precisely the change of basis
in fundamental coordinates. A change of basis of the two columns of a
pair acts on nonbasic columns by right multiplication, and on
basic coordinates by the inverse on the left. Thus when its side
switches, the same two-vector representation is retained with
the correct dual action. Each unconsumed auxiliary gate has
a zero row before the pivot, so its row remains zero by the
bottom blocks of \eqref{rs:rectangle}. An unselected singleton
row (the active leg) remains basic. Any consumed singleton was a basic axis
and now occupies a nonbasic column. Delete that column with its
isolated auxiliary gate. At the level of exterior coefficients
this restricts \eqref{rs:ppt} to the remaining input axes.
No extra sign change of a pair is necessary.
\subsection{The same positive branches after a tight exchange}\label{rs:legs}

\paragraph{Full coordinates of a branch.}
Use the invariant of Definition~\ref{dc:static} and
Lemma~\ref{dc:ports}. Here stationary means that the full
contact and price conditions hold at the time in question.
The algebra also applies at a legal interruption of a motion.
It uses no assertion about the next alarm or the optimality of
the current basis.
An ordinary leaf has two axes of the same side, used together or
not at all. Allow also a boundary where a subtree has been put
aside. This leaf has a distinguished axis $h$ and permits the
empty choice or any two axes $\{h,i\}$, $i\ne h$. Its exposed map
is the identity. We explain in Section~\ref{rs:defer} how the internal map
of such a leaf is maintained. Real or virtual leaf inputs are even.
Residual singleton axes lie at the root, outside all positive
branches. A stationary exchange uses only the active leg of each
consumed singleton. Its isolated partner stays out of the pivot.
Give each atomic axis $i$ its current signed fee $\pi_i$
in these uncontracted coordinates. Put
$w(U)=\sum_{i\in U}\pi_i$ and
$\beta_X=\sum_{i\in T\cap X}\sigma_i$ for an exchange
support $T$. At any intermediate price vector $p$ we write
$p(U)=\sum_{i\in U}p_i$.

Let $X$ denote both a branch and the set of its axes. At its lower
end take the direct sum of the output coordinates of its children.
Write $p^0$ for their prices, $A_X$ for the alternating form of
contacts between distinct children and $h$ for the pivot of $X$.
A positive branch has length $\ell_X>0$. At its upper end the prices
are
\[
 p_h=p^0_h+\ell_X,\qquad p_i=p^0_i-\ell_X\quad(i\ne h).
\]
The shear $S_X$ is the identity with column $h$ replaced by
$\rho$, $\rho_h=1$. In the row convention $S_X$ is the transpose
of the forward vector map $T$ of Section~\ref{dc:make}. For $\rho_i\ne0$
the axis $i$ has the same side as $h$
and $p^0_i\ge p^0_h$. The local operation, before the change in
prices, is $\mathcal L(S_X)\mathcal C(A_X)$. Its nonzero
coefficients preserve side sums and cannot raise the price of an
input monomial. Indeed,
each contact removes a pair of opposite sides whose price sum is
nonnegative, and the shear can replace $e_i$ only by itself or a
multiple of $e_h$ of no higher price. After the change in prices,
we use the price bound only for legal leaf inputs. Such inputs
give even outputs, and the price change of a nonempty even
output is nonpositive, strictly negative unless it is a pair
containing $h$. Thus at equality the output belongs to
\begin{equation}\label{rs:star}
             \mathcal S_h(X)=
  \langle 1,\ e_h\wedge e_i\ (i\in X\setminus\{h\})\rangle .
\end{equation}
The span of the equality components is the whole indicated
space, grade by grade. In particular this statement, once true
at one positive length, remains true at any other positive
length with the same lower-end data. For a leaf with a single
ordinary pair, either axis can take the role of $h$ in this formula.

Let $P_X^0$ be the direct sum of the one-axis maps of the children
from uncontracted coordinates, and put $P_X=P_X^0S_X$.
By \eqref{rs:movecontraction}, the map from uncontracted coordinates
to the output of $X$ is
\begin{equation}\label{rs:oldmap}
           B_X=\mathcal L(P_X)\mathcal C(K[X]).
\end{equation}
Here $K$ is the full alternating contact matrix in the current
uncontracted coordinates. In a cut forest these coordinates
stop at virtual leaves and their self blocks are zero.
For \eqref{rs:oldmap}, pushing $A_X$ to the input adds
$P_X^0 A_X(P_X^0)^{\mathsf T}$ to the direct sum of the child
blocks. The added form vanishes on the diagonal child blocks,
so a pair of input axes is counted at its least common ancestor
only. The root similarly contracts all remaining contacts and
reads the empty coefficient. It realizes $r_K$. We shall use the
same description after a change of basis in order to show that
no unrecorded internal table will be needed.

\begin{theorem}[Preservation of a tight pivot]\label{rs:pivot}
Suppose a stationary dictionary and a legal support $T$ with
$w(T)=0$ and $r_K(e_T)\ne0$ are given. Reverse both the atomic
price and side of the chosen axes and discard the consumed
singletons. The remaining real and virtual leaves admit a
dictionary with the same positive branches, lengths and
descendant sets. A virtual pivot $h$ moves to $i$ if the leaf
was used as $\{h,i\}$. The raw table before self blocks are
removed is \eqref{rs:ppt}. New branch records can be taken
with the half-open rule \eqref{rs:truncate} below. Their pivot
prices and sides at formation are determined by $T$ alone,
even when several pivot positions are possible.
\end{theorem}
\begin{proof}
\emph{Choosing compatible boundary monomials.}
Write $T_X=T\cap X$. In the expansion of the nonzero root
coefficient choose, for each branch $X$, an output set $J_X$
with the following properties.
\begin{enumerate}
\item The coefficient of $e_{J_X}$ in $B_Xe_{T_X}$ is nonzero.
\item Locally the coefficient taking the product of the selected
child outputs to $e_{J_X}$ is nonzero. The price sum and side sum
are preserved in that step.
\end{enumerate}
To see that the choices exist, expand first at the root, using
the already summed coefficients of its children. A nonzero sum
has a nonzero summand. For each child repeat the argument with
the coefficient just chosen for it. A strict price loss at any
step would give a strict loss at the root, impossible because
the input and vacuum both have price zero. Hence all chosen
outputs are at equality. This argument works despite cancellation
in the field. Independent choices of summands at all nodes would
not prove the assertion.

For a positive branch $J_X$ is empty or $\{h,i\}$. On a leaf
$J_X=T_X$. At all internal boundaries insert $F_{J_X}$
and its inverse. Use the same order of toggles at both
occurrences of this boundary. The new operator on the part is,
up to a common sign,
\begin{equation}\label{rs:leaflinks}
                  B'_X=F_{J_X}B_XF_{T_X}^{-1}.
\end{equation}
Below the root every such group of toggles is even. A branch
operator extended by the identity commutes with the creation
and contraction operators outside it, by \eqref{rs:car} and
the block diagonal linear change. The same is true of an even
group of its toggles. We may therefore move the toggles past
other children, canceling each output toggle against the inverse
at the parent. Reordering the bottom toggles to match $F_{T_X}$
can only give the common sign. At the root collect all consumed
singleton toggles into a separate list. The list is even since
$T$ and all its restrictions to real and virtual leaves are even.
Thus \eqref{rs:leaflinks} is valid for every input, including
a single axis of a real pair. Its vacuum coefficient is nonzero
by construction.

\emph{Grades.}
If the signs on $L$ are reversed, the changed price on $I$ is
\[
               \widetilde p(I)=p(I\triangle L)-p(L).
\]
The same identity applies to the side sum. The sets toggled
at the two ends of a local operator have the same price and
side sum. This holds already before the length is added since
the price of a permitted output is unchanged by extension.
All the local grade inequalities before extension therefore
survive the toggles, on arbitrary monomials. Their total input
and output prices agree. Reversing a set subtracts twice its
price from the total. At the level of the entire branch the
inequality for legal inputs and the equality span are transported
by symmetric difference. Indeed, all real leaf supports are
permuted and, for a virtual leaf or positive branch, symmetric
difference with $\{h,i\}$ sends the star in \eqref{rs:star} to
the star at $i$, including the empty choice.

Call the new tentative pivot $k$, equal to $h$ in the empty
case and $i$ in the two-axis case. The sign changes send the
price increase by $\ell_X$ to the new tentative pivot.
Let $\alpha_X=p_h^0$, let $\alpha'_X$ be its new value, and let
$\beta_X$ be the sum of old sides on $T_X$. We obtain
\begin{equation}\label{rs:formation}
       \alpha'_X=\alpha_X-w(T_X),\qquad
       \sigma'_k=\sigma_h-\beta_X,\qquad
       a'_X-a_X=\sigma'_k-\sigma_h ,
\end{equation}
where $a_X$ is the row count in $X$. In the nonempty case
$w(T_X)=p^0_h+p^0_i$ and $\beta_X=\sigma_h+\sigma_i$.
The old column axes in $T_X$ become rows and the old rows become
columns, giving the last formula. In particular the change of
row count telescopes to a difference of two signs over any
succession of such pivots on a surviving branch.

\emph{An actual pivot at one node.}
Proceed from children to parents. Write the already normalized
child operators as $B'_Y=\gamma_Y R_YD_Y$, where $D_Y$ is an
ordinary branch map with $D_Y1=1$, and $R_Y$ and its inverse
respect the output grades in the two directions and induce
inverse maps of the equality stars. For leaves take both maps
to be the identity before treating internal corrections.
The induction includes equality of the total prices on the
two sides of $R_Y$. A child residual takes the actual child
output to its tentative coordinates after the toggle. With the
original local data of $X$, set
\[
 B=F_{J_X}\mathcal L(S_X)\mathcal C(A_X)
               \prod_{Y\in\operatorname{child}(X)}(F_{J_Y}^{-1}R_Y).
\]
Hence $B'_X=\pm(\prod_Y\gamma_Y)B\prod_YD_Y$. Applying this
identity to $1$ shows that $\pi_0 B1\ne0$. Apply Lemma~\ref{rs:normal} to obtain the factors
$A,M_0,Z$ of $B$.

Let $p,q$ be the input and output prices of this local map,
both before extending $X$. Its coefficients respect the grades,
and $p(X)=q(X)$. In the tentative pivot column $k$ there is a
nonzero entry $(M_0)_{ak}$ with $p_a=q_k=\alpha'_X$, by the
determinant argument for \eqref{rs:grades}. The side is forced
to be $\sigma'_k$. For any such $a$ use
\begin{equation}\label{rs:truncate}
 \rho_i=\frac{(M_0)_{ik}}{(M_0)_{ak}}\,
       {\bf1}_{\{0\le p_i-p_a<2\ell_X\}},\qquad
 S=I+(\rho-e_a)e_a^{\mathsf T},\qquad L=S^{-1}M_0 .
\end{equation}
Among eligible axes use the priority rule of
Section~\ref{rs:compression}. At $X$ keep the local operator
$\mathcal L(S)\mathcal C(A)$ and send
$R_X=\mathcal E(Z)\mathcal L(L)$ to the parent. This factors $B$
up to its empty coefficient. The side and price requirements for
$S$ follow from \eqref{rs:grades}. Sign changes preserve parity. The equal grade counts of
the child linear factors transfer the common parity at formation
from the tentative child outputs to the actual ones. Thus the differences used in the truncation are
even whenever required by the integer clock.

We verify the induction for $R_X$. Its linear factor has entries
\[
 L_{ij}=(M_0)_{ij}-(\rho_i-[i=a])(M_0)_{aj}.
\]
Before extension a nonzero entry requires $p_i\ge q_j$. In
column $k$ the surviving entries other than $a$ have
$p_i-p_a\ge2\ell_X$. Consequently the inequality persists
after increasing the price of $a$ at the input and of $k$ at
the output by $\ell_X$ and decreasing all others by $\ell_X$.
The total sums still agree. At equality the line of $a$ goes
to the line of $k$, since $L_{ak}\ne0$ and any other nonzero
entry of row $a$ has strictly lower final price. On the
quotient by that line the induced map remains invertible.
Taking wedges with the distinguished line therefore gives an
isomorphism on the two-axis part of the stars, independently
of any additional components along the line.

For the creation factor, a pair in $Z$ has nonpositive output
price already before extension. Equality afterwards is possible
only for a pair containing $k$. Two such pairs cannot be created
together. Hence the equality action on the star fixes the
two-axis part and adds to $1$ a combination of the pairs of net
price zero. The inverse uses $-Z$. Both directions respect the
grades on every monomial. This proves the induction for the
residual factors. In particular, putting
\[
 D_X=\mathcal L(S)\mathcal C(A)\prod_YD_Y,\qquad
        \gamma_X=\pm(\pi_0 B1)\prod_Y\gamma_Y ,
\]
we have $D_X1=1$ and $D_X=\gamma_X^{-1}R_X^{-1} B'_X$.
For a legal input of fee $v$, no term above price $v$ occurs
in $B'_X$ and no term priced below $v$ can return to $v$ under
$R_X^{-1}$. At equality the latter induces the inverse map
from the star at $k$ to the star at $a$. This gives both the
price bound and surjectivity of the equality span for $D_X$,
without assuming independent choices of equalities inside the
children.

\emph{The root and corrections inside a child.}
At the root retain the consumed singletons temporarily.
There is no output toggle. The root input toggles have total
price zero by tightness and total side sum zero by the
bipartite nonsingularity test. Compose with the child residuals
as before, keeping every output axis until applying $\pi_0$.
The vacuum coefficient is again nonzero and the two-axis
entries of $A$ satisfy \eqref{rs:grades}. Applying $\pi_0$
removes both the creation and linear factors on the left.
For the normalization, the local nonzero scalars multiply
with the common sign to $r_KF_T^{-1}1$, since each retained
map fixes $1$. Thus division by this same scalar on every input
gives exactly the functional in \eqref{rs:ppt}.

A contact obtained during this induction can have both ends
in the same child. We give the correction explicitly since
using such a contact twice would corrupt subsequent pivots.
Let $Y$ be a child and let $H$ be the self block of the parent's
new contraction on $Y$. Delete this block from the parent
and apply $\mathcal C(H)$ to the output of $Y$ before passing
it up. The combined operator is unchanged on all inputs,
by commutativity of the contraction factors. If $Y$ has
shear $S_Y$, equation \eqref{rs:movecontraction} adds
\begin{equation}\label{rs:down}
                           S_Y H S_Y^{\mathsf T}
\end{equation}
to the contraction at the lower end of $Y$. If an entry $ij$
of this correction is nonzero, there are $k\ne l$ giving
a nonzero summand through $H_{kl}$. Thus at $Y$,
\[
        p_i^0+p_j^0\ge p_k^0+p_l^0
                    \ge p_k+p_l\ge0.
\]
The first inequality uses the direction of the shear. For the
second, at most one of the two axes rises. The correction remains
bipartite. It can thus be pushed through successively lower
branches by the same argument. At an ordinary pair leaf the
correction vanishes, since both axes have the same side.

Here is a direct check of the local invariant during the descent.
If the output set $J$ is prescribed, the additional summands
use old coefficients on $J\cup I$ for even $I$ disjoint from $J$,
times signed Pfaffians of $H[I]$. A nonzero Pfaffian has
$p(I)\ge0$. Hence the price bound remains true. For a nonempty
output at equality, $J\cup I$ was already at equality, so it
contains at most two axes. Thus $I$ is empty and every two-axis
equality coefficient is unchanged. The scalar of a nonempty
support can change. The empty support still gives $1$, so the
whole star in \eqref{rs:star} is still spanned. The one-axis
map is unchanged.
After pushing the corrections down, each lower-end price bound
also follows directly by composing the corrected children with
the legal between-child contacts. This last argument goes back
up from the leaves and does not use an assumed lower-end bound
for a child after correction. It proves the claims for every
positive length at which these data can be used.

At a virtual leaf a correction need not vanish. Set it aside
as a transformation of the deferred internal map and restore
the identity as the exposed leaf operator. On $\mathcal S_h(X)$
the two maps $\mathcal C(\pm H)$ fix $1$ and send
$e_h\wedge e_i$ to $e_h\wedge e_i\pm H_{hi}1$.
They are mutually inverse there. The condition $H_{hi}\ne0$ requires
opposite sides and $p_h+p_i\ge0$. Hence the extra scalar has
the same side sum and price no larger than that of the original
word. At a fixed price, retain only the terms still at that
price. The resulting maps are precisely the two formulas with
$H$ restricted to pairs of price sum zero, hence again inverse.
The discarded terms cannot contribute later at equality because
no subsequent operation raises their price above its bound. Precomposing with
the inverse thus preserves the price bound and the span at all
ancestors. The stored correction is applied exactly once, as
proved in Section~\ref{rs:defer}. The sign here is for $h$ written first.

Finally discard the consumed singleton columns and their isolated
partners. They were outside every positive branch, and
restricting the root input to the remaining axes preserves
all the asserted properties. This finishes the construction.
\end{proof}

\begin{corollary}[Recovering the contact at formation]\label{rs:off}
With the new shears fixed, every between-child contact matrix
is forced. Write $\widehat K$ for the new uncontracted table
after the removal of self blocks at virtual leaves and the
deletion of consumed units. For each branch, and also for the
root with its singletons as one-axis children,
\begin{equation}\label{rs:contact}
 A_X=\operatorname{off}_X\big((P_X^0)^{-1}
        \widehat K[X](P_X^0)^{-\mathsf T}\big).
\end{equation}
Here $\operatorname{off}_X$ replaces the diagonal child blocks
by zero. The product $P_X^0$ contains the proper descendants of
$X$, excluding $X$ itself and all ancestors. At the bottom the
correction for a virtual leaf is just its diagonal block of the
uncontracted table before deletion of self blocks.
\end{corollary}
\begin{proof}
Move all contractions to the input by \eqref{rs:movecontraction}.
Each local term is then supported on its own subtree and is
zero on pairs inside any one child. The term is transformed by
the block diagonal $P_X^0$. Thus on two different children there
is exactly one possible contributing node, their least common
ancestor. For a self block at a virtual leaf there is no such
node. Its only contribution is the correction that reached the
leaf. Equality of the root functional on all two-axis inputs
identifies the coefficients with the principal pivot table,
before those corrections are set aside. Inverting the block
diagonal matrices gives \eqref{rs:contact}.
\end{proof}

\paragraph{Regularity and labels of later tests.}
For the following Pfaffian identity only, order the arguments
in consecutive real pairs, then surviving singleton axes,
then consumed singleton axes. No physical rearrangement is
required. In address order, where the two legs of a pair may
be separated, use \eqref{rs:sign} directly. Write $V(P)$ for both axes of every pair
in $P$, and put $T=V(P)\cup U$ with $U$ the consumed units.
For any real pair set $Q$ and any even set $Y$ of surviving
units, \eqref{rs:sign} and \eqref{rs:ppt} give
\begin{equation}\label{rs:toggle}
 \begin{aligned}
 &\operatorname{Pf}K[T]\,
          \operatorname{Pf}K'[V(Q)\cup Y]\\
 &\qquad=(-1)^{|P\cap Q|}
          \operatorname{Pf}K[V(P\triangle Q)\cup U\cup Y].
 \end{aligned}
\end{equation}
Disjoint whole pairs cross an even number of axes, so only the
common pairs contribute a sign. If the original order of the
singletons is retained, include the extra factor
$(-1)^{|\{(y,u)\in Y\times U:y<u\}|}$ from \eqref{rs:sign}.
In the displayed order the factor is one. Writing $w'$ for
the new signed fee, the corresponding price identity is
\[
       w'(V(Q))+p(Y)
         =w(V(P\triangle Q))-w(V(P))+p(Y)
         =w(V(P\triangle Q))+p(U\cup Y).
\]
The second equality uses tightness. All later regularity tests
and costs thus refer to the changed real membership mask.
During a period apply \eqref{rs:sign} to the raw pivot
\emph{before} removing virtual self blocks. Take symmetric
difference on the virtual star choices as well, keeping the
sign in that equation since two words of a star can share
just one axis. After removing a self block $H$, the functional
of the exposed table must be precomposed with $\mathcal C(H)$
on that leaf to recover the same test. Indeed the two
contractions on the bottom coordinates add their forms.
Section~\ref{rs:defer} includes that factor in the stored
internal maps before interpreting a test on real axes hidden at
a cut.
\subsection{Computing a pivot line without the boundary choices}\label{rs:oddsection}

The sets $J_X$ in the preceding proof served only to prove the
existence of a factorization. Computing them individually would
involve many tests inside already contracted parts. Instead we
ask for one column at each of a smaller collection of positions.
The signs in the following lemma use a first coordinate for the
test. The formula for the proof uses the same physical signs as
the program.

\begin{lemma}[A bordered kernel and its output line]\label{rs:odd}
Let $A$ be alternating on $E$, $T\subseteq E$ even, and $f$ a
coordinate column, interpreted as a linear functional. For the
input $e_i$ apply $F_T^{-1}$ and then $\mathcal C(A)$. Evaluate
$f$ on the degree-one part. Denote the resulting entries by $u_i$.
If $u\ne0$, the alternating matrix
\begin{equation}\label{rs:border}
         H=\begin{pmatrix}0&f[T]^{\mathsf T}\\-f[T]&A[T]\end{pmatrix}
\end{equation}
has a one-dimensional kernel. For every nonzero kernel vector
$(c,z)$, the following column is proportional to $u$ by a
nonzero scalar independent of $i$.
\begin{equation}\label{rs:raised}
   \mathop{\rm raise}(A,T,f;c,z)_i=
     \begin{cases}
       z_i & i\in T,\\
       c f_i-\sum_{j\in T}A_{ij}z_j & i\notin T.
     \end{cases}
\end{equation}
No assumption is imposed on the nullity of $A[T]$ itself.
\end{lemma}
\begin{proof}
Use first the order with the test coordinate $*$ last and
$A^+_{i*}=f_i$. Let $H^+=A^+[T\Vert *]$, taking $T$ in
increasing order. For the $j$th position, numbered from one,
put $v_j=(-1)^{j-1}\operatorname{Pf}H^+[\widehat j]$, where
the hat deletes that position. Then $H^+v=0$, since adding a
copy of any row and its matching column at the front gives a
zero Pfaffian, and expansion there gives the corresponding
kernel equation.

For an odd list $I$ the value of $f$ after contraction leaving
one axis is $\operatorname{Pf}A^+[I\Vert *]$. To see the sign,
moving the surviving $j$th input to the end costs $|I|-j$
transpositions, of the same parity as $j-1$. By \eqref{rs:sign},
apart from the common sign of $F_T^{-1}$ on $1$, this gives
\[
       u_i=(-1)^{|\{j\in T:i<j\}|}
        \operatorname{Pf} A^+[(T\triangle\{i\})\Vert *].
\]
For $i$ in position $j$ of $T$, the sign is $(-1)^j$ and the
right side is $-v_j$. For $i\notin T$, moving $i$ to the front
uses precisely the displayed sign because $|T|$ is even.
Expanding at the front now gives
$\sum_{j\in T}A_{ij}v_j+f_i v_*$, indexing $v_j$ by its axis.
The first-coordinate convention in \eqref{rs:border} is obtained
by moving $*$ to the front and negating its row and column.
Thus $(c,z)=(v_*,-v[T])$ lies in its kernel and
\eqref{rs:raised} recovers $u$ up to the common sign.

If $u\ne0$, at least one $v_j$ is nonzero. The corresponding
principal deletion is nonsingular by the even test of
Lemma~\ref{rs:principal}. This gives both the lower rank
bound and a nonzero kernel vector, proving nullity one. Hence
any nonzero kernel vector gives the required line. For $T$
empty this is the one-by-one zero matrix, and the output is
just $cf$.
\end{proof}

\begin{example}[A singular local block]\label{rs:smallodd}
On four axes take $A_{13}=A_{24}=1$ with all other upper entries
zero. The full Pfaffian is $-1$. On the first two axes, however,
$A[T]=0$ for $T=\{1,2\}$. Take $f=e_1$. In the order $*,1,2$
the first two rows of \eqref{rs:border} give $z_1=0$ and $c=0$.
Set $z_2=1$. The raised column is
\[
       (0,1,-A_{32},-A_{42})^{\mathsf T}=(0,1,0,1)^{\mathsf T}.
\]
The last entry comes from leaving axis $1$ after contracting
$2$ with $4$. Thus even in a nonsingular full exchange, the local
computation can need the terms outside $T$ when $c$ vanishes.
\end{example}

\paragraph{Application to a branch.}
Use the uncontracted coordinates below $X$ and
$g_X=P_X[:,h]$ in \eqref{rs:oldmap}. The coefficient of a lone
old pivot after $B_X$ is the result of applying $g_X$ to the
degree-one part after contraction. The inverse image of the
lone tentative pivot under $F_{J_X}$ is, up to a fixed sign,
the lone old pivot, in both cases for $J_X$. Consequently the
lemma with $A=K[X]$, $f=g_X$ and $T=T_X$ computes the
one-axis output column of \eqref{rs:leaflinks} at the tentative
pivot, up to one nonzero scalar. The lemma's nonvanishing
hypothesis follows by applying Lemma~\ref{rs:normal} to
\eqref{rs:leaflinks} itself. In particular we need no choice of
$J_X$ in computing this column. If $P_{\rm new}^0$ is the
direct sum on the new child coordinates, applying
$(P_{\rm new}^0)^{-1}$ to the answer gives the column
$M_0[:,k]$ of \eqref{rs:truncate}, up to scale. Indeed, the
retained child operators send one axis to a linear
combination of single axes, and the local residuals have already
been included in $M_0$. More precisely, with $[e_k]$ denoting
coefficient extraction,
\[
 \left(\frac{[e_k]B'_Xe_i}{\pi_0 B'_X1}\right)_{i\in X}
                   =P_{\rm new}^0 M_0[:,k] .
\]
The denominator cancels the common sign, the factors of the
children and the local empty coefficient. The formula needs
only the one-axis blocks, since the retained child maps do not
create higher degrees from $e_i$. The inverse child product is
applied to the raised column before testing any price window.
In particular $c$ in \eqref{rs:raised} may vanish. This happens
for singular $K[T_X]$ and no division by $c$ is used.
Dividing by the entry at the chosen $a$ removes the scalar.
The cost of all the divisions and scalar tests on a specified
set of columns is linear in the total number of their cells.

\subsection{Which records need a kernel?}\label{rs:compression}

Let $n$ denote the local number of axes, $m$ the local number of
row axes, and $b$ the number of positive records after the
preparation in Section~\ref{rs:prepare}. A record is a node of the
postorder list of positive branches. Keep only records on more
than two axes, called broad records. During a period the cut
itself has no visible record. Every virtual leaf contains a row
even after the turn, as shown in Section~\ref{rs:defer}. All other
terminal parts are ordinary pairs. Gates have been removed
from the positive branches.

\paragraph{The priority rule.}
Here is the uncompressed definition. At the start give every
axis extent $2$, distinct ranks $0,\ldots,n-1$ in address order,
and a false preference bit. This initialization is on the visible
list, so an axis in a virtual leaf also starts with extent $2$.
Just before processing a record $X$, compare the eligible axes
of \eqref{rs:truncate} by the largest lexicographic triple
\[
       (d_i,\nu_i,r_i)=
       (\text{extent},\ \text{preference bit},\ \text{rank})_i.
\]
Equivalently compare the scalar indices
$2nd_i+n\nu_i+r_i$. They are bounded by $2n^2+2n$ for
$n\ge2$. Give all axes in $X$ extent $|X|$, making exactly
the new pivot preferred in $X$, and leave these two fields
outside $X$ unchanged. For the ranks, stably partition the
entire list, putting the true bits last, by
\begin{equation}\label{rs:late}
       [i\in X]\,[\,|X|<2d_i\,],
       \qquad d_i\ \text{taken before the update}.
\end{equation}
On an ordinary tree the extents at $X$ are exactly the
child sizes. The preference bit of a child is set at its pivot
precisely for a broad child. This follows by postorder induction
since disjoint subtrees never overwrite one another's extents
or preference bits.

In particular, on a real tree a child of size strictly
greater than half of $X$ has
all its axes after all its siblings at the end and the relative
order in each child is preserved. Indeed, later changes either
miss $X$ or treat all of $X$ alike. If any eligible position
of the majority child exists, the chosen $a$ is in that child.
If it is not that child's pivot, it has higher rank than every
other eligible position there. These are the two order tests on
old positive branches used in Section~\ref{dc:order}. They concern equality
at formation, so the test for the stored $\rho$ is just
$p_i=p_a$, $\rho_i\ne0$ in \eqref{rs:truncate}. Deleting
unrelated axes and renumbering the survivors by increasing rank
preserves both tests. These full order tests are used on
uncontracted real trees. On the visible list only the inheritance
property in the next lemma is needed for consecutive records.

\begin{lemma}[Compression by row sets and pivot sides]\label{rs:compress}
The prepared old list and the new list satisfy the following
property. A broad record contains a row. If a broad child
record contains every row of its parent, its pivot is reused or
the pivot changes from the row side to the column side.
Consequently the postorder list can be cut into at most
$4m+2+|T|$ contiguous intervals of nested records in each
of which the old pivot, the new pivot and the restricted set
$T_X$ are constant. Only the old list and $T$ are needed to
locate the cuts. We can prescribe additional cuts, increasing
the bound by their number.
\end{lemma}
\begin{proof}
Consider the degree-two response just before applying the
shear at $X$. Only terms at equality can contribute to the
degree-two equality part after extension. Write $f$ for the
part of the pivot column of that shear at its formation
price, with $f_a=1$. Contraction of the two-axis terms by $f$
followed by deletion of coordinate $a$ gives exactly the
nonpivot vector of the output star. Indeed, for $i\ne a$ the
coefficient of $e_a\wedge e_i$ is obtained by sending one
input to $a$ and leaving $i$ fixed, with the alternating sign.
The vectors before deletion therefore span $\ker f$. They lie
there by alternation, their projections span all the other
coordinates by Lemma~\ref{dc:ports}, and projection from this
hyperplane is injective.

A lowest counterexample to the row assertion can have only
ordinary column pairs as children. There are no contacts
between them. The degree-two terms then span a space of
dimension at most the number of pairs, less than $|X|-1$
as soon as there are at least two pairs. This is impossible.

Now let $Y$ be the broad child containing all the rows. By the
first assertion and the assumption on virtual leaves, the
other children are ordinary column pairs. Let $h$ be the pivot
of $Y$. If $f_h\ne0$, the bid of this unique broad child's
pivot wins. Its extent is $|Y|>2$, whereas each sibling
has extent two. Within $Y$ only $h$ has the preference bit.
In the motion of Theorem~\ref{dc:motion} the same conclusion
follows by a different comparison. In the first list of
Section~\ref{dc:scan} only the pivot of a part containing a
row can score, and here $h$ is the only such pivot. Suppose $f_h=0$. The space generated by at
least two nonpivot axes of $Y$ meets $\ker f$ nontrivially.
Hence some nonpivot coordinate $i$ of $Y$ occurs in one of
the contractions just described. Expand into child star
monomials and local pairings. At least one summand leaves
$i$ and reads one other axis by $f$. The word from $Y$
contains exactly $h,i$. The other axis read by $f$ is outside
$Y$, and $h$ must pair with an axis outside $Y$, since the
local self block is zero. Thus $h$ is a row axis and $f$ is
supported on the column side. In the absence of siblings this
case is impossible. The argument also proves that the property
survives restriction to a subtree. The old rule holds by
induction from the empty list, the formation rule, and the
rebuild just proved. Exposing old children preserves it.
Collapsing an unbroken succession of equal supports and equal
pivots also preserves it, since both the pivot and the row set
at each end stay unchanged. A cut removes a whole subtree
from the visible records, creating no new adjacency between
the remaining positive records.

The distinct nonempty row sets form a laminar family. There
are at most $2m-1$ for $m>0$. Indeed, adjoin all singletons
and the full set. An internal set has at least two maximal
proper subsets in the enlarged family, and the leaves are the
$m$ singletons. For a given row set the records form a chain.
Between two successive such records there cannot be an
intervening record in a side subtree, since that record would
add a row. Nor can an intervening ancestor have a different
row set. Thus the chain is contiguous even with repeated
identical supports. The pivot can change at most once on it.
The key consisting of the old row set and the old pivot side
therefore gives at most $4m+2$ intervals, allowing the empty
case.

Within each interval cut again when a member of $T$ first
joins. A cut of this second kind can be charged to a distinct
axis of $T$. Indeed, if two consecutive records of the same
key differ by such an axis, there is no broad record in the
added part, and this is the first record of the whole
postorder containing that axis. The resulting intervals have
constant $T_X$. The new side is constant by
\eqref{rs:formation}, and the added axes are still ordinary
columns. The new inheritance rule therefore forces the new
pivot address to be constant too. None of these tests requires
comparing two whole vectors in a single operation.
\end{proof}

\paragraph{Recovering the whole interval from its last test.}
Consider such an interval $X_0,\ldots,X_k$ with positive
lengths $\ell_0,\ldots,\ell_k$. Put $L_0=0$ and
$L_s=\sum_{j<s}\ell_j$ for $1\le s\le k+1$. Both old and
new formation prices at the pivot increase by $\ell_s$ from
record $s$ to record $s+1$, by reuse and \eqref{rs:formation}.
The shears with a common pivot multiply by adding their
off-diagonal columns. We can therefore obtain $g_{X_k}$
with just one replacement, using the sum of the old
off-diagonal entries in the interval. The combined replacement
for the old interval has column $e_h+\sum_{s=0}^k(\rho_s-e_h)$,
extending each displacement by zero and using here the old
$\rho_s$. The product of earlier replacements must still be
applied to that column. The sum can be read from
two cumulative values per axis, as detailed in Section~\ref{rs:prepare}.
This works even when the old additions are not truncated, or
when their sum is zero and a proper prefix is nonzero.

At the new entrance, let $P$ be the product of the already
chosen shears, $p_i$ the current price of $i$, and $j(i)$
its first occurrence in this interval. Restrict to $i\in X_k$.
Let $g'_{X_k}$ be the raised column of Lemma~\ref{rs:odd},
zero outside $X_k$. Compute
\begin{equation}\label{rs:delay}
       y=P^{-1}g'_{X_k},\qquad
       d_i^*=p_i+L_{j(i)}-\alpha'_{X_0}.
\end{equation}
For a nonpivot $i$, the price difference from the new pivot
immediately before record $s\ge j(i)$ is $d_i^*-2L_s$.
Indeed the price of $i$ has decreased by $L_s-L_{j(i)}$,
and the pivot price has increased by $L_s$. The old difference
obeys the analogous identity. In particular, when a closed
window $[0,2\ell_s]$ applies to the old additions, at most two
adjacent records qualify. Retaining both endpoints in this
case costs no additional kernel.

To justify the new pivot decision, first reason about the
uncompressed algorithm, and denote its selected pivot by $a$.
If $u$ is the last uncut column $M_0[:,k_{\rm tent}]$ in the
local coordinates at $X_k$, the argument after
Lemma~\ref{rs:odd} gives $y\sim S_0\cdots S_{k-1}u$,
where $\sim$ denotes proportionality by a nonzero scalar.
In particular $y_a\ne0$. For $i\ne a$ we have
\begin{equation}\label{rs:onewindow}
 \frac{y_i}{y_a}=\sum_{s=j(i)}^{k-1}\rho_{s,i}+\frac{u_i}{u_a},
 \qquad
 \rho_{s,i}=\frac{y_i}{y_a}\,
       {\bf1}_{\{2L_s\le d_i^*<2L_{s+1}\}}
       \quad(j(i)\le s\le k).
\end{equation}
In the first identity the column of each factor other than
$a$ is unchanged. In the second, the summands with $s<k$
are confined by \eqref{rs:truncate} to disjoint half-open
intervals. The last term can be nonzero only for
$d_i^*\ge 2L_k$ by the price direction in \eqref{rs:grades}.
In the last window use the truncation at $k$ itself.
If $i$ enters late and $d_i^*<2L_{j(i)}$, every term is zero.
Thus the axes with $d_i^*=0$ and $y_i\ne0$ are precisely
the eligible axes at $X_0$, including $a$ itself. This proves
the decision without being given $a$. Use exactly the bid
at the first record, then \eqref{rs:onewindow} with the axis
actually selected by the scan. The line of $g'_{X_k}$ is
independent of any choices within the interval by
Lemma~\ref{rs:odd}, and so is the line of $y$ because $P$
uses only earlier intervals. The local vector $u$ was
used in the proof and need not be recovered.

Keep just one replacement with column $1$ at $a$ and
$(y_i/y_a)[0\le d_i^*<2L_{k+1}]$ elsewhere in $X_k$.
Outside $X_k$ set that column to zero. The new prices are
$p_a+L_{k+1}$ and $p_i+L_{j(i)}-L_{k+1}$ for the other
participants. Their extents are $|X_k|$, only $a$ is preferred,
and prices, extents and bits outside $X_k$ are left alone.
At any intermediate record the target is
$\alpha'_{X_0}+L_s$ and the off-diagonal coefficient can be
recovered by the two comparisons in \eqref{rs:onewindow}.
This produces a representation of every required record,
including zero entries.

\paragraph{Stable ranks over a whole interval.}
There is a linear-time way to apply all the partitions
\eqref{rs:late} of an interval once the entry positions are
known. A histogram of the first positions and its cumulative
sums give $D_s=|X_s|$ in $O(n+k+1)$ operations. Use a common
bit sequence $B_0=0$, $B_s=[D_s<2D_{s-1}]$ for $s>0$.
The actual bits of an axis are zero up to its entrance,
$[D_{j(i)}<2d_i]$ on entrance, with the starting extent $d_i$,
and the common bits thereafter. An absent axis has all bits
zero. Ranks are determined first by the most recent different
bit and then, if all agree, by the starting ranks.

For $q=k+1$, start the key at $q$. At the last difference
$s$ from $B$, change it to $q+(s+1)$ for an actual one and
$q-(s+1)$ for an actual zero. If two last differences are
at different places, the later of them decides the comparison
since the other sequence agrees with $B$ there. Equal last
differences from $B$ yield equal histories. Indeed neither axis could
have entered strictly earlier than that place, so both histories
are zero before it. An absent difference has the same
interpretation as agreement throughout. Precompute the keys
for the all-zero prefixes of every length by a single scan,
updating a key exactly at the ones of $B$. Then do at most
one individual test per axis. Scatter by the starting rank,
count the keys in $[0,2q]$, take cumulative offsets, and place
the axes stably into these buckets. This proves the linear
bound, including all reads and writes. It also provides the
exact bids for the start of the next interval, even when an
axis occurs at many record positions. One may equally use
the absolute indices of the $b$ records for the keys and
histograms. Only the order of last differences matters.
This variant uses $O(n+b+1)$ time per interval, still linear
in $n+1$ by Section~\ref{rs:prepare}. No bit string representing
a history is stored in an integer.
\roomforproof{8}
\subsection{Preparing the postorder list from the actual stacks}\label{rs:prepare}

We describe the interface with the motion of Theorem~\ref{dc:motion}
and the archive of Appendix~\ref{full:archive}. Throughout the
preparation $n$ counts all addressed axes, $m$ counts row
axes including those of the auxiliary gates, and $h_0$ bounds
a stack height. The small side is allowed to be zero. Use
a constant size sentinel in an empty array. At a cut use the
stack above the virtual marker, recording that marker and its
current price separately. The stack has one frame per positive
ancestor of an axis. At a frame we can read the length, the
previous pivot when it is popped, and the scalar
$\rho_i-[i=h]$. A pointer to the previous subgroup and its
formation table is needed on a subsequent opening. Reading an
axis at a specified height also gives three cumulative sums,
from the bottom through that height, of
\begin{equation}\label{rs:pilesums}
              \ell,\qquad [i=h]\ell,\qquad \rho_i-[i=h].
\end{equation}
The length of the live top can be stored separately from
the buried sums. A push adds the displayed triple, a pop
uses the preceding triple, and resizing the top adjusts
the first two entries by the corresponding differences.
These are the sums through the \emph{current} length at
the indicated level. In the storage of Section~\ref{arx:mem}
use $V(r)$, including that length and its current owner, at
height $r$. The saved cell at $r-1$ alone would include the
current coefficient but use the preceding length. For a view
above a marker subtract the triple at the marker from each
prefix. In particular the differences across visible levels
are unchanged.
The sparse output of Appendix~\ref{full:archive} has this interpretation
even when cells are represented by intervals. The price just
below a sequence popped from the top is the current price
plus its first sum minus twice its second. Hence the stack
supplies both the uncontracted fees and the prices at
intermediate levels. No trial of all possible fee magnitudes
is involved.

\paragraph{What may be merged.}
Consecutive records with exactly the same support and
pivot can be replaced by a single one. Here consecutive means
successive on the same path. All but the innermost record are
unary, since a proper sibling would increase the support. Only the lowest one
can have between-child contacts. The lengths add, and so do
the off-diagonal columns. The price test at the original
formation holds for every added coefficient. Indeed after
positive length $l$, a nonpivot axis must have had initial
price at least $p_h+2l$ to contribute to the later shear.
In particular the initial equal-price column is unchanged.
The operator on every input and the exposed prices are
unchanged. To check arbitrary positive lengths after folding,
the combined column still uses only permitted prices at the
innermost formation. The price estimate thus holds before
extension. Extension by the combined length has the old equality
span, and the equality monomials in \eqref{rs:star} are exactly
the even monomials with no price decrease under any positive
extension. This operation, called folding below, is distinct
from the temporary grouping of Lemma~\ref{rs:compress}, which
preserves a separate entry for every different support.

After folding, the number of broad records is at most $4n$.
In fact the distinct supports are laminar, of cardinality at
most $2n-1$ for $n>0$, and a repeated broad support has at
most two records by the side change argument in
Lemma~\ref{rs:compress}. This bound does not involve the
stack heights. At a restart remove all two-axis records by
the operation below. For a subsequent single motion the
number of additional folded records is $O(n)$. To see this,
consider the growing parts during the motion. Once growing,
a part stays inside a growing part. Growing parts can merge
and an unchanged growing part retains its pivot, by
Corollary~\ref{dc:hot}. Their distinct supports over the entire
motion thus form a laminar family. Once a given growing
support changes strictly it can never return. All new
records on one unchanged growing support therefore form one
foldable chain. Any records left from the old tree are
prefixes from below. Thus even the number of folded
two-axis records is $O(n)$. Multiple probes from the same
input have this bound separately.

In a middle period with several independent short steps since
the last restart, write $\theta$ for the number of elapsed
ticks. Each positive step pushes at most one frame per
axis per tick. Thus the extra two-axis records are at most
$n\theta$ there. The length of an individual unmerged
stack only enters logarithms of the cost of the reader.
For clarity, even in a long movement this logarithm is a
dimension logarithm. Initial rebuilt stacks have $O(n)$
levels, and on one axis the number of pushes in a motion
is polynomial in the dimension by the event bound in
Section~\ref{dc:setup}. For the short middle steps it is enough to
add the period time bound. No bisection below depends on
the numerical size of a duration.

\paragraph{A reader that jumps over equal supports.}
Use depth from the outside, starting at zero. At any common
depth among the axes of a component, the nonempty stacks are
partitioned by their current pivot. A group of pivot $j$
contains $j$. Its next change is the first depth where an axis
of the group either has no positive frame left or no longer
has pivot $j$. Before that change the common support and
pivot are unchanged, so the whole traversed interval folds
into one record. We give the implementation, including why
that first depth can be found by bisection.

For a member $i$ and a proposed descent by $q$ frames test
that $i,j$ both have a positive frame at the destination, the
pivot there of $i$ is $j$, and $j$ has remained its own pivot
throughout. To test the last condition, take the first sum
minus the second in \eqref{rs:pilesums} for $j$ on the intervening
lower levels up to and including the destination, omitting the
starting level. This is a sum of positive lengths precisely
where the pivot differs from $j$. Test if it is zero. These
conditions are necessary for uninterrupted membership.
Conversely, the destination test puts $i$ and $j$ in the
same group there, so they must have belonged to the same
group at every earlier level by nesting. The pivot condition
on $j$ now proves the converse. Thus the predicate indeed
holds on an initial segment of the possible $q$'s. Testing
the pivot of $i$ at just the destination would not prove this
monotonicity. Store for $i$ the absolute depth of the first
failure. Finding it takes $O(\log(h_0+2))$ queries to the
stack, including the final sentinel. The total of the input heights
is obtained in one pass and can be used as a common upper bound
on the descent and on the number of nonempty directory calls.
The search itself need only range over the remaining height
of $i$.

Use one sparse row of a tournament per pivot, with the
active axis addresses as leaves. Store the minimum deadline,
a witness, the number attaining the minimum, the number of
members, the sum of their indices, and the largest member.
All are computed from the two child records by constant work.
An absent address is handled by a blank record. An upper
tournament over rows selects the row with largest member, as
in the uncompressed traversal. An update changes
$O(\log(n+2))$ cells. Neither empty rows nor their trees need
bulk initialization. A zero deadline denotes absence, since
every active deadline is strictly larger than the present
depth. For the upper tournament, a nonempty row whose largest
member is $i$ may use key $n-i$ so selection again uses a
minimum. Each row also has its own
default-false array of membership bits indexed by the axis.
On each insertion or deletion, write one bit of the affected
row. A saved handle to this row's bit array
supports a constant-cost membership test without a tournament
descent. Each old handle can be retained before the next write
by the convention of Section~\ref{op:basic}.

Initialize by one insertion per nonempty stack. For a selected
row save the mask handle, the present depth, the minimum
deadline, the pivot and the price there. Obtain the merged
length and formation price by taking the difference of two
cumulative lengths on the pivot and subtracting it from its
outer price. For a binary header compute its one off-diagonal coefficient
at this time by the two stack reads specified below.
At the deadline remove all tied minima by iterated tournament
selection, using the multiplicity recorded before the removals.
No newly inserted item participates in this loop. For a member with a remaining
frame compute its next deadline and put it into the row of
its new pivot in the child directory. The unexpired part of
the old row is shared with this directory, since its absolute
deadlines did not change. This row and the new entries do
not clash. A departing member that still has a frame must
have changed pivot at this exact depth, since its deadline
is the first failure. No departing member can reenter the
old row at that depth. A child call stores only the new depth
and the updated directory together with a reference to the
original stacks. By \eqref{rs:pilesums} it can recover each
member's price without writing an array of adjusted prices. In the directory for the remaining
siblings delete the whole chosen row by a handle update.
Visit the child directory first, append the saved header,
then visit these siblings. Each branch sees precisely the rows
obtained after the stated number of individual pops. This
follows by induction on the recursion since no axis of a
different sibling can become the pivot of a descendant here.
The rows of an emptied directory require no further visits.
Every jump removes at least one deadline, and every reinserted
member has descended by a strictly positive number of frames.
The sum of the remaining heights decreases, proving termination.
There are at most twice as many recursive edges as nonempty
calls, and at least one deadline is processed in each such
call. Saving a call, visiting the child, appending the saved
header and visiting the siblings thus take only constant
control work per deadline on average.

The number of deadline events is small even if the sum of
all subtree sizes is large. Give an active member of a broad
group with $r$ rows credit $2r+1$ for a row pivot and
$2r+2$ for a column pivot. Give it zero credit at a binary
group or on retirement. The credit never increases on
descent, and if a member leaves the pivot of a broad group
its credit falls strictly. Indeed a decrease in $r$ pays
for either new side. At the same $r$, a change on descent can
only be from a column pivot to a row pivot by
Lemma~\ref{rs:compress}. Inside a binary group count both axes
directly against its folded record. If $b_2$ counts these
records, the total number of events is at most
\begin{equation}\label{rs:events}
                          n(2m+2)+2b_2 .
\end{equation}
Thus the whole extraction takes
$\widetilde O(1+n(m+1)+b_2)$ operations, including the scalar
lookups in the sparse implementation. Explicitly, if
$Q\ge1$ bounds the ambient read price including the stack
reader, the cost per insertion, departure or header is
$O(Q(1+\log(n+2)+\log(h_0+2)))$.
Here $Q$ is polylogarithmic by Appendix~\ref{full:archive}.
No loop of this analysis runs to the sum of the heights just
to implement the upper bound on the recursion. The count is valid for any subforest.
In particular on just the shallow part of a period, with
at most $d$ positive frames on an axis, the direct count
$n(d+1)$ also suffices.

\paragraph{Removing the binary records.}
At a two-axis header the pivot $j$ is known. The sum of
the member indices minus $j$ is its mate $i$. The only
off-diagonal shear coefficient $c$ is given by the difference
of the third sums in \eqref{rs:pilesums} for $i$. The group
belongs to a single real pair because a virtual leaf is
larger and protected. The two axes are on the same side.
At each such record increase the bottom fee of $j$ by the
length and decrease that of $i$ by the same amount. In a
two-by-two block initially equal to the identity, subtract
$c$ times row $j$ from row $i$ in postorder. Do this for
the whole tower and use the resulting block diagonal matrix
$Z$ to replace the bottom alternating form $K$ by
\begin{equation}\label{rs:peel}
                              ZKZ^{\mathsf T}.
\end{equation}
Each new rectangular entry uses at most four old entries
and a bounded number of field operations, tested by side
and mate address. Singletons and virtual leaves have
identity blocks. This costs $O(1+n(m+1)+b_2)$ once the
headers, including the binary coefficients, have been read.
In detail, store a row's two entries in the order self, mate.
If the two rows in these orders are $(a,b)$ at $i$ and
$(d,e)$ at $j$, update the former to $(a-ce,b-cd)$.
Keep the two values at $j$ as they are. An identity row with
no mate can use its own address also for the second lookup,
with second coefficient zero.

In fact let $R$ be the product of the removed shears in
postorder. Each row operation multiplies the accumulating
matrix on the left by the inverse of the next shear. Hence
$Z=R^{-1}$. The tower has no between-child contacts. All
its shears can be placed at the bottom before the remaining
operations since a record outside the tower encountered earlier
has disjoint support. Equation \eqref{rs:movecontraction} gives
\[
          \mathcal L(R)\mathcal C(K)
            =\mathcal C(ZKZ^{\mathsf T})\mathcal L(R).
\]
This is the transfer to \eqref{rs:peel}.
At the real leaf the two-axis wedge is unchanged because
each factor has determinant one. The empty input is also
unchanged, and the sum of the two prices stays fixed.
The two adjusted fees separately equal the prices that were
exposed at the top of the tower, by summing its extensions.
Thus the next retained record sees the same incoming prices
at its formation and the same pair choices.
All valid real supports and the root tests therefore refer
to the same labelled basis. In particular a later basis
exchange uses the bottom form \eqref{rs:peel}, with no
second application of the removed factors. In a sequence of
pivots one can keep $Z$ implicitly in this form. Equivalently
a congruence within a whole pair multiplies each Pfaffian
using that pair by its determinant, as follows by multilinearity
and alternation. No chosen label can become a different pair.

\paragraph{From headers to interval data.}
Construct the row index list once by a bit scan. Compare
the row sets of adjacent broad records by reading one bit
at a time at these indices. Compare the two pivot sides
by their addresses. Mark the last index of each run so
obtained, with the last broad index always marked for a
nonempty list. This costs $O(1+n+(m+1)b)$, since a single
membership bit is read through the row handle. For each run
and each axis find its first participating position by
bisection on the nested membership bits, with the exclusive
end as sentinel. For each new subinterval find the earliest
strictly later entry of a changed axis or the end of the
run by a scan of these positions. The scan advances the
left endpoint strictly. Lemma~\ref{rs:compress} bounds the
number $c$ of resulting intervals, and $|T|\le 2m$ by
bipartite regularity. It costs $O(n)$ per interval to obtain
all entry positions clamped to that interval. List the changed
axes once, so the correction to the target in
\eqref{rs:formation} costs $O(1+|T|)$ per record even if
individual targets are materialized.

To read the old off-diagonal sum in an interval, process
intervals in reverse order. For each axis keep the sum $s$
of lengths of already processed records containing it. In
the present interval the increment is $l=L_{k+1}-L_{j(i)}$,
zero for an absent axis. Bisection by cumulative length
from the top identifies the two original depths at $s$
and $s+l$. Lengths are positive, and these are true frame
boundaries. Indeed folding replaces an entire segment by
the sum of its lengths, binary records were below every
retained record on the same axis, and skipped siblings
did not involve this axis. Take the difference of the
third sums of \eqref{rs:pilesums} at those depths, then
advance $s$. The same method gives any intermediate prefix
using the lengths up to the requested index. In particular
there is no presumption of an upper price bound on a
coefficient left over from shortening. The preparation,
including all these samples, the partial sums of the lengths,
and the stable ranks of \eqref{rs:late}, costs
\begin{equation}\label{rs:scancost}
        \widetilde O\bigl((n+b+1)(m+1)+n(c+1)+b_2\bigr).
\end{equation}
All factors suppressed here are logarithms in the dimensions.
The elementary searches use sorted index lists or a cumulative
clock. The original array of $nb$ coefficients never has to
be constructed.
\subsection{All the contacts at formation}\label{rs:contacts}

The contact table required just inside a branch is generally
different from its table at the end of the whole sweep. We
give both the unrestricted and the shallow implementation.
The latter will be important even if the number of visible
records is large.

\begin{lemma}[Simultaneous contacts]\label{rs:panels}
Suppose the list is divided into $c$ intervals as in
Lemma~\ref{rs:compress}, the retained shears and their
partial sums within each interval are available, and the
bottom table is given. Put
$z=m+c+1$, $t=n+z$, $s=9/4+\delta$. After the scans of
\eqref{rs:scancost}, all tables \eqref{rs:contact} can be
constructed with the following additional costs.
\begin{align}
  &\widetilde O(\mathcal M_s(z,t)) && \text{without a depth restriction},\label{rs:contactdense}\\
  &\widetilde O(zt\,d^{s-2}) && \text{for a depth bound }d\ge1\text{ on the interval masks}.\label{rs:contactthin}
\end{align}
The mask of an interval is its last support. Its depth counts
the maximum number of such masks containing one axis, with
multiplicity. Each output table supports scalar access, with
zero on a same-child entry.
\end{lemma}
\begin{proof}
Place row axes first by stable partition, keeping the
inverse address map. Start with the bipartite rectangle
of $\widehat K$. It is permissible to keep all $n$ axis
addresses on the column index, with zero columns at the row
addresses. This uses $mn$ cells including the zeros. It
does not require an $n$ by $n$ initial table. Traverse the
record list in postorder.
At a record with pivot $a$ write $v=e_a-\rho$.
The inverse shear adds multiples, with coefficients $v$,
of row $a$ to the rows when $a$ is on the row side,
or of column $a$ to the columns otherwise. These are two
forms of an outer-product update
\begin{equation}\label{rs:outerupdate}
 D\gets D+UV^{\mathsf T},\qquad
 (U,V)=
 \begin{cases}
   (v,D^{\mathsf T}e_a)&\sigma_a=1,\\
   (De_a,v)&\sigma_a=-1 .
 \end{cases}
\end{equation}
Restrict each vector to the indicated side. The update
is multiplication by $I+ve_a^{\mathsf T}=S^{-1}$ on the
row side, or by its transpose on the right on the column
side, since $v_a=0$. It preserves the zero columns at row
addresses. Apply these operations on the whole rectangle,
including internal positions. Throughout this proof each
new rectangle is kept without clearing child blocks. The
separate array of contacts receives a single entry of this
running rectangle at a time. Just before the first record containing both
$i$ and $j$, the restriction to its support has received
exactly the changes of its proper descendants. This follows
since preceding disjoint steps do not change that submatrix.
For the other pairs of axes use a synthetic last record,
called the root, with no update. Thus scattering the entry
at this first common record gives \eqref{rs:contact}.
A pair inside a terminal part needs no contact. Its initial
entry is zero, by side for a real pair and by removal of
the self block for a virtual leaf. It stays zero until its
first containing record.

\emph{Reducing to one operation per interval.}
The pivot line is unchanged inside its interval because
$v_a=0$. We can replace the interval by one operation using
the sum of its $v$'s, labelled by the last support. For
$i,j$ first together in this interval, the original first
common record has local index $\max(t(i),t(j))$, where
$t(x)$ is the entry position of $x$ in \eqref{rs:delay}
clamped to the left endpoint.
Starting with the entry just before this interval, use
\eqref{rs:outerupdate} once with the prefix sum of $v$ up
to, but excluding, that index. This gives the required
scalar. The correction uses only one coordinate of the
unchanged pivot line. In particular a zero total update
does not justify discarding this line. Explicitly, if $D^0$ is the rectangle on entry to the
interval and $w$ the sum of the preceding $v$'s there, the
two possible answers are $D^0_{ij}+w_iD^0_{aj}$ and
$D^0_{ij}+D^0_{ia}w_j$. The sum $w$ at one position is
available from the saved partial sums. In the compressed
form of \eqref{rs:onewindow}, use zero at the pivot, and at
another position test whether its unique contribution
precedes this local index. At the root the correction
is zero.

\emph{Computing the actual outer products.}
An empty list needs no factor computation. For a list of
$a\ge1$ operations in \eqref{rs:outerupdate} the
addresses and coefficients $v$ are known. The other factors
depend on earlier updates. Pad the list to a power of two
with zero operations, and the two vector lengths to a
common bound $t'\ge a$ large enough for all participating
indices. Take $t'=O(t)$ including all padding. The
zero extension is used only at the queried addresses.
Each recursion node receives, at the entrance of its interval,
all rows and columns to be read by its operations, including
repeated addresses. At the top, gathering these strips takes
$O(at')$ operations, including zero padding. At one operation
we can therefore form both factors. After solving a first
half of length $q$, arrange its actual factors as columns
of $U_*,V_*$. For the later addresses $I$ of rows and $J$
of columns, the increments to the entrance data of the
second half are, respectively,
\[
          U_*[I,:]\,V_*^{\mathsf T},\qquad
          U_*\,V_*[J,:]^{\mathsf T}.
\]
Use at most $q$ addresses of either kind, padding unused
ones. This follows by summing the actual outer products.
The second half now has exactly the data of sequential
execution, so induction proves the result without
commuting any dependent operations. At a node of length
$2q$ the two products and copying cost
$O(\mathcal M_s(q,t'))$ by Lemma~\ref{ar:panel}.
For the second product use its transpose. Each product now
has at most $q$ rows, $q$ inner positions and $t'$ columns.
The necessary transpositions and the copying of the two lists
of factors take $O(qt')$ work. Nodes of a given depth have
$\sum q\le a$ after rounding the number of operations up
to a power of two. Thus the per-row monotonicity in
\eqref{ar:matcost} bounds even that whole depth by
$O(a\mathcal U_s(a,t'))$, and summing over depths costs
$\widetilde O(\mathcal M_s(a,t'))$. Constant-factor
padding changes these estimates by constants. One can
supply both a row and a column address for each operation,
ignoring the unused read. The same proof works for
coordinatewise scalar-affine factors from those two
reads, including fixed factors and diagonal masking.

\emph{First common time in the unrestricted case.}
Index the intervals starting at zero. For each class
$\lambda=\lfloor\log_2 |X|\rfloor$ of a last mask $X$,
compute for each axis its first time in a mask of this
class by a scan. Use a separate larger class for the
synthetic root. At any given class, for a row $i$ and a
column $j$ let their first times be $r_i,c_j$, with
a sentinel beyond the root for absence. Test the later
time $k=\max(r_i,c_j)$, requiring that a genuine mask of
that class or the root contains both. Keep the earliest
successful time over the classes.

To prove the rule, take the actual first common mask $X$.
In its class the first occurrence of each axis is no later
than $X$ and is in a subset of $X$ by nesting. If both
occurred strictly earlier, the two earlier masks could not
intersect, since the later of those two would then contain
both axes. But two disjoint sets of size at least $2^\lambda$
do not fit inside $X$. Thus one first time is precisely
the desired one. This also proves the assertion for
identical consecutive masks. For a pair with no common
mask the root supplies the answer.

After computing factors for the $c$ interval updates, a
matrix product gives all increments at the row times by
multiplying
\[
             \bigl([a<r_i]U_a(i)\bigr)_{ia}
                    \bigl(V_a(j)\bigr)_{aj}.
\]
Mask the second factor by $[a<c_j]$ instead for the
column times, leaving the first factor unmasked. Add the
initial entries and choose the matrix corresponding to
the later time. Masking both factors simultaneously would
give the earlier time. Disregard a class for a pair when
either time is absent or the later mask fails the joint
membership test. For the root both times are $c$, so this
reads the full sum. These products per class have at most
$m$ rows, $n$ columns and inner dimension $c$, and hence
fit Lemma~\ref{ar:panel} with short dimension $z$.
The mask sizes, time scans, class selection and scattering
take $O(zt(1+\log(t+2)))$ scalar operations. We have paid
for all the pivot lines as actual factors of
\eqref{rs:outerupdate}. This proves \eqref{rs:contactdense}.

\emph{Shallow cost by processing one chain at a time.}
In a size class, group all masks lying in the same maximal
mask of that class into one chain, with the last occurrence
as its top. They do form a chain, since as above two
disjoint such masks cannot fit. The tops in a class
are disjoint. The same scan as in Section~\ref{vr:laminar}
finds the chain of a mask by looking at later occurrences
of its pivot at the same size class. Thus one can compute
class and top indices in $O(ct+c^2)$ time, then enumerate
the members of any chain in increasing order by another
$O(c)$ scan. Process chains by increasing top index.

Two intersecting records remain in their original relative
order. Indeed if $X$ precedes and intersects $Y$, then
$X\subseteq Y$. If the top of $X$ comes later than $Y$, it
also contains $Y$, so all three masks have the same class
and are in the same chain. Reordered operations therefore
act on disjoint supports. Two such row operations commute,
as do two such column operations. Row and column operations
commute by associativity. These facts prove the final table
is correct. For the value just before a given operation on
a mask $X$, all operations moved across it act outside
$X$. They cannot alter a cell with both ends in $X$.
To see this also in the presence of intervening updates,
observe that any earlier update affecting this submatrix
acts entirely inside $X$, by postorder. Thus the local
submatrix and its pivot line restricted to $X$ agree with
the chronological ones.

The pivot of the smallest mask occurs in all masks on its
chain. Thus the chain length $q$ satisfies $1\le q\le d$,
including repetitions. Let $R$ list the row
addresses at the top and $C$ list all axis addresses there.
Only their row and column strips need changes. We may include
zero columns for the row axes in the second list. Form
the $q$ actual outer products by the preceding recursion.
Scan each address for its first appearance in the chain.
Whenever both endpoints lie under this top and no earlier
chain has recorded the pair, store the later appearance
index converted back to the original interval list,
the value just before that update, and the two entries
of its outer-product factors. Since the chain is nested
this is its first common position, and since the chain
order respects intersections this is also the first
common position globally. The stored factor entries include
the required pivot-line entry even if the coefficient
at the other end is zero. Implement this test with a
default-zero field holding one plus the assigned interval
index. For each row in $R$ inspect all $n$ columns,
writing a first assignment only for a member of the top
with this field still zero. This costs $O(|R|n)$ per
chain. There is no test of the entire rectangle at each top. Use the two prefix-masked
products on the rows in $R$ as above to obtain these
values. Finish the chain by adding the full outer-product
sum on the strips indexed by $R$ and, in transpose, by $C$.
Both writes use the same starting table of the chain.
Thus the overlap has the same values in both writes.
After all chains the still unassigned pairs take the
final entries at the root.

Split the requested rows and columns into batches of $q$,
allowing a final partially filled batch. By the first
bound in \eqref{ar:matcost} all work of a chain is at most
\[
  \widetilde O\!\left(
    \big((|R|+q)t+(|C|+q)z\big)q^{s-2}\right).
\]
A row computation uses at most $1+|R|/q$ multiplications
of a $q\times q$ matrix by a $q\times t$ matrix. The
transposed computation similarly uses at most $1+|C|/q$
multiplications of a $q\times q$ matrix by a $q\times z$
matrix. Here $q\le c<z\le t$. The factor recursion costs
$\widetilde O(q^{s-1}t)$, the chain clocks need $O(qt)$
scalar visits and each write is charged to the size of one
strip. Even if both strips are needed, they use the same
entrance factors, and a constant number of copies or
recomputations is covered. These bounds give the displayed
estimate. Across chains
$\sum q=c$,
$\sum |R|\le m(1+\lfloor\log_2 n\rfloor)$ and
$\sum |C|\le n(1+\lfloor\log_2 n\rfloor)$
for $n>0$, since within a class the tops are disjoint.
The bound \eqref{rs:contactthin} follows. With no records
the original rectangle is already the answer.

In both computations we finally use the within-interval
prefix correction described at the start and write each
row--column pair to a single record address. All other
addresses for that pair read as zero, by the initially
blank arrays. In detail, the result is an array of table
references, with default an empty table with default zero
rows. For each of at most $mn$ entries read one table and
one row reference and write back the adjusted row and table
with the new entry. The reverse orientation is its negative,
read by swapping the two addresses. A same-side contact
is zero. This accounts for every formation table even in
a tree with a long chain of nested parts.
\end{proof}
\roomforproof{8}
\subsection{One complete rebuild}\label{rs:rebuildsec}

We now compose the computations. At first the axes retain their
old address order, even on changing side. This convention avoids
changing the sign convention or the rank of an axis in the middle
of a pivot.

\begin{theorem}[Cost of a rebuild]\label{rs:rebuild}
Assume the hypotheses of Theorem~\ref{rs:pivot}, with the
stack access of Section~\ref{rs:prepare}. Use the ordered
old forest of Lemma~\ref{rs:compress}, including the row
condition on any virtual leaves before and after the turn.
For the restart with singletons use the isolated gates with
prices reset as in Lemma~\ref{dc:commit}. These hypotheses
refer to the current state and do not require that the next
alarm has been reached. The selected axes are given
as a bit table, or a list with distinct entries converted by a
single scatter. Use $n,m,b,b_2,c$ as in Section~\ref{rs:prepare}, where
$c$ includes any prescribed additional cuts. Set
\[
 \ell=|T|,\qquad z=m+c+\ell+1,\qquad t=n+z,\qquad s=9/4+\delta .
\]
The application uses $0<\delta\le1/2$. The turn, new positive
records with their contacts, and
reindexed state are computed in
\begin{equation}\label{rs:fullbill}
       \widetilde O\bigl(\mathcal M_s(z,t)+b_2\bigr).
\end{equation}
For interval mask depth at most $d\ge1$ there is also a
shallow implementation at cost
\begin{equation}\label{rs:smallbill}
 \widetilde O\left(
 b_2+zt+nd^2+zt(\ell+2d+1)^{s-2}
       +t(m+1)^\delta\big(m+1+\ell\sqrt{m+1}\big)\right).
\end{equation}
Both compute the same branch data for the same priorities.
The bounds include access to each output stack and to the
formation tables in compressed form. In an ordinary forest
they include preparing the addresses of the recovery records
of Appendix~\ref{full:recovery}. When a virtual leaf is present,
the procedure also returns the self block to transfer into that
leaf. The cost of applying the transfer to the hidden data is
counted separately in Section~\ref{rs:defer}.
\end{theorem}
\begin{proof}
\emph{The rectangle.}
Prepare the list, remove binary towers and compute both
atomic fees and target fees by Section~\ref{rs:prepare}. In the rest of
the construction $K$ denotes the bottom table \emph{after}
\eqref{rs:peel}, still in the old address order. A tower
removed this way meets $T$ in both axes or neither, so its
price correction sums to zero on $T$ and its change of basis
restricts to an invertible map on $T$. These assertions hold
also on every $T_X$ of a remaining branch. Thus the turn is
tight on the very table we will use. In particular one must
not apply the new basis change to the shears of a removed
tower a second time.

The empty pivot leaves this rectangle unchanged. Otherwise
$\ell=2b'$
with $1\le b'\le m$ and we use \eqref{rs:rectangle}, inverting
the selected square of size $b'$ by elimination with the identity
attached and with pivoting confined to the original columns.
The block $P$ is invertible since its alternating principal
block is regular. The elimination has $b'$ rows and $2b'$
columns. The products $RP^{-1}$ and $P^{-1}Q$, followed by
$(RP^{-1})Q$, have inner size $b'$, at most $m$ rows and at
most $n$ output columns. Since $2b'\le n$, all of this fits
$O(\mathcal M_s(m+1,t))$ by Lemma~\ref{ar:panel}, including
the case of an empty output strip.
All gathers and scatters use the two lists of selected and
unselected axes on each side and their inverse positions. They
cost $O((m+1)t)$.

For the shallow bound put $a=m+1$. Split the middle index of
each product into blocks of size $\lfloor\sqrt a\rfloor$
and any long output axis into blocks of size $a$. Pad the
other two dimensions of the multiplies to $a$, or crop the
last block on writing. One multiplication with these
outer dimensions and this short inner dimension costs
$O(a^{2+\delta})$ by Section~\ref{ord:products} and the short-inner-side
formula of Appendix~\ref{full:arithmetic}. There are
$O((1+b'/\sqrt a)t/a)$ such products, since
$\lfloor\sqrt a\rfloor\ge\sqrt a/2$ and $t\ge a$. Multiplying
by the cost per multiplication gives
$O(t a^\delta(a+b'\sqrt a))$. The additions of
successive blocks and gathering their inputs also fit this
bound. Inversion costs $O((b')^s)$, bounded by
$O(b'\sqrt a\,t\,a^\delta)$ since $(b')^{5/4}\le a^{3/2}$,
$(b')^\delta\le a^\delta$ and $a\le t$. This proves the last term of
\eqref{rs:smallbill}. In either case read out each virtual
self block, save it with the new distinguished axis of the
leaf, and zero it in the remaining rectangle. This requires
only the two endpoint leaf identifiers of each cell.
In one pass over the selected positions mark the new
distinguished axis for each used virtual leaf by its selected
nonpivot endpoint, unique by legality. Retain the old one
at unused leaves. Use a single table of the extracted
blocks with zeros elsewhere, indexed by row and column,
or keep their common original table with the identifying
bits. This avoids scanning the full rectangle once per
leaf. In particular one must keep the block of an
\emph{unused} virtual leaf as well. Pivoting elsewhere
can change it through $RP^{-1}Q$. The old $K$ remains
available for the tests below.

\emph{The old columns.}
For each interval take its last support $B$ and old pivot $h$.
Form the vector $V$ with $V_h=1$ and the sum of the old
off-diagonal coefficients elsewhere, zero outside $B$.
Take column $h$ of the identity replaced by $V$ as the prescribed
operation of Section~\ref{vr:changes}. Its product effect is exactly
that of all the old shears in the interval, since their
off-diagonal displacements have zero at $h$. The returned vector
at this step equals $g_B=P_B[:,h]$. Indeed it is the product
of preceding replacements applied to $V$. Those disjoint from
$B$ cannot affect this vector, because their pivot has coefficient
zero and any previous intersecting operation is internal to $B$.
The rest are precisely the proper predecessors of the interval
inside $B$. This proves the claim with the product order of
\eqref{rs:oldmap}. For repeated supports the subscript $B$ refers
to the specified occurrence.

\emph{The simultaneous tests.}
Give Lemma~\ref{vr:all} the alternating matrix $K$ from before
the reversal, $P=T$, the masks $B$ in interval order and the
rows $g_B^{\mathsf T}$. Store $K[T,:]$ by gathering from
the rectangle with a minus sign at transposed entries, and
zeros on like sides. There are $\ell n$ cells. These rows
also supply the off-square term of \eqref{rs:raised}, since
$-K_{ij}=K_{ji}$. For each request $T_B=T\cap B$ is a union
of even choices at leaves, possibly empty, because consumed
units are outside $B$. The test coordinate goes first,
exactly as in \eqref{rs:border}.
Use each answer of \eqref{vr:raised} on $B$ and zero all its
positions outside $B$. Lemma~\ref{rs:odd} gives exactly the
necessary unnormalized new column $g'_B$ after this masking.
In particular each principal odd request is singular with
a unique kernel line. It would be incorrect to assume
that $K[T_B]$ is regular from regularity on $T$. Even if
the test coordinate of the kernel vector vanishes, its
nonzero entries on $T_B$ survive the restriction to $B$.
Detecting singularity or computing a kernel vector does not require an oracle for
determining any of the sets $J_X$ of Theorem~\ref{rs:pivot}.
When $T=\varnothing$ the answer on $B$ is just $g_B$ up to
a nonzero scalar. When no masks occur there is no request.

\emph{The new columns.}
Use $g'_B$ as input to the adaptive rule in Section~\ref{vr:changes}.
If previous forward shears in order are $S_0,\ldots,S_{\nu-1}$,
the vector supplied to the rule is
$S_{\nu-1}^{-1}\cdots S_0^{-1}g'_B$. By the same disjointness
argument this is exactly $y$ of \eqref{rs:delay}. Select the
pivot using that formula and the first bid. In the
price-window rule use the adjusted fee $p_i+L_{j(i)}$,
the target $\alpha'_{X_0}$ and total interval length
$L_{k+1}$, with the notation of Section~\ref{rs:compression}.
The first-record candidates have $d_i^*=0$. Require a
nonzero entry of the supplied vector and take the largest
bid among those candidates in the first support, on the
side prescribed by \eqref{rs:formation}. This set is
nonempty by \eqref{rs:truncate}. Divide at the
selected position and keep precisely the single combined
column $\bar\rho$ of \eqref{rs:onewindow}. Return the
displacement $e_a-\bar\rho$ at address $a$ for this adaptive
step. Its operation is the inverse shear, closing the
induction on $\nu$. In the state passed to the next step
include the new prices, extents, preference bits and stable
ranks as computed in Section~\ref{rs:compression}. Store also the
entry indices and for each nonpivot the possible unique
index of its off-diagonal contribution. For each participating
nonpivot $i$ bisect for the least index $r>j(i)$ with
$d_i^*<2L_r$. Use the preceding index only if it passes
the lower comparison as well. If there is no qualifying
position use the exclusive end. The strict comparison
places a common endpoint in the later window. All lengths
are positive, so the predicate is monotone. This bookkeeping
and the rule require
$O((c+1)(n+1)\log(b+2)+b)$ scalar operations in all.
Thus the two substitution algorithms, including their state
changes, realize the same normalizations even if the kernel
subroutine chooses different scalar representatives.

\emph{Contacts and orientation.}
We will apply Lemma~\ref{rs:panels} on the retained axes.
First partition addresses into rows and columns using their
new bits, deleting consumed units and their isolated partners.
Use four marks on the old array. Scatter the first and second
addresses of every real pair, then the active and the isolated
addresses of each \emph{remaining} singleton. Testing the live
bit also handles holes in the original singleton list.
These sets are disjoint by the injective layout. Their union
is exactly the set of survivors, since the turn has deleted no
other labels. List the union with rows first, preserving relative
order on each side. A cumulative count on each side and
two scatters give an injection $e$ from the new addresses to
the old ones and an inverse $e^{-1}$ on its image. The side
test of every retained address now agrees with its place in
the row or column list. Even before deletion the number of rows
is still $m$, since precisely $b'$ on each side switched
when the turn was nonempty. The new width and row count
are at most $n,m$.

Retain both addresses of each real label in their designated
order, independently of their new positions. In an ordinary
forest the initial head can be its designated second axis.
If it was the other end in the input representation, use the
same unaltered atom with the two ends read in the new order.
Writing its wedge in reverse order multiplies every response
using it by the same sign, preserving all spans, regularity
and prices. For each live singleton keep a map from the
active address to the isolated partner, the gate, which
is its head. Set the source to one at live gates and zero
elsewhere. No gate has entered a positive record or the turn.
Its zero row stays zero by \eqref{rs:rectangle} and the shears
on disjoint axes, and its price stays zero. Thus we can also
explicitly clear the gate entries of the bottom rectangle,
the root table and the fee vector. The retained active
singleton stays on the row side and keeps its own fee.

In a visible forest keep a \emph{separate} array for the
terminal parts of the upper tree. Transfer its actual
head map $h$ after the change of Theorem~\ref{rs:pivot}
by sending $i$ to $e^{-1}(h(e(i)))$. The inverse exists on each
leaf head because all addresses of that leaf survive. At external axes the upper
map can use the identity, leaving gate information in
the separate endpoint table. At a virtual leaf also copy
its bit and current length to every retained member by
one pass on the new addresses. At each \emph{exposed}
real pair toggle its membership bit precisely when both its
axes were used. For a hidden real pair keep its entry bit.
Both legs keep live addresses, even when a choice in the
virtual star changes one or both sides. In particular a
virtual tag turning two axes with the same original pair
label is still a virtual tag. The corrected membership of
that pair is computed only at the period boundary. This
labelling step costs $O(n+1)$. Each pair name occupies
two physical addresses. The entire range of singleton
names, including the holes, has the size of the original
basis. This size equals the number of physical rows
minus the number of live gates by \eqref{rs:room}, hence
is at most $n$. The same count holds in a visible forest
since each pivot switches equal numbers of rows and
columns before the gate deletions. On a local forest the
names can be numbered locally. The rectangular identity
\eqref{rs:rectangle}, the two-axis rotation argument of
Section~\ref{rs:prepare} and the all-query identity \eqref{rs:toggle}
prove the required test for every subsequent labelled candidate.
In particular, if old columns have been changed by previous
pair rotations, only nonsingular two-by-two basis changes can
have occurred inside any one pair. A complete candidate is
independent before these changes exactly when it is
independent after them. The fee of each pair has the correct
sign since reversal negates both of its atomic fees. With
hidden inputs this conclusion on real labels is deferred to
Theorem~\ref{rs:return}.

Now copy the bottom rectangle in the new order and apply
\eqref{rs:contact} by Lemma~\ref{rs:panels}. To justify doing
this after compaction, every positive mask lies in the image
of $e$. A shear or its inverse reads its pivot and changes
only positions in that mask. Thus its restriction is the
same shear in the new addresses, and the restriction of
the product is the product of these restrictions. This holds
also in the synthetic root computation. Hence neither the
contact at any formation nor the root contact on retained
positions depends on any deleted position.
Only $O((m+1)(n+1))$ scalar visits are needed for copying
the rectangle and clearing the gate positions.

For the masks, translate each pivot by $e^{-1}$ and read
membership at $i$ by the old membership at $e(i)$. The
first membership, displacement position and coefficient
are transferred in the same way, independently in each
interval. Materialize those triples once on the new axes by
the flat-array construction in Section~\ref{rs:pages}.
This uses $O((b+1)L(c)+(c+1)(n+1))$ operations, including
all header writes. There are no $bn$-size arrays of mask
entries and no growing chain of address conversions.
The interval depth does not increase, and distinct masks
cannot merge by losing some of their elements. Even when
an old split becomes unnecessary because two successive
pivots now agree, retaining all its records and the split is
valid for the refill. The next preparation may fold anew.

The final ranks can be passed through the same renaming,
compacting by increasing rank among survivors. By the two
order tests in Section~\ref{rs:compression} they witness the required
priority property of Section~\ref{dc:order} for a real tree. If the
old order is needed on demand, keep the ranks which settled
the comparisons inside a child. Later stable partitions
preserve the relative ranks there. A new normalization can
start at the identity order with extent two and preference
false because it computes the choices again. It does not
use an arbitrary new order to justify earlier choices. Neither
use requires inferring an old bid from prices after a motion.

\emph{The compressed stack handed to the next step.}
For clarity we describe the arrays passed to
Appendix~\ref{full:archive}. Use zero-based indices within an interval.
At every interval boundary save, per axis, the current
pivot, price, height, top length if any, and the three
cumulative quantities of \eqref{rs:pilesums}. The initial
state is the terminal state with height zero and zero sums.
At the cut use the virtual marker as a separate bottom
boundary. Consider the prefix of $q$ records in one interval,
let $j=j(i)$ and let $a$ be its common pivot. Take $j$ to
be the exclusive end for an absent axis. The height increment
is $(q-j)_+$ and the three sums have increments
\begin{equation}\label{rs:refill}
   l=L_{\max(j,q)}-L_j,\qquad
   [i=a]l,\qquad
   [j\le o_i<q]\,(\bar\rho_i-[i=a]),
\end{equation}
where $o_i$ is the saved contribution position, set to the
exclusive end if absent. The price increment is
$(2[i=a]-1)l$. The head becomes $a$ and the top length becomes
$L_q-L_{q-1}$ precisely when $q>j$, otherwise the former
values are used. These assertions follow by summing the
single-record updates, using \eqref{rs:onewindow} for the
third sum. They prove the snapshot formula by induction and
give any state within an interval from its starting snapshot.
A query for the frame at height $h$ from below, numbered
from zero, uses the first ending height strictly greater
than $h$. If there is no such ending height it returns the
empty frame. Otherwise, with $h_*$ the starting height there,
the frame has local index $r=j+h-h_*$. Indeed in the
chosen interval the axis participates in exactly the suffix
starting at $j$, so $j\le r$ and $r$ is strictly before the
end. Equal boundary heights merely skip an empty suffix.
Evaluate the prefix at $q=r$ for the preceding head,
price, visible length and triple $V(h)$ of
Section~\ref{arx:mem}. The new displacement is
$\gamma=[o_i=r](\bar\rho_i-[i=a])$. Store the preceding
length and head, $\gamma$, the reference to the contact
at this record, and the triple $V(h)+(0,0,\gamma)$.
This is exactly \eqref{arx:cell}. In particular the length
$L_{r+1}-L_r$ first enters the \emph{next} visible state. The reference uses the absolute
record number, the starting offset of the interval plus
$r$. Thus there are $O(n(c+1)+b)$ scalar fields, with
$O(L(c))$ work for a random height and constant work per
field to build and copy the samples. Boundary indices,
including the current top on each
axis, can be saved explicitly. A later push above this
immutable part uses the current saved sums as its starting
values. The organization needed for repeated accesses and
a changing top is given in Appendix~\ref{full:archive}.

\emph{Total charge.}
Since $b\le4n$, the scalar part of \eqref{rs:scancost}
and the materializations, including Section~\ref{rs:pages},
fit $\widetilde O(zt+b_2)$. Indeed
\[
 (n+b+1)(m+1)+(c+1)(n+1)+\ell n=O(zt).
\]
The same estimate includes the $c$ scans of $b$ positions
if absolute record numbers are used in the rank rule. It
remains valid at $n=0$, when there are no records, selected
axes or interval calls.

Take $w=n$ in Appendix~\ref{full:nested} and put
$m'=\ell+2c+1$, $t_0=n+2c+1$. The two substitutions of
Section~\ref{vr:changes} have matrix cost
$O(\mathcal M_s(c+1,t_0))$, with the individual rules
charged above. Lemma~\ref{vr:all} uses
$O((L(n)+1)\mathcal M_s(m',t_0))$. Here
\[
               c+1\le m'\le t_0,\qquad m'\le2z,\quad t_0\le2t .
\]
Thus these bounds, \eqref{rs:contactdense} and the rectangle
cost fit \eqref{rs:fullbill}. Indeed each of the two terms
in the minimum in \eqref{ar:matcost} increases by at most a
constant factor under simultaneous doubling, since
$\lfloor\sqrt{2z}\rfloor+1\le2(\lfloor\sqrt z\rfloor+1)$.
Their minimum therefore has the same property.

For the shallow procedure use \eqref{vr:low} instead for both
substitutions and the bordered solves. Postorder is preserved
on the last supports, each displacement is
supported in its mask with its pivot there, and the raised rows have been
restricted to those masks before the adaptive sweep. Thus
the applicable bound, apart from the scalar part, is
\[
      \widetilde O\bigl(nd^2+m't_0(\ell+2d+1)^{s-2}\bigr).
\]
The contact term \eqref{rs:contactthin} is covered as
$d\le\ell+2d+1$ and $s>2$. Adding the shallow rectangle
cost proves \eqref{rs:smallbill}. The inputs to these
calculations are exactly the outputs of the preceding
steps, with every temporary and permanent read charged by
Lemma~\ref{op:paced}.
\end{proof}

\paragraph{The two capacities.}
For $m+c=O(M)$ and $n=O(N)$ the first bound apart from $b_2$
is $\widetilde O(NM^{5/4+\delta})$, since $\ell\le2m$,
$z=O(M)$, $t=O(N)$ and we can use the first term of
\eqref{ar:matcost}. With
$\ell=O(u^8)$ and $d=O(u^4)$ the second, again apart
from $b_2$, is
\[
 \widetilde O\!\left(
 N\big(u^8+M(u^8)^{1/4+\delta}
              +M^\delta(M+u^8\sqrt M)\big)\right)
          =\widetilde O(Nu^{14}M^\delta).
\]
Indeed $M(u^8)^{1/4}=u^{14}=u^8\sqrt M$ and
$(u^8)^\delta\le M^\delta$. Whether the support is small
enough for an ordinary middle call is decided
after the actual support and singleton drop have been read.
The padded powers are for the proof. No real exponent is
evaluated to choose a branch.
For a short pivot no part of the argument assumes that the
number of broad records is $O(u^8)$.
\subsection{Issuing the recovery directory}\label{rs:pages}

Reconstructing a contact table alone would leave two questions
unanswered. How does a call at the top identify the actual
children below? Can it follow a long chain without an array of
all versions of each child's data? We give the scalar
implementation of the directory here. The rule which uses its
pointers to recover a support is proved in Appendix~\ref{full:recovery}.

\paragraph{Permanent slices of the postorder file.}
Consider first any consecutive slice of the compressed intervals,
possibly translated to a different address set, with width $w$,
$c_0$ intervals and $b_0$ individual records in the slice.
Renaming is by a lookup table in each direction on the
retained axes. A missing preimage means an added axis outside
all the masks. For a restriction the dropped axes are outside
all the masks under consideration. Use local record indices
by subtracting the first old record index $r$. In particular
the positions of successive cuts in the slice are translated
by this same subtraction. For each record $o$ store the tuple
\[
 (a_o,\alpha'_o,\ell_o,k(o))
      =(\text{pivot},\text{formation price},\text{length},\text{interval}).
\]
For every interval and axis store a triple $(e,f,x)$,
the first membership index, the potential index of the
off-diagonal increment and the value of that increment.
The array address of this triple for interval $k$ and axis $i$
is $wk+i$. A missing preimage gets the exclusive interval
end as its first index and zero increment. For a retained
axis translate the old indices by $r$, with subtraction
truncated at zero. Use the \emph{old} stride and the original
interval number for these lookups. The interval number stored
in a tuple is local, starting at zero. At the old increment
address read the old column entry minus its pivot indicator.
If that address is below $r$, use increment zero. This last
guard permits even a spare address outside the old interval when the entire increment
was zero. At a local record $o$ of this interval the two
answers are
\[
           [i\in X_o]=[o\ge e],\qquad
           \rho_{o,i}=[i=a_o]+[o=f]x .
\]
These identities follow directly from the nested membership
and \eqref{rs:onewindow}. Indeed, on an interval where index
$o$ is queried, every nonzero displacement at $r+o$ must
have that very address as its recorded position. Conversely,
a match with nonzero stored value requires equality before
subtraction, since the possible false match at zero was
removed. The stride of the new array is $w$. For valid $k,i$,
division with remainder of $wk+i$ recovers both indices, so
different entries cannot interfere. With $w=0$ there are no
such entries. Both identities apply after
renaming back into a larger forest. The two flat arrays
can both be copied with scalar length bound $b_0+wc_0$,
taking defaults beyond this bound. Computing the interval
of an individual record by bisection before writing its
tuple gives total cost
$O((b_0+1)\log(c+2)+wc_0+c_0+1)$ on a file of $c$ intervals.
After copying, a membership or a coefficient query uses
a constant number of reads. This is the permanent part of
the representation. Its access charge is independent of
how many previous releases contributed to the current file.
In the permanent installation of Section~\ref{op:reserve}
the two arrays, their defaults and $w$ form a scalar backing.
Use the same size bound on both vectors, an empty list of
separate handles and a constant lookup allowance. Repeating
this copy for a fixed number of readers changes the displayed
cost by a constant factor. An empty slice needs just a cut of
value zero and defaults. Even the lookup program on unused
indices takes bounded work, as it runs the same scalar formulas
on the copied arrays with their defaults. The identities above
are required on the stated ranges.

\paragraph{What an uncompressed directory would write.}
For this construction use $n$ for the current width and $m$
for the row count after any renaming, with rows first.
We describe records over ordinary pairs. A pointer is either
a direct pair label with the address of its other end,
or an internal page address with a bit indicating whether
it is a selector. At height zero allocate a direct pointer
to each initial real head. To implement this, scatter each
label plus one at the head of its other end, storing that
end in an array indexed by label. The locations are distinct
since pairs are disjoint. Subtract one, truncated at zero,
to decode the label. Unused positions may take the default
label and its endpoint read with the default convention.
No correctness test for a real pair uses a label inferred
from an unused position.

A slot consists of a base pointer $B$, the current pointer
$H$, a nonnegative extension count $v$, and a selector table.
A single pointer denotes the slot with $B=H$ equal to that
pointer, $v=0$, and an all-zero table. Reserve address zero
for the terminal root, leaving it blank until the final
contacts, prices and head pointers are supplied. The two
possible pages of individual record $o$ and address $j$ have addresses
\begin{equation}\label{rs:pageid}
                   D(o,j)=1+2(no+j),\qquad D(o,j)+1.
\end{equation}
The first is a formation page and the second a selector page.
These disjoint ranges are logical addresses. Constructing a
separate length-$n$ array at every such address would exceed
the bound. Before decoding a lookup at address $d$, check
$1\le d<1+2nb$ where $b$ is the number of records. Inside
this range $n>0$. The quotient and remainder of
$\lfloor(d-1)/2\rfloor$ by $n$ give $o,j$, and the parity
of $d-1$ selects the page. This recovers each write uniquely,
since $0\le j<n$. Outside this range the file of internal
pages returns a blank page, also when $n=0$ or $b=0$.

At a record $o$ of support $X$ and pivot $a$ let $q_i$ be
the old group head for $i\in X$, and set $q_i$ to its
initial head outside $X$. Let $n_i=a$ in $X$ and $n_i=i$
outside $X$. Write $p_i$ for the current price of $i$
immediately before the record, and put
\[
   u_j=|\{i<m:q_i=j\}|,\qquad v'_j=|\{i<m:n_i=j\}|.
\]
Here $v'_j$ is unrelated to the extension count $v$.
Call $j$ strong if $q_j=j$ and its current $H_j$ is
internal. Set
\begin{align*}
  E_j&=[j\text{ strong}]\,[u_j=v'_j],
 &G_j&=[\exists i,\ n_i=j,\ q_i\ne q_j].
\end{align*}
For $j\ne a$ the only possible witness would be $i=j$,
so $G_j$ can be true only for $j=a$. On the page used for $X$ one has
$n_i=a$ exactly on $X$. Furthermore $q_i$ belongs to $X$
exactly when $i$ does. In fact the current groups inside
$X$ partition $X$, and outside it we used initial heads of
initial pairs, which $X$ does not split. Consequently for an
old head $j\in X$, $u_j$ counts its actual rows, while $v'_a$
counts all the rows of $X$. No assumption about the relative
sizes of $X$ and its complement is needed.

At $D(o,j)$ store, in addition to
the width and the axis $j$, the following scalar fields and
vectors.
\begin{enumerate}
\item The key is the largest strong $i$ with $n_i=j$ and
$v'_j<2u_i$, using $n$ when none exists. On the page for $X$ this
selects the broad child with strictly more than half of the
new rows, if it exists. Disjointness of the children makes
such a child unique.
\item For each axis $i$ store its membership bit $[n_i=j]$,
row bit, $q_i$, and $p_i$. Store the unfiltered contact
matrix $A_{X}$ of \eqref{rs:contact} and one extra row
$f_i=\rho_{o,i}[p_i=p_a]$. The row is already normalized since $\rho_{o,a}=1$.
The matrix is a reference, with entries read as in
Lemma~\ref{rs:panels}. The reader puts a minus sign on the column
corresponding to the extra row and admits ordinary entries only between distinct old
groups at price sum zero. This is exactly the equality test
at formation, including the signs when the extra row is
placed first in a minor. The timestamp adjustment used with
moving prices is zero on these reconstructed pages.
\item For axis $i$ store the current pointer $H_i$, except
that at $i=j$ with $E_j$ use $B_j$. The exception permits
a call to go directly to the base of the equal-row
extensions. It does not replace links to other children.
\end{enumerate}
At $D(o,j)+1$ store the table that, for $i$ with $n_i=j$,
returns $(v,D(o,j))$ if $v=0$ or $q_i\ne j$, and the old
selector of $j$ at $i$ otherwise. Here $v$ is the old count
in the slot of $j$, even when that slot is not its own
source for the next update. For $n_i\ne j$ return $(0,0)$.
Use the following writes for all $j\in X$, simultaneously
on their new stack levels, taking as source the old slot at
$q_j$. Positions outside $X$ keep their slots at their old
levels.
\begin{enumerate}
\item If the pointer at the source is direct and $G_j$ is
false, store a single direct pointer with the same label.
Its other end is unchanged for $q_j=j$, and is $q_j$
otherwise.
\item In the remaining cases, if $E_j$ is false, store a
single pointer to $D(o,j)$.
\item Otherwise $q_j=j$ and the source is internal. If
$G_j$ is false retain the old slot unchanged. If $G_j$
is true, keep $B_j$, replace $H_j$ by the pointer to
$D(o,j)+1$, increase $v$ by one and use the table there.
\end{enumerate}

To verify the links it suffices to follow the slot of
the actual new head $a$. Its source is the old child
containing $a$. If this is the sole child and
it is direct, keep its label, changing the endpoint
if necessary. With two or more children the part is
broad. For a broad source, a continuation of its class in
Section~\ref{rc:route} is exactly $E_a=1$. Indeed this means
that its head stays fixed and its old row set, contained in
the new one, has the same size. Conversely two successive
broad records of the same row set and pivot side on this
path retain the pivot by the priority property. In this
case adding a child is exactly the strict extension detected
by $G_a$. On the first extension all members get index zero
and the new page, including the members of the base. On
later extensions the new members alone get a new index.
Every other broad case starts a new base, including a change
of pivot in a single broad child. Thus the links implement
precisely the routing rule. For completeness all slots are
defined by the writes above even when not used as links.

\paragraph{Computing exactly those fields sparsely.}
For $u_j,v'_j$ read just the $m$ row addresses per record
and accumulate in two blank rows of counters. Each row starts
as an empty array with default zero. No clearing sweep of
length $n$ is needed. The key can
also be computed by revisiting these $m$ positions in each
record. A successful $i$ necessarily has $u_i>0$, so
$i=q_h$ for some $h<m$. Test those candidates and take the
largest successful index per new group, allowing repetitions.
Store one plus each accepted maximum and decode zero as
$n$. For the $G$ flags, visit each axis just once per interval
at its first membership within the interval if there is one.
If $q_i\ne q_a$ there, mark $G_a$ at that record. Any later
record in this interval has $q_i=q_a=a$ for that axis since
the pivot is constant. Hence these visits set precisely the
required bits. Keep the flags indexed by interval and record so the
exclusive end of one interval never marks the next. The
prices, old pivots at a given instant and membership tests
all follow from \eqref{rs:refill}. These counts and flags
depend on no pointer. Build them first, then the following
log, then the keys, whose tests use that log.

Represent each slot by its two pointers $B,H$ and
the list of record indices at which its selector was extended.
Length and indexed append suffice, using an immutable array
for earlier versions. Save one such record at each occurrence
$o$, for its pivot $a$ only. The following argument is why
this much smaller log suffices.

For a touched $j$ consider the last earlier occurrence
containing $j$. If none exists, the source of the update is
the initial slot at its initial head. Indeed initial
pairs have not been split, and their endpoints have not
been touched separately. If one exists, its pivot is $q_j$.
No intervening record can touch that pivot without touching
$j$, by postorder nesting. Thus the saved pivot record there
is the exact source of the update at $j$. It can be found
from the height just before $o$ by a single predecessor
lookup as in \eqref{rs:refill}. In particular writing the
log in order never needs data from a later record. For a
request for the slot at a given axis and prefix, including
a nonpivot axis, find the last occurrence of the axis in
the prefix. Return its initial slot if there was none.
Otherwise apply the stated three-way write there once,
with source found by the preceding argument. Thus one does
not follow a chain of earlier requests to reconstruct a
single slot. The argument proves by induction that the
returned values of $B,H$ and the list of extensions are those
of the uncompressed process.

If the extension list is $o_0,\ldots,o_{v-1}$ at $j$, its
supports are nested, contain $j$, and have common pivot $j$,
since only $G_a$ can cause an extension. For an axis $i$ find
by bisection the least $k<v$ with $i\in X_{o_k}$. If none
exists return $(0,0)$. Otherwise the stored selector is
\[
 \begin{cases}
   (k,D(o_k,j)), & k=0\ \text{or}\ q_i(o_k)\ne j,\\
   (0,0),&\text{otherwise}.
 \end{cases}
\]
Here $q_i(o_k)$ denotes the old head at that record.
Before that extension no table in this list could have a
nonzero entry at $i$. At the first inclusion the displayed
rule is the stated selector write. Each later extension
retains this value. To see this even for a slot inspected
at a nonpivot, note that once $i,j$ have occurred together,
every subsequent occurrence touches both or neither. Their
actual heads agree after that first joint occurrence and
keep agreeing. At any extension of this list we necessarily
have $q_j=j$ before the write, hence also $q_i=j$ for
each earlier member. The extension count at that time is
positive. These are exactly the tests for inheritance, with
no requirement on the heads at intermediate times. A write
of a single pointer starts the proof again with the list
empty. To read a selector page itself, use the rule for $D(o,j)+1$
with this lookup on the previous slot if needed. Every
read outside an array is guarded and returns its declared
default.

Recall $L(x)=\lfloor\log_2(x+2)\rfloor$. A prefix or
predecessor lookup uses $O(L(c))$ operations by the boundary
heights. Each log write or recovery makes a bounded number of
such lookups. For the counts, flags, log, keys, initial labels
and final tabulation of the $n$ head pointers the work is at
most
\[
 O\bigl(((b+1)(m+1)+(c+1)(n+1))L(c)\bigr).
\]
Indeed there are at most $m$ visits each to candidates and row
addresses per record, $n$ flag visits per interval, and at most
$n$ initial labels. This proves the issuance bound
\begin{equation}\label{rs:pagecost}
 \widetilde O\big((b+1)(m+1)+(c+1)(n+1)\big).
\end{equation}
For a selector lookup the list length is at most $b$,
since every extension appends a new record. The bisection
predicate reads only a stored index and raw membership with
a true end sentinel. It makes no prefix lookup. Only after
the bisection do we query an old head. Thus a field access
takes $O(L(b)+L(c))$ operations, including address decoding,
even for a selector on a page that uses an earlier table.

For a temporary directory compute an allowance
$A=C(L(b)+L(c))$ by halving, within the issuance bound,
using a fixed integer $C$ covering every index. With current
read price $Q$ charge \emph{all} reads by the support finder,
including ordinary reads, at $Q(1+A)$. For $t_0$ unit-price
operations and a fixed number of result vectors of length
at most $w_0$, the cost including output copies is
$O(Q(1+A)(t_0+w_0+1))$ by Section~\ref{op:reserve}. Only
the copied scalar data leave this call. The incoming price
is restored and the directory never needs to become a
constant-time primitive for the next period.
\subsection{Which changes a price repair must transmit}\label{rs:carry}

At an observation the real membership $J$ and the residual
singleton set are fixed. On each observed trial label replace
its old mark bit by its membership bit in $J$. Other mark bits
are unchanged. Write $Z$ for the old set of marks, $Y$ for
the result. At a changed label the working cost goes down by
four if selected, and up by four if unselected. The signed
fee in the dictionary is minus twice that working cost
for a selected pair and plus twice it for an unselected pair.
Consequently it increases by eight in both cases. If the
two addresses of a trial pair $i$ are $a_i,b_i$ the code uses
\begin{equation}\label{rs:raise}
 \pi'_{a_i}=\pi_{a_i}+4[i\in Z\triangle Y],\qquad
 \pi'_{b_i}=\pi_{b_i}+4[i\in Z\triangle Y].
\end{equation}
This scan includes the private pairs. It also writes the
mate of each end and the common initial head of both.
Neither axis of a singleton pair changes its fee. Since all
these addresses are distinct, the scan costs linear time
and preserves the common parity inside each pair. The $\pi$
in this rule are the fees with all ancestors undone. In
general \eqref{rs:raise} cannot be applied to the prices at
the same addresses in the outermost display.

\paragraph{Two contact tables.}
Throughout the repair use a full physical form $K$ on the
atomic axes. For shears $S_1,\ldots,S_b$ listed in
postorder put $P=S_1\cdots S_b$, using the convention of
\eqref{rs:oldmap}. On a contact column the inverse shears
act in increasing order of their indices. Thus the \emph{full outward table} is
\begin{equation}\label{rs:whole}
                         P^{-1}K P^{-\mathsf T}.
\end{equation}
A motion reads its restriction to pairs of different current
parts, retaining the separate source row. It also uses
internal data on reopening. The full form fixes them by
\eqref{rs:contact}. In particular every time the motion
opens a part with shear $S$ it can first undo that part on
the full table by $S(\cdot)S^{\mathsf T}$, then take the
entries across the new parts. This gives exactly the
previously internal contacts, by \eqref{rs:whole}. When a
provisional correction is added to a full form, the internal
data of the current parts must include the correction as
well. A bipartite correction nonzero only at pairs of
nonnegative price sum has this interpretation by
\eqref{rs:down} and the proof following it. It leaves the
lengths, two-axis equality spans and shears unchanged. It
may change scalar coefficients, and all later scalar
evaluations must use the corrected form.

We use the following relation on two presentations, possibly
with different top partitions of the same axes. Write
$D:p\longrightarrow q$ if $D$ is invertible, preserves sides,
and
\begin{equation}\label{rs:carries}
              D_{ix}\ne0\quad\Longrightarrow\quad q_i\ge p_x .
\end{equation}
In a completed repair $D$ carries every old external contact
column $v$ to $Dv$ and the full outward table $K_0$ to
$DK_0 D^{\mathsf T}$. It only has to compare coordinates
before the old ancestors of the repaired region are applied.
An unfinished region may still have an invalid ancestor.
If $P_0,P_1$ are the old and new shear products there and $Z_0$
is the accumulated congruence on raw pairs, the matrix is
\begin{equation}\label{rs:pull}
                        D=P_1^{-1} Z_0 P_0 .
\end{equation}
This follows by applying the three maps to a column in order,
undoing the old branches, changing coordinates in each pair,
and applying the new branches. It implies the table identity
by \eqref{rs:whole}. It does not require uniqueness of a
congruence between two given forms. A basis change on a free
pair during a motion updates $Z_0$ by left multiplication in
that pair. All surviving branch factors at that time have
disjoint support from this free pair. Thus \eqref{rs:pull}
holds at all intermediate stages as well. The representation
needs only the two entries per row of each pair block and
the two lists of recorded shears. In particular, when
one presentation with shear product $P_1$ is followed
by another with product $P_2$ and raw change $Z_1$,
\[
    (P_2^{-1}Z_1P_1)(P_1^{-1}Z_0P_0)=P_2^{-1}(Z_1Z_0)P_0 .
\]
No procedure has to infer a matrix from the effect of a
possibly singular contact table on its columns.

Relation \eqref{rs:carries} is closed under direct sums and
composition. A nonzero entry in a product has a contributing
nonzero summand. The same observation for the two ends of
a contact proves that if both ends are transported by this
relation then the nonnegative price condition on this contact
is preserved. If we use a direct sum over old children, this
proves legality across \emph{different} old children. Inside
a child which now consists of several top parts, legality
of their mutual contacts is a separate conclusion of the
child's repair. These two checks justify recombining the
children in old postorder, even if no current part has the
old support.

\begin{lemma}[Empty-exchange reset]\label{rs:reset}
Fold and peel as in Section~\ref{rs:prepare}, and reset the resulting
forest by the rebuild with $T=\varnothing$, keeping the remaining
positive lengths and the atomic fees after peeling. Comparing
the original forest to the final one, on each side the
multiplicity of every outward price is unchanged. The matrix
$D$ of the reset and its inverse satisfy \eqref{rs:carries}
in the respective directions. In particular, if
$\phi_p(v)=\min_{v_i\ne0}p_i$ with $\phi_p(0)=+\infty$, then
$\phi_q(Dv)=\phi_p(v)$. These statements also hold if the
price-compatible pivot choices in this reset are made with a
different fixed priority. The result can be used separately
on each old top part when the contacts \emph{between} these
parts are temporarily omitted.
\end{lemma}
\begin{proof}
The assertion is immediate on leaves. A folded same-pivot
record gives the same outward map and prices. Peeling
two-axis towers in Section~\ref{rs:prepare} changes the bottom
coordinates, but gives the very same outward prices and
the same outward table and columns at the tops of the towers.
Their outward comparison is the identity. For an internal
record suppose the child comparisons hold and let $D_0$
be their direct sum. Denote the old and new child prices
by $p,\widehat p$, the old pivot by $h$, $p_h=\alpha$,
the positive length by $l$, and the old shear by $S$.
The new test vector in child coordinates is proportional to
\[
                        v=D_0 S e_h .
\]
Indeed an empty bordered test returns the old column and
the next substitution uses the new inverse, giving
\eqref{rs:pull} on the children. Now $\phi_p(S e_h)=\alpha$
because the $h$ entry of $S e_h$ is one and all other
nonzeros have price at least $\alpha$. By induction $\phi_{\widehat p}(v)=\alpha$
on that same side. Choose any $a$ with $\widehat p_a=\alpha$,
$v_a\ne0$, and let $S'$ have column $a$ given by the normalized
truncation \eqref{rs:truncate}. The comparison at the new
outward boundary is
\[
                        D=(S')^{-1}D_0 S.
\]
In column $h$ of $D$ the subtraction by $(S')^{-1}$
eliminates every off-pivot component of $v$ at a price
strictly below $\alpha+2l$. The surviving positions have
new outward price at least $\alpha+l$. For $i\ne h$ we
start instead with $S e_i=e_i$. The next two maps cannot
lower its minimum price in child coordinates and moving
to the outward price can lower it by at most $l$. Thus
\eqref{rs:carries} holds for all columns. Each price
multiset is transformed by lowering the whole list by $l$,
with an additional increase of $2l$ on one axis of the
same side and original price $\alpha$. Hence the resulting
multisets agree. Ordered by price on each side, $D$ is
block lower triangular with square diagonal blocks. Since it
is invertible, each diagonal block is invertible, the inverse
has the same triangularity, and the first nonzero price
level of any column vector is preserved.

This proof also verifies the equality-star convention
directly. On the diagonal block for outward price $\alpha+l$
the row $a$ of $D$ has only its entry $v_a$ in column $h$.
An old nonpivot with this outward price had child price
$\alpha+2l$, too high to have an entry in row $a$ of
$D_0$. Consequently row $h$ of the inverse diagonal block
is $e_a^{\mathsf T}/v_a$. On equality components the
corresponding exterior change $\mathcal L(D^{-1})$ carries
the old pivot line to the new one, acting invertibly on
the quotient and hence on the star. A surviving coefficient
at $\alpha+2l$ can give another entry in \emph{column} $h$
of the same diagonal block. The row assertion avoids
discarding this endpoint. External vectors can be carried
through this reset using the same $D$, including when one
of them is the active source.

For the separate use, first set the contacts between old
top parts equal to zero. Their internal forms and equality
spans are unchanged, and the resulting forest is legal
regardless of the original cross contacts. In the empty
test the selected block is empty, the bordered kernel
vector may be taken with $c=1$, and \eqref{rs:raised} returns
the old column $f$. Thus no pivot choice or normalized
record depends on the omitted entries. In particular this
test may use a zero matrix even when the true internal
forms are nonzero. This simplification applies only to the
test. The full internal tables still come from the true raw
matrix. For two different old parts $A,B$, the omitted
rectangle $C_{AB}$ must later be read as
$D_A C_{AB}D_B^{\mathsf T}$ by \eqref{rs:pull}, with the
actual comparisons on those parts.
\end{proof}

\paragraph{Movement in several disjoint regions.}
We will sometimes move on the direct sum of several
separate old regions, omitting all mutual contacts while
deciding the motion. Current parts lie in these regions.
One source vector is supplied, equal to the given local
source in each region. Its support lies entirely on one side,
and the source has the opposite side. Both choices of side
are allowed. In Theorem~\ref{dc:motion} the parity and
orthogonality arguments use only this monochromatic support.
In Section~\ref{dc:scan} a source signal can be scanned on its
whole support in a single pass over all axes. No other
issue changes its rule. In the numerical contact table keep
the source as a separate row with $n$ places in either
case. All other nonzero contacts still meet one of the
$m$ row axes. We display the source vector as a column $c$,
so the corresponding row is $c^{\mathsf T}$. Reversing
the alternating order of the source negates that vector
and has no effect on the price tests.

The transformation in such a motion preserves the regions.
Indeed the equality signal from any issued direction
inside a region is supported there. A merge arises only
from a nonzero contact test, and no group initially crosses
a region. The only signal that can start simultaneously in
different regions is the source itself, which initializes
the parts separately. Equivalently, in a cofactor with one
axis left, the source pairs in the region of that axis.
All other regions contribute only independent scalar
factors. A region without a source component stays dark.
This also shows that a single source at a common price
can be used in place of separate source columns for the
individual regions. A global stop can interrupt a local
movement before its local deadline. The proof of
Theorem~\ref{dc:motion} applies to this shortened jump as
well. In particular it still forbids movement in an isolated
dark portion. Meanwhile the full table, including omitted
mutual contacts, may be transported with the very same
changes of coordinates. Inside each region its restriction
is unaffected by any omission outside it.

\begin{lemma}[Delayed price loss]\label{rs:delaybound}
Use an initial price vector $p$, numbers $d_i$ with
$0\le d_i\le T$, a full alternating table $K$ and a source
column $c$. In these coordinates assume
\begin{equation}\label{rs:delayinput}
 \begin{aligned}
      c_i\ne0&\ \Longrightarrow\ p_i\ge\alpha+d_i,\\
      K_{ij}\ne0,\ d_i\ne d_j
                  &\ \Longrightarrow\ p_i+p_j\ge |d_i-d_j|.
 \end{aligned}
\end{equation}
Suppose that after a comparison
$D_0:p\longrightarrow q(0)$ preserving each delay class,
a legal single-source motion of duration $T$ starts from
$D_0 K D_0^{\mathsf T},D_0c$, with source price $-\alpha$.
Every initial part has constant delay. Let $F_t$ include
$D_0$ and the changes up to elapsed time $t$. Then
\begin{align}
       (F_t)_{ix}\ne0&\ \Longrightarrow
                 q_i(t)\ge p_x-\max(0,t-d_x),\label{rs:lag}\\
       (F_T c)_i\ne0&\ \Longrightarrow\ q_i(T)\ge\alpha+T .
                 \label{rs:sourcebound}
\end{align}
For each atomic axis $x$ write $\Lambda_x$ for the sum of
the positive ancestor lengths on its stack and $\pi_x$ for
its fee below all those ancestors. Between entry and exit
of the motion, on the same physical address,
\begin{equation}\label{rs:spent}
 |\pi_x^{\mathrm{out}}-\pi_x^{\mathrm{in}}|+\Lambda_x^{\mathrm{out}}
                  \le\Lambda_x^{\mathrm{in}}+T-d_x .
\end{equation}
These conclusions allow empty-exchange resets confined to
the initial parts at entry and to current parts at exit.
The input to \eqref{rs:spent} is the actual forest supplied
for the motion, before any such entry reset. The comparison
$D_0$ alone makes no assertion about earlier stacks.
\end{lemma}
\begin{proof}
Induct on the jumps of Theorem~\ref{dc:motion}, including their
coordinate changes. In addition to \eqref{rs:lag}, maintain
that the axes with each fixed $d>t$ are a union of current
parts, still in their initial state, and that no row or
column of $F_t$ mixes that set with its complement.
At the start these claims follow from the hypotheses,
including the comparison property. If there is a reset
at entry take its result as the initial state, using
Lemma~\ref{rs:reset} for the comparison.

At time $t$ let $U=\{i:d_i>t\}$. A nonzero source entry
at $i\in U$ comes from some $x$ with $d_x=d_i$, so
$q_i(t)-\alpha-t\ge d_i-t>0$. For $i\in U,j\notin U$
a nonzero contact has a nonzero contribution
$(F_t)_{ix}K_{xy}(F_t)_{jy}$ with $d_x=d_i$, $d_y\le t$.
Here the decision table really has the indicated entry
of $F_t K F_t^{\mathsf T}$. The two axes belong to different
parts, and at an opening the saved internal block is restored,
as in \eqref{rs:whole}. In fact this argument needs agreement
only across the split into pending and already released
axes. Thus
\[
 q_i(t)+q_j(t)\ge p_x+p_y-(t-d_y)
              \ge d_x-d_y-(t-d_y)=d_i-t>0.
\]
There is no equality contact between $U$ and its outside
including the source. Every allowed choice in $U$ has even
size. A cofactor leaving an axis in $U$ would have to
pair an odd number there. Hence all its equality
coefficients vanish. The equality resolution is dark on
$U$, even if several delayed classes in $U$ have tight mutual
contacts. This proves immobility there during the whole
next jump of length $l$, including the case $t<d_i<t+l$.
Neither the new shear nor any simultaneous opening acts
on $U$ or adds a coordinate from $U$ to one outside it.
In particular the change of coordinates is the identity
on each pending class, with zero blocks to and from the
complement. At the new time the classes still pending
are a subcollection of these same classes.

For the already movable columns $x$ with $d_x\le t$, a
minimum supported price falls by at most $l$ by
Theorem~\ref{dc:motion}. In detail, the pivot additions
before movement mix only equal prices. The price speeds are
bounded below by $-1$, and the inverse shear on opening
adds coefficients from lower to equal or higher prices.
Hence \eqref{rs:lag} holds at the endpoint. The assertion
for $d_x>t$ follows from immobility, and the extra invariant
holds for every $d>t+l$. This completes the induction.
Equation \eqref{rs:sourcebound} is the terminal source
inequality. An exit reset preserves both bounds by
Lemma~\ref{rs:reset}.

For \eqref{rs:spent}, consider first a jump of length $l$.
A new frame adds $l$ to the stack and leaves the fee
unchanged. On extending an old positive top in place the
same conclusion holds. On shortening it the fee also stays
fixed, and popping at zero removes no further length.
At a flat part kept flat the two prices can move by at
most $l$ each, with zero length charge. A dark part incurs
neither charge. These are all cases in Section~\ref{dc:make}.
Thus $|\pi'_x-\pi_x|+\Lambda'_x-\Lambda_x$ is at most $l$,
and is at most zero for $d_x>t$. Only jumps starting at
$t\ge d_x$ need be counted, of total duration at most
$T-d_x$. Folding leaves both quantities fixed. Peeling a
binary frame moves each fee by the removed length in
absolute value, and the empty turn itself leaves the fees
and lengths fixed. Summing and using the triangle inequality
proves \eqref{rs:spent}, also when $T=0$.
\end{proof}
\subsection{One source for an entire same-pivot interval}\label{rs:chainsec}

It would be expensive to move from scratch at every old
formation, even in a part with few rows. An interval can
contain many column pairs that entered at different times.
We shall insert them all at the beginning. A rank-two
correction makes this equivalent for the purpose of the
price invariant, without requiring the new motion to
reproduce any of the intervening old partitions.

\begin{lemma}[Repair of an old interval]\label{rs:chain}
Let $X_1,\ldots,X_b$ be successive records of a chain in
old postorder, $b\ge1$, with common pivot $h$. At the bottom
of the interval suppose that all old children newly involved
at any of the records have already been repaired, with
\eqref{rs:carries} and \eqref{rs:pull} at their respective
outlets. There is a single motion of duration
$T=\sum_{\nu=1}^b l_\nu$, where $l_\nu$ are the old lengths,
after which the full interval is repaired. The output has
\eqref{rs:carries} and \eqref{rs:pull} relative to the old
outlet of $X_b$. On each axis the new sum of positive lengths
is no larger than the old one, assuming this was true in the
children. More precisely, if $\pi_x^+$ denotes the initial
fee \emph{after} \eqref{rs:raise}, the stronger allowance
\begin{equation}\label{rs:chainpay}
 |\pi_x^{\mathrm{new}}-\pi_x^+|+\Lambda_x^{\mathrm{new}}
                         \le\Lambda_x^{\mathrm{old}}
\end{equation}
is inherited from the children. Here the old and new path
sums are measured up to the outlet being compared.
\end{lemma}
\begin{proof}
For $\nu=1$ take all children of the first record, and
for $\nu>1$ take those of $X_\nu$ other than the previous
record. This gives disjoint old children, each participating
from one definite record on. On their old output coordinates
write $K$ for the full table before the chain, $p$ for the
prices, and set
\[
 t_\nu=\sum_{\mu<\nu} l_\mu,\qquad
 d_x=t_\nu\ \ (x\in X_\nu\setminus X_{\nu-1}),\qquad
 X_0=\varnothing,\qquad \alpha=p_h .
\]
Thus $d_h=0$. Extend each old shear
$S_\nu=I+u_\nu e_h^{\mathsf T}$ by the identity outside
$X_\nu$. Since $u_\nu(h)=0$, their product $S$ replaces
the single column $h$ by
$c=e_h+\sum_\nu u_\nu$. In particular every two
off-diagonal factors multiply to zero, so the product of
the inverse shears before formation $\nu$ is
$I-(\sum_{\mu<\nu}u_\mu)e_h^{\mathsf T}$. On a pair $x,y$
with $x$ on the side of $h$ and $y$ opposite, the contact
at that time is
\[
                 K_{xy}-\sum_{\mu<\nu}u_\mu(x)K_{hy}.
\]
This formula refers to the full table. When the axes are
in distinct children of the record being formed, it is
also the actual contact tested there. The price just before formation at
$\nu$ is $\alpha+t_\nu$ at $h$ and $p_x-(t_\nu-d_x)$ at
a participating $x\ne h$. Thus
\begin{equation}\label{rs:chargec}
 \begin{aligned}
 u_\nu(x)\ne0
       &\ \Longrightarrow\ \sigma_x=\sigma_h,\quad
          d_x\le t_\nu,\quad p_x\ge\alpha+2t_\nu-d_x,\\
 c_x\ne0
       &\ \Longrightarrow\ \sigma_x=\sigma_h,\quad
                          p_x\ge\alpha+d_x.
 \end{aligned}
\end{equation}
For the second assertion a nonzero sum at $x\ne h$ has some
nonzero summand, and the coordinate $h$ is one. Write
\begin{equation}\label{rs:adjust}
  \beta_y=[d_y>0]K_{hy},\qquad
  \widetilde K=K-c\beta^{\mathsf T}+\beta c^{\mathsf T}.
\end{equation}
The pivot row is fixed by all preceding inverse shears,
and an axis on the opposite side is also fixed. When $y$
first enters at $d_y>0$ the nonzero entry $K_{hy}$
must therefore satisfy
\begin{equation}\label{rs:chargeb}
      \beta_y\ne0\quad\Longrightarrow\quad
      \sigma_y=-\sigma_h,\qquad p_y\ge-\alpha-d_y.
\end{equation}
We claim that across \emph{different old children}
\begin{equation}\label{rs:delaycross}
            \widetilde K_{xy}\ne0
           \quad\Longrightarrow\quad p_x+p_y\ge |d_x-d_y| .
\end{equation}
Inside one child we claim the lower bound zero on the
price sum for any nonzero entry of the correction
$\widetilde K-K$. No such assumption on $K$ inside that
child is made.

To prove both assertions, take $x$ on the side of $h$ and
$y$ on the opposite side, by alternation and bipartiteness.
For $d_x=d_y$ the individual correction has the asserted
bound by \eqref{rs:chargec} and \eqref{rs:chargeb}. In
different children any nonzero original entry has that
bound as well, by legality when they first occur together.
For $d_x>d_y$ the old entry is unchanged up to the entrance
of $x$ since the shear never acts on $y$ and did not yet
act on $x$. If nonzero at this time it has
$p_x+p_y\ge d_x-d_y$, because $y\ne h$ has lost $d_x-d_y$
in price. A nonzero correction satisfies this inequality
on its own by the same two estimates.

For $d_x<d_y$, the entry with $x=h$ vanishes after adjustment.
For $x\ne h$, let $d_y=t_\nu$. Now
\[
 \widetilde K_{xy}
   =\left(K_{xy}-\sum_{\mu<\nu}u_\mu(x)K_{hy}\right)
                    -\sum_{\mu\ge\nu}u_\mu(x)\beta_y .
\]
The parentheses give the old contact just before formation
at $\nu$. If nonzero then $p_x-(t_\nu-d_x)+p_y\ge0$.
A nonzero term in the suffix gives
$p_x+p_y\ge2t_\mu-d_x-d_y\ge d_y-d_x$.
This proves \eqref{rs:delaycross}. In this last case the
bound need only hold for the \emph{adjusted} entry. In
particular there is no separate delay bound for the
unadjusted pair of factors $c_x,\beta_y$ when $y$ enters later.

Let $D_0$ be the direct sum of the child comparisons. Form the
full table $D_0\widetilde K D_0^{\mathsf T}$ and the source
$D_0c$, with price $-\alpha$. Within an old child the
original table after transport is exactly its repaired table
by hypothesis. The extra correction there has nonnegative
price sum at its nonzeros by the preceding calculation and
\eqref{rs:carries}. It is legal across separate current
parts and can be absorbed inside current parts by
\eqref{rs:down}. Across old children use
\eqref{rs:delaycross} directly. Since $d$ is constant on
each old child, \eqref{rs:chargec} and \eqref{rs:delaycross}
are precisely the hypotheses \eqref{rs:delayinput}. The
source is monochromatic and all parts have their old
internal parity condition, though different parts need not
have the same parity. Run the single-source motion for time
$T$. Ordinary current parts that change into multiple parts
at an opening use the corrected internal data. The delays
are used only in the proof, so this is one run from fixed
input, with no intermediate release commands.

Put $F=F_T$ in Lemma~\ref{rs:delaybound}. The final source
inequality and the estimates for $\beta$ give
\[
         \phi_{q(T)}(Fc)\ge\alpha+T,\qquad
         \phi_{q(T)}(F\beta)\ge-\alpha-T.
\]
For the second inequality a contribution from $y$ with
$\beta_y\ne0$ has price at least
$p_y-(T-d_y)\ge-\alpha-T$. The bound includes $F\beta=0$.
On dropping the source, the following change in the full
table is therefore legal.
\begin{equation}\label{rs:unadjust}
  F\widetilde K F^{\mathsf T}
       +(Fc)(F\beta)^{\mathsf T}-(F\beta)(Fc)^{\mathsf T}
                     =FKF^{\mathsf T}.
\end{equation}
Indeed $F$ preserves sides, so the added alternating form
is bipartite, and either nonzero product has a nonnegative
price sum by the two displayed bounds. Within each new top
part again use \eqref{rs:down}. This
calculation removes the temporary perturbation on every
entry, including the internal blocks.

At the old outlet, the table was $S^{-1}KS^{-\mathsf T}$
and the prices were $\alpha+T$ on $h$ and $p_x-(T-d_x)$
elsewhere. The new comparison is $D=FS$. Column $h$ is
$Fc$ and all other columns are those of $F$. Equations
\eqref{rs:lag} and \eqref{rs:sourcebound} thus give
\eqref{rs:carries}. The table identity follows from
\eqref{rs:unadjust}, and \eqref{rs:pull} follows from the
same identity for the children and the sequence of
coordinate changes, with $S$ undoing the final old interval.
The length removed from the path of $x$ was exactly
$T-d_x$. At the old entrance, the right side of
\eqref{rs:chainpay} restricted to the child of $x$ is
therefore $\Lambda_x^{\mathrm{old}}-(T-d_x)$.
Add that child's inequality to \eqref{rs:spent} and use the
triangle inequality at the intermediate fee. This proves
\eqref{rs:chainpay} at the outlet. For the length bound
alone simply drop the fee term in \eqref{rs:spent}.
The proof uses the full price
condition on nonzero entries of the correction inside
an old child, and makes no assertion that its scalar response
is unchanged during the motion. All calculations apply in
characteristic two.
\end{proof}
\subsection{The solver for bounded components}\label{rs:blocksec}

This solver is shared by the upper and middle bands. It
receives a complete old atomic rectangle, the old leaf fees,
heads and partner indices, the new leaf fees of
\eqref{rs:raise}, and the old forest already in the
half-open representation. Use the broad file from an empty
reset, with the cuts made for that reset by the old row-set
and pivot-side rule, without prescribed extra cuts. Each record
is supported on whole real pairs. The addresses of the singleton
gates are kept separately. Every top component containing a
changed price is known to have at most $H$ row axes. There
may be arbitrarily many columns in such a component. We
first describe one component and then the assembly, including
the costs of importing and exporting its data.

\begin{lemma}\label{rs:piece}
A component with $a$ rows and $b$ total axes can be repaired
in $\widetilde O((b+1)(a+1)^3)$ work. The output consists of a
compact list of the new records, the new atomic prices and
an invertible two-by-two operator in each real pair. It gives
a comparison \eqref{rs:carries} on the entire component, has
\eqref{rs:pull} on the full table, and does not increase the
sum of positive lengths on any one axis. In fact it
satisfies \eqref{rs:chainpay}.
\end{lemma}
\begin{proof}
A flat pair needs only the fee update. Its comparison
is the identity, both path sums are zero and the new
sum of fees is correct by \eqref{rs:raise}. For a broad component
we have $a\ge1$ by Lemma~\ref{rs:compress}. Use local indices
with rows first. The restriction to a component of the old
atomic table is denoted by $K_*$. This is computed in raw
coordinates. Extracting an apparently corresponding submatrix
after applying a proper ancestor's pivot could change even
an entry with both ends in the component.

\emph{Order of the local jobs.}
Take the old intervals in postorder. There are at most $4a+2$
after grouping equal row sets and pivot sides. An axis can
belong to a given interval from its first appearance until the
end of that interval. The interval provides one summed column
by looking up the unique possible nonzero displacement in its
sparse array. Indeed for a nonpivot in the half-open representation,
after first joining, a price difference falls by twice the
successive lengths. It can lie in the window of only one
record. This remains true when intervals have redundant cuts.
The number bound requires some care. The inherited cuts
refer to the list \emph{before} the empty reset. The pivot
can have changed and successive records might now admit
a coarser cut. The reset preserves every broad support
and every side, and therefore preserves the containment
of the component and its row count. Restrict the old
list to that component. No record outside it separates
two of its records. The old rule applied to that restriction
gave at most $4a+2$ intervals by Lemma~\ref{rs:compress}
with empty selected set, and the new pivot is constant
on each of them. This proves the bound also for the
inherited subdivision. It would not follow for arbitrary
extra cuts. An empty reset can always form its own cuts
by Section~\ref{rs:prepare}.
A virtual cut is absent during the repair.

Keep two different histories. The immutable one consists
of the old intervals, membership and fee-prefix data, and
$K_*$. In the evolving history maintain a current normalized
forest, current atomic fees and the accumulated change $Z$ on
the raw pairs. Initially the latter forest has no records,
the fees are the increased fees, and $Z=I$. The initial
comparison is the identity with nondecreasing prices.
Both ends were raised together. Their new sum is the
required pair fee, and the even support still spans the
flat pair star.
After processing any prefix, regard the old records in this
prefix as an unfinished forest with the other leaves still
flat. In each of its top parts the maintained forest refines
this part, in the sense that its new top parts are contained
there. It has a comparison to the old endpoint there and
all internal contacts required by this comparison. We do
not require price legality between two different old parts
whose old common ancestor has not yet been repaired.

\emph{Constructing one job.}
Let $P$ be the product of the shears of the completed old
prefix, and $Q$ the product of shears of the current normalized
list. All matrices in this paragraph are in the same
$b$ addresses. First compute
\[
                              L=P^{-1}K_*P^{-\mathsf T}.
\]
For the pending old interval get the old group identifier
of every axis \emph{after} this interval from
\eqref{rs:refill}. In $L$ replace entries between different
such identifiers by zero. The group formed by this interval
is its last support $Y$. Within $Y$ the masked table is
precisely the entrance table $K$ of Lemma~\ref{rs:chain}.
Elsewhere the masked table is the direct sum of the old
inside tables in the unchanged old parts. The group scan
uses only a single head comparison per cell.

The sum of the lengths of the interval and the price of the
pivot at entry are read by prefix differences and lookup.
Prepare $c$ from the accumulated column. Prepare $\beta$
using the pivot row of this masked table and testing absence
from the \emph{first} support. Indeed an axis in $Y$ has
positive delay exactly when it is absent there, since
lengths are positive. Outside $Y$ the pivot row has just
been masked out. Form \eqref{rs:adjust} on the entire local
rectangle. On the new pair of data, table and source, apply
successively
\begin{equation}\label{rs:sparsepass}
                          P,\qquad Z,\qquad Q^{-1}
\end{equation}
by congruence and by ordinary left action respectively.
Their combined action is the child comparison $D_0$ of
\eqref{rs:pull} over all the current old parts. This
constructs the required adjusted full input, including the
child-internal entries. Use the current heads and prices
given by the new list. Only the entries between different
current heads are exposed to the current equality scan.

The trial is over the full local width. The components
outside $Y$ have zero source and no contact to $Y$ in
its decision table, so stay dark. For the delayed-price
argument there one may give every axis outside $Y$ delay
$T$ and use \eqref{rs:delayinput} on this direct sum.
On $Y$ the computation meets all hypotheses of
Lemma~\ref{rs:chain}. On termination remove the source,
extract the resulting list of records and prices, and
compose any two-axis changes into $Z$. These changes are on real
pairs, so each preserves the side, the label of the pair
and its two-axis wedge. Apply the
empty-exchange normalization to the extracted list.
The order of a possible normalization and the accounting
for \eqref{rs:unadjust} can be justified without storing
an additional full matrix. The empty test of
Lemma~\ref{rs:odd} is independent of all contact entries.
Its pivot choices, normalized shears and prices use only
the records, the current prices and the fixed priorities.
The term added back by \eqref{rs:unadjust} is legal under
that comparison by Lemma~\ref{rs:reset}, and changes none
of these fields. The record-only computation can thus use
the empty selected list and a zero test matrix.

In more detail let $Q_1,Z_1$ be the outgoing list product
and pair operator after this step. Its true full table
within the new old parts is the corresponding restriction of
\begin{equation}\label{rs:realagain}
              Q_1^{-1}Z_1 K_* Z_1^{\mathsf T} Q_1^{-\mathsf T}.
\end{equation}
This is \eqref{rs:unadjust} expressed by the comparison
in \eqref{rs:pull}, since all operators used up to this
point preserve these parts. Off those parts \eqref{rs:realagain}
is the transported original table. Thus the next job,
starting at $K_*$, already has the perturbation removed.
There is no need to infer the transformation of a pair of
test vectors from a transported form. If explicitly wanted,
the vectors on the right of \eqref{rs:unadjust} are given
by applying $Q_1^{-1}Z_1 P$ to the old $c$ and $\beta$.
Here $P$ excludes this interval itself, because these two
columns were taken at its entrance. The same reasoning
proves the prefix invariant. For the stronger bound
\eqref{rs:chainpay} start with equality on flat pairs.
On $Y$ apply Lemma~\ref{rs:chain} and outside $Y$ there
is no motion. An empty reset spends at most the removed
lengths in changed fees by \eqref{rs:spent} at duration
zero. This gives the induction on every axis. At the end the old part is the entire component.

\emph{Cost of one job.}
To implement a full pass, write each of its elementary
operators with rows
$r_i e_i^{\mathsf T}+s_i e_{j(i)}^{\mathsf T}$.
A shear has $r_i=1$, common $j(i)$ and $s_i$ equal to
the signed displacement, a pair operation has its mate
as $j(i)$. Read a matrix entry by one row lookup with
the appropriate sign, returning zero if both endpoints
are column axes. For the updated entry $(i,k)$ use
\[
 r_i r_k L_{ik}+s_i r_k L_{j(i)k}
       +r_i s_k L_{i j(k)}+s_i s_k L_{j(i)j(k)}
\]
with all four reads from the same old rectangle, and
$r_i x_i+s_i x_{j(i)}$ for a carried column $x$.
These formulas also define the inverse shear with the
displacement negated. For a postorder product use reverse
order when applying the product, and forward order with
the negative displacements for its inverse. Thus a pass
over one interval operator is $O((a+1)b)$, including its
column. A fixed number of passes over both lists, each
of $O(a+1)$ intervals, gives $O((a+1)^2 b)$ in total.
Constructing the rank-two adjustment uses two field
products and two additions per rectangular position,
besides the initial pivot and membership lookups.
Maintain the coefficients of $Z$ with the mate index
$j=j(i)$ fixed. If a further pair change has row
$(u_i,v_i)$ in order $i,j$, the new row in that order is
\[
        (u_i r_i+v_i s_j,\ u_i s_i+v_i r_j).
\]
This costs $O(b+1)$ for all rows and allows every later
pass to use only the current two coefficients.

We justify inductively the file sizes at the start of
each job. There are no records in the first job's
evolving file. Assume at most $10b$ records and at most
$4a+2$ intervals in that file. These bounds are for the
whole width $b$, even when repair of the prefix has split
the old component. The height of any one stack is at most
the number of its records.

The actual motion is the long experiment of Theorem~\ref{dc:wide}
on the compact current list, with the adjusted rectangle just
constructed. It retains every entry inside each old group
but has zero entries between those groups. Locally use $K=20(a+1)$ and $N=U=20(b+1)$,
no test rows, and the window $\lfloor\sqrt K\rfloor$.
Indeed the current width is $b$, the row count is $a$,
the current list has at most $10b$ records after extraction
and at most $4a+2$ intervals. Its mass $M_0$ in Section~\ref{arx:old}
is at most $10b\le10U$. By \eqref{arx:extent} its scalar
extent is at most $b(4a+3)+10b\le10000UK$. There is at
most one nonzero displacement per axis in each interval,
thus at most $4a+2\le16K$ per axis. The sampled heights
and the preceding-boundary
tests hold by \eqref{rs:refill}. The fixed order is
supplied by the preceding normalization, with arbitrary
initial order on the flat pairs. The launch rectangle
has $a+1$ rows and $b+1$ columns before padding, counting
the source. Since $a\le b$, these are admissible dimensions
in Section~\ref{dc:transfer}. The table of physical entries
is the full table \emph{after} adjustment and transport,
without clearing any diagonal owner block inside a region.
It is only at the scan and the duration tests that the
motion excludes pairs in one current part. This verifies
the input conditions of the long experiment. With any fixed numerical slack
$0<\eta\le1/2$ its cost and archive extraction cost are at
most
$\widetilde O((b+1)(a+1)^{3/2+\eta})
 \subseteq\widetilde O((b+1)(a+1)^2)$.

To close the size induction, the number of jumps is
$O((b+1)(a+1))$ by Proposition~\ref{dc:count}, so even
an unfolded stack height has logarithm $O(\log(b+2))$.
Since the entering file had no binary records, one motion
leaves $O(b)$ binary records after folding, by the growing
group argument in Section~\ref{rs:prepare}. More explicitly,
a new binary support is an entire real pair. It stays hot
until absorbed into a larger support and cannot split.
While its size stays two its pivot is retained, so all
its new records fold into one. Thus in \eqref{rs:scancost}
the binary term is $O(b)$, and after peeling the broad
records number at most $4b$. The old side-change rule
still holds by the preservation argument preceding
Proposition~\ref{dc:count}. Form new cuts with empty
selection, obtaining at most $4a+2$ by
Lemma~\ref{rs:compress}. The empty turn preserves the
record count, makes the coefficients half-open and
supplies the next fixed order. This proves both size
bounds and the ready state for the next job.

The weaker charge $\widetilde O((b+1)(a+1)^2)$ covers
the reset too. The reader and preparation use
$\widetilde O((b+1)(a+1))$ by the bounds just proved.
The old and new sweeps may apply at most $4a+2$
interval operations to each of $O(a+1)$ columns of length
$b$. All odd tests have empty selection. Thus direct
substitution suffices, or the panel routine of
Theorem~\ref{rs:rebuild} with $0<\delta\le1/2$ fits the
same bound. No new contact archive is needed in this
reset. The next job constructs its full input afresh.
Copy the record fields, interval arrays, fees and ranks
by scalar operations of total size $O((b+1)(a+1))$.
By Proposition~\ref{arx:install} the permanent read
surcharge needed for a movement is $O(\log(b+2))$.
By Section~\ref{op:reserve} these copies and stacks use
the maximum of the incoming and new permanent surcharges,
and a temporary table's charge ends with its output copy.
Hence a common logarithmic allowance covers every job.
No earlier suspended stack reader is replayed through a
later file. There are $O(a+1)$
jobs. This proves the claimed cost independently of the
durations of the old intervals.
\end{proof}

\begin{proposition}[Disjoint component pass]\label{rs:components}
Use $n$ for the total width and $m$ for the number of rows.
Given the normalized old files, the updated uncontracted
table, fees and normalized postorder file are computed in
\begin{equation}\label{rs:componentcost}
     \widetilde O\!\left((n+1)(m+1)+(n+1)(H+1)^3\right).
\end{equation}
Here the first term includes all the old and new address
translations. Rebuilding contacts from the result, if
required, takes the separate panel cost in
Lemma~\ref{rs:panels}. The resulting file has at most
$10n$ records and $6m$ intervals and satisfies
\eqref{rs:chainpay} axis by axis.
\end{proposition}
\begin{proof}
Sweep the old intervals in postorder. The top owner of an
interval is the present head at the final forest boundary
of its pivot. All intervals of one broad top part are
consecutive in this traversal, since the file is a
concatenation of the postorder lists of the roots. Every
interval belongs to exactly one such top part. Accept an
index only if its owner differs from the previous one, or
it is the first index. At an accepted index find the maximal
consecutive run of this owner and mark the axes having this
top owner. List those axes in row-first order and tabulate
their positions and inverse positions by the two stable
scans of Theorem~\ref{rs:rebuild}. The number $a$ of
retained rows is the test against $H$, and $b$ is the
number of retained axes. A flat real pair at the top has no record
in the file. Its increased fees and the identity pair
operator are already supplied at initialization.

If $a>H$, keep the old file slice and the identity
pair operator. By hypothesis no fee changed there, and
Section~\ref{rs:pages} describes the actual scalar copying of the
slice. Otherwise use the local numbering to extract
the slice, its head, mate and old and increased fee
tables, and the restriction of the raw rectangle. A
component contains both ends of each of its real pairs.
In particular the two endpoint tables can be restricted
without using any outside identifiers. Apply
Lemma~\ref{rs:piece} even if no price happened to change
in this small component. Translate its output back to
global addresses. For this translation axes outside the
component have no preimage, so use precisely the missing-axis
rule of Section~\ref{rs:pages}. Write the resulting fees and two
coefficients and mate address of each row of the pair
operator on the marked positions. Leave the other positions
as they were.

Concatenate the individual postorder outputs. For instance
record the prefix sums of emitted record counts and
interval counts at the old indices. The old bucket of a
new record or interval is the first one whose ending sum
exceeds its index, with empty buckets skipped automatically.
Subtract the preceding total for the local index. Use the
same offset for the entry and contribution indices in the
translated slice and add the interval offsets to its record
headers. This constructs the full arrays by individual
reads and writes, or by fixed-cost reads in a once copied
slice after a directory lookup. The new lengths, packets
and prices restrict on the marked axes to exactly the local
outputs. Since different components are disjoint, the
recording rules do not interfere. The priority tests also
hold on the concatenation. More explicitly, stable
partition by \eqref{rs:late} at a record outside a component
treats all its axes identically. Its initial row-first list
in that component has the restricted global order. At an
internal record the relevant extents and preference bits
and every comparison between participating axes therefore
agree with the local computation. An unchanged slice
inherits the tests from its old relative order, and the
same reasoning applies after compacting the address list
by the induced permutation.

Apply the direct sum of the returned two-by-two operators
to the global \emph{raw} rectangle. This takes
$O((n+1)(m+1))$ by the four-entry formula above, and
includes every entry between different components. Since
the full outward table is given by \eqref{rs:whole}, all
these entries, when needed at the outer boundary, have
received the comparison on both ends by \eqref{rs:pull}.
Within an old component the repair established legality
itself. Between old components any initially legal price
sum is preserved by \eqref{rs:carries}. Thus at an actual
root all external contacts are legal again, including those
to units on which the comparison is the identity. At an
intermediate cut this argument gives the same conclusion
for every required pair of old siblings. Other contacts are
carried on the unmasked table until their turn for repair.

There are $O(m+1)$ old intervals. Even a separate $O(n+1)$
scan for each, including those not accepted, costs
$O((n+1)(m+1))$. The locality bounds above give at most
$10b$ individual records and $4a+2$ intervals per
nontrivial component on output, and the analogous bounds
on input. The nontrivial old components have $a\ge1$, so
over the accepted components
\[
    \sum a\le m,\qquad
    \sum b\le n,\qquad
    \sum(4a+2)\le6m .
\]
These inequalities give the two file bounds. In particular
the output may keep its separate subdivisions. It need
not satisfy a fresh $4m+2$ bound until it is subdivided
again. A record contributes to a path precisely when
its translated mask contains the axis, and only one
component can contribute there. Hence \eqref{rs:chainpay}
also holds globally. A component's input and output
translations, with local width $b$ on input to the solver
and global width $n$ on the return, cost at most
\[
 \widetilde O\big((b+1)(m+1)+(n+1)(a+1)\big).
\]
Indeed the local rectangular copy uses $ab$ cells,
the scalar slices have $O(b)$ headers and
$O((n+1)(a+1))$ fields by Section~\ref{rs:pages}, and
the scans for marking and undoing the local numbering
use $O(n+1)$ work. This estimate covers the direct copy
of a large unchanged component too. Summing gives
$\widetilde O((n+1)(m+1))$ even for full-width outputs. The local
computations cost at most
$\widetilde O(\sum_{a\le H}(b+1)(a+1)^3)$,
which is $\widetilde O((n+1)(H+1)^3)$ by disjointness.
This proves \eqref{rs:componentcost} without an uncharged
operation on a vector of external contacts.
\end{proof}
\subsection{The two observation procedures}\label{rs:repairsec}

For an axis $i$ in a real forest, a part $Y$ on its path
has \emph{outside length} equal to the sum of the lengths of
its proper positive ancestors. This is the length paid to
expose $Y$ as a top part. The length of $Y$ itself is
excluded. This convention matters when the first branch
meeting a cutoff has very large length.

\begin{theorem}[Observation after a real return]\label{rs:repair}
Start in a real stationary dictionary of the sizes of
Section~\ref{rs:interface}, with the true raw rectangle
and the stack access of Section~\ref{rs:prepare}. As at
a real restart, assume that the number of records after
folding is $\widetilde O(N)$ and the height of every stack
before folding is polynomial in $N$. Fix the observed
label mask and use the applicable one of the following
certificates.
\begin{enumerate}
\item In the upper band each affected real pair is in a
current top part of at most $u^4+2$ rows.
\item In the middle band an endpoint of every changed
pair belongs to an old part on its path with at most
$H=4u^4+2$ rows and outside length at most $T=8u^2$.
Here the old forest is the real one at observation, after
any required restoration.
\end{enumerate}
In either case a legal stationary dictionary with the
same real basis and residual units and the new fees is
obtained in
\begin{equation}\label{rs:repairbill}
                       \widetilde O(N u^{16}M^\delta).
\end{equation}
Moreover the sum of positive lengths on each path is no
larger than before observation. More precisely, after charging
the increment in \eqref{rs:raise}, any additional absolute
change of an atomic fee is paid by the decrease of that
path sum. The output has the same stack access and size
bounds.
\end{theorem}
\begin{proof}
The input bounds hold at an ordinary restart by
Section~\ref{rs:prepare}, and at a real return by
Theorem~\ref{rs:return}. Even a single long motion from a
fresh ordinary list satisfies the corresponding folded
bound by Section~\ref{rs:prepare}. Numerical lengths can
be arbitrarily large.

In the upper band first run the empty-exchange reset
of Lemma~\ref{rs:reset} with the original marks. This
provides the half-open columns required by the component
pass, without invalidating the saved owner classes. Then
apply \eqref{rs:raise} and Proposition~\ref{rs:components}
at the top, followed by reconstructing the contacts and ranks. The certificate is
obtained at the time of the owner test in
Section~\ref{band:retries}.
The threshold there is $u^4$. Across an intervening tie
the equivalence of top memberships persists, and the count
at a retained positive branch changes by the difference of
the signs of its pivots by \eqref{rs:formation}. A flat pair
has at most two rows. This proves the stated $u^4+2$ bound,
including the private trial labels.

For the middle band assume the stated certificate.
Section~\ref{rs:defer} and Theorem~\ref{rs:return} supply it
from the cut and the return, before invoking any observation.
It is a statement
about the transported \emph{old} exposure mask. The
top parts now need not be small. To reduce to
Proposition~\ref{rs:components} we use a descent, one
component pass at the bottom, and an ascent with one motion
at each saved level. We give the details of this procedure.

\paragraph{Descent.}
Each axis has budget $T$. Execute $T$ rounds, each consisting
of one pass for column pivots, then one pass for row pivots.
A pass uses the groups just before the pass. In every group
whose head is on this pass's side, if the top is positive and
its length does not exceed the remaining budget, pop this
one top and subtract its length from the budget on every
axis in the group. The other groups do nothing. At an opening
with old pivot $h$ and length $l$, restore the old child head
at each axis from the popped cell, subtract $l$ at $h$ and
add $l$ at the others to recover the child prices. Every
current group has a common remaining budget by induction.
One test at its current head therefore suffices to decide
the pop at any of its positions.

Let $g(i)$ denote the head of the group of $i$ before a
pass and $P_i$ its price before that pass. Save the two
arrays $g,P$ in a new slot, numbered from $0$ through
$2T-1$. The current source used in other searches is not
used here. Let $l_i$ be the length popped at $i$, zero
if none. The map on the current full table is congruence by
a direct sum $S$ of the old shears just opened, with identity
on unaffected groups. At an axis $i$ the row of $S$ is
$e_i^{\mathsf T}+\nu_i e_{g(i)}^{\mathsf T}$, with $\nu_i$
the popped off-diagonal coefficient and zero if no pop.
Keep one column per descent pass. Multiply all previously
saved columns by $S$ and append
\begin{equation}\label{rs:signal}
                    c_i=[l_i>0]\,([i=g(i)]+\nu_i).
\end{equation}
This is the pivot column sent to the child coordinates on
each opened group and zero on the others. It is supported
on a single side because that pass used only pivots of one
side. The full transformed table need not be rewritten on
descent. Retain the original raw table. By
\eqref{rs:whole} with just the remaining list it determines
the full table at the current level. Record and price reads
are from the old stacks, whose unpopped cells are unmodified.
In particular the old material at a stack position above
the new height is ignored. There is just one saved column
per pass, even in a pass with no pop. It is then zero.

After $k$ rounds an axis whose indicated witness is $d$
pops away has undergone at least $\min(k,d)$ pops. If it
has not reached that witness, the next positive top fits in
the remaining budget, by subtracting the length already
spent from the length to the witness. Either the first
pass of the round opens this top or it is unchanged and
the second does so. This proves the bound by induction.
In particular $d\le T$ by positivity and integrality, so
the final part containing that axis is contained in the
witness. Any axis in the final part has the very same
history of ancestor heads, since at each pass whole groups
are kept or divided. Both ends of a real pair belong to
the same final part. Thus every changed pair now lies in a
part of at most $H$ rows.

\paragraph{The bottom of the descent.}
At this level the old prices, cells and part identifiers
are known. There is no claim of legality between parts
that belonged to different old groups before a pop.
Apply the stack reader and normalize by an empty exchange,
peeling any two-axis records first. This only changes
coordinates within the bottom components, and preserves
the outside comparison by Lemma~\ref{rs:reset}. The old
full table restricted to each bottom component is the one
obtained using only that component's shears on the raw
restriction, since all ancestors above it have been popped.
To invoke the empty turn rigorously, temporarily set every
contact between distinct bottom components to zero. This
direct sum is a legal forest. Lemma~\ref{rs:odd} with
empty selected set uses only the old pivot column, so
the choices, prices and new shears are independent of
the omitted contacts. Between components keep the true
table for the comparison below. The orders within each
component are the induced orders by stable restriction.

Now perform the scan of \eqref{rs:raise} using the actual
saved bit mask and the restored real membership, and apply
Proposition~\ref{rs:components} to these bottom parts.
Let $P_0$ be the old remaining shear product before the
local jobs, $P_1$ the new one and $Z$ their intervening raw
pair operator. If two-axis peeling occurred include its
matrix in $Z$, or equivalently start after peeling with
its new raw table. Apply
\[
                              D=P_1^{-1} Z P_0
\]
to all $2T$ saved columns. In this formula $P_0$ includes
all old factors at the descent endpoint whose inverse
actions were included in the column coordinates. Write $P_0=P_{\mathrm{bin}}P_{\mathrm{broad}}$,
where the binary factors can be placed first since
every one of them precedes any broad factor meeting
it and commutes with disjoint factors. On the raw
table peeling contributes $P_{\mathrm{bin}}^{-1}$
and we have $Z=Z_*P_{\mathrm{bin}}^{-1}$ for the pair
operator $Z_*$ returned by the component pass. Consequently
\[
                    D=P_1^{-1} Z_* P_{\mathrm{broad}} .
\]
Here the intermediate products from empty normalization
cancel by \eqref{rs:pull}, even if a pivot changed.
This gives a direct implementation of the column transfer.
For $P_{\mathrm{broad}}$ use differences of the old
cumulative sums of Section~\ref{rs:prepare}, since old
coefficients need not yet be half-open. On the new file,
for each interval and address, read the single indicated
displacement if its index lies in the interval and zero
otherwise. Force the displacement at the pivot to zero.
This gives the new interval sums by \eqref{rs:onewindow}.
Use the old product by a reverse pass, the pair change
by the two-entry computation and the new inverse by a
forward pass as in \eqref{rs:sparsepass}.

Form the full outward table
of the new list by the same panel computation as in
Section~\ref{rs:contacts}, retaining the last rectangle on all
positions. If only the off-top entries have previously
been requested, this last rectangle is obtained by adding
all outer products without the time masks. In particular
we now have both this full rectangle and the data giving
the individual formation tables at future openings.
The access to the latter uses only the new normalized
files, without a reference to the descent stacks.

\paragraph{Ascent.}
Consume the saved passes in reverse order. Suppose all passes
below the present one have been processed. Let $p$ be
the old prices just \emph{after} the present descent pass,
$q$ the currently repaired prices, and $D:p\longrightarrow q$
the accumulated comparison, internal to the old child parts
at this level. Denote by $K$ the old full table in the
child coordinates. Inductively the current table is
$DKD^{\mathsf T}$ and the last pending column is $Dc$
for $c$ given by \eqref{rs:signal}. The earlier pending columns are their
images by all intervening changes. This holds at the bottom
by the construction just given. In a group with old head
$h$ and old outside prices $P$ we have
\begin{equation}\label{rs:childprice}
          P_h=p_h+l,\qquad P_i=p_i-l\quad(i\ne h),
                             \qquad l=l_i .
\end{equation}
Here $l=0$ is allowed for a group left undivided.
Within the group the current contacts between distinct
current parts are legal. If the two positions are in the
same old child this is the result already obtained there.
If they are in different old children use the old legal
contact before their parent formed and apply
\eqref{rs:carries}. The currently repaired parts refine
the old child partition.

For this return step use a common horizon $T$ even though
the popped lengths may differ. Mask out contacts between
different old groups $g$, and pairs in the same current
part, for the motion input. Within a group define
\begin{equation}\label{rs:net}
   d=T-l,\qquad
   \Delta_i=\sigma_i\sigma_h(T-P_h),\qquad
   \widetilde q_i=q_i+\Delta_i.
\end{equation}
This is an auxiliary local price change. Opposite sides
in one group get opposite shifts, so all price sums used
by the motion are preserved. At any one price comparison
of equal-side axes in a group, both terms shift by the
same amount. All axes in one group receive the same shift
modulo two. Equivalently, unroll the price changes through
all active frames in the group. They give the same shifts
at atomic axes, every contact price sum stays fixed, and
the bound for every support coefficient changes by the
same amount on input and output because the signed side
sum is preserved. Thus the shift is valid even when an
internal branch later opens. There is no assertion about
contacts crossing two old groups during this temporary
calculation.

Give the common source $Dc$ initial price zero. On an
opened group $c=S e_h$. Its nonzeros have the side of
$h$ and price at least $p_h$ before applying $D$.
Consequently every nonzero there of $Dc$ satisfies
\[
            \widetilde q_i\ge p_h+T-P_h=T-l=d.
\]
An undivided group has no source component and $d=T$.
Apply Lemma~\ref{rs:delaybound} to the shifted motion
starting with these current prices, taking $\alpha=0$,
and the identity for its initial comparison. Distinct
delays can occur only in different old groups, between
which all decision contacts have just been zeroed.
Run for $T$ time units, including any idle remainder of
the finite iteration bound only after actual termination.
Let $G$ be the coordinate change in this run. It does not
mix groups, by the disjoint-region argument. Undo the
price shift, obtaining prices $q'$. The full result is
\begin{equation}\label{rs:up}
           D'=G D S : P\longrightarrow q'.
\end{equation}
To verify the price assertion, first consider a column $j$
other than the pivot of an opened group. This includes
every column of an undivided group. Its column of $S$ is
$e_j$. A nonzero entry of $GD$ in this column has a
contributing $G_{ik}D_{kj}\ne0$. The three axes have the
same side and old group, so the shifts cancel and
\eqref{rs:lag} gives
\[
 q'_i+\Delta_i\ge q_k+\Delta_k-(T-d)
        =q_k+\Delta_i-l\ge p_j+\Delta_i-l=P_j+\Delta_i .
\]
For a pivot $h$ of a group opened in this pass, its column
of $D'$ restricted to that group is exactly the final source
$GDc$ there. Block preservation excludes any
contribution from another group. On its nonzero rows the shift was
$T-P_h$, so \eqref{rs:sourcebound} gives
$q'_i+T-P_h\ge T$, as required.
Also the path increase in this run is at most $l$ on the
group, just the length popped. The internal contact
conditions at the end hold with the unshifted prices,
by the same opposite-side argument. The new parts stay
within their old groups. Reversing the shift needs only
the saved slot $(g,P)$ and the fixed side bits. The
quantities $l,d$ serve only to prove the bounds and need
not be recovered by the ascent. In particular
one does not infer $h$ from any new pivot. All new
formation rules commute with the reversal. A pair of
opposite sides in the same old group has unchanged price
sum, and within one side every price difference is
unchanged. Stored lengths and lower formation tables thus
need no correction. This concerns the internal rules
\emph{after} the auxiliary source has been removed.

Save the \emph{full} transformed table, including all entries
omitted in the decision computation. The unmasked table
already had been changed by $D$ and was in the child
coordinates after descent by $S$. Apply only $G$ to it at
this step. If $K_{\rm top}$ denotes the full table before
the old descent pass, then
\[
    G(DKD^{\mathsf T})G^{\mathsf T}
      = GD(S K_{\rm top} S^{\mathsf T})D^{\mathsf T}G^{\mathsf T}
      = D' K_{\rm top}(D')^{\mathsf T}.
\]
Previously saved columns also need only $G$, since the
factor $S$ on them was included in the descent. To make
the order explicit, write $S_j,c_j$ for the shear and
appended column of descent step $j$. When reversing
step $k$, every column still needed with $j<k$ has value
\[
                D S_k\cdots S_{j+1}c_j .
\]
One motion changes it to $D'S_{k-1}\cdots S_{j+1}c_j$
with the product empty if $j=k-1$. Slot $k$ is no
longer queried as a source. Keeping it as an ordinary
carried column costs at most the same as keeping the
whole initial range of $2T$ columns. Thus
\eqref{rs:up} closes the induction for the next passage.
It explains why it would be wrong either to reverse the
old shear twice or to substitute a new child pivot when
forming a saved source. At the end the original root
contacts across the old top parts again have nonnegative
price sum by the comparison on both ends.

\paragraph{End of the repair.}
Read the current atomic fees by undoing the cumulative
lengths at each axis as in Section~\ref{rs:prepare}. For the component pass use
\eqref{rs:chainpay}, and for each ascent use
\eqref{rs:spent} with $T-d=l$. The temporary shifts
cancel in the fee difference. Indeed the same shift is
added at the atomic end before acting and removed at that
address afterwards, as neither its side nor its old group
has changed. This remains true if the axis has come out
in a different current part. All the $l$'s at that address
over the ascent add up exactly to the length removed in
the descent. Thus we recover the original allowance, even
if the descent stops in the middle of an old chain.

An empty reset before the increase may already have
changed the fees by peeling. If an axis had fee $\pi$,
then fee $\pi_0$ at the point where an increment $e$ is
applied, and ends with fee $\pi_1$, use
\[
      |\pi_1-(\pi+e)|\le
         |\pi_1-(\pi_0+e)|+|\pi_0-\pi| .
\]
The second term costs at most the length lost in the
initial reset. The first term is accounted for by the
subsequent path inequality. Any further reset has the
same zero-time bound. This proves the stated assertion
on the physical fees.

The singleton pairs were not in a positive branch.
Every descent omits them, every component pass preserves
their charges and both endpoint addresses, and on each ascent
they have zero source in an undivided region. Hence
they remain unchanged. All changes on the real raw
board are pair operations of Section~\ref{rs:prepare}.
Perform a final extraction and empty reset on the
whole real forest, obtaining fresh contact tables,
the ordinary labelled layout, and the normalized files
of Theorem~\ref{rs:rebuild}. In particular the constant
offsets used in \eqref{rs:net} are absent from the
stationary dictionary. The pair sums agree with
\eqref{rs:raise}, and the real-basis tests still agree
under every future choice by the pair-rotation argument
of Section~\ref{rs:prepare}. A new owner census is now possible.

\paragraph{Costs of the two passes.}
Use $n=O(N)$ and $m=O(M)$ for the local width and number
of rows. The descent makes $2T$ passes. In each it scans
all axes, reads the current frame, saves the head and price
and updates at most $2T$ columns of length $n$ with one
multiply and one addition per entry. This costs
$\widetilde O((n+1)(T+1)^2)$. Descent only removes records. Removing a top can
truncate an equal-support, equal-pivot run, but cannot split
it into two retained runs. Hence the bottom reader has
no more folded records or live height than at entry.
After peeling, the broad headers number at most $4n$,
and the empty turn makes at most $4m+2$ intervals.
The component pass returns at most $10n$ records and
$6m$ intervals. The corresponding passage of
the columns through old and new compressed products in
\eqref{rs:pull} costs
$\widetilde O((n+1)(m+1)(T+1))$ since there are $O(m+1)$
intervals and a pair operation costs linear work per column.

Each of the $2T$ ascents has at most $T$ positive jumps.
Use the direct implementation of Theorem~\ref{dc:motion},
with the
decision mask to compute the guide and duration, and two
tables to make a step. On the full table the first map is
the forward shear in each moving group, followed by the
simultaneous undo at the positive branches that opened.
Each map reads at most two entries of one input column
per output coordinate. Its congruence needs at most four
entries from the preceding rectangle at any output
position. Even evaluating both maps together by substitution
takes at most sixteen such reads. The same maps on the
decision table, including
its saved internal data at openings, give precisely the
restriction needed at the next step. In particular the
full update costs only a constant factor more than that
on the decision rectangle. The pending source columns
cost $O(n(T+1))$ per step. This includes updating all the old slots, whether
or not their columns will be used again. Forming the
mask, shifting and unshifting prices, and charging every
idle stop test costs $O((m+1)(n+1)+T+1)$ per ascent.
With the scan bound in
Lemma~\ref{dc:scantime}, the total ascent cost is
\[
                     \widetilde O((n+1)(m+T+1)(T+1)^2).
\]
There is no deep empty-exchange call inside these jumps.
The bottom output has no binary records. Even counting
every new frame at every address separately, at most
$2nT^2$ cells are pushed in the ascent. The resulting stack
heights are at most $10n+2T^2$, with logarithm
$O(\log(N+2))$. Thus the last extraction in
\eqref{rs:scancost} can use $b_2\le2nT^2$. This quantity
occurs additively. Binary records are removed before the
row-set scans. Distinct broad masks are still laminar and
obey the inheritance rule of Lemma~\ref{rs:compress},
so there are at most $4n$ broad records after folding and
$4m+2$ intervals in the final empty reset. The new file
has the claimed entrance bounds. All copies, bisections
and handle lookups can use the read bound of
Section~\ref{op:reserve}. The returned stacks use the
newly issued index, with no composition of the $2T$
shift computations on later access.

There are only a constant number of full-width normalizations
and contact reconstructions per observation. Combining
Theorem~\ref{rs:rebuild} and \eqref{rs:componentcost} with
the preceding estimates, and using $T=8u^2$, $H\le4u^4+2$,
and taking fixed matrix slack $1/12$ within the repair gives
\[
 \widetilde O\!\left(
 N\left(M^{5/4+1/12}+(H+1)^3+(M+T+1)(T+1)^2\right)\right)
                      \subseteq\widetilde O(Nu^{16}).
\]
Indeed $M^{5/4+1/12}=u^{16}$ and the other two terms are
$O(u^{12})$ and $O(u^{16})$ respectively. This suffices
for \eqref{rs:repairbill} for any external $\delta>0$.
The estimate covers the owner scans as well. In all
these procedures the increments of \eqref{rs:raise} are
read from the two physical label masks, and the terminal
file is obtained by the actual movements and restores
performed on those prices.
\end{proof}
\subsection{Keeping the interior of a cut branch deferred}\label{rs:defer}

The purpose of a period is to leave many old branches out
of the frequent basis updates. Only the choice of real pairs
inside these branches is postponed. The algorithm continues
to work with \emph{all} their axis labels. This distinction
will also enter the cost bound for reading out a full basis.

\paragraph{The interface at the cut.}
At a period entrance let $\mathcal D$ be a set of pairwise
disjoint positive branches. Each of these branches contains
at least four row axes. How the algorithm finds them and
keeps them positive is proved in Section~\ref{rs:perioddepth}.
At this point all branches have real leaves. For $X\in
\mathcal D$ put
\begin{equation}\label{rs:entrymap}
 B_X^0=\mathcal L(P_X)\mathcal C(K_X^0),\qquad
             K_X^0=K_{\rm in}[X]
\end{equation}
as in \eqref{rs:oldmap}. The table $K_{\rm in}$ is the
current real table, including all previous corrections and
changes of coordinates within real pairs. Retain the old
subtree, its response records, and the real labels in it.
Let $P$ be the direct sum of these $P_X$ and the identity
on the remaining axes. Make the exposed bottom table
\[
 K_{\rm out}=
 P^{-1}\left(K_{\rm in}-\bigoplus_{X\in\mathcal D} K_X^0\right)
 P^{-\mathsf T},
\]
with zero extension of the subtracted matrix. The self block
at each cut is zero. Before any further changes, by
\eqref{rs:movecontraction},
\begin{equation}\label{rs:cutin}
          r_{K_{\rm out}}\prod_{X\in\mathcal D}B_X^0
                             =r_{K_{\rm in}} .
\end{equation}
This is equality of functionals on every exterior monomial.
Indeed the product of the old subtree operators on the input
side is $\mathcal L(P)\mathcal C(\bigoplus_X K_X^0)$.
Passing its linear part through the outer contraction
adds $P K_{\rm out}P^{\mathsf T}$ to the inner form, and
the remaining linear change fixes the scalar. This proves
the equality even on words that use just one leg of a pair.
Externally $X$ is now an identity leaf with choices given by
the displayed basis of \eqref{rs:star}. This is legitimate by
the grade-wise span of Lemma~\ref{dc:ports}. More explicitly, in
each ancestor the old inequality still holds for these new
inputs. To see this one can either use the legal contacts
and shears directly or sum the inequalities along a path.
At equality, replacing an old input by its equality projection
at the cut and expanding by multilinearity gives the same
span as using the displayed basis. Strict losses cannot
contribute to any equality coefficient. This argument also
applies where an ancestor is later inserted above such leaves.
The exposed dictionary has the same local data above the cuts.

\paragraph{Cutting two branches at once.}
To see what is retained in \eqref{rs:cutin}, take
$\mathcal D=\{X,Y\}$ and let $R$ denote the other axes.
In order $X,Y,R$ the change at entry is
\[
 \underbrace{\begin{pmatrix}
  {\color{rust}K_X^0}&A&D\\
  -A^{\mathsf T}&{\color{rust}K_Y^0}&E\\
  -D^{\mathsf T}&-E^{\mathsf T}&K_R
 \end{pmatrix}}_{K_{\rm in}}
 \quad\longmapsto\quad
 \underbrace{\begin{pmatrix}
  {\color{rust}0}&\widehat A&\widehat D\\
  -\widehat A^{\mathsf T}&{\color{rust}0}&\widehat E\\
  -\widehat D^{\mathsf T}&-\widehat E^{\mathsf T}&K_R
 \end{pmatrix}}_{K_{\rm out}},
\]
\[
 \widehat A=P_X^{-1}A P_Y^{-\mathsf T},\qquad
 \widehat D=P_X^{-1}D,\qquad
 \widehat E=P_Y^{-1}E .
\]
The internal contacts have moved into $B_X^0$ and $B_Y^0$.
A contact between the branches receives both changes of
coordinates. Indeed, on a word using one axis of $X$ and one
of $Y$, neither branch has two axes to contract. The outer
coefficient is the corresponding entry of
$P_X\widehat A P_Y^{\mathsf T}=A$. For two axes in $X$,
the inner contraction supplies the entry of $K_X^0$ and the
outer $X,X$ block contributes zero. Every block retains its
dimensions. The order used in this display requires no
rearrangement by the program.

\paragraph{A fixed graded space for one leaf.}
For a while suppress $X$. Let $a$ be the pivot, $\ell^0$
the length and $w_i,s_i$ the prices and signs immediately
\emph{before} extending $X$ at entry. The formation price $w_i$
can differ from the fee of a real axis.
For a vector $u$ let $u^{[j]}$ denote reversal of its sign
at just $j$. Permanently set
\begin{equation}\label{rs:fixed}
                q=w^{[a]},\qquad \sigma=s^{[a]} .
\end{equation}
At any later time let $b$ denote the current pivot and
$\ell>0$ the current length. Write the current prices
$p$, signs $\eta$ and two offsets as follows. Here $p$ is
measured just outside the deferred record. If visible records
lie above it, their price changes must be undone first.
\begin{equation}\label{rs:outside}
 \begin{aligned}
  \bar p&=q^{[b]}, &p_i&=\bar p_i+(2[i=b]-1)\ell,
       &\eta&=\sigma^{[b]},\\
  \gamma&=w_a+q_b,\qquad &&\xi=s_a+\sigma_b .
 \end{aligned}
\end{equation}
Maintain the internal map up to a common nonzero factor as
\begin{equation}\label{rs:deferred}
         B=F_b\mathcal C(W)\mathcal L(T)F_a B^0,
\end{equation}
with $T$ invertible and $W$ alternating. They obey
\begin{equation}\label{rs:strict}
 \begin{aligned}
 W_{ij}\ne0&\ \Longrightarrow
                     q_i+q_j>0,\quad \sigma_i=-\sigma_j,\\
 T_{ij}\ne0&\ \Longrightarrow
                     q_i\ge q_j,\quad \sigma_i=\sigma_j .
 \end{aligned}
\end{equation}
Initially $b=a$, $T=I$ and $W=0$. Order the axes separately
on each side by $q$. Then $T$ is block triangular with
invertible diagonal blocks, so $T^{-1}$ satisfies the same
implication.

For a choice of real pairs to toggle under $X$ relative to
the entry basis let $S$ also denote their axes. Write
$c_X(S)$ and $\beta_X(S)$ for the sums of their \emph{entry}
atomic fees and signs, respectively. A change in $\ell$
does not alter these data and does not modify $w$.
A turn updates $b,T,W$ without applying its virtual flip
to any hidden real label. The working cost assigned to each real label does not
change until the period has been closed and the real basis
restored. Thus the entry membership and fees remain the
ones to use in these two sums even on a partial movement.
For any integers $v,\tau$ put
\[
 C(v,\tau)=\{i\in X:(q_i,\sigma_i)=(v,\tau)\}.
\]
\begin{lemma}[Equality at a deferred leaf]\label{rs:leaf}
Every nonzero component $J$ of $B e_S$ satisfies
\begin{equation}\label{rs:loss}
        p(J)\le c_X(S)-\gamma,\qquad
            \eta(J)=\beta_X(S)-\xi .
\end{equation}
For $(c_X(S),\beta_X(S))=(w_a+v,s_a+\tau)$ let $x_S$
be the entry equality row, with its scalar stored at $a$
and the coefficients on $e_a\wedge e_i$ at $i\ne a$.
It is zero off $C=C(v,\tau)$. The current equality
response in the analogous representation with $b$ in place
of $a$ is zero off $C$ and is, on $C$,
\begin{equation}\label{rs:block}
                           x_S[C]\,T[C,C].
\end{equation}
These rows for the indicated $S$ span the whole space on $C$.
\end{lemma}
\begin{proof}
For every nonzero coefficient $I$ at the output of $B^0$
we have $w(I)\le c_X(S)$ and $s(I)=\beta_X(S)$, by
the lower-end inequality of Section~\ref{rs:legs}. In particular
this uses the corrected contacts between children.
It is valid for the outputs that will lose price on
extension as well. In either case of membership of $a$,
\[
 q(I\triangle\{a\})=w(I)-w_a,\quad
 \sigma(I\triangle\{a\})=s(I)-s_a .
\]
After $F_a$ the degree is odd. Applying $\mathcal L(T)$
does not increase the price and every nonempty contraction
by $\mathcal C(W)$ decreases it strictly, by
\eqref{rs:strict}. Both maps preserve the side sum.
For any odd set $I'$ just before $F_b$ we have
\[
 \begin{aligned}
 p(I'\triangle\{b\}) &= q(I')-q_b-(|I'|-1)\ell,\\
 \eta(I'\triangle\{b\}) &= \sigma(I')-\sigma_b .
 \end{aligned}
\]
In fact inserting $b$ adds one rising price and there
are $|I'|$ falling ones. Deleting $b$ leaves $|I'|-1$
falling ones. This proves \eqref{rs:loss}. Equality requires
$|I'|=1$, no contractions by $W$ and no decrease of price
in $T$. Thus already just after $F_a$ there was one axis,
from an empty or $a$-incident pair component of $B^0e_S$.
These have the same price before and after the entry
extension. With $a$ written first, $F_a$ sends $1$ to
$e_a$ and $e_a\wedge e_i$ to $e_i$. The relevant column
indices are therefore exactly the positions of $x_S$ in
$C$. The final $F_b$ sends $e_b$ to $1$ and other $e_i$
to $e_b\wedge e_i$. This proves \eqref{rs:block}, with
no relative sign. The old rows span each block by
Lemma~\ref{dc:ports}, as the star is graded and each row belongs
to a single grade. Multiplication by $T[C,C]$ is invertible,
giving the assertion even if $C$ is empty.
\end{proof}

In particular at the current zero price and zero side
sum, the scalar and the available pair components are
in a single block $C(q_b,\sigma_b)$. The scalar need not
be provided by a different real support from the pair
components. A prescribed unit row in the span need not
be provided by any single support.

\paragraph{A pivot followed by an internal correction.}
Let $J_X$ be the virtual choice at $X$ in a tight exchange.
If it is $\{b,i\}$, replace $b$ by $i$.
Indeed $F_{J_X}F_b$ is $F_i$ up to sign. On the outside
this reverses both prices and both sides at $b,i$ and
updates the two offsets by
\[
             \Delta\gamma=q_i-q_b=p_b+p_i,\qquad
             \Delta\xi=\sigma_i-\sigma_b=\eta_b+\eta_i.
\]
The empty choice leaves the pivot and offsets unchanged.
Henceforth write $b$ for the pivot \emph{after} this change.
Take the self block $H$ at the leaf from the principal pivot
of the exposed bottom table. This is exactly the correction
of Corollary~\ref{rs:off}, in the new orientation. It has
\begin{equation}\label{rs:leaflegal}
          H_{ij}\ne0\ \Longrightarrow
                  p_i+p_j\ge0,\qquad \eta_i=-\eta_j .
\end{equation}
The downward proof \eqref{rs:down} gives this local inequality.
We need no price test on the entire bottom table.
Incorporate $\mathcal C(H)$ in $B$ on the left and clear
that self block in the exposed table. Precisely one such
operation is needed at each leaf, even when $J_X$ is empty.

Write $H_{\bar b}$ for $H$ with row and column $b$ zeroed.
With $u_i=H_{bi}$ and $R=I+u e_b^{\mathsf T}$ the update is
\begin{equation}\label{rs:incorporate}
       T\longleftarrow TR,\qquad
       W\longleftarrow R^{-1}(H_{\bar b}+W)R^{-\mathsf T}.
\end{equation}
Indeed $F_b\partial_i\partial_b F_b=c_b\partial_i$
for $i\ne b$, and other two-axis contractions away from $b$
are unchanged. Products containing two $c_b$ insertions
vanish. Formula \eqref{rs:car} now gives
\[
       F_b\mathcal C(H)F_b
       =\Big(1+\sum_{i\ne b}H_{bi}c_b\partial_i\Big)
                                      \mathcal C(H_{\bar b})
       =\mathcal L(R)\mathcal C(H_{\bar b}).
\]
For $A=H_{\bar b}+W$ one has
$\mathcal L(R)\mathcal C(A)=
 \mathcal C(R^{-1}AR^{-\mathsf T})\mathcal L(R)$
by \eqref{rs:movecontraction}. Since
$\mathcal L(R)\mathcal L(T)=\mathcal L(TR)$, this gives
\eqref{rs:incorporate}. In particular the new shear changes
a column of the stored linear map even though the keys
of that map are fixed entry addresses.
From \eqref{rs:leaflegal}, $u_i\ne0$ implies
$q_i\ge q_b$, $\sigma_i=\sigma_b$. Thus both $R$ and
$R^{-1}=I-u e_b^{\mathsf T}$ obey the restriction on $T$.
A nonzero entry of $H_{\bar b}$ has $q_i+q_j\ge2\ell>0$
and opposite sides in $\sigma$. Congruence by $R^{-1}$
replaces the two indices only by ones on their respective
sides of at least the same price. Thus the strict bound
on $W$ is maintained, even for repeated visits to an
old pivot.

During motion the exposed leaf has one identity record
of positive length. Resizing this record changes $\ell$
in \eqref{rs:outside}. Any shear pushed \emph{above} the
record belongs to the exposed list, even if its support
is the very same set of axes. Its later cancellation
also takes place there. As long as the identity record
does not open, there is no need to extend the list of
operations on the deferred map. The conditions
\eqref{rs:strict} do not involve $\ell$, and
Lemma~\ref{rs:leaf} applies at the new positive length.
In particular no truncations of the old internal shears
at that new length are used.

\paragraph{Sparse implementation of the update.}
Keep a list of disjoint axis lists for the cuts, addressed by
their entry pivots. In the entry index space mark a position
by its sign in $\sigma$, using the original sign off the cuts.
Use one common list of the positive positions in this array.
Its length is $O(M)$ because reversing one sign per cut adds
at most $|\mathcal D|\le m_0/4$ rows, where $m_0$ is
the number of rows at entry. Keep an embedding $e$ of
the live list into the entry list and an inverse $l$ on
its image. Initially both are the identity. In a turn
use the arrays just \emph{before} deleting and sorting
the survivors. If $h'$ is the virtual head array after
the pivot in this numbering, the new entry name of the
pivot at $X$ is $e(h'(l(a)))$. For $i,j\in X$ read
$H_{ij}$ at $(l(i),l(j))$ from the pivoted rectangle
before clearing the self blocks. No hidden position has
been retired. These rules use the same numbering for
the new head and the new contact.

Let $g$ send the new survivor addresses to their previous
locations, with partial inverse $l_g$. Replace $e,l$ by
$e\circ g,l_g\circ l$ by scanning their respective
domains. The second composition is required to be correct
only on the new image. Off it use fixed defaults, checking
membership, when needed, by the range test $l(j)<n$
and $e(l(j))=j$ for current width $n$. Keeping the old
versions through the two reads above handles both a
renumbering without a deletion and a turn which consumes
several gate pairs.

At a leaf of size $n_X$ store the columns of $T$ in an
indexed list $D_X$ of the pivots used in updates so far,
with a presence bit. Other columns are identity columns.
Store $W$ on the common positive list times the local
axis list, reading a transposed entry with a minus sign
when appropriate and zero on like sides. A stripe may
include positive positions outside $X$. Those values are
never used for $X$. The same loops may write them with
total array reads, or a membership test may supply zero.
Blank tables have default zero, and the populated part of
a new column or stripe is filled by a scan. For a turn form
\begin{align}
    (TR)[:,b]&=T[:,b]+u+\sum_{j\in D_X}
                              u_j(T[:,j]-e_j),\label{rs:thistory}\\
    A&=W+H_{\bar b},\qquad
    R^{-1}A R^{-\mathsf T}=A-uW[b,:]-W[:,b]u^{\mathsf T}.
                    \label{rs:whistory}
\end{align}
Here $A_{bb}=0$ removes the quadratic term and its row
and column at $b$ are those of the old $W$. Use the old
arrays for all reads, then commit the new column and form.
Insert the pivot number in $D_X$ only on its first visit.
Each summand of \eqref{rs:thistory} takes a bounded
number of arithmetic and address operations per entry.
Each cell of \eqref{rs:whistory} takes a bounded number
of such operations, using the bipartite reader for $H$.
Thus at most
\begin{equation}\label{rs:ledger}
 O\left(N+\sum_{X\in\mathcal D}
               (n_X+1)(1+|D_X|+O(M))\right)=O(NM)
\end{equation}
operations suffice for all leaves in a turn. A pivot
different from the earlier ones can occur only initially
or after a nonempty committed exchange, since every empty
reversal keeps the current virtual pivot. Such a nonempty
exchange deletes at least two singletons by the positive-drop
test in Section~\ref{band:retries}. Thus, with $t$ singletons at
entry, $|D_X|\le 1+\lfloor t/2\rfloor=O(M)$ and
$\sum_X n_X=O(N)$. The same bounds give $O(NM)$ space
for the additional records. There is no bound of $O(M)$
asserted for the sum of the numbers of historical pivots
over distinct leaves.
\subsection{How far into the real forest a period can reach}\label{rs:perioddepth}

Use the notation $D=u^2$, $h=u^4$, $H=4h+2$ here.
A tick is one unit of \emph{dictionary} duration. A full
numerical unit has two ticks. As in Section~\ref{band:middle},
the elapsed number $\theta$ is at all times less than
$D+2$. In particular an exchange can still be processed
after the last positive duration. The argument below
allows arbitrary zero-duration operations preserving the
stated structural conditions. The first step at a period
boundary is the ordinary empty turn of Theorem~\ref{rs:rebuild}.
This removes all positive two-axis records. The same removal
precedes the choice of renewed stops. We call records on more
than two axes broad, as in Lemma~\ref{rs:compress}.

\paragraph{First cut and renewals.}
Read a path from its outer end, counting only positive
branches. At entry stop at the first record for which the
length through the record strictly exceeds $4D$. If it
does not exist, stop at the flat pair. Axes sharing a
positive stop have traversed the same ancestors. Thus
the stops partition the real pairs. At positive stops
with at least $4h$ rows make the cuts $\mathcal D$ of
Section~\ref{rs:defer}. At other stops keep the whole real
subtree accessible. Do not apply this test to the isolated
singleton pairs. Their separate gate and partner
coordinates are handled by the singleton rules. In
particular they cannot belong to a cut.

A hidden stop has a marker on every one of its axes.
It is a single frame with current length $\ell$, pivot $b$,
a pointer to that same terminal head, zero off-diagonal
coefficient, and no contacts to restore. Its input
prices are $\bar p$ in \eqref{rs:outside}. Its choices
are in $\mathcal S_b$. They have the same prices before
and after the extension. One may thus use a positive
identity frame even when its length has been changed.
The mark for the stop is this frame, counted from below
as level one. At a real stop use the original frame
height from below, or zero for a flat pair.

At a restart inside a period retain \emph{exactly the
same} hidden domains. Reread the first crossing on
each remaining ordinary path, now using $4D+\theta$.
Thus the real stops can change. Here a restart
inside the period means reissuing the search data
after a reversal with surviving singletons. In
particular on a continuation with zero drop there
is no reversal. Retain the marked heights, even if
a new scan at the current clock would find different
stops. Only the search above those heights has to use
the current frames. We must check both the persistence
between restarts and the row bound at renewed stops.

\begin{lemma}[Distance and row bounds]\label{rs:sight}
The marked frames at positive stops do not open
between restarts. On every exposed real path every
broad record with inner end beyond $4D+\theta$ satisfies
\begin{equation}\label{rs:bequest}
           r_Y+3\le H+2[\,\sigma_{\rm pivot}=1\,],
\end{equation}
where $r_Y$ counts row axes and $\sigma_{\rm pivot}\in\{1,-1\}$
is the \emph{current} side of the pivot of $Y$. Every exposed pair therefore
lies in a part of at most $H$ rows and outside length
at most $4D+\theta\le8D$. On each hidden domain the length
strictly above its marker is at most $4D+\theta$.
Its row count differs from its entry count by at most two.
\end{lemma}
\begin{proof}
On a given axis, write $A$ for the length strictly above
a stop and $B$ for the length through the stop when
positive. At its designation, and subsequently until the
next restart, the required bounds are
\begin{equation}\label{rs:distance}
                   A\le4D+\theta,\qquad
                  B+\theta>4D .
\end{equation}
At the initial stop both hold. During an elementary
movement of length $l$ the only possible stack changes
are a resize of the outer frame by at most $l$ in either
direction, a push of length $l$, or a pop of a top of
length exactly $l$. Each changes either cumulative
quantity by at most $l$ while the mark remains.
If the marked frame is the top, a pop of this frame
would require $B=l$ and hence $l+\theta>4D$, whereas
$l+\theta<D+2\le 4D$. This proves \eqref{rs:distance}
by induction, including the first pop that could have
reached a marked frame. A height-zero mark only needs
the upper inequality. In particular the fees beneath
a positive stop are fixed during the motion. The time
zero operations on isolated gates cannot touch the
marked area.

For the row bound at a broad real stop use the stronger
assertion that every broad record in its subtree
satisfies \eqref{rs:bequest}. This holds at entry since
all have at most $4h-1=H-3$ rows. These internal supports
and their pivots persist during a movement up to resizing
the stop. At a broad record the inequality is just
$r_Y-\sigma_{\rm pivot}\le H-2$. The left side is
unchanged on a tight exchange by \eqref{rs:formation}.
The same relation gives the bound of two on the row
change across all the turns at any fixed surviving
positive support with its pivot. At a virtual marker it
also follows directly from $\eta$ in \eqref{rs:outside}.
In particular every hidden domain has at least $4h-2$ rows
throughout.

A real record with inner end beyond $4D+\theta$ must
be at or below its marked stop by the inequality for $A$.
Upon compacting the stack, a folded unary run that crosses
this limit has the same support and pivot as the last
member of the run, which itself crossed the limit or lay
below it. Hence the row assertion is preserved there.
Peeling binary records does not change the cumulative
lengths at the remaining broad records. If the crossing
disappears at the end of a path one can use the terminal
pair as witness. Deleting consumed singleton addresses
and reindexing cannot change any of these row counts
on a positive branch. In the renewed list all records
from the new first crossing down therefore satisfy
the asserted bound or have only two axes. None can contain
a hidden marker. Indeed, a record above that marker ends
at or before $4D+\theta$ by the bound on its outside length,
and a record in the exposed list cannot split the marker.
In particular an ordinary and a hidden stop cannot become
nested after an exchange. A real positive
mark here satisfies the second inequality of
\eqref{rs:distance} since it was chosen with $B>4D+\theta$.
A hidden marker keeps both inequalities, since it was
excluded before folding, retained at its current length,
and all higher lengths on its path have the same sum.
This completes the induction over restarts. Taking a first
crossing or a terminal pair gives the promised witness,
since the last branch itself need not be paid to reach it
and $4D+\theta\le 5D+1\le8D$.
\end{proof}

\paragraph{Two different bounds on depth.}
Counting every positive frame \emph{above} a stop, the
depth on any path is at most $4D+\theta$ by positivity
and integrality. Counting compressed intervals, the depth
can also be controlled \emph{below} the real stops.
For a pivot with support $T$ every broad record $Y$
has $|\sum_{i\in T\cap Y}\sigma_i|\le2$ by \eqref{rs:formation}.
Inside a real stop $Y$ with at most $H$ rows this gives
\[
                  |T\cap Y|\le2r_Y+2\le2H+2.
\]
Fix one axis of $Y$ and count only interval ends
containing it in this subtree. Their nonempty row
sets are nested, so at most $r_Y$ distinct row sets
are possible. For each, the chain of all its records
is consecutive with at most two successive pivot
sides by Lemma~\ref{rs:compress}. The cuts when a
selected axis enters inside such a chain charge
distinct members of $T\cap Y$. Consequently there are
at most $2r_Y+|T\cap Y|\le 4H+2$ such interval ends.
This path count works also inside the complete list,
since restriction to the consecutive records of the
subtree does not remove an interior boundary. Every
other interval end containing the axis lies above
the stop and can be counted against one of the
$4D+\theta$ higher records. A binary terminal has no
compressed broad records and the marker itself is
omitted. If the original crossing was folded into a
record above, use the first crossing after folding
in Lemma~\ref{rs:sight}. This proves that the maximum
incidence of the masks at the ends of the intervals is
at most
\begin{equation}\label{rs:shallow}
                    4D+\theta+4H+2\le 4(H+2)+5+(5D+2)\le10000u^4.
\end{equation}
For the extraction cost one can likewise improve
\eqref{rs:events}. Cap each credit at $2H+2$. While
descending a path, an event not paid by a drop in this
credit or a binary record can occur only at a record with
more than $H$ rows. Such a record is strictly above the
current stop. There are at most $4D+\theta$ of these per
axis. Thus the event count is at most
$n(2H+2+4D+\theta)+2b_2$. This estimate counts actual
changes of headers, even if a path has arbitrarily many
different supports on one row set.

\paragraph{Forming and reading the stops.}
For each axis set $R=4D$ at entry and $R=4D+\theta$ at a
renewal on an ordinary path. Start with $d=L=0$. Repeat
$R+1$ times the following guarded update. If there is a
frame at depth $d$ from outside, read its current length $l$
and replace $(d,L)$ by $(d+1,L+l)$ if $L+l\le R$.
Otherwise leave both variables fixed. Always $L$ is the
length of the $d$ outside frames and $d\le L\le R$.
At least one check must fail and nothing changes thereafter.
Thus $d$ counts exactly the frames above the first strict
crossing or all frames in the absence of a crossing. The
stored height of the mark is the total height minus $d$.
The number of checks is bounded even on a deep pile.

For a positive stop read its pivot from the current head
if it is at the top, otherwise from the preceding-head
field of the frame just above it. Use this name to
bucket the axes, append them in index order and count the
row flags. Two distinct positive stops cannot have the
same name since each contains that very axis. Give a
zero-height mark a common sentinel outside the axis range,
ignoring its count when testing the buckets. Its actual
terminal is the original pair. Thus a root with count at
least $4h$ at entry gives exactly one of the disjoint
lists for $\mathcal D$. At renewal the hidden masks are
retained and their marks are set directly to one.

For the entry record on a cut, read both endpoint prices.
Starting with the current price of the axis, add $l$ at
each frame traversed as a nonpivot and subtract $l$ at
each pivot. After $d$ frames this gives the outside price
of the cut at entry. After one further frame it gives
$w_i$ in \eqref{rs:fixed}, in the coordinates of
\eqref{rs:entrymap}. These two readings agree with
the differences of the sums in \eqref{rs:pilesums}.
In addition to obtaining the file the scans and bucket
tables take $\widetilde O(N(D+1))$ in all, since
$R+1\le5D+2$ and only a constant number of passes
per axis are needed.
The rectangular transformation defining $K_{\rm out}$
is costed in Section~\ref{rs:returncharge}.

When a marker replaces the old internal frames, keep the
suffix above it in the original chronological order.
Read these frames from the old stack. Starting with the
new marker, append the frames one by one, recomputing
the prefix fields of \eqref{rs:pilesums}. At the first
such append the saved child head is the cut pivot itself,
exactly as it was before. At every further append the
saved data refer to the same group as before. The
outward contact arrays in the opened coordinates are
unchanged by \eqref{rs:cutin}, since the new raw
restriction has already undone the same lower product.
The old self block was entirely internal to the cut.
Thus no new local table for an ancestor is needed just
to introduce the marker. The same algorithm in reverse,
skipping the marker and starting from a zero-height
terminal, gives just the upper records and the leaf prices
$p$ needed for Theorem~\ref{rs:rebuild}. To see the price
claim, the difference in the two length adjustments is
exactly $(2[i=b]-1)\ell$ with the same underlying $b$.
Read $\ell$ from the bottom frame and save it, as the
renewed visible leaf will need this particular length.
For a buried marker this is the preceding length in the
first frame above it. For an outermost marker it is the
live length. In particular neither the original cut length
nor the zero preceding length of the marker's own cell is
a substitute here. On renewal put back the saved length
and the updated head $b$ after transporting both to the
new numbering. The endpoint formula \eqref{rs:outside}
then gives the same price at the top of the reinserted
frame, since a pivot change flips the signs on exactly
the chosen two ends and interchanges which end rises.

\paragraph{The short directory rebuilt for a search.}
At a real broad stop use the saved slot at the pivot
and its marked height from below, as in Section~\ref{rs:pages}.
Its buried frames, group and head are unchanged during
a motion, by the no-pop argument. Its own length may
have changed. The nonpivot prices at this stop then all
change by minus the same length increment. A query
of one price and one side among these axes is still of
one price and one side with the old prices. The old
response is still correct since the equality monomials
are precisely the scalar and the pivot pairs retained
for all positive extensions. In detail, with length change
$\delta l$ the pivot gains $\delta l$ and each tip loses
$\delta l$. The pair price of any reply is unchanged and
the value used to normalize in \eqref{rc:norm} is unchanged.
We reuse these pages only between turns, with no change
to the internal contacts, labels, sides or coefficients.

After each turn with surviving singletons issue a new
directory from the new exposed file. With none left a
fresh search directory can be omitted, as in
Section~\ref{rs:returned}. In particular the small real
stops can use different subtrees at successive searches. No such subtree has a hidden descendant,
by Lemma~\ref{rs:sight}. The saved directory covering the
hidden parts at \emph{period entry} is separate. Keep it in
its original numbering until the choice of the hidden pairs
in Section~\ref{rs:select}.

For the current directory of Section~\ref{rs:pages} fill
the initial pair heads also in the unused positions.
Let $\nu(i)$ denote the designated representative of the
original pair containing $i$ in current addresses and
let $h(i)$ be its current bottom head in the exposed file.
Use $h(\nu(i))$ if $\nu(h(\nu(i)))=\nu(i)$, and $\nu(i)$
otherwise. Thus each pair gets one of its own ends,
and distinct pairs have distinct heads even within a virtual
leaf. On an exposed real pair the rule gives the current
head. Assign its label to this head via the other end.
The fictitious pair data inside hidden areas are used only
to fill the directory. They cannot affect a real stop,
since no outside axis can have its head in that stop.
Every local update and pointer there uses only earlier
entries on the same subtree.

The marked heads themselves need only one saved slot
per axis. For marked height $u$ on a real axis take the
prefix immediately before the first record increasing
its height to $u+1$, or the whole file if no such record
occurs. On that prefix its height is exactly $u$, and
each later write on this axis uses a strictly greater
height. Obtain the prefix by the search in
\eqref{rs:refill} and read the slot head there by
Section~\ref{rs:pages}. Store the head at $u$ in a
blank array. The other heights are never queried on
this real axis before the next renewal. A marked
virtual leaf never uses such a saved real head. Thus
the sparse implementation has no initialization pass
of length equal to a sum of stack heights.

Above the stops build a fresh finite list of levels.
Here is its direct construction. At one level bucket
axes by current head, starting with the top. Open
a bucket precisely when it has more than two axes
and its frame height exceeds its stop height. In
making the next level pop one frame on every member
of each open bucket and undo its signed stretch as in
\eqref{rs:childprice}. A bucket passed unchanged has the
same values at the next level. All stop tests agree on
a bucket as to whether it is above the stops. Indeed
a current group either is an entire stop or has stops
in its children. Two-axis buckets are immediate
terminals since their whole inputs have unchanged
support, fee sum and wedge under the entire tower
of binary records. Their side is common, hence every
internal contact in such a tower vanishes. Each shear
has determinant one, so the two-axis input is fixed
up to the choice of order. If the current pivot of this
bucket differs from the original head, we still retrieve
the label at the original head by reading the saved
predecessor at the bottom. Its other axis in the current
request is the member of the bucket distinct from its
\emph{current} pivot.

For each open bucket $Y$ with pivot $j$ write the
following page at the address for its level and $j$.
The next level's heads give the child partition in $Y$,
and the popped prices are $p^0$. Between distinct
children write the saved contacts restricted to
$p_i^0+p_k^0=0$. For the extra test axis $*$ write
\[
        A_{*i}=[p_i^0=p_j^0]\big([i=j]+(\rho_i-[i=j])\big),
             \qquad A_{i*}=-A_{*i}.
\]
Use the next level's page pointers for the children.
Only the addresses are required at write time. All are
known from the next bucket test, with a new base address
increased by the width at each level. The two types of
entries are precisely the zero-loss contractions and the
equal-price part of the pivot test. Indeed, any other
contact or any replacement of strictly lower price
would give a strict final loss already before extension.
This establishes the local test of Section~\ref{rc:select}
at every such page, including the sign when the added
axis lies on the column side.

There are three terminal encodings. Let $p_0$ be the
number of real labels for the call and $n$ the number
of physical axes. A pair uses its real label below $p_0$
and the address of its other axis. A virtual bucket
has a terminal code $p_0+n$ and the address of a
page containing $p_0$ and its list of axes. For
a nonzero query vector $z$ supported there off the pivot
$b$, scan this list keeping the last $i$ with $z_i\ne0$.
Return the single label $p_0+i$ and the normalized
response $z_i^{-1}e_b\wedge e_i$. If the physical word
lists $i,b$, divide its value by $-z_i$. This is the same
response and is certified by the identity leaf. A saved
real stop has a terminal code $p_0+n+1$ and the
address of a page holding $p_0$, the parameter $2m+1$
of Section~\ref{rc:cost} for the current number $m$
of row axes, and the saved slot pointer. Call the real
recovery routine at that pointer with the original
identifier count $p_0$. Copy exactly these $p_0$ bits
of its answer into a blank mask, leaving the remaining
$n$ virtual bits false. The explicit copy costs
$O(p_0+1)$, included in the per-position mask charge
of Theorem~\ref{rc:upper}. The scalar and tip entries
are retained without a change of coordinates.
The first two terminal operations generate one actual
tag each. In either orientation an internal call takes
the union of the selected children's actual tag masks
by an entrywise scan. Their supports are disjoint
because the child groups are disjoint unions of
whole real pairs and
whole virtual lists. Thus each virtual label recovered
by the call determines both the old head $b$ and a
different axis $i$ in the same virtual leaf. It does
not introduce a label of a hidden real pair.

\paragraph{Directory cost and update rule.}
At one level all lists, shifts and next pointers take
$O(n+1)$ scalar operations. For an open bucket with $r$
rows allow $O((n+2)(r+1))$ to classify the axes and
write the rectangular page, including the two extra
addresses. This is valid even if a page scans all
axis addresses. Each open bucket has at least one row
by Lemma~\ref{rs:compress}. At a given level the open
buckets are disjoint, so the sum of their row counts
is at most $m$. With one last level for terminal records
the charge is
\[
        \widetilde O\big((4D+\theta+1)(n+2)(m+1)\big).
\]
One may always build $5D+2$ levels, since a level on
which a bucket no longer opens just repeats its final
data. Charge all $n$ link and page addresses per level,
including default entries at unused addresses. The old
directory occupies a separate initial range. Issue its
sparse representation and all marked heads within
\eqref{rs:pagecost}, allowing one prefix query per
axis. On use, charge the per-read factor there even to
the enclosing reader, and copy out the tag and
membership masks before ending the use of the pages.
Thus the short directory can address the old one without
a recursive chain of lookups into earlier periods.

During a movement the companion stacks containing only
scalars can be updated by the same pushes,
resizes and pops with the matrix handles omitted. Conversely
the version without markers is obtained on hidden axes by
replaying only the at most $4D+\theta$ higher levels.
This costs $\widetilde O(N(D+1))$ per such pass.
A full numerical unit consists of two ticks, with at
most a bounded number of positive jumps, so even direct
updates of the whole visible rectangle fit
$\widetilde O(NM)$ per unit by Section~\ref{dc:scan}.

The directory now supplies precisely a problem of
depth $O(D+1)$ with terminal real subtrees, virtual
lists and ordinary pairs. For a real broad terminal
$Y$ we have $r_Y+1\le H$ by \eqref{rs:bequest}.
This also holds at a real binary terminal since
$r_Y\le2$ and $H\ge6$. Thus the local parameter
including the extra test row is
at most $H$. The bounds of Theorem~\ref{rc:upper} apply
as in Section~\ref{band:middlecost}.

If the ordinary call has positive drop, recover the
tags first. Scan their mask in the original and virtual
identifier ranges and for every set bit copy its two
axes in the current numbering. Add the actual singleton
tips used by the ordinary answer using the gate address
table. For $k$ tags and $d_0$ consumed singletons this
gives $2k+d_0$ distinct positions. Indeed the terminal
regions of a reply are disjoint and use no singleton.
The two sets of tags are distinguishable by $p_0$.
Use the former to compute the new exposed membership
bits and the latter to identify the virtual pivots.
It is now possible to read the new observation mismatch.
The pivot uses the positions just listed. Update each
deferred record by \eqref{rs:incorporate} even if only
other leaves were selected. Delete exactly the consumed
gate pairs and carry along the two addresses of every
real label. At zero drop keep the input selection with no tags.
On continuing, use the reached state directly. On
closing, perform an empty reversal to provide the
upper file required for restoration. The membership and observation masks always
use original labels.
Deleting a gate pair thus cannot rename an observation.

Use the shallow branch in Theorem~\ref{rs:rebuild} for
$k\le4u^8$, $d_0\le u^8$, and the full branch otherwise.
In the first case apply \eqref{rs:shallow} and
$2k+d_0\le9u^8$. At most $O(N(D+1))$ binary records
have been added since the last restart. Accounting also
for \eqref{rs:ledger}, the short update takes
$\widetilde O(Nu^{14}M^\delta)$ and the full update
$\widetilde O(Nu^{15}M^\delta)$. For a renewed search directory reinsert each marker
on the new stack with the saved length and the new
pivot, and renew the stops as above. This uses
the actual exposed answer and does not yet decide
the deferred real memberships.
\subsection{The real tests represented by a period}\label{rs:underlying}

Here we prove that a period never loses the information
needed to compare the current answer to any competing
real basis. This must be established before using the
exposed searches to guide the numerical clock.

\paragraph{Equality on all inputs.}
The variable $K_{\rm out}$ now denotes the current
exposed table at the bottom, after removing self blocks.
Use the survivor maps from Section~\ref{rs:defer} to identify
the axes with their entry positions. For exterior
vectors this convention transports each ordered wedge,
including its permutation sign when the local memory
order changes. Let $A_*$ comprise the two axes of each
exposed real label flipped an odd number of times since
entry, and one active axis for each consumed singleton.
Write $\iota$ for the inclusion on the remaining axes,
keeping all positions of hidden real pairs. Consumed
tips and their isolated partners are unoccupied in this
embedding. There is an invertible $V_*$, block diagonal
within exposed real pairs and the identity elsewhere,
such that as functionals,
\begin{equation}\label{rs:invar}
      r_{K_{\rm out}}\prod_{X\in\mathcal D}B_X
               \ \sim\ r_{K_{\rm in}}F_{A_*}^{-1}
                                 \mathcal L(V_*)\iota .
\end{equation}
Here $\sim$ is by a scalar independent of the input
and different from zero. At entry use \eqref{rs:cutin}.
For the induction, a change of outer records by a motion
preserves the bottom form and \eqref{rs:deferred}. For
one tight pivot write $A$ for the newly chosen exposed
real axes and singleton tips, $J_X$ for the virtual
choices and $\Delta=A\sqcup\bigsqcup_X J_X$. The table
just before the new self blocks $H_X$ are removed has row
\[
       \big(r_{K_{\rm out}}F_\Delta^{-1}1\big)^{-1}
                       r_{K_{\rm out}}F_\Delta^{-1}
\]
by \eqref{rs:ppt}. The denominator is nonzero by the
exposed test. The new map at $X$ is proportional to
$\mathcal C(H_X)F_{J_X}B_X$. Upon composing the new maps
with the table after removal, the $\mathcal C(H_X)$
restore the displayed row. Then the $F_{J_X}$ cancel
the matching factors in $F_\Delta^{-1}$. All operations
on disjoint leaves are even. Factors on disjoint leaves
thus commute, and the sign from ordering axes in a
toggle is common to all inputs. Only the turn $F_A^{-1}$
remains on the genuine inputs. This argument never divides
by the real vacuum coefficient with just $A_*$ toggled.
That coefficient may vanish.

It remains to account for \eqref{rs:peel} when it precedes
a turn. Write $Z$ for the block matrix used there. By
\eqref{rs:movecontraction},
$r_{ZKZ^{\mathsf T}}=r_K\mathcal L(Z)$. It acts trivially
inside cuts and on singletons, so $\mathcal L(Z)$ passes
through the deferred maps. Write $\widetilde Z$ for this
matrix at the entry positions, extended by the identity
off the image of $\iota$. Since
$\iota\mathcal L(Z)=\mathcal L(\widetilde Z)\iota$,
the change replaces $V_*$ by $V_{\rm pre}=\widetilde Z V_*$
just before the turn. In the absence of such records
take $Z=I$.

On one exposed pair $P=\{i,j\}$, $i<j$, let $V$ be the
corresponding block of $V_{\rm pre}$. The identity
\begin{equation}\label{rs:pairdual}
      F_P\mathcal L(V) F_P^{-1}
                       =(\det V)\mathcal L(V^{-\mathsf T})
\end{equation}
follows by using $F_P=F_iF_j$. This sends
$1,e_i,e_j,e_i\wedge e_j$ to
$e_i\wedge e_j,-e_j,e_i,-1$, respectively. For
$V=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
the conjugated one-axis matrix has rows $(d,-c)$ and
$(-b,a)$, and the coefficients in degrees zero and two
are $\det V,1$. This proves the identity, also for
inverse conjugation since $F_P^{-1}=-F_P$.

At a surviving axis $i$, both creation and deletion
intertwine with $\iota$. This follows by inserting the
axis at the front of a written wedge, or deleting its
$j$th letter with sign $(-1)^{j-1}$, before or after
transporting the letters. Thus
$\iota F_A^{-1}=F_{\iota(A)}^{-1}\iota$ with the same
order of toggles. By \eqref{rs:pairdual},
\[
 \mathcal L(V_{\rm pre}) F_{\iota(A)}^{-1}
       \ \sim\ F_{\iota(A)}^{-1}\mathcal L(V_{\rm new}),
\]
where $V_{\rm new}$ replaces each turned pair block of
$V_{\rm pre}$ by its inverse transpose. Singleton turns
commute with all the pair blocks. The new toggle set is
$A_*\triangle\iota(A)$ by \eqref{rs:car}. Finally restrict
the domain after consumption as in \eqref{rs:rectangle}.
Compose $\iota$ with this restriction of the axis list,
including any reordering. This proves \eqref{rs:invar}
without computing $V_*$ or a history of real bases.

\begin{proposition}[Feasibility and ties at a cut]\label{rs:realtie}
Fix any set $P$ of further changes of exposed real
labels and a set $U$ of residual singletons to consume.
At each $X$ prescribe two integers $a_X,d_X$ for the
entry fee and side sum of a change of real pairs there.
Write $c_{\rm vis}(P)$ for the sum of the current signed
pair fees on $P$ and $p(U)$ for the singleton fees.
Put
\begin{equation}\label{rs:totaltest}
        \Psi=c_{\rm vis}(P)+p(U)+
                    \sum_{X\in\mathcal D}(a_X-\gamma_X).
\end{equation}
For any such real change giving a basis, $\Psi\ge0$.
When $\Psi=0$, such a basis exists if and only if the
exposed support on $P,U$ can be completed to a nonzero
test using in each virtual leaf one star monomial of
price and side sum
$(a_X-\gamma_X,d_X-\xi_X)$.
\end{proposition}
\begin{proof}
For any choices $S_X$ of real pairs at the prescribed
grades, take the exterior product of all $B_X e_{S_X}$
with the axes of $P,U$. Its coefficient under
$r_{K_{\rm out}}$ is nonzero precisely for a basis.
Indeed, by \eqref{rs:invar} it tests at entry the
symmetric difference with $A_*$, including previously
consumed singleton tips. A change of coordinates on
one exposed pair acts by $1$ or by its nonzero determinant.
Apply the induction hypothesis \eqref{dc:fixed} on the real
dictionary at entry, initialized by Section~\ref{dc:physical}.
We need no such hypothesis on the virtual leaves within the
period. This proves the criterion
for arbitrary hidden choices relative to entry, without
requiring a tentative hidden basis as a starting point.

Expand this coefficient through the exposed tree.
For hidden leaves use \eqref{rs:loss}. For the other
leaves use their fees. At each internal branch,
contractions of opposite sides and one-axis changes
can only lower the price. The incoming supports at
these branches have even degree, since each entire
$B_X$ is even and singletons join only at the root.
Thus a positive extension also cannot increase the price.
Every surviving root summand of degree zero proves
$0\le\Psi$. The same reasoning works on the indicated
virtual choices. In particular there is no assumption on
the signs of arbitrary contacts of the bottom form.

At $\Psi=0$ only equality outputs of the deferred leaves
can contribute. In the block
$C_X(a_X-w_a,d_X-s_a)$ they span precisely the specified
star subspace by Lemma~\ref{rs:leaf}. With $P,U$
fixed, the remaining root test is a multilinear form
on these subspaces. Vanishing on all tuples of their
displayed basis vectors is equivalent to vanishing
on all tuples of the spanning responses. In each
direction expand each argument linearly while leaving
the others fixed. This also gives equivalence if a
block contains no positions, in which case there is no
nonzero test.
\end{proof}

\paragraph{The cost actually represented.}
At $P=U=\varnothing$ and $a_X=\gamma_X$, $d_X=\xi_X$,
choose all virtual inputs empty. The coefficient is
one. The proposition proves the existence of a single
real basis $(J_*,I)$ with the present exposed bits, the
present residual singleton set, and the indicated
grades in every hidden area. We next give a constructive
algorithm to find one. For guiding a motion only its
value is needed. In the notation $g$ of Section~\ref{dc:physical}
let $J_{\rm vis}$ consist only of the currently selected
exposed real labels, and let $J_X^0$ consist of the real
labels selected in $X$ at entry. Then
\begin{equation}\label{rs:represented}
       2g(J_*)=2g(J_{\rm vis})+
               \sum_X\big(2g(J_X^0)+\gamma_X\big).
\end{equation}
Indeed $c_X(S_X)$ measures precisely twice the change
from the selected real labels at entry. For any
competitor $(J,I\setminus U)$, using its own hidden
changes in \eqref{rs:totaltest} gives the identity
\begin{equation}\label{rs:tickcost}
                     \Psi=2(g(J)-g(J_*))+p(U).
\end{equation}
At a numerical state $p_i=-2\lambda_i$, so this is
$2(g(J)-g(J_*)-\lambda(U))$. Thus even though the saved
bits inside $X$ are still those of $J_X^0$, all comparisons
use the value of $J_*$.

More precisely, for a prescribed $U$ the existence of a
tie is unchanged. In the forward direction take the grades
from the real competitor. At equality the replacement by
stars in Proposition~\ref{rs:realtie} is first made just at
the cuts, keeping $P$ fixed. To make the root request, apply
Lemma~\ref{dc:ports} up the exposed tree. Only zero-sum
contacts and equal-price shear entries can contribute.
Conversely, realize a successful root choice by the
nonvanishing replies of Sections~\ref{rc:select}
and~\ref{rc:return}. This gives actual exposed and virtual
labels, possibly with a different $P$, still at equality and
with the same $U$. Add the two offsets to each virtual
grade to read $a_X,d_X$ for the reverse implication.

In such a turn $\Delta\gamma_X$ is precisely the old price
of the chosen virtual monomial, zero for an empty choice.
For any witnesses before and after the turn,
\[
  2\big(g(J_*^{\rm new})-g(J_*)\big)
     =c_{\rm vis}(P)+\sum_X\Delta\gamma_X=-p(U).
\]
Here the first equality follows by subtraction in
\eqref{rs:represented}, the second from the tight exposed
test. Changing the lengths alone changes neither the
offsets nor the hidden real costs. This is the inductive
value statement required by the clock, including during
a suspended movement.

\paragraph{The intermediate tick of one unit.}
Consider a reached position of the two-tick motion.
At $a=0,1$ we test on the real parts and the prescribed
singleton mates, omitting the source and the isolated
gates. Their prices in the dictionary are still $-a$
at the source and $a$ at each gate. In particular, at
$a=1$ the two fees in each gate pair are both odd.
Changing the gate fee alone to zero would break their
common parity. Only at $a=2$ are the source and gates
reset to zero. If one jump takes both ticks, only its
endpoints are needed.
Equation~\eqref{rs:tickcost} also applies when some
singleton fees are odd. In Proposition~\ref{rs:realtie}
the degrees below the root are even, and at the root we
add the individual integer fees on $U$. No division of
a fee by two was used. In particular, suppose the prices
at the end of the next numerical unit are
$\widehat\lambda_i$. In Section~\ref{ct:middle} the
compensating increment on idle singleton mates and the
two ticks give, after $a=0,1,2$ ticks,
\[
           p_i=2-2\widehat\lambda_i-a .
\]
Indeed the old price was $\widehat\lambda_i-1$ for
a moving singleton and $\widehat\lambda_i$ for an idle
one. The reset at the end does not change the mate
fees. Since no positive
removal was possible at the previous numerical state
and all thresholds are integral, the prospective
one-unit displacement is feasible whenever the
controller starts it. This follows from \eqref{wt:two}
at the start of the movement and the local caps in
Section~\ref{wt:moves}, before using any implementation
of the gate test. Thus \eqref{wt:lower} at these
prospective prices gives
\[
             \Psi\ \ge\ (2-a)|U|.
\]
For two removals the right side is $4-2a>0$ at $a=0,1$.
In particular, a tight exposed test there would give
a real tie by the proposition and contradict this bound.
This proves the induction step used by the two-tick
test in Section~\ref{dc:probe}. At $a=2$ use the
ordinary equality criterion again.

\paragraph{Why the exit can use the same observation.}
The real witness furnished by the proposition agrees
on every exposed bit, including any exposed private
pairs. It has the same working cost as every witness
with these hidden grades and visible bits. Hence
switching from one such witness to another does not
change either side of any comparison with a fixed
competitor made from the current prices and costs.
In particular a completed recovery can be used at a
point of interruption without consuming a new singleton.
An observation uses only the exposure set retained for
that call. It sees exactly the same comparison bits,
including the bits of labels disjoint from the recovered
support. If a new period chooses a different exposure
set it must of course test it again.
\subsection{One simultaneous choice of the hidden real pairs}\label{rs:select}

We require actual masks $S_X$ with
$(c_X(S_X),\beta_X(S_X))=(\gamma_X,\xi_X)$ and a
\emph{common} nonzero coefficient. Choosing a support
independently at each cut with a nonzero response
does not guarantee this. A scalar from one response
can cancel a pairing involving several other leaves.

\paragraph{The square to keep regular.}
Use the cut blocks $C_X=C_X(q_b,\sigma_b)$ of
Lemma~\ref{rs:leaf}, with the local $b$ at each cut.
A row $y$ supported on $C_X$ means the equality response
\begin{equation}\label{rs:design}
                    y_b+\sum_{i\ne b} y_i e_b\wedge e_i .
\end{equation}
Introduce a private direction $e_{*X}$ with the sole
contact $K[b,*X]=1$ and its alternating counterpart.
Use $K_{\rm out}$ on all ordinary directions of the
exposed table. Insert at each leaf the two arguments
\begin{equation}\label{rs:twoarguments}
            e_b,\qquad y_b e_{*X}+\sum_{i\ne b}y_i e_i
\end{equation}
in this order, adjacently. The first is fixed and the
second variable. The Pfaffian on all these arguments
is exactly the root evaluation of the product of
\eqref{rs:design}. Indeed, expand multilinearly. A
private direction must be paired to its preceding
fixed argument. Removing these two arguments incurs
sign $+1$ and leaves the scalar term. An ordinary
direction retains the pair in the indicated order.
The same expansion proves the assertion for the
empty collection of leaves, with coefficient one.

The block $C_X$ has $q_i=q_b$, $\sigma_i=\sigma_b$,
so every $i\ne b$ there has $\eta_i=-\eta_b$.
Give $e_{*X}$ this opposite side as well. Thus each
variable lies on the side opposite its fixed partner.
Take the permutation $\pi$ from leaf order in
\eqref{rs:twoarguments} to the two slot lists, rows first.
The list of sides, and hence $\pi$, is independent of the
chosen coefficients. If $E'$ denotes the row--column
square on these arguments, the pairing expansion used in the
proof of Lemma~\ref{rs:principal} gives
\[
       \operatorname{sgn}(\pi)(-1)^{v(v-1)/2}\det E',
                     \qquad v=|\mathcal D|.
\]
Indeed moving each matched column next to its row in
row order costs $\binom v2$ interchanges after permuting
the columns into matching order. In particular when $b$
is a column its private contact in the row--column
square is $-1$. Initially put $y=e_b^{\mathsf T}$ at
every variable, using just its private direction.
The square of order $v$ is regular by the forced pairing.
Only its directions, never a sum over all supports,
will be needed.

\paragraph{The physical addresses.}
Let $n_0$ be the number of axes at entry. Apply the
bidirectional address maps from Section~\ref{rs:defer}, with
a zero test for a retired axis before using a current
table address. Compute at every hidden $i$ the current
$b$ in entry addresses, eligibility in $C_X$ by two
scalar comparisons with $b$, and the current side.
Use two arrays of $n_0$ positions, numbered consecutively
from zero. At position $b$ put the private direction
and at $n_0+b$ the fixed direction on the actual axis $b$.
For a nonpivot $i\in C_X$ use its own entry position.
Mark only the two positions for each $b$ as starting
slots. The first is variable with candidates at all
$i\in C_X$, including $b$. The second is fixed.
In particular the owner of each candidate is obtained
just by the $b$ lookup, since no other cut meets $X$.
No position of an axis that was retired can belong to
such a list.

Construct a pool for each side. Enumerate its starting
slots, then give each variable slot its list of candidate
positions. In this representation a slot has a leading
position as well as its list. For a fixed slot the
leading position is that fixed axis. For a variable
slot use zero in the leading position and one at the
copy of $b$ in its list. Its leading position has a zero
row or column of contacts and will keep coefficient zero.
There is no free scalar alternative in this encoding.
The coordinate $y_b$ in the appended list itself represents
the scalar. Among the other positions the table reads
$-1$ or $1$ on the designated private contacts, zero
elsewhere on a private direction, and otherwise the exposed
rectangle at the two live positions. Thus it realizes
exactly \eqref{rs:twoarguments}
even though only real addresses and one duplicate of
each pivot have been used.

\paragraph{Returning one real answer to a determinant test.}
Apply Lemma~\ref{rc:schur} twice to \eqref{rc:biform},
first for rows and then for columns. Fixed slots keep
their units. In particular, obtain the column tests with
the rows already replaced. At the time of replacing a
variable, let $z$ be the vector on
$C_X$ giving the ratio of the determinant with that one
argument changed to the present nonzero determinant.
This is a linear test on the argument by multilinearity.
It is obtained by taking its entries on the candidate
list, scattered back to their entry addresses with zero
elsewhere. In fact $z_b=1$, since the as yet unchanged
argument consists of exactly that unit and has value one.
Every private and physical sign has already been included
when forming the table.

Form the entry test $z'$ on $C_X$ by
\begin{equation}\label{rs:pulltest}
                      z'[C_X]=T[C_X,C_X]\,z[C_X]
\end{equation}
and extend by zero. The matrix on this block is invertible.
Use the following rule with the \emph{entry} pivot $a$.
\begin{enumerate}
\item If $z'_a\ne0$, select the empty real support in $X$
and use $x=e_a^{\mathsf T}$. Necessarily $a\in C_X$, so
$\gamma_X=\xi_X=0$. The empty support has exactly this
entry row by $B_X^0 1=1$.
\item If $z'_a=0$, the nonzero support of $z'$ lies on
nonpivot axes with entry outward price $q_b-\ell^0$
and side $\sigma_b$. This is a legal query on the real
recorded branch at entry. Equivalently, with any positive
length $l$ on just that last record, it is a query at
$q_b-l$. Indeed at formation it tests the same grade
$q_b$ and all the tips shift by $-l$, while $a$ shifts
by $l$. The scalar and every pair through $a$ keep their
sums, and all other even components of positive degree
lose strictly on extension. Thus we may certify this
same query at length one. No page is recomputed using
the current pivot $b$ or the length of its cut.

Invoke the one-price response algorithm of
Appendix~\ref{full:recovery} at the saved slot of $a$
at the entry height of $X$, using the entry addresses.
It returns the actual selected real labels in $X$ and
a normalized response $(d,v_{\rm tip})$ as in
\eqref{rc:norm}. Use the row $x$ with the scalar $d$
at $a$ in place of the zero there in $v_{\rm tip}$
and the other coefficients left unchanged.
This is the equality row of that selection, up to one
nonzero scalar. A nonzero tested component implies that
its entry grades are
$(w_a+q_b,s_a+\sigma_b)=(\gamma_X,\xi_X)$, since
it contains the pair $a,i$ with $z'_i\ne0$.
Thus the whole row is supported on $C_X$, including
its scalar if present. Moreover $xz'=1$.
\end{enumerate}
In both cases return
\begin{equation}\label{rs:pushtest}
          y[C_X]=x[C_X]T[C_X,C_X],\qquad y_i=0\quad(i\notin C_X)
\end{equation}
in the appended list and the real label mask just obtained.
The value $yz=xz'$ is nonzero, equal to $z'_a$ in the first
case and to one in the second. Lemma~\ref{rc:schur} only
requires a nonzero ratio from the reply. By \eqref{rs:block},
\eqref{rs:design} is precisely a nonzero multiple
of the current equality response with this mask.
In the first case the transmission in
\eqref{rs:pushtest} is essential. The old empty
support can have a current response different from
its private direction.

Each substitution now preserves a nonzero determinant.
After the last one, multilinearity removes the individual
normalizations of the selected responses, multiplying
the nonzero value by a product of nonzero factors.
The result is exactly the product test at equality
on the chosen tuple. There are no contributions from
strictly lower prices in the full test, by the proof
of Proposition~\ref{rs:realtie}. Thus
\begin{equation}\label{rs:actuallypicked}
  S=\bigsqcup_X S_X,\qquad
  r_{K_{\rm out}}\Big(\prod_X B_X\Big)e_S\ne0,\qquad
         (c_X(S_X),\beta_X(S_X))=(\gamma_X,\xi_X).
\end{equation}
In this formula the $S_X$ consist of both axes of
every returned label. To form the bit mask, for each
original real label take the disjunction of the
reply bits over all row and column slots. Inactive
slots and the empty choice contribute only false bits.
Every other reply was produced by the specific real
call of the second case with precisely its supplied
test. Thus the implementation produces the union in
\eqref{rs:actuallypicked}. On a cut the corrected
membership bits are the entry bits toggled on that
union. Outside the cuts they are the existing exposed
bits. This description will agree with the orientation
readout after the principal pivot.

\begin{example}[Why the second test changes]\label{rs:twoleaves}
Consider the local algebra of two leaves. On each take a row
pivot $b_j$ equal to the entry pivot, and a tip $i_j$ in the
same block $C_j$, for $j=1,2$. Thus both tips are columns.
Let each block have just these two coordinates in the order
$b_j,i_j$. Let the only contacts on the four axes be
$K_{\rm out}[b_1,i_2]=K_{\rm out}[b_2,i_1]=1$ and their
alternating partners. With the private directions included,
responses $y_j=(d_j,v_j)$ give
\[
 E'=\begin{pmatrix}d_1&v_2\\ v_1&d_2\end{pmatrix},
 \qquad \det E'=d_1d_2-v_1v_2 .
\]
Replacing either initial row of coefficients $(1,0)$ by
$(1,1)$ preserves determinant one if the other is left
unchanged. Making both replacements gives zero.

Take the equal-grade block of $T$ at each leaf to be
$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$.
The first test is $z=(1,0)^{\mathsf T}$. Since
$Tz=(1,0)^{\mathsf T}$, the empty real choice returns
$y_1=(1,1)$ by \eqref{rs:pushtest}. The determinant as a
function of the second response is now $d_2-v_2$.
Thus $z=(1,-1)^{\mathsf T}$ and $Tz=(0,-1)^{\mathsf T}$.
The second call must query the old tip. Every normalized
answer has the form $x=(c,-1)$, so that $y_2=(c,c-1)$.
The final determinant is $c-(c-1)=1$ in every characteristic.
The calculation uses only the two local blocks and explains
why the procedure can allow an empty choice at the first leaf.
\end{example}

\paragraph{Bounding the selected axes and work.}
The cut row sets at entry are disjoint and each has
$r_X\ge4$. Thus $4v\le\sum_X r_X=O(M)$.
At most $r_X$ row axes were selected in $X$. The difference
between its selected row and column counts is
$\xi_X=s_a+\sigma_b$, of absolute value at most two.
Consequently
\begin{equation}\label{rs:sizeofS}
    |S|\le \sum_X(2r_X+2)=O(M),\qquad
    r_X^{\rm after}=r_X-\xi_X .
\end{equation}
This is also the number of rows exposed by the virtual
leaf, since $s$ is changed in \eqref{rs:outside} only
at $a$ and $b$, canceling if they coincide. New row
labels inside the hidden area can still differ from
the visible ones.

Enumerating the slots and candidate positions by a scan
per slot costs $O((v+1)(n_0+1))$. The sum of lengths
of all lists is at most $n_0$, and the slots add $v$
leading positions per side. In the row pool a candidate
other than a private direction is a current row. Thus
if there are $m'$ current row axes, the two dimensions
of the rectangular table are bounded by $m'+2v$ and
$2n_0+v$, respectively. Each entry takes a bounded
number of indexed probes. Neither dimension is a count
of real supports. With $t_R,t_C$ the two dimensions,
$t_Rt_C=O(MN)$. For $v>0$ use \eqref{rc:post} with
$l=v$. Both panel costs there are
$O_{F,\delta}(N v^{5/4+\delta})$ by the first alternative
of \eqref{ar:matcost}. Thus the two substitution passes,
excluding the replies, fit
$\widetilde O(NM^{5/4+\delta})$. This includes forming the
second table after the first pass, any zero leading
positions, and the slot tests. Taking the disjunctions
for the output costs $O((v+1)(p_0+1))$ for $p_0$ real
labels. If $v=0$ return an empty mask directly.

To implement \eqref{rs:pulltest}, write
$T^{=}_{ij}=[q_i=q_j]T_{ij}$. The equal-side condition
already holds for every nonzero entry. For each local
position $i$ compute
\[
      z'_i=z_i+\sum_{j\in D_X}
                     (T^{=}_{ij}-[i=j])z_j .
\]
For \eqref{rs:pushtest} start with $y=x$ and, for each
$j\in D_X$, overwrite $y_j$ by
$\sum_{i\in X}x_i T^{=}_{ij}$, always using the original
$x$. These are exactly the required block products since
all other columns are unchanged and the input vanishes
outside the required grade. The sum of both costs over
the leaves is $O(\sum_X(n_X+1)(|D_X|+1))=O(NM)$.

The only recursive costs are queries on the recorded
entry subtrees. Each variable position is processed
once, so each such subtree is used at most once,
regardless of the answers at preceding positions.
In the sum of the nonnegative node allowances of
Section~\ref{rc:cost}, the descendants of distinct cuts are
disjoint. The sum for the calls actually issued is at
most that for the full entry forest. One can also sum
Theorem~\ref{rc:whole} at the common width and use
\[
       \sum_X (r_X+1)^{5/4+\delta}
          \le\left(\sum_X(r_X+1)\right)^{5/4+\delta}
          =O_\delta(M^{5/4+\delta}).
\]
The resulting $\widetilde O(NM^{5/4+\delta})$ includes
the accesses of the saved subtree procedures to addresses
in the original, wider space. The number of cuts does not
multiply a full-forest upper bound.
\subsection{Recovering every two-axis contact by a single regular pivot}\label{rs:compile}

The successful masks determine a real basis, but a
future movement needs its contact rectangle. A test
restricted to pairs would lack the coefficients on
individual axes that determine that rectangle. We
therefore compile \eqref{rs:deferred} as an identity
of operators. This also provides the data for the odd
tests on branches meeting the cut.

\paragraph{Inserting one compulsory axis.}
For a fresh position $z$ and an ordinary position $j$
define the linear map $D=D(j,z)$ in row convention by
\[
      e_z\longmapsto e_j,\qquad e_j\longmapsto 0,\qquad
                            e_i\longmapsto e_i\ (i\ne j,z).
\]
Let $J(j,z)$ be alternating with $J_{zj}=1$ and no
other nonzero pair. Use $\mathcal L(D)$ also for a
singular linear map, defined multiplicatively on
wedges. The identity
\begin{equation}\label{rs:singular}
   \mathcal C(A)\mathcal L(D)=
                \mathcal L(D)\mathcal C(DAD^{\mathsf T})
\end{equation}
remains true. In the expansion by disjoint contracted
pairs each pairing is evaluated on the corresponding
two images, with the images of the uncontracted
axes left in their original order. This is exactly
the right side, by multilinearity, also for dependent
images.

Let $Z_0$ be any list of earlier compulsory positions,
not including $j,z$. Write $e_{Z_0}$ for their product
in list order. For every $x$ not using $z$ we have
\begin{equation}\label{rs:insert}
 \mathcal L(D)\mathcal C(DAD^{\mathsf T}+J(j,z))
                (e_{Z_0}\wedge e_z\wedge x)
             =\mathcal C(A)(e_{Z_0}\wedge F_j x).
\end{equation}
To verify it, take $\mathcal C(A)$ outside by
\eqref{rs:singular}. With no use of the new pair
$z,j$, $e_z$ goes to $e_j$ and a monomial already
containing $j$ vanishes. With the new pair used, the
position $j$ is removed from $x$ with its contraction
sign. Indeed if it was in place $t$ of $x$, exactly
$t-1$ axes intervene between $z$ and $j$.
Both operations leave the preceding word intact.
No parity condition on $|Z_0|$ is involved.

Numerically this insertion moves the old contacts of
$j$ to $z$, including its contacts with any older
compulsory positions, clears $j$ and writes the new
unit contact. If pulling back an external test column
$f$, move its $j$ entry to $z$ and put zero at $j$,
i.e., use $Df$.

To keep track of the order, suppose the operator already
obtained on genuine inputs is
\[
      x\longmapsto\mathcal L(G_0)\mathcal C(A)
                              (e_{Z_0}\wedge x).
\]
Start with $G_0=I$, $A=K_{\rm out}$ padded by zero
and $Z_0$ empty. Compose on the \emph{input side} by
one more operator. Writing the transfer, form and
compulsory word in that order gives the following updates.
\begin{align*}
 F_j&:\quad(DG_0,\ DAD^{\mathsf T}+J(j,z),\ Z_0\Vert z),\\
 \mathcal C(H)&:\quad(G_0,\ A+H,\ Z_0),\\
 \mathcal L(R)&:\quad(RG_0,\ RAR^{\mathsf T},\ Z_0).
\end{align*}
Here $H$ is supported on the genuine axes and $R$ acts
on these axes alone, fixing the others. The first line
is \eqref{rs:insert}. In the second, each contraction
in $H$ crosses the prefix twice with no net sign.
For the third use \eqref{rs:singular} and the order of
products in \eqref{rs:movecontraction}. These rules apply
in every degree, so they also track any subsequent test
on a single output axis.

\paragraph{The two insertion passes.}
Use the $n_0$ entry positions, followed by two new
ranges of $n_0$ positions each. For every $X$ use
the \emph{entry} pivot $a$ as the address within
both new ranges. Put
\begin{equation}\label{rs:offset}
            z_{\rm out}^X=n_0+a,\qquad z_{\rm in}^X=2n_0+a .
\end{equation}
The subscripts indicate the first and
second passes respectively. In particular they
denote distinct positions even if $a=b$. No two
different cuts have a common address because they
are disjoint. Pad $K_{\rm out}$ at retired and
unused positions by zero. Let $D_{\rm out},J_{\rm out}$ denote
the simultaneous insertion data for the current
pivots $b$ with $z_{\rm out}^X$, and $D_{\rm in},J_{\rm in}$ the data for
the entry pivots $a$ with $z_{\rm in}^X$. Here a $D$ is
a direct sum, extended by the identity, and $J$
is a sum extended by zero. Use analogous direct
sums $T,P$ of the $T_X,P_X$ and zero extensions
$W,K^0$ of the $W_X,K_X^0$. In particular the $P_X$
are the original products at entry, including
the shear of the cut itself. Perform
\begin{equation}\label{rs:four}
 \begin{aligned}
 A_1&=D_{\rm out} K_{\rm out}D_{\rm out}^{\mathsf T}+J_{\rm out},\\
 A_2&=T(A_1+W)T^{\mathsf T},\\
 A_3&=D_{\rm in} A_2D_{\rm in}^{\mathsf T}+J_{\rm in},\\
 K^*&=P A_3 P^{\mathsf T}+K^0,\qquad
                   G=P D_{\rm in} T D_{\rm out} .
 \end{aligned}
\end{equation}
The matrix $G$ describes transfer to the outer
coordinates. It is only ever needed through its action
on panels of test columns.

Let $Z$ be the list of both compulsory positions per
cut, first $z_{\rm out}^X$, then $z_{\rm in}^X$ for each cut, taking
the cuts in reverse order of their stored enumeration.
The same letter denotes the underlying set. For every
input $x$ on the current real axes, including any
surviving singleton axes, we obtain
\begin{equation}\label{rs:compiled}
  \mathcal L(G)\mathcal C(K^*)(e_Z\wedge x)
                 = \mathcal C(K_{\rm out})
                                  \Big(\prod_X B_X\Big)x .
\end{equation}
Axes in this formula are identified via the survivor
embedding, with the ordinary exterior signs. We take
exactly the representatives in \eqref{rs:deferred}
on the right. For one cut append on the input side, in
order,
\[
          F_b,\quad\mathcal C(W_X),\quad
          \mathcal L(T_X),\quad F_a,\quad
          \mathcal L(P_X),\quad\mathcal C(K_X^0).
\]
The preceding rules give precisely the four lines
of \eqref{rs:four} for that cut. In particular even if
$a=b$, the second insertion moves any surviving contacts
at $a$, including one with $z_{\rm out}^X$. The new
$z_{\rm in}^X$ is still fresh. All active compulsory
positions have been mapped back to ordinary coordinates
or to zero by $G$, and all unused positions remain absent
from the output.

First compose these entire maps in the order defining
$Z$. They are even and supported on disjoint areas.
To pass to the simultaneous evaluation \eqref{rs:four},
only the numerical updates for different cuts need to
commute. Their matrices act on disjoint blocks. On a
rectangle between two cuts they act on different sides,
and an added contact at one cut is fixed by every update
at another. This proves both the matrix formula and its
test-column version. Keep the same indexing order for
$Z$ in \eqref{rs:compiled} regardless of the order in
which matrix cells are computed.

\begin{lemma}[The joint principal block]\label{rs:joint}
The submatrix $K^*[Z\cup S]$ is nonsingular. With the
turn in \eqref{rs:ppt} on this entire set, its output
restricted to live real axes is the fundamental
alternating form of the corrected real basis, up to
the retained rotations within pairs. In particular
this assertion holds without invertibility of
$K^*[Z]$ or of any single leaf's principal submatrix.
\end{lemma}
\begin{proof}
Apply $\pi_0$ to \eqref{rs:compiled}.
The transfer $\mathcal L(G)$ does not affect the
scalar. The result on an ordered input $I$ reads
\[
         \operatorname{Pf}K^*[Z\Vert I]
                 = r_{K_{\rm out}}\Big(\prod_X B_X\Big)e_I .
\]
At $I=S$ the right side is nonzero by
\eqref{rs:actuallypicked}. This proves regularity.
The program specifies the block by one bit per address.
To check the signs for all inputs, give $S$ any fixed
ordering and use the ordered list $Q=S\Vert Z^{\rm rev}$
for the joint pivot. It contains exactly those positions,
once each. For a live input $x$ the inverse product is
\[
        F_Q^{-1}x=F_Z F_S^{-1}x=e_Z\wedge F_S^{-1}x .
\]
Indeed none of the compulsory axes occurs after the real
turns, so each of the remaining operations is an insertion
at the front. This applies even if $x$ uses positions of
$S$. The normalized pivot therefore gives on such inputs
the normalization at $1$ of the functional
\[
            r_{K_{\rm out}}\Big(\prod_X B_X\Big)F_S^{-1}.
\]
A reordering, for example into bit-scan order, changes
numerator and denominator by the same sign. In particular
the two-axis test uses the ordered input $e_i\wedge e_j$
with the signs of \eqref{rs:sign}. Now use
\eqref{rs:invar}. The blocks of $V_*$ act
outside $S$, so this functional is proportional to
$r_{K_{\rm in}}F_{A_*\sqcup S}^{-1}\mathcal L(V_*)\iota$.
Its normalized rectangle is the one given by
\eqref{rs:rectangle} on the genuine real changes and
all consumed singleton tips, with the surviving
coordinate changes within pairs. Congruence on a
row pair by its block is equivalent to changing the
basis columns of that pair by the inverse block on the
right. Congruence on a column pair changes the
corresponding nonbasic columns by the transpose block
on the right. Both preserve the original pair label.

For the side check, each moved position $j$ gives
its side to $z$ and changes its own side. This keeps
all old contacts and the new unit contact bipartite.
After the first insertion pass the real signs in
each cut are $\sigma$, so $T$ preserves them and
$W$ is bipartite. After the second they are $s$,
so the same assertions hold for $P$ and $K^0$.
The joint principal pivot flips the side of exactly
the selected positions. Restricted back to real axes,
the signs in each cut are therefore the entry
signs flipped on $S_X$, and all exposed real axes
and residual singleton axes keep their current signs.
Thus both ends of each real pair give the corrected
membership, just as in Section~\ref{rs:select}. Neither of
the compulsory axes survives the restriction.
\end{proof}

Henceforth write $S$ in live addresses and use $\iota$
to transport it when addressing an entry table. With
this convention the principal set above is explicitly
$Z\sqcup\iota(S)$.
\subsection{Why the whole forest has a legal restored factorization}\label{rs:normalize}

We next restore the internal positive branches. Their
shears need not be the entry shears or the last exposed
ones. The form of Lemma~\ref{rs:joint} is the new
\emph{bottom} form, and does not by itself tell us
the appropriate shears. We first give a proof using
witness monomials. We then eliminate all dependence on
these witnesses in the algorithm.

\paragraph{Which operator acts at a cut.}
Create a tree with three kinds of positive records.
\begin{enumerate}
\item An upper record is a current visible record,
with all its current local data, after removing the
virtual markers. Its support can meet many cuts.
\item At each former marker of $X$ use a single cut
record. Use its current length $\ell$, its current
pivot $b$ as output label and the prices $\bar p,p$
from \eqref{rs:outside}. Its input is the product
of the entry children. If the last entry shear and
between-child form at $X$ were $S_X^0,A_X^0$, put
the following entire local operation at that record.
\begin{equation}\label{rs:localcut}
             U_X=F_b\mathcal C(W)\mathcal L(T)F_a
                         \mathcal L(S_X^0)\mathcal C(A_X^0).
\end{equation}
\item At every strict descendant of a cut use the unchanged
entry record, including its entry local contacts. These
are called the lower records.
\end{enumerate}
Uncut real terminals use their current data. Hidden real
terminals use the entry data. This tree has root functional
$r_{K_{\rm out}}\prod_X B_X$ on its genuine input axes,
by construction. It may have an internal operation with
nontrivial action on $1$ at a cut.

\begin{lemma}[Local grades at a cut]\label{rs:shiftgrades}
On every monomial of child axes the operation $U_X$,
before the current extension, obeys
\begin{equation}\label{rs:cutgrades}
  (U_X)_{IJ}\ne0\quad\Longrightarrow\quad
   \bar p(J)\le w(I)-\gamma_X,\qquad
   \eta(J)=s(I)-\xi_X .
\end{equation}
Here the entry formation grades on the child axes are
$w,s$ as in \eqref{rs:fixed}. The total price and side
sum on the output axes have changed by
$-2\gamma_X,-2\xi_X$.
\end{lemma}
\begin{proof}
The entry contact and shear satisfy the direction
conditions at $w,s$. On every index set $I'$,
\[
 q(I'\triangle\{a\})=w(I')-w_a,\qquad
 \bar p(I'\triangle\{b\})=q(I')-q_b .
\]
The same equations hold with $w,q,\bar p$ replaced by
$s,\sigma,\eta$. These are the shifts of the two toggles
in \eqref{rs:localcut}. Between them \eqref{rs:strict}
gives a nonincrease of price and equality of side sums.
Adding the shifts proves \eqref{rs:cutgrades} without
any parity assumption on $I$. The full price changes by
$-2w_a-2q_b$ and the full side sum by $-2s_a-2\sigma_b$,
also when $a=b$. No change due to a length is included
at this stage.
\end{proof}

\begin{proposition}[Normalization for the chosen masks]\label{rs:factorback}
With the choice \eqref{rs:actuallypicked}, there is
an ordinary real dictionary with the same three lists
of records, their supports and lengths, and raw form
given by Lemma~\ref{rs:joint}. Its atomic fees and
sides are the entry ones on hidden axes with the
signs reversed on $S$, and the current ones elsewhere.
The formation price and side of every new pivot are
as follows. Here $S_Y=S\cap Y$ and for a lower record
$w_0(S_Y),\beta_0(S_Y)$ denote the sums of entry
atomic fees and signs.
\begin{equation}\label{rs:threefees}
 \begin{array}{c|cc}
 \text{record }Y&\alpha'_Y&\sigma'_{\rm pivot}\\\hline
 \text{upper}&\alpha_Y&\sigma_{\rm pivot}\\
 \text{cut }X& -q_b&-\sigma_b\\
 \text{lower}&\alpha_Y^0-w_0(S_Y)&
                       \sigma^0_{\rm pivot}-\beta_0(S_Y)
 \end{array}
\end{equation}
In the upper row $\alpha_Y,\sigma_{\rm pivot}$ are the
current exposed formation data. In the cut row
$\sigma_b$ is the fixed intermediate sign of \eqref{rs:fixed}.
\end{proposition}
\begin{proof}
Let $\mathcal B_Y$ be the composite operation of
the indicated tree below and including $Y$, and
$\mathcal D_Y$ the set of cuts in this subtree,
including $Y$ itself if it is a cut. Put
\[
 \Gamma_Y=\sum_{X\in\mathcal D_Y}\gamma_X,\qquad
 \Xi_Y=\sum_{X\in\mathcal D_Y}\xi_X .
\]
Use record descent in these sums when two supports
coincide, so a cut is counted at itself and its upper
ancestors, never at a lower record. Let $c_Y,\beta_Y$
be the two sums on the mixed atomic data before the
turn. For every choice $L$ of real pairs below $Y$
the nonzero outputs of $\mathcal B_Y e_L$ have price at most
$c_Y(L)-\Gamma_Y$ and sign sum $\beta_Y(L)-\Xi_Y$.
At equality they span the entire output star, grade
by grade, as $L$ varies. For a lower record this is the
entry invariant. At a cut use Lemma~\ref{rs:leaf}. Above a
cut, use the exposed invariant on the ordinary and virtual
inputs. For a fixed grade, each virtual input is a linear
combination of the equality components of real responses
in that same shifted grade. Expand these combinations
successively for all cuts in the subtree. The label sets
on different cuts are disjoint, so every tuple of real
responses in this expansion comes from one real choice.
A price loss cannot contribute to the equality component,
by the legal between-child contacts and the degree parity
argument of Proposition~\ref{rs:realtie}. This proves
surjectivity. In the other direction the same expansion in
the displayed star bases proves containment. This argument
uses all choices $L$, even though the simultaneous recovery
algorithm has only returned a \emph{single} tuple.

Now expand the nonzero root coefficient in
\eqref{rs:actuallypicked} as in the proof of
Theorem~\ref{rs:pivot}. Choose witness monomials
$J_Y$ recursively with nonzero actual coefficient
in $\mathcal B_Y e_{S_Y}$ and nonzero local transition.
All local inequalities, with their offsets, are
equalities on these choices. Indeed the total
adjusted price of the selected real input is zero.
A loss in any one summand is impossible because the
sum of the local offsets is fixed. In particular
$J_Y$ is empty or a pair at the old output pivot,
and in the cut and upper cases it has total price
and sign sum zero. The latter follows for each $Y$
separately from
\[
         c_Y(S_Y)=\Gamma_Y,\qquad \beta_Y(S_Y)=\Xi_Y
\]
at these records, since $S$ consists solely of the
choices in \eqref{rs:actuallypicked}.

Toggle the inputs on $S$, insert the output toggles
at the chosen boundaries, and their inverses in
the corresponding parents. Thus the subtree operator
at $Y$ becomes
\begin{equation}\label{rs:replay}
                  F_{J_Y}\mathcal B_Y F_{S_Y}^{-1}
\end{equation}
up to common sign. Its empty-to-empty coefficient
is nonzero. Real-pair choices are permuted by the
input reversal and the output stars are carried
bijectively to the stars at the tentative pivots.
Price and side differences in the new grades are
obtained by subtracting the sums on the chosen
sets, as in Section~\ref{rs:legs}. Thus the offset at each
whole subtree disappears in the new inequality
and in the new side equality. The equality
components retain their spanning property.

Check also the local maps \emph{before} extension.
For a given record let $L$ be the union of the chosen
child outputs and $J$ the chosen output of the record.
Use $w,s$ and $\bar p,\eta$ for the local input and
output grades respectively. In the cut case let
$\gamma,\xi$ be the individual offsets, otherwise
zero. We have
\[
              w(L)-\bar p(J)=\gamma,\qquad
              s(L)-\eta(J)=\xi .
\]
Extension did not affect the price of $J$. A nonzero
coefficient from $I$ to $I'$ after local toggling
comes from $I\triangle L$ to $I'\triangle J$ before
it. By \eqref{rs:cutgrades} or the ordinary rule,
\[
  w(I\triangle L)-w(L)
        \ \ge\ \bar p(I'\triangle J)-\bar p(J)
\]
and likewise with equality for the side sums.
This verifies the needed all-input grade condition.
For the total-price requirement the local totals
after reversal are
\[
  w(Y)-2w(L)=\bar p(Y)-2\bar p(J)
\]
by the total identity of Lemma~\ref{rs:shiftgrades}.
Hence the equality test for a nonzero pivot entry
in \eqref{rs:grades} is justified even at a cut.
These calculations allow odd numbers of input axes.

At a cut the two toggles inside \eqref{rs:localcut}
have even total parity. Thus all local maps are of the
class in Lemma~\ref{rs:normal}, including after the local
toggles. For clarity, the bottom-up induction of
Theorem~\ref{rs:pivot} here is
\[
 F_{J_Y}\mathcal B_Y F_{S_Y}^{-1}
        =\kappa_Y\mathcal R_Y\mathcal H_Y .
\]
The nonzero $\kappa_Y$ includes any ordering sign.
The retained ordinary operation $\mathcal H_Y$ fixes $1$.
The residual $\mathcal R_Y$ takes the actual output to
the tentative coordinates after toggling. It and its
inverse respect the grades in the respective directions,
giving inverse equality maps on the two stars, and the
price and side multiplicities agree. On a real terminal
take $J_Y=S_Y$. Both factors are the identity.

Write $U_Y$ for the old local operation, using
\eqref{rs:localcut} at a cut. Write $V\prec Y$ for a direct child. The local
map to normalize is
\[
 \Theta_Y=F_{J_Y}U_Y
               \prod_{V\prec Y}(F_{J_V}^{-1}\mathcal R_V).
\]
Indeed composition on the right by
$\prod_V\mathcal H_V$ gives \eqref{rs:replay} up to the
child scalars and a common sign. All toggles passed
between children here are even. Since the retained
operations fix $1$, $\pi_0\Theta_Y(1)\ne0$. By the local
grade calculation and the child residual properties,
$\Theta_Y$ meets the hypotheses for \eqref{rs:grades},
including equality of price totals.

Apply \eqref{rs:factor} to $\Theta_Y$. Let $M_Y$
be the matrix from degree one to degree one after
division by the vacuum coefficient. Choose a nonzero entry at equal price
and side in the column of the tentative output pivot.
Apply \eqref{rs:truncate}, keeping the resulting shear
and contraction above the retained child operations
to form $\mathcal H_Y$. Pass the remaining linear and
creation factors as $\mathcal R_Y$. The verification after
\eqref{rs:truncate} uses just \eqref{rs:grades}, the equal
totals, and the positive length. It proves the stated
properties for this residual. Its inverse at equality
transfers the spanning property of \eqref{rs:replay} to
$\mathcal H_Y$. Thus any eligible choice works, including
the one found by applying the priority rule to the
computed column. The common
parity at each formation is unaffected, since the
old signs can be reversed without changing parity,
the intermediate child changes have equal grade
multiplicities, and the two sign reversals in
\eqref{rs:outside} also preserve parity. Use the current
$\ell$ at a cut in the half-open window. For a lower
record its own entry length is still in force.

At the root the chosen output is empty. Every exposed
pair outside cuts is unchanged in this last selection,
and no singleton is used. Thus the chosen inputs
together have both sums zero, by the equalities for
the top branches. Absorb their residuals as above,
normalize using the nonzero coefficient of
\eqref{rs:actuallypicked}, and read only the scalar
output. This discards the root creation and linear
factors. Push all intrachild corrections down by
\eqref{rs:down}. All terminals below positive branches
are now ordinary pairs. By Theorem~\ref{rs:pivot} this
gives legal local tables with the required equality
spans. Since every retained operation fixes $1$, the
product of the removed scalars and ordering signs
equals the scalar at $1$ before normalization. Thus the
resulting root row is the normalization of the right
side of \eqref{rs:compiled} evaluated after $F_S^{-1}$
and projected to degree zero. By Lemma~\ref{rs:joint}
its two-axis table is exactly the recovered real form.

At each record the tentative pivot grade equals
the old output pivot's formation grade minus the
price and side sum of $J_Y$, as checked in
\eqref{rs:formation}. The actual pivot has the same
grade. For lower records subtract the entry sums
on $S_Y$, and for cut and upper records subtract
zero. In the cut case start on the output side of
\eqref{rs:localcut} with $\bar p_b=-q_b$,
$\eta_b=-\sigma_b$. This proves \eqref{rs:threefees}.
\end{proof}

\paragraph{Timing of internal corrections.}
In this normalization every strict descendant of
$X$ was processed on the \emph{entry} contacts.
The delayed operator was composed only in
\eqref{rs:localcut}. To see the importance of
the order, put $U=TWT^{\mathsf T}$ locally in $X$.
On deleting both compulsory axes without pivoting,
\eqref{rs:four} restricts to
\begin{equation}\label{rs:beforecorrection}
            K^*[X]=K_X^0+P_X U_{\bar a}P_X^{\mathsf T}.
\end{equation}
Indeed the starting exposed self block is zero,
and insertion at $a$ moves the entries touching
$a$ away from the real axes. The second summand
need not vanish. Were one to incorporate it before
the lower pivots, one would need the corresponding
changed local data. In the proof just given those
corrections reach lower branches only after the
column decisions, when they do not affect the one-axis
maps. Their final effect is accounted for on every
entry by Lemma~\ref{rs:joint} and Corollary~\ref{rs:off}.
In particular it would be incorrect to use the
restriction of $K^*$ in the lower tests and at
the same time compose the full deferred operation
at $X$.
\subsection{The two families of restoration tests}\label{rs:questions}

\paragraph{Reading the old one-axis coefficient.}
For each record $Y$ in the combined order of
Section~\ref{rs:normalize}, take the coefficient of its
\emph{old output pivot alone} in
\begin{equation}\label{rs:solo}
                \mathcal B_Y F_{S_Y}^{-1}e_i,\qquad i\in Y.
\end{equation}
At a cut the old output pivot here is $b$, even if
the entry record had a different pivot $a$. Call
this column of coefficients $u_Y$. By
\eqref{rs:replay} it is proportional by a nonzero
factor to the column at the tentative pivot of
the normalized one-axis map of the entire subtree.
Indeed $F_{J_Y}$ carries the old pivot monomial and
only that monomial to the tentative pivot monomial, up
to sign. The one-axis map is invertible by
Lemma~\ref{rs:normal} on $Y$ itself, so $u_Y$ is
nonzero already on $Y$.

To use the line, let $k$ be the tentative pivot and
$P^{\rm ch}_Y$ the direct sum of the one-axis matrices
of the \emph{rebuilt} children. With $M_Y$ as in
Section~\ref{rs:normalize} we have
\[
        u_Y\ \sim\ P^{\rm ch}_Y M_Y[:,k].
\]
Indeed $\Theta_Y\prod_{V\prec Y}\mathcal H_V$ gives
\eqref{rs:replay} up to a common factor, and a retained
child operation on one axis yields only degree one.
Hence it suffices to apply $(P^{\rm ch}_Y)^{-1}$ to
the computed line before checking the grade and the
window of \eqref{rs:truncate}. Previously rebuilt
disjoint records act as the identity here. The scalar
does not affect pivot eligibility or the ratios
at the chosen pivot. This explains why different
witnesses, and even different input orders for the
kernel calls, require no coordination of scalars.
The following computation uses neither $J_Y$ nor any
contact table that has yet to be rebuilt.

\emph{Strictly below a cut.}
Use the survivor embedding $\iota$ to address the
entry array. Write $K_0$ for the restriction of
$K_{\rm in}$ along this embedding. No real axis of
a cut has been removed. With $h$ the entry pivot,
put $f^0_Y=P_Y^{\rm ent}[:,h]$, where $P_Y^{\rm ent}$ denotes
the \emph{whole entry product} in $Y$. Extend this
column by zero elsewhere. Use Lemma~\ref{rs:odd}
with $A=K_0$, selected set $S_Y$, and test
$f^0_Y$. Restrict \eqref{rs:raised} to $Y$. This
gives $u_Y$ up to a nonzero factor by
\eqref{rs:oldmap}, applied to the entry tree. The
only contacts read for this conclusion have both
indices in $Y$, since the selected set is inside $Y$ and
so is the input $i$. There are no compulsory positions.
This rule still applies to a strict descendant with
the same support as the cut itself.

\emph{At a cut or at any upper record.}
Take the current visible product $P_Y^{\rm vis}$
of all shears below and including $Y$, with the
identity on virtual leaves. For a cut $X$ use the
identity as $P_X^{\rm vis}$. Form
\[
 f_Y=P_Y^{\rm vis}[:,h],\qquad
 \widehat S_Y=\iota(S_Y)\ \sqcup
            \bigsqcup_{X\in\mathcal D_Y}
                                      \{z_{\rm out}^X,z_{\rm in}^X\}.
\]
Here $h$ is the old output pivot. In particular
$f_X=e_b$ at a cut. Lift $f_Y$ to the $3n_0$
positions by zero extension along $\iota$.
Use the following request in Lemma~\ref{rs:odd}.
\begin{equation}\label{rs:outertest}
             A=K^*,\qquad T=\widehat S_Y,\qquad f=G f_Y .
\end{equation}
Read \eqref{rs:raised} only on $\iota(Y)$ and put
the entries back in the live order. To justify
the request observe that the whole old operator
at $Y$ has the expression
\[
   \mathcal B_Y=\mathcal L(P_Y^{\rm vis})
       \mathcal C(K_{\rm out}[Y])
                      \prod_{X\in\mathcal D_Y}B_X .
\]
This is \eqref{rs:oldmap} for the visible tree
followed on the input side by the deferred maps.
At a cut it uses $K_{\rm out}[X]=0$.
Every cut area is contained in $Y$ or disjoint from
it. Thus the identity \eqref{rs:compiled} holds on
this subtree, with the positions of outside cuts
deleted. To check this restriction directly, all
linear changes preserve the partition between the
two sides including their respective compulsory
positions. Each added contact is internal to a
single cut. Hence the principal block of the
compiled form on the indicated side is exactly
the result of compiling on that side alone. The
same holds for $G$. Crossing contacts cannot be
used in a contraction whose entire input is on the
indicated side.

In this restricted identity let $Z_Y$ be the subword
of $Z$ for these cuts. Take $x=F_{S_Y}^{-1}e_i$.
By the ordered calculation in Lemma~\ref{rs:joint},
\[
 e_{Z_Y}\wedge\iota(x)
       =F_{\iota(S_Y)\Vert Z_Y^{\rm rev}}^{-1}e_{\iota(i)} .
\]
The kernel procedure can use any order of this set.
A change of order contributes a single sign independent
of $i$, also when $i\in S_Y$. The subsequent linear
maps preserve degree, including the possibly singular
$\mathcal L(G)$. Thus reading the old one-axis
coefficient after them amounts to applying $G f_Y$
to the degree-one output of $\mathcal C(K^*)$.
This proves \eqref{rs:outertest}. In particular at a
cut $G e_b=e_{z_{\rm out}^X}$ as columns, by the first
insertion and the fact that later factors fix that
fresh position. At an upper record meeting no cut
the selected set is empty, and the trial before scaling gives just
$f_Y$ on the real positions.

In both families the selected sets are even. Each
record contains whole real pairs, and each included
cut adds two positions in the enlarged family.
Nonvanishing of $u_Y$ on $Y$ suffices for the
nonvanishing hypothesis of Lemma~\ref{rs:odd} on the
respective ambient set. Its bordered matrix therefore
has nullity one. Neither $K_0[S_Y]$ nor
$K^*[\widehat S_Y]$ has to be pivoted.

\paragraph{Two arrays with one common order of requests.}
In Section~\ref{rs:agenda} we specify a sublist of records,
one endpoint per interval. In both families issue
one request at \emph{every} endpoint. The following
description specifies exactly which submatrices are
needed, even for unused rows.

For the entry family the width is the number of
live axes. The mask at $Y$ is its ordinary membership
array and the active set is $S$. For each active axis
read its row of $K_0$ by two address translations per
entry. In the other family the active set is
$\iota(S)\sqcup Z$. For every position of the enlarged
board first take its address within its range of
length $n_0$. Apply the entry-to-current map and use
that live axis's bit of the mask $Y$, using false
if the returned address is out of range. Values of
this map at retired positions may be arbitrary and
fixed. They do not affect any active position.
The resulting masks are nonempty because every $Y$
has a live axis whose image under $\iota$ reads its
bit. They remain in postorder since inverse images
preserve both inclusion and disjointness.
The active positions among them are precisely $\widehat S_Y$
on all upper and cut requests. Indeed both addresses
in \eqref{rs:offset} read the bit of the same entry
pivot $a$, which occurs exactly in masks containing
this cut when we restrict to these requests. Read
the active rows from $K^*$ before its joint pivot.

Put the tests specified above on the rows where
their answer is needed. The remaining entries of
either test panel can be filled by the same array
rules, with fixed defaults at unused origins. In
particular a lower row of the enlarged request
may use the same current pivot test as its
cut. Run Lemma~\ref{vr:all} twice. Restrict
the enlarged answers back to the original live
positions. Take the enlarged answer if and only
if the record is upper or a cut. Mask the result
on $Y$. Nothing in Lemma~\ref{vr:all} requires
the unused systems to have a unique kernel line.
Thus this is a bounded procedure even on those
rows. The retained answers are the lines of
\eqref{rs:solo}, one per interval.
\subsection{A common postorder and its compressed data}\label{rs:agenda}

A naive table with a row of axis data for every
positive record could have quadratic size in the long
dimension $N$. We give an explicit layout with a row
of axis data per \emph{interval}. In this subsection
$v=|\mathcal D|$, $b_+$ is the number of upper
records, $b_-$ the number of entry records at and below
cuts, and $b'=b_++b_-$. We use zero-based indices.
The upper list is the file produced by the last visible
rebuild, retaining its ranges and the possible location
of each off-diagonal entry in \eqref{rs:refill}. This
includes release after an empty turn. Use the file on
the surviving axes, with its maps on real pairs and
singletons, even if the live singleton list is now
empty. Virtual markers are outside this upper list.

For the second list work in the entry addresses.
Keep on each hidden axis the entry stack up to and
including its stop, and use an empty stack on every other
axis. At an axis $i$ of $X$ use the entry head $a$ and
entry outside price $w_i+(2[i=a]-1)\ell^0$, available
by undoing higher levels of the entry stack. Thus one
saved height, stack handle, head and price per axis
suffice for this restriction. The reader of
Section~\ref{rs:prepare} jumps over a run of equal
supports and equal pivots but here emits \emph{every}
original header in postorder. At a jump of $q$ frames
with common pivot $j$, first visit the interior.
Then for $d=q-1,\ldots,0$
use the pivot's stack to read the length of the frame
$d$ from the outer end and its formation price. This
price is the incoming outer price minus the sum of
the first $d+1$ lengths, since $j$ is the pivot at
each of them. Use the same saved mask handle for all
$q$ headers. Postorder for a unary run gives exactly
this emission order. Each emitted record takes only
a bounded number of stack lookups and scalar operations. No array
of all its coefficients is emitted.

The entry stacks are from the ordinary empty turn with
binary records removed. This turn first folds its input
and makes one record per retained broad header. Thus it
has at most $4n_0$ records by Section~\ref{rs:prepare},
even before any further folding, and the second list
retains a subset of them. It contains one cut root per
area together with its entire entry subtree. The last
visible rebuild likewise takes a folded input with at most
$n_0$ axes before its deletions and keeps one output record
per broad header. Thus $b_+,b_-\le4n_0$ independently of
the number of turns. Linear scans below include the cost
of any address translations.

\paragraph{Order of insertion.}
In the second list the records for each cut form a
consecutive block ending at its root. Identify each
block by the entry pivot $a$ of that cut. The identifier
of a record is read by looking up the owner of its own
entry pivot, since every such pivot lies in that block's
area. For each $a$ scan this list for the first and last
positions with identifier $a$. Also scan the upper list
for the first position $d_a$ whose mask contains the
live address of $a$. If there is none, set $d_a=b_+$.
Every upper mask meeting the cut contains it in full.
Insert its entire block immediately before position
$d_a$, in increasing $a$ for equal $d_a$. In particular
insertions at $b_+$ append to the list. A block meets
no earlier upper record. Every later upper record either
contains the block or is disjoint from it, and two
different blocks are disjoint. The result is therefore
in postorder.

Write $t_a$ for the size of a block. For an upper
position $j$ and an offset $k$ within block $a$ the
two destination formulas are
\[
  j+\sum_{d_i\le j}t_i,\qquad
  d_a+k+\sum_{d_i<d_a}t_i+\sum_{d_i=d_a,\ i<a}t_i .
\]
The sums are over the list of identifiers. They count
precisely the preceding records. Thus the positions are
distinct and cover $[0,b')$. Fill both the forward and
inverse maps with these formulas. The scans and the
two maps cost $O((v+1)(b'+1))$.

\paragraph{Where to end the intervals.}
Retain all the upper range ends. In addition end an
upper interval when a bit changes at any of the $v$
live addresses of the identifiers $a$ between two
consecutive upper masks. In the second list use the
ordinary boundaries of Lemma~\ref{rs:compress} on
entry row sets and pivot sides, end an interval just
before and at each block root, and split whenever
a bit changes on $\iota(S)$. Each list ends its
last interval if nonempty. These tests take
$O((b'+1)(M+1))$ scalar operations, since it suffices
to compare the row bits, the pivot sides, and the
specified $v+|S|$ bits. The number of intervals is
\begin{equation}\label{rs:parts}
 c\le c_{\rm vis}+v+4m_0+2+2v+|S|=O(M),
\end{equation}
where $c_{\rm vis}$ counts the retained upper
ranges and $m_0$ the entry rows. Indeed in either
list an additional internal change of a monitored
bit can be charged to the first entry of that
axis as in Lemma~\ref{rs:compress}. In the upper
list a hidden representative is even more
restricted, since an entire virtual leaf with
a row must enter at once. The old count
$c_{\rm vis}=O(M)$ is from the visible rebuild
and $|S|=O(M)$ from \eqref{rs:sizeofS}.

Copy the two lists' end bits by the inverse map of
the combined postorder. There is no interruption of
an interval. In fact an insertion strictly inside an
upper interval would introduce the bit of $a$ there,
contrary to the test. The second list's intervals
are moved intact inside their respective blocks.
It follows also that every combined endpoint is
an endpoint of one of the two refined lists. This
is why a table of endpoint columns suffices on each
of those lists separately.

\paragraph{Computing the old columns.}
On the upper list use the stored location test from
\eqref{rs:refill} for a refined interval within an old
one. The containing interval is found by bisection on the
stored ends. For a nonpivot $i$ read the one old entry
at its possible location if this location lies in the
refined interval, and use zero otherwise. This gives the
sum of its displacements. The proof uses that these are
the data of a \emph{rebuild} with the half-open windows.
A stack obtained just after a motion may lack this
property.

On the second list an axis can have several contributions.
For each interval $[a,d)$ and axis $i$ find the first
occurrence $j(i)$ in it by bisection on the nested masks,
using $d$ for absence. Form the prefix sum $L$ of recorded
lengths in this list. The total length carried by $i$ in
that interval is $L_d-L_{j(i)}$. Working in reverse
interval order, keep for each axis its cumulative length
from the outside. If the value at $d$ is $s$, its value
at $a$ is $s'=s+L_d-L_{j(i)}$. Start at zero at the
end of the list. Postorder makes the participating
records consecutive in the stack of $i$, and unrelated
records change nothing.

To recover the sum for a nonpivot, let $C_i(t)$ be the
third sum of \eqref{rs:pilesums} on the outermost
frames of total length $t$. For $t=s,s'$ the boundary
exists by the preceding calculation and is unique by
positivity. Find it by bisection on the number of popped
frames, comparing the difference of two first sums in
\eqref{rs:pilesums} with $t$. Subtract the third sum at
the boundary from that on the full retained stack to get
$C_i(t)$. The desired displacement is $C_i(s')-C_i(s)$.
This difference is valid also for an absent axis and
when the contributions cancel. Only stack heights,
never the sizes of prices, govern the bisections.
In both lists set the pivot component of the aggregate
replacement to one exactly once.

Invoke the prescribed substitutions of
Section~\ref{vr:changes} separately in the two orders,
with the common pivot and the summed displacement
of each refined interval. The old-column argument
of Theorem~\ref{rs:rebuild} returns $f_Y$ for each
upper endpoint and $f^0_Y$ for each strictly lower
one. Retain the cut records in the second product
but at the cut itself take $e_b$ for the enlarged
request. Addressing by the inverse maps now supplies
both panels to Section~\ref{rs:questions}. The extra transfer
$G$ is costed below.

\paragraph{Data for the new choices.}
For every combined interval and live axis find the
first occurrence again, with the membership bit of
the actual record. Use the current address on the
upper list and the entry address on the second.
Bisection is valid even with coincident supports,
since membership can only grow in the interval.
To recover the masks scan the table of first occurrences.
For each cell append its address to the bucket named by
its value, using a separate unused bucket for absent
axes. A bucket is given by its length and the handle of
its array. The cell addresses can be enumerated in row
order, with the axis index obtained by remainder modulo
the number of live axes. At zero width there are no
cells. Begin each interval with all bits false. At each
record set the bits in its bucket and save the handle of
the resulting mask. Monotonicity proves that this gives
exactly that record's mask. Each cell causes one append
and at most one bit update. With the bucket and mask
handles this costs $O(b'+cN+1)$ after the bisections.

Store the targets \eqref{rs:threefees} and lengths,
using the current length at the cut. For each lower
record scan the list $S$ once, using the bit of the
record to accumulate the fee and sign sums $w_0(S_Y)$
and $\beta_0(S_Y)$. For an upper record use the old
header, and for the cut read $q_b,\sigma_b$ by
the saved cut index and current pivot, negating both
for the cut row of \eqref{rs:threefees}. These are all
scalar readings and comparisons. The two side-sum
calculations certify the signs. Only the target price
and duration are needed in the numerical rule, since all
nonzero entries at that price have the specified side.
Start the new price array by taking
entry fees on hidden axes and current fees on
all others and negating on $S$. Form the prefix
sums of lengths along the combined order. Differences
give the $L_s$ and $L_{j(i)}$ in \eqref{rs:delay}
with one subtraction each.

We verify that the single test per interval still
suffices. For a cut the assertion holds because
the interval is a singleton. On any other interval
the extra axes on passing to the next record are
ordinary column pairs, untouched by $S$. For a lower
interval this follows from the fixed entry row set
and $S_Y$. Above the cuts it follows from the
visible range property. A whole virtual leaf cannot
enter in that range, and the real pairs joining there
are not in $S$. The new row set is therefore constant.
The tentative pivot has constant side by
\eqref{rs:threefees}, and its target rises by the
preceding length at each step, since the old pivot
is reused and the subtracted amount is fixed.
The pivot chosen by the uncompressed rule in
Proposition~\ref{rs:factorback} consequently stays
the same throughout, by the new-list part of
Lemma~\ref{rs:compress}. At the first record of
the interval the bid is taken on the combined
order, including all earlier lower and cut records.
Precompute its extents and stable ranks by the procedure
of Section~\ref{rs:compression} on the combined masks.
Start with extents two, address ranks in the live order
and no preferences. Combine the precomputed data with
the preference bit from the actual preceding choices
when taking a bid.

Induct on the processed intervals. Let $P$ be the product
of shears chosen up to the current interval, excluding it.
By Section~\ref{rs:questions} the column for its last record
is $u_Y$ up to scale. Apply $P^{-1}$ to this answer. On
$Y$, the preceding shears from strictly earlier intervals
then cancel, leaving just the preceding shears of this
interval applied to the last local column, up to scale.
Indeed the product on the children of $Y$ consists of
these two groups in that order, apart from disjoint
factors acting trivially. Thus \eqref{rs:delay} and
\eqref{rs:onewindow} give exactly the uncompressed decision
at the first record and a nonzero divisor, using only
the earlier choices. The same window formula gives every
other coefficient and its position in this interval.
Use the inverse substitutions of Section~\ref{vr:changes} on the
single combined order. This completes the induction and
shows that the columns and slots agree with a normalization
of Proposition~\ref{rs:factorback}. No internal witness
or fictitious test answer is needed.

The scalar work of this subsection, excluding
substitution products, the two kernel computations
and the transfer $G$, is
$\widetilde O((b'+N+1)(M+1))$. Indeed a constant
number of bisections per axis and interval costs
$O((c+1)(N+1)\log(b'+N+2))$ probes, since all saved
heights here are $O(N)$. The bucket and bid computations
can each use $O((c+1)(N+b'+1))$ operations, and the
header and price scans cost $O((b'+1)(M+1))$.
The entry reader fits this bound by \eqref{rs:events}
plus the work of emitting $b_-$ records.
Empty lists or an empty collection of cuts cause no exceptional
calls. In particular retained masks of the same
support still have separate slots when required.
\subsection{Rectangular arithmetic at both boundaries}\label{rs:returncharge}

We give the remaining construction costs. In particular
the enlarged matrix of \eqref{rs:four} has width $3n_0$
but we must never write its whole square when $N$ is
large. Set $s=9/4+\delta$. In this subsection $r_*$ is
a common upper bound of order $M$, at least one, for
all the short dimensions used separately below.
A constant multiple of $M$ suffices. Every long
dimension is $O(N)$ since $M\le N$. In particular
$m_0=O(M)$ and there are $v\le m_0/4$ cuts. Every
regular exposed pivot toggles equally many row and
column axes. Retirements can only decrease the count.
Per insertion the new slot takes the original side
while the original position changes side, so the two
passes increase the row count by at most $2v$.
Use column axes with zero entries for unused slots
and retired positions. Reconstruct the latter positions
in the entry numbering by testing the partial inverse
as in Section~\ref{rs:defer}.
The bounds on $|S|+2v$, $c$ and $|D_X|+1$ for each
cut are all $O(M)$ by \eqref{rs:sizeofS},
\eqref{rs:parts} and the argument for \eqref{rs:ledger}. Here $D_X$ again denotes the
list of historical pivots in the stored transformation
$T_X$.

Represent each bipartite alternating form by a side bit
per axis and the rows indexed by the positive side,
with arbitrary access to all axes on the other side.
Given the two bits and indices, return zero on equal
sides, the direct entry on a row--column pair, and
the negative transpose in the remaining case. A loop
writing a table in these coordinates first enumerates
the positive indices and then makes a scalar pass over
the long axis per enumerated row. The list and inverse
array of any subset are obtained by counting the true
bits up to each position and scattering the corresponding
indices. Each such loop, if entries cost constant work,
uses $O(Nr_*)$ operations. The formulas below explicitly
pay for entries that cost more.

\paragraph{The entry products.}
At the start of the period use just the stack prefixes
under the cuts, including their roots. The procedure
of Section~\ref{rs:prepare} and the prescribed substitutions in
Section~\ref{vr:changes} give both orders of product required for
$P$ and $P^{-1}$. To see the precise representation, first
suppose all records in these prefixes are broad. Combine
consecutive shears with one pivot on each interval using
Lemma~\ref{rs:compress} with no selected axes.
There are at most $4m_0+2$ intervals over the
entire hidden forest. In an interval the factors have
the form $I+v_j e_p^{\mathsf T}$, with $v_j(p)=0$.
Every quadratic cross term is zero, so sum the
displacements using the stack differences of
Section~\ref{rs:prepare}. Write $k$ for the resulting
length. Reversing this list and negating every
displacement gives the inverse product. For either
direction take $q=2^{\lceil\log_2(k+1)\rceil}$ and
append zero displacements at one fixed valid address.
The entry width is positive. Prescribed substitutions
with input vectors $e_{p_j}+v_j$ and addresses $p_j$
now produce the product in the form
\begin{equation}\label{rs:pass}
             E=I+\sum_{j<q} U[:,j]e_{p_j}^{\mathsf T},
                              \qquad q=O(M).
\end{equation}
Repeated indices and the case $k=0$ are both allowed.
The columns of $U$ are the displacements returned by
the substitution procedure, which already combines the
different pivots. Extend these columns by zero at all
compulsory positions.

For a form $A$ and a list of output positions $I$
of length $O(M)$, put $J=(p_j)_{j<q}$. Compute
\begin{align}
   Y&=A[I,:]+U[I,:]\,A[J,:],\label{rs:cong}\\
   (EAE^{\mathsf T})[I,:]&=Y+Y[:,J]\,U^{\mathsf T}.\nonumber
\end{align}
These equations are exactly the row expansion of
\eqref{rs:pass}. They need only the two indicated
row gathers of $A$. A panel $V$ of tests on which
$E$ acts on the left uses the same second product
with $Y=V^{\mathsf T}$. For either use take
$z=q+|I|$, counting the test columns instead of
$|I|$ for a test panel. If the address range has width
$w$, pad the output width to $w+z$. Both products
then have inner dimension $q\le z$ on $z$ rows,
ignoring unused rows. Additional output columns are
ignored as well. By Lemma~\ref{ar:panel} the product
bound
\[
        O(\mathcal M_s(z,w+z))=O(NM^{s-1})
\]
includes array construction and the final additions,
since $\mathcal M_s(z,w+z)\ge z(w+z)$. For the
substitutions take $w=n_0$, $z=q$ and the same
bound by Section~\ref{vr:changes}.

For completeness, the product procedure accepts a
two-axis factor even when used on less simplified
input stacks. Write $Z_2$ for the matrix denoted by
$Z$ in \eqref{rs:peel}, the inverse of the product of
the removed two-axis shears. This distinguishes it from
the set $Z$ of compulsory positions. Peeling these towers
from the product gives $E=Z_2P$. Every two-axis
factor is below any broad factor with which it can
interact. Thus the entry inverse congruence first uses
\eqref{rs:peel}, then \eqref{rs:cong} with $E^{-1}$.
For the forward congruence first use \eqref{rs:cong}
with $E$, then form the combinations by $Z_2^{-1}$.
To do so write each row of $Z_2$ as
$\alpha_i e_i^{\mathsf T}+\beta_i e_j^{\mathsf T}$
where $j$ is its mate or itself. When $\beta_i=0$
the inverse row is just $\alpha_i^{-1}e_i^{\mathsf T}$.
When $j=i$ use $(\alpha_i+\beta_i)^{-1}$ instead.
Otherwise the inverse row is
\[
       \frac{\alpha_j e_i^{\mathsf T}-\beta_i e_j^{\mathsf T}}
                       {\alpha_i\alpha_j-\beta_i\beta_j}.
\]
Multiplication by the pair block verifies the formula.
All denominators are nonzero by invertibility.
Include the mate of every requested row as an extra
row of $I$ for \eqref{rs:cong}. Only four entries and
the two inverse rows are then needed per final cell.
The same two-term combinations act on test columns.
Each actual two-axis block pairs axes of one
side, and the inverse uses the same pairing.
Off these blocks use identity rows, also at compulsory
positions. A list before full simplification requires
the additional header work for its binary records
in \eqref{rs:events} and \eqref{rs:scancost}. At the
period entry used here there are no binary records
and the extra factors are identities.

After applying $P^{-1}$ to both sides of $K_{\rm in}$
zero out precisely the pairs of entries in the same
cut area by two membership tests and an owner comparison.
This yields the $K_{\rm out}$ of Section~\ref{rs:defer}, since
$P$ is block diagonal on these areas. Keep the original
rows of $K_{\rm in}$ as well. They suffice to access
$K^0$ at the end, by the same owner tests. The
entry subforest costs $\widetilde O(NM)$ to read by
\eqref{rs:events} and \eqref{rs:scancost}, with at most
$4n_0$ broad records after folding. Together the
cost is $\widetilde O(NM^{s-1})$, including directory
access. Reading the same stored entry data again for
the forward use of $P$ does not change this estimate.

\paragraph{Congruence by the deferred transformations.}
The two insertions of \eqref{rs:four} have only
one-axis addresses to change. In one such pass,
scatter a bit on every position $j$ being moved and
an address $j$ on the corresponding slot $z$. For
a read on $i,k$, use zero as the transported old
entry when an argument is a moved original position.
Otherwise substitute the scattered address at each
new slot and read the old cell. Add the signed unit
when the arguments are the two corresponding ends in
either order. The two tests on side bits for writing
the result use the rule in Lemma~\ref{rs:joint}.
A transferred test entry is zero at the moved original
position and the old entry at the corresponding new
one. Likewise, additions of $W,K^0$ use owner and
side tests per cell. For $W$ the local and positive
lists are those in \eqref{rs:ledger}. All these
passes cost $O(Nr_*)$.

For the second line of \eqref{rs:four} write
$A=A_1+W$. Let $I$ be the list of row axes at this
stage. To form the row part of $TA$, multiply
$T[I,I]$ by $A[I,:]$. This suffices because $T$
respects the sides. For a row in $X$, look up the
column in the presence table of \emph{that} cut.
If present, read the stored column at the given row,
and otherwise return the identity entry. For every
row outside the cuts also return the identity entry.
This handles off-block cells because the lists are
disjoint. With $z=|I|+1$ and width $3n_0+z$ the
left multiplication costs $O(NM^{s-1})$. For right
multiplication even the block of $T$ for a single cut
can have order proportional to $N$. The following
product avoids building that square.

Let $Y=(TA)[I,:]$, or the panel of transposed test
columns at the corresponding step. In both cases
we require $YT^{\mathsf T}$ and its number $b$ of
rows is at most $r_*$. Outside all cuts copy the
entries. In cut $X$ use the local formula
\begin{equation}\label{rs:tile}
      (YT^{\mathsf T})[:,X]=Y[:,X]+
                Y[:,D_X]\big((T_X-I_X)[:,D_X]\big)^{\mathsf T},
\end{equation}
where $I_X$ denotes the identity. This holds
because the remaining columns of $T_X$ are precisely
identity columns. Write $d_X=|D_X|+1$ and
$n_X=|X|$. Partition the $b$ rows into
$\lfloor b/d_X\rfloor+1$ blocks of height $d_X$,
padding unused positions and allowing a final
unused block. Use width $n_X+d_X$ and fill only
the active rows and columns with the indicated
data. Each block uses one product with inner
length $d_X-1$. The input arrays and the product
cost at most $O(d_X^{s-1}(n_X+d_X))$ by
Lemma~\ref{ar:panel}, with the same estimate for
the empty inner length. Scatter the inverse index
on the local list. For a row $i$, use the block
quotient and remainder upon division by $d_X$
and that inverse index to read the correction.
The total for this cut is bounded, up to a fixed
factor, by
\[
 \left(\left\lfloor b/d_X\right\rfloor+1\right)
       d_X^{s-1}(n_X+d_X)
 \le (b+d_X)d_X^{s-2}\,2(n_X+1)
 \le 4r_*^{\,s-1}(n_X+1).
\]
Here $D_X$ has distinct members in $X$, so
$d_X\le n_X+1$. Since the cuts are disjoint the
sum is $O(NM^{s-1})$. This explains why a large
global count of the historical pivot columns causes
no extra factor.

These procedures implement both \eqref{rs:four}
and the panel of tests in \eqref{rs:outertest}.
For the latter take the $O(M)$ enlarged tests, stored as
rows in live numbering. Give each row width $3n_0$.
At an original position in the survivor image read
the live component by the inverse address, taking
zero at every other position. Apply, in order, the
first address change, \eqref{rs:tile}, the second
address change and the forward product with its pair
combinations. On the transposed panel this gives
right multiplication by
$D_{\rm out}^{\mathsf T}T^{\mathsf T}
 D_{\rm in}^{\mathsf T}P^{\mathsf T}=G^{\mathsf T}$.
The contact additions never act on these tests.
Thus no area outside the prescribed rectangles or
their paid intermediate panels must be initialized.
The time including both
uses of the stored entry product is
\begin{equation}\label{rs:bothends}
            \widetilde O(NM^{s-1})
                   =\widetilde O(Nu^{15}M^\delta).
\end{equation}
\subsection{The complete return to real data}\label{rs:returned}

\begin{theorem}[One period boundary]\label{rs:return}
Use a real stationary dictionary at a period entry
of Section~\ref{band:middle}, with the dimensions
of Section~\ref{rs:interface}, the stack access of
Section~\ref{rs:prepare}, polynomial stack heights in
$N$ and $\widetilde O(N)$ records after folding.
From this input and the updates of Section~\ref{rs:perioddepth}
one can return the following data deterministically
at every authorized close. This includes a movement
interrupted after a whole number of numerical units.
\begin{enumerate}
\item A genuine real membership mask and the surviving
singleton mask. The former agrees with the exposed
answer on all the labels outside the cuts. The latter
is unchanged by the return. The working cost of the
real answer is \eqref{rs:represented}.
\item A stationary, fully real dictionary for those
same masks and the current prices, with the same
lower-bound and tie tests for future singleton
consumptions at these costs. This includes the new
fundamental rectangle, all positive records, and the
information needed to move or test equality again.
The same height and folded size bounds hold.
\item For each real pair exposed in this period the
small-area certificate of Theorem~\ref{rs:repair}
with $H=4u^4+2$ and $T=8u^2$.
\end{enumerate}
The additional work for both period boundaries
together, including preparing the entry data and
recovering the actual masks, is
$\widetilde O(Nu^{15}M^\delta)$. Per-turn work
inside the period is that in Section~\ref{rs:perioddepth}.
An ensuing observation on the saved set, if made,
has the separate bound \eqref{rs:repairbill}.
\end{theorem}
\begin{proof}
At the entrance make an ordinary empty turn by
Theorem~\ref{rs:rebuild}, so the file and its
labels, contacts and ranks are available and its
positive records are broad. This does not change
the real selection, prices of remaining units or
equality decisions. It bounds the number of
physical headers even on a path with many equal
supports. Create the stop and exposure lists by
Section~\ref{rs:perioddepth}. If the entrance census
immediately requests an observation, use this real
basis as it stands. Each exposed positive stop has
fewer than $4u^4$ rows, and every stop has outside
length at most $4D$. Thus the observation hypothesis
already holds, with no cut to undo. Otherwise save
the entry file including its recovery data, as well
as the table, the addresses of both legs of each
real label and the current singleton names.
Initialize the deferred data with
the identity transformations and zero strict forms.
Compute the exposed bottom table by
Section~\ref{rs:returncharge}. The induction in
Section~\ref{rs:underlying} applies at every change, including
a motion which has not reached its intended stopping
time.

At a closing call the gate and source prices have
already been reset. The endpoint of an interrupted
movement is a legal dictionary by Section~\ref{dc:probe}
and the argument following \eqref{rs:tickcost}. It
can fall short of the numerical horizon, but cannot
lie between the two ticks of a unit. In a retry there
are no new ticks. On a positive drop use the actual
exposed reversal of Section~\ref{rs:perioddepth}.
On a zero drop take the same procedure with empty
masks, retaining the answer and charging the work of
reissuing the exposed file.

In both cases take the new file of upper records
\emph{without} the markers, its intervals, the
transported hidden bits and lengths, the updated
lists of Section~\ref{rs:defer} and the two-way
addresses after deleting the consumed gate pairs.
They are all available from the last turn. If no
singleton survives, there need be no new short search
directory. Any earlier directory still occupying that
field is ignored. In particular use the new address
and price data even on this branch. The separate
entry directory for hidden choices is still valid.
Run the selection of Section~\ref{rs:select} to obtain $S$. For the real label
$j$ let $a_j$ be the current address of its first
leg and $b_j$ its membership bit before correction.
Use
\[
                    b'_j=b_j\mathbin{\mathrm{xor}}[a_j\in S].
\]
Indeed $b_j$ has retained its entry value throughout
when hidden, while $S$ consists of whole hidden real
pairs only. This computes exactly the choice made
in \eqref{rs:actuallypicked}. By \eqref{rs:invar} and
Proposition~\ref{rs:realtie} it is feasible, has the
asserted value and preserves the detected singleton
ties. The singleton bits are copied. No representative
of a virtual answer is reinterpreted as a real label.
The working cost equality is enough here. Even if
the real labels inside the cuts differ from a previous
existence witness, for every competitor the difference
in \eqref{rs:tickcost} is unchanged. On the saved
observation mask even the membership bits themselves
agree, so that its mismatch can be read either before
or after the return. Use the old working costs until
this return is finished.

Compute \eqref{rs:four}. Keep $K^*$ and the bit
mask of $\iota(S)\sqcup Z$ for the tests.
By Lemma~\ref{rs:joint} the joint principal block
is regular, so use the ordinary rectangular pivot
\eqref{rs:rectangle} on it and copy back the side
bits and rows at the live positions of $\iota$.
The two reserved ranges and every previously retired
axis disappear in this restriction. In particular
the side of each pair agrees with $b'_j$. Surviving
active tips are still basic. Their isolated gates
have not been selected, have all incident entries
zero, and are still isolated. They retain their zero
fees.

Issue the common order and both request arrays of
Sections~\ref{rs:agenda} and~\ref{rs:questions}. Their answer
lines determine the adaptive installation throughout
that order. By Proposition~\ref{rs:factorback}, use
Lemma~\ref{rs:panels} and \eqref{rs:contact} with the
returned live rectangle and the newly installed shears.
This gives the actual formation contacts after all
internal corrections. By \eqref{rs:refill} it also
gives every required price, cumulative sum, head and
pointer. Keep precisely the labels in the corrected
pair array and the unaltered residual singleton
array as the answer. For the dictionary keep the
two addresses of \emph{every} real pair, including
nonmembers. Use the side partition and address
transport of Theorem~\ref{rs:rebuild} with the
corrected bits and zero new deletions. Apply the
same permutation to the record masks, installed columns
and contact coordinates. Carry the comparison ranks
for this installation through that permutation. Indeed
stable partitions for a later mask preserve the
order within any earlier mask, by nesting or
disjointness. Thus no already made choice changes.
The rank construction in Section~\ref{rs:compression}
gives the priority tests on this real tree.

Reissue the source row with ones just at the live
gates. Clear the gate fees and the gate rows and
columns of both the bottom and the top contact
tables, excluding the source. This does not alter any
active contact or price test. Positive records contain
no gates, and an isolated gate remains zero under every
row and column operation just used. The stored
contacts and compressed positive records support
the same pushes, changes of length and removals
as at an ordinary restart, by Appendix~\ref{full:archive}.
The terminal and internal pages of Section~\ref{rs:pages}
can now all use original labels. Thus the
recovered test and the next working dictionary
come from one and the same numerical calculation.

We verify the observation certificate even if a
change inside a cut moved many individual axes.
Follow an exposed label's path in the upper file
before restoration. Take the first record whose
length through the record exceeds $4D+\theta$,
or the terminal pair if there is none. By
Lemma~\ref{rs:sight} it has at most $H$ rows and
outside length at most $8D$. In the first case
it has no hidden descendant, since the length
already traversed would exceed the bound above
that descendant's marker. All its row bits are
therefore unchanged on return. More generally
every upper record has its previous row count
because each entire cut it contains has the
same number of rows as it did in the exposed
file, by \eqref{rs:sizeofS}. Between entry
and closure the cut's row count itself may have
changed by two. The upper records retain
their supports up to renaming and retain their
lengths, by \eqref{rs:threefees} and the construction
of the order. The inserted records lie off the
path, so also in the terminal case the total
outside length still fits the allowance.

In the reissued stacks each ancestor on that path
has one frame, with exactly this length. Its head
is stored on every member of its support at the
same depth from outside. No other part at that
depth uses the head, since it belongs to its part.
The same head test works also for the terminal pair. Hence
a witness in the tree is a witness in the actual
head and length arrays. No search for this witness
is needed by the descent in Section~\ref{rs:repairsec}.
If requested, recover it by the bounded scan of
Section~\ref{rs:perioddepth} and read a bit at each
row address to count the rows with that head and
depth. This costs $O(D+M+1)$ probes per exposed leg.

\roomforproof{26}
To sum the costs, the entry clean-up and any empty
visible turn at the end fit the full bound of
Theorem~\ref{rs:rebuild}. Binary records incurred in
the short interval have charge $O(N(D+1))$. The
directory, stop and label operations cost at most
$\widetilde O(NM(D+1))$ at these two boundaries.
The selection of $S$ and all its actual recursive
queries have charge $\widetilde O(NM^{5/4+\delta})$
by Section~\ref{rs:select}. The congruences and transfers
have \eqref{rs:bothends}. The enlarged pivot has
short dimension $O(M)$ and long dimension $O(N)$
as shown there, so its cost is the same by the
rectangle argument of Theorem~\ref{rs:rebuild}.
In the two families of requests the respective
short parameters of Lemma~\ref{vr:all} are
$|S|+2c+1$ and $|S|+2v+2c+1$, both $O(M)$.
Their active rows take $O(NM)$ scalar work to gather.
The lemma and Section~\ref{vr:changes} therefore cover all
remaining kernel and substitution work in
$\widetilde O(NM^{5/4+\delta})$. The upper and
lower input orders and the combined output order
each have $O(M)$ intervals and $O(N)$ records.
In particular each output stack has height $O(N)$
and the next observation has the required folded
size bound. The row count on output is bounded by
twice the extended trial height by \eqref{rs:room}.
Thus the scans in Section~\ref{rs:agenda} and all
state and page reconstruction by
Theorem~\ref{rs:rebuild} and Appendix~\ref{full:archive}
fit the same cost bound. The extra label, gate
and witness passes cost
$\widetilde O(N(M+D+1))$ at most.
Finally $M(D+1)=O(u^{14})$ and $M^{5/4}=u^{15}$.
There are only a constant number of full product
or substitution passes at the boundaries. This
proves the stated estimate without a factor for
the number of internal turns or the number of
competing real supports.
\end{proof}

\subsection{Dimensions, masks and calls at a transition}\label{rs:interface}

We verify the concrete parameters for the preceding procedures
and for their use in Section~\ref{sec:bands}. To distinguish
the physical sizes from the dimensions of the original instance,
denote the height of the extended trial by $m_*$ and its number
of pairs by $p_*$. The latter includes the private labels.
Assume $m_*\ge1$, $u\ge1$, $28m_*+5\le M=u^{12}$ and
$M\le N=4\cdot40960(m_*+2p_*)$. As before,
$D=u^2$, $h=u^4$ and $B=u^8$. Only the inequalities for these
integers will be used. In particular we need no lower bound
on a difference such as $h-2$.

\paragraph{Physical and selector arrays.}
With $t$ live singletons, the physical height $d$ and width
$n$ of Section~\ref{dc:physical} satisfy
\begin{align}
 d&=m_*+t\le 2m_*,\qquad
 n=2p_*+2t,\qquad d\le n, \label{rs:room}\\
 14d+5&\le M,\qquad 13(n+1)\le N,\qquad
 2(n+7d+3)\le N,\notag\\
 m_*+p_*+n+1&\le N .\notag
\end{align}
Indeed $2|J|+t=m_*$ in a real completion. Thus
$m_*-t$ row positions are occupied by selected
pair ends and the other $2t$ by gates and their
partners. This gives $d\le n$ and $n\le2p_*+2m_*$,
from which the displayed inequalities follow.
These same counts hold with a new side assignment
on hidden axes. The pivot along a tie is balanced
between sides. When $d_1$ singletons are consumed
each active tip used is flipped from row to column,
and its isolated gate is still a row. Deleting both
therefore reduces $d$ by $d_1$ and $n$ by $2d_1$,
exactly accounting for the new value of $t$. A
return preserves that count by \eqref{rs:sizeofS}.

For \eqref{ord:dims}, a live part that is itself a pair
of columns uses no shared group. Each remaining group
has at least one row. This follows from Lemma~\ref{rs:compress}
for a broad real group and from the row bound
$4h-2\ge2$ for a virtual leaf. A shared terminal pair
has a row by the rule for pure columns. Distinct groups
are disjoint. Consequently
\[
 \begin{gathered}
 b_0\le d,\quad h_0\le d,\quad a_0+2c_0\le n,\\
 k=b_0+h_0\le 2d,\quad
 r_o=2k+t\le5d,\quad
 r_o+2p_o\le9d+2n\le N .
 \end{gathered}
\]
Indeed $4k+t+2a_0+2c_0\le9d+2n\le11n$.
Thus the standard row and width limits $M,N$ apply also
to the ordinary solve. Its first $k$ pairs and last
$t$ units form the designated unit basis, so the
coordinate array for a bounded call takes just
$O(r_o(r_o+2p_o))$ operations by Section~\ref{ord:products}.
A call made with $t>0$ has $r_o>0$. At $t=0$ the
decision that no singleton can be consumed needs no call.

\paragraph{Movement and archive sizes.}
For a common outer movement or rule~3 write $s$ for
the window parameter, independently of any matrix exponent. Use $s=1$ when
the stage-entry singleton count exceeds $h$, and $s=h$
otherwise. Suitable capacities in
Section~\ref{dc:transfer} and Theorem~\ref{dc:dense} are
\[
 K=20(d+1)+m_*+s^2,\qquad W'=20(n+1)+m_*+s^2 .
\]
The $m_*$ test rows and the source fit since
$d+1+m_*\le K$. We have $s^2\le M$, $K\le W'$,
$K\le4M$ and $W'\le4N$, by \eqref{rs:room}.
Indeed $20(d+1)+m_*\le41m_*+20\le3M$, while
$20(n+1)\le20N/13$ and $m_*+s^2\le 2N$.
For the separate long trial of rule~3 keep both padded
sizes, including $s^2$, and use $\lfloor\sqrt K\rfloor$
as the new arithmetic window and $4N$ as the outer
bound $U$ in Theorem~\ref{dc:wide}. Here $W'$ is
the local width parameter of that theorem.
A fresh normalized list has at most
$4n\le10n\le N$ broad records and no binary
records by Section~\ref{rs:prepare}. Its ordinary intervals number
at most $4d+2+|T|\le6d+2$, since the selected axes are
balanced and $|T|\le2d$. Use $d,n$ here just before the turn providing the
list. In particular before a movement use an empty
turn with $T=\varnothing$, keeping both dimensions.
On each axis there is at most one nonzero displacement
per interval by \eqref{rs:refill}. Thus for this fresh
real refill \eqref{arx:extent} gives
$A\le n(6d+3)+4n\le10000UK$. We have
$M_0\le4n\le10U$, at most $6d+2\le16K$ such entries
per axis, and each input stack has height at most the
number of actual records. These are the requirements
of Section~\ref{arx:old} in Theorem~\ref{dc:time}.
A repeat from the same input does not add its
discarded stack to the next input.

At a period boundary put $n_0,d_0$ for entry width and
height. Each cut accounts for at least $4h$ entry
rows, so $v\le d_0/(4h)\le B$ and
$|S|\le2d_0+2v$ by \eqref{rs:sizeofS}.
Each of the lists before insertion in Section~\ref{rs:agenda}
has at most $4n_0$ headers and the entry row count
there is $m_0=d_0$. In particular
\[
 \begin{aligned}
 b'&\le 8n_0,\qquad |S|+2v\le 6d_0,\\
 c&\le (6d_0+2)+3v+4d_0+2+|S|
                         \le 17d_0+4
 \end{aligned}
\]
by \eqref{rs:parts}. Thus the enlarged width $3n_0$,
the short parameter $|S|+2v+2c+1\le40d_0+9$
and the scalar extent at the return fit constant
multiples of $N,M$ and $NM$, respectively. If a
later movement needs a fresh list, the ordinary empty
turn on the returned data provides it. In particular
the enlarged intervals are not compounded over periods.

\paragraph{Sizes at an observation.}
For an $a$-row, $b$-axis component the local long
movement needs no test rows. The capacities
$20(a+1),20(b+1)$ of Lemma~\ref{rs:piece} include its
one source. When $a=0$ a flat pair needs only the
fee update. One can take numerical
slack $1/12$ for the local passes as well as the
full contact constructions in this repair. Then
$3/2+1/12<2$ locally and $M^{5/4+1/12}=u^{16}$
globally. This choice imposes no lower bound on the
external slack $0<\delta\le1/2$ in Section~\ref{sec:bands}. For the two choices
$H=h+2$ in the upper band and
$H=4h+2$ in the middle,
\[
 (h+3)^3\le 64 M,\quad (4h+3)^3\le343 M,\quad
 (8D+1)^2\le81h,\quad M+8D+1\le10M .
\]
Indeed $h^3=M$ and $D^2=h$. Thus the component
term \eqref{rs:componentcost} has coefficient $O(M)$
and the ascent term in the proof of \eqref{rs:repairbill}
satisfies $(M+8D+1)(8D+1)^2\le810Mh=810u^{16}$.
This also covers the smallest scales.

\paragraph{Masks and positive drops.}
At either outer band, let $t_{\rm stage}$ be the
number of singletons when the stage starts. On making
a fresh census, save the bit
\[
 E_i=[\,t_{\rm stage}\ge u^5\,]\,
     [\,\#\{\text{rows of the owner of }i\}\le h\,] .
\]
The test covers all trial labels. Scan the $d$ row
addresses once, incrementing the counter indexed
by the current top head. Read that counter via
the first endpoint of each label. This takes
$O(d+p_*+1)$ operations. Both ends are in the
same top part. In the lower band the mask is empty.
In the upper band the omitted owners have at least
$h+1$ rows each, so their number is at most
$M/(h+1)\le B$. When a positive-drop tie is accepted,
reenter the guard with this very mask, even for a
maximum tie and even if the live count falls below
a threshold. No movement intervenes in this loop.
Indeed a broad owner keeps its whole support in
the turns and the row change in \eqref{rs:formation}
telescopes to the difference of its last and first
pivot signs. A binary owner remains a pair, whether
peeled or retained. Thus every saved visible pair
is still in a part with at most $h+2$ rows. Owner
names can change, but the classes of labels and the
bound on the number of omitted owners persist.

The guard tests the mismatch on $E$ against $B$
before testing whether any singleton remains.
At or above $B$ copy the memberships on $E$ to the
marks, retaining the marks on its complement. Perform
Theorem~\ref{rs:repair}, then compute a new census
and repeat the guard. With lower mismatch and no live
singleton exit this loop. Otherwise use \eqref{ord:fees}
with the initial routing parameter $t_{\rm stage}$
even if the current $t$ is smaller.
Zero drop stops this loop with the input state, by
Proposition~\ref{ord:calls} and Lemma~\ref{ord:remove}.
Indeed zero drop gives zero gain and distance, whereas
a nonmaximum answer requires positive gain and a
crossing of the positive cutoff. This test uses only
the resulting count, so it requires no certificate of
maximality as input.

In the middle band start a period with all trial
labels $E_0$ and take
\[
 E=\{i\in E_0:a_i\notin\textstyle\bigcup_{X\in\mathcal D} X\},
\]
where $a_i$ is the entry address of the first leg.
The cuts contain whole pairs. There is no exception
for private labels in either test. If a broader
comparison statement allows a further set $E_1$
outside this mask with at most $d_1$ changes for
drop $d_1$, here one takes $E_1=\varnothing$.
The internal and exit tests read the same bits of $E$.
A middle call always supplies $B$ as its
routing parameter in \eqref{ord:fees}. In particular
if $t$ falls below $u^5$ while a retry is pending,
the next call is still the bounded middle call at
width zero. Exit to an outer band is tested after
settling the tie as in Section~\ref{ct:middle}.
After an observation the next period constructs
its own mask, even on a retry. The return works
at an interruption within a movement as well, since
Theorem~\ref{rs:return} uses the actual current
price and stacks. The visible bits it produces
agree with the ones tested, so the repair on the
real dictionary sees the very mismatch that
requested it.

To check the short case directly, suppose the
initial and final mismatches of a call on this
mask are below $B$ and $d_1<B$. A real tag used
by the visible turn flips a distinct real label.
Thus the number of such tags in $E$ is at most the
sum of the two mismatches by the triangle inequality
against the unchanged marks. Add at most $d_1$ for
the optional extra set and at most $v$ for virtual
tags, one per cut. The actual number $k_1$ of tags
and the number of selected axes are bounded by
\[
                  k_1\le2B+d_1+v\le4B,\qquad
                  2k_1+d_1\le9B.
\]
In this algorithm even $k_1\le2B+v\le3B$ since
$E_1=\varnothing$. These estimates justify the short
branch of Section~\ref{rs:perioddepth}. Conversely if
the short branch's test fails on a call beginning
below $B$, the drop is at least $B$ or the exit
mismatch is at least $B$. No bound on the number
of real changes per selected top owner is needed for
this implication.

\paragraph{A request that has to attain the maximum.}
A separate case occurs after the unequal movement
of rule 3, which admits no observation within the
call. The ordinary input includes the $k$ designated
pairs, their completion and the $t$ singleton rows.
The following dispatch gives both the correct maximum
and a bound on all trials. Put $L_*=32B$. Start with
the ordinary call of \eqref{ord:fees} for the
\emph{actual} count $t$. For $t<u^5$ use the direct
search to completion with a fresh conversion at each
test, the fourth procedure of Proposition~\ref{ord:calls}.
For $u^5\le t\le B$ take single moves with cutoff $L_*$,
and for $t>B$ use the cube-root schedule with that cutoff.
Count the unequal bits of the designated and returned
ordinary pair masks. If $t\ge u^5$ and this distance
reaches $L_*$, repeat from the original designated
input by the following rule, including in case of equality.
\begin{enumerate}
\item For $u^5\le t\le B$ use the single-move solve with
cutoff $r_o$.
\item For $B<t\le u^9$ use the full cube-root solve.
\item For $u^9<t$ use the cube-root solve with
cutoff $\min(r_o,tu)$. If its measured distance
reaches this new cutoff, start the full square-root
solve from the original designated input.
\end{enumerate}
A result below its cutoff is maximum by
Proposition~\ref{ord:calls}. For gain $g>0$ the
distance is at most the sum of the two set sizes,
$2k+g\le r_o-g<r_o$. For zero gain the distance is
zero. Thus cutoff $r_o$ is full. An overshoot at
another cutoff is allowed. Keep the designated
input for all runs and write each run's output
into its own work arrays. Each scan for distance
or gain costs $O(r_o+2p_o)$. Only the last answer
is passed to the physical exchange, so the changes
of singleton and real masks are made just once.

There are at most three solves. In units of
$\widetilde O(NM^\delta)$ the first bounded cube-root
trial costs $O(M^{4/3})$. The second cutoff
$\min(r_o,tu)$ can exceed $32B$. Use the full bound
\[
 O(r_o^{4/3}+r_o\,r_o^{2/3})=O(M^{5/3})=O(u^{20})
\]
for this run and also for a cube-root run with cutoff
$r_o$. A full square-root trial costs $O(M^{3/2})$.
For the direct search at $t<u^5$,
$g+1\le t+1\le u^5$, so $(g+1)M^{5/4}\le u^{20}$.
In the single-move procedure for $u^5\le t\le B$,
the gain in \emph{each} run is at most $t/2\le B/2$
by Lemma~\ref{ord:remove}. Its bound from
Proposition~\ref{ord:calls} is therefore at most
\[
 O\!\left((1+B)M+\max(32B,M)\sqrt M\right)
                     =O(u^{20}).
\]
Finally, one full support recovery and one reversal
use coefficient $O(u^{15})$ by Theorems~\ref{rc:whole}
and~\ref{rs:rebuild}, since $M^{5/4}=u^{15}$.
Thus all trials, including every discarded result,
and the physical exchange fit one $O(u^{20})$
allowance. The weighted retries in Section~\ref{band:retries}
are separate. They resume with an already committed
new basis.
\clearpage
\section{Writing the certificate at the end of a pass}\label{full:terminal}

The last positive edge of the numerical tree is gone when the last
singleton is removed. Every positive cut would have to split the
live set oddly. Its array slots may still be present. The other
forest, which records changes of coordinates, may retain positive
branches. We use this second forest to prove the hypotheses of
Appendix~\ref{app:terminal} and to print the next certificate.
The construction has two descriptions. For correctness we can
create an auxiliary pair for a whole chain of records and locate
a column strictly inside an edge. For execution we find the
chain boundaries, compute each output entry from these and
the archived contacts, then compress the printed matrix as in
Section~\ref{wt:pack}. In particular no enumeration of the
interior positions is required.

\subsection{A physical pair for a run of positive records}\label{ft:wire}

\paragraph{The input to the conversion.}
Use local dimensions and zero-based array indices throughout
this appendix. Write $m$ for the height of the incoming
extended instance,
$p_*$ for its pair count, $n=2p_*$ for its number of axes and
$J_0$ for the final complete basis. Here $J_0$ still includes
every private pair of the incoming certificate. There are
no dummy positions left. The current pair address and its
mate give a bijection from the $2p_*$ legs to the physical
positions. The two legs have side sign $+1$ on $J_0$ and
$-1$ otherwise. Initially these statements are the basis
layout of Section~\ref{dc:physical}. A basis change exchanges
both legs of each changed pair, deletes exactly the consumed
dummy positions and relabels the remaining positions bijectively.
A movement changes neither the underlying labels nor their
sides. A period returns to the physical labels at its release.
Thus the assertions follow through the last update, including
a last release.

Give the original leg $i$ its fee $w_i$ at the bottom of its
stack. On the two legs of pair $a$ these sum to $-2g_a$ on
$J_0$, $2g_a$ otherwise. They come from the physical pair
split of Sections~\ref{dc:physical} and~\ref{full:restore},
including the last repricing. Use all contacts at the
stored levels, without applying the equality mask. At
a node write $C$ for the interchild block, $h$ for the
pivot, $d$ for the length and
$T e_i=e_i+\alpha_i e_h$ for its coordinate change.
Thus $\alpha_h=0$. At the inside prices $p$,
\begin{equation}\label{ft:support}
  \alpha_i\ne0\ \Longrightarrow\
      i\text{ is in this node},\qquad
      \sigma_i=\sigma_h,\qquad p_i\ge p_h .
\end{equation}
All contacts of $C$ are legal at $p$.

Start with the full root matrix and undo the nodes from parent
to children. At a node replace a continuation $B$ by
$C+T^{\mathsf T}BT$, extending $C$ by zero and $T$ by the
identity outside that node. The transpose is fixed by the
conventions in Section~\ref{rs:legs}. There $S_X=T^{\mathsf T}$
acts on rows and the uncontracted contribution of $C$ below the
children is $P_X^0 C(P_X^0)^{\mathsf T}$, with $P_X^0$ the direct
sum of their maps. Thus successive substitutions recover the
uncontracted form $K$ by \eqref{rs:oldmap} and \eqref{rs:contact}.
In particular $C$ includes the strict contacts.

\paragraph{Which full comparisons reach the terminal form.}
We prove \eqref{dc:fixed} by induction in the order in which
the computation reaches real boundaries. At such a boundary
with current selection $J_b$ and residual
singletons $I$, take a target $(J,I\setminus X)$, $X\subseteq I$.
Use the support $U$ consisting of the legs of $J_b\triangle J$
and the active tips of $X$. The assertion is that $r_K(e_U)$
is nonzero exactly for a basis. Here $r_K$ reads the empty
coefficient after contraction by $K$, as in Section~\ref{rs:spin}.
By the two-axis elimination in the proof of \eqref{rs:ppt}
this is the regularity test for $K[U,U]$, including the empty
restriction. Initially common basis columns are units. Removing
their rows and columns leaves the coordinates of the incoming
columns on the outgoing rows. Regularity of the associated
alternating block is precisely the square nonsingular test for
these coordinates, by Section~\ref{dc:physical}. This covers
targets of every cardinality.

Branch formation and opening preserve this assertion by
Proposition~\ref{dc:branch}. A change of leaf coordinates
within a real pair acts on the input word by either one or
the nonzero determinant of that change, since both legs are
used together. Relabelling only changes the ordering sign.
These observations apply also to the rotations in a reset or
in Theorem~\ref{rs:repair}. At a real pivot with support $D$
use Theorem~\ref{rs:pivot} and \eqref{rs:ppt}. For a new test
$U$ pulled back to the surviving addresses,
\[
       r_{K'}(e_U)=\pm\gamma^{-1} r_K(e_{D\triangle U}),
                 \qquad \gamma\ne0
\]
in the coordinates of the pivot. Indeed the product of
insertion-plus-deletion operators toggles each axis of $D$
once. The old test for this target uses exactly $D\triangle U$.
The consumed tips are in $D$ alone and the real pairs toggled
twice disappear. This proves the induction at a pivot.

For the induction step across a deferred period we already have
\eqref{dc:fixed} at entry, as required by
Proposition~\ref{rs:realtie}. Within the period
\eqref{rs:invar} transports the full
functional up to a common nonzero scalar, a change within exposed
real pairs and the recorded toggles. The partial toggles alone
can give a zero empty coefficient. At release use the \emph{joint}
support of Lemma~\ref{rs:joint}, including the recovered choices
inside the hidden parts. Its coefficient is nonzero, so the last
display applies with all those choices included. By
Proposition~\ref{rs:factorback} and Theorem~\ref{rs:return} the
normalization gives the real dictionary for that corrected
basis. The functional identity determines individual contacts
as well. Divide by the nonzero value on $1$ and evaluate on
$e_i\wedge e_j$ to read the $(i,j)$ entry. Thus the induction
reaches the terminal dictionary even at a final release.
With $I=\varnothing$ the substitution is regular on the legs of
$J_0\triangle J$ exactly when $J$ is a complete basis of the
incoming matrix. The argument only uses nonzero scalars, so
the ordering signs cause no restriction in characteristic two.

\paragraph{An invariant for arbitrary continuations.}
Process the forest in the reverse direction, from children to
parents. Construct an alternating matrix $A$ on all original
legs and some new auxiliary pairs. The two ends of an
auxiliary pair will be called outward and inward. A port
$u_i$ for each original leg $i$ is either the original leg
or an outward end. These ports are distinct. Every position
$x$ has an anchor $a(x)$, its original leg, with
$a(u_i)=i$. The two ends of an auxiliary pair have the same
anchor. For an alternating $B$ on the legs let $[B]_u$
denote placing $B$ on the ports, zero elsewhere.
Maintain the following properties.
\begin{enumerate}
\item For any union $S$ of complete original pairs, on the
left keep the corresponding original legs and \emph{all}
auxiliary positions. Then
\begin{equation}\label{ft:models}
 A+[B]_u\text{ is regular there}
 \quad\Longleftrightarrow\quad
 M(B)[S,S]\text{ is regular}.
\end{equation}
Here $M$ applies the substitutions of the already processed
nodes in reverse order. In particular the test holds with
an arbitrary continuation, including one that omits an
original pivot.
\item Keep for the proof an integer pseudometric $\rho$ on
all positions and a centre $o$, and put $h_x=\rho(o,x)$.
All positions have a sign and a fee $\pi_x$. An entry of
$A$ can be nonzero only within one current component, joining
opposite signs and satisfying
$\rho(x,y)\le\pi_x+\pi_y$. Its component is that of its
anchor. The port $u_i$ has sign $\sigma_i$ and fee
$p_i+h_{u_i}$ at the current price. At every position
\[
               \pi_x-h_x\equiv p_{a(x)}\pmod2 .
\]
The fees of an original pair keep their sum, and its two
legs stay together at distance zero.
\item The auxiliary pairs index a laminar list of cuts.
Each pair has opposite signs, is separated by precisely
its own cut, and its fees sum to the length of that cut.
Every old side lies inside a single current component.
Original pairs are never split. The cut formulas for
depth and distance hold on the \emph{fixed sites}, namely
the positive original legs and both ends of all auxiliary
pairs. These are all potential output rows.
\end{enumerate}
Initially take $A=0$, $M(B)=B$, all distances zero, each
original pair its own component, each leg its own port
and anchor, and $\pi_i=w_i$. At a formation first join the
children into one component and add $[C]_u$. This replaces
$M(B)$ by $M(C+B)$. Legality holds since a new contact has
$p_i+p_j\ge0$ and the distance between its ports is at
most the sum of their depths. This step does not move
any position.

The remaining step at this node must replace the new
continuation by $T^{\mathsf T}BT$. Increase the price of
$h$ by $d$ and decrease all other prices in this node
by $d$. We give three rules. A broad node is one with
at least three axes. The runs of broad nodes are the
classes of Section~\ref{rc:route}, equivalently maximal
consecutive chains with identical row set and pivot.
All other children in a continuation of such a chain
are column pairs.

\paragraph{Opening a new cut at the bottom of a run.}
Let $L$ be the positions whose anchors belong to the
current node. Add the outward and inward positions $u,v$,
anchored at $h$, with respective signs $\sigma_h,-\sigma_h$
and fees $p_h+d,-p_h$. Use $u$ as the new port of $h$.
The new entries, apart from their alternating transposes, are
\begin{equation}\label{ft:wireform}
        A_{uv}=1,\qquad A_{v,u_i^{\rm old}}=
                  {\bf1}_{i=h}+\alpha_i .
\end{equation}
All other old entries are unchanged. In the pseudometric
begin both new positions at the centre, then add the cut
$L\cup\{v\}$ of length $d$. In this and every later metric
update the centre belongs to the complement. Adding the cut
means adding $d$ times the absolute difference of its two
membership bits to each distance, so the triangle inequality
is preserved. The depths are zero and $d$ for $u,v$. Give the
same side and length to the printed cut. Every old side lies
wholly inside or wholly outside
$L$, and both ends of an old auxiliary pair are on the
same side. Old internal contacts have unchanged distances.
For $A_{v,u_i^{\rm old}}\ne0$ the distance is the old
depth of $u_i^{\rm old}$, and the fee sum covers it by
\eqref{ft:support}. The contact $uv$ is tight. The fee
identities at the nonpivot ports follow from the depth
increments. The new port has fee $p_h+d$. Every old position
in $L$ gains depth $d$, so the congruences follow from
$d\equiv-d$ modulo two. At $v$ we have
$\pi_v-h_v=-p_h-d\equiv p_h+d$ as required. The new pair
alone is split and its fees sum to $d$.

To prove \eqref{ft:models}, on the retained coordinates the
row of $v$ imposes
\[
           x_u=\sum_i({\bf1}_{i=h}+\alpha_i)x_{u_i^{\rm old}},
\]
where omitted positions have coordinate zero. Set $x_u$ equal
to the displayed right side plus a fresh variable $s$. This
triangular change, with determinant one, is made on \emph{both}
arguments of the alternating form. On $s=0$ the vector of new
port coordinates equals $T$ applied to the vector of old port
coordinates, since only coordinate $h$ is replaced. Ordering
$s,v$ before the old retained positions gives the matrix
\[
    \begin{pmatrix}
      0 & 1 & w^{\mathsf T}\\
      -1& 0 & 0\\
      -w& 0 & D
    \end{pmatrix},\qquad
    D=\left.(A+[T^{\mathsf T}BT]_{u^{\rm old}})\right|_{\rm old}.
\]
Here $A$ is the board just after installing $C$ and $w$ is
immaterial. Expanding at row and column $v$ leaves $\det D$.
The old port of $h$ may be absent. Its zero coordinate is
already accounted for in the triangular change. This proves
\eqref{ft:models} over every field.

\paragraph{Continuing a run.}
Write $u=u_h$ for the outward position of the run. It has
depth zero. In the board so far, including the newly
installed contacts, perform the congruence induced by
\[
         e_{u_i}\longmapsto e_{u_i}-\alpha_i e_u ,
\]
fixing the other positions. This is a shear with inverse
given by the plus sign. On the retained coordinates it is
still invertible because $u$ is always retained. On all port
coordinates its matrix is $T^{-1}=I-e_h\alpha^{\mathsf T}$.
The old port vector has zero at every omitted port and this
property is preserved since only coordinate $h$ changes.
Applying the congruence also to $[T^{\mathsf T}BT]_u$ cancels
$T$, leaving just $[B]_u$. This proves \eqref{ft:models}.
The subscript on brackets denotes the entire family of ports.

The shear can transfer an old contact $uy$ to $u_i y$.
It is safe since
\[
 \rho(u_i,y)\le h_{u_i}+h_y
  =h_{u_i}+\rho(u,y)\le h_{u_i}+p_h+\pi_y
  \le\pi_{u_i}+\pi_y .
\]
Signs agree by \eqref{ft:support}. The term using the pivot
twice vanishes by alternation. Every remaining nonzero entry
has a nonzero old or transferred summand and is therefore legal.
Let $L$ now include every position anchored in the current node,
including the newly joined children. Add $d$ to the fee of $u$
alone. Add distance $d$ across the side $L\setminus\{u\}$ in
the full pseudometric. There are no contacts of $A$ from $L$ to
the outside, so the only contacts gaining distance use $u$,
whose new fee covers it. The nonpivot ports in the component
gain depth $d$, compensating their price decrease. At each
position of $L$, fee minus depth changes by $d$ at $u$ or $-d$
elsewhere, congruent to the change at the anchor in either case.
The fee increase affects only this run's auxiliary pair, and no
other pair is split. In the printed cuts lengthen its cut by
$d$. At its creation all fixed sites in the component except
$u$ belonged to its side. Only column pairs with no auxiliary
positions have entered since. Thus on fixed sites the side
agrees with $L\setminus\{u\}$. The printed cut formulas are
still exact on all required sites. A newly attached negative
leg may lie partway along this edge in the full metric.

\paragraph{A node with only two axes.}
The node contains just one original pair, with no auxiliary
pair and no internal contact since the signs are equal.
Keep both ports and the matrix unchanged. Adjust the two
fees by $d,-d$ at the pivot and its mate, with no change
in distances. The fee sum and the port identities are preserved.
Here the old matrix has zero rows on the two positions, also
after installing $C$, since no contact to another component
has yet been installed. Thus the inverse shear fixes it. Every
permitted restriction retains both axes or omits both. The
congruence proof again gives \eqref{ft:models}. Arbitrarily
many such records therefore introduce no new axis.

Install the full terminal root matrix on the final ports.
This last step uses the same via-centre inequality as the
interchild installation. The components just before this
step are the components for the color argument of
Appendix~\ref{app:terminal}. Their prices have common parity
within each component by Definition~\ref{dc:static}. We
have proved all the terminal hypotheses, including
\eqref{ft:models} for every comparison, feasible or otherwise.
Apply the parity pair of that appendix and omit the old private
pairs from both sides of every comparison as in Section~\ref{wt:exit}.
The proof still uses the pseudometric on the other positions.
There is no need to merge an interior column into an endpoint.
\subsection{A short directory for the final forest}\label{ft:keys}

The preceding proof used a board at each intermediate level.
We now derive an algorithm that writes only the final one.
Take levels from the top. For an axis $i$ let $D_i$ be the
number of frames on its stack. For $0\le d\le D_i$ read
$g_i(d)$, the pivot after $d$ openings. This is the present
pivot for $d=0$ and the saved earlier pivot at index $D_i-d$
for $d>0$, with indices starting at zero. At $d>D_i$ the
axis is absent. The cell of a present $i$ consists of all
present axes with the same pivot. Indeed this is true at
zero, and opening all the cells of one level replaces each
one by disjoint children with a pivot in each child. A leaf
at that level disappears. Thus two axes have a common cell
exactly at the levels
\[
               0\le d<b(i,k),
\]
where $b(i,k)$ is the first level of absence or disagreement.
Bisect on $[0,D_i+1]$ for this first true test, including
the upper sentinel. We allow $b(i,k)=0$ and $b(i,i)=D_i+1$.
Here and below an integer bisection replaces the tested
interval by the half containing the first true value,
retaining the midpoint on the left half when true and
discarding it on the right half when false. After $j$ tests
at most $\lceil(D_i+2)/2^j\rceil$ indices remain.

\paragraph{Finding all the runs.}
Use the terminal physical order in which the first $m$ positions
are rows. A test for a broad cell scans all $n$ physical labels,
counting the present ones with the specified pivot, and requires
more than two. Every broad cell contains a row. Along a chain
with the same row set the pivot stays fixed or, going from child
to parent, changes from row to column. These are exactly the two
properties proved in Lemma~\ref{rs:compress}, preserved at
formation, reopening and restoration. They apply to the final
real forest. In particular two broad cells with the same nonempty
row set are comparable since they meet, and every intervening
cell has this row set too. In the direction from parent to child
the pivot can change only once, from column to row. This proves
the description of a run by its row set and pivot used in
Section~\ref{rc:route}. The row sets are laminar. After
adjoining missing singletons and the full row set, a
nonsingleton has at least two maximal proper children,
since the children cover it. The child count in the tree
bounds the number of sets by $2m-1$ when $m>0$. At most
two pivots are used per set. Thus $4m+2$ is a valid bound
on the number of runs, also for $m=0$.

Assign each broad cell to its first row. For each row $i$ in
order, bisect to find the first depth with no earlier row
still in its cell. The test examines the earlier rows one by
one and stays true thereafter. Start there. If the cell is
absent or no longer broad, finish the row. Otherwise, at
the current depth $a$, find by bisection the first $e\ge a$
at which at least one of the following occurs.
\begin{itemize}
\item The cell is absent or has size at most two.
\item Its pivot differs from $g_i(a)$.
\item A row present in this cell at $a$ has left it.
\end{itemize}
Extend this test by false below $a$ and bisect on $[0,D_i+1]$.
The disjunction is monotone. A lost row never returns, and
while the same row set persists a pivot change cannot be
reversed. A cell of size at most two can only shrink or
disappear. Thus $D_i+1$ suffices as sentinel. Append the record
\[
                (i,a_q,b_q,i_q)=(i,a,e,g_i(a))
\]
at the next index $q$ and continue at $e$. This covers
exactly the run with this first row and this pivot at the
current depth. No earlier run is repeated and no eligible
depth is passed over. Thus $5m+2$ iterations suffice,
including one unsuccessful iteration per row. On each visit
recompute the first eligible depth and take the larger of that
depth and the saved cursor. When switching rows reset the
cursor to zero. Once all rows have been visited the remaining
iterations preserve the list. The total is
\begin{equation}\label{ft:directory}
 O\bigl((m+1)(n+m+1)L(H_0+1)\bigr),\qquad H_0=\sum_i D_i ,
\end{equation}
on materialized stacks. Each bisection test costs
$O(n+m+1)$ since it scans the relevant indices, including
the two cell-membership tests at each row for the final
condition. The remaining work per iteration fits one such scan.

We verify that $L(H_0+1)=O(L(n+m))$ independently of the costs
of the pairs. Write $N=O(n+m+1)$ for the padded width in the
pass. Lemma~\ref{ct:scale} also bounds the row and gate counts
and $u^{12}$ by $O(N)$. The outer loop of Section~\ref{ct:route}
can reach its terminal test only with a real dictionary. Trace
its possible inputs as follows.
\begin{itemize}
\item The initial display has no positive stack. The unrestricted
answer and every real pivot followed by a restart use
Theorem~\ref{rs:rebuild}. In Section~\ref{rs:prepare} the
folded list has at most $4n'$ broad records on $n'$ axes
and the two-axis records are removed at restart. Each axis
has at most one frame per retained record.
\item Starting at a refresh, even a complete movement with
dimensions $m',n'=O(N)$ adds at most $n'(16m'+16)$ levels
on a stack, by Proposition~\ref{dc:count}. Each new formation
adds at most one and resizing leaves the level unchanged.
The discarded probes all start from the same input. Only
the commitment can contribute new levels to the saved data.
A real exchange prepares the lists again, including at the
last positive removal. A rejected exchange retains its input.
\item A period returns via Theorem~\ref{rs:return} with height
$O(N)$, including the case of a final release. The intervening
exposed stacks are never terminal inputs. An observation
after a gain can be the last update. Theorem~\ref{rs:repair}
ends with another real restart. Even its ascent uses height
at most $10n'+2T^2$ with $T\le8u^2$ in the middle procedure.
\end{itemize}
Thus the saved heights at exit are polynomial in $N$, whence
so is $H_0+1$. This argument uses the reset and movement
bounds before printing. In particular a large numerical length
on one record costs no extra bisections.

\paragraph{Visible ports.}
Call the original positions and the outward ends collectively
outer positions. Represent such a position by $(i,t)$, where
$i$ is the anchor and
\[
        t=D_i+2\quad\hbox{for the original position},\qquad
        (i,t)=(i_q,b_q)\quad\hbox{for the outward end of }q .
\]
For fixed $i$ these times are distinct since at any depth the
axis lies in at most one cell. Set
\begin{align}
 \lambda(i,t)&=\max\bigl(\{0\}\cup
          \{b_q:i_q=i,\ b_q<t\}\bigr),\nonumber\\
 V(i,t;d)&={\bf1}\{\lambda(i,t)\le d<t\}.\label{ft:visible}
\end{align}
In the upward construction use this test only at a level
$0\le d\le D_i$ where the anchor is present. It identifies
the port in use immediately before installing contacts on
the children at level $d$ (the root contacts if $d=0$).
Indeed a new port is made at the step from $b_q$ to $b_q-1$.
The previous one is used for the interchild contacts at $b_q$, the new
one for the next contacts above it. There is no other
change. This argument applies separately to each component
even if different components have been opened to different
depths.

Among records $q$ for which $i$ shares a cell with $i_q$ at
$a_q$, choose the one with greatest $a_q$, denoting it by
$q(i)$. Put
\begin{equation}\label{ft:limit}
 z_i=\min\{b_{q(i)}, b(i,i_{q(i)})\}
\end{equation}
if one exists, and $z_i=0$ otherwise. At a fixed depth
there is at most one such run through $i$. The broad levels
through $i$ are exactly $0,\ldots,z_i-1$. Indeed broadness
is lost permanently when descending to a pair, and within
the last participating run the two possible stopping
events are its end and separation from the pivot.
A scan for each original position and each outward end
computes all lower limits in \eqref{ft:visible}, $q(i)$
and $z_i$, with a final bisection for \eqref{ft:limit}.
This fits \eqref{ft:directory}.

\paragraph{Fees and sides.}
Write $p_i(d)$ for the price after $d$ openings and
$\alpha_i[s,t)=\sum_{s\le d<t}\alpha_i(d)$ for the sum
of shear coefficients on frames at those levels. Write the
cumulative triple of \eqref{rs:pilesums} at height $r$ from
the bottom as $(L_i(r),P_i(r),F_i(r))$. Specifically use
$V(r)$ of Section~\ref{arx:mem}, adding the current length
and its pivot contribution at height $r$ to the triple of
the preceding saved cell, with zero for a missing prefix.
That cell already contains the shear coefficient for this
frame. The level interval $[s,t)$ from the top consists of
the frames remaining after $s$ openings and removed by a
further $t-s$ openings. Thus
\begin{align*}
 p_i(d)&=p_i(0)+L_i(D_i)-L_i(D_i-d)\\
       &\qquad -2\big(P_i(D_i)-P_i(D_i-d)\big),\\
 \alpha_i[s,t)&=F_i(D_i-s)-F_i(D_i-t).
\end{align*}
The sign in the price formula follows because reopening
decreases the pivot price and increases every other price by
the length. These expressions require a constant number of
indexed reads even for an entire run.
The fee of an original position is $p_i(z_i)$. In fact
only two-axis resets can change that fee, all below its
last broad level. The outward and inward fees of record
$q$ are respectively
\[
                 p_{i_q}(a_q),\qquad -p_{i_q}(b_q).
\]
The latter was fixed at creation and the former follows
the price of the pivot until the run ends. Their sum is
the length of the printed cut.

At creation of the cut of $q$, the cell at $b_q-1$ is
used. Thus an original position $i$ is in the side exactly
if $b_q\le b(i_q,i)$. Of its own ends only the inward end
belongs. Both ends of another record $r$ belong exactly if
\[
                 b_q\le b(i_q,i_r),\qquad b_q<b_r.
\]
The first test places the anchor in that cell and the
second says the pair has already been created. Subsequent
extensions do not enlarge the printed side. This gives the
correct test also for a column attached partway along the
run. The extra parity side uses the low bit
$x-2\lfloor x/2\rfloor$ of $x=p_i(0)$ at the anchor, also
for negative prices, and includes its own inward end.
Its new ends belong to no other side. To order the two ends of
$q$ as $r_q,c_q$, take the outward end first for a row
pivot, the inward end first for a column pivot. This
accounts for both orientations in the table.
\subsection{One output entry from at most one interval of corrections}
\label{ft:table}

Replacing a port changes which copy of a coordinate is exposed.
Merely summing the original entries over all the frames of a
run could therefore use the wrong copy. We derive the following
entry formulas from the three operations in
Section~\ref{ft:wire}.

\paragraph{The direct part.}
For distinct anchors $i,k$ of opposite signs put $b=b(i,k)$.
For $b>0$ they separate between levels $b-1$ and $b$,
since a common leaf would give equal signs. Both
stacks have height at least $b$. Denote by $C_b(i,k)$ the
entry on the interchild plate at this split, read using frame
$D_i-b$ on stack $i$. At a cell boundary these stored entries
are defined on the former children, with the order of the two
indices respected. Denote the final root matrix by $R$.

For two outer positions $x=(i,t)$ and $y=(k,v)$ with $i$
a row and $k$ a column use the entry
\begin{equation}\label{ft:print}
 V(i,t;0)V(k,v;0)R_{ik}
   +{\bf1}_{b>0}V(i,t;b)V(k,v;b)
                  \bigl(C_b(i,k)-D(i,k,b)\bigr).
\end{equation}
The second term contributes only when all its indicators are
nonzero. The correction $D$ is zero unless $q=q(k)$ exists
and
\[
 z_k=b,\qquad b<b_q,\qquad i_q\text{ is a row},\qquad i\ne i_q .
\]
In that case use
\begin{equation}\label{ft:drift}
             D(i,k,b)=\alpha_i[a_q,b)\ C_b(i_q,k).
\end{equation}
Use zero for equal signs and the negative transpose for the
reverse order.

To prove the formula, consider the moment two children become
one component. Prior to the merge their outer positions have
no contact. The only interchild installation that can insert
the direct entry between their anchors is at their first
split viewed from the root. The two exposed ports then are
exactly those with the two indicators at $b$ equal to one.
When $b=0$ the root installs the entry, after all shears.
When $b>0$ the root entry $R_{ik}$ is zero, since the two
anchors are in the same part of the root display.

Consider all possible changes by a continuing shear.
An outward end is born with no outer contact, because the
interchild installation has already used the old port.
During the run this end is the pivot port. Its own column
in the congruence is fixed. Every other column changes only
by a multiple of that same pivot column, which has zero
pairing with itself. Thus the pivot row against all old
outer positions is unchanged. Inductively its outer contacts
come only from subsequent attachments of other children.
Those children are column pairs. A column pivot consequently
has no outer entry to transfer. A row pivot can transfer its
contact only to a row port of this run, and only against a
column attached strictly after its birth. Once a run ends,
any other run uses a fresh head, even if it has the same
pivot. It inherits no outer contacts from this one.

More explicitly let the column $k$ enter this run at the
step from $b$ to $b-1$. All rows of the run, including its
pivot, were in the continuing child at $b$. Thus the split
depth of each of these rows from $k$ is $b$, where
$a_q<b<b_q$. The column has only its own pair below this
attachment. Therefore $q=q(k)$ and $z_k=b$.
Conversely suppose the conditions of \eqref{ft:drift} hold.
Since $k$ participates at $a_q$, \eqref{ft:limit} gives
$a_q<b$ and $b(i_q,k)=b$. At $b-1$ the row $i$ shares
that cell with $k$. All its rows persist to $b$ and $k$
is no longer in the continuing child. This is precisely the
attachment just described. In particular a split at the
birth depth $b_q$ needs no correction.

The shear at the attachment acts at level $b-1$ after
installing the plate at $b$. It is followed by the shears
down to index $a_q$, inclusive. Throughout these steps the
pivot contact with the attached column stays $C_b(i_q,k)$,
by the preceding induction. The row and column ports stay
the same. Each shear subtracts its coefficient at the
nonpivot row times this same contact. The total is exactly
\eqref{ft:drift}. A pivot row itself is unchanged. There
is no product of two transfers since the entry at the
pivot against itself is zero. After the run, both anchors
are in a common child of every higher node. Any further
transfer to this entry would require one of them to belong
to a newly attached child of that later run. This is
impossible. A newly created port starts with zero contacts
to all earlier outer positions. Thus an entry at two
specified copies is determined by the copies exposed at the
split. This proves \eqref{ft:print}, including cancellation.

\paragraph{The inward rows.}
For the inward end of $q$ against an outer position $(k,t)$
let $j=i_q$ and $b=\min\{b_q,b(j,k)\}$. Use
\begin{equation}\label{ft:inward}
 \begin{cases}
   -1 & k=j,\ t=b_q,\\
   {\bf1}_{k=j}+\alpha_k[a_q,b)
                 &\text{otherwise if }a_q<b,\ V(k,t;b)=1,\\
    0 &\text{otherwise}.
 \end{cases}
\end{equation}
Two inward ends have entry zero. Again the opposite
orientation uses the negative transpose.

Indeed the first case is the paired unit contact of
\eqref{ft:wireform}. At creation the previous port at $j$
receives coefficient one. Any other axis present at that
time contributes its initial shear coefficient at its then
exposed port. A later insertion starts contributing at its
own attachment, which accounts for the minimum defining $b$.
For a nonpivot the port exposed at $b$ stays exposed until
the end of this run, since the only port replacement is at
the birth of the pivot. At every reuse the entry at the
inward row against the pivot port is $-1$, so subtracting
$\alpha_k$ times the pivot adds $\alpha_k$ to this row at
$k$. The levels contributing are precisely $b-1,\ldots,a_q$
when $a_q<b$. If $b\le a_q$, the anchor has still not joined
when this run ends. For $k=j$ the shear terms vanish,
$b=b_q$, and the old port alone has $V(j,t;b_q)=1$.
The new port has $t=b_q$ and takes the first case. For
a different anchor of opposite sign to $j$ all coefficients
vanish by \eqref{ft:support}. This proves the three cases
of \eqref{ft:inward}. Inward positions are never ports. A
new head has no contact
with an earlier inward position when created, acquires none
from a plate, and the shear of its run fixes that head.
Consequently no later run changes the formula and no
inward-to-inward entry is created.

\paragraph{The two correction signs.}
For a run with a row pivot let $u$ be the outward end and $v$
the inward end. Take a second row port $x$ and a column port $y$
attached during the run. For a shear with coefficient $\alpha$
at $x$, write $A_{uy}=c$, $A_{xy}=a$, $A_{vx}=f$ just before
the shear. In row order $u,x$ and column order $v,y$, the
substitution $e_x\mapsto e_x-\alpha e_u$ gives
\[
 \begin{pmatrix}1&c\\-f&a\end{pmatrix}
 \longmapsto
 \begin{pmatrix}1&c\\-f-\alpha&a-\alpha c\end{pmatrix}.
\]
Thus we subtract $\alpha c$ in \eqref{ft:drift} and add $\alpha$
to $A_{vx}$ in the orientation of \eqref{ft:inward}. For example,
substituting $f=0$, $a=c=\alpha=1$ in this submatrix removes
the contact $x,y$ and creates the contact $v,x$. Its determinant
stays one over every field.

\paragraph{Printing and cost.}
Give the last parity pair an isolated block with entry $1$
from $r_*$ to $c_*$ and $-1$ in reverse. The table printed
by the program is thus precisely the board of
Section~\ref{ft:wire} with the parity addition, ordered and
restricted as in Appendix~\ref{app:terminal}.

Here are the address calculations, with zero-based indices.
Put $p_o$ equal to the number of ordinary pairs, $r_o=2H$
and $h'$ equal to the run count plus one. Scan the ordinary
basis mask, enumerating selected labels in order and then
unselected labels in order. For each enumerated label $a$
at rank $c$ record $l(a)=c$ and scatter $a$ at position $c$
of the inverse list. There are $H$ selected labels by
\eqref{wt:extension}. Translate the leg with rank $2c+b$
to its physical position using the saved address for label
$l^{-1}(c)$ at $b=0$ and the mate of that address at $b=1$.
These scans take $O(p_o+1)$ operations. They preserve the
orientation of each pair. For columns in the original label
order the inverse lookup of the leg rank is
\[
                2l(\lfloor k/2\rfloor)+(k\bmod2).
\]
For a row $i<r_o$ use the physical position of leg rank $i$.
For the rows $r_o+q$ and $r_o+h'+q$ use $r_q$ and $c_q$
respectively, with $0\le q<h'$ and the final index standing
for the isolated pair. For every run take its orientation
from Section~\ref{ft:keys}, using the \emph{physical} pivot
even when it belongs to an old private pair.

For an ordinary column whose rank is below $r_o$ write the
unit at that rank. For any other ordinary column write its
contacts with the first $r_o+h'$ rows and zeros below.
New private pair $q$ has columns $2(p_o+q)$ and $2(p_o+q)+1$.
For the first do the same contact read at $c_q$, and for the
second write the unit of row $r_o+h'+q$. Negate the fee
of each row for its price. For each cut print its membership
bit at each row and the sum of its two endpoint fees for
its length. With no runs there is still the isolated pair,
so the same indexing works throughout.

There are at most $4m+3$ new private pairs including the
parity pair. The table, the row data and the side bits
therefore have $O((m+1)(n+m+1))$ cells. After the scans
of Section~\ref{ft:keys}, each cell requires at most two
separation bisections, a constant number of scalar reads
from the cached frames, the directory or a plate, and a
constant number of arithmetic operations and writes.
In particular \eqref{ft:drift} requires one difference of
field sums. The scan for $q(k)$ was done only once per
anchor, including testing whether a qualifying record exists.
The work for materialized addresses therefore fits
\eqref{ft:directory}. For a represented stack the cost of
each frame lookup includes the search for the interval of
that height. Formation entries use the scalar access of
Lemma~\ref{rs:panels} or the corresponding saved plate in
Appendix~\ref{full:archive}. Under the read convention of
Section~\ref{op:reserve} these accesses add at most a fixed
power of $L(N)$ by Section~\ref{ct:cost}. The number of
cells uses the row count as one factor throughout, even
when the number of negative axes is much larger.
\subsection{Implementing the sweep and the reduced tree}
\label{ft:fold}

We supply the algebraic and counting details behind
Section~\ref{wt:pack}. The tree procedure also applies during
the search, when the rows under consideration are just the
remaining singletons.

\paragraph{Independent sets of pivots.}
For the equality matrix $E$ of Section~\ref{wt:pack}, let
$C$ be the pivot columns of the elimination of $E$, and $R$
those of the elimination of $E^{\mathsf T}$. To see exactly
what is computed, form $K$ by placing the first column of
each private pair at its dedicated row index, filling the
other columns with zero. For each cell form $E_{iz}$ with
one scalar test on $\lambda_i+\lambda_z$. Attach an identity
to $E$, apply the elimination of Appendix~\ref{app:elim}
with only the first block eligible, and read its transformed
identity $T$. For pivot indices $p_i$, with $p_i=m'$ at an
inactive row, form the square matrix $A_{ji}=[j=p_i]$ on
indices below $m'$. The product $U=AT$ places the active
rows of $T$ at the corresponding pivot indices with zero
elsewhere. No two active rows use the same pivot, since a
pivot column in the reduced matrix is a unit. Then $UE$ has
its rows supported on the row index set $C$ and
$(UE)_{\cdot c}=e_c$ for $c\in C$.
In particular $C$ indexes independent columns. For every
column $a$ of $E$,
\[
           e_a-\sum_{c\in C}(UE)_{ca}e_c
\]
is killed by the transformed first block, also on its inactive
rows. By kernel preservation it is killed by $E$. Thus
$EUE=E$ and $|C|=\operatorname{rank}E$. Apply this argument
to the transpose to get $V$ on $R$. Transposing gives
$EV^{\mathsf T}E=E$. It follows directly that
\[
 B=UEV^{\mathsf T},\quad BE=UE,\quad EB=EV^{\mathsf T},
 \qquad EBE=E .
\]
In particular $B$ is zero off $C\times R$. Its rows on $C$
and columns on $R$ must all be used since the corresponding
columns of $BE$ and rows of $EB$ are units. The diagonal
tests detect exactly these sets. Restricting the unit
identities to $C,R$ gives both inverse identities between
$B[C,R]$ and $E[R,C]$, including the empty case. This also
proves $|C|=|R|$ without any agreement of the pivot choices
in the two reductions.

Classify a row $i$ of $E[R,C]$ by its zero-distance class
and $\lambda_i$, and a column $z$ by its zero-distance class
and $-\lambda_z$. Every nonzero joins equal classes. Since
the block is invertible, the numbers of rows and columns in
each class must agree. A surplus of columns creates a
kernel vector there and a surplus of rows a left kernel
vector. Each diagonal class block is invertible, so the
inverse is supported on the reverse classes. This proves
the support assertion used for $B$ in Lemma~\ref{wt:sweep}.
Moreover the strictly price-decreasing entries of
$(K-E)B$ cannot form a path of $m'$ edges. The finite series
of powers of $-(K-E)B$ through degree $m'-1$ gives
$L_0^{-1}$ in the proof. The algorithm forms $M_0=I-EB$,
inverts $M_0+KB$ by elimination on a square with an attached
identity and computes $P_0=M_0(M_0+KB)^{-1}$. Invertibility
proved above ensures that every pivot is present. The
transformed identity, with rows placed at their pivot indices,
is the inverse by the same argument as for $U$.

For clarity, in a putative new equality entry $(i,z)$ of
$P_0K$, a nonzero summand $(P_0)_{ij}K_{jz}$ requires
$\lambda_i\le\lambda_j\le-\lambda_z=\lambda_i$.
Only the equal-price parts of both factors contribute and
their product is $(I-EB)E=0$. At every retained private
index the corresponding row of $K$ and $E$ is zero and the
corresponding column of $B$ is zero. Both its coordinate
functional and its unit are fixed by $P_0$.

Here is the gather step explicitly. Mark a row $i$ for
retention if $(EB)_{ii}=(BE)_{ii}=0$. In the first $2H+h$
positions enumerate the retained indices into a list $a$,
and in the last $h$ positions enumerate their offsets from
$2H+h$ into $b$. Both lists are increasing. For
$k=h-|C|$ the lists have lengths $2H+k,k$ since $|R|=|C|$.
The new rows read $P_0D'$ at the old indices $a_i$ followed
by $2H+h+b_j$, in list order. Use these very indices on
prices and on each side array. Copy ordinary columns in
place and for the new private label $j$ copy both columns
of the old private label $b_j$. This preserves order within
each pair. Along with the kernel argument of
Lemma~\ref{wt:sweep}, this proves the layout for every
rank. The computation needs only the two diagonal tests to
select the rows.

\paragraph{Combining bipartitions.}
Let the retained list have $a$ rows and the old cut array
$e$ slots, including zeros. On nonempty lists orient the
bit of a side at row $j$ by taking its exclusive or with
the bit at the first retained row. Two resulting strings
agree precisely when the unoriented cuts agree. The ones
mark exactly the rows separated from the first.
Append a bit for positive length. When $a=0$ use just this
last bit. To find representatives, initially label all slots
zero. At each bit give slot $i$ key twice its current label
plus the bit. Write $i$ into the table at its key in order,
then read the new label at this same key. Thus two labels
agree exactly when all bits so far agree, and their common
label is the last slot of that class. The temporary keys
are below $2e$ and the new labels below $e$. There is no
conversion of a long string to a scalar.

For each possible representative sum the lengths of the
slots with that label, writing zero for an empty sum.
Keep the old sides. The positivity bit ensures that the
representatives of live classes had live sides, and the
entire stored family remains laminar. On even sets,
complements have the same intersection parity. Thus on the
retained list the distances, penalties of even removals and
the sum of lengths are unchanged. In a search this operation
uses the live-row restriction only to produce the length
array. The side arrays and prices keep their full index
range. In a sweep the gather has already restricted both
arrays.
Every original live class must be represented by at least
one live slot under any reassignment of its positive lengths
inside the class. This proves the minimality used in the
shrinkage argument. The bit passes and the restriction take
$O((a+1)(e+1))$ scalar operations and the final sums take
$O((e+1)^2)$, one scan per possible representative. If the
list comes from a larger mask, add its scan cost to enumerate
the retained indices. At exhaustion $a=0$ there can be no
positive cut by oddness. Empty slot arrays require no key
lookup.

\paragraph{Reconstructing sites.}
Enumerate the positive slots in order, scattering the inverse
index at each such slot. Add the full set as the last region.
For each nonempty region count the rows and save the last
member as a sample. A scan for the last qualifying index starts
with zero and overwrites on each successful test. More generally
a scan for a minimum keeps a valid candidate when one has been
seen and replaces it on a weak improvement, thus keeping the
last minimizer. Zero is the default when no candidate is found.

Use the retained rows in a sweep. During the search use
the full row array when the live restrictions are nonempty,
proper and distinct. In the latter case containment and
disjointness among the live sides are the same before and
after restriction. Indeed an intersection on a retained
row forces nesting in the full family, and a strict inclusion
on retained rows determines its direction. Two disjoint
nonempty restrictions cannot have been nested.

For two regions $X,Y$, strict containment $X\subsetneq Y$
is equivalent to $|X|<|Y|$ and membership of the sample of
$X$ in $Y$. The converse follows from laminarity. Thus
$O((a+e+1)^2)$ scalar operations on the working rows and
slots suffice to tabulate the smallest strict superregion
of each nonroot region, the smallest region of each row,
and the number of strict superregions of each region.
The possible answers to a minimum query form a chain.
The parent pointers reach the root since size increases.
Each nonroot has one parent, so this is a tree, and the
parity of the superregion count gives its two colors. The root
has color false. Its unused parent index takes the default.
In the vertex by slot table mark incidence only for a positive
slot, at its inverse index and that index's parent. The rows
below its child are exactly the rows in its side, since a
row is assigned to the least region containing it. Thus an
edge separates two rows precisely when it lies on the unique
path between their vertices. At each vertex count incidences,
assigned rows (only live rows for the search) and assigned
private rows for compression, by scanning the corresponding
lists. Sum the prescribed scores once for each color and use
true only for a strictly greater sum. These passes cost
$O((a+e+1)^2)$ with $a$ including every row scanned. If
the live set is empty the reduced tree has only the root.
There is no need to compare an empty region by its sample.

At a site of degree $d_v$ the components in the incident
directions are disjoint and cover the rows away from that
site. Each contains an odd number of live rows. Since the
total is even, the local count $l_v$ has parity $d_v$.
A leaf has at least one row. A degree-two vertex with no
row would have two edges giving the same bipartition,
contrary to the combination step. Thus $d_v\le2$ implies
$l_v\ge d_v$. For a nontrivial tree $d_v+2l_v\ge3$
at every vertex, whence $V+2\le2\sum_v l_v$. For the
one-vertex tree the bound $V\le2\sum_v l_v$ holds whenever
there is at least one row. These arguments apply to the
singleton count as well as to all rows in a sweep.

\paragraph{Simultaneous losses and the cost of compression.}
To implement Section~\ref{wt:pack} form the width array for
all sites. For each site $v$ first scan the $2H+h$
nonprivate rows and store the last row $i$ there, using zero
if none exists. The prefix is nonempty since $H>0$. Scan
$e+h$ candidate indices at $v$.
\begin{itemize}
\item Among the first $e$, accept the incident slots with
delay equal to their length.
\item For private index $j<h$ use $z=2H+h+j$. Require that
\emph{both} $i$ and $z$ are assigned to $v$ and $K_{iz}\ne0$.
This owner check rejects spurious use of the default.
The delay is
$\max\{0,\lfloor(-\lambda_i-\lambda_z)/2\rfloor\}$.
\end{itemize}
Record the last minimizing valid index by the scan above.
Write zero width at every unselected site. At a selected
site the degree is positive because $h>5H$ and $h\le V-1$,
so there is a valid index, and we read its delay as the
width. Indeed at such a site there is at most one
nonprivate row. Every local nonzero minor uses this row
and a private unit, since ordinary columns vanish on
private rows. All such minors are thus tested. Their
slacks are positive even integers after a sweep. Hence no
truncation affects an accepted private delay, and every
chosen width is positive.

Add to each row price its owner's width. At each slot
compute the sum of the widths of its incident sites and
subtract that sum from its length. At most one incident
width is nonzero, and the sum is at most the length by the
candidate test. These passes use $O((m'+e+1)^2)$ scalar
operations. At a selected site with no incident zero after
moving, a binding local equality uses exactly two rows, one
of each kind. Every other site remains at positive distance
because the first edge on
the path still has positive length. In the equality matrix
there is then just one possible nonzero in that local
block and the binding entry is nonzero. Both pivot sets
must pick it.

For each selected site designate one vanishing edge if
there is one. Otherwise designate one of its two incident
edges and route its length to the other, which induces
the same retained bipartition. In the search version a
maximum tie has emptied that site. In both applications
the two incident directions now divide all retained rows
between them. The incident sets of
selected sites are disjoint by coloring. Hence these
reassignments can be made at once, and the computed
combination has lost at least one positive slot per
selected site. This proves both shrinkage counts even
when several sites end up on a single longer path.

For the arithmetic of Lemma~\ref{wt:compression} write
$c=\sum c_v$. Its summed inequality gives
$4c\ge 2V+4-4H-h>V/5$ when $5H<h<V$.
The heavier color has at least $c/2>V/40$ sites, in
particular at least $V/64$. Also
$(64/63)^{96}>1+96/63>2$, so under the indicated decrease
the integer logarithmic measure drops by at least one.
An idle iteration leaves $h$ unchanged. Initially
$1+\lfloor\log_2(V^{96})\rfloor\le
1+96\log_2(2m_0)\le288L(m_0)$ since $m_0\ge2$.
The final enumeration of positive slots uses
$V\le 2(2H+2h)\le24H$.

Let $m_{\rm in}\ge 2H$ be the incoming height and
$n_{\rm in}$ its number of axes, so $m_{\rm in}\le n_{\rm in}$.
Write $p_o$ for the ordinary pair count. Throughout compression
$h$ is nonincreasing and $e$ retains the original slot capacity
until the final packing. Section~\ref{ft:table} gives
\[
 \begin{aligned}
 h,e&\le 4m_{\rm in}+3,\qquad
 m'=2H+2h\le9m_{\rm in}+6,\\
 m'&\le t'=2(p_o+h)\le n_{\rm in}+8m_{\rm in}+6 .
 \end{aligned}
\]
Here $2H\le2p_o$ follows from existence of a complete basis,
and $2p_o\le n_{\rm in}$. In a sweep, the equality mask,
two pivot matrices, transposes, complements, additions and
diagonal tests use $O((m'+1)^2)$ scalar operations. There are
a fixed number of eliminations on $m'\times 2m'$ matrices
and products on squares of order $m'$, including the products
placing the transformed rows. The remaining product $P_0D'$
has $m'$ rows, inner dimension $m'$ and width $t'$.
By Lemma~\ref{ar:panel} at $s=9/4+\delta$ the arithmetic uses
$O_{F,\delta}((t'+1)(m'+1)^{5/4+\delta})$ operations.
The gathered matrix, prices and sides take
$O((m'+1)(t'+e+1))$ indexed reads and writes. The extra
scans for the tree, movement and combination take
$O((m'+e+1)^2)$, as proved above.

After the first sweep use $289L(m_0)$ tests of $5H<h$,
where $m_0$ is its output height. Each active test calls
the movement and sweep once. Each idle test retains the
data by reference at constant cost. As
$L(m_0)=O(L(m_{\rm in}))$, total compression time is
\[
 O_{F,\delta}\bigl((n_{\rm in}+1)
       (m_{\rm in}+1)^{5/4+\delta} L(m_{\rm in})\bigr).
\]
In the final packing enumerate just the positive slots and
copy their lengths and references to their side arrays.
This costs $O(e+1)$, leaving the row prices and matrix intact.
The result contains only distinct positive bipartitions, has
no equality entry on a required column, and meets
$h\le5H$ and $V\le24H$. It supplies the table at the next
digit boundary together with the ordinary portions of the
two masks returned by the search. In the notation of
Section~\ref{ct:cost} the conversion and packing together
fit $\widetilde O(NM^{5/4+\delta})$, with coefficient
$u^{15}$ since $M=u^{12}$.
\clearpage
\section{The complete digit program and its accounting}
\label{full:control}

This appendix assembles the subroutines. In particular we
distinguish a stage of the numerical argument from a call to the
ordinary solver, a period with a fixed set of hidden subtrees,
and one iteration of the outer loop. The distinction affects
both termination and the exponent of the time bound.

The outer decision uses a real dictionary. Rule 3 and the
two side bands return one after a single numerical movement
and the fixed-price work it requires. The middle branch
may pass through several movements before returning to the
outer decision. Within it, a movement may itself cross
several periods. At each period boundary the answer is real
again, even if a move or a retry is pending.

We first specify the operations in Sections~\ref{ct:route}
and~\ref{ct:middle}. Their individual matrix and dictionary
operations use only finite loops and the indicated
recursions on smaller inputs. The numerical estimate of
Lemma~\ref{band:w6} applies to finite prefixes. Consequently
we can verify in Section~\ref{ct:count} the integer loop
limits for the controller from the inside out. The bounds
of Section~\ref{ct:cost} apply to these very loops, including
the tests after an early stop. They are not stopping criteria.

\subsection{From an incoming table to the three branches}\label{ct:route}

Use the symbols $m,p_*,u,M,N,h,D,T_0,B$ of
Section~\ref{sec:bands}, in particular $B=u^8$ is a
threshold. Write $J,I,Z$ for the selected pairs, remaining
singletons and marks. Let $t=|I|$. A physical state in the
outer loop contains their bit arrays, the length and side
arrays of the numerical tree, the numerical row prices, and
the display, addresses and stack information of the current
dictionary. It carries no constrained minimum $\mu_{ij}$.
It also needs no previous optimum as an input to an exchange.
In the following program a refresh means to prepare, compress
and index the same stationary dictionary as in
Sections~\ref{rs:prepare}--\ref{rs:pages}. This can be an
exchange with empty support. The representation after a call
always contains the arrays needed for the next indicated step.
The names used in mathematical comparisons need not be stored.

\begin{lemma}[Dimensions at entry]\label{ct:scale}
The integer scale and the following inequalities can be used
at every call in one pass.
\[
2\le m\le 2p_*,\qquad u\ge2,\qquad
 28m+5\le M\le 4\cdot40960\,m,\qquad M\le N,\qquad
 L(m)\le12u .
\]
The numerical tree has at most $2m-1$ slots throughout the
pass. The display before a movement has $m+t$ physical rows
and $2p_*+2t$ physical axes including the gates.
\end{lemma}
\begin{proof}
The height is $2H+2h_{\rm in}$, with $H>0$ and
$h_{\rm in}$ the incoming private count. There is at least
one complete basis. Put $x=28m+5$ and
$y=\lfloor\sqrt[3]x\rfloor+1$. Then $x< y^3\le8x$.
For integral $a\ge1$ we have $\lceil\sqrt a\rceil^2\le2a$.
Indeed, if the ceiling is $k$, use $a\ge(k-1)^2+1$ and
$2((k-1)^2+1)-k^2=(k-2)^2$. Thus $y\le u^4\le8y$.
Cubing gives $M\le4096x\le4\cdot40960\,m$ and $M\ge x$.
In particular $u\ge2$ and $m+2\le u^{12}$.
Taking logarithms and using $2^u\ge u$ gives $L(m)\le12u$.
We will also use $100(m+p_*+1)\le N$ and $M\le N$,
immediate from the formula for $N$.
One implementation scans the indices through $x$, retaining
the last index whose cube does not exceed $x$. For a ceiling
square root of a positive integer $a$, scan through $a$
and take the first index whose square is at least $a$.
The first square-root input is at most $x+1$ and the second
is no larger. This costs $O(m+1)$ scalar operations.

The seed has no edges. Otherwise the entry packing of
Section~\ref{ft:fold} has $V\le2m$, with just $V-1$
positive slots. No operation inside this digit adds a
numerical slot. From $2|J|+t=m$ the row count with
the extra gate axes is $2|J|+2t=m+t$. The real labels
supply $2p_*$ axes, including the private ones, and the
$t$ gates supply another $2t$ axes. These counts
refer to the stationary dictionary, before adding any
temporary source or test rows during a probe.
\end{proof}

\paragraph{Outer program.}
Use the following steps, with fixed array orders for all
enumerations.
\begin{enumerate}
\item Read the incoming packed table and the current rounded
charges. Set all marks false. Start with all $m$ singleton
units. Transform the columns within each pair by the
entrance procedure of Section~\ref{dc:physical}. On the
first equality rectangle run the unrestricted ordinary
solver, starting with no selected pair. Commit its mask
and its surviving singleton units, and combine equivalent
cuts on these survivors. This is the initial state.
\item Repeat $10^7u^{13}$ times. If the current singleton
mask is empty retain the state. Otherwise reconstruct the
sites and select the moving color and sites of
Section~\ref{wt:moves}. Use the \emph{entry} count $t_0=t$ to
route the iteration.
\begin{enumerate}
\item For rule 3, take the separate-width step below, for
any $t_0$.
\item Otherwise, if $t_0>B$ or $t_0<T_0$, take one common
step and run the fixed-price loop below.
\item Otherwise, run the middle procedure of
Section~\ref{ct:middle} up to its first exit. It can pass
through several common steps.
\end{enumerate}
\item Read the terminal state as in Sections~\ref{ft:wire}--\ref{ft:table}.
Keep the ordinary bits of the basis and mark arrays. Perform
the sweep, trimming and final packing of Sections~\ref{wt:pack}
and~\ref{ft:fold}. These three arrays of data are the input
to the next digit. On the last digit retain the basis mask
for decoding.
\end{enumerate}

At entry let $X$ be the rows of the discarded singleton
units and $K$ the chosen pairs. We must have $|X|=2|K|$.
Expansion along the retained units tests the square on $X$
with both columns of every label in $K$.
As shown in Section~\ref{dc:physical}, every nonzero
determinant term in the full transformed square has the
same sum of entry fees $2(w_{\varnothing}(K)-\lambda(X))$.
All summands are nonnegative. If the sum is zero, every
such term survives the equality mask and the two
determinants coincide, including any cancellations.
At any other sum the masked determinant is zero. Thus
regularity in the mask is exactly regularity in the full
matrix together with a tie. This includes $X=K=\varnothing$.
An independent set of pairs can always be completed by
units since they span. By Section~\ref{ord:cost} the
unrestricted call therefore maximizes $|X|$. Compute the
basis coordinates in the \emph{full} transformed matrix,
as in Section~\ref{dc:physical}. This gives the first
stationary dictionary. Lemma~\ref{wt:tie} proves exhaustion
and Section~\ref{ft:fold} gives the reduced tree, even
if the first answer consumes all singletons.

\paragraph{Preparing and committing a movement.}
At an outer decision form the working cost array directly as
$4c_a-4{\bf1}_{a\in Z}$, with $c_a=0$ for private labels.
At a fully restored boundary it can equally be read by taking
the two saved original leg fees at the pair address and its
mate, summing, negating if the pair is selected, and dividing
the result by two. This is an exact integer quotient by the
pair invariant of Section~\ref{dc:physical}. The latter
calculation is used in the middle procedure. A display's
current top prices need not equal the original leg fees.

Refresh before moving. For a common step outside the middle
band all tests start from the same prepared state. The
endpoint $\Delta$ is positive and finite by Section~\ref{wt:moves},
and \eqref{band:trial} gives acceptance precisely at the
integers $0,\ldots,\Delta$. Double from $1$ up to the first
rejection $d_0$, so $\Delta<d_0\le2\Delta$. A guard of
$d_{\max}+1$ doublings suffices by the horizon argument below
and is decremented only on actual doublings.
In detail, this dense test is an ordinary block with local scalar
tables. Use the one-child recursion of Section~\ref{op:basic}
starting at depth $d_{\max}+1$. At width $2^j$ use the proof rank
$a-j$, with $a=\lfloor\log_2\Delta\rfloor+1$. A child is made
exactly for $j<a$, with the same prepared state and twice the
width. Since $2^\Delta>\Delta$ by induction for positive integers,
$a\le\Delta\le d_{\max}$. Thus the failing test at $j=a$ is run
at positive depth and returns $d_0=2^a$. No unused depth gives
rise to an iteration. Neither $a$ nor $\Delta$ is an input.
Use the bisection of Section~\ref{dc:probe} on $[0,d_0]$
for the first rejection. At a rejected midpoint keep the
interval through that midpoint, and at an accepted midpoint
keep the interval strictly to its right. After $L(d_0)+1$
such tests the difference of the endpoints is at most
$\lfloor d_0/2^{L(d_0)+1}\rfloor=0$. Count also any
repetition of the rejected point when the difference first
reached zero earlier. Subtract one and measure once more at
$\Delta$ for the full vector. Including this last call the
number of probes is at most
$\lfloor\log_2\Delta\rfloor+2+L(d_0)+1+1$.
Lemma~\ref{band:w6} applied to the numerical prefix extended
by this admissible movement gives $\Delta\le15000mL(m)$
before running the search. Since $L(m)\le2m$ for $m\ge2$,
only $O(L(m))$ probes are needed.

For rule 3 use the full horizon $d_{\max}$ in
Section~\ref{band:width}. The incident-edge bounds are at
most the total length. For a finite local optimum, a
difference of two sums over subsets of the pairs is at
most $\sum_a |w_Z(a)|$, since common pairs cancel. This
and the absolute price sum bound the other candidate
widths. Write $\Delta_{\max}$ for their maximum. Clipping
each entry to $\Delta_{\max}$ is the same as measuring at
$\Delta_{\max}$ by \eqref{band:trial} and changes no entry.
Use this maximum as the common duration parameter with
the separate displacements. The possibly very large
$d_{\max}$ is computed by one scan.

In either case discard the trial trajectory. From the
prepared input perform the committed movement with the
computed displacements, including the compensating price
shift for the shorter or unselected motions. The physical
commit of Lemma~\ref{dc:commit} has twice the duration
parameter in ticks. Read the moved numerical tree and
the unmasked physical state with gates rearmed. Refresh
this state at the destination. Its equality restriction
is the one used by the first search there.

\paragraph{Answering at fixed prices.}
Construct the ordinary instance of Section~\ref{rc:select}.
In every search below start at that call's designated
solution. For a positive removal, recover the actual
support, perform the tight exchange, and relabel surviving
axes by Appendix~\ref{full:restore}. A zero removal leaves
the live set unchanged. By Proposition~\ref{ord:calls} the
designated ordinary mask is then unchanged too. Its realization
can use the empty support. A maximum answer always exhausts
further removals at those prices by Lemma~\ref{wt:tie}.

For rule 3 use the maximum procedure including the restart
from the same designated solution in
Section~\ref{band:retries}. No observation is made. Combine
equivalent cuts on the survivors and return directly to
the outer decision. For a common side step form the visible
mask $E$ by the owner test of Section~\ref{band:retries},
with $E=\varnothing$ in the lower band. Repeat the following tests.
\begin{enumerate}
\item If $t_0\ge T_0$ and $e_E(J,Z)\ge B$, observe on $E$,
repair the dictionary at the new marked costs, compute the
new mask and return to the first test.
\item Otherwise, if $I=\varnothing$, stop. If not, issue
the ordinary call for the band of $t_0$. Test the residual
count of the proposed update. Stop on zero removal, retaining
the input state even if the candidate has already been
reconstructed. On positive removal commit the result and return
to the first test, retaining $E$ and $t_0$.
\end{enumerate}
Now combine equivalent cuts and return to the outer
decision. In particular an observation can be due on
the very last answer. Counting the loop with its original
$t_0$ is necessary also when the new $t$ would have put
a fresh stage in a different band.

At unchanged working costs, a reconstruction with the
same live set by a tie has the old fixed-residual optimum.
An observation may change this value, but preserves
feasibility at the new costs by Section~\ref{wt:ties}.
We justify retaining $E$ between observations in the upper
band. By Theorem~\ref{rs:pivot} a tight exchange preserves
the positive branches and their descendant sets. Consumed
singleton axes and their isolated partners are outside them.
The relabeling of Section~\ref{rs:rebuildsec} is bijective
on survivors. Dropping a two-axis record cannot split or join
any two real labels, because its domain is one pair. Thus
the equivalence relation of having the same top owner on
ordinary and private labels persists, even if the owner's
address changes.
At a positive owner its row count minus its pivot sign is
invariant by \eqref{rs:formation}. A two-axis owner always has
at most two rows. Hence every owner of a watched label
initially of size at most $h$ in rows has at most $h+2$ rows
at repair, regardless of the number of exchanges.
Every omitted owner had more than $h$ rows at the mask test.
There were at most $M/h$ of these by disjointness and the
same bound now holds for their image classes. This proves
the requirements of Theorem~\ref{rs:repair} and the owner
bound used for \eqref{band:radius}. A repair starts a new
comparison with its own mask. The lower band uses neither
a repair nor this radius comparison.
On exit from the loop, a zero removal with nonempty $I$
certifies a maximum, as the distance-limited procedure
can return a nonmaximum only after a positive gain.
This proves exhaustion on both side exits.
\subsection{A period, including its last call}\label{ct:middle}

The following instructions specify the middle branch. Write
$\theta$ for ticks in the current period and $e$ for numerical
units already spent on the saved movement. At the start of
a period the dictionary is real. There are two possible
requests.
\begin{description}
\item[Move.] A saved numerical tree, live mask, working costs
and $e$ describe a common movement. The state at its origin
is ready and $T_0\le t\le B$. The selected sites are those
of that state. The current dual values are obtained by the
common displacement $e$ from it, with $0\le e<\Delta$.
Initially $e=0$. Neither the origin basis nor $\Delta$ is
needed in the saved data.
\item[Retry.] The current prices and live mask are saved and
$e=0$. The width is zero. Here we require only $0<t\le B$.
The tree may have equal bipartitions on the new live mask.
It is combined only at exhaustion.
\end{description}
In particular a retry never requires selecting a new color
from an uncombined tree. Auxiliary calculations with the old
array that are multiplied by zero or ignored on this branch
can still be charged as full numerical scans.

\paragraph{Entry.}
The first request of a middle branch is a move at the
given ready state. At each period entry refresh, build
the cuts of Section~\ref{rs:perioddepth}, and read $E$ on
the original labels. Start a new clock with $\theta=0$.
If $e_E(J,Z)\ge B$, perform the observation on the real
basis, repair, replace the saved costs, make the current
numerical tree the saved tree, and set $e=0$ without
changing the kind of request. Begin a new period. In this
case only preparation and repair have been used. No physical
walk has started.

Otherwise retain this $E$ and these marks throughout the
period. Use the exposed representation with the equality
condition of Lemma~\ref{rs:leaf}. The identity
\eqref{rs:represented} supplies the working cost of a real
witness. Its actual pair set need only be returned at closing.
For every ordinary call here the routing parameter is $B$,
including on a retry with $t<T_0$. Each call starts clean on
the same $E$. This holds by the entry test, and on a continuation
the mismatch is still below $B$ by the exit test below.
A new motion does not change this mismatch.

\paragraph{One call.}
The following steps are repeated on the current period data.
\begin{enumerate}
\item For a move let $U$ be the selected sites at the saved
origin. Use the horizon $d_{\max}$ and lengths $q_j$
of that same origin and compute
\[
 c_*=\min\bigl(\{d_{\max}\}\cup
       \{q_j:j\text{ incident to some }v\in U\}\bigr)-e .
\]
This convention also covers a single vertex. The bound called $D$
locally in Section~\ref{dc:probe} is $d_{\max}$ here. We reserve
$D=u^2$ for the clock threshold. For a retry set
$c_*=0$. Write $\theta_{\rm in}$ for the incoming tick count.
The integer loop bound is
\[
 b=\min\left\{c_*,
    \left\lfloor\frac{(D-\theta_{\rm in})_++1}{2}\right\rfloor\right\}.
\]
Advance by at most $b$ single units. For each unit add
the compensating fee $2$ on the mates of live singletons at sites not chosen
to move, and use two physical ticks with reset
as in Section~\ref{dc:probe}. The fee increment is obtained by accumulating the
idle bits at the saved mate addresses in a zero array
and adding twice the result at each axis. This takes
two linear scans. Increase $\theta$ by two. Stop on
attaining $c_*$ or on a positive gate test of that section.
After a stop, any remaining iterations just retain the state.
Let $a$ be the number of units actually advanced. The clock
now reads $\theta=\theta_{\rm in}+2a$. Set the arrival bit
$A$ on reaching the cap or a positive gate test, even on
the last iteration. In particular a retry arrives with $a=0$.
Passing $D$ by one tick while completing a unit is permitted.
\item Call the middle ordinary routine on the reached
dictionary, including after an interruption. Let $t'$ be
the number of surviving singletons and $\rho$ the ordinary distance in this call. Count surviving singleton bits
and compare the returned ordinary pair mask with its designated
mask by an entrywise scan. Formula~\eqref{ord:exact} of
Lemma~\ref{ord:remove} identifies the resulting distance as
$\rho$. Neither count uses recovered real labels. Test
$t'<t$ first. On a strict decrease, use Theorem~\ref{rc:upper}
and Section~\ref{rs:perioddepth} to recover the tight support.
Separate its exposed real tags from its virtual tags.
Toggle the real membership bits on a copy to form $J'$ on
the visible labels. Save the virtual pivot choices and
the consumed tips for the same exchange. With no decrease
keep $J'=J$ on these labels and use empty change masks.
Compute the following three bits.
\begin{align*}
 P_+ &= [t'<t],\\
 O &= P_+\ \land\ [e_E(J',Z)\ge B],\\
 R &= P_+\ \land\ [\rho\ge 32B]\ \land\ [t'>0].
\end{align*}
The mismatch scan reads membership only on $E$, by original
label. The last two bits may both be true. On $P_+$ the
principal pivot on the recovered support must update the
exposed positions and the records of the deferred leaves.
Otherwise keep the selection. Count the scans of both singleton
masks and the mismatch even when a bit will not be used.
\item If $A$ is false, retain the movement request with
$e$ increased by $a$ and close the period. If $A$ is true,
take the tree at total displacement $e+a$, with the new
live mask. On $R$ keep this tree and issue a retry. On
$\neg R$ combine its equivalent cuts, with this mask, and
retain the resulting ready tree for deciding the next rule.
In either case set $e=0$.
\item For an arrival put
\[
       Q=R\ \lor\
          \bigl([t'\ge T_0]\ \land\
                     [\text{the new rule is common}]\bigr).
\]
Use the second clause only on $\neg R$. For the next
rule an empty live set fails the count test. Stay in
this same period exactly if
\begin{equation}\label{ct:keep}
 A\land Q\land\neg O\land
 \begin{cases}
  [t'>0]\land([\theta<D]\lor R),&P_+,\\
  [\theta<D],&\neg P_+ .
 \end{cases}
\end{equation}
Otherwise close the period. Here the test of $A$ precedes
use of $Q$.
\end{enumerate}

The test \eqref{ct:keep} uses only data available before any
reversal. In particular the renewal of the numerical cuts and
the choice of rule need just the old tree, displacement and
new live mask. If $P_+$ is false and the period continues,
keep the reached dictionary without a pivot. If $P_+$ is
false and the period closes, perform the reversal on the
empty masks to supply the same return data as on a positive
drop. There is exactly one closing operation in a period
that made at least one call. If $P_+$ is true, even an
immediate continuation must use the pivoted data. All
continuations keep the original hidden domains. Only a
continuation after a positive drop renews real stopping
places at the current clock as in Section~\ref{rs:perioddepth}.
A continuation with zero drop retains the stops reached by
the motion, even when the numerical tree has been combined.
Their distance bounds persist by \eqref{rs:distance}.

\paragraph{Closing.}
Restore a real basis and its dictionary as in
Theorem~\ref{rs:return}. For an exit observation $O$, use
the mask from the call just answered to observe on this
basis, then repair. On arrival use the resulting costs in
the new request. Return to the outer decision if
$A\land\neg Q$. Otherwise enter another period. In particular,
if $O$ and $R$ coincide, apply the observation once at closing
and carry the retry to the next period. Its entry test is on
the newly computed $E$, even if $t'<T_0$.
An observation after an exhausted arrival cannot change
the decision between common and special rules since the
singleton counts, degrees and positive edges are unchanged.
A retry itself is allowed when $\theta\ge D$ because it makes
no physical advance. An arrival without a retry at this
clock value must close the period.

\begin{lemma}[Stopping at the right prices]\label{ct:arrival}
Let the true remaining width for a move be $w>0$,
or put $w=0$ for a retry. The program advances exactly
\[
         a=\min\{w,\lceil(D-\theta_{\rm in})_+/2\rceil\}
\]
units and reports $A$ precisely when $a=w$. A strict
interruption has neither a removal nor an observation.
The saved request and the physical answer have matching
prices and live sets at every return to the first step.
\end{lemma}
\begin{proof}
At a move's original state let the true minimum be $\Delta$.
By Section~\ref{ct:route} it is no greater than $d_{\max}$
and no greater than any selected incident length. Thus
$0<w=\Delta-e\le c_*$. Before $\Delta$ no positive edge
vanishes. At distinct sites the remaining path still has
positive length, so \eqref{wt:two} is strict after omitting
that length. At one selected site its local constraint is
strict by the definition of $\Delta$. At an unselected site
the prices are unchanged and the origin was exhausted. By
Lemma~\ref{wt:tie} no positive tie exists before $\Delta$.

Suppose a further unit is started before a report of arrival,
at a displacement strictly below $\Delta$. The displacement
after that unit is at most $\Delta$, by integrality. Hence
the numerical prices required by the gate argument of
Section~\ref{dc:probe} are feasible throughout this next unit.
The physical calculation can now be used to prove arrival,
without first assuming that it never overruns the width.
At the restored gate prices, \eqref{rs:represented} and
\eqref{rs:tickcost} identify a successful gate test with
a tight two-removal. It cannot occur in the strict interior.
At $\Delta$ either the public cap binds or a finite local
minimum binds. The latter is attained by a basis since the
label set is finite, so the gate test succeeds. Induction
over the paid units proves that the first arrival would be
at $w$ further units. Truncation at $b$ gives the displayed
formula and the test of equality. For a retry the zero cap
gives both conclusions directly. This argument never supplies
$w$ to the program.

On a strict interruption there is no positive removal, so
$P_+,O,R$ are all false. The new saved width is $e+a$
and the tick count reaches $D$ or $D+1$. A release may
produce a different real selection with the same live set,
exposed bits and working cost as the represented witness.
At fixed working costs and live set all the $\mu_{ij}$
are unchanged. The old sites, values of $\Delta_v$, and
the unspent width $\Delta-e-a$ therefore remain valid.

At arrival a positive exchange is a tie by
Proposition~\ref{rs:realtie} and \eqref{rs:tickcost}.
With no retry the ordinary answer is maximum, since by
Proposition~\ref{ord:calls} a nonmaximum answer would have
positive gain, distance
at least $32B$ and some remaining singleton, which would
set $R$. Hence the combining step is applied only at
exhaustion and yields a ready state by Lemma~\ref{wt:tie}.
On $R$ the answer is feasible and leaves $0<t'<t$
singletons. The unreduced tree is used with zero further
displacement only. If $Q$ fails on arrival the ready state
has $t'<T_0$ or calls for rule 3. Otherwise the next request
is of the specified kind, since $t'\le t\le B$.

All these conclusions survive an exit observation.
The real answer and exposed bits agree on $E$ and
observation preserves feasibility and cannot create
a tie. A pending retry may cease to have a positive
removal, in which case the next zero-width search tests
exhaustion. On an entry observation during a suspended
movement the current tree is reduced, since no positive
edge has vanished and no singleton has been removed.
It is exhausted by the interior argument. The same
incidences and loads still specify a common rule after
the observation. Section~\ref{wt:moves} thus gives a fresh
positive width starting at the current prices. This width
need not equal the old unspent width. Restart at $e=0$
and charge only subsequent motion. On an entry observation
during a retry, keep the zero-width request and replace the
fees. This proves the request invariant through all releases.
\end{proof}

\paragraph{The comparison with a hidden competitor.}
We justify \eqref{band:radius} for every call on the exposed
dictionary. Let $J$ be any real witness of
\eqref{rs:represented} with the prescribed visible bits, and
$(K,S)$ a tight competitor. In the notation of
\eqref{rs:totaltest} take
$P=(J\triangle K)\cap E$ and $U=I\setminus S$.
At each hidden leaf use the grades of the competitor's hidden
change relative to that leaf's \emph{entry} selection. By
\eqref{rs:tickcost} the total is
\[
         \Psi=2\bigl(w_Z(K)-w_Z(J)-\lambda(U)\bigr)=0.
\]
Proposition~\ref{rs:realtie} with Lemma~\ref{rs:leaf} therefore
gives a nonzero term with the same $P,U$ and at most one virtual
pair per hidden leaf. In particular it is unnecessary to identify
the hidden membership of $J$ with that of the entry selection.

On passing to the root keep empty all parts that contain
neither a label of $P$ nor a hidden leaf. Their response
to the empty input is the scalar one. The prescribed $U$
uses separate axes at the root, outside these parts.
By multilinearity and the span property of Lemma~\ref{dc:ports}
there is still a nonzero term with those parts empty.
Thus at most $|P|=e_E(J,K)$ owners are needed for the exposed
differences, and one further owner per deferred leaf suffices.
The leaves were disjoint at entry and required at least $4h$
physical rows each, so their number is at most $M/(4h)\le B$.
Although the one owner above a leaf may change, all of the leaf's
axes still lie below that owner by Section~\ref{rs:perioddepth}.
The selector argument of Lemma~\ref{ord:owners} gives an ordinary
competitor leaving the prescribed units at distance at most
$4(e_E(J,K)+B)$. This proves \eqref{band:radius}.
For the reported exchange itself a real witness has exactly
the reported visible bits. Apply this same comparison to that
witness as competitor. No equality of consecutive hidden
selections is used.
\subsection{Finite loop bounds and prefixes with unfinished work}
\label{ct:count}

There is a useful convention in applying Lemma~\ref{band:w6}
to the program. At a point represented by deferred data take
a real witness as in \eqref{rs:represented}. A different
witness with the same live set, visible bits and working
cost can be substituted by a zero-removal tie. This does
not affect the accounting. The area, number of mark
changes and numerical tree are unchanged. In particular
the backward comparison uses the same competitor when
the live layer does not change. Its definition of $H_X$
uses the competitor's own unmarked cost. It does not
require equal unmarked costs for the two witnesses.
Every prefix ending after a physical release can therefore
be represented by a numerical prefix with the same charges.

When counting, let $V^+$ be one plus the number of positive
numerical lengths, before combining any duplicates. It never
increases. At a ready state $V^+=V$. This convention permits
charging a decrease as soon as an edge vanishes, even when
some computations keep the old vertex count until the next
combination. At an intermediate point $V^+\le 2m$ is enough
for the proof of Lemma~\ref{band:w6}. It need not be at
most twice the new $t$. At an empty residual set one still
counts the root.

\begin{proposition}[Loop bounds]\label{ct:fuel}
All loops of Sections~\ref{ct:route} and~\ref{ct:middle}
can be run with the following integer bounds, keeping the
state after the first stop.
\[
\begin{array}{ll}
 \text{side fixed-price visits per stage}
      &(m+1)(2p_*+1)+1,\\
 \text{middle searches per period}&2(m+D)+1,\\
 \text{period attempts per middle branch}&30097u^5(12u)+1,\\
 \text{outer iterations per digit}&10^7u^{13}.
\end{array}
\]
These are bounds on active visits, including terminal tests.
One implementation runs the first search separately. It may
then unroll $2(m+D)+1$ further slots guarded by a bit. For periods
it runs the first attempt and unrolls $30097u^5(12u)$ more slots
with the same convention. All slots after a stop perform just
an idle test and preserve the terminal output.
\end{proposition}
\begin{proof}
On a side visit the rank of Section~\ref{band:sides} is at
most $(m+1)(2p_*+1)$. On an observation the new mark set
agrees on $E$ and is unchanged outside. It decreases the
mismatch on \emph{all} labels by the measured positive
number, irrespective of the next $E$. A removal decreases
the first count by at least one and the discrepancy term
is at most $2p_*$. The terminal visit sets the rank to zero.

During a middle period consider
\[
        2\bigl(t+(D-\theta)_+\bigr)+
                           {\bf1}_{\text{request is a retry}} .
\]
This is initially at most $2(m+D)+1$. Each continuation
with a positive removal decreases the first count. A move
that continues has consumed a positive number of ticks
from a clock strictly below $D$. Either change pays for
a possible increase of the last bit. A continued retry
with no removal clears its bit. At value zero a positive
move cannot start and a retry is excluded. In fact a
continuation is always to a positive rank, since it leaves
a live singleton. Thus the bound includes the terminal
visit. A move at $\theta\ge D$ cannot arise here. A new period
starts with a fresh clock, and a continuation to a move needs
$\theta<D$ in \eqref{ct:keep}. The unit loop inside a call
is bounded by $b$ in Section~\ref{ct:middle}. Iterations
after an early arrival preserve the result.

Write $l$ for the number of closed periods, counting
an observation at entry as a closed period. Let $w$ count
all observations in the middle branches under consideration
and $j'$ the exits from these branches.
For any prefix ending at such a boundary,
\begin{equation}\label{ct:windows}
       lu^7\le2\mathcal A+a_++a_-+j'u^7,\qquad
       wu^8\le a_++a_- .
\end{equation}
Here $a_+,a_-$ are the counts of all added and removed
marks in the digit prefix, and $\mathcal A$ uses only
newly advanced widths. In fact a nonexit without an
observation must have $\theta\ge D$, by \eqref{ct:keep}
and Lemma~\ref{ct:arrival}. Every numerical unit consumed
two ticks while the live count was at least $T_0$.
A retry at a smaller count consumes no ticks. Consequently
$2\mathcal A$ in that period is at least $T_0D=u^7$.
An observation changes at least $B=u^8$ marks. One may
charge a period satisfying both tests to either one.
This proves \eqref{ct:windows} including an observation
on the very last answer.

During any finite list of closed periods, the elementary rank
bounds already proved ensure that all their individual calls
finish. Lemma~\ref{ct:arrival} supplies a legal numerical
transition for every advancement, including the partial
advancements of interrupted moves. Its tie, observation and
combination steps are precisely the other transitions of
Lemma~\ref{band:w6}. An entry observation needs only the
observation transition. Hence we may now apply that lemma to
these prefixes, even when a branch or a retry sequence is open.

At a middle exit with $t\ge T_0$ the next step must be
special. An exit below $T_0$ prevents reentry. Thus
$j'\le j+1$, where $j$ counts completed special steps in
the prefix. The extra one allows an unprocessed exit as
well. Applying Lemma~\ref{band:w6} gives
\[
 l\le 30000mL(m)/u^7+96L(m)+1
       \le30097u^5 L(m),\qquad
 w\le15000u^4 L(m).
\]
If the period loop of a single middle branch had made
$30097u^5(12u)+1$ consecutive attempts without stopping,
its finite prefix would contradict this inequality and
Lemma~\ref{ct:scale}. This argument does not assume that
the branch has an endpoint in advance.

For an active outer iteration define $b_X=1$ if $t_X\ge
T_0$ and the rule at its initial state $X$ is common,
and zero otherwise. Use zero also on a finished state.
For the resulting state $Y$ we claim
\[
             1+b_Y\le \mathcal A_{XY}+2j_{XY}+b_X.
\]
A special iteration supplies two units. An upper common
iteration has $b_X=1$ and positive area. A lower one has
positive area and $b_Y=0$ by monotonicity. A middle
branch has $b_X=1$ and $b_Y=0$ at exit. Summing bounds
all active iterations by $\mathcal A+2j+1$. Since
$m\le u^{12}$ and $L(m)\le12u$, this is at most
$15000u^{12}(12u)+192(12u)+1<10^7u^{13}$.
If any live singleton remained after the stated loop,
all its iterations would have been active. This is
impossible. In particular the terminal read in
Section~\ref{ct:route} always has the required input.
\end{proof}

\paragraph{Counting calls without paying for a full search on every retry.}
In one period with ordinary calls, divide its list just after
each answer with $R$ false. A final nonempty piece ending
at the period boundary is included. Inside each piece all
calls after the first are retries. While another call in
that piece follows, $R$ was true, $O$ was false, and
$0<t'<t\le B$. In particular $d=t-t'<B$ and both
mismatches for this call are below $B$. The price table
at which the searches are made is fixed within the piece.
There are at most $\operatorname{bits}(m)$ calls strictly
before the last one by Lemma~\ref{band:retry}. Its hypothesis
on witnesses holds by \eqref{rs:represented} at the beginning
of the next call, since a retry advances neither the clock nor
the numerical prices. Including the last call gives the bound
$f=1+\operatorname{bits}(m)\le3L(m)$.
Here $\operatorname{bits}(0)=0$ and for
positive $m$ the bit count is $\lfloor\log_2m\rfloor+1$.
The last answer may be dirty or may use up all $B$
singletons.

For the count $s_0$ take the following interior calls.
The preceding call in the same period cleared the retry bit,
and the present call is not the last one in that period.
Indeed the previous call continued within the same period, so
it arrived, had $O$ false, and with $R$ false it left a ready
state with the common rule and $\theta<D$. The present call
therefore begins a fresh movement with elapsed width zero.
Because it too has a successor in this period, \eqref{ct:keep}
requires arrival. It traverses the full positive width.
If the endpoint has a positive tie, the maximum ordinary gain
is positive by Lemma~\ref{ord:remove} and the reported gain
is positive by Proposition~\ref{ord:calls}. Otherwise a numerical
edge disappears by Lemma~\ref{ct:arrival} and the endpoint
alternative of Section~\ref{band:progress}. Hence $t+V^+$
decreases strictly on the call, even if a retry follows.
When the initial $t$ is at least $u^6+1$, charge $u^6+1$
to this call's own area. Otherwise $V^+\le2t$ at the
start, and the decrease of $\min(t+V^+,3u^6)$ pays for
the call. This quantity never increases at any other
transition. It follows that
\begin{equation}\label{ct:visits}
  s_0\le3u^6+\mathcal A/(u^6+1),\qquad
  \#\{\text{middle ordinary calls}\}\le f(s_0+3l).
\end{equation}
Indeed a piece other than the first begins just after an
answer with $R$ false. If the piece is also not the last,
its first call has a successor in that period. This injects
all pieces other than the first and last into the calls
counted in $s_0$. Thus $s_0+2l$ already bounds the number
of pieces, which allows the displayed $s_0+3l$. A resumed
movement is in the first piece and a suspended movement
ends the last one. An observation at entry gives no piece.
For a prefix stopped inside one period, use the same argument
with that period's current list, replacing $l$ by $l+1$
for this call bound only. All charged interior calls have
then already arrived. No charge to the future of an unfinished
movement is needed. This proves the estimate used in
Section~\ref{band:total}.
\subsection{Inserting the subroutine bounds}\label{ct:cost}

Use the coefficient convention of Section~\ref{sec:bands}.
Thus up to constants depending only on the fixed field and
slack, one unit of coefficient pays $NM^\delta$ times a
fixed power of $L(N)$. We give the dimensional substitutions
explicitly. Bounds for subroutines used at different levels
are added with their respective multiplicities. A surcharge
for reading a represented table must still be included.

\paragraph{Preparation and a full answer.}
There are $m'=m+t\le2m$ physical rows and
$n'=2p_*+2t=O(N)$ physical axes. By \eqref{ord:dims} and
Section~\ref{rc:select} the root ordinary height is at most
$5m'\le M$ and its width parameter at most $13n'=O(N)$.
For a virtual display only the labels in the actual list
are used. The partition into axes has the same row
allowance by Section~\ref{rs:perioddepth}, including
the gates. The first ordinary table, before contraction,
has even smaller dimensions. These are the hypotheses
for \eqref{ord:fees} and for the exhaustive bound at the
end of Section~\ref{ord:cost}. A change by a constant
factor in a width only changes the bounding constant.

A full physical reply costs coefficient $u^{15}$ by
Theorem~\ref{rc:whole}, using
$\mathcal M_s(z,t')\le z^{5/4+\delta}t'$ for
$s=9/4+\delta$ and $z=O(M)$, $t'=O(N)$.
For the corresponding reversal, the selected physical
square is balanced between sides, so there are at most
$2m'$ pivot axes. The compressed interval count is
$O(m'+1)$ by Lemma~\ref{rs:compress}. A single movement
from a refreshed state has $O(n'+1)$ folded two-axis
records by Section~\ref{rs:prepare}. Thus \eqref{rs:fullbill}
uses $z=O(M)$, width $O(N)$ and gives the same coefficient
$u^{15}$. This also pays for a refresh with no exchange.
Enumeration, translation of labels, cuts, and the scans for
numerical prices and decisions fit $O(NM)$ by
Section~\ref{ft:fold}. In particular the initialization,
including the unrestricted first search of cost coefficient
$u^{20}$ and a single full update, fits $O(u^{20})$.

\paragraph{Side movements and rule 3.}
Let $s_0'$ denote the window size $1$ for $t>h$ and $h$
otherwise, independently of the use of $s$ above for a
matrix exponent. The program's row and width capacities are
\[
 K=20(m'+1)+m+(s_0')^2,\qquad
 W'=20(n'+1)+m+(s_0')^2.
\]
These are the dimensions on the refreshed input. If inactive
positions have already been removed, use the smaller counts
for $m',n'$. They admit all $m$ test rows and the source, with
$(s_0')^2\le K\le W'$. Indeed $(s_0')^2\le u^8\le M$ and
\[
 K\le41m+20+M\le4M,\qquad
 W'\le40p_*+41m+20+M\le4N
\]
by Lemma~\ref{ct:scale}. With $e$ slots, the nonmatrix setup
of Section~\ref{dc:times} costs
$O((m+e+2)^2+p_*+(n'+1)(m'+m+2))=O(NM)$ per trial
since $e+1\le2m$. It includes the vector readout and all
incidence scans. In a common width search each probe has
duration at most $4(2\Delta)+2$ by Lemma~\ref{dc:read}
and the initial zero value of the gate row. The committed
duration $2\Delta$ also fits.
Use Theorem~\ref{dc:dense}, Corollary~\ref{ck:dense}
and \eqref{eq:portions-full} for every one of these runs.
The first argument of the minimum suffices, and
$((s_0')^2)^\delta\le M^\delta$. The product of
the capacities is at most $16MN$, so each probe, including
a discarded one, and the commitment cost
$O_\delta(NM^{1+\delta}P_{s_0'}L(4N)^3)$ apiece.
Including the $O(L(m))$ probes, the coefficient is
$O(u^{12}P_{s_0'})$, plus the two full preparations above.
This justifies \eqref{band:blocks} for the complete side transition
before answering at fixed prices.

For a special step, the same padded input can be supplied
with $U=4N$. The prepared lists satisfy
$M_0\le10U$, $I_0\le16Kn$ with $n$ the local axis count,
and the depth and index bounds of Section~\ref{arx:old}.
Indeed the refreshed list has at most $4n$ broad records
and no two-axis records. The number of constant-pivot
intervals is at most $6(2m)+2\le16K$ by
Lemma~\ref{rs:compress}, with at most one nonzero
coefficient per axis in each interval. The shifted prices
and test rows leave the list intact. These bounds include
an empty initial list. The long
movement of Appendix~\ref{full:dictionary} uses its
own window size $\lfloor\sqrt K\rfloor$, and uses
Appendices~\ref{full:clock} and~\ref{full:archive} for
the clock and final stack. It takes
$\widetilde O(UK^{3/2+\delta})$ time for each of the
probe and the actual movement. Its coefficient is thus
$O(u^{18})$. The unrestricted answer including any
discarded ordinary runs and the full return fits
$O(u^{20})$. The $O(L(m))$ special steps together
still fit $\widetilde O(u^{20})$.
To check the padding, for any fixed logarithmic exponent $i$
on one of these movements, $K\le4M$, $U=4N$ and
$3/2+\delta\le2$ give
\[
 U K^{3/2+\delta}L(U)^i
 \le 64\cdot5^i N M^\delta u^{18}L(N)^i .
\]
The two trajectories cost at most twice this bound up to
the same implementation constant. Neither trajectory is
repeated with a new ordinary answer.

Here is an explicit summation. The numbers below multiply
upper bounds with the common implicit constant and logarithmic
allowance of Section~\ref{sec:bands}.
Write $s=s_0'$ locally. Before absorbing logarithms, the
factor $16L(4N)^3$ for a trajectory is at most $2000L(N)^3$
since $L(4N)\le5L(N)$. With scalar setup included we can
use $2004P_su^{12}L(N)^3$ after removing $NM^\delta$ and
choosing a common constant. The number of trajectories including
the commitment, by Section~\ref{ct:route}, is at most
$2L(\Delta)+6\le8L(\Delta)$, using $L(2\Delta)\le L(\Delta)+1$. Also
\[
 \Delta+2\le15000m(m+1)+2\le(2N+2)^2,\qquad
 L(\Delta)\le4L(2N)\le12L(N)
\]
because $L(m)\le m+1$ and $100m\le N$. Thus a coefficient
for the movement is $192384P_su^{12}$, where
$192384=2004\cdot8\cdot12$. Allow $3u^{15}$ more
for the two full preparations and the other fixed costs.
In particular the inactive visits with a stop bit cost
$O((m+1)(p_*+1))$ scalar operations per stage, which fit here.

Write $v=t+V^+$ and use the following nonnegative quantity at
numerical boundaries, with $f$ as in Section~\ref{band:sides}.
\[
\begin{aligned}
 R_{\rm side}(t,v)={}&(f+1)t u^8+2\min(t,T_0)u^{15}\\
 &+4\min(v,3T_0)u^{15}+577152\min(v,3h)u^{16}.
\end{aligned}
\]
It never increases. Let $A=t_0\Delta$ be the area of a side
stage, $d_{\rm tot}$ its total removal and $c$ its number of
mark changes. By \eqref{band:blocks}, multiplying by
$192384u^8$, the movement charge satisfies
\[
 192384P_su^{12}
 \le 2116224 A u^8 + 577152[\,t_0\le h\,]u^{16}.
\]
The second term is covered by the decrease of the last term
of $R_{\rm side}$, since $v$ starts at most $3h$ and falls
strictly whenever $t_0\le h$. For an upper stage the initial
reserve $fu^{16}$ of the loop plus $3u^{15}$ is at most
$(f+4)A u^8$ since $A\ge B$. The remaining loop coefficient
is at most $(f+1)(d_{\rm tot}+c)u^8$ by Lemma~\ref{band:retry}
and the reserve argument of Section~\ref{band:sides}.
Its removal term is covered by the decrease of $(f+1)t u^8$.
For a lower stage the loop and setup together need at most
$(4+2d_{\rm tot})u^{15}$, covered by the middle two terms
of $R_{\rm side}$ since $t_0<T_0$, $v\le3T_0$ at entry,
and $v$ decreases by at least one.

Summing over both side bands thus gives at most
\[
\begin{aligned}
 &R_{\rm side}(m,3m)
 +\bigl((2116224+f+4)\mathcal A+(f+1)(a_++a_-)\bigr)u^8\\
 &\hspace{40mm}=O\bigl(u^{20}L(m)^2\bigr)
\end{aligned}
\]
by Lemma~\ref{band:w6}, $m\le u^{12}$ and $f\le3L(m)$.
Here $a_+,a_-$ denote additions and removals of marks.
Intervening middle and special stages cannot increase the reserve.
For an explicit check, write $\Lambda=L(m)\ge1$.
The initial reserve is bounded by
\[
 R_{\rm side}(m,3m)
 \le (4\Lambda+2+12+3\cdot577152)u^{20}
 \le 1800000\,\Lambda u^{20}.
\]
The larger of the two multipliers of area and changed marks
is $2116228+f\le2116231\Lambda$. This gives for the rest
at most $2116231\cdot15000\,\Lambda^2u^{20}$, so that
$33000000000\,\Lambda^2u^{20}$ covers the total.

\paragraph{Middle executions.}
Opening and closing a period together cost coefficient
$O(u^{15})$ by Theorem~\ref{rs:return}. For an observation
at entry, its watched real labels are outside the hidden
leaves. Their paths have either ended with outside length
at most $4D$, or reached a real cut of fewer than $4h$
rows at that outside length. This suffices for
Theorem~\ref{rs:repair}. For an observation on return
use the third conclusion of Theorem~\ref{rs:return}.
Thus both repairs have coefficient $O(u^{16})$.
They may use different visible masks at different periods.

One unit uses at most two positive jumps and one last
inspection. The direct scan, contact transfers, stack
headers, fee reset and gate test cost $\widetilde O(NM)$
together by Sections~\ref{dc:probe} and~\ref{rs:perioddepth}.
There are at most $\lceil D/2\rceil$ unit slots in a search,
including those testing an idle bit after an early arrival.
Preparing the short directory takes at most $5D+2$ levels
with $O(N(M+1))$ scalar and table operations at each
level, by Section~\ref{rs:perioddepth}. Both costs fit
$\widetilde O(NM(D+1))=\widetilde O(Nu^{14})$. The remaining
numerical scans, three-bit test and mask readouts take
$O(NM)$ scalar work per search, since $m^2+p_*=O(NM)$.
A zero drop within a continuing period needs no reversal.
The empty reversal on closing is covered by
Theorem~\ref{rs:return}. Every period pays for at most one
such closing.

For a quiet positive return, use
Section~\ref{band:middlecost} with
Theorem~\ref{rc:upper} and the small update of
Section~\ref{rs:perioddepth}. For emphasis, the latter
uses a depth $d'=O(u^4)$ and $\ell\le9u^8$ pivot axes
in \eqref{rs:smallbill}. Then
\[
 (d')^2=O(u^8),\quad
 (\ell+2d'+1)^{1/4+\delta}=O(u^2 M^\delta),\quad
 \ell\sqrt{M}=O(u^{14}).
\]
The short and long dimensions $z,t_{\rm mat}$ of
\eqref{rs:smallbill} are $O(M),O(N)$. The number of
two-axis records since the last preparation is
$b_2=O(N(D+1))$. The interval term and the thin pivot
term in that formula are respectively
\[
\begin{aligned}
 zt_{\rm mat}(\ell+2d'+1)^{1/4+\delta}
   &=O(NM u^2 M^\delta),\\
 t_{\rm mat}(m'+1)^\delta\bigl(m'+1+\ell\sqrt{m'+1}\bigr)
   &=O\bigl(N M^\delta(M+u^8u^6)\bigr).
\end{aligned}
\]
The remaining $b_2+zt_{\rm mat}+O(N(d')^2)$ is $O(NM)$.
The separate updates of the deferred maps in \eqref{rs:ledger}
cost $O(NM)$, since even on the last turn the number of
different pivots of one leaf is bounded by one plus the
number of positive returns, at most $1+\lfloor B/2\rfloor$.
Consequently the coefficient is $O(u^{14})$.
An unrestricted return costs $O(u^{15})$. With
$d=t-t'$, either $d\ge B$, in which case
$u^{15}\le du^{12}$, or a nonquiet positive return
causes an observation. Including the ordinary charge
$u^{14}+g u^{12}$, $2g=d$, yields \eqref{band:one}
up to a common constant. The choice between the two
updates is made with the reported masks, as described in
Section~\ref{rs:perioddepth}. No additional search to
determine the cheaper estimate is needed.

Sum first over the calls themselves. After the first middle
entry $t$ stays at most $B$, so their drops sum to at most
$B$ even across intervening special stages. There is at most
one observation per period. The sum of the exit bits $\omega$
is at most $w$, which also includes entry observations.
By \eqref{ct:windows}, \eqref{ct:visits} and Lemma~\ref{band:w6},
\[
\begin{aligned}
 s_0 &\le 3u^6+\frac{15000u^{12}\Lambda}{u^6+1}
          \le15003u^6\Lambda\le15099u^6\Lambda,\\
 l &\le30097u^5\Lambda,\qquad w\le15000u^4\Lambda .
\end{aligned}
\]
The last relaxation for $s_0$ leaves room even to charge
one more call per special stage, since $j\le96\Lambda$.
Use $f\le3\Lambda$ and $u,\Lambda\ge1$. The sum of
\eqref{band:one} is at most
\[
\begin{aligned}
 &3u^{14} f(s_0+3l)+3u^{12}B+u^{15}w\\
 &\quad\le \bigl(9(15099+3\cdot30097)+3+15000\bigr)
                            u^{20}\Lambda^2\\
 &\quad=963513\,u^{20}\Lambda^2 .
\end{aligned}
\]
If the coefficients for both boundaries together and for one
repair are $P_0u^{15}$ and $R_0u^{16}$, respectively, add
\[
        lP_0u^{15}+wR_0u^{16}
        \le (30097P_0+15000R_0)u^{20}\Lambda .
\]
The constants $P_0,R_0$ are fixed once the subroutines and
the common logarithmic allowance are fixed. They include
the outside preparation at entry to a middle branch, since
that branch has at least one period. This yields a total
middle coefficient of $O(u^{20}\Lambda^2)$.

For a separate bound on the number of times a whole branch
might be charged, use $b_X$ of Proposition~\ref{ct:fuel}.
A middle branch consumes one unit of this bit.
A side stage cannot increase it, and only a special stage
can restore it. Thus the number of middle branches plus
the number of special stages is at most
$1+2j\le193\Lambda$. In particular, one could use a single
worst-case bound for a complete middle branch or special
stage each time, paying at most one additional logarithm.
This is unnecessary when summing the actual periods as above.

The inactive iterations of the search loop cost
$O(m+D+1)$ per period by the stop bits in
Proposition~\ref{ct:fuel}. In total this is
$O((m+D+1)u^5\Lambda)=O(u^{17}\Lambda)$.
The inactive period slots cost $O(u^6+1)$ per middle entry.
Even allowing these at every one of the $10^7u^{13}$
outer iterations costs $O(u^{19})$. Testing for an empty set
in each outer iteration costs $O((m+1)u^{13})=O(Nu^{13})$.
These are scalar operation counts before division by
$NM^\delta$. No idle slot copies a dictionary.

\roomforproof{21}
\paragraph{Final reads and logarithms.}
By Appendix~\ref{full:terminal} and the estimate at the
end of Section~\ref{ft:fold}, the terminal conversion and
compression use base time
$\widetilde O(NM^{5/4+\delta})$, of coefficient $u^{15}$.
Combining this with the opening, side, special, middle
and idle bounds just proved gives, for fixed $C_0,d_0$,
\[
             T_{\rm base}\le C_0 N M^\delta u^{20}L(N)^{d_0}.
\]
This includes copies and the local costs of reads of
temporary views. For example, the inner dimension of a
pending product is paid where that view is actually read.
A return from a temporary view exports the copied values and
restores the previous ambient price by Section~\ref{op:reserve}.
A permanent table has copied scalar data and its own
verified lookup bound. For the stack and directory tables
of Appendix~\ref{full:archive} and Section~\ref{rs:pages}
the index ranges are polynomial in $N$. For instance
the long trajectory has $O(KU)$ archive entries and
$K,U\le4N$. The short directories use $O(D+1)$ levels
and the normalized orders have $O(M)$ intervals. These
bounds do not involve the magnitudes of prices. By the
maximum rule of Appendix~\ref{full:execution} a single
constant $C_2$ therefore suffices for
\[
 q_{\rm out}\le K_*=\max(q_{\rm in},C_2 L(N)),\qquad
 T_{\rm charged}\le(1+K_*)T_{\rm base}
\]
by Lemma~\ref{op:paced}. No sequence of periods or discarded
trials multiplies these permanent read factors. This proves
Proposition~\ref{band:digit}. Section~\ref{sec:combine}
applies the same rule once to the entire execution.
\clearpage
\markboth{Index by topic}{}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{0pt}
\newcommand{\topiclink}[1]{\hyperref[#1]{\S\ref*{#1}\,(p.\,\pageref*{#1})}}
\newcommand{\termentry}[3]{%
  \par\vskip 3pt plus 1fil
  \noindent\begin{minipage}{\linewidth}%
    \raggedright
    {\sffamily\bfseries\color{ink}#1}\hfill{\footnotesize\sffamily #2}\par\nobreak
    #3\par
  \end{minipage}\par}
\noindent\hypertarget{topic.1}{}%
\phantomsection\addcontentsline{toc}{section}{Index by topic}%
{\large\sffamily\bfseries\color{ink}Input, bases and the last digit}\hfill{\footnotesize\sffamily\color{sea}1\, /\, 7}\par
\medskip
{\footnotesize\sffamily %
\textbf{\textcolor{sea}{Data}}\hfill
\hyperlink{topic.2}{Prices}\hfill
\hyperlink{topic.3}{Search}\hfill
\hyperlink{topic.4}{Dictionary}\hfill
\hyperlink{topic.5}{Recovery}\hfill
\hyperlink{topic.6}{Control}\hfill
\hyperlink{topic.7}{Cost}\par}
\smallskip
\ruleline
\termentry{Pair label}%
  {\topiclink{sec:intro}\quad \topiclink{sec:combine}}%
  {$i$ denotes a pair of columns, located at $\pi(i,0)$ and $\pi(i,1)$. Equal column vectors at different positions keep their own labels.}
\termentry{Dimensions}%
  {\topiclink{sec:result}\quad \topiclink{wt:copies}\quad \topiclink{app:elim}}%
  {There are $r$ input rows and $n=2p$ columns. The working height $H=\min(r,n)$ allows dependent rows, including repetitions after compression.}
\termentry{Weight bound}%
  {\topiclink{wt:copies}\quad \topiclink{wt:stamp}\quad \topiclink{sec:combine}}%
  {$U$ is the largest absolute input weight, or zero for no pairs. The analysis allows any upper bound $W\ge U$. For $rn>0$ the program computes $U$.}
\termentry{Connector}%
  {\topiclink{sec:greedy}\quad \topiclink{wt:copies}}%
  {A pair of units in the same coordinate of the two copies. A common set of these coordinates completes identical independent selections to a basis of $A$.}
\termentry{Private pair}%
  {\topiclink{wt:stamp}\quad \topiclink{wt:exit}}%
  {One required column and the single unit at its private row. Every complete basis of the extended matrix $D$ contains this pair. Its marked cost may be negative.}
\termentry{Singleton}%
  {\topiclink{wt:partition}\quad \topiclink{wt:invariant}\quad \topiclink{ord:gadget}}%
  {A temporary unit $e_i$, $i\in I$. Its index survives a change of basis until it is removed. A removal of $d$ units increases the number of pairs by $d/2$.}
\termentry{Complete and completed bases}%
  {\topiclink{sec:notation}\quad \topiclink{wt:copies}\quad \topiclink{wt:partition}}%
  {A complete basis uses pairs alone. A completed basis $(B,I)$ may also use singletons and satisfies $2\vert B\vert +\vert I\vert =m$ in height $m$.}
\termentry{Digit and prefix}%
  {\topiclink{sec:singles}\quad \topiclink{wt:stamp}\quad \topiclink{wt:round}}%
  {The passes read $(H+1)f$ from high to low bits. An ordinary label has cost $f_i=U-w_i$ in either copy and cost $U$ for a connector.}
\termentry{Working cost}%
  {\topiclink{wt:stamp}\quad \topiclink{wt:ties}\quad \topiclink{band:progress}}%
  {For prefix $c$ and mark set $Z$, use $g_a=4c_a-4{\bf1}_{a\in Z}$. The amortized analysis writes $w_Z$ for this function, reserving $g$ for gain.}
\termentry{Certificate}%
  {\topiclink{wt:stamp}\quad \topiclink{wt:exit}\quad \topiclink{ft:wire}}%
  {The extended matrix, row prices and cuts certify the optimum at twice the old working costs. The next pass clears the marks and keeps the lower bound.}
\termentry{Projection}%
  {\topiclink{wt:pack}\quad \topiclink{ft:fold}}%
  {A simultaneous sweep removes equality entries of the required columns. The deleted private pairs span the kernel of the map onto the retained rows.}
\termentry{Answer}%
  {\topiclink{wt:round}\quad \topiclink{sec:combine}}%
  {At the last digit the $H$ possible discounts cannot reverse a strict cost comparison. The first copy supplies the original mask. Beyond $p$ its bits are false.}
\vskip 4pt plus 1fil\clearpage
\noindent\hypertarget{topic.2}{}%
{\large\sffamily\bfseries\color{ink}The numerical tree and changes of price}\hfill{\footnotesize\sffamily\color{sea}2\, /\, 7}\par
\medskip
{\footnotesize\sffamily %
\hyperlink{topic.1}{Data}\hfill
\textbf{\textcolor{sea}{Prices}}\hfill
\hyperlink{topic.3}{Search}\hfill
\hyperlink{topic.4}{Dictionary}\hfill
\hyperlink{topic.5}{Recovery}\hfill
\hyperlink{topic.6}{Control}\hfill
\hyperlink{topic.7}{Cost}\par}
\smallskip
\ruleline
\termentry{Row price}%
  {\topiclink{wt:invariant}\quad \topiclink{wt:ties}\quad \topiclink{dc:physical}}%
  {The integer $\lambda_i$ prices the removal of the singleton at row $i$. The fee of its physical axis in an exchange test is $-2\lambda_i$.}
\termentry{Cut and distance}%
  {\topiclink{wt:stamp}\quad \topiclink{wt:invariant}}%
  {An edge of length $q_e$ separates $S_e$ from its complement. A positive edge splits the live units oddly. $d(i,j)$ adds the lengths separating two rows.}
\termentry{Penalty}%
  {\topiclink{wt:invariant}\quad \topiclink{wt:moves}}%
  {$\Phi(X)$ sums lengths for which an odd number of units in $X$ lie in $S_e$. For two removed units this is their distance. Disjoint unions give subadditivity.}
\termentry{Potential}%
  {\topiclink{wt:invariant}\quad \topiclink{band:progress}}%
  {$P=g(B)+\lambda(I)+Q$, with $Q$ the sum of cut lengths, bounds every complete basis from below at the current working costs.}
\termentry{Tie}%
  {\topiclink{wt:ties}\quad \topiclink{sec:movement-idea}\quad \topiclink{ord:gadget}}%
  {An exchange removing $X$ with cost increase exactly $\lambda(X)$. It forces $\Phi(X)=0$ and leaves $P$ unchanged. Maximal removal leaves no further positive removal.}
\termentry{Exchange partition}%
  {\topiclink{wt:partition}\quad \topiclink{wt:invariant}\quad \topiclink{ord:metric}}%
  {The symmetric difference of two bases splits into pieces, each individually valid at the original basis and involving zero or two singleton labels.}
\termentry{Ready state}%
  {\topiclink{wt:moves}\quad \topiclink{ct:route}}%
  {The lower bound holds, live bipartitions have been folded and there is no positive removal tie. A move starts from this state.}
\termentry{Common movement}%
  {\topiclink{wt:moves}\quad \topiclink{band:progress}}%
  {Rules 1, 2 and 4 move selected sites by the same width. One unit of movement at a site with $f_v$ singletons and degree $d_v$ contributes $f_v-d_v$ to the increase of $P$.}
\termentry{Special movement}%
  {\topiclink{wt:moves}\quad \topiclink{band:width}\quad \topiclink{ct:route}}%
  {Rule 3 takes individual widths and then a maximum removal tie. It preserves $P$ and reduces the vertex count to at most seven eighths of its old value.}
\termentry{Two-removal probe}%
  {\topiclink{wt:moves}\quad \topiclink{dc:probe}\quad \topiclink{dc:times}}%
  {A temporary run gives capped comparisons for all live units. The program can bound the feasible widths without enumerating all pairs of endpoints.}
\termentry{Observation}%
  {\topiclink{wt:ties}\quad \topiclink{rs:repairsec}\quad \topiclink{ct:middle}}%
  {On reaching the mismatch threshold, make the marks agree with membership on the inspected set $E$. The operation can destroy ties and cannot create any.}
\termentry{Repair}%
  {\topiclink{wt:ties}\quad \topiclink{rs:carry}\quad \topiclink{rs:repairsec}}%
  {A changed mark raises each of the two provisional physical fees by four. Normalization may redistribute them. The new table has to preserve their prescribed sum.}
\vskip 4pt plus 1fil\clearpage
\noindent\hypertarget{topic.3}{}%
{\large\sffamily\bfseries\color{ink}Ordinary searches and the distance charged}\hfill{\footnotesize\sffamily\color{sea}3\, /\, 7}\par
\medskip
{\footnotesize\sffamily %
\hyperlink{topic.1}{Data}\hfill
\hyperlink{topic.2}{Prices}\hfill
\textbf{\textcolor{sea}{Search}}\hfill
\hyperlink{topic.4}{Dictionary}\hfill
\hyperlink{topic.5}{Recovery}\hfill
\hyperlink{topic.6}{Control}\hfill
\hyperlink{topic.7}{Cost}\par}
\smallskip
\ruleline
\termentry{Ordinary pair}%
  {\topiclink{sec:translate}\quad \topiclink{ord:gadget}\quad \topiclink{ord:products}}%
  {For the search at equality, the auxiliary instance has its own pair labels. These can include selector columns. Its initial completion is supplied explicitly.}
\termentry{Gain}%
  {\topiclink{ord:metric}\quad \topiclink{ord:gadget}}%
  {For two completions $(J,S),(K,T)$ with $T\subseteq S$, the gain in pairs is $v=\vert K\vert -\vert J\vert $. There are $2v$ removed singletons.}
\termentry{Distance and width}%
  {\topiclink{sec:greedy}\quad \topiclink{ord:metric}\quad \topiclink{ord:products}}%
  {Pair distance is $\vert J\triangle K\vert $. The number of incoming columns is this distance plus $v$. A move of gain one has odd length $d$ and width $d+1$.}
\termentry{Shortest length}%
  {\topiclink{ord:metric}\quad \topiclink{band:retries}}%
  {At length $d$, a competitor gaining $v$ pairs is at distance at least $vd$, even if it uses a different set of completion units.}
\termentry{Discovery}%
  {\topiclink{uw:search}\quad \topiclink{uw:witness}\quad \topiclink{uw:storage}}%
  {Growth discovers new pairs. Contacts between different blocks can merge their branches or connect two roots. The successful contact determines the frozen state.}
\termentry{Frozen certificate}%
  {\topiclink{uw:frozen}\quad \topiclink{uw:menu}}%
  {The stored mergers give a laminar family with deadlines. At the shortest length the matching terms that survive use equality contacts and prescribed cut crossings.}
\termentry{Local response}%
  {\topiclink{uw:menu}\quad \topiclink{uw:generation}\quad \topiclink{uw:selection}}%
  {For each cut, a signed cofactor vector records the one remaining position for an outside match. Genuine responses spanning the possible vectors suffice in each list.}
\termentry{Trial at a centre}%
  {\topiclink{uw:panels}\quad \topiclink{uw:persistence}\quad \topiclink{uw:scan}}%
  {For $d\ge5$, adjoining two singletons and $d$ records must preserve regularity of the whole selection. Earlier successes change the next test by a Schur complement.}
\termentry{Short moves}%
  {\topiclink{sec:sharing}\quad \topiclink{uw:short}}%
  {Lengths one and three have separate tests. In a length-three move one old pair leaves and two enter. Existence of a path of nonzero entries alone is insufficient.}
\termentry{Equal-length interval}%
  {\topiclink{ord:metric}\quad \topiclink{ord:batch}\quad \topiclink{uw:bounds}}%
  {Each of $v$ shortest moves has the same length $d$. The endpoints differ in exactly $vd$ labels. Each changed pair changes membership once.}
\termentry{Cutoff}%
  {\topiclink{ord:cost}\quad \topiclink{app:halving}\quad \topiclink{rs:interface}}%
  {The program checks distance from the designated basis after an interval. The last interval can cross the threshold. Count even a run whose endpoint is discarded.}
\termentry{Nearby competitor}%
  {\topiclink{sec:response}\quad \topiclink{band:retries}}%
  {Representing a competitor that changes few parts gives a short comparison in the ordinary instance. Its existence bounds the next gain without guiding the search.}
\vskip 4pt plus 1fil\clearpage
\noindent\hypertarget{topic.4}{}%
{\large\sffamily\bfseries\color{ink}The exchange dictionary and its implementation}\hfill{\footnotesize\sffamily\color{sea}4\, /\, 7}\par
\medskip
{\footnotesize\sffamily %
\hyperlink{topic.1}{Data}\hfill
\hyperlink{topic.2}{Prices}\hfill
\hyperlink{topic.3}{Search}\hfill
\textbf{\textcolor{sea}{Dictionary}}\hfill
\hyperlink{topic.5}{Recovery}\hfill
\hyperlink{topic.6}{Control}\hfill
\hyperlink{topic.7}{Cost}\par}
\smallskip
\ruleline
\termentry{Physical axis}%
  {\topiclink{dc:physical}\quad \topiclink{sec:translate}}%
  {A row or column coordinate of the exchange table. The sign $\sigma_i$ records its side. The alternating matrix and its coefficients are over $F$, the signs and prices are integers.}
\termentry{Contact}%
  {\topiclink{dc:physical}\quad \topiclink{dc:records}}%
  {A nonzero entry joins two axes. A legal contact has nonnegative price sum. The equality mask keeps just the contacts whose price sum is zero.}
\termentry{Full response}%
  {\topiclink{dc:exposure}\quad \topiclink{dc:records}\quad \topiclink{ft:wire}}%
  {The exterior expression for a fixed choice retains all terms. The equality response retains only terms whose total outward price equals the fee of the choice.}
\termentry{Pivot and tip}%
  {\topiclink{ord:gadget}\quad \topiclink{dc:records}\quad \topiclink{rc:return}}%
  {At a part with pivot $h$ the equality response has the form $d+e_h\wedge v$. The vector $v$ lies in the span of tip directions. The empty response is $1$.}
\termentry{Shear}%
  {\topiclink{dc:make}\quad \topiclink{dc:transfer}\quad \topiclink{ft:wire}}%
  {The map $T e_i=e_i+\alpha_i e_h$ changes the coordinates of a branch. The inverse uses $-\alpha_i$, since $\alpha_h=0$.}
\termentry{Source}%
  {\topiclink{dc:split}\quad \topiclink{dc:moving}\quad \topiclink{dc:probe}}%
  {A new axis with a prescribed contact row. Lowering its price drives a single trajectory. Other test rows are transported and need no role in choosing events.}
\termentry{Jump}%
  {\topiclink{dc:moving}\quad \topiclink{dc:persist}\quad \topiclink{ck:contact}}%
  {Hold velocities fixed until the time limit, an opening or a new equality. More than one event can occur at the endpoint.}
\termentry{Rank in a scan}%
  {\topiclink{dc:order}\quad \topiclink{dc:skip}\quad \topiclink{dc:target}}%
  {A position in the order used to repeat the equality scan. Unchanged intervals of this order can be skipped when their recorded tests permit it.}
\termentry{Pending addition}%
  {\topiclink{win:board}\quad \topiclink{win:settle}\quad \topiclink{win:schedule}}%
  {A numerical entry can involve additions still held as products. An assignment must account for earlier contributions to that cell before later reads.}
\termentry{Clock}%
  {\topiclink{ck:board}\quad \topiclink{ck:alarm}\quad \topiclink{ck:contact}}%
  {The next contact is found from current entries, prices and velocities. The scan reports all price sums newly reaching zero, even at zero cells.}
\termentry{Long movement}%
  {\topiclink{dc:local}\quad \topiclink{dc:long}\quad \topiclink{dc:times}}%
  {For rule 3, the number of transfers and changes of state controls the cost of the trajectory independently of its numerical duration.}
\termentry{Stack of records}%
  {\topiclink{arx:mem}\quad \topiclink{arx:old}\quad \topiclink{arx:read}}%
  {A saved cell includes information from before the current length was changed. The entry directory and the events of a movement suffice to reconstruct the exit array.}
\vskip 4pt plus 1fil\clearpage
\noindent\hypertarget{topic.5}{}%
{\large\sffamily\bfseries\color{ink}Recovery of choices and of the dictionary}\hfill{\footnotesize\sffamily\color{sea}5\, /\, 7}\par
\medskip
{\footnotesize\sffamily %
\hyperlink{topic.1}{Data}\hfill
\hyperlink{topic.2}{Prices}\hfill
\hyperlink{topic.3}{Search}\hfill
\hyperlink{topic.4}{Dictionary}\hfill
\textbf{\textcolor{sea}{Recovery}}\hfill
\hyperlink{topic.6}{Control}\hfill
\hyperlink{topic.7}{Cost}\par}
\smallskip
\ruleline
\termentry{Support}%
  {\topiclink{dc:physical}\quad \topiclink{ord:gadget}\quad \topiclink{rc:select}}%
  {The axes used in a test. On the physical table for a real exchange they are the two legs of each changed pair and one row per removed singleton.}
\termentry{Root square}%
  {\topiclink{sec:paying}\quad \topiclink{sec:response}\quad \topiclink{rc:cost}}%
  {The decoded choice has a regular row-by-column block of side $\ell$. Its side controls a separate part of the recovery work from the count $k$ of returned identifiers.}
\termentry{Substitution}%
  {\topiclink{ord:gadget}\quad \topiclink{rc:return}\quad \topiclink{rs:select}}%
  {With all other responses fixed the test is linear in one response. A substitution must preserve a nonzero value. Some choices can be replaced by the empty response.}
\termentry{Recovery directory}%
  {\topiclink{rc:route}\quad \topiclink{rs:pages}\quad \topiclink{op:reserve}}%
  {The stored tables, lists and address searches give the entries needed to realize a support. Repeated records need not occupy a separate dense matrix each.}
\termentry{Basis change}%
  {\topiclink{rs:spin}\quad \topiclink{rs:legs}\quad \topiclink{ft:wire}}%
  {A nonsingular exchange changes the reference selection. To compare with the same target after the change, toggle the exchanged labels in the test.}
\termentry{Bordered kernel}%
  {\topiclink{rs:oddsection}\quad \topiclink{vr:profile}}%
  {A nonzero degree-one test gives a one-dimensional kernel after adjoining the functional to the alternating restriction. The original restriction may be singular.}
\termentry{Rebuild}%
  {\topiclink{rs:compression}\quad \topiclink{rs:contacts}\quad \topiclink{rs:rebuildsec}}%
  {Select the indispensable positive records, prepare the formation contacts and place the new records at their reindexed addresses after the exchange.}
\termentry{Cut branch}%
  {\topiclink{band:middle}\quad \topiclink{rs:perioddepth}}%
  {At period entry, stop at the first cumulative length strictly above $4D$. A positive stop with at least $4h$ rows can hide its interior.}
\termentry{Virtual leaf}%
  {\topiclink{rs:defer}\quad \topiclink{rs:underlying}}%
  {The representation preserves the axis names while postponing the choice of real pairs. Its equality response can change during a period.}
\termentry{Joint choice}%
  {\topiclink{rs:select}\quad \topiclink{rs:compile}}%
  {At release, realize choices in the hidden leaves consistently with the entire exterior test. Two choices that work separately may fail together.}
\termentry{Restoration}%
  {\topiclink{rs:normalize}\quad \topiclink{rs:returned}\quad \topiclink{ct:middle}}%
  {Recover all real contacts and a legal forest. The memberships already read on visible pairs must agree with those of the restored basis.}
\termentry{Terminal readout}%
  {\topiclink{app:terminal}\quad \topiclink{wt:exit}\quad \topiclink{ft:table}}%
  {An isolated auxiliary pair and a unit cut correct the parities. Drop old private pairs only after using all attachment information needed for the next certificate.}
\vskip 4pt plus 1fil\clearpage
\noindent\hypertarget{topic.6}{}%
{\large\sffamily\bfseries\color{ink}Progress and amortized cost within a digit}\hfill{\footnotesize\sffamily\color{sea}6\, /\, 7}\par
\medskip
{\footnotesize\sffamily %
\hyperlink{topic.1}{Data}\hfill
\hyperlink{topic.2}{Prices}\hfill
\hyperlink{topic.3}{Search}\hfill
\hyperlink{topic.4}{Dictionary}\hfill
\hyperlink{topic.5}{Recovery}\hfill
\textbf{\textcolor{sea}{Control}}\hfill
\hyperlink{topic.7}{Cost}\par}
\smallskip
\ruleline
\termentry{Padded dimensions}%
  {\topiclink{sec:bands}\quad \topiclink{ct:route}}%
  {For a trial of height $m$ with $p_*$ pairs, use $M=u^{12}=\Theta(m)$ and $N=4\cdot40960(m+2p_*)$. The loop counts use integer roots.}
\termentry{Band}%
  {\topiclink{sec:control}\quad \topiclink{ct:route}}%
  {Compare the number $t$ of surviving units with $T_0=u^5$ and $B=u^8$. The middle band includes both thresholds. Rule 3 has priority over this split.}
\termentry{Area}%
  {\topiclink{band:area}\quad \topiclink{band:middle}}%
  {$\mathcal A=\sum t\Delta$ uses the actual common displacements. Even a movement interrupted before its first tie can contribute area.}
\termentry{Stage and period}%
  {\topiclink{sec:sharing}\quad \topiclink{band:middle}\quad \topiclink{ct:middle}}%
  {A period groups work between restorations in the middle band. It can cover several stages or end before a pending movement finishes.}
\termentry{Period clock}%
  {\topiclink{rs:perioddepth}\quad \topiclink{ct:middle}}%
  {One numerical unit takes two ticks. The next unit can start only before $D=u^2$ ticks. A retry can use zero ticks of movement.}
\termentry{Inspection set}%
  {\topiclink{band:sides}\quad \topiclink{band:middle}\quad \topiclink{rs:interface}}%
  {$E$ specifies the visible labels tested against the marks. Its choice depends on the band. The lower band has no labels to inspect.}
\termentry{Mismatch}%
  {\topiclink{band:retries}\quad \topiclink{ct:route}}%
  {$e_E(J,Z)$ counts labels of $E$ where selection $J$ and marks $Z$ differ. A clean endpoint has mismatch strictly below $B$.}
\termentry{Retry}%
  {\topiclink{sec:control}\quad \topiclink{ct:middle}}%
  {The middle retry bit requires a gain, distance $\rho\ge32B$ and $t'>0$. It can survive an observation and the end of a period.}
\termentry{Halving}%
  {\topiclink{band:retries}\quad \topiclink{ct:cost}}%
  {At fixed prices, marks and $E$, an upper or middle call with clean endpoints removing fewer than $B$ units but at least one halves an upper bound on the remaining clean removal.}
\termentry{Discarded run}%
  {\topiclink{rs:interface}\quad \topiclink{ct:route}\quad \topiclink{ct:cost}}%
  {When rule 3 restarts at the designated basis to obtain a maximum, both searches are charged. Only the final answer changes the weighted basis.}
\termentry{Prefix bound}%
  {\topiclink{band:area}\quad \topiclink{ct:count}}%
  {The estimates on common area, changes of marks and special steps hold before termination. They bound active visits even if a loop has pending work.}
\termentry{Exponent}%
  {\topiclink{sec:exponent}\quad \topiclink{band:total}\quad \topiclink{ct:cost}}%
  {With the common factor $NM^\delta$ and logarithms set aside, the budget for a digit is $u^{20}=M^{5/3}$. Restoration and search have different frequencies.}
\vskip 4pt plus 1fil\clearpage
\noindent\hypertarget{topic.7}{}%
{\large\sffamily\bfseries\color{ink}Arithmetic, uniformity and the time bound}\hfill{\footnotesize\sffamily\color{sea}7\, /\, 7}\par
\medskip
{\footnotesize\sffamily %
\hyperlink{topic.1}{Data}\hfill
\hyperlink{topic.2}{Prices}\hfill
\hyperlink{topic.3}{Search}\hfill
\hyperlink{topic.4}{Dictionary}\hfill
\hyperlink{topic.5}{Recovery}\hfill
\hyperlink{topic.6}{Control}\hfill
\textbf{\textcolor{sea}{Cost}}\par}
\smallskip
\ruleline
\termentry{Bilinear formula}%
  {\topiclink{full:arithmetic}\quad \topiclink{ar:integer}\quad \topiclink{ar:execute}}%
  {Form linear combinations of the entries of each input, multiply the corresponding scalars and recombine. The proof supplies integer coefficients, valid in every characteristic.}
\termentry{Rectangular product}%
  {\topiclink{ar:growth}\quad \topiclink{ar:tariff}\quad \topiclink{ord:products}}%
  {The useful bound depends on all three dimensions. A choice of panel width balances the number of products and the expense of each product.}
\termentry{Generalized inverse}%
  {\topiclink{app:elim}\quad \topiclink{wt:pack}}%
  {Elimination produces $U$ with $EUE=E$ even when $E$ is singular. Separate eliminations on the two orientations supply the row and column indices used for projection.}
\termentry{Nested queries}%
  {\topiclink{vr:profile}\quad \topiclink{vr:laminar}\quad \topiclink{rs:oddsection}}%
  {The leading kernels are recovered from shared triangular data. This is used to find the pivot directions of many records without a separate elimination at every record.}
\termentry{Costed program}%
  {\topiclink{sec:price}\quad \topiclink{op:basic}}%
  {A single finite expression determines the answer and charge on every input. Neither the branch nor the running time can depend on an uncomputed comparison basis.}
\termentry{Array version}%
  {\topiclink{sec:result}\quad \topiclink{op:basic}}%
  {A write gives a new version with one changed cell. A row read can return a reference. Every later cell access still incurs its own charge.}
\termentry{Computed entry}%
  {\topiclink{op:reserve}\quad \topiclink{rs:pages}}%
  {A request pays for obtaining the entry, including any lookups needed for it. The bound must cover every index, including the default cases.}
\termentry{Surcharge}%
  {\topiclink{sec:price}\quad \topiclink{op:reserve}\quad \topiclink{ct:cost}}%
  {At surcharge $q$ the ambient read price is $1+q$. A permanent installation requesting $b$ leaves surcharge $\max(q,b)$ after its copies.}
\termentry{Inactive iteration}%
  {\topiclink{op:basic}\quad \topiclink{ct:count}\quad \topiclink{ct:cost}}%
  {A completed loop may still have unused slots. Each remaining guard is charged and the completed result is kept.}
\termentry{Exponent slack}%
  {\topiclink{ar:integer}\quad \topiclink{ord:products}\quad \topiclink{sec:combine}}%
  {Choose fixed matrix formulas before the input sizes are known. Use $0<\delta\le\min(\varepsilon,1/2)$ in the cost bounds.}
\termentry{Logarithms}%
  {\topiclink{sec:result}\quad \topiclink{sec:dimensions}\quad \topiclink{sec:combine}}%
  {$L(x)=\lfloor\log_2(x+2)\rfloor$. The suppressed factors depend on dimensions. The weight factor $L(W)$ comes from the number of passes.}
\termentry{Main theorem}%
  {\topiclink{sec:result}\quad \topiclink{sec:combine}\quad \topiclink{sec:artifact}}%
  {The conclusion combines deterministic execution, termination, optimality and the time bound for a fixed field and positive $\varepsilon$. It includes zero dimensions.}
\vskip 4pt plus 1fil\clearpage
\endgroup
\markboth{References}{}
\phantomsection\addcontentsline{toc}{section}{References}


\begin{thebibliography}{99}
\small
\bibitem{abz}
A. Amanov, M. van den Berg and J. Zuiddam.
Multiplying matrices via polynomials: exposition and barriers.
\href{https://arxiv.org/abs/2610.30054v1}{arXiv:2610.30054v1}, 2026.

\bibitem{cll}
H.~Y. Cheung, L.~C. Lau and K.~M. Leung.
\socite{10.1145/2601066}{Algebraic algorithms for linear matroid parity problems}.
\emph{ACM Transactions on Algorithms} 10(3), 2014.

\bibitem{gs}
H.~N. Gabow and M. Stallmann.
\socite{10.1007/BF02579169}{An augmenting path algorithm for linear matroid parity}.
\emph{Combinatorica} 6, 123--150, 1986.

\bibitem{gi}
J. Geelen and S. Iwata.
\socite{10.1007/s00493-005-0013-7}{Matroid matching via mixed skew-symmetric matrices}.
\emph{Combinatorica} 25, 187--215, 2005.

\bibitem{hi}
K. Hamada and S. Iwata.
A shortest augmenting path algorithm for linear matroid parity.
\href{https://arxiv.org/abs/2610.03030v2}{arXiv:2610.03030v2}, 2026.

\bibitem{hk}
J.~E. Hopcroft and R.~M. Karp.
\socite{10.1137/0202019}{An $n^{5/2}$ algorithm for maximum matchings in bipartite graphs}.
\emph{SIAM Journal on Computing} 2, 225--231, 1973.

\bibitem{ik}
S. Iwata and Y. Kobayashi.
\socite{10.1137/17M1141709}{A weighted linear matroid parity algorithm}.
\emph{SIAM Journal on Computing} 51(2), STOC17-238--STOC17-280, 2022.
\href{https://arxiv.org/abs/1905.13371}{Preprint}.

\bibitem{kw}
T. Koana and M. Wahlstr\"om.
\socite{10.4230/LIPIcs.STACS.2025.62}{Faster algorithms on linear delta-matroids}.
\emph{STACS 2025}, LIPIcs 327, article 62, 2025.

\bibitem{lovasz80}
L. Lov\'asz.
\socite{10.1016/0095-8956(80)90066-0}{Matroid matching and some applications}.
\emph{Journal of Combinatorial Theory, Series B} 28, 208--236, 1980.

\bibitem{lovasz81}
L. Lov\'asz.
The matroid matching problem.
In \emph{Algebraic Methods in Graph Theory}, vol.~II,
Colloquia Mathematica Societatis J\'anos Bolyai 25, 495--517.
North-Holland, 1981.

\bibitem{delta}
K. Matoya.
A deterministic strongly polynomial algorithm for weighted linear
delta-matroid intersection.
\href{https://hexagonmath.org/2612.04675v2}{Hexagon 2612.04675v2}, 2026.

\bibitem{ump}
K. Matoya.
Improved deterministic time bounds for linear matroid parity over
arbitrary fields.
\href{https://hexagonmath.org/2612.04817v1}{Hexagon 2612.04817v1}, 2026.

\bibitem{prior}
K. Matoya.
A Deterministic $O_\varepsilon(mn^{5/2+\varepsilon})$ Algorithm for Weighted Linear Matroid Parity.
\href{https://hexagonmath.org/abs/2612.13268v3}{Hexagon 2612.13268v3}, 2027.

\bibitem{ram}
K. Matoya.
\href{https://github.com/tomabou/math/tree/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/weighted-linear-matroid-parity/word-ram}{Weighted linear matroid parity on a word RAM, verified in Lean}.
Lean formalization, release \lean{word-ram-v1}.

\bibitem{vfour}
K. Matoya.
Deterministic algorithm for weighted linear matroid parity.
Japanese proof manuscript, version~4, \lean{weighted-parity-nr53-standalone-v4.ja.md}.

\bibitem{mm}
OpenAI.
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/docs/107.md}{Exact square and rectangular matrix multiplication exponents over every field}.
Lean formalization, \lean{openai/math}, revision
\lean{0a7d702ba75db81ba09de7600adeefcd637588c1},
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/LinearAlgebra/MatrixExponent/Integral/UpperBound.lean#L307}{\lean{Integral.witness}}.

\bibitem{terao}
T. Terao.
Faster graphic matroid parity: Breaking the $nm$ time complexity barrier.
\href{https://arxiv.org/abs/2611.02287v2}{arXiv:2611.02287v2}, 2026.

\bibitem{uznanski}
P. Uzna\'nski.
Rectangular matrix multiplication from polynomial products.
\href{https://arxiv.org/abs/2610.10494v2}{arXiv:2610.10494v2}, 2026.
\end{thebibliography}
\end{document}